\documentclass[11pt,reqno,twoside]{amsart}
\usepackage[utf8]{inputenc}
\usepackage{amsfonts,amssymb,amsmath,amsthm,mathtools,mathrsfs}
\usepackage{geometry,indentfirst,enumitem,microtype,needspace}
\usepackage{booktabs,array}
\usepackage[hidelinks,bookmarksnumbered=true,bookmarksopen=false]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Absolute continuous spectrum for sub-critical Anderson-Bernoulli model with large disorder and quantum tunneling in high dimesion},pdfauthor={}}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  {\z@}{.5\baselineskip plus .05\baselineskip minus .1\baselineskip}%
  {-.5em}{\normalfont\itshape}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{assumption}[theorem]{Assumption}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\AddToHook{cmd/section/before}{\Needspace{8\baselineskip}}
\AddToHook{cmd/subsection/before}{\Needspace{7\baselineskip}}
\AddToHook{env/theorem/before}{\Needspace{9\baselineskip}}
\AddToHook{env/lemma/before}{\Needspace{7\baselineskip}}
\AddToHook{env/proposition/before}{\Needspace{7\baselineskip}}
\AddToHook{env/corollary/before}{\Needspace{6\baselineskip}}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\ct}{\mathrm C}

\DeclareMathOperator{\off}{off}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Ent}{Ent}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\spec}{spec}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\ac}{\mathrm{ac}}
\newcommand{\vol}{\mathrm{vol}}
\newcommand{\adj}{\mathrm{adj}}
\newcommand{\fr}{\mathrm{fr}}
\newcommand{\trp}{\mathsf{T}}

\begin{document}

\title[Quantum tunneling below the percolation threshold]
 {Absolute continuous spectrum for sub-critical Anderson-Bernoulli model with large disorder and quantum tunneling in high dimesion}
	\author[Liu]{Shihe Liu}
	\address[S. Liu] {School of Mathematical Sciences,
		Peking University,
		Beijing 100871,
		China}

\begin{abstract}
We study a Bernoulli potential taking the values zero and \(\lambda\)
on \(\Z^d\), with the zero sites below the site percolation threshold
so that at infinite barrier height a particle initially at a zero site
remains in its finite cluster.
For all sufficiently large \(d\), with zero-site probability
\(p=d^{-13/10}\) and any fixed finite \(\lambda\ge\exp(d^{100})\),
we find almost surely a nonzero absolutely continuous spectral
subspace on every positive-measure Borel subset of a deterministic
set of relative measure \(1-o_d(1)\) in a window of width
\(\sqrt{(8d^2-6d)p}/(20\lambda)\) near \(2d-2d/\lambda\).
Quantum tunneling through one high site couples resonant clusters on
this scale, and we use estimates for the sparse field of two-step
transitions and a comparison of compressed resolvents in finite
volume to pass to the spectral measure of the original operator.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:overview}

Suppose that every potential well is finite and that a particle
can pass from one well to another only by tunneling. Can the particle
escape arbitrarily far from its initial well, however high the
barriers? We study this question for the Anderson--Bernoulli model
on \(\Z^d\). In sufficiently high dimension we find an absolutely
continuous spectral component at arbitrarily large finite disorder.
At infinite disorder a particle placed in any one of the wells
remains there for all time.

Let \(A_{\adj}\) be the nearest-neighbor adjacency operator on
\(\ell^2(\Z^d)\). We consider
\[
 H_{\lambda,\omega}=2d\,\Id-A_{\adj}+\lambda V_\omega,\qquad
 (A_{\adj}f)(x)=\sum_{\|x-y\|_1=1}f(y),
\]
where the \(V_\omega(x)\) are independent with
\[
 \PP(V_\omega(x)=0)=p,\qquad \PP(V_\omega(x)=1)=1-p .
\]
Write \(L_0=\{x:V_\omega(x)=0\}\), \(Y=\Z^d\setminus L_0\), and
\(p_c=p_c^{\mathrm{site}}(\Z^d)\). In the subcritical regime
\(0<p<p_c\), the nearest-neighbor components of \(L_0\) are
almost surely finite. These components are the wells, and the
sites in \(Y\) form barriers of height \(\lambda\).

Our starting point was Li's large-disorder localization theorem
on \(\Z^2\) \cite{Li}. It led us to ask whether subcriticality suffices for localization throughout
the lower band. Using the probabilistic unique continuation
methods of Li, Liu and Zhang \cite{LLZ}, we found
that Li's argument for the lower band extends quite directly
to every \(d\ge2\) and \(0<p<p_c\). We have therefore recorded
the argument separately in a
\href{https://github.com/ShiheLiu/ABM/blob/main/subcritical_anderson_bernoulli_large_localization.pdf}{note available on GitHub}
\cite{LiuSub}. For sufficiently large \(\lambda\), localization
holds in \([0,4d]\) outside shrinking neighborhoods of finitely
many Dirichlet eigenvalues. \emph{Can any of the exceptional neighborhoods support absolutely
continuous spectrum?}

We give an affirmative answer near the energy of the simplest
possible well, a single site. Every such well has the same Dirichlet eigenvalue \(2d\).
Two wells separated by one high site acquire a coupling of order
\(\lambda^{-1}\). At the density considered here a typical low
site has no low nearest neighbors, yet it has many such partners
at distance two. The spectral window in which we detect the effect
of these couplings contracts to \(2d\) as \(\lambda\to\infty\).
This dependence on \(\lambda\) distinguishes the subcritical
problem from the supercritical case \(p=1/2\) in high dimension
\cite{HD}, where even the infinite cluster of zero sites supports
absolutely continuous spectrum.

\subsection{Main results}

At infinite barrier height the low-energy operator is the
Dirichlet restriction
\[
 H_{\infty,\omega}=2d\,\Id-(A_{\adj})_{L_0 L_0}
                  \quad\text{on }\ell^2(L_0).
\]
We write \(P_{\ac}(H;B)=\ind_B(H)P_{\ac}(H)\), where \(P_{\ac}(H)\)
projects onto the absolutely continuous subspace of \(H\).
The length of a Borel set of real numbers is its Lebesgue measure.

\begin{theorem}[Absolutely continuous spectrum for the subcritical Anderson--Bernoulli model]
\label{overview:main}
There exists an absolute integer \(d_0\) such that for every integer
\(d\ge d_0\), the following assertions hold with
\[
 p=d^{-13/10},\qquad \sigma=\sqrt{(8d^2-6d)p},\qquad I=[11/20,3/5].
\]
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item We have \(0<p<p_c^{\mathrm{site}}(\Z^d)\). Almost surely,
\(H_{\infty,\omega}\) is an orthogonal direct sum of finite-dimensional
operators. In particular, for every \(x\in L_0\) and every \(s\in\R\),
\[
 \supp\big(e^{-\ii sH_{\infty,\omega}}\delta_x\big)
       \subseteq\mathcal C_\omega(x),
\]
where \(\mathcal C_\omega(x)\) denotes the finite connected component
of \(x\) in \(L_0\).
\item For every fixed finite real \(\lambda\ge\exp(d^{100})\), the
operator \(H_{\lambda,\omega}\) almost surely has nontrivial
absolutely continuous spectrum in the interval
\begin{equation}\label{overview:ac}
 E_\lambda(e)=2d-\frac{2d+\sigma e}{\lambda},\qquad
 \mathcal W_\lambda=E_\lambda(I).
\end{equation}
More precisely, there exists a deterministic Borel set
\(\mathcal W'_\lambda\subseteq\mathcal W_\lambda\) satisfying
\[
 \frac{|\mathcal W'_\lambda|}{|\mathcal W_\lambda|}
       \ge 1-\varepsilon_d>\frac12,\qquad
       \lim_{d\to\infty}\varepsilon_d=0,
\]
where \(\varepsilon_d\) is independent of \(\lambda\), such that
almost surely
\[
 P_{\ac}(H_{\lambda,\omega};B)\ne0
\]
simultaneously for every Borel set \(B\subseteq\mathcal W'_\lambda\)
of positive Lebesgue measure.
\end{enumerate}
\end{theorem}

\begin{remark}[Quantum tunneling]\label{overview:tunneling}
The contrast between parts \textup{(i)} and \textup{(ii)} of
Theorem~\ref{overview:main} has a natural interpretation in terms
of quantum tunneling. At infinite disorder, the potential barriers
are impenetrable, and a particle initially supported on a
zero-potential component remains confined to that finite component
for all time. Nevertheless, an absolutely continuous spectral component persists at arbitrarily large finite disorder.

The mechanism underlying this phenomenon is the tunneling between
distinct zero-potential components through intervening sites of
high potential. The effective hopping matrix elements associated
with a single intervening barrier are of order \(\lambda^{-1}\).
Although these matrix elements become arbitrarily small as the
disorder increases, the resonant energy window in part \textup{(ii)}
shrinks on the same scale.

The choice of the Bernoulli parameter is particularly relevant in
this respect. Indeed,
\[
 dp=d^{-3/10}\longrightarrow0,\qquad
 d^2p=d^{7/10}\longrightarrow\infty.
\]
Consequently, a typical zero-potential site is isolated in the
nearest-neighbor graph, while the number of zero-potential sites
accessible through two-step tunneling paths diverges in probability
as \(d\to\infty\). Theorem~\ref{overview:main} shows that these
weak tunneling interactions can sustain an absolutely continuous
spectral component even in the absence of an infinite zero-potential
cluster.
\end{remark}

\begin{corollary}[Escape from finite sets]\label{overview:escape}
On the event in Theorem~\ref{overview:main}\textup{(ii)}, for
each \(B\) as there, there is a site \(x\in L_0\) such that,
with \(H=H_{\lambda,\omega}\) and \(P=P_{\ac}(H;B)\),
\[
 \liminf_{|s|\to\infty}
     \sum_{y\notin F}|\langle\delta_y,\exp(-\ii sH)\delta_x\rangle|^2
       \ge \|P\delta_x\|^2>0
 \qquad\text{for every finite }F\subset\Z^d .
\]
Every unit vector \(\varphi\in\operatorname{ran}P\) leaves each
such \(F\) in the sense that its squared norm in \(F\) tends to zero.
Moreover, with \(\varphi_s=\exp(-\ii sH)\varphi\),
\[
 \liminf_{|s|\to\infty}\sum_{y\in L_0\setminus F}|\varphi_s(y)|^2
        \ge 1-\frac{\sup\mathcal W_\lambda}{\lambda}.
\]
\end{corollary}

\begin{proof}[Proof of Theorem~\ref{overview:main}\textup{(i)}]
For site density \(r\), an open self-avoiding path of length
\(n\ge1\) contains \(n+1\) distinct open vertices. An infinite
component at the origin would give such a path for every \(n\).
Consequently
\[
 \PP_r(0\longleftrightarrow\infty)
 \le 2d(2d-1)^{n-1}r^{n+1}
 =2dr^2\big((2d-1)r\big)^{n-1}.
\]
Taking \(n\to\infty\) first gives
\(p_c^{\mathrm{site}}\ge(2d-1)^{-1}\), whereas
\((2d-1)p<2d^{-3/10}<1\) for large \(d\). By countability,
almost surely every component \(C\) is finite. There are no
matrix elements between different components, whence
\[
 H_{\infty,\omega}=\bigoplus_C(2d\,\Id_C-(A_{\adj})_{CC}),
 \qquad
 \exp(-\ii sH_{\infty,\omega})=\bigoplus_C
             \exp\big(-\ii s(2d\,\Id_C-(A_{\adj})_{CC})\big).
\]
This also gives an orthonormal eigenbasis of compactly supported
vectors.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{overview:escape}]
Let \(Q_D\) denote multiplication by \(\ind_D\). For a unit vector
\(\psi\in\operatorname{ran}P\), positivity of the lattice Laplacian
gives
\[
 \lambda\|Q_Y\psi\|^2
 \le \langle\psi,H\psi\rangle
 =\int_B E\,\dd\langle\psi,\ind_{(-\infty,E]}(H)\psi\rangle
 \le\sup\mathcal W_\lambda<2d<\lambda .
\]
Thus \(\psi(x)\ne0\) for some \(x\in L_0\), and
\(|\psi(x)|=|\langle P\delta_x,\psi\rangle|\le\|P\delta_x\|\).
For \(\varphi\in\operatorname{ran}P\) the complex measure
\(D\mapsto\langle\delta_y,\ind_D(H)\varphi\rangle\) has total
variation at most \(\|\varphi\|\) by Cauchy--Schwarz on disjoint
spectral projections. It vanishes on Lebesgue null sets. Its
density \(h_y\) therefore belongs to \(L^1(\R)\), and
\[
 \|Q_F\exp(-\ii sH)\varphi\|^2
   =\sum_{y\in F}\left|\int_{\R}
              \exp(-\ii sE)h_y(E)\,\dd E\right|^2\longrightarrow0
\]
by the Riemann--Lebesgue lemma. If \(\|\varphi\|=1\),
then \(\varphi_s\) is a unit vector in the same spectral subspace
for all \(s\). Applying the energy bound to \(\varphi_s\) yields
\[
 \sum_{y\in L_0\setminus F}|\varphi_s(y)|^2
 \ge 1-\|Q_Y\varphi_s\|^2-\|Q_F\varphi_s\|^2
 \ge 1-\lambda^{-1}\sup\mathcal W_\lambda-o_{|s|\to\infty}(1).
\]
Finally, applying local decay to \(P\delta_x\) and using unitarity on \((\Id-P)\delta_x\) yields
\[
 \limsup_{|s|\to\infty}\|Q_F\exp(-\ii sH)\delta_x\|
 \le\|(\Id-P)\delta_x\|=(1-\|P\delta_x\|^2)^{1/2}.
\]
Taking the complementary squared norm proves the assertion.
\end{proof}

The quantifiers in Theorem~\ref{overview:main}\textup{(ii)} allow the probability-one
event to depend on \(d\) and \(\lambda\). The window has midpoint
\(2d-(2d+23\sigma/40)/\lambda\) and length \(\sigma/(20\lambda)\).
The relative measure concerns energies. It gives no lower bound
uniform in \(\lambda\) for the spectral weight of the window, and
it leaves open the presence of singular spectrum there.

In Corollary~\ref{overview:escape} one may take \(F\) to be any
finite union of low components containing \(\mathcal C_\omega(x)\).
At infinite disorder the mass outside \(F\) would vanish identically.
The corollary gives no rate of escape or estimate of conductivity.

\Needspace{8\baselineskip}
\begin{remark}[Barrier heights and resonant tunneling]\label{overview:imbrie}
Imbrie \cite[Theorem~1.2]{Imbrie} proved localization at all
energies for a different discrete distribution. In our units
the potential is \(\lambda v_x\), where the \(v_x\) are independent
and
\[
 \PP\left(v_x=\frac{j}{N-1}\right)=\frac1N,\qquad j=0,\ldots,N-1 .
\]
Dividing the operator by \(\lambda\) gives Imbrie's normalization
with hopping parameter \(\gamma=\lambda^{-1}\). For fixed \(d\),
his theorem requires \(N\) sufficiently large and then \(\gamma\)
sufficiently small depending on \(N\). The resulting eigenfunction
correlator bound is summable in the spatial separation, uniformly
in the volume, and rules out absolutely continuous spectrum.

To see the role of the barrier heights, fix two sites \(x,y\)
at distance two and condition on both being isolated zero sites.
Write \(z\sim x\) for nearest neighbors. At energies
\(E=2d+O(\lambda^{-1})\), the leading correction to the two
diagonal entries and their mutual hopping is
\[
 -\frac1\lambda
 \begin{pmatrix}D_x&T_{xy}\\ T_{xy}&D_y\end{pmatrix},
 \qquad
 D_x=\sum_{z\sim x}\frac1{v_z},\qquad
 T_{xy}=\sum_{\substack{z\sim x\\z\sim y}}\frac1{v_z}.
\]
Indeed, on \(Y_v=\{z:v_z>0\}\), a Neumann series gives
\[
 \big((2d-E)\Id+\lambda\diag(v_z)_{z\in Y_v}
                     -(A_{\adj})_{Y_vY_v}\big)^{-1}
 =\lambda^{-1}\diag(v_z^{-1})_{z\in Y_v}+O_{d,N}(\lambda^{-2}).
\]
Taking the Schur complement yields the stated correction. In the Bernoulli model every two-step path through
a high site has the same energy denominator. All isolated wells
undergo the same shift \(-2d/\lambda\) to leading order.

For Imbrie's law, choose \(z\sim x\) with \(z\not\sim y\).
Given all the other potentials and the isolation event, \(v_z\)
is uniform on the \(N-1\) positive levels. At most one of these
levels gives \(D_x=D_y\). Thus
\[
 \PP(D_x=D_y\mid x,y\text{ are isolated zero sites})
       \le \frac1{N-1}.
\]
To see how this difference affects tunneling, consider the
two-level system given by the displayed correction \(K\) alone.
Put \(\Omega^2=(D_x-D_y)^2+4T_{xy}^2\), with \(\Omega>0\).
Since \((K-\tfrac12\Tr(K)\Id)^2=(\Omega/2\lambda)^2\Id\),
\[
 |\langle\delta_y,e^{-\ii sK}\delta_x\rangle|^2
 =\frac{4T_{xy}^2}{\Omega^2}\sin^2\!\left(\frac{\Omega s}{2\lambda}\right).
\]
When \(D_x=D_y\), the maximum is one, however large \(\lambda\)
is. Increasing \(\lambda\) only delays the first maximum.
A mismatch between \(D_x\) and \(D_y\) lowers that maximum.
Thus equal barrier heights favor resonant tunneling by removing
a source of variation in the well energies on the scale of the
hopping.

This two-site calculation does not determine the spectral type
of the full operator. The density of wells also differs between
the two models. At fixed \(d\) the mean number of zero sites at distance
two in Imbrie's model is \(2d^2/N\), which tends to zero as
\(N\to\infty\). In Theorem~\ref{overview:main} this mean diverges
as \(d\to\infty\).
\end{remark}

\subsection{Related work}

\paragraph{The Anderson--Bernoulli model.}
Anderson \cite{Anderson} asked how randomness in the site energies
can suppress transport in a lattice. For independent, identically distributed site
energies with a bounded, compactly supported density, localization throughout the spectrum at
large disorder follows from the multiscale analysis of Fr\"ohlich
and Spencer \cite{FS} and Fr\"ohlich, Martinelli, Scoppola and
Spencer \cite{FMSS}. Aizenman and Molchanov \cite{AM} gave a
different proof using fractional moments of the Green function.
The obstruction posed by atoms is visible in a
single diagonal entry. If \(U\) is uniform on \([0,1]\), then
for \(0<s<1\),
\[
 \sup_{a\in\R}\E|U-a|^{-s}<\infty,\qquad
 \sup_{a\in\R}\E|V_\omega(0)-a|^{-s}=\infty .
\]
Increasing the separation of the two Bernoulli values leaves the
probability of an exact coincidence unchanged.

In one dimension Carmona, Klein and Martinelli \cite{CKM}
proved localization throughout the spectrum for Bernoulli
potentials. In higher dimensions much of the progress has
concerned the bottom of the spectrum. For the continuum model,
Bourgain and Kenig \cite{BK} used quantitative unique continuation
to control the variation of eigenvalues when the potential is
changed at sites left free in a multiscale analysis. On the
lattice, Ding and Smart \cite{DS} proved localization near the
bottom in dimension two, and Li and Zhang \cite{LZ} did so in
dimension three. Li, Liu and Zhang \cite[Theorem~1.1]{LLZ}
treated \(d\ge4\) by proving a probabilistic unique continuation
estimate in general dimension. These spectral edge results apply
at each fixed positive disorder strength.

\paragraph{The exceptional energies at large disorder.}
The question that led to the present work concerns energies deep
inside the lower band. In dimension two, with \(p=1/2\), Li
\cite[Theorem~1.1 and Remarks~1.2--1.3]{Li} proved localization
at large disorder away from neighborhoods of finitely many
Dirichlet eigenvalues and their reflections about
\((\lambda+8)/2\). The geometric input for the lower band is
that the zero sites do not percolate. For the upper band one
interchanges the two potential values.

In the lower band the extension in \cite[Theorem~1.1]{LiuSub}
requires only \(0<p<p_c\). More precisely, for each such \(p\)
and \(d\ge2\) there is an integer \(r=r(d,p)\) such that, with
\[
 \mathcal E_r=
 \bigcup_{\substack{0\in C\subset\Z^d,\ C\ {\rm connected}\\
               \operatorname{diam}_\infty C\le 4r}}
       \spec\big(2d\,\Id_C-(A_{\adj})_{CC}\big),
\]
one has almost sure spectral localization with exponentially
decaying eigenfunctions on
\[
 \{E\in[0,4d]:\dist(E,\mathcal E_r)\ge\lambda^{-1/4}\}
\]
for each sufficiently large finite \(\lambda\). The proof
combines Li's analysis of the finite components with an adaptation
of the estimates in \cite{LLZ} that is uniform at large disorder
and allows a prescribed set of sites to be frozen.

The singleton \(C=\{0\}\) gives \(2d\in\mathcal E_r\) for every
\(r\). Throughout the window \eqref{overview:ac},
\[
 0<2d-E_\lambda(e)=\frac{2d+\sigma e}{\lambda}
       <\lambda^{-1/4},\qquad
 \frac1{2d-E_\lambda(e)}
       =\frac{\lambda}{2d+\sigma e}>2\lambda^{1/4}.
\]
Thus the whole window lies inside the exceptional neighborhood
of \(2d\). The singleton resolvent compensates for the small factor
\(\lambda^{-1}\) gained on crossing a high site. Indeed, summing
the leading contributions of the \(2d\) paths from the singleton
to a neighbor and back gives the dimensionless factor
\[
 \frac{2d}{\lambda}\frac{1}{2d-E_\lambda(e)}
       =\frac{2d}{2d+\sigma e}\longrightarrow1
       \quad(d\to\infty)
\]
uniformly for \(e\in I\). Once \(\lambda\) exceeds both disorder
thresholds, the same operator exhibits localization away from
the exceptional energies in the lower band and a nonzero
absolutely continuous component near one of them.

\paragraph{Supercritical and subcritical percolation.}
Deleting the high sites leads to the quantum site percolation
problem, studied since the work of de Gennes, Lafore and Millot
\cite{dGLM}. See also Veseli\'c \cite{Veselic} for the spectral
theory of percolation Hamiltonians. The equal-probability model
studied by Liu, Shi and Zhang \cite{HD} is \emph{supercritical}
in high dimension. In this case \(p=1/2>p_c\) and a low site
has on average \(d\) low nearest neighbors. For some absolute
\(a_*>0\), all sufficiently large \(d\) and each fixed finite
\(\lambda\ge 2\sqrt{2d}\,a_*\), they establish a nonzero
absolutely continuous component in a window \(2d+\sqrt{2d}\,J\)
with \(J\) a fixed nondegenerate interval
\cite[Theorem~1.1 and Corollary~1.2]{HD}. Its width is independent
of \(\lambda\). The conclusion for quantum percolation in
\cite[Corollary~1.4]{HD} goes further. Even after all the high
sites have been removed, the adjacency operator on the unique
infinite cluster has nonzero absolutely continuous spectrum.

In the \emph{subcritical} regime of Theorem~\ref{overview:main},
deleting the high sites disconnects every well from every other
well. At finite height the coupling between wells is weak, and
the window has width \(\sigma/(20\lambda)\), which vanishes as
\(\lambda\to\infty\).
The factor \(\sigma\) measures the aggregate strength of
the two-step paths, as the calculation below shows.

\paragraph{Quantum tunneling.}
The explanation of \(\alpha\)-decay by Gamow \cite{Gamow} and
by Gurney and Condon \cite{GC} is a classical example of escape
through a potential barrier. For two identical wells the spectral
signature of tunneling is the splitting of a pair of nearly
degenerate levels. Simon \cite{Simon} determined the leading
exponential rate of this splitting in the semiclassical double-well
problem. For an infinite collection of wells one may ask whether
successive tunneling events can carry a wave packet arbitrarily
far from its starting point.

Jona-Lasinio, Martinelli and Scoppola \cite{JLMS84,JLMS85}
studied this question on \(\Z^d\) for a hierarchical potential
in which the particle must cross barriers of increasing width.
In their symmetric example the second moment of the position of
a low-energy wave packet is unbounded along a sequence of times,
although the low-energy spectrum has Lebesgue measure zero
\cite[Theorems~4.1--4.2]{JLMS85}. Thus even tunneling over
arbitrarily large distances can occur in the absence of
absolutely continuous spectrum. They also proved localization
under suitable independent random perturbations with a bounded
density \cite[Theorems~5.1--5.2]{JLMS85}. For Bernoulli
perturbations of hierarchical potentials, Liu, Shi and Zhang
\cite[Theorems~1.2--1.4]{LSZhier} proved spectral and dynamical
localization in the lower band under their hypotheses on the
geometry and height of the barriers.

Here the same random field determines both the wells and the
barriers. A particle can reach many distinct wells by crossing
just one high site at a time. As Remark~\ref{overview:imbrie}
illustrates, the common height of these barriers preserves the
resonance of isolated wells to leading order. The issue is whether
this local resonance survives the interaction with all the other
wells. Theorem~\ref{overview:main} gives a spectral answer, and
Corollary~\ref{overview:escape} describes its dynamical consequence.

We adapt the diagonal coordinates, successive resolvent comparisons,
local trace estimates and treatment of postponed observations from
an earlier version of \cite{HD}, including parts of the exposition.
We give the arguments in full. In the present setting the effective
hopping arises only after elimination of the high sites. This changes
the centering of the diagonal equations, the geometric estimates
needed to observe a vector on a sparse set and the comparison with
the resolvent at finite disorder.

\subsection{Main ideas and new ingredients of the proof}

\paragraph{A single barrier.}
Write \(A=A_{\adj}\), \(E=E_\lambda(e)\) and \(u=2d+\sigma e\).
On \(\ell^2(L_0)\oplus\ell^2(Y)\) we have
\[
 H_{\lambda,\omega}-E\Id=
 \begin{pmatrix}
 (u/\lambda)\Id-A_{L_0L_0}&-A_{L_0Y}\\
 -A_{YL_0}&\lambda D_\lambda
 \end{pmatrix},
 \qquad
 D_\lambda=\Id-\lambda^{-1}A_{YY}+\lambda^{-2}u\Id .
\]
Since \(\|A\|\le 2d\), we have
\(\|D_\lambda-\Id\|\le 2d/\lambda+u/\lambda^2<1/2\).
For prescribed low coordinates \(f\), the second row vanishes at
\(h=\lambda^{-1}D_\lambda^{-1}A_{YL_0}f\).
Substituting \(h\) in the first row gives the Schur complement
\(S_\lambda(E)\), with
\[
 \begin{aligned}
 \frac{\lambda}{\sigma} S_\lambda(E)
 &=\frac1{\sigma}\big(u\Id-\lambda A_{L_0L_0}
                  - A_{L_0Y}D_\lambda^{-1} A_{YL_0}\big),\\
 \|D_\lambda^{-1}-\Id\|
 &\le\frac{2d/\lambda+u/\lambda^2}{1-2d/\lambda-u/\lambda^2}
 \le \ct d/\lambda .
 \end{aligned}
\]
For distinct isolated low sites \(x,y\) at distance two, every
intermediate vertex belongs to \(Y\). With
\(m(x,y)=|\{z:\|x-z\|_1=\|z-y\|_1=1\}|\), it follows that
\[
 \left|S_\lambda(E)_{xy}+\frac{m(x,y)}{\lambda}\right|
 \le\frac{\|A_{YL_0}\delta_x\|\|A_{YL_0}\delta_y\|}{\lambda}
                      \|D_\lambda^{-1}-\Id\|
 \le\frac{\ct d^2}{\lambda^2}.
\]
Thus an intervening high site produces a nonzero matrix element
at every finite disorder in the stated range. The \(2d\) paths
returning to \(x\) shift its level by \(-2d/\lambda\) to leading order. If \(Q\)
restricts to the isolated sites, the two computations together give
\[
 Q\frac{\lambda}{\sigma}S_\lambda(E)Q^*
 =e\Id-\frac{Q(A^2-2d\,\Id)Q^*}{\sigma}
       +\mathcal R_\lambda,\qquad
 \|\mathcal R_\lambda\|\le\frac{\ct d^3}{\sigma\lambda}.
\]
Here \(Q\) is also used on the whole lattice by extension by zero
on \(Y\). This compression describes a mechanism. It would lose
resonant modes if used as a substitute for the full inverse.

\paragraph{The number of accessible sites.}
The endpoints \(\pm 2e_j\) of a two-step path from the origin
have multiplicity one. Each endpoint
\(\pm e_j\pm e_k\), \(j<k\), has multiplicity two. Consequently
\[
 \begin{aligned}
 |\{y:\|y\|_1=2\}|&=2d+4\binom d2=2d^2,\\
 p\sum_{y\ne0}(A^2)_{0y}^2
      &=p\left(2d+4\binom d2\,2^2\right)=(8d^2-6d)p=\sigma^2 .
 \end{aligned}
\]
To make the probability statement in Remark~\ref{overview:tunneling}
precise, condition on \(0\in L_0\). Let \(\mathcal A_0\) be the
event that the origin is an isolated zero-potential site. Then
\[
 \PP(\mathcal A_0\mid 0\in L_0)=(1-p)^{2d}
       \ge 1-2dp=1-2d^{-3/10}\longrightarrow1.
\]
On \(\mathcal A_0\), every path of length two from the origin
to a site at distance two crosses a high site. The conditioning
fixes only the origin and its nearest neighbors. Thus, under
\(\PP(\,\cdot\mid\mathcal A_0)\), the number \(N_2\) of low sites
at distance two has the binomial law \(\operatorname{Bin}(2d^2,p)\).
Writing \(\mu_d=2d^2p=2d^{7/10}\), we have, for every \(\eta>0\),
\[
 \PP\big(|N_2-\mu_d|>\eta\mu_d\mid\mathcal A_0\big)
 \le\frac{\Var(N_2\mid\mathcal A_0)}{\eta^2\mu_d^2}
 =\frac{1-p}{\eta^2\mu_d}\longrightarrow0 .
\]
In fact, let \(R_2\) count the nonisolated sites among these
\(N_2\) endpoints. Each neighbor of an endpoint is either known
to be high or still has probability \(p\) of being low, even
given that the endpoint is low. A union bound and Markov's
inequality give
\[
 \E[R_2\mid\mathcal A_0]\le 2d^2p\,(2dp),\qquad
 \PP(R_2>\eta\mu_d\mid\mathcal A_0)\le 2dp/\eta\longrightarrow0 .
\]
It follows that \((N_2-R_2)/\mu_d\) tends to one in probability
also under \(\PP(\,\cdot\mid 0\in L_0)\), since the probability of
\(\mathcal A_0^c\) under this law tends to zero. On \(\mathcal A_0\)
these isolated endpoints belong to distinct components coupled
to the origin by tunneling. The resolvent estimates must also
account for the other components and the correlations among paths.

\paragraph{Centering the resonance.}
The fraction of low sites lost on imposing isolation is
\(1-(1-p)^{2d}=2dp+O((dp)^2)\). In the normalization above,
\[
 dp=d^{-3/10},\qquad
 \sigma^{-1}=\frac{d^{-7/20}}{\sqrt{8-6/d}},\qquad
 (dp)^2=d^{-3/5}.
\]
The first correction exceeds the scale of an individual matrix
element. Indeed, if \(g(\alpha)\) is the upper half-plane root of
\(\alpha g^2-eg+1=0\) for \(\alpha\) near one, then
\[
 g'(\alpha)=-\frac{g(\alpha)^2}{2\alpha g(\alpha)-e},
 \qquad 2\alpha g(\alpha)-e=\ii\sqrt{4\alpha-e^2}.
\]
Hence \(|g(1-2dp)-g(1)|\asymp dp\) uniformly in \(e\in I\).
Section~\ref{sec:dilute-seed} identifies the corresponding
coefficient for the slightly denser field used in the proof.
It treats the inverse on a component before expanding the
transitions between components. For instance a three-site path
has a zero mode with opposite values at its two leaves, even
though its middle site belongs to a nontrivial cluster.

\paragraph{Two limiting operations.}
At fixed \(d\), the low block of \((H_{\lambda,\omega}-z\Id)^{-1}\)
converges in norm to \((H_{\infty,\omega}-z\Id)^{-1}\) for fixed
\(z\notin\R\). Indeed, if \(D_Y\) is the high block of
\(H_{\lambda,\omega}-z\Id\), then for \(\lambda>|z|\),
\[
 \|D_Y^{-1}\|\le(\lambda-|z|)^{-1},\qquad
 \|A_{L_0Y}D_Y^{-1}A_{YL_0}\|\le\frac{4d^2}{\lambda-|z|}.
\]
Both the compressed resolvent and the Dirichlet resolvent have
norm at most \(1/|\Im z|\). Their difference is bounded by the
last expression divided by \(|\Im z|^2\), by the inverse
difference identity. This estimate degenerates at the real axis.
For the spectral assertion we keep \(\lambda\) fixed, take the
period to infinity at each positive imaginary part, and only then
let the imaginary part tend to zero. In particular, at the last
scales of the proof even a small fixed error of order
\(\lambda^{-1}\) would be too large.

\paragraph{From the finite inverse to the spectral measure.}
\label{overview:guide}
We describe the finite-volume estimate which connects the
two-step calculation to the spectral assertion.
Let \(H_{\lambda,\omega,N}\) be the periodic operator, let
\[
 \mathcal H=\frac{\lambda}{\sigma}(H_{\lambda,\omega,N}-E\Id),
 \qquad
 T_n=d^{-10^{14}}(3/4)^n,\qquad t=T_m ,
\]
and use the true sign \(X_i=2V_\omega(i)-1\). In particular a negative
sign denotes potential zero. For all sufficiently large \(m\), all
\(e\) in a common deterministic set \(I'\subset I\) of relative
measure tending to one as the dimension increases and arbitrarily large compatible \(N\), the
construction gives a matrix
\[
          B_{\rm end}=\mathcal H+P_*^*D_*P_*+M_{\rm end}.
\]
Here \(P_*\) restricts to a set \(J_*\) of sites, \(D_*\) is diagonal,
and the expected rank of \(M_{\rm end}\) divided by \(N^d\) is at
most \(2t^{d^{12}}\). The diagonal change has norm at most \(C t\)
and contributes damping at least \(ct\) on \(J_*\). The remaining
damping is nonnegative. There are at least \(pN^d/2\) sites in
expectation in \(J_*\) with
\(\Im (B_{\rm end}^{-1})_{ii}\ge c\). The constants \(C,c>0\)
here may depend on \(d,\lambda\). The proof of these statements is
completed in Section~\ref{assembly:terminal}. In particular the
small error is measured in rank per unit volume \emph{before}
division by \(t\).

\paragraph{Randomness at an individual site.}
There is a useful redundancy in generating the Bernoulli field.
First draw a set \(S\) of candidates at a slightly higher density
than \(p\). A candidate becomes high only if it carries a mark,
a random label in \(\{0,\ldots,m-1\}\). The weights in
\eqref{marks:weights} give the exact terminal law \eqref{marks:true}.
A singleton of \(S\), or one leaf of an eligible three-site component,
is called an anchor. These form the set \(\mathcal J\) of
\eqref{marks:anchors}. At a three-site component \(u,z,v\), the
coordinate for the anchor \(u\) multiplies \(\delta_u-\delta_v\),
which the adjacency of the component kills. Scaling the known high
non-anchors and making this change of basis gives
\eqref{peel:coordinates}. All anchor columns of the real matrix,
with their binary diagonal increments removed, are now bounded
independently of the barrier.

At each stage the sites are partitioned into the active set
\(J\subseteq\mathcal J\), the permanent set \(U\), and the pending
set \(\Lambda\setminus(J\cup U)\). On \(U\) the true signs have been
read and installed, with a small terminal damping on installed
anchors. A pending site has left the active equations but its
physical value still needs to be installed. Some such sites are
already fully read. The remaining ones keep their places in the
observation schedule. The active set can only decrease and the
permanent set can only grow.

\paragraph{Two kernels of the inverse.}
Let \(G\) be the inverse in the new basis. At an active site
\(i\), a real report \(\mu_i\) has variance parameter
\(t_i=1-\mu_i^2\). A complex number \(\kappa_i\) in the lower
half-plane and \(\mu_i\) determine a diagonal increment \(y_i\) by
\eqref{algebra:coords}. The equation to be maintained is
\[
                  G_{ii}=1/(\kappa_i+y_i).
\]
This is called coherence. For \(b=\lambda^2/(2\sigma\sqrt{1-t})\)
and \(A_i=\kappa_i(\kappa_i+2b)/(\kappa_i+b(1-\mu_i))^2\), put
\(W_{ij}=b\sqrt{A_i}\,G_{ij}\sqrt{A_j}\) off the active diagonal
and \(W_{ii}=0\). The two matrices
\[
   \mathcal P_{ij}=\sqrt{t_i t_j}\, W_{ij}^2,\qquad
   P_{ij}=\sqrt{t_i t_j}\,|W_{ij}|^2
\]
are contractions at coherence. The derivative of the cavity map
is similar to \(\mathcal P\). A gap in \(\Re(\Id-\mathcal P)\)
allows correction of the equations after each observation.
The matrix \(P\) controls the accumulation of squared errors.
For this matrix we need dispersion, expressed by the Nash inequality
\eqref{assembly:nash}. Its proof uses a directed count of two-step
edges, compared to currents of the actual inverse. The weighted
left inverse in Proposition~\ref{lift:inverse} keeps the cost of
finite-\(\lambda\) errors under control at every time.

\paragraph{Passing from independent data to conditional data.}
At first one can use products of centered site functions and count
their supports. Sections~\ref{sec:dilute-seed} and~\ref{sec:mixseed}
give a quadratic equation for the leading diagonal at a singleton,
with a correction for the loss of singleton neighbors. At the
selected leaf the leading diagonal is half as large. These are the
two values \(g_*/r_i\) of \eqref{sds:corrected} and
\eqref{sds:diag}. The estimates for realized signs include
the cost of high anchors. In Section~\ref{sec:mixboot} the equation
is approximately solved on this product space. The solution is
used as a random variable inside a conditional expectation.

The procedure itself first reveals conflicts and then makes
additional observations using the conditional law. Each negative
pair test inserts an exclusion in that law. The tests depend on
the present information and the probabilities of future events
under this law. They require no uniform assertion over all
assignments of the hidden signs. The three heights in
Section~\ref{sec:bridge} serve different purposes. The smallest
gives accuracy on sparse submatrices, and the other two give
the gap for the complex square. Theorem~\ref{bridge:final} is
the starting point for iteration.

\paragraph{Keeping the estimates as the variance decreases.}
The induction in Section~\ref{sec:assembly} checks both geometry and
matrix estimates. Section~\ref{sec:admit} uses the real operator
to test the support on which values are installed. This is the
step that restricts \(e\) to \(I'\). The numerical estimates compare
one batch of observations in Sections~\ref{sec:update}
and~\ref{sec:ordinary}, then compare several layers in
Sections~\ref{sec:history}--\ref{sec:stop}. A local failure removes
equations, preserving the current inverse. The probabilities are
estimated jointly for separated locations at a given index.

At times \(s_j\) of \eqref{pending:times}, up to half the horizon,
a separate operation called a protection attempts to install small
components of the pending set. It includes the restoration of strong
edges inside passive components. Theorems~\ref{ridge:theorem}
and~\ref{join:theorem} control the individual trials and their
simultaneous installation. The counting argument of
Theorem~\ref{pending:root} uses only the estimates at common indices.
It is important here that a delayed revelation does not generate
an unlimited sequence of further unobserved marks. The final counts
are \eqref{assembly:pending} and \eqref{assembly:survive}.

\paragraph{Notation for the successive fields.}
The potential law uses \(p\), the diagonal coordinates
\eqref{algebra:coords} use \(p_i\), and \eqref{algebra:kernels}
uses the full degree \(M_i\). In the initial sampling, \(p_*\)
is the candidate density, \(\mathfrak t_i\) a mark
and \(\tau\) its probability of being nonempty. Later \(p_\circ\)
bounds a slot probability and \(\tau\) denotes the target variance
in \eqref{windows:clock}. The successive cavity fields are the
reference \(\kappa_i^{\rm s}=c_i=r_i/g_*\), the approximation
\(\Theta\) of \eqref{mix:iterate}, its posterior mean \(\kappa^*\)
of \eqref{screen:average}, and the corrected \(\kappa^0\)
of Section~\ref{screen:physical}. The symbols \(G^0,W^0,\kappa^0\)
in comparisons to the initial state refer to this correction.
Superscripts on trial matrices may instead refer to entry into
a trial, as specified locally.

\subsection{Outline of this paper}

Section~\ref{sec:terminal} gives the spectral criterion.
Sections~\ref{sec:algebra}--\ref{sec:mixboot} develop the diagonal
coordinates and the initial estimates on a product space.
Sections~\ref{sec:dark}--\ref{sec:early} pass to the conditional
law and construct the initial inverse.
Sections~\ref{sec:admit}--\ref{sec:cut} establish spatial estimates
and a Nash inequality. Sections~\ref{sec:update}--\ref{sec:stop}
control successive observations. Sections~\ref{sec:ridge}
and~\ref{sec:pending} treat postponed sites.
Section~\ref{sec:assembly} closes the induction and proves
Theorem~\ref{overview:main}\textup{(ii)}.

\subsection{Some notation in the paper}

The finite torus is \(\Lambda=(\Z/N\Z)^d\), with \(N\)
even and volume \(V_{\vol}=N^d\). Write \(d_1,d_\infty\)
for the two periodic distances, and \(B_r,Q_r\) for their
respective closed balls. Applied to a set a ball denotes the
union about its points. We use \(d_1\) for \(\dist\) between
lattice sites unless a local convention specifies a different
metric. We use \(S_r(x)\) for the \(d_1\)
sphere. Norms on vectors and matrices are Euclidean and induced
Euclidean unless a different norm is indicated. The entrywise
absolute value, maximum entry in modulus, Hilbert--Schmidt norm
and transpose are denoted by \(|M|,\|M\|_{\max},\|M\|_{\HS}\)
and \(M^{\trp}\). Write \(M^*\) for the adjoint,
\(\Re M=(M+M^*)/2\), \(\Im M=(M-M^*)/(2\ii)\) on square
matrices, and \(\preceq\) for the order of Hermitian forms.
For complex symmetric matrices these real and imaginary
parts are entrywise. Vectors in diagonal multiplications
are identified with diagonal matrices. The symbol \(\off\)
sets the diagonal to zero. We write \(\ct\) for positive
constants which can change between occurrences. The inequalities
\(\lesssim,\gtrsim,\asymp\) allow such constants. Constants in
estimates preceding the terminal comparison are independent
of \(N,m,\lambda,e\) and of sufficiently large \(d\), unless
a dependence is specified. Fixed radii, compact sets and
the requested accuracy of probability bounds may enter the
constants. The dimension is chosen after these fixed parameters.
Letters with subscripts and temporary notation within proofs
are local to the corresponding definitions.
The trace norm \(\|M\|_1=\Tr((M^*M)^{1/2})\) will be used
in Section~\ref{sec:terminal}. We indicate norms on
\(\ell^1\) explicitly when there is a risk of confusion.
A coordinate restriction maps the full space to the indicated
coordinates, and its adjoint extends by zero. A coordinate
projection acts in the full space. For estimates with a fixed
initial scale we take \(d\) large after choosing all fixed
exponents. For the spectral limit \(d,\lambda\) stay fixed and
\(m\) increases. A quantity that is \(o_d(1)\) need not tend to
zero with \(m\).

\section*{Statement on the AI assistance}

The results reported here grew primarily out of sustained, intensive
discussions between the author and a large language model (LLM).
The author studied the arguments that emerged in these discussions,
repeatedly adjusted the direction of the research and guided the
LLM's search for a proof.

\begin{enumerate}
\item
The author's motivation came from Li's work on large-disorder
localization in two dimensions \cite{Li}. Write \(p\) for the
probability that a site has zero potential and
\(p_c(d)=p_c^{\mathrm{site}}(\Z^d)\) for the critical probability
for nearest-neighbor site percolation. The two regimes are defined by
\[
 p<p_c(d)\quad\text{(\emph{subcritical})},\qquad
 p>p_c(d)\quad\text{(\emph{supercritical})}.
\]
Almost surely, every zero-potential cluster is finite in the
subcritical regime, whereas an infinite zero-potential cluster
exists in the supercritical regime.

Since \(1/2<p_c(2)\), the symmetric planar model studied by Li
is subcritical. Li proved localization at large disorder outside
small neighborhoods of finitely many exceptional energies.
Could this result be extended to arbitrary dimension below the
percolation threshold? The author was convinced that the lower-band
extension would follow quite directly by combining Li's argument
with the methods of Li, Liu and Zhang \cite{LLZ}. The author
asked the LLM to study both papers and guided it in deriving the
extension. By the author's estimate, the LLM produced the argument
in no more than fifteen minutes. The author posted the resulting
note \cite{LiuSub} on GitHub.
\par\smallskip
{\centering\scriptsize
\url{https://github.com/ShiheLiu/ABM/blob/main/subcritical_anderson_bernoulli_large_localization.pdf}\par}
\smallskip

\item
Could the exceptional neighborhoods be removed? Would localization
persist there, or would extended states appear? In the author's
earlier joint work with Shi and Zhang
\cite[Theorem~1.1 and Corollary~1.4]{HD}, the same choice \(p=1/2\)
lies in the \emph{supercritical} regime since \(1/2>p_c(d)\) for
large \(d\). An absolutely continuous component persists at
arbitrarily large finite disorder, and the infinite cluster itself
supports absolutely continuous spectrum. This unexpected result
led the author to suspect that the atomic nature of the Bernoulli
law might favor delocalization even when \(p<p_c(d)\). The author
therefore began to investigate the exceptional energies in the
\emph{subcritical} regime, especially the common Dirichlet
eigenvalue \(2d\) of isolated zero sites.

\item
Guided by this conjecture, the author explored several approaches
with the LLM, revised the strategy as difficulties arose and supplied
further papers for the model to study. The proof presented here emerged from
these exchanges. The author identified
the connection with quantum tunneling. Further discussions with
the LLM reinforced this interpretation. At the density
\(p=d^{-13/10}<p_c(d)\) of Theorem~\ref{overview:main}, all wells
are finite, yet a particle can tunnel between them at arbitrarily
large finite disorder, as explained in Remark~\ref{overview:tunneling}.
\end{enumerate}

Through further discussions with the LLM, the author has gained a
partial understanding of the main ideas of the proof. The LLM has
reviewed the proof in several rounds.

In view of the importance of the problem, the author is making
this version public after preliminary revisions to the manuscript
generated by the LLM. The author intends to study the proof in
greater depth and to prepare a more accessible exposition.

\section{A spectral criterion with damping on a subset}
\label{sec:terminal}

We use a real variable \(e\) with the sign convention \(L+e\Id\).
Here the terminal parameter \(t\) goes to zero at fixed dimension
and fixed finite disorder. All the constants of this section may
depend on both. The choices of observed sites, auxiliary random
variables, and the other matrices in the comparison are allowed
to depend on \(e\).

\begin{lemma}[Concentration of a compressed inverse]
\label{terminal:projection}
Let \(L\) be a real symmetric matrix on a finite set \(\Lambda\),
\(P\) the restriction to a subset \(J\) and \(D\) a diagonal matrix
on \(J\) satisfying
\[
  \|D\|\le C t,\qquad -\Im D\succeq c t\Id,\qquad t>0,
  \qquad C\ge c>0 .
\]
Let \(B=L+e\Id+P^*DP+M\) be invertible with
\(-\Im B\succeq P^*(-\Im D)P\) and \(\rank M\le k\).
For \(b_0>0\) put
\(J_b=\{x\in J:\Im (B^{-1})_{xx}\ge b_0\}\).
Provided \(L+e\Id\) is invertible, for every \(0<\epsilon<1\)
\begin{equation}\label{terminal:fraction}
 \begin{split}
   |J_b|&\le C_1\frac{k+r_\epsilon(e)}{t}
          +C_2(1+\epsilon^{-2})\sum_{x\in\Lambda}
                  \min\{1,\Im(L+e\Id-\ii t\Id)^{-1}_{xx}\},\\
   r_\epsilon(e)&=\Tr\ind_{(-\epsilon t,\epsilon t)}
                                  (L+e\Id).
 \end{split}
\end{equation}
The constants \(C_1,C_2\) depend only on \(c,C,b_0\).
In particular
\(\int_{\R}r_\epsilon(e)\,\dd e=2\epsilon t|\Lambda|\).
\end{lemma}

\begin{proof}
Write \(A=L+e\Id\), \(B_0=A+P^*DP\) and \(H_D=-\Im D\).
If \(B_0u=0\), then
\[
 0=-\Im\langle u,B_0u\rangle
 =\langle Pu,H_DPu\rangle\ge ct\|Pu\|^2 .
\]
Thus \(Pu=0\), and \(Au=B_0u=0\) gives \(u=0\).
In the space of the damped sites define
\[
 R=PB_0^{-1}P^*,\qquad \widehat R=PB^{-1}P^*,\qquad
 Q=PA^{-1}P^* .
\]
For any invertible \(K\), multiplication on the two sides gives
\[
 \Im K^{-1}=(K^{-1})^*\frac{K^*-K}{2\ii}K^{-1}.
\]
Using \(-\Im B_0=P^*H_DP\) and \(-\Im B\succeq P^*H_DP\) before
compression yields
\[
 \Im R=R^*H_D R,\qquad
 \Im\widehat R\succeq\widehat R^*H_D\widehat R .
\]
In particular, for \(X=R,\widehat R\),
\[
 ct\|Xu\|^2\le \Im\langle u,Xu\rangle
                 \le\|u\|\|Xu\|,\qquad
 \|X\|\le(ct)^{-1}.
\]
The estimate is needed only on the compressed space.

\paragraph{Discarding the perturbation of small rank.}
The matrix \(Z=\widehat R-R=-PB^{-1}MB_0^{-1}P^*\) has rank at
most \(k\). Choose a diagonal unitary \(U\) so that
\((UZ)_{xx}=|Z_{xx}|\). By the singular value decomposition,
\[
 \sum_{x\in J}|Z_{xx}|=|\Tr(UZ)|
 \le\sum_{j=1}^{\rank Z}s_j(Z)
 \le k(\|\widehat R\|+\|R\|)\le\frac{2k}{ct}.
\]
Here \(s_j\) are the singular values in decreasing order.
At most \(4k/(ct b_0)\) indices have \(|Z_{xx}|>b_0/2\). At every
remaining \(x\in J_b\) we have
\begin{equation}\label{terminal:live}
 b_0/2\le\Im R_{xx}
 =\langle R\delta_x,H_D R\delta_x\rangle
 \le Ct\|R\delta_x\|^2.
\end{equation}

\paragraph{The exceptional spectral subspace.}
The identity \(B_0^{-1}=A^{-1}-B_0^{-1}P^*DP A^{-1}\) implies
\[
 R=(\Id-RD)Q,\qquad \|\Id-RD\|\le1+C/c.
\]
Let \(\Pi=\ind_{(-\epsilon t,\epsilon t)}(A)\), and let \(F\) be
the orthogonal projection onto the range of
\((\Id-RD)P A^{-1}\Pi\). Since \(\rank F\le\Tr\Pi=r_\epsilon(e)\),
\[
 \sum_{x\in J}\|FR\delta_x\|^2=\|FR\|_{\HS}^2
 \le\rank(FR)\|FR\|^2\le\frac{r_\epsilon(e)}{c^2t^2}.
\]
Moreover \((\Id-F)R=(\Id-F)(\Id-RD)PA^{-1}(\Id-\Pi)P^*\).
Writing \(\nu_x\) for the spectral measure of \(A\) at the
full-space vector \(P^*\delta_x\), we obtain
\[
 \begin{aligned}
 \frac{\|(\Id-F)R\delta_x\|^2}{(1+C/c)^2}
 &\le\int_{|s|\ge\epsilon t}\frac{\dd\nu_x(s)}{s^2}
 \le (1+\epsilon^{-2})\int_{\R}\frac{\dd\nu_x(s)}{s^2+t^2}\\
 &=\frac{1+\epsilon^{-2}}{t}
                   \Im(A-\ii t\Id)^{-1}_{xx}.
 \end{aligned}
\]
By orthogonality and \eqref{terminal:live}, at least one of the
two squared norms is at least \(b_0/(4Ct)\). For the first
alternative the number of sites is at most
\(4C r_\epsilon(e)/(c^2 b_0t)\). For the second, writing
\(w_x=\Im(A-\ii t\Id)^{-1}_{xx}\), we have
\[
 \ind_{\{\|(\Id-F)R\delta_x\|^2\ge b_0/(4Ct)\}}
 \le \min\{1,4C(1+C/c)^2(1+\epsilon^{-2})w_x/b_0\}.
\]
Summing gives \eqref{terminal:fraction} with
\(C_1=4/(cb_0)+4C/(c^2b_0)\) and \(C_2=1+4C(1+C/c)^2/b_0\).
Finally, if \(\lambda_j(L)\) count eigenvalues with multiplicity,
\[
 \int_\R r_\epsilon(e)\,\dd e
 =\sum_j\int_\R\ind_{\{|e+\lambda_j(L)|<\epsilon t\}}\,\dd e
 =2\epsilon t|\Lambda|.\qedhere
\]
\end{proof}

\begin{proposition}[Infinite-volume criterion]\label{terminal:criterion}
Let \(L\) be a bounded real symmetric random operator of fixed
finite range on \(\Z^d\) given by a translation-invariant
deterministic hopping and independent identically distributed
diagonal entries with a finitely supported single-site law.
Write \(L_N\) for the periodic matrix
of the same law on the torus of side \(N\). Let \(I'\) be a fixed
bounded Borel set of positive Lebesgue measure. For a sequence
\(t_m\downarrow0\) suppose that for some \(m_0\), for every
\(m\ge m_0\), almost every \(e\in I'\) and arbitrarily large
allowed periods \(N\) there
are random data as in Lemma~\ref{terminal:projection} with
\(L_N\) in place of \(L\), \(t=t_m\), and common \(C,c,b_0\).
The law of \(L_N\) must be the stated periodic law at each \(e\).
Suppose that with some \(\gamma>0\)
\begin{equation}\label{terminal:pending}
  \frac{\E|J_b|}{|\Lambda|}\ge\gamma,\qquad
  \frac{\E k}{t_m|\Lambda|}\le\delta_m\longrightarrow0
\end{equation}
uniformly in the indicated parameters. Then almost surely,
for every Borel \(D_0\subset -I'\) of positive Lebesgue measure,
the absolutely continuous spectral projection of \(L\) on
\(D_0\) is nonzero.
\end{proposition}

\begin{proof}
Let \(\mu_x(D)=\langle\delta_x,\ind_D(L)\delta_x\rangle\),
\(\mathcal N=\E\mu_0\) and
\(\mathcal N_N(D)=|\Lambda|^{-1}\E\Tr\ind_D(L_N)\).
Their supports lie in one deterministic compact interval
\([-K,K]\). Finiteness of the single-site support implies that
\(\bigcup_{N,\omega}(-\spec L_N(\omega))\) is countable.
Outside this set we may use Lemma~\ref{terminal:projection}
for every realization.

\paragraph{The limit at a fixed height.}
For fixed \(e\in\R,\ t>0\), define \(h(s)=t/((s+e)^2+t^2)\)
and \(\varphi(a)=\min(1,\max(0,a))\).
If \(P_l\) is a real polynomial of degree \(l\) and the hopping
range is \(R\), then for \(N>2lR+2R\) every path in
\(P_l(L_N)_{00}\) has the same lift near the origin as on
\(\Z^d\). The diagonal entries of the polynomial thus have the
same law in the two systems. Translation invariance of the
periodic product law and the Lipschitz bound on \(\varphi\) give
\[
 \left|\frac1{|\Lambda|}\E\sum_{x\in\Lambda}
       \varphi(h(L_N)_{xx})-\E\varphi(h(L)_{00})\right|
 \le 2\|h-P_l\|_{L^\infty([-K,K])}.
\]
Uniform polynomial approximation shows that the first term
converges to
\[
 u_t(e)=\E\min\{1,\Im(L+e\Id-\ii t\Id)^{-1}_{00}\}.
\]
The same polynomial argument with any continuous test function
and without \(\varphi\) gives
\(\mathcal N_N\Rightarrow\mathcal N\). In particular, with
\(K_m(e,\epsilon)=[-e-\epsilon t_m,-e+\epsilon t_m]\),
\[
 \limsup_{N\to\infty}\frac{\E r_\epsilon(e)}{|\Lambda|}
 \le\limsup_{N\to\infty}\mathcal N_N(K_m(e,\epsilon))
 \le\mathcal N(K_m(e,\epsilon)).
\]
Fix \(m\) and take a permitted sequence of periods at this energy.
Taking expectations in \eqref{terminal:fraction}, dividing by
\(|\Lambda|\), and using \eqref{terminal:pending} now gives
\begin{equation}\label{terminal:pointwise}
 \gamma\le C_1\delta_m+
   \frac{C_1}{t_m}\mathcal N(K_m(e,\epsilon))
       + C_2(1+\epsilon^{-2})u_{t_m}(e).
\end{equation}
The right side involves only the marginal law. In particular
the choice of the auxiliary data at distinct energies requires
no joint measurability. We may intersect the sets on which
\eqref{terminal:pointwise} holds over all \(m\ge m_0\) and all
rational \(0<\epsilon<1\).

\paragraph{Boundary values.}
For a finite positive measure \(\mu\) write
\(m_x(r)=\mu([x-r,x+r])\). The identities
\[
 \frac{t}{a^2+t^2}=\int_{|a|}^\infty\frac{2tr}{(r^2+t^2)^2}\,\dd r,
 \qquad
 \int_0^\infty\frac{4v^2}{(1+v^2)^2}\,\dd v
 =4\int_0^{\pi/2}\sin^2 w\,\dd w=\pi
\]
give, by Tonelli's theorem and \(r=tv\),
\[
 \int_\R\frac{t\,\dd\mu(y)}{(y-x)^2+t^2}
 =\int_0^\infty\frac{2tr\,m_x(r)}{(r^2+t^2)^2}\,\dd r
 =\int_0^\infty\frac{4v^2}{(1+v^2)^2}
                         \frac{m_x(tv)}{2tv}\,\dd v.
\]
At any point where the symmetric derivative \(f(x)\) is finite,
the last ratio is bounded for small radii by convergence and
for larger radii by finiteness of \(\mu\). Dominated convergence
gives \(\pi f(x)\) as \(t\downarrow0\).
The differentiation theorem for measures identifies \(f\) with
\(\dd\mu^{\ac}/\dd x\) almost everywhere.

For each \(x\in\Z^d\) define
\[
 f_x(\omega,e)=\frac1\pi\liminf_{m\to\infty}
                    \Im(L+e\Id-\ii t_m\Id)^{-1}_{xx}.
\]
These functions are jointly measurable, since the resolvent
entries are measurable at fixed energy by polynomial approximation
and continuous in energy at each positive height. They are
translation covariant. For every realization, simultaneously
for all \(x\), the liminf is a limit at almost every \(e\), with
\(f_x\) the density of \(\mu_x^{\ac}\) at \(-e\).
In particular Fubini's theorem and bounded convergence give
\[
 u_{t_m}(e)\longrightarrow
        \E\min\{1,\pi f_0(\omega,e)\}
 \qquad\text{for almost every }e.
\]
The truncation occurs before taking the expectation.

\paragraph{Positive mass and the common event.}
First, Tonelli's theorem gives the integrated estimate
\[
 \frac1{t_m}\int_{I'}\mathcal N(K_m(e,\epsilon))\,\dd e
 =\frac1{t_m}\int_\R |I'\cap[-s-\epsilon t_m,-s+\epsilon t_m]|
                             \,\dd\mathcal N(s)\le2\epsilon .
\]
Take rational \(\epsilon>0\) with \(2C_1\epsilon<\gamma |I'|/4\).
Integrating \eqref{terminal:pointwise} and letting \(m\to\infty\)
shows that
\[
 0<\frac{3\gamma|I'|}{4C_2(1+\epsilon^{-2})}
 \le\E\int_{I'}\min\{1,\pi f_0(\omega,e)\}\,\dd e
 \le \pi\,\E\mu_0^{\ac}(-I').
\]
To obtain the assertion for all Borel subsets we return to
\eqref{terminal:pointwise}. For almost every \(e\in I'\) the
symmetric derivative \(n(-e)\) of \(\mathcal N\) is finite.
At each such energy outside the preceding null sets,
\[
 \frac{\mathcal N(K_m(e,\epsilon))}{t_m}
 \longrightarrow 2\epsilon n(-e),\qquad
 \gamma\le 2C_1\epsilon n(-e)
     +C_2(1+\epsilon^{-2})\E\min\{1,\pi f_0(\omega,e)\}.
\]
Choose a rational \(\epsilon\) small enough at this \(e\) that
\(2C_1\epsilon n(-e)<\gamma/2\). Hence
\(\PP(f_0(\omega,e)>0)>0\).
The invariant event \(A_e=\{\exists x:f_x(\omega,e)>0\}\)
has probability one by ergodicity of the product law. Indeed,
approximating an invariant event in probability by cylinder
events and translating the latter to disjoint supports gives
\(\PP(A_e)=\PP(A_e)^2\). A second application of Tonelli yields
\[
 \E\big|\{e\in I':\omega\notin A_e\}\big|
     =\int_{I'}\PP(A_e^c)\,\dd e=0 .
\]
Fix \(\omega\) outside this one exceptional event. For every
positive-measure Borel \(D_0\subset -I'\), countability of the
lattice gives an \(x\) such that \(f_x(\omega,\cdot)>0\) on a
positive-measure subset of \(-D_0\). Thus
\[
 \|P_{\ac}(L;D_0)\delta_x\|^2
 =\mu_x^{\ac}(D_0)=\int_{-D_0}f_x(\omega,e)\,\dd e>0 .
\]
This choice of \(x\) may depend on \(D_0\), while the event on
which it can be made is independent of \(D_0\).
\end{proof}

\section{Coherence and changes of coordinates}\label{sec:algebra}

On a finite set \(\Lambda\) let \(K\) be a real symmetric matrix.
In applications \(K\) incorporates both the energy and a real change
of basis. We keep it fixed throughout each calculation, allowing
arbitrarily large entries, in particular on passive components.
Our purpose is to prescribe a diagonal resolvent entry by averaging
the two responses to a binary potential at the site. The weights of
this average are numerical variables. Their relation to conditional
probabilities will be quantified separately.

\subsection{The diagonal equations}
Fix \(b\ge1\) and a compact set
\(\mathcal K\subset\C_-=\{z\in\C:\Im z<0\}\). At an active site
\(i\in J\subseteq\Lambda\) we prescribe a \emph{report}
\(\mu_i\in(-1,1)\) and a cavity variable \(\kappa_i\in\mathcal K\).
For a scalar \(\kappa\in\C_-\) and \(v\in(-1,1)\), the unique
diagonal addition \(y(\kappa,v)\) which realizes the desired
average is determined by
\[
 \frac{1}{\kappa+y(\kappa,v)}
  =\frac{1-v}{2\kappa}+\frac{1+v}{2(\kappa+2b)}
  =\frac{\kappa+b(1-v)}{\kappa(\kappa+2b)} .
\]
In particular \(y(\kappa,v)=b(1+v)\kappa/(\kappa+b(1-v))\).
We use the variance \(t_i\) of the sign with mean \(\mu_i\)
and the following coordinates at \((\kappa_i,\mu_i)\).
\begin{equation}\label{algebra:coords}
\begin{aligned}
 t_i&=1-\mu_i^2,&
 k_i&=\kappa_i+b(1-\mu_i),&
 R_i&=\kappa_i(\kappa_i+2b),\\
 p_i&=b/k_i,&
 A_i&=1+2\mu_i p_i-t_i p_i^2=R_i/k_i^2,&
 \sqrt{A_i}&=\sqrt{R_i}/k_i,\\
 y_i&=b(1+\mu_i-t_i p_i)
       =b(1+\mu_i)\kappa_i/k_i,&
 h_i&=-\Im y_i=b t_i\Im p_i,&
 \varrho_i&=\Im p_i/|A_i|.
\end{aligned}
\end{equation}
Indeed,
\[
 k_i^2+2b\mu_i k_i-b^2t_i=(k_i+b\mu_i)^2-b^2=R_i,\qquad
 (1+\mu_i)(k_i-\kappa_i)=bt_i .
\]
The square root \(\sqrt{R_i}=\sqrt{\kappa_i}\sqrt{\kappa_i+2b}\)
uses arguments in \((-\pi,0)\) for both radicands. Hence
\(\sqrt{A_i}\) is analytic in \(\kappa_i\) and rational in
\(\mu_i\). For vector arguments \(y_i(\kappa,\mu)\) means
\(y(\kappa_i,\mu_i)\). Choose the exterior diagonal on \(J^c\)
so that \(h_i=-\Im y_i\ge0\) there and \(K+\diag y\) is invertible.
Our normalized compression and its defect are
\begin{equation}\label{algebra:B}
 \begin{aligned}
 G&=(K+\diag y)^{-1},&
 B&=b\sqrt A\,G_{JJ}\sqrt A,\qquad W=\off B,\\
 \mathcal R_\kappa(\mu)&=\diag p-B,&
 e_i^{\mathrm{def}}&=p_i-B_{ii}.
 \end{aligned}
\end{equation}
The matrices \(G,B\) and \(\mathcal R_\kappa(\mu)\) are symmetric
under transposition. An independent change of signs of the square
roots, encoded by a diagonal sign matrix \(S\), replaces \(B,W\)
and \(\mathcal R_\kappa(\mu)\) by their conjugates under \(S\).
It therefore leaves their diagonals and the squares of their entries
unchanged. The superscript in \(e_i^{\mathrm{def}}\) distinguishes
the scalar defect from the coordinate vector \(e_i\). A state is
\emph{coherent} on \(J\) if the defect vanishes at every \(i\in J\).
With prescribed reference cavities \(c_\bullet=(c_i)_{i\in J}\)
we also write \(Q=\mathcal R_{c_\bullet}(\mu)\). The set \(\mathcal K\)
can contain neighborhoods of several reference values.

The following estimates depend only on \(\mathcal K\). In particular
they are uniform in \(b\), the dimension and the size of the matrix.
For \(\mathfrak l_i=1-\mu_i+b^{-1}\) we have
\begin{equation}\label{algebra:compact}
\begin{aligned}
 &|k_i|\asymp b\mathfrak l_i,\quad |R_i|\asymp b,\quad
 |p_i|\asymp\mathfrak l_i^{-1},\quad
 \Im p_i\asymp |A_i|\asymp 1/(b\mathfrak l_i^2),\\
 &\varrho_i=\frac{b(-\Im\kappa_i)}{|R_i|}\asymp1,\qquad
 t_i|p_i|+t_i|A_i|+|A_i/p_i|\le \ct,\\
 & h_i\asymp t_i(1+|y_i|^2)\asymp t_i/\mathfrak l_i^2,\qquad
 c_*t_i\le h_i\le \ct/t_i .
\end{aligned}
\end{equation}
To verify these estimates, let
\(\eta=\min_{\mathcal K}(-\Im\kappa)>0\) and
\(D=\max_{\mathcal K}|\kappa|\). For \(x\ge0\),
\[
 \max(\eta,x-D)\le|\kappa_i+x|\le D+x,
 \qquad |\kappa_i+x|\asymp 1+x.
\]
Taking \(x=b(1-\mu_i),2b\) and using
\(\Im p_i=b(-\Im\kappa_i)/|k_i|^2\) gives the first line
of \eqref{algebra:compact}. Since \(t_i\le 2\mathfrak l_i\)
and \(b\mathfrak l_i\ge1\),
\[
 t_i|p_i|+t_i|A_i|+|A_i/p_i|
 \lesssim \frac{t_i}{\mathfrak l_i}
    +\frac{t_i}{b\mathfrak l_i^2}+\frac1{b\mathfrak l_i}
 \lesssim1.
\]
Finally,
\[
 1+|y_i|\asymp 1+\frac{1+\mu_i}{\mathfrak l_i}
                =\frac{2+b^{-1}}{\mathfrak l_i},\qquad
 h_i=\frac{b^2 t_i(-\Im\kappa_i)}{|k_i|^2}
       \asymp\frac{t_i}{\mathfrak l_i^2}.
\]
The last two inequalities in \eqref{algebra:compact} follow from
\(t_i/2\le\mathfrak l_i\le3\).

The identity \(\kappa_i+y_i=R_i/k_i=b A_i/p_i\) gives the equivalence
\begin{equation}\label{algebra:cavity}
  B_{ii}=p_i\quad\Longleftrightarrow\quad
  G_{ii}\ne0\ \text{ and }\ F_i:=1/G_{ii}-y_i=\kappa_i.
\end{equation}
For the complement \(\bar i=\Lambda\setminus\{i\}\) denote the
corresponding principal block of \(K+\diag y\) by \(L_i\).
If \(G_{ii}\ne0\), then
\(\det L_i=G_{ii}\det(K+\diag y)\ne0\). Eliminating the other
entries of the \(i\)-th column of \(G\) gives
\[
 G_{\bar i i}=-L_i^{-1}K_{\bar i i}G_{ii},\qquad
 1=(K_{ii}+y_i-K_{i\bar i}L_i^{-1}K_{\bar i i})G_{ii} .
\]
Thus \(F_i=K_{ii}-K_{i\bar i}L_i^{-1}K_{\bar i i}\) is independent
of \(y_i\) when all other entries are fixed. Positive damping on
every site of \(\bar i\) makes \(L_i\) invertible automatically.
Even if \(G_{ii}\) is small, the bound
\(|p_i|\gtrsim 1\) in \eqref{algebra:compact} ensures
\(|p_i-e_i^{\mathrm{def}}|\ge|p_i|/2\) for sufficiently small
\(|e_i^{\mathrm{def}}|\). In this range
\begin{equation}\label{algebra:physicalerror}
 F_i-\kappa_i
 =bA_i\left(\frac{1}{p_i-e_i^{\mathrm{def}}}-\frac1{p_i}\right)
 =\frac{R_i}{b}\frac{e_i^{\mathrm{def}}}{1-e_i^{\mathrm{def}}/p_i}.
\end{equation}

\begin{lemma}[Terminal reports]\label{terminal:values}
Let \(a\ge1\), \(0<t\le 1/2\) and \(b=a/\sqrt{1-t}\). At a site
with \(\mu_i=X_i\sqrt{1-t}\), \(X_i\in\{-1,1\}\), one has
\[
 |y_i-a(1+X_i)|\le\ct_{\mathcal K,a}t,\qquad
 \Im G_{ii}\ge c_{\mathcal K,a}>0\quad\text{if the site is coherent}.
\]
At any site using \eqref{algebra:coords} with \(t_i\ge t\), irrespective
of its sign or coherence,
\begin{equation}\label{terminal:height}
                 h_i\ge c_{\mathcal K}t .
\end{equation}
\end{lemma}

\begin{proof}
The height bound \eqref{terminal:height} follows from
\eqref{algebra:compact}. Since
\(b\mu_i=aX_i\) and
\[
 b-a=\frac{at}{\sqrt{1-t}\,(1+\sqrt{1-t})}\le2at,\qquad
 |k_i|\ge|\Im\kappa_i|,
\]
we have
\[
 |y_i-a(1+X_i)|=\left|b-a-\frac{b^2t}{k_i}\right|
                   \le 2at+\frac{2a^2t}{|\Im\kappa_i|}.
\]
At a coherent site
\begin{equation}\label{algebra:mixture}
 G_{ii}=\frac{k_i}{R_i}
      =\frac{1-\mu_i}{2\kappa_i}
                     +\frac{1+\mu_i}{2(\kappa_i+2b)}.
\end{equation}
As \(b\le\sqrt2\,a\), the convex combination in
\eqref{algebra:mixture} gives
\[
 \Im G_{ii}\ge
 \frac{\min_{\kappa\in\mathcal K}(-\Im\kappa)}
 {(\max_{\kappa\in\mathcal K}|\kappa|+2\sqrt2\,a)^2}>0 .
\]
Only positivity at each fixed finite \(a\) is needed. The same
conclusions hold for \(0<a<1\) with an \(a\)-dependent height
constant as well, since
\[
 h_i=\frac{b^2t_i(-\Im\kappa_i)}{|\kappa_i+b(1-\mu_i)|^2}
 \ge \frac{a^2t_i\min_{\mathcal K}(-\Im\kappa)}
           {(\max_{\mathcal K}|\kappa|+2\sqrt2\,a)^2}. \qedhere
\]
\end{proof}

\subsection{The Ward identity and conductances}

\begin{lemma}\label{algebra:ward}
Write \(h=\diag(-\Im y)\) on all of \(\Lambda\). Then
\[
 \Im G=G^*hG=GhG^*,\qquad
 \|\sqrt h\,G\sqrt h\|\le1,\qquad I+2\ii\sqrt h\,G\sqrt h
        \ \text{is unitary}.
\]
In particular, for the principal block in \eqref{algebra:B},
\begin{equation}\label{algebra:optical}
 \|\sqrt t\,\mathcal R_\kappa(\mu)\sqrt t\|
 +\|\sqrt t\,B\sqrt t\|\le \ct,\qquad
 \sum_{j\in J} t_j \varrho_j |(\mathcal R_\kappa(\mu))_{ij}|^2
                  \le \varrho_i+\ct |e_i^{\mathrm{def}}| .
\end{equation}
\end{lemma}

\begin{proof}
Since \(K^*=K\), we have \((G^{-1})^*-G^{-1}=2\ii h\). The two
possible orders of multiplication give
\[
 \begin{aligned}
 G-G^*
 &=G^*\big((G^{-1})^*-G^{-1}\big)G=2\ii G^*hG\\
 &=G\big((G^{-1})^*-G^{-1}\big)G^*=2\ii GhG^* .
 \end{aligned}
\]
Consequently \(Z=\sqrt h\,G\sqrt h\) satisfies
\(\Im Z=Z^*Z=ZZ^*\), whence
\[
 (\Id+2\ii Z)^*(\Id+2\ii Z)=\Id-4\Im Z+4Z^*Z=\Id,
 \qquad 2\|Z\|\le\|\Id+2\ii Z\|+1=2 .
\]
Only the restriction of \(h\) to \(J\) needs to be strictly positive.
For \(D=\diag(\sqrt{bt_i}\sqrt{A_i}/\sqrt{h_i})_{i\in J}\),
we have
\[
 \sqrt t\,B\sqrt t=D Z_{JJ}D,\qquad
 |D_{ii}|^2=\frac{bt_i|A_i|}{h_i}=\varrho_i^{-1}.
\]
The bounds \(\|\sqrt t\,B\sqrt t\|\le\|D\|^2\) and
\(\|\sqrt t\,(\diag p)\sqrt t\|=\max_{i\in J} t_i|p_i|\)
yield the norm estimate by \eqref{algebra:compact}.

To retain the leading constant in the row estimate, take the
\(i\)-th diagonal entry of \(GhG^*\). This gives
\[
 \begin{aligned}
 \sum_{j\in J}t_j\varrho_j |B_{ij}|^2
  &=b|A_i|\sum_{j\in J}h_j |G_{ij}|^2\\
  &\le b|A_i|\Im G_{ii}=|A_i|\Im(B_{ii}/A_i).
 \end{aligned}
\]
The inequality is an equality for \(J=\Lambda\).
Abbreviate \(E=e_i^{\mathrm{def}}\). The diagonal contribution
changes by \(t_i\varrho_i(|E|^2-|p_i-E|^2)\) when \(B\) is
replaced by \(\mathcal R=\mathcal R_\kappa(\mu)\). Since
\[
 \Im(p_i\bar A_i)
  =\Im\big(p_i+2\mu_i|p_i|^2-t_i|p_i|^2\bar p_i\big)
  =(1+t_i|p_i|^2)\Im p_i,
\]
it follows that
\[
 \begin{aligned}
 \sum_{j\in J} t_j\varrho_j|\mathcal R_{ij}|^2
 &\le \varrho_i(1+t_i|p_i|^2)-|A_i|\Im(E/A_i)\\
 &\quad + t_i\varrho_i\big(2\Re(\bar p_i E)-|p_i|^2\big)\\
 &\le \varrho_i+(1+2t_i\varrho_i |p_i|)|E|.
 \end{aligned}
\]
The coefficient of \(|E|\) is uniformly bounded by
\eqref{algebra:compact}.
\end{proof}

Suppose \(t_i\asymp T\) on \(J\). The conductances \(C_{ij}\)
on the full set of sites and their row sums \(M_i\) will be used
together with two symmetric kernels on \(J\),
\begin{equation}\label{algebra:kernels}
 \begin{aligned}
 C_{ij}&=\ind_{\{i\ne j\}}h_i h_j|G_{ij}|^2/T,&M_i&=\sum_{j\in\Lambda}C_{ij},\\
 P_{ij}&=\sqrt{t_i t_j}|W_{ij}|^2,&
 \mathcal P_{ij}&=\sqrt{t_i t_j}W_{ij}^2 .
 \end{aligned}
\end{equation}
The kernel \(P\) has nonnegative entries and \(\mathcal P\)
retains the phases. Let \(M_J=\diag(M_i)_{i\in J}\) and
\(v_i=\sqrt{M_i}\) for \(i\in J\). At coherence,
\begin{equation}\label{algebra:masses}
 M_i=\frac{t_i}T \varrho_i^2\asymp1\quad(i\in J),\qquad
 P=M_J^{-1/2} C_{JJ} M_J^{-1/2},\qquad Pv\le v.
\end{equation}
In fact for \(i\in J\),
\begin{align*}
 T M_i
  &=h_i\Im G_{ii}-h_i^2 |G_{ii}|^2\\
  &=t_i \varrho_i |A_i|\Im(B_{ii}/A_i)-t_i^2\varrho_i^2 |B_{ii}|^2\\
  &=t_i\big(\varrho_i^2+O(|e_i^{\mathrm{def}}|+t_i|e_i^{\mathrm{def}}|^2)\big).
\end{align*}
Here the constant term in \(T M_i/t_i\) is
\(\varrho_i^2(1+t_i|p_i|^2)-t_i\varrho_i^2|p_i|^2\).
The linear coefficient is bounded by
\(\varrho_i+2t_i\varrho_i^2|p_i|\). At coherence, for
\(i,j\in J\) with \(i\ne j\),
\[
 C_{ij}=\frac{t_i t_j}{T}\varrho_i\varrho_j|W_{ij}|^2
       =\sqrt{M_i M_j}\,P_{ij},\qquad
 (Pv)_i=\frac{1}{\sqrt{M_i}}\sum_{j\in J}C_{ij}\le\sqrt{M_i}.
\]
The last inequality uses the full degree, including edges to
\(J^c\). For \(f\in\C^J\), Cauchy--Schwarz and symmetry of \(P\)
give
\[
 \begin{aligned}
 \|\mathcal P f\|_2^2
 &\le\|P|f|\|_2^2
 \le\sum_i (Pv)_i\sum_j P_{ij}\frac{|f_j|^2}{v_j}\\
 &\le\sum_j \frac{|f_j|^2}{v_j}(Pv)_j\le\|f\|_2^2 .
 \end{aligned}
\]
Both kernels are contractions. Extending \(f\) by zero on \(J^c\)
and expanding the square gives
\begin{equation}\label{algebra:dirichlet}
 \begin{aligned}
 \mathscr E(f)
 &=\tfrac12\sum_{i,j\in\Lambda}C_{ij}|f_i-f_j|^2
   =\sum_{i\in J}M_i|f_i|^2-\sum_{i,j\in J}\bar f_i C_{ij}f_j\\
 &=\langle\sqrt{M_J}f,(I-P)\sqrt{M_J}f\rangle .
 \end{aligned}
\end{equation}
Thus edges from \(J\) to \(J^c\) contribute to the Dirichlet form.

\subsection{Changes of reports and cavities}

\begin{lemma}\label{algebra:move}
Keep the cavity variables and exterior fixed and change the real
reports on \(J\) from \(\mu\) to \(\mu+\Delta\), remaining in
\((-1,1)\) at each site. Suppose the original inverse exists.
Then the new inverse exists as well.
Put \(S=I-\diag(p)\Delta\), with \(\Delta\) used as a diagonal matrix.
Writing primes for the new state and \(\mathcal R=\mathcal R_\kappa(\mu)\),
we have
\begin{equation}\label{algebra:mobius}
 \begin{gathered}
 p'=p/S,\qquad
 \sqrt{A'}=\sqrt A/S,\qquad y'-y=bA\Delta/S,\\
 \mathcal R'=(I-\mathcal R\Delta)^{-1}\mathcal R
             =\mathcal R(I-\Delta\mathcal R)^{-1}.
 \end{gathered}
\end{equation}
In products of diagonal factors the quotients are entrywise.
\end{lemma}

\begin{proof}
Let \(u\) lie in the kernel of \(K+\diag y'\). Taking the imaginary
part of its quadratic form yields
\[
 0=\sum_{i\in\Lambda} h'_i|u_i|^2\ge\sum_{i\in J}h'_i|u_i|^2 .
\]
Hence \(u|_J=0\), and
\((K+\diag y)u=\diag(y-y')u=0\) implies \(u=0\). This argument
applies to arbitrary simultaneous changes with positive new heights
on \(J\).
Since \(k'_i=k_i-b\Delta_i=k_i S_i\) and
\(\Im k_i'=\Im\kappa_i<0\), the diagonal \(S\) is invertible.
The fixed branch in \eqref{algebra:coords} gives the formula
for \(\sqrt{A'}\), and
\[
 y'_i-y_i=b\kappa_i\Delta_i
             \frac{k_i+b(1+\mu_i)}{k_i k'_i}
           =b A_i\Delta_i/S_i .
\]
To compare the two compressions, let \(E:\C^J\to\C^\Lambda\)
be coordinate inclusion and \(D=\sqrt b\sqrt A\).
The diagonal perturbation on \(\Lambda\) is
\(E D\Delta S^{-1}D E^*\). In particular
\[
 \begin{aligned}
 \det(I+B\Delta S^{-1})
 &=\det(I+G E D\Delta S^{-1} D E^*)\\
 &=\det\big(G(G')^{-1}\big)=\frac{\det G}{\det G'}\ne0 ,
 \end{aligned}
\]
where the first equality uses \(\det(I+UV)=\det(I+VU)\).
The identity \(G'=G-G E D\Delta S^{-1}D E^*G'\) implies
\[
 \begin{aligned}
 D E^*G'E D &=B-B\Delta S^{-1}D E^*G'E D,\\
 B'&=S^{-1}(I+B\Delta S^{-1})^{-1}B S^{-1}
    =(I-\mathcal R\Delta)^{-1}B S^{-1} .
 \end{aligned}
\]
Indeed \((I+B\Delta S^{-1})S=I-\mathcal R\Delta\).
Regarding \(p\) and \(p'\) as diagonal matrices, we obtain
\[
 \begin{aligned}
 (I-\mathcal R\Delta)(p'-B')
   &=(p-\mathcal R\Delta p-B)S^{-1}\\
   &=\mathcal R(I-\Delta p)S^{-1}=\mathcal R .
 \end{aligned}
\]
Transposition gives the second order of multiplication in
\eqref{algebra:mobius}.
\end{proof}

For \(\Delta=\Delta_z e_z e_z^{\trp}\), the equation
\(\mathcal R'=\mathcal R+\mathcal R\Delta\mathcal R'\) first
gives \((1-\Delta_z\mathcal R_{zz})\mathcal R'_{zj}=\mathcal R_{zj}\).
The coefficient is \(\det(I-\mathcal R\Delta)\ne0\). Substitution
into the other rows gives
\begin{equation}\label{algebra:single}
 \mathcal R'_{ij}-\mathcal R_{ij}
     =\frac{\Delta_z}{1-\Delta_z\mathcal R_{zz}}\,
                          \mathcal R_{iz}\mathcal R_{zj}.
\end{equation}
In particular \((1-\Delta_z\mathcal R_{zz})^{-1}
 =1+\Delta_z\mathcal R'_{zz}\).
If the starting state is coherent, \(\mathcal R=-W\), so that
\begin{equation}\label{algebra:singlecoh}
   e_i^{\mathrm{def}\,\prime}=\Delta_z W_{iz}^2,\qquad
   W'_{ij}=W_{ij}-\Delta_z W_{iz}W_{zj}\quad (i\ne j).
\end{equation}
All off-diagonal entries in row \(z\) remain unchanged.

The next identity describes the correction of the diagonal defect.
We keep the subscript \(x\) on its diagonal factors to distinguish
them from the signs and the physical potentials.

\begin{lemma}\label{algebra:reset}
Keep the reports and the exterior diagonal fixed. For \(x\in\C^J\)
of sufficiently small maximum norm, define the new cavities on \(J\)
by \(p_i'=p_i+A_i x_i\). With
\[
 U=I-tp x,\qquad D_x=\sqrt{A'}/\sqrt A,\qquad X_x=t x U^{-1}
\]
one has
\begin{align}
 \kappa_i'-\kappa_i
  &=-\frac{R_i}{b}\frac{x_i}{1+(A_i/p_i)x_i},
    &y'_i-y_i&=-bt_i A_i x_i, \label{algebra:kreset}\\
 \mathcal R'&=x U^{-1}
      +D_x U^{-1}\mathcal R(I+X_x\mathcal R)^{-1}U^{-1}D_x .
                                                     \label{algebra:rreset}
\end{align}
Here \(x\) also denotes its diagonal matrix. The domain of \(x\)
can be chosen uniformly for the given compact set. At \(x=0\),
the derivative of the new defect satisfies
\begin{equation}\label{algebra:jacobian}
 \partial_{x_j}e_i^{{\mathrm{def}}\,\prime}
   =
 \begin{cases}
     1+2\mu_i e_i^{\mathrm{def}}-t_i(e_i^{\mathrm{def}})^2,& i=j,\\
     -t_j W_{ij}^2,&i\ne j.
 \end{cases}
\end{equation}
Thus at a coherent state multiplication by \(\sqrt t\) on the left
and by \(1/\sqrt t\) on the right gives \(I-\mathcal P\).
\end{lemma}

\begin{proof}
The choice \(p'=p+Ax\) is regular in a fixed neighborhood of
zero since \(|A_i/p_i|\lesssim1\). For each coordinate,
\[
 \kappa'_i-\kappa_i
 =b\left(\frac1{p'_i}-\frac1{p_i}\right)
 =-\frac{b A_i}{p_i^2}\frac{x_i}{1+(A_i/p_i)x_i},
 \qquad y'_i-y_i=-bt_i(p'_i-p_i).
\]
As \(b A_i/p_i^2=R_i/b\) and \(|R_i|/b\asymp1\), this proves
\eqref{algebra:kreset} and places all new cavities in a slightly
larger compact subset of \(\C_-\). The identities
\[
 \begin{aligned}
 A' &=A+2(\mu-tp)A x-tA^2x^2,\\
 (A'/A)p-p'U
  &=(2\mu p-tp^2-A)x=-x
 \end{aligned}
\]
give
\begin{equation}\label{algebra:Dx}
 D_x^2=I+2(\mu-tp)x-t A x^2,\qquad
 D_x^2p U^{-1}-p'=-xU^{-1}.
\end{equation}
The fixed branches give \(D_x=I\) at \(x=0\). In particular
\(\|D_x-I\|+\|U-I\|\lesssim\|x\|_\infty\) by
\eqref{algebra:compact}. Since \(|y'_i-y_i|\le\ct h_i|x_i|\),
the kernel argument of Lemma~\ref{algebra:move} gives invertibility.
For the compression in the old normalization, write
\(\widetilde B=b\sqrt A\,G'_{JJ}\sqrt A\).
The resolvent identity, with the sign of
\eqref{algebra:kreset}, gives
\[
 \widetilde B=B+\widetilde B\, t x B,\qquad
 I-t x B=U(I+X_x\mathcal R).
\]
Both factors in the latter formula are invertible for small \(x\).
Indeed \(U\) is close to the identity and, by \eqref{algebra:optical},
\[
 \|t^{-1/2}X_x\mathcal R\,t^{1/2}\|
 \le\|X_x/t\|\|\sqrt t\,\mathcal R\sqrt t\|
 \lesssim\|x\|_\infty .
\]
The second factor need only be close to the identity after the
indicated similarity. Using \(I+pX_x=U^{-1}\) in this order gives
\[
 \begin{aligned}
 \widetilde B
 &=(p-\mathcal R)(I+X_x\mathcal R)^{-1}U^{-1}\\
 &=\big[p(I+X_x\mathcal R)-(I+pX_x)\mathcal R\big]
       (I+X_x\mathcal R)^{-1}U^{-1}\\
 &=pU^{-1}-U^{-1}\mathcal R(I+X_x\mathcal R)^{-1}U^{-1}.
 \end{aligned}
\]
Consequently \(\mathcal R'=p'-D_x\widetilde B D_x\) has the form
\eqref{algebra:rreset}, since \(p'-D_x^2pU^{-1}=xU^{-1}\).

For any diagonal direction \(H\) the derivative at \(x=0\) of
\(D_x\) is \((\mu-tp)H\) by \eqref{algebra:Dx}. Differentiating
\(B'=D_x B(I-t x B)^{-1}D_x\) yields
\[
 \mathrm d B'[H]=(\mu-tp)H B+B t H B+B(\mu-tp)H.
\]
Taking \(H=e_j e_j^{\trp}\) gives
\[
 \partial_{x_j}(p'_i-B'_{ii})
   =\ind_{\{i=j\}}\big[A_i-2(\mu_i-t_i p_i)B_{ii}\big]
                              -t_j B_{ij}B_{ji}.
\]
Here \(B_{ij}B_{ji}=B_{ij}^2\) by transposition symmetry. On the
diagonal, with \(E=e_i^{\mathrm{def}}\), we obtain
\[
 \begin{aligned}
 A_i-2(\mu_i-t_ip_i)(p_i-E)-t_i(p_i-E)^2
 &= A_i-2\mu_i p_i+t_i p_i^2+2\mu_i E-t_i E^2\\
 &=1+2\mu_i E-t_iE^2.
 \end{aligned}
\]
Thus \eqref{algebra:jacobian} holds. At coherence the conjugated
off-diagonal derivative is
\(-\sqrt{t_i}\,t_j W_{ij}^2/\sqrt{t_j}=-\mathcal P_{ij}\),
while the diagonal derivative is one.
\end{proof}

A related derivative uses \(\kappa\) itself. When \(G_{ii}\ne0\),
\(\partial_{\kappa_i}F_i=0\) and for \(i\ne j\)
\begin{equation}\label{algebra:cavder}
  \partial_{\kappa_j}F_i
       =\frac{t_j W_{ij}^2}{G_{ii}^2 A_i R_j},
 \qquad
  \sum_{j\in J}|\partial_{\kappa_j} F_i|\,(-\Im\kappa_j)
                  \le-\Im F_i .
\end{equation}
Indeed, for \(j\ne i\),
\[
 \begin{aligned}
 \partial_{\kappa_j}y_j&=b^2 t_j/k_j^2=b^2 t_j A_j/R_j,\\
 \partial_{\kappa_j}F_i
 &=-G_{ii}^{-2}\partial_{\kappa_j}G_{ii}
  =\frac{G_{ij}G_{ji}}{G_{ii}^2}\,\partial_{\kappa_j}y_j
  =\frac{t_jW_{ij}^2}{G_{ii}^2 A_iR_j}.
 \end{aligned}
\]
Using \(|\partial_{\kappa_j}y_j|(-\Im\kappa_j)=h_j\), we find
\[
 \sum_j|\partial_{\kappa_j}F_i|(-\Im\kappa_j)
 =\frac{\sum_{j\in J\setminus\{i\}} h_j |G_{ij}|^2}{|G_{ii}|^2}
 \le\frac{\Im G_{ii}-h_i|G_{ii}|^2}{|G_{ii}|^2}=-\Im F_i
\]
by Lemma~\ref{algebra:ward}.

\begin{lemma}[Uniform perturbation bounds]\label{algebra:analytic}
Suppose \(t_i\asymp T\le1\) on \(J\) and
\(\|\mathcal R\|_{\max}\le \ct_0\), where
\(\mathcal R=\mathcal R_\kappa(\mu)\). For a sufficiently small fixed
ball in the maximum norm the change in Lemma~\ref{algebra:reset}
is analytic and satisfies
\begin{equation}\label{algebra:pert}
 \begin{aligned}
  &\|\mathcal R'-\mathcal R\|_{\max}
       +\sqrt T\sup_i\|(\mathcal R'-\mathcal R)_{i,:}\|_2
       +T\|\mathcal R'-\mathcal R\|\le\ct\|x\|_\infty,\\
  &\|G'-G\|\le\ct\|G\|\,\|x\|_\infty.
 \end{aligned}
\end{equation}
The same estimates hold with \(\|z\|_\infty\) on the right for
\(z=\kappa'-\kappa\). The first two derivatives of the defect vector in either variable
are uniformly bounded in the maximum norm on a smaller ball. When
the initial defect is sufficiently small in maximum norm, this is
also true of the vector \(F\) in \eqref{algebra:cavity}.
\end{lemma}

\begin{proof}
The change of variables \eqref{algebra:kreset} has the explicit
inverse
\[
 x_i=-\frac{z_i}{R_i/b+(A_i/p_i)z_i}.
\]
Both denominators stay bounded away from zero on fixed balls in
the respective variables. Thus it suffices to work in \(x\).
Denote \(F_x=D_xU^{-1}\) and
\(Z=X_x(I+\mathcal R X_x)^{-1}\). By \eqref{algebra:optical},
\[
 \|\mathcal R\|\lesssim T^{-1},\qquad
 \sup_i\|\mathcal R_{i,:}\|_2^2
   \lesssim T^{-1}(1+\|\mathcal R\|_{\max}),\qquad
 \|X_x\|\lesssim T\|x\|_\infty .
\]
Consequently the inverse in \(Z\) has norm at most two on a
sufficiently small ball. Equations \eqref{algebra:rreset}
and \eqref{algebra:Dx} imply
\[
 \mathcal R'=x U^{-1}+F_x(\mathcal R-\mathcal R Z\mathcal R)F_x,
 \qquad
 \|F_x-I\|\lesssim\|x\|_\infty,\qquad \|Z\|\lesssim T\|x\|_\infty .
\]
For the middle product, symmetry and \eqref{algebra:optical} give
\begin{align*}
 |(\mathcal R Z\mathcal R)_{ij}|
 &\le\|\mathcal R_{i,:}\|_2\,\|Z\|\,\|\mathcal R_{j,:}\|_2
                  \lesssim T^{-1}\|Z\|,\\
 \|(\mathcal R Z\mathcal R)_{i,:}\|_2
 &\le\|\mathcal R_{i,:}\|_2\,\|Z\|\,\|\mathcal R\|
                  \lesssim T^{-3/2}\|Z\|,\\
 \|\mathcal R Z\mathcal R\|&\lesssim T^{-2}\|Z\|.
\end{align*}
Combining these inequalities with
\[
 \mathcal R'-\mathcal R=xU^{-1}
   +(F_x-I)\mathcal R F_x+\mathcal R(F_x-I)
   -F_x\mathcal R Z\mathcal R F_x
\]
proves the first line of \eqref{algebra:pert}. In particular, the
two terms linear in \(\mathcal R\) cost at most
\(\ct\|x\|_\infty\|\mathcal R\|_{\max}\) in maximum norm because
\(F_x\) is diagonal.

For the physical inverse write \(\diag(y'-y)=\sqrt h\,D_{\rm rel}\sqrt h\)
with \(D_{\rm rel}=0\) on the exterior. For \(i\in J\) we have
\[
 |(D_{\rm rel})_{ii}|=\frac{bt_i|A_i||x_i|}{h_i}
       =|x_i|/\varrho_i,\qquad
 \|G\sqrt h\|^2=\|\sqrt h\,G\|^2=\|\Im G\|\le\|G\|,
\]
by \eqref{algebra:kreset} and Lemma~\ref{algebra:ward}.
The resolvent identity therefore gives
\[
 \begin{aligned}
 \|G'-G\|
 &=\|G\sqrt h\,D_{\rm rel}(I+\sqrt h\,G\sqrt h\,D_{\rm rel})^{-1}\sqrt h\,G\|\\
 &\le\|G\| \frac{\|D_{\rm rel}\|}{1-\|D_{\rm rel}\|}.
 \end{aligned}
\]
When the initial defect is small, the first line of
\eqref{algebra:pert} keeps \(|e_i^{\mathrm{def}\,\prime}/p_i'|\)
below \(1/2\) on a smaller fixed ball. By
\eqref{algebra:physicalerror}, \(F\) is holomorphic and uniformly
bounded there, as is the vector of defects. For either vector \(f\)
and any point \(u\) a fixed distance \(r>0\) inside that ball,
Cauchy's formula applied to \(f(u+\zeta v)\) gives
\[
 \|\mathrm d^k f(u)[v,\ldots,v]\|_\infty
 \le k!\,r^{-k}\sup_{\|\xi-u\|_\infty\le r}\|f(\xi)\|_\infty
 \qquad (\|v\|_\infty\le1,\ k=1,2).
\]
For \(k=2\) polarization with \((v+w)/2\) and \((v-w)/2\)
gives the mixed estimate without a factor depending on \(|J|\).
For the defect vector alone the initial maximum bound suffices.
\end{proof}

\subsection{Composition and compression of variance changes}

When reports are updated at different times their variances change
by different factors. For a positive diagonal \(w\le I\) and a
symmetric matrix \(B\) satisfying \(\|I-w\|\|B\|<1\) define
\begin{equation}\label{algebra:gamma}
 \Gamma_w(B)=\sqrt w\,B(I-(I-w)B)^{-1}\sqrt w
            =\sqrt w\,(I-B(I-w))^{-1}B\sqrt w .
\end{equation}
Here the diagonal entries of \(w\) are ratios of variances. For a
common ratio \(r\) we write \(\Gamma_r=\Gamma_{rI}\). We retain
the diagonal of the transformed matrix. The two expressions in
\eqref{algebra:gamma} agree term by term in the Neumann series.

\begin{lemma}\label{algebra:composition}
Suppose that \(P\) is real symmetric with nonnegative entries
and \(Pv\le v\) for \(v>0\). If \(B\) is complex symmetric and
\(|B_{ij}|\le P_{ij}\), then
\[
 |\Gamma_w(B)_{ij}|\le\Gamma_w(P)_{ij},\qquad
 \Gamma_w(P)\sqrt w\,v\le\sqrt w\,v,\qquad
 \|\Gamma_w(B)\|\le1.
\]
Writing \(w_0=w|_{J'}\) for restriction to a coordinate set \(J'\),
one has
\(\Gamma_{w_0}(P_{J'J'})\le[\Gamma_w(P)]_{J'J'}\) entrywise.
For \(0\le h\le1\), \(\Re B\preceq hI\) implies
\(\Re\Gamma_w(B)\preceq hI\).
\end{lemma}

\begin{proof}
The weighted Schur test gives \(\|B\|\le\|P\|\le1\). With \(D=I-w\)
we have \(\|D\|<1\), so
\[
 \begin{aligned}
 |(\Gamma_w(B))_{ij}|
 &\le \sqrt{w_iw_j}\sum_{k\ge0}
      \sum_{i_1,\ldots,i_k}P_{ii_1} D_{i_1}\cdots
                         D_{i_k}P_{i_k j}\\
 &=(\Gamma_w(P))_{ij},
 \end{aligned}
\]
where the \(k=0\) summand is \(P_{ij}\). Restriction of the
intermediate indices to \(J'\) decreases the sum for \(P\).
Moreover \((I-DP)v\ge wv\), and the inverse of \(I-DP\) has
nonnegative entries. Hence
\[
 \Gamma_w(P)\sqrt w\,v=\sqrt w\,P(I-(I-w)P)^{-1}wv
             \le\sqrt w\,Pv\le\sqrt w\,v .
\]
Thus the Schur test applies again with weight \(\sqrt w\,v\).

If \(D>0\), then
\[
 \Gamma_w(B)=\sqrt{w/D}\,
           \big[(I-\sqrt D B\sqrt D)^{-1}-I\big]\sqrt{w/D}.
\]
For any \(H\) with \(A=\Re H>0\) we can write
\(H=\sqrt A(I+\ii C)\sqrt A\) with
\(C=A^{-1/2}(\Im H)A^{-1/2}\) Hermitian. Thus
\[
 \Re H^{-1}
 =A^{-1/2}\Re\big((I-\ii C)(I+C^2)^{-1}\big)A^{-1/2}
 =A^{-1/2}(I+C^2)^{-1}A^{-1/2}\preceq A^{-1}.
\]
For \(H=I-\sqrt D B\sqrt D\), the hypothesis \(\Re B\preceq hI\)
implies \(A\succeq I-hD\succeq w>0\). Inverting this order gives
\[
 \begin{aligned}
 \Re\Gamma_w(B)
 &\preceq \sqrt{w/D}\big[(I-hD)^{-1}-I\big]\sqrt{w/D}\\
 &=hw(I-hD)^{-1}=\Gamma_w(hI)\preceq hI.
 \end{aligned}
\]
Replacing \(w\) by \((1-\varepsilon)w\) and letting
\(\varepsilon\downarrow0\) includes \(D\ge0\).
\end{proof}

\begin{lemma}[Order and composition]\label{windows:order}
For real symmetric \(B\) under the norm condition of
\eqref{algebra:gamma},
\begin{equation}\label{windows:compress}
 \sqrt w\,B\sqrt w\preceq\Gamma_w(B),\qquad
 \Gamma_{w_0}(B_{J'J'})\preceq[\Gamma_w(B)]_{J'J'} .
\end{equation}
For any symmetric contraction \(P\), real or complex, let
\(0<w\le Q\le I\) be diagonal, \(w'=w Q^{-1}\) and \(\Pi=\Gamma_Q(P)\).
Then
\begin{align}
 \Gamma_{w'}(\Pi)&=\Gamma_w(P),\label{windows:compose}\\
 \sqrt{w'}(I-\Pi(I-w'))^{-1}
 &=L U,\quad
 L=\sqrt w\,(I-P(I-w))^{-1},\quad
 U=(I-P(I-Q))Q^{-1/2} . \label{windows:LU}
\end{align}
If \(w\ge rI\) with \(r>0\), then \(\|L\|\le\sqrt{2/r}\).
\end{lemma}

\begin{proof}
With \(D=I-w\), removing the outer factors \(\sqrt w\)
in the first difference in \eqref{windows:compress} gives
\[
 \begin{aligned}
 B(I-DB)^{-1}-B
 &=B(I-DB)^{-1}DB\\
 &=B\sqrt D\,(I-\sqrt D B\sqrt D)^{-1}\sqrt D B\succeq0.
 \end{aligned}
\]
Indeed \(I-\sqrt D B\sqrt D\succeq(1-\|D\|\|B\|)I>0\).
If \(D>0\), use the expression for \(\Gamma_w(B)\) in the previous
proof. For \(H=I-\sqrt D B\sqrt D>0\) and \(f\) supported on \(J'\),
completion of the square gives
\[
 \langle f,H^{-1}f\rangle
 =\sup_z(2\Re\langle f,z\rangle-\langle z,Hz\rangle)
 \ge\langle f_{J'},H_{J'J'}^{-1}f_{J'}\rangle
\]
by restricting \(z\) to \(J'\). This proves the second inequality,
including \(D\ge0\) by continuity.

For \(w\ge rI\), \(r>0\), and any contraction \(P\), the vector
\(u=(I-PD)^{-1}f\) satisfies
\(\|u\|\le r^{-1}\|f\|\) and
\[
 \|\sqrt w\,u\|^2\le\|u\|^2-\|Du\|^2
 \le\|u\|^2-\|u-f\|^2\le 2\|u\|\|f\|.
\]
This gives \(\|L\|\le\sqrt{2/r}\). Moreover, if
\(y=P(\sqrt w f+Dy)\), then
\(y=(I-PD)^{-1}P\sqrt w f\) and
\[
 \|y\|^2\le\|\sqrt w f+Dy\|^2\le\|f\|^2+\|\sqrt D y\|^2.
\]
The last inequality holds coordinatewise by Cauchy--Schwarz with
\(w_i+D_i=1\). Hence \(\|\Gamma_w(P)f\|=\|\sqrt w\,y\|\le\|f\|\).
In particular \(\Pi\) is a contraction, so all inverses in
\eqref{windows:compose}--\eqref{windows:LU} exist.
For invertible \(P\) the composition rule can also be read off
from
\[
 \Gamma_w(P)^{-1}=I+w^{-1/2}(P^{-1}-I)w^{-1/2}.
\]
For a direct verification valid also when \(P\) is singular, let
\(D_Q=I-P(I-Q)\) and \(D_w=I-P(I-w)\). Since
\(\Pi=\sqrt Q D_Q^{-1}P\sqrt Q\) and
\(Q(I-w')=Q-w\), we have
\[
 \begin{aligned}
 I-\Pi(I-w')
 &=\sqrt Q\,D_Q^{-1}\big[D_Q-P(Q-w)\big]Q^{-1/2}\\
 &=\sqrt Q\,D_Q^{-1} D_w Q^{-1/2}.
 \end{aligned}
\]
Inverting this equality and using \(\sqrt{w'}\sqrt Q=\sqrt w\)
gives both identities in their stated order,
\[
 \begin{aligned}
 \sqrt{w'}(I-\Pi(I-w'))^{-1}
   &=\sqrt w\,D_w^{-1}D_Q Q^{-1/2}=L U,\\
 \Gamma_{w'}(\Pi)
   &=\sqrt w\,D_w^{-1}D_Q Q^{-1/2}
                  \sqrt Q\,D_Q^{-1}P\sqrt Q\sqrt{w'}\\
   &=\sqrt w\,D_w^{-1}P\sqrt w=\Gamma_w(P).
 \end{aligned}
\]
\end{proof}

\section{Sampling the colors and observing the marks}\label{sec:marks}

\subsection{Candidate sites and the terminal product law}

The two potential values in the normalized operator differ by
\(\lambda^2/\sigma\). We generate them by thinning a slightly
denser Bernoulli field. On active sites the successive revelations
will have approximately centered increments and prescribed second
moments up to small errors.
Fix the energy parameter \(e\), a terminal index \(m\ge1\)
and an even torus \(\Lambda\) of volume \(V_{\vol}\), large enough
to preserve the geometry of the local lattice neighborhoods.
Recall that \(p=d^{-13/10}\).

\paragraph{Scale hierarchy guide.}
Let \(a=\lambda^2/(2\sigma)\) and define
\begin{equation}\label{marks:grid}
 A=10^{14},\qquad q=3/4,\qquad T_n=d^{-A}q^n,\qquad
 \mathfrak v_n=\sqrt{1-T_n},\qquad b=a/\mathfrak v_m .
\end{equation}
The grid extends to all \(n\ge0\), although the only labels we
observe have times \(0,\ldots,m-1\). We take \(d\) large enough
that \(T_0\le1/8\). Thus \(a\le b\le\sqrt{8/7}\,a\).
For a site whose available times are \(n,\ldots,m-1\), the
reference odds of a reversal are
\[
 z_n=\frac{\mathfrak v_m-\mathfrak v_n}{\mathfrak v_m+\mathfrak v_n}
 \quad(0\le n\le m).
\]
In the absence of exclusions these odds are chosen so that
\(\mathfrak v_m(1-z_n)/(1+z_n)=\mathfrak v_n\).
Set \(\mathfrak w_n=z_n-z_{n+1}\) for \(n<m\), so
\(z_n=\sum_{n\le l<m}\mathfrak w_l\). Rationalizing the
differences of square roots gives
\begin{equation}\label{marks:weights}
 \begin{aligned}
 z_n&=\frac{T_n-T_m}{(\mathfrak v_m+\mathfrak v_n)^2}\le\ct T_n,\qquad z_m=0,\\
 \mathfrak w_n&=z_n-z_{n+1}
   =\frac{2\mathfrak v_m(\mathfrak v_{n+1}-\mathfrak v_n)}{(\mathfrak v_m+\mathfrak v_n)(\mathfrak v_m+\mathfrak v_{n+1})}
   \asymp T_n-T_{n+1}.
 \end{aligned}
\end{equation}
In particular,
\(\mathfrak v_{n+1}-\mathfrak v_n=(1-q)T_n/(\mathfrak v_{n+1}+
\mathfrak v_n)\). For \(n<m\) one has
\((1-q)T_n\le T_n-T_m\le T_n\), so both \(z_n\) and
\(\mathfrak w_n\) are comparable with \(T_n\) uniformly up to
the last query. All sums over labels will be understood to end
at \(m-1\).

\paragraph{Product measure.}
Let \(\tau=z_0/(1+z_0)\) and \(p_*=p/(1-\tau)=p(1+z_0)\).
Take a product over sites of independent pairs
\((\xi_i,\mathfrak t_i)\), with \(\xi_i\) Bernoulli of parameter
\(p_*<1\) and \(\mathfrak t_i\) independent of \(\xi_i\).
Write \(S=\{i:\xi_i=1\}\) for the candidate set and
\(\sigma_i=1-2\xi_i\) for the initial sign, distinguished by its
subscript from the normalization \(\sigma\). The clock law is
\begin{equation}\label{marks:raw}
   \PP(\mathfrak t_i=\varnothing)=\frac1{1+z_0},\qquad
   \PP(\mathfrak t_i=l)=\frac{\mathfrak w_l}{1+z_0}\quad(0\le l<m).
\end{equation}
Only clocks in \(S\) are used.  Write
\(\mathfrak D_{\rm raw}=\{(i,\mathfrak t_i):i\in S,\ \mathfrak t_i\ne\varnothing\}\).
The true signs satisfy
\begin{equation}\label{marks:true}
 X_i=1-2\ind_{\{i\in S,\,\mathfrak t_i=\varnothing\}},\qquad
 \PP(X_i=-1)=p,\qquad
 (X_i)_{i\in\Lambda}\ \text{are independent}.
\end{equation}
Indeed the three possible pairs of signs have probabilities
\[
 \begin{aligned}
 \PP(\sigma_i=-1,X_i=-1)&=\frac{p_*}{1+z_0}=p,\\
 \PP(\sigma_i=-1,X_i=1)&=\frac{p_*}{1+z_0}\sum_{l<m}\mathfrak w_l
                         =p z_0,\\
 \PP(\sigma_i=1,X_i=1)&=1-p_* .
 \end{aligned}
\]
For any \(D\subseteq\Lambda\) the sitewise construction gives
\[
 \PP\big(\{i:X_i=-1\}=D\big)=p^{|D|}(1-p)^{V_{\vol}-|D|}.
\]
Thus the unconditional law of the true potential is the same at
every horizon \(m\). The true signs depend on the raw marks.
We extend the product space by independent random variables for
permutations and all subsequent auxiliary choices.

\paragraph{Anchors.}

Reveal \(S\).  Its components here are for nearest-neighbor adjacency.
Let \(\mathcal I\) be the singleton components, identified with their
sites, and write \(\mathcal B_2,\mathcal B_{\ge4}\) for the unions
of components of size two and of size at least four, respectively.
Every three-site component is a path because the even torus is
bipartite. On such a path \(u,z,v\), use a fixed ordering of
the signed coordinate vectors to distinguish the leaf \(u\) by
its direction from \(z\). This choice commutes with
translations.  Read the clocks on \(\mathcal B_2\cup\mathcal B_{\ge4}\)
and on \(z,v\) in each of these paths.  If either \(\mathfrak t_z\) or \(\mathfrak t_v\)
is nonempty, read \(\mathfrak t_u\) as well.  Otherwise keep \(u\) in the set
\(\mathcal T\) of trimer anchors.  Put
\begin{equation}\label{marks:anchors}
 \mathcal J=\mathcal I\cup\mathcal T,\qquad
 r_i=1\ (i\in\mathcal I),\qquad r_i=2\ (i\in\mathcal T).
\end{equation}
All true signs outside \(\mathcal J\) are now known. Let
\(\mathscr H_{\rm a}\) be the information at this point, and
let \(\nu\) denote the clock law \eqref{marks:raw}. Conditional
on \(S\), a specified three-site path contributes a retained leaf
with probability \((1-\tau)^2\), and for any clock value \(s\)
we have
\[
 \PP(\mathfrak t_u=s\mid S,\,\mathfrak t_z=\mathfrak t_v=\varnothing)
  =\frac{\nu(s)(1-\tau)^2}{(1-\tau)^2}=\nu(s).
\]
In fact an atom of \(\mathscr H_{\rm a}\) fixes \(S\) and precisely
the readings on \(S\setminus\mathcal J\). Whether a leaf is retained
is determined by those readings. On each such atom,
\[
 \PP(\mathfrak t_i=s_i\text{ for }i\in\mathcal J\mid
               \mathscr H_{\rm a})
    =\prod_{i\in\mathcal J}\nu(s_i).
\]
A hidden change at an anchor therefore changes only its own true
sign. The singleton density follows from
\(0\le1-(1-p_*)^{2d}\le2dp_*\) and \(z_0=O(T_0)\),
\[
 \PP(i\in\mathcal I)=p_*(1-p_*)^{2d}
     =p\big(1+O(d^{-3/10}+T_0)\big).
\]

\subsection{Conflicts and the conditional graph}

We use the geographic neighborhoods
\begin{equation}\label{marks:geometry}
 \beta=d^{-100},\quad
 R_n^{\mathrm{mark}}=\left\lfloor\frac{T_n^{-\beta/d}-1}{2}\right\rfloor,
 \qquad \mathcal N_n(i)=B_{40}(i)\cup Q_{R_n^{\mathrm{mark}}}(i).
\end{equation}
These neighborhoods are symmetric, increasing in \(n\), and satisfy
\[
 |\mathcal N_n(i)|\le\sum_{k=0}^{40}(2d)^k+
                    (2R_n^{\mathrm{mark}}+1)^d
              \le\ct d^{40}+T_n^{-\beta}.
\]
Here the fixed ball uses graph distance and the variable cube
uses maximum coordinate distance.

On \(\mathcal J\times\{0,\ldots,m-1\}\) join distinct labels
\((i,n),(j,l)\) if \(j\in\mathcal N_{\min(n,l)}(i)\).
In particular all labels of a site form a clique.  In this graph
consider the raw labels
\(\mathfrak D_{\mathcal J}=\mathfrak D_{\rm raw}
\cap(\mathcal J\times\{0,\ldots,m-1\})\).
Make one preliminary observation, recording the set
\begin{equation}\label{marks:conflicts}
 \mathfrak C=\{u\in\mathfrak D_{\mathcal J}:
            u\text{ has a neighbor in }\mathfrak D_{\mathcal J}\}.
\end{equation}
This records the \emph{times} as well as the sites of all conflict
endpoints.  Denote their sites by \(C_{\rm site}\).  Delete all labels
at these sites, and all labels adjacent to a recorded endpoint.
Call the induced graph on the remaining labels \(\Gamma_0\) and put
\(\mathfrak D=\mathfrak D_{\mathcal J}\setminus\mathfrak C\).
Each endpoint is known to have \(X_i=1\).  On all other anchors,
\[
 X_i=\sigma_i(-1)^{\ind_{\{\exists\,l:\ (i,l)\in\mathfrak D\}}},
 \qquad \sigma_i=-1 .
\]
In particular, each anchor of \(B_{40}(C_{\rm site})\) outside
\(C_{\rm site}\) is known to have no mark, since a mark there would
itself be a conflict endpoint.  These forced answers require no
further observation.  All distinct sites with marks in
\(\mathfrak D\) have graph distance greater than \(40\).
This separation applies to \(\mathfrak D\) alone.  The endpoint
corrections and known changes on passive components have their own
initial count.

Write \(\mathscr H\) for the information available at a given stage,
including disclosed auxiliary choices. If \(\mathscr H_{j-1}\)
is the history after the previous answer, \(\mathscr U_j\) is the
new auxiliary information for choosing the next query and \(A_j\)
is its answer, the two stages of observation are
\[
 \mathscr H_{j-1}\subseteq
 \mathscr H_{j-}=\mathscr H_{j-1}\vee\mathscr U_j
 \subseteq\mathscr H_j=\mathscr H_{j-}\vee\sigma(A_j).
\]
The query must be \(\mathscr H_{j-}\)-measurable. Conditional on
\(\mathscr H_{j-1}\) the auxiliary choice is independent of all
remaining marks. For instance a permutation may be generated one
entry at a time by uniform choices among the unused entries.
Undisclosed tails are then uniform given the history. All assertions
below apply on histories of positive probability.

\begin{lemma}\label{marks:graph}
At the end of the preliminary observation the conditional law on
\(\Gamma_0\) is
\begin{equation}\label{marks:posterior}
 \PP(\mathfrak D=D'\mid\mathscr H)
  =\frac{\ind_{\{D'\ \mathrm{independent\ in}\ \Gamma_0\}}
              \prod_{(i,l)\in D'}\mathfrak w_l}
          {\displaystyle\sum_{D''\ \mathrm{independent\ in}\ \Gamma_0}
                  \ \prod_{(i,l)\in D''}\mathfrak w_l}.
\end{equation}
Allow adaptive sequences of the following queries.
\begin{enumerate}[label=\textnormal{(\roman*)},itemsep=2pt]
\item Test the presence of a particular label.
\item Reveal a full site, meaning its occupied label if any, or the
      absence of all its labels.
\item For two distinct sites test whether both have a remaining
      occupied label. On a positive answer reveal both labels.
\end{enumerate}
After each such operation the conditional law of the remaining
unknown labels is the independent-set law with the original weights
on the residual graph. An absent label is deleted. An occupied label is recorded and
deleted along with its neighbors. A negative pair answer inserts
all edges between the two sets of remaining labels. For any list
\(L\) of distinct remaining labels fixed by the history,
\begin{equation}\label{marks:deletion}
          \PP(L\subseteq\mathfrak D\mid\mathscr H)
                         \le \prod_{(i,n)\in L}\mathfrak w_n .
\end{equation}
For a prescribed list of distinct raw labels the same upper
bound holds without conditioning on their discovery.
\end{lemma}

\begin{proof}
Fix the data before \eqref{marks:conflicts} and a possible record
\(\mathfrak C=C'\).  Each element of \(C'\) has a neighbor in
\(C'\).  The raw sets giving exactly this record are precisely
\(C'\cup D'\) with \(D'\) independent in the resulting \(\Gamma_0\).
Indeed any extra occupied neighbor of \(C'\), or any further
occupied edge, would have contributed additional endpoints.
Conversely each such union retains all the conflicts within \(C'\)
and creates no others.  By \eqref{marks:raw} the probability of
such a set on the anchors before this observation is
\[
 (1+z_0)^{-|\mathcal J|}
   \prod_{(i,l)\in C'}\mathfrak w_l
   \prod_{(j,r)\in D'}\mathfrak w_r.
\]
For a residual label graph \(\Gamma\) write
\[
 \mathscr W(F)=\prod_{(i,l)\in F}\mathfrak w_l,\qquad
 Z(\Gamma)=\sum_{F\ \mathrm{independent\ in}\ \Gamma}\mathscr W(F).
\]
The empty set has weight one. In particular the conditional
probability of the record \(C'\) given \(\mathscr H_{\rm a}\) is
\((1+z_0)^{-|\mathcal J|} \mathscr W(C') Z(\Gamma_0)\).
Division gives \eqref{marks:posterior}. Averaging over all
possible records preserves \eqref{marks:true}.

For the induction, let \(\Gamma\) be the graph before a query and
\(D_{\rm rem}\) its unknown occupied set. The law of \(D_{\rm rem}\)
is unchanged on passing from \(\mathscr H_{j-1}\) to
\(\mathscr H_{j-}\). For an independent set \(F\) of required
occupations denote by \(N_\Gamma[F]\) the union of \(F\) and its
neighbors. If a disjoint set \(E\) of labels is required empty,
the residual graph is \(\Gamma'=\Gamma\setminus(E\cup N_\Gamma[F])\).
Let \(\mathcal A=\{F\subseteq D_{\rm rem},\,D_{\rm rem}\cap E=\varnothing\}\).
For any independent set \(D'\) of \(\Gamma'\),
\[
 \begin{aligned}
 \PP(\mathcal A\mid\mathscr H_{j-})
   &=\frac{\mathscr W(F) Z(\Gamma')}{Z(\Gamma)},\\
 \PP(D_{\rm rem}\setminus F=D'\mid\mathscr H_{j-},\mathcal A)
   &=\frac{\mathscr W(D')}{Z(\Gamma')}.
 \end{aligned}
\]
Indeed every compatible completion has the form \(F\cup D'\)
and weight \(\mathscr W(F)\mathscr W(D')\). A one-label test uses either
\(F=\{u\}\) or \(E=\{u\}\), with the other set empty.
For a full read at \(i\), write \(L_i\) for the current label
list. Its empty answer has probability
\(Z(\Gamma\setminus L_i)/Z(\Gamma)\), and the answer \(u\in L_i\)
has probability
\(\mathfrak w_{l(u)}Z(\Gamma\setminus N_\Gamma[\{u\}])/Z(\Gamma)\),
where \(l(u)\) is the time of \(u\). All other labels at \(i\)
are excluded by the clique.

A positive pair answer gives a specified compatible pair
\(F=\{u,v\}\), one label from each list. The probability of
this particular answer is \(\mathscr W(F)Z(\Gamma\setminus N_\Gamma[F])
/Z(\Gamma)\). For a negative pair answer let \(\Gamma^+\)
be obtained by joining every label in one list to every label in
the other. Its independent sets are precisely the configurations
giving that answer. Hence
\[
 \begin{aligned}
 \PP(A_j\ \text{negative}\mid\mathscr H_{j-})
    &=Z(\Gamma^+)/Z(\Gamma),\\
 \PP(D_{\rm rem}=D'\mid\mathscr H_{j-},\,A_j\ \text{negative})
    &=\frac{\ind_{\{D'\ \mathrm{independent\ in}\ \Gamma^+\}}\mathscr W(D')}
            {Z(\Gamma^+)} .
 \end{aligned}
\]
This proves the induction and also gives the deletion estimate.
For a compatible \(L\) take \(F=L\) and \(E=\varnothing\)
and use \(Z(\Gamma\setminus N_\Gamma[L])\le Z(\Gamma)\).
An incompatible list has zero probability. For prescribed raw
labels at distinct sites, before any clock observations,
\[
 \PP(L\subseteq\mathfrak D_{\rm raw}\mid S)
   =\prod_{(i,l)\in L}\ind_{\{i\in S\}}\frac{\mathfrak w_l}{1+z_0}
   \le \mathscr W(L).
\]
The bound persists upon averaging over \(S\). Two distinct raw
labels at the same site are incompatible.
\end{proof}

Conditional on the history \(\mathscr H\) before a pair answer,
for lists \(L_i,L_j\) starting no earlier than \(n\), the clique
property and \eqref{marks:deletion} give
\[
 \begin{aligned}
 \PP(\text{positive pair answer}\mid\mathscr H)
 &\le\sum_{u\in L_i}\sum_{v\in L_j}\mathfrak w_{l(u)}\mathfrak w_{l(v)}
 \le\left(\sum_{l\ge n}\mathfrak w_l\right)^2=z_n^2 .
 \end{aligned}
\]
Denote by \(H_0\) the
graph on sites recording negative pair tests. The edge remains in
the record when one endpoint leaves the residual graph. We call
these the additional edges and \(H_0(i)\) the additional neighbors
of \(i\). We use the bounds
\begin{equation}\label{marks:table}
  \max_i |H_0(i)|\le d^{400},\qquad
 \max_{i,j:\,j\in H_0(i)}\dist_\infty(i,j)\le T_0^{-3}.
\end{equation}
These bounds restrict the tests performed. A numerical correlation
alone does not justify an additional exclusion. We insert an edge
only after a negative pair answer.
The preliminary observation \eqref{marks:conflicts} initializes an
induced subgraph of the geographic graph.  It inserts no additional
edges and the table \(H_0\) starts empty.

\subsection{Accuracy of the conditional mean}

We call an anchor fully read once its raw mark, or the absence
of such a mark, is known. An anchor still awaiting this information
is undecided. In all subsequent queries the marks under consideration
belong to \(\mathfrak D\).

\begin{lemma}\label{marks:prob}
Fix a history as in Lemma~\ref{marks:graph} with the additional
degree bound above. Suppose no remaining label anywhere has time
less than \(n\). At an anchor \(i\) with no known raw mark,
suppose the available times form a subset of \(\{j_i,\ldots,m-1\}\)
with \(n\le j_i\le m\). This includes the empty suffix when \(j_i=m\).
Denote the missing weight by
\(a_i=z_{j_i}-\sum_{l\ \mathrm{available}}\mathfrak w_l\).
For a subset \(L\) of the available times fixed by \(\mathscr H\) write
\(w(L)=\sum_{l\in L}\mathfrak w_l\). Given \(\mathscr H\) and
the remaining labels at every \emph{other} site, let \(p_L\) be
the conditional probability of a mark in \(L\). With \(\E_*\)
denoting expectation given \(\mathscr H\) alone,
\begin{equation}\label{marks:probability}
 0\le p_L\le w(L),\qquad
 \E_*\left|p_L-\frac{w(L)}{1+z_{j_i}}\right|
    \le \ct w(L)\big(d^{400}T_n+T_n^{1-\beta}+a_i\big).
\end{equation}
For the entire available list the conditional \(L^1\) error
relative to \(z_{j_i}/(1+z_{j_i})\) is at most
\(a_i+\ct z_{j_i}(d^{400}T_n+T_n^{1-\beta})\).
\end{lemma}

\begin{proof}
For an available time \(l\) let \(B_l\) be the event that some
occupied label at another site blocks \((i,l)\). This event concerns
the marks outside \(i\). Since each additional neighbor has
remaining weight at most \(z_n\), the union bound and
\eqref{marks:deletion} give
\[
 \begin{aligned}
 \PP(B_l\mid\mathscr H)
 &\le d^{400}z_n+
      \sum_{r=n}^{m-1}|\mathcal N_{\min(l,r)}(i)|\,\mathfrak w_r\\
 &\le (d^{400}+\ct d^{40})z_n+
                 \ct\sum_{r=n}^{m-1}T_r^{-\beta}(T_r-T_{r+1})\\
 &\le \ct d^{400}T_n+\ct\int_{T_m}^{T_n} x^{-\beta}\,\dd x
 \le \ct(d^{400}T_n+T_n^{1-\beta})=:\epsilon_n .
 \end{aligned}
\]
Here \(T_{\min(l,r)}^{-\beta}\le T_r^{-\beta}\), and
\(x^{-\beta}\ge T_r^{-\beta}\) on \([T_{r+1},T_r]\).
The integral is at most \(T_n^{1-\beta}/(1-\beta)\), with
\(1/(1-\beta)\le2\).
For available times \(L\), let
\(s_L=\sum_{l\in L}\mathfrak w_l\ind_{B_l^c}\), and let \(s\)
be the corresponding sum over the whole available list. With the
other sites specified, only these unblocked options and the empty
choice of weight one remain. Consequently
\[
 \begin{aligned}
 p_L&=\frac{s_L}{1+s},\qquad 0\le p_L\le w(L),\\
 \E_*(w(L)-s_L)
    &=\sum_{l\in L}\mathfrak w_l\PP(B_l\mid\mathscr H)
      \le w(L)\epsilon_n,\\
 \E_*(z_{j_i}-s)
    &=a_i+\sum_{l\ \mathrm{available}}\mathfrak w_l
                       \PP(B_l\mid\mathscr H)
      \le a_i+z_{j_i}\epsilon_n .
 \end{aligned}
\]
Splitting the difference according to
\[
 \frac{s_L}{1+s}-\frac{w(L)}{1+z_{j_i}}
 =\frac{s_L-w(L)}{1+s}
    +\frac{w(L)(z_{j_i}-s)}{(1+s)(1+z_{j_i})}
\]
gives
\[
 \E_*\left|\frac{s_L}{1+s}-\frac{w(L)}{1+z_{j_i}}\right|
 \le \E_*(w(L)-s_L)+ w(L)\E_*(z_{j_i}-s)
 \le w(L)(2\epsilon_n+a_i),
\]
which proves \eqref{marks:probability}. For the whole list use
\(0\le z_{j_i}/(1+z_{j_i})-s/(1+s)\le z_{j_i}-s\).
\end{proof}

At an undecided anchor the initial physical report is
\(\sigma_i\mathfrak v_0=-\mathfrak v_0\). During screening after
the preliminary observation, the only queries are full reads and
pair tests. We also need the analogue of the physical report at
different variances. For \(T=T_0\) and \(T_m\le\rho\le T\) we
approximate \(\Xi_i^\rho=\sqrt{1-\rho}\,X_i\) by
\begin{equation}\label{marks:initialreport}
 \mu_i^{(\rho)}=
 \begin{cases}
  \sigma_i \mathfrak v_0\sqrt{1-\rho}/\mathfrak v_m,&\text{if the site is undecided},\\
  \Xi_i^\rho,&\text{if the site has been read in full}.
 \end{cases}
\end{equation}
At \(\rho=T_m\) the undecided value is exactly the physical one.
On observing an occupied label at \(i\) we also read all undecided
neighbors in \(B_{40}(i)\cup H_0(i)\), since their labels are forced
absent.  The same short-range rule was imposed at the preliminary
observation, with the actual signs recorded at all conflict
endpoints.  A deletion on another still undecided site \(j\) due
to an observed mark \((i,l)\), including an endpoint, can affect time
\(r\) only if \(j\in Q_{R_{\min(l,r)}^{\mathrm{mark}}}(i)\).
For \(j\notin B_{40}(i)\) this implies
\begin{equation}\label{marks:remote}
 \min\big(\log(1/T_l),\log(1/T_r)\big)
      \ge d^{101}\log 3>d^{40}\log(1/T_0).
\end{equation}
Indeed a nonzero radius requires
\(3\le 2R_{\min(l,r)}^{\rm mark}+1
   \le T_{\min(l,r)}^{-1/d^{101}}\).
Also \(d^{101}\log3>d^{40}A\log d\) for large \(d\).
For clarity, given \(i,j\) with \(j\notin H_0(i)\cup B_{40}(i)\),
let \(s_{ij}=\min\{s:j\in Q_{R_s^{\rm mark}}(i)\}\), with
minimum \(\infty\) for an empty set. The set of times at \(j\)
excluded by \((i,l)\) is
\[
 \{r<m:s_{ij}\le\min(l,r)\}
  =\begin{cases}
     [s_{ij},m)\cap\Z,&s_{ij}\le l,\\
     \varnothing,&s_{ij}>l.
    \end{cases}
\]
Every deletion on a still undecided site therefore lies in the
same terminal segment \(\{r:T_r<T_0^{d^{40}}\}\). Negative pair
answers delete no labels. If \(r_0\) is the first index in this
segment, or \(m\) when it is empty, then throughout screening
\(j_i=0\) and
\[
  a_i\le\sum_{r_0\le r<m}\mathfrak w_r
        =z_{r_0}\le\ct T_0^{d^{40}}\le\ct T^2 .
\]
There is no factor counting the number of sources.

Let \(\bar\mu_i,V_i\) be the conditional mean and variance of
\(\Xi_i^\rho\) given also all labels at the other sites. If \(p_i^{\rm rev}\)
denotes the resulting conditional probability of a reversal then
\(p_i^{\rm rev}\le z_0\) at an undecided site. For such a site
\((1-z_0)/(1+z_0)=\mathfrak v_0/\mathfrak v_m\), and Lemma~\ref{marks:prob} gives
\begin{equation}\label{marks:init}
 \begin{aligned}
  V_i&\le\ct T,\qquad |\bar\mu_i-\mu_i^{(\rho)}|\le\ct T,\\
  \E_*|\bar\mu_i-\mu_i^{(\rho)}|
  &\le 2a_i+\ct z_0(d^{400}T+T^{1-\beta})\le\ct T^{7/4}.
 \end{aligned}
\end{equation}
Indeed at an undecided site,
\[
 V_i=4(1-\rho)p_i^{\rm rev}(1-p_i^{\rm rev}),\qquad
 |\bar\mu_i-\mu_i^{(\rho)}|
    =2\sqrt{1-\rho}\left|p_i^{\rm rev}-\frac{z_0}{1+z_0}\right|.
\]
Since \(T=d^{-A}\), the error in the second line of
\eqref{marks:init}, divided by \(T^{7/4}\), is bounded by
\[
 \ct\left(T^{1/4}+d^{400}T^{1/4}+T^{1/4-\beta}\right)
 =\ct\left(d^{-A/4}+d^{400-A/4}+d^{-A(1/4-\beta)}\right).
\]
This tends to zero as \(d\to\infty\). At a fully read site the
variance and both errors vanish, and we take \(a_i=0\) in
\eqref{marks:init}.

More generally, suppose all remaining times are at least \(n\).
Changing just the choice at \(i\ne j\) can alter the conditional
law at \(j\), given all other sites, by at most
\begin{equation}\label{marks:influence}
 c_{ji}=\ct\left(z_n\ind_{\{i\in H_0(j)\}}
       +\sum_{l\ge n}\mathfrak w_l\ind_{\{i\in\mathcal N_l(j)\}}\right)
\end{equation}
in total variation. To see this, keep all choices except the one
at \(i\) fixed outside \(j\), and denote the two possible vectors
of available weights at \(j\) by \(u,u'\). Each vector includes
the mass one of the empty choice. If \(s=\|u\|_1\) and
\(s'=\|u'\|_1\), then
\[
 \begin{aligned}
 \left\|u/s-u'/s'\right\|_1
 &\le s^{-1}(\|u-u'\|_1+|s'-s|)\le 2\|u-u'\|_1,\\
 \|u-u'\|_1
 &\le z_n\ind_{\{i\in H_0(j)\}}
     +\sum_{l\ge n}\mathfrak w_l\ind_{\{i\in\mathcal N_l(j)\}}.
 \end{aligned}
\]
Indeed a change at \(i\) due to a geographic edge can affect
\((j,l)\) only if \(i\in\mathcal N_l(j)\). With \(c_{jj}=0\)
the resulting majorant is symmetric. The neighborhood bound
and the preceding integral estimate give
\[
 \begin{aligned}
 \sup_j\sum_i c_{ji}
 &\le\ct\left(d^{400}T_n+
         \sum_{l\ge n}\mathfrak w_l T_l^{-\beta}\right)\\
 &\le\ct T_n^{7/8}
    \left(d^{400-A/8}+d^{-A(1/8-\beta)}\right)
 \le\ct T_n^{7/8}.
 \end{aligned}
\]
The estimates allow arbitrary preliminary deletions from the lists.
For \(s\ge\max(40,T_0^{-3})\),
\[
 \sum_{i:\dist_\infty(i,j)>s}c_{ji}
 \le\ct\sum_{T_l\le(1+2s)^{-d/\beta}}\mathfrak w_l T_l^{-\beta}
 \le\ct(1+2s)^{-d(1-\beta)/\beta}.
\]
The first bound uses the integer radius in \eqref{marks:geometry}.
The second follows by the same integral as in Lemma~\ref{marks:prob}.

\subsection{Information and numerical values}

The status rules here concern the anchors \(\mathcal J\).
Write \(J\) for the active anchors, and use \(U\) and \(B_{\fr}\)
for the installed and frozen pending sets, respectively.  Thus
\[
 \mathcal J=J\sqcup (U\cap\mathcal J)\sqcup(B_{\fr}\cap\mathcal J)
\]
after initialization.  Passive sites have known true values and
require no clock slots, irrespective of their numerical status.
\begin{itemize}
\item On \(J\) the active sites satisfy
\eqref{algebra:cavity} at each completed update.
\item Anchors installed on \(U\) in report coordinates use
\(\mu_i=X_i \mathfrak v_m\), with the cavity used at installation. Their
numerical diagonal never changes.
\item The anchors in \(B_{\fr}\) are frozen pending installation.
They keep an earlier numerical diagonal even when more is learned
about the true sign. A frozen site may be fully read or undecided.
\end{itemize}
No site returns to \(J\) after leaving it. During the passage
from \(T_n\) to \(T_{n+1}\), called an ordinary layer, each
undecided site receives one opportunity, called its slot, to test
the single label \(n\). An already deleted label counts as a
negative answer. The slot of a fully read site is skipped. If a
site is frozen during the layer, any outstanding information slot
is retained and a slot already used is never repeated. The times
of the slots use only the current history and the auxiliary choices.

We require that at the start of each ordinary layer every active
site have all labels from \(n\) to \(m-1\) still on the residual
graph. An available label in this sense may be blocked by a mark
yet to be observed. For a newly discovered mark \((i,l)\) define
the affected set
\begin{equation}\label{marks:recipients}
             F_l(i)=\mathcal N_l(i)\cup H_0(i).
\end{equation}
Every label deleted at another site by this observation belongs
to a site in \(F_l(i)\). We use the following rules.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose that an ordinary slot has a positive answer, which
we call a hit. Then \(l=n\), so every remaining label of every
site in \(F_n(i)\setminus\{i\}\) is incompatible. All forced answers
are recorded. The affected active sites leave \(J\), including the
source if it is active. Each previously undecided neighbor has
true sign \(\sigma_j\). Previously resolved sites keep their known
answers.
\item A hit at a pending site leaves its own numerical diagonal
unchanged. Its affected active sites enter \(B_{\fr}\), fully read,
keeping the values after any common temporary correction in that
batch of slots. A hit at an active site first changes the report
to \(-\sigma_i \mathfrak v_{n+1}\), just as a miss changes it to
\(\sigma_i \mathfrak v_{n+1}\). After the temporary correction, the affected
active group is either installed or frozen at its temporary values.
\item At a layer boundary we can also attempt to install a group of
pending sites, an operation called protection. A full query at that
time can disclose \(l>n\). It forces all unresolved additional
neighbors and all unresolved sites of
\(\mathcal N_n(i)\setminus\{i\}\) to be empty. A more distant site
in \(F_l(i)\) might still have a mark at an earlier time. All
affected active sites are therefore added to the list for full
observation, in an order determined by the history, and the list
is enlarged on each new occupied answer. Approval installs the
pending group and all the active sites read in the trial. If the
trial fails or admission is refused, every active site read and
every outstanding active nominee is frozen at its pretrial diagonal.
The history keeps every observed answer and deletion. The affected
pending sites can remain undecided and keep their information slots.
\end{enumerate}
A numerical test may also remove an active site with no change
of its diagonal. To check that the observations preserve the required
lists, let \(L_i\) now denote the available times at \(i\). Outside
the internal steps of a trial or batch we claim
\[
 \begin{aligned}
 &L_i=[j_i,m)\cap\Z,\quad j_i\in\{n,n+1\}
       &&\text{for each active site},\\
 &L_i\subseteq[j_i,m)\cap\Z
       &&\text{for each undecided pending site},
 \end{aligned}
\]
where \(j_i\) is the first unprocessed time of that site. At
initialization, sites affected by a deletion of very late labels are
removed from the active set if still unprocessed. A negative answer
at an ordinary slot removes \(n\) alone and advances \(j_i\) to
\(n+1\). If another answer deletes any time at \(i\), then \(i\)
is either already outside \(J\) or leaves \(J\) under the rules
above. This includes outstanding nominees at a failed trial.
Thus the first equality persists on the active set and the
inclusion suffices elsewhere. Since each outstanding slot is used
even after freezing, every undecided site at arrival at \(T_{n+1}\)
has \(L_i\subseteq[n+1,m)\). Induction gives exhaustion at \(T_m\).
At that time every surviving active site has \(X_i=\sigma_i=-1\),
since discovery of a reversal would have removed it. Throughout,
the numerical status is measurable with respect to the information
already acquired.

\begin{lemma}\label{marks:clock}
Let \(T=T_n\) and condition on the history just before an
active site's ordinary slot. Define
\[
 \mu_i=\sigma_i \mathfrak v_n,\qquad
 \mu_i'=\sigma_i \mathfrak v_{n+1}(1-2\ind_{\{(i,n)\in\mathfrak D\}}),
 \qquad\Delta_i=\mu_i'-\mu_i .
\]
The hit probability is at most \(\mathfrak w_n\), and
\begin{equation}\label{marks:moments}
 |\E_*\Delta_i|+|\E_*\Delta_i^2-(1-q)T|\le\ct T^{15/8},
     \qquad \E_*|\Delta_i|^k\le\ct_k T\quad(k\ge1).
\end{equation}
For a full query at an anchor with no known raw mark and
intact suffix starting at \(n\le j_i\le m\), suppose every remaining time on the graph is at
least \(n\). Then \eqref{marks:moments} holds with
\(\mu_i=\sigma_i \mathfrak v_{j_i},\ \mu_i'=X_i \mathfrak v_m\) and \(T_{j_i}-T_m\)
in place of \((1-q)T\). Even for a shortened suffix the reversal
probability is at most \(z_{j_i}\) and the absolute moment bound
still holds.
\end{lemma}

\begin{proof}
For an ordinary slot the comparison probability and its difference
from the centering probability are
\begin{align*}
 \frac{\mathfrak w_n}{1+z_n}
   &=\frac{\mathfrak v_{n+1}-\mathfrak v_n}{\mathfrak v_m+\mathfrak v_{n+1}},\\
 \frac{\mathfrak v_{n+1}-\mathfrak v_n}{2\mathfrak v_{n+1}}-\frac{\mathfrak w_n}{1+z_n}
   &=\frac{(\mathfrak v_{n+1}-\mathfrak v_n)(\mathfrak v_m-\mathfrak v_{n+1})}
           {2\mathfrak v_{n+1}(\mathfrak v_m+\mathfrak v_{n+1})}=O(T^2).
\end{align*}
For the full query the comparison probability is
\[
 \frac{z_{j_i}}{1+z_{j_i}}
   =\frac{\mathfrak v_m-\mathfrak v_{j_i}}{2\mathfrak v_m}.
\]
In either case write the old report as \(\sigma_i v\) and the new
one as \(\sigma_i v'(1-2I_i)\), with \(I_i\) the indicator of the
occupied answer. Conditional on the history at selection,
\[
 \pi=\E_* I_i=\E_* p_L,\qquad
 \E_*\Delta_i=2\sigma_i v'\left(\frac{v'-v}{2v'}-\pi\right),
\]
where \(L\) is \(\{n\}\) or the full suffix, respectively.
With \(a_i=0\), the tower property and \eqref{marks:probability}
yield
\[
 \begin{aligned}
 \left|\pi-\frac{w(L)}{1+z_{j_i}}\right|
 &\le\E_*\left|p_L-\frac{w(L)}{1+z_{j_i}}\right|
 \le\ct T(d^{400}T+T^{1-\beta}),\\
 \frac{T(d^{400}T+T^{1-\beta})}{T^{15/8}}
 &=d^{400}T^{1/8}+T^{1/8-\beta}\\
 &\le d^{400-A/8}+d^{-A(1/8-\beta)}.
 \end{aligned}
\]
Here \(j_i=n\) in the ordinary case. Since \(A=10^{14}\) and
\(\beta=d^{-100}\), the last line is uniformly bounded, and
the additional \(O(T^2)\) error for an ordinary slot is smaller
than \(T^{15/8}\) in order. Squaring the new report gives
\[
 \begin{aligned}
 \E_*\Delta_i^2
  &=(v')^2-v^2-2\mu_i\E_*\Delta_i,\\
 (v')^2-v^2
  &=\begin{cases}
       (1-q)T,&\text{ordinary slot},\\
       T_{j_i}-T_m,&\text{full query}.
     \end{cases}
 \end{aligned}
\]
For any subset of the suffix, including after deletions, we
still have \(\pi\le w(L)\le z_{j_i}\lesssim T\) by
\eqref{marks:deletion}. Thus
\[
 \E_*|\Delta_i|^k=(1-\pi)|v'-v|^k+\pi(v'+v)^k
                \le\ct_k(T^k+T)\le\ct_k T .
 \qedhere
\]
\end{proof}

One may disclose the choices and individual answers in other parts
of the same batch before applying Lemma~\ref{marks:clock} at \(i\).
This requires that, conditional on the earlier history, the choices
use independent auxiliary randomness across parts and that every
other selected center \(z\) lie outside \(F_n(i)\). Indeed a hit
at \(z\) deletes no label at \(i\), since
\(z\notin F_n(i)\) is equivalent to \(i\notin F_n(z)\), and a
miss deletes only the tested label. The reduced graph still has
the complete suffix at \(i\). Hence the estimates hold conditionally
on these disclosures, before any subsequent decision on installation.
Dependence among remaining marks through common neighbors is
allowed.

\subsection{Numbers and distances of affected sites}

\begin{lemma}\label{pending:offspring}
Between protection attempts, a pending site can create new pending
sites through its information slots only once. Those sites are fully
read and create no further sites by this rule. Through layer \(n\)
the family, including its origin, has size at most
\begin{equation}\label{marks:children}
 1+2d^{400}+T_n^{-\beta}\le T_n^{-.00024}
\end{equation}
and maximum-coordinate displacement at most
\(\max(40,T_0^{-3},T_n^{-\beta/d})\).
The expected number of sites affected by all ordinary hits in
layer \(n\), with multiplicity, conditional on the history at the
start of the layer, is at most
\[
        \ct V_{\vol}T_n(d^{400}+T_n^{-\beta}).
\]
\end{lemma}

\begin{proof}
A hit at \(i\) at time \(l\) resolves all its other labels. Since all remaining
times are at least the time of this hit, the same observation forces
all still unknown answers in \(F_l(i)\setminus\{i\}\), including
those at neighbors already past their slot. Each newly frozen
neighbor is therefore fully read and has no later slot at which to
create further sites. By \eqref{marks:geometry} and
\eqref{marks:table}, for \(l\le n\),
\[
 \begin{aligned}
 |F_l(i)|&\le d^{400}+\ct d^{40}+T_n^{-\beta},\\
 \max_{j\in F_l(i)}\dist_\infty(i,j)
   &\le\max(40,T_0^{-3},T_n^{-\beta/d}).
 \end{aligned}
\]
The family bound \eqref{marks:children} is uniform in the history, since
\[
 T_n^{.00024}(1+2d^{400}+T_n^{-\beta})
 \le 3d^{400-.00024 A}+d^{-A(.00024-\beta)}\le1 .
\]
For the expectation, denote the history at entry to the layer by
\(\mathscr H_{\rm in}\). Enumerate the actual queries, inserting
zero terms after termination up to \(V_{\vol}\) terms. Conditional
on \(\mathscr H_{j-}\), the number \(f_j\) of recipients of a
possible hit is fixed and its indicator \(I_j\) has mean at most
\(\mathfrak w_n\) by \eqref{marks:deletion}, also for a pending
source. Therefore
\[
 \begin{aligned}
 \E\left[\sum_j f_j I_j\mid\mathscr H_{\rm in}\right]
 &=\sum_j\E\left[f_j\E[I_j\mid\mathscr H_{j-}]
                      \mid\mathscr H_{\rm in}\right]\\
 &\le \ct V_{\vol}(d^{400}+T_n^{-\beta})\mathfrak w_n
 \le \ct V_{\vol} T_n(d^{400}+T_n^{-\beta}) .
 \end{aligned}
\]
\end{proof}

In a full trial at time \(n\), a label \(l\) with
\(T_l\ge T_n^{d^{40}}\) satisfies
\[
 2R_l^{\mathrm{mark}}+1
 \le T_l^{-1/d^{101}}\le T_n^{-1/d^{61}},\qquad
 (2R_l^{\mathrm{mark}}+1)^d\le T_n^{-1/d^{60}} .
\]
All the corresponding recipient sets lie in
\[
 H_0(i)\cup B_{40}(i)\cup
 Q_{\lfloor(T_n^{-1/d^{61}}-1)/2\rfloor}(i).
\]
Symmetry of this relation bounds both the number of recipients
per source and the number of possible sources per recipient by
\(\ct d^{400}+T_n^{-1/d^{60}}\le T_n^{-.00024}\).
Ordinary slots never involve a later time. At initialization
\(T_0^{-1/d^{61}}=\exp(A\log d/d^{61})\to1\), so for such labels
the radius \(R_l^{\mathrm{mark}}\) is zero for large \(d\).

\begin{lemma}\label{marks:late}
Let \(u_i=\log(1/T_i)\). If a full query at index \(n\) finds a mark
of time \(l\) with \(T_l<T_n^{d^{40}}\), assign it the index
\begin{equation}\label{marks:lateindex}
             t(l)=\max\{t:u_t\le u_l/d^{39}\}.
\end{equation}
Then \(t(l)\ge n\) and \(R_l^{\mathrm{mark}}\le T_{t(l)}^{-2/d^{61}}\).
For the preliminary observation of a conflict endpoint with a
remote deletion, use the same definition with \(n=0\), justified
by \eqref{marks:remote}.
For any \(k\) distinct prescribed sites, the unconditional probability that each
has a mark with the same specified \(t(l)=t\) is at most
\(T_t^{k d^{38}}\), including all possible discovery times at once.
\end{lemma}

\begin{proof}
The hypothesis implies \(u_l>d^{40}u_n\), so the maximum exists,
is at least \(n\), and satisfies
\(d^{39}u_t\le u_l<d^{39}(u_t+\log(1/q))\le 2d^{39}u_t\).
By \eqref{marks:geometry},
\(2R_l^{\mathrm{mark}}+1\le e^{u_l/d^{101}}\le
 T_t^{-2/d^{62}}\le T_t^{-2/d^{61}}\).
On the raw product space, before any sites or marks were
selected, \eqref{marks:raw} gives the simultaneous upper bound
\[
 \sum_{\substack{l_1,\ldots,l_k\\t(l_1)=\cdots=t(l_k)=t}}
       \prod_{j=1}^k\mathfrak w_{l_j}
 =\left(\sum_{l:t(l)=t}\mathfrak w_l\right)^k
 \le(\ct T_t^{d^{39}})^k\le T_t^{k d^{38}},
\]
where we sum only over times for which \eqref{marks:lateindex}
is defined. Indeed \(t(l)=t\) implies
\(T_l\le T_t^{d^{39}}\). Starting the telescoping sum at the
first such \(l\) gives a bound \(\ct T_t^{d^{39}}\), and
\(\ct T_t^{d^{39}-d^{38}}\le\ct d^{-A(d^{39}-d^{38})}\le1\).
\end{proof}

Upon this exceptional answer the trial may stop before the distant
nominees are queried. The numerical calculation can use the observed
sign, but the actual deletion still uses \(F_l(i)\). If at most
\(L\) queries are made after the preliminary observation, let
\(A_j\) denote the event of the first exceptional answer at query
\(j\) and let \(\mathscr H_{\rm in}\) be the history before the
trial. On a path with no \(j\)-th query take \(A_j=\varnothing\).
By \eqref{marks:deletion},
\[
 \begin{aligned}
 \PP\left(\bigcup_{j=1}^L A_j\mid \mathscr H_{\rm in}\right)
 &=\sum_{j=1}^L \E\big[\PP(A_j\mid\mathscr H_{j-})
                                  \mid\mathscr H_{\rm in}\big]\\
 &\le L\sum_{l:\,T_l<T_n^{d^{40}}}\mathfrak w_l
 \le\ct L T_n^{d^{40}} .
 \end{aligned}
\]
This conditional cost is separate from the unconditional
spatial estimate of Lemma~\ref{marks:late}.

\begin{corollary}\label{marks:radial}
For any distinct prescribed sites \(i_1,\ldots,i_k\), put \(r(i)=0\)
at sites without a raw mark and \(r(i)=R_l^{\mathrm{mark}}\) at a
raw mark of time \(l\).  If \(v_j\ge1\) are integers, then
\[
  \PP\{r(i_j)\ge v_j\text{ for all }j\}
       \le\prod_{j=1}^k\ct(2v_j+1)^{-d/\beta}.
\]
The same estimate holds on restricting to any subcollection of
the raw marks, including a subcollection selected by the procedure.
\end{corollary}
\begin{proof}
For \(v\ge1\), \(R_l^{\mathrm{mark}}\ge v\) implies
\(T_l\le(2v+1)^{-d/\beta}\). Applying the raw bound of
Lemma~\ref{marks:graph} before any observations gives
\[
 \PP\left(\bigcap_{j=1}^k\{r(i_j)\ge v_j\}\right)
 \le \prod_{j=1}^k\sum_{l:\, T_l\le(2v_j+1)^{-d/\beta}}\mathfrak w_l
 \le \prod_{j=1}^k\ct(2v_j+1)^{-d/\beta},
\]
since the sums telescope by \eqref{marks:weights}. Restricting
the set of marks decreases the radii pointwise, even for a
selection made after the observations.
\end{proof}

\subsection{Counting initial corrections and short lists}
\label{marks:counting}

We distinguish the known passive background from changes due to
its nonempty clocks. Let
\[
 P_{\rm flip}=\{i\in S\setminus\mathcal J:\mathfrak t_i\ne\varnothing\},
 \qquad
 P_{\rm small}=
  \bigcup_{\substack{C\text{ a component of }S,\ |C|\le3\\
                     C\cap P_{\rm flip}\ne\varnothing}} C .
\]
In particular \(P_{\rm small}\) contains every two-site component
with a reversal and every three-site component whose distinguished
leaf was excluded because one of the other two clocks was nonempty.
The latter components were read in full. Define
\begin{equation}\label{marks:costset}
\begin{aligned}
 \mathscr D_{\rm init}
   &=\big(\mathcal J\cap B_{40}(C_{\rm site})\big)
        \cup P_{\rm flip}\cup P_{\rm small},\\
 \widehat{\mathscr D}_{\rm init}
   &=B_{400}(C_{\rm site}\cup P_{\rm flip}).
\end{aligned}
\end{equation}
Here \(B_h(F)=\bigcup_{i\in F} B_h(i)\).
We have \(\mathscr D_{\rm init}\subseteq\widehat{\mathscr D}_{\rm init}\).
The enlarged set is a cover for probability estimates only.
Membership carries no instruction to query a clock, change a diagonal,
install a site or freeze it. The same cover allows any corrections
within graph distance \(400\) of the listed sources. Deletions of
remote final segments are counted separately by Lemma~\ref{marks:late}.

We also consider the following lists, specified just before each
answer, after the preliminary observation \eqref{marks:conflicts}.
Only new queries of undecided anchors contribute. For a full read
at \(i\) list \(B_{40}(i)\cup H_0(i)\), using the current table.
For a pair test list the union of these two sets at its endpoints.
Keep the list on an occupied answer to a full
read or a positive answer to a pair test. Include forced answers in
that operation. In a subsequent initial stretch of ordinary layers
without protections and with \(R_n^{\mathrm{mark}}=0\), keep \(F_n(i)\)
on any hit, including a hit at a pending site. Denote the union of
all lists so kept by \(\mathscr D_{\rm list}\). The stretch can
stop at any prefix. A rejected proposal still contributes its list.
There is at most one individual full read per undecided anchor and
one test per pair, and we use the permanent negative-pair table
\eqref{marks:table}. All decisions preceding an answer use only
the available history and independent auxiliary choices.

\begin{lemma}[Initial costs]\label{marks:cost}
Uniformly in \(m\), the period and the allowed adaptive rules,
\begin{equation}\label{marks:costmean}
  \E\big|\widehat{\mathscr D}_{\rm init}\cup\mathscr D_{\rm list}\big|
      =o_d(p)V_{\vol}.
\end{equation}
For fixed \(c_0>0\), a fixed integer \(0\le h\le10^{12}\) and
any \(k\) pairwise disjoint prescribed graph balls \(G_\alpha\)
of radius \(h\), we have
\begin{equation}\label{marks:costtail}
 \PP\left\{
   \big|G_\alpha\cap(\widehat{\mathscr D}_{\rm init}
                   \cup\mathscr D_{\rm list})\big|>c_0d^{470}
   \ \text{for every }\alpha
   \,\middle|\, S\right\}\le \exp(-k d^{65}).
\end{equation}
In particular the estimate holds at \(h=220904700000\).
The bounds allow the whole set \(\mathscr D_{\rm init}\) to be
charged to the short-count budget at initialization, including
its passive sites outside the anchors.
\end{lemma}

\begin{proof}
Write \(T=T_0\). At distinct sites \(i,j\), the chance of a given
pair of raw marks is
\[
 \PP\big((i,l),(j,r)\in\mathfrak D_{\rm raw}\big)
 =p_*^2\frac{\mathfrak w_l\mathfrak w_r}{(1+z_0)^2}
 =p^2\mathfrak w_l\mathfrak w_r .
\]
Summing over possible neighbors without imposing the anchor
restriction gives
\begin{align}
 \PP(i\in C_{\rm site})
 &\le p^2\sum_{l,r}\mathfrak w_l\mathfrak w_r
                   \big(\ct d^{40}+T_{\min(l,r)}^{-\beta}\big)
 \nonumber\\
 &\le\ct p^2(d^{40}T^2+T^{2-\beta}).
 \label{marks:conflictdensity}
\end{align}
In the second term we used
\[
 \sum_{l,r}\mathfrak w_l\mathfrak w_r T_{\min(l,r)}^{-\beta}
 \le z_0\sum_{r=0}^{m-1}\mathfrak w_r T_r^{-\beta}
 \le \ct T\int_0^T x^{-\beta}\,\dd x\le\ct T^{2-\beta}.
\]
Every site of \(P_{\rm flip}\) belongs to \(S\), has an \(S\)-neighbor
and has a nonempty clock. Consequently
\[
 \PP(i\in P_{\rm flip})\le p_*\tau\big(1-(1-p_*)^{2d}\big)
                      \le \ct d p^2 T.
\]
For a prescribed set of \(s\) vertices the chance that all are
candidates and at least one clock is nonempty is
\(p_*^s(1-(1-\tau)^s)\le s p_*^s\tau\).
There are at most \(2d\) edges containing \(i\) and at most
\(3(2d)^2\) three-vertex paths containing \(i\), by choosing
its position on the path and the two directions. The respective
probabilities of a reversed pair and a discarded three-site
component at \(i\) are thus bounded by
\[
 2d\cdot 2p_*^2\tau\le\ct d p^2 T,\qquad
 3(2d)^2\cdot3p_*^3\tau\le\ct d^2p^3 T.
\]
Using \eqref{marks:conflictdensity} and the covering radius \(400\)
in \eqref{marks:costset} gives
\[
 \begin{aligned}
 \frac{\E|\widehat{\mathscr D}_{\rm init}|}{p V_{\vol}}
 &\le\ct d^{400}p(d^{40}T^2+T^{2-\beta}+dT)\\
 &\le\ct\big(d^{440-13/10-2A}
    +d^{400-13/10-A(2-\beta)}
    +d^{401-13/10-A}\big)=o_d(1).
 \end{aligned}
\]
These probabilities are taken before observing any clocks.

Each subsequent operation lists at most \(d^{401}\) sites for large
\(d\). Conditional on the history before its answer, the cost in
probability of keeping the list is at most \(z_0\) for an individual
full read, \(z_0^2\) for a pair query, and \(\mathfrak w_n\) for
an ordinary slot in layer \(n\), by \eqref{marks:deletion}.
Each site participates in at most \(d^{400}+1\) pair queries
since each negative answer adds a distinct permanent edge and
a positive answer ends participation. In each layer there is at
most one ordinary slot per site. Using the tower property at
each query and \(\sum_{n<m}\mathfrak w_n=z_0\), we obtain
\[
 \begin{aligned}
 \frac{\E|\mathscr D_{\rm list}|}{p V_{\vol}}
 &\le\frac{d^{401}}p\left(z_0+(d^{400}+1)z_0^2
                                   +\sum_{n<m}\mathfrak w_n\right)\\
 &\le\ct\big(d^{401+13/10-A}+d^{801+13/10-2A}\big)=o_d(1).
 \end{aligned}
\]
This proves \eqref{marks:costmean}.

For the local estimate set \(G=\bigcup_{\alpha=1}^kG_\alpha\) and
\[
 Y_0=|(C_{\rm site}\cup P_{\rm flip})\cap B_{400}(G)|.
\]
This variable is measurable at the end of the preliminary observation.
It is bounded by
\(\sum_{i\in S\cap B_{400}(G)}\ind_{\{\mathfrak t_i\ne\varnothing\}}\).
Conditional on \(S\) and before any observations these indicators
are independent Bernoulli variables of parameter \(\tau\).
Consequently
\begin{equation}\label{marks:prebudget}
 \begin{aligned}
 \E[\exp(Y_0)\mid S]
 &\le\big(1+(\exp(1)-1)\tau\big)^{|S\cap B_{400}(G)|}\\
 &\le\exp\big((\exp(1)-1)\tau|B_{400}(G)|\big)\\
 &\le\exp(\ct k d^{h+400}T).
 \end{aligned}
\end{equation}
Each such source covers at most \(d^{401}\) sites of \(G\).
No assumption on the separation of the raw conflict endpoints
was used.

Let \(Y_j\), \(j\ge1\), be the indicator of keeping a subsequent
list that meets \(G\). With the list and the query fixed, let \(v_j\)
be zero if the list misses \(G\), and otherwise use the appropriate
bound \(z_0,z_0^2\) or \(\mathfrak w_n\) above. In each batch first
disclose all selected positions and then the individual answers.
Each bound remains valid on the residual graph before that answer.
A fixed recipient in \(G\) has at most \(d^{401}\) possible sources
along an entire history. Indeed \(B_{40}\) is symmetric and the
table \(H_0\) records every negative edge permanently, even after
one of its endpoints has been read. The lists of a pair test use
the two current tables before its answer. Thus on every path
\begin{align*}
 \sum_{j\ge1}v_j
 &\le |G|d^{401}\big(2z_0+(d^{400}+1)z_0^2\big)\\
 &\le \ct k\big(d^{h+401-A}+d^{h+802-2A}\big)
 \le k d^{-A/2}.
\end{align*}
It remains to use this pathwise bound without taking random
probabilities outside conditional expectations. There is a
deterministic finite upper bound \(J_{\max}\) on the number
of queries. Extend stopped paths by zero indicators and zero
probabilities. Since \(v_j\) is \(\mathscr H_{j-}\)-measurable,
with \(c=\exp(1)-1\) we have
\[
 \begin{aligned}
 \E[\exp(Y_j-cv_j)\mid\mathscr H_{j-}]
 &=\exp(-cv_j)\big(1+c\,\E[Y_j\mid\mathscr H_{j-}]\big)\\
 &\le \exp(-cv_j)(1+cv_j)\le1 .
 \end{aligned}
\]
In particular \(Z_j=\exp(Y_0+\sum_{a=1}^j(Y_a-cv_a))\)
satisfies
\[
 \begin{aligned}
 \E[Z_j\mid\mathscr H_{j-1}]
 &=\E\big[Z_{j-1}\E[\exp(Y_j-cv_j)\mid\mathscr H_{j-}]
                                  \mid\mathscr H_{j-1}\big]\\
 &\le Z_{j-1}.
 \end{aligned}
\]
Since \(Y_0\) is known at time zero and
\(\sum_j v_j\le k d^{-A/2}\) on every path, \eqref{marks:prebudget}
yields
\[
 \begin{aligned}
 \E\left[\exp\Big(Y_0+\sum_{j\ge1}Y_j\Big)\,\middle|\, S\right]
 &\le\exp(c k d^{-A/2})\,\E[Z_{J_{\max}}\mid S]\\
 &\le\exp(c k d^{-A/2})\,\E[\exp(Y_0)\mid S]\\
 &\le\exp(\ct k d^{-A/2}).
 \end{aligned}
\]
On the event in \eqref{marks:costtail}, disjointness of the balls
and the covering bounds imply
\[
 c_0 k d^{470}<
 |G\cap(\widehat{\mathscr D}_{\rm init}\cup\mathscr D_{\rm list})|
 \le d^{401}\left(Y_0+\sum_{j\ge1}Y_j\right).
\]
The conditional probability of this event is therefore at most
\(\exp(-c_0 k d^{69}+\ct k d^{-A/2})\le\exp(-k d^{65})\)
by exponential Markov.
\end{proof}

This proof also accommodates ordinary layers with zero geographic
cube radius after a protection. Count only the original screening
lists and ordinary hits in \(\mathscr D_{\rm list}\).
Other observations can be inserted in the filtration with
\(Y_j=v_j=0\) if they preserve the residual graph law and add
no new edges to \(H_0\). Sites installed by protection require a
separate estimate. Finally, suppose each prescribed center may
move through graph distance at most a fixed \(L_*\), with all
admissible balls from distinct centers disjoint. Summing over
the possible centers gives the bound
\[
 (2d)^{(L_*+1)k}\exp(-k d^{65})
 =\exp\big(-k[d^{65}-(L_*+1)\log(2d)]\big)
 \le\exp(-k d^{64}).
\]

\section{The independent candidate field}\label{sec:dilute-seed}

We first keep the candidate field independent and integrate over all
colors that enter the operator. The hopping within a component may be
arbitrarily large. We invert that part exactly and expand the remaining
coupling in orthogonal coordinates on the product space. The number of
nonconstant factors in a coordinate defines its layer. A transition to
the next layer has a leading term with a common complex phase. The
phase will be important when we sum the contributions of paths that
agree far from their endpoints.

\subsection{The static estimates and the two heights}

\paragraph{Scale hierarchy guide.}
We work on \(\Lambda=(\Z/N\Z)^d\) with even \(N\ge d^2\).
All balls \(B_r(x)\) in this section are for nearest-neighbor
graph distance on \(\Lambda\), with the boundary included.
Write \(\mathcal A=A_{\adj}\) and put
\begin{equation}\label{sds:scales}
 \begin{split}
 p&=d^{-13/10},\quad D=d^2p,\quad
 \sigma^2=(8d^2-6d)p,\quad
 L_2=(\mathcal A^2-2d\,\Id)/\sigma,\quad \delta=d^{-3/20},\\
 &\hspace{18mm}e\in[11/20,3/5],\quad
 E=2d-(2d+\sigma e)/\lambda,\quad
 \lambda\ge\exp(d^{100}).
 \end{split}
\end{equation}
Among the points at distance two from \(x\), there are \(2d\) on a
single axis and \(4\binom d2\) on two axes. The respective entries
of \(L_2\) are \(1/\sigma\) and \(2/\sigma\), with all other entries
zero. Hence
\[
 p\sum_y L_2(x,y)^2
   =\frac{p}{\sigma^2}\left(2d+16\binom d2\right)=1,\qquad
 dp=\delta^2=d^{-3/10},\qquad D=d^{7/10}.
\]
The first correction to the diagonal will have order \(dp\).
Since \((dp)^2=d^{-3/5}\ll \sigma^{-1}\asymp d^{-7/20}\ll dp\),
only the linear term in \(dp\) has to be included in the center
at the precision of the theorem.

Fix \(A\ge2\) and \(H\ge0\) independently of the dimension. We use
\[
 T_0=d^{-A},\qquad 0\le t\le T_0,\qquad
 a=\frac{\lambda^2}{2\sigma},\qquad
 b=\frac a{\sqrt{1-t}},\qquad \eta_{\rm b}=d^{-A-H}.
\]
All uses here of the smallness of \(\lambda^{-1}\) relative to
the damping concern these fixed exponents.

Let \(S\) be an independent site field with density
\(p_*=p/(1-\tau)\), \(0\le\tau\le \ct T_0\).
Attach independent auxiliary colors \(\zeta_i\) of law
\(\nu=\operatorname{Ber}(\tau)\) to the sites. Only the color of
a candidate can be used. A color of one means a clock is present.
The sets \(\mathcal I,\mathcal T,\mathcal J\) are determined as follows.
Every one-site component of \(S\) belongs to \(\mathcal I\).
On each three-site component \(u,z,v\), in path order, choose the
leaf \(u\) by a fixed order of the directions from \(z\). Put
\(u\) in \(\mathcal T\) precisely when \(\zeta_z=\zeta_v=0\).
Use nearest-neighbor components throughout. Set
\(\mathcal J=\mathcal I\cup\mathcal T\), with \(r_i=1\) on
\(\mathcal I\) and \(r_i=2\) on \(\mathcal T\). No color at an
anchor in \(\mathcal J\) enters the operator. In particular the
inputs can be generated by revealing the two other colors of a triple
before deciding whether to read the color at its designated leaf.
Unused colors cause no conditioning of the clocks at anchors.

Write
\[
 \mathfrak m(z)=(-z+\sqrt{z^2-4})/2,\qquad
 g=-\overline{\mathfrak m(e)},\qquad c=1/g ,
\]
where \(\mathfrak m(z)\) is the branch with positive imaginary part in the
upper half-plane, extended by its boundary values. Thus \(g^2-eg+1=0\)
and \(|g|=1\). For a deterministic \(\widehat c\) in a fixed small
closed disk about \(c\) in the lower half-plane, use on the anchors
\[
 \mu=-\sqrt{1-T_0},\qquad
 \kappa_i=r_i\widehat c,\qquad
 y_i=\frac{b(1+\mu)\kappa_i}{\kappa_i+b(1-\mu)}.
\]
On \(S\setminus\mathcal J\) take \(y_i=2a\zeta_i-\ii\eta_{\rm b}\).
Off \(S\) take \(y_i=2a\). For \(H\ge 3\) the estimates also
allow adding \(\ii\eta_{\rm b}\) to \(y_u\) at every
\(u\in\mathcal T\), to compensate for the damping on the other
leaf under the change of basis below. We use the uncompensated
convention unless specified. Set
\(y_i^{[h]}=\Re y_i+\ii h\Im y_i\) for \(h=1,2\).
At the scaled energy the inverse in the original site coordinates is
\begin{equation}\label{sds:physical}
 F^{[h]}=\left(\frac{\lambda}{\sigma}
          ((2d-E)\Id-\mathcal A)+\diag y^{[h]}\right)^{-1}.
\end{equation}
One may also use the following modification in both matrices.
Count anchors as low and take the other low sites to be the
color-zero sites of \(S\setminus\mathcal J\). Remove the strong
hopping on the internal edges of each nearest-neighbor component
of these low sites of size greater than \(\lceil d^2\rceil\).
All estimates below hold for each choice. The damping in
\eqref{sds:physical} is applied before any change of basis.
On the anchors the inverse entries are unchanged by the congruence
whose column at \(u\in\mathcal T\) is \(\delta_u-\delta_v\) and
which rescales the known high sites. Indeed each anchor row of the
inverse change of basis is the original coordinate row.

For a matrix \(B\) we write \(|B|\) for its entrywise absolute value,
\(\|B\|\) for the Euclidean operator norm and \(P_L\) for coordinate
projection on a set \(L\). An assertion at a specified site has
\emph{arbitrary polynomial accuracy} if its failure probability is
at most \(d^{-P}\) for every prescribed \(P>0\), for sufficiently
large \(d\) depending on \(P\). This convention applies to each
deterministic choice of the parameters, uniformly in the bounds
specified here. It does not require simultaneous success over the
whole torus.

\begin{theorem}[Static estimates for the candidate field]
\label{thm:seed-static}
Define
\begin{equation}\label{sds:corrected}
 \alpha_*=\frac{p_*}{p}(1-2dp_*),\qquad
 g_*=\frac{e+\ii\sqrt{4\alpha_*-e^2}}{2\alpha_*}.
\end{equation}
For every fixed \(\xi>0\), the following estimates have arbitrary
polynomial accuracy at a specified site, at both heights.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Conditional on a specified anchor \(i\) of either type, whenever
the conditioning event has positive probability,
\begin{equation}\label{sds:diag}
   |F^{[h]}_{ii}-g_*/r_i|\le d^\xi/\sigma .
\end{equation}
In particular the error relative to \(g/r_i\) is at most \(d^{-.12}\)
for sufficiently large \(d\), by using a sufficiently small \(\xi\).
The estimates with right side \(\ct_{l,\xi}d^\xi/\sigma\) also hold
in every fixed conditional \(L^l\) norm.
\item For every fixed \(R\), on \(L=S\cap B_R(i)\),
\begin{equation}\label{sds:gram}
 \|P_L|F^{[h]}|P_L\|\le d^\xi,\qquad
 |F^{[h]}_{jk}|\le d^\xi/\sigma
 \quad(j,k\in L\text{ in distinct components of }S).
\end{equation}
In particular the second inequality holds for distinct anchors.
\item Suppose \(i\) is an anchor with candidate component \(P_i\).
Let \(\mathcal N_i\) consist of the anchors of the other candidate
components meeting \(\{y:\dist(y,P_i)=2\}\). On this entire space,
\begin{equation}\label{sds:star}
                 (\Im F^{[h]})_{\mathcal N_i,\mathcal N_i}
                    \succeq \tfrac15\Id .
\end{equation}
The probability assertion is conditional on the root type.
\end{enumerate}
In addition, for every fixed \(R,L'>0\) and a specified root,
column \(i\) of \(F^{[h]}\) restricted to \(B_R(i)\) can be
approximated in \(L^2\) of the product field, with Euclidean norm
in the positions, to error \(d^{-L'}\) by a function of the input
in a fixed ball about \(i\). The latter radius may depend on \(R,L'\).
The same holds after multiplying entries by the local anchor
indicators.
\end{theorem}

The rule selecting a leaf depends on relative directions. To prescribe
one or two specified anchor components of compatible shapes one fixes
\(k\le6\) sites as candidates, excludes their outer boundaries of
total size \(b'\le2dk\), and prescribes \(u'\le6\) zero colors.
The reciprocal of the probability is bounded by
\[
 p_*^{-k}(1-p_*)^{-b'}(1-\tau)^{-u'}
 \le p_*^{-6}\exp(24dp_*+12\tau)=O(d^{39/5}).
\]
A loss of this size preserves arbitrary polynomial accuracy. The
bound is uniform as \(\tau\) decreases to zero.

\subsection{The component inverse and orthogonal coordinates}

Fix \(h\) and suppress it from the notation, including in \(y\).
Write \(M=\mathcal A_{SS}\), and let \(M'\) be the matrix after the
optional edge deletion, with \(M'=M\) if there is no deletion. Use
\[
 L=(\lambda M'-M^2)/\sigma,\qquad
 \eta=c_0d^{-A-H},\quad z=e+\ii\eta,\quad m_z=\mathfrak m(z),\qquad
 D_{\rm col}=\ii\eta\Id-\diag\overline{y_S}.
\]
Take \(c_0>0\) sufficiently small, so that
\(\Im D_{\rm col}\preceq0\). At the anchors the formula before
optional compensation is
\[
 -\Im y_i^{[1]}=
       \frac{b^2 T_0(-\Im\kappa_i)}{|\kappa_i+b(1-\mu)|^2}
       \asymp T_0.
\]
In the compensated case the loss at height one is at most
\(d^{-H}T_0\) with \(H\ge3\). At height two the damping doubles.
For the elimination of \(Q=S^c\), define
\[
 C=\mathcal A_{SQ},\qquad
 R_Q=((\lambda+2d-E)\Id_Q-\mathcal A_{QQ})^{-1}.
\]
Here \(\|C\|\le2d\) and
\(\|(2d-E)\Id_Q-\mathcal A_{QQ}\|\le3d\), so
\[
 \|R_Q\|\le(\lambda-3d)^{-1},\qquad
 \|\lambda R_Q-\Id_Q\|\le 3d/(\lambda-3d).
\]
The \(Q,Q\) block of the matrix inverted in \eqref{sds:physical}
has inverse \((\sigma/\lambda)R_Q\). Its Schur complement on
\(S\) gives
\[
 \begin{aligned}
 F_{SS}^{-1}
  &=(2d/\sigma+e)\Id_S+\diag y_S
     -(\lambda/\sigma)M'-(\lambda/\sigma)CR_Q C^*,\\
 -\overline{F_{SS}^{-1}}
  &= (\lambda M'-M^2)/\sigma -e\Id_S-\diag\overline{y_S}
      +(L_2)_{SS}+E_\lambda,\\
 E_\lambda&=\sigma^{-1}C(\lambda R_Q-\Id_Q)C^* .
 \end{aligned}
\]
Indeed \(CC^*=(\mathcal A^2)_{SS}-M^2\), since the modification
of the internal strong edges leaves \(C\) unchanged. Thus
\begin{equation}\label{sds:reduce}
 -\overline{F_{SS}}=
     (L+D_{\rm col}+(L_2)_{SS}-z+E_\lambda)^{-1},\qquad
 \|E_\lambda\|\le \ct d^3/(\lambda\sigma),\qquad E_\lambda=E_\lambda^* .
\end{equation}
Both reduced matrices in \eqref{sds:reduce}, with and without
\(E_\lambda\), have imaginary part bounded above by
\(-\eta\Id_S\). For either matrix \(B\),
\(\|Bv\|\|v\|\ge-\Im\langle v,Bv\rangle\ge\eta\|v\|^2\).
The resolvent identity therefore gives
\[
 \|(B+E_\lambda)^{-1}-B^{-1}\|
   \le\eta^{-2}\|E_\lambda\|
   \le \ct d^{3+2(A+H)}/(\lambda\sigma)
\]
when \(B\) denotes the unperturbed matrix. The two remaining blocks are
\[
 \begin{aligned}
 F_{SQ}&=F_{SS}CR_Q,
   &\|F_{SQ}\|&\le\ct d/(\lambda\eta),\\
 F_{QQ}&=(\sigma/\lambda)R_Q+R_QC^*F_{SS}CR_Q,
   &\|F_{QQ}\|&\le\ct(\sigma+d^2/\eta)/\lambda^2.
 \end{aligned}
\]
These errors are smaller than any fixed power of \(d^{-1}\),
uniformly in \(N\). This remains true for entrywise absolute values
on a ball of fixed radius \(R\), since
\(\||B'|\|\le\|B'\|_{\HS}\le |B_R|^{1/2}\|B'\|\)
for a matrix \(B'\) compressed to the ball, and
\(|B_R|\le(1+2d)^R\). It suffices to approximate the candidate
compression extended by zero.

We shall work with the two random operators
\[
 \mathsf G=(L+D_{\rm col}+(L_2)_{SS}-z)^{-1},\qquad
 \mathsf K=(L+D_{\rm col}-z-m_z)^{-1}
\]
on the sites in \(S\). With \(D_{\rm all}=(L_2)_{SS}+m_z\Id_S\),
the identities
\[
 \Im\mathsf K=\mathsf K^*(-\Im\mathsf K^{-1})\mathsf K,\qquad
 \Id+\mathsf K D_{\rm all}=\mathsf K\mathsf G^{-1}
\]
and the uniform positivity of \(\Im m_z\) yield
\begin{equation}\label{sds:K}
 \begin{split}
 \|\mathsf K\|&\le \ct,\qquad
 \Im\mathsf K\succeq(\eta+\Im m_z)\mathsf K^*\mathsf K,\\
 (\Id+\mathsf K((L_2)_{SS}+m_z))^{-1}
   &=\Id-\mathsf G((L_2)_{SS}+m_z),\qquad
 \|(\Id+\mathsf K((L_2)_{SS}+m_z))^{-1}\|\le \ct d^2/\eta .
 \end{split}
\end{equation}
The operator \(\mathsf K\) is a direct sum over the components of
\(S\). Its block on each component is determined by that component
and its colors, by a translation invariant rule. On a singleton it
is \(m_z+O(T_0)\), since \(m_z=(-z-m_z)^{-1}\) and \(y_i^{[h]}=O(T_0)\)
there. These facts, including the uniform norm bound for each
component with \emph{any} fixed colors, are the only properties of
the strong hopping used in the layer analysis.

\paragraph{The Hilbert space.}
Denote the candidate indicator by \(s_x=\ind_{\{x\in S\}}\).
We use the real product coordinates of the reduced field
\((s_x,s_x\zeta_x)\), and complexify its \(L^2\) space. Thus
an unused color at an absent site is integrated out. A field of
vectors supported on \(S\) has Hilbert norm
\(\|u\|^2=\E\sum_{x\in S}|u_x|^2\). For color functions in
\(\mathcal C=L^2(\nu)\), let \(e_0=1\) and let \(P_0\) be orthogonal
projection onto constants. At the position \(x\) use the isometric
embedding \(W\) below. At every other site use the constant vector
\(1\), called the vacuum, together with the embedding \(W_1\),
\begin{equation}\label{sds:embedding}
 W\phi=\frac{s_x}{\sqrt{p_*}}\phi,\qquad
 W_1\phi=
 \frac{s_x-p_*}{\sqrt{p_*(1-p_*)}}P_0\phi+
       \frac{s_x}{\sqrt{p_*}}(\Id-P_0)\phi .
\end{equation}
In both formulas \(s_x\) refers to the indicator at the site of
the embedding. For \(\phi,\psi\in\mathcal C\), independence of
the color gives
\[
 \begin{aligned}
 \E[W_1\phi]&=0,\qquad
 \langle W\phi,W\psi\rangle=\langle\phi,\psi\rangle_{\mathcal C},\\
 \langle W_1\phi,W_1\psi\rangle
  &=\langle P_0\phi,P_0\psi\rangle_{\mathcal C}
    +\langle(\Id-P_0)\phi,(\Id-P_0)\psi\rangle_{\mathcal C}.
 \end{aligned}
\]
The reduced one-site space has dimension \(1+\dim\mathcal C\),
including the case \(\dim\mathcal C=1\) when \(\tau=0\). Hence the
range of \(W_1\) is the entire mean-zero subspace.

The resulting orthogonal direct sum has states \((x,U)\), where
\(x\in U\) and \(U\) consists of the position and the sites using
\(W_1\). Call \(U\) the record, put \(S'=U\setminus\{x\}\) and
\(n=|S'|\), and call \(n\) the layer. The fiber over a state is
\(\bigotimes_{y\in U}\mathcal C\).
Transposes are taken in real orthonormal coordinates in these
spaces, without conjugating scalar factors.
In particular, for
\[
                  f=\delta_0 s_0/\sqrt{p_*}
\]
the initial layer is zero and the position color is \(e_0\).
The mean-square estimate that we first prove is
\begin{equation}\label{sds:weak}
               \|\ind_{\{x=0\}}\mathsf Gf-m_zf\|\le\ct\delta .
\end{equation}

On an occupied site the map \(W_1\) restricts to
\(p_*^{-1/2}E_c\), where
\(E_c=\Id+(\sqrt{1-p_*}-1)P_0\).
The change from a position to a site carrying the vacuum or a mark,
and its reverse, are governed by
\[
 \langle1,W\phi\rangle=\sqrt{p_*}\langle e_0,\phi\rangle,\qquad
 W_1^*W=E_c,\qquad W^*1=\sqrt{p_*}e_0,\qquad W^*W_1=E_c.
\]
At the old and new positions there are four possible pairs of
these transformations. They give the decomposition
\begin{equation}\label{sds:split}
            (L_2)_{SS}=D_0+D_1+A_++A_+^*,\qquad D_*=D_0+D_1 .
\end{equation}
Here \(D_0\) keeps \(S'\) fixed and acts as \(p_* L_2\) compressed
to \((S')^c\) on the constant position color, with the other colors
unchanged. The block \(D_1\) keeps \(U\) fixed and moves between
two elements of \(U\), multiplying the two corresponding color
factors by \(E_c\), with coefficient \(L_2(y,x)\).
The block \(A_+\) moves to \(y\notin U\) with coefficient
\(\sqrt{p_*} L_2(y,x)\). It adds \(y\) to \(U\), leaves the old
position as a recorded color acted on by \(E_c\), and sets the
new position color to \(e_0\). It raises the layer by one.

\subsection{Keeping records of controlled density}

We describe the choice of constants in some detail because the
accuracy of the local expansion must be chosen independently of
the period. Put \(a_1=A+H\). Take any fixed \(B>10a_1+100\)
as an accuracy exponent. Set
\[
 M_0=\lceil d^{C_0}\rceil,\qquad C_0>4B,\qquad
 p_0>12C_0,\quad p_0\in\Z .
\]
Further positive integers \(H_1,K_1,R_1,R_2\) will be fixed in
that order, with \(R_1\) much larger than \(K_1\), and \(R_2\)
much larger than \(R_1+H_1\). The thresholds on these constants
will be specified after the finite expressions used in the proof
have been constructed. All constants implicit in \(O(\cdot)\)
can depend on the fixed choices.

Let \(h(x,U)\) be the smallest nonnegative integer \(h\) such that
\[
     |S'\cap B_r(x)|\le(2r+h)^{p_0}
                    \qquad(r\in\Z,\ r\ge0).
\]
Let \(\mathcal F\) be the orthogonal coordinate projection retaining
exactly the states satisfying
\begin{equation}\label{sds:record}
 \begin{split}
 &n\le M_0,\qquad h(x,U)\le H_1,\\
 &3|U\cap C|-2|C|\le K_1
 \quad\text{for every nearest-neighbor connected }C,\quad
                                      |C|\le R_1 .
 \end{split}
\end{equation}
This projection preserves whole fibers. Except when the full maps
are specified, the blocks in \eqref{sds:split} will now be
compressed to \(\mathcal F\). A count with a nonautomatic threshold
uses only \(r\le(M_0+2)^{1/p_0}+1=o(d^{1/12})\). All the geometric
calculations of this section use balls which have their usual
lattice lifts for \(N\ge d^2\) and large \(d\).

\paragraph{The regular steps.}
Keep the following steps of \(A_+\). From \((x,U)\) move to
\(y=x+\zeta\) with \(|\zeta|_1=2\). The axes of \(\zeta\) must
be disjoint from those of \(w-x\) for every
\(w\in(U\cup\{0\})\cap B_{R_2}(x)\). The new state must pass
\eqref{sds:record} with its \(h\) at most \((h(x,U)-1)_+\).
These steps, with coefficient \(\sqrt p\, L_2(y,x)\), the
identity on the old colors and \(e_0\) at the new position,
form the real operator \(J\).
We claim
\begin{equation}\label{sds:J}
 \|J\|\le1,\qquad
 J^*J=\ind_{\{n<M_0\}}+O(\delta^2),\qquad
                 \|A_+-J\|\le\ct\delta .
\end{equation}

An output \((y,U')\) of a regular step determines its predecessor.
In fact if \(x_1\ne x_2\) were two possible preceding positions,
then \(x_2\in U'\setminus\{y\}\) and
\(\dist(x_1,x_2)\le4\). The exclusion of axes for the step from
\(x_1\) would imply
\[
 2=\dist(y,x_2)=2+\dist(x_1,x_2)>2.
\]
Once \(x_1\) is known the preceding record is \(U'\setminus\{y\}\).
Thus the columns of \(J\) have orthogonal ranges. In each block
the color map, without its scalar coefficient, is an isometry.

For the rest of the column estimate fix \((x,U)\) with \(n<M_0\).
Use the probability law
\(\pi_x(y)=pL_2(y,x)^2\) on displacements from \(x\). This is the
squared mass of the undeleted column. No field variables are sampled
in this estimate. A given axis has mass
\[
 \frac{2+16(d-1)}{8d^2-6d}\le\frac2d.
\]
The number of axes excluded at the start is at most
\(R_2(2+(2R_2+H_1)^{p_0})\), so the first test costs \(O(d^{-1})\).

Consider a step passing that exclusion. An old point within
\(R_2\) of \(x\) has its distance increased by two.
For the connected-set test in \eqref{sds:record}, take a
connected \(C\) containing the new point and an old point of \(U\).
Every such old point in \(C\) lies in the exclusion ball.
Project the axes of the step to their values at \(x\), writing
\(\pi C\) for the image of \(C\). Every old point of \(U\cap C\)
is fixed. On a spanning tree of \(C\), the path from \(y\) to
such a point uses at least two edges in the projected directions.
Those edges collapse and the surviving edges span \(\pi C\).
In particular \(|\pi C|\le|C|-2\) and
\[
 3|(U\cup\{y\})\cap C|-2|C|
 \le 3|U\cap\pi C|+3-2(|\pi C|+2)
 \le K_1-1 .
\]
If \(y\) is the only marked point the score is at most one.
Tests on sets avoiding \(y\) are unchanged.

Let \(h=h(x,U)\), \(h'=(h-1)_+\). At radii \(r=0,1\) the
new count of marks vanishes. For \(2\le r\le R_2/2\) it is at most
\(1+(2r-4+h)^{p_0}\le(2r+h')^{p_0}\), by the distance increase.
For \(r>R_2/2\) define
\[
 N_r(y)=\#\{w\in S'\cap B_{r+2}(x):
    \supp(w-x)\cap\supp(y-x)\ne\varnothing\},
\]
where the supports are in the lattice lift. We need only consider
\(r\le R_{\max}=\lceil(M_0+2)^{1/p_0}\rceil+1\).
All contributing points other than \(x\) and those counted by
\(N_r\) belong to \(B_{r-2}(x)\). Therefore
\[
 \begin{aligned}
 \E_{\pi_x}N_r
 &\le\sum_{w\in S'\cap B_{r+2}(x)}
           \frac{2|\supp(w-x)|}{d}
 \le \frac{2(r+2)(2r+4+H_1)^{p_0}}d,\\
 |U\cap B_r(y)|&\le1+(2r-4+h)^{p_0}+N_r(y).
 \end{aligned}
\]
For these radii the difference between \(2r+h'\) and \(2r-4+h\)
is at least three, and \(r\ge H_1+4\). Consequently
\[
 (2r+h')^{p_0}-1-(2r-4+h)^{p_0}
 \ge 3p_0(2r-4+h)^{p_0-1}-1
 \ge c_1(r+H_1)^{p_0-1}.
\]
Markov's inequality and the union bound now give
\[
 \begin{aligned}
 \pi_x\{|U\cap B_r(y)|>(2r+h')^{p_0}\}
   &\le \frac{2(r+2)(2r+4+H_1)^{p_0}}
      {c_1d(r+H_1)^{p_0-1}}\le \frac{\ct(r+H_1)^2}{d},\\
 \pi_x\{\text{a step is discarded}\}
   &\le \frac{\ct}{d}\left(1+\sum_{r\le R_{\max}}(r+H_1)^2\right)
      \le\ct d^{-1+3C_0/p_0}\le\ct d^{-3/4}.
 \end{aligned}
\]
Here \(p_0>12C_0\) and \(d^{-3/4}=o(\delta^2)\). At the top
layer both raising operators vanish. Orthogonality of the regular
columns proves the first two assertions of \eqref{sds:J}.

For the last assertion, let \(B_{\beta\alpha}\) be the blocks of
\(A_+\) on the discarded steps, with \(\alpha\) indexing inputs
and \(\beta\) outputs in \(\mathcal F\). At most
\(m_2=(4+H_1)^{p_0}\) predecessors contribute to each output.
The color maps are contractions and \(p_*/p=(1-\tau)^{-1}\), so
\[
 \begin{aligned}
 \|Bv\|^2
 &\le m_2\sum_{\beta,\alpha}
       \|B_{\beta\alpha}\|^2\|v_\alpha\|^2\\
 &\le m_2\frac{p_*}{p}\sup_{(x,U):\,n<M_0}
       \pi_x\{\text{a step is discarded}\}\,\|v\|^2
 \le\ct\delta^2\|v\|^2 .
 \end{aligned}
\]
On the regular columns the additional difference has norm at most
\(\big|\sqrt{p_*/p}-1\big|+\sqrt{p_*/p}\|E_c-\Id\|
=O(T_0+p_*)\), which proves \eqref{sds:J}. The same radius-two
count applied to the rows and columns of \(D_1\) gives
\(\|D_1\|\le2m_2/\sigma\).
For each record of marks \(S'\) let \(P_{\rm in}\) keep all
retained fibers at a prescribed set of input positions, allowed
to depend on \(S'\). For each fixed \(j\) we have
\begin{equation}\label{sds:Dloc}
 \|D_0 P_{\rm in}\|\le \ct_j\sqrt p
\end{equation}
if the input locations, for each fixed \(S'\), are either in a
single ball of radius \(j\) with center allowed to depend
on \(S'\), or within distance \(j\) of \(S'\).
For a single ball, let \(Q_a\) project to the sphere of radius
\(a\) about its center. Each column of \(Q_{a+1}\mathcal A Q_a\)
has at most \(2d\) entries and each row has at most \(a+1\).
The inward blocks are the transposes of the outward ones. Thus
\[
 \begin{aligned}
 \|Q_{a+1}\mathcal A Q_a\|&\le\sqrt{2d(a+1)},\\
 \|\mathcal A P_{B_j}\|&\le2\sqrt{2d(j+1)},\\
 \|D_0P_{\rm in}\|
 &\le\frac{p_*}{\sigma}\left(
 \|\mathcal A P_{B_{j+1}}\|\,\|\mathcal A P_{B_j}\|+2d\right)
 \le \ct_j dp_*/\sigma\le\ct_j\sqrt p .
 \end{aligned}
\]
In the other case assign each input to one nearby member \(z\)
of \(S'\), and decompose \(v=\sum_z v_z\) accordingly. An output
position \(y\) sees only centers in \(B_{j+2}(y)\). For any
contributing input \(x\), this ball lies in \(B_{3j+4}(x)\).
By \eqref{sds:record} the overlap is at most
\(M_j'=(6j+8+H_1)^{p_0}\), whence
\[
 \|D_0v\|^2\le M_j'\sum_z\|D_0v_z\|^2
       \le\ct_j p\sum_z\|v_z\|^2=\ct_j p\|v\|^2 .
\]
These arguments also allow unrestricted outputs.

\paragraph{The component expansion.}
Define \(\mathsf K_0\) by fixing \(U\), treating all of \(U\)
as occupied with color space \(\bigotimes_{y\in U}\mathcal C\),
applying the component rule for \(\mathsf K\), and compressing
the resulting operator to \(\mathcal F\). This operator preserves
the layer. Let \(N_1\) retain positions with a nearest neighbor
in \(S'\). By the singleton rule and \eqref{sds:Dloc},
\begin{equation}\label{sds:K0}
 \mathsf K_0=m_z\Id+N_1 Z_0N_1+O(T_0),\qquad
 \|Z_0\|\le\ct,\qquad \|D_*N_1\|+\|N_1D_*\|\le\ct\delta .
\end{equation}
All these assertions allow the projection to retain only part of
a component.

For a finite set \(C\) let \(\mathsf K[C]\) be the physical
operator formed with exactly \(C\) occupied, extended by zero.
The colors on \(C\) remain variables. Put
\[
 \Delta_C=\sum_{D'\subseteq C}(-1)^{|C|-|D'|}\mathsf K[D']
\]
where the sum includes \(D'=C\) and \(\mathsf K[\varnothing]=0\).
The component rule is applied afresh on \(D'\), including the
designation of anchors there. When \(C=C_1\sqcup C_2\) with
both parts nonempty and no edge between them, additivity writes
\(\mathsf K[D']\) as a sum of two terms. The term for \(C_1\)
carries the factor \((1-1)^{|C_2|}\), and conversely, giving
\(\Delta_C=0\). At every choice of colors,
\(\|\Delta_C\|\le\ct 2^{|C|}\). The coefficient of
\(\mathsf K[D']\) in the sum of \(\Delta_C\) over \(C\subseteq S\)
is \(\sum_{D'\subseteq C\subseteq S}(-1)^{|C|-|D'|}
=\ind_{\{D'=S\}}\), so
\begin{equation}\label{sds:mobius}
               \mathsf K=\sum_{C\text{ connected}}
                      \ind_{\{C\subseteq S\}}\Delta_C .
\end{equation}
Between states \((x,U)\) and \((y,U')\), a term needs
\(x,y\in C\) and \(U\setminus C=U'\setminus C\).
Write \(j=|C\setminus U|\) and \(k=|C\setminus U'|\).
The color block has norm at most \(\ct_{|C|}p_*^{(j+k)/2}\).
Indeed on conditioning that a point of \(C\) is occupied the
maps into its conditional color space, incorporating the square
root of the probability, are \(\sqrt{p_*} e_0\) on the vacuum,
\(E_c\) on a mark and the identity at the position. On the output
side one uses the transposes. Outside \(C\) the action is the
identity on the shared colors.

Fix \(q=|C|\le3R_1,j,k\), and restrict the inputs to \(\mathcal F\).
For a fixed input column order the vertices of a spanning tree
from its root \(x\), with parents before children. There are at
most \(q^{q-1}\) parent lists and \(\binom{q-1}{j}\) choices for
the indices of the missing vertices. For each missing vertex
choose one of the \(2d\) neighbors of its parent. Each remaining
vertex belongs to \(U\cap B_q(x)\), a set of size at most
\(m(q)=1+(2q+H_1)^{p_0}\). Allowing all target positions and
subsets \(U'\cap C\) gives at most
\[
 q^{q-1}\binom{q-1}{j}(2d)^j m(q)^{q-1-j}q2^q
       \le\ct_q d^j
\]
terms per column. For a contributing row, even one outside
\(\mathcal F\), choose any contributing input and its set \(C\).
Then
\[
 |U'\cap B_q(y)|\le |U\cap B_{2q}(x)|+|C|\le m(2q)+q .
\]
The same enumeration rooted at \(y\) therefore gives
\(\ct_qd^k\) terms per row.
If \(b_{\beta\alpha}\) denotes the scalar majorant obtained by
adding the block norms, then
\[
 \|b\|^2\le
 \left(\sup_\alpha\sum_\beta b_{\beta\alpha}\right)
 \left(\sup_\beta\sum_\alpha b_{\beta\alpha}\right)
 \le\ct_{R_1}d^j p_*^{(j+k)/2}d^k p_*^{(j+k)/2}.
\]
It follows that
\begin{equation}\label{sds:group}
 \left\|\sum_{\text{terms with given } |C|,j,k}
                  \text{their color blocks}\right\|
                       \le\ct_{R_1}(dp_*)^{(j+k)/2}.
\end{equation}
The same estimate applies to multiplication by occupied-set
indicators at the input position, with any uniformly bounded
coefficients and bounded multiplicity for each set.

Let \(\mathsf K^{<}\) retain \(|C|<R_1\) in \eqref{sds:mobius}.
Let \(E_{\rm big}\) be the indicator that the actual component of
the position has at least \(R_1\) points.
Then \(\mathsf K-\mathsf K^{<}=(\mathsf K-\mathsf K^{<})E_{\rm big}\).
For \(v\) in the range of \(\mathcal F\),
\begin{equation}\label{sds:big}
 \|E_{\rm big}v\|^2+\|\mathsf K^{<} E_{\rm big}v\|^2
             \le \ct_{R_1}(dp_*)^{(R_1-K_1)/3}\|v\|^2 .
\end{equation}
Let \(\mathcal C_q(x)\) denote the connected sets of size \(q\)
containing \(x\). For each \(C_3\in\mathcal C_{R_1}(x)\) and
retained record,
\[
 |C_3\setminus U|=R_1-|C_3\cap U|
       \ge (R_1-K_1)/3 .
\]
The first term in \eqref{sds:big} is bounded by the quadratic form
of the multiplier
\(\sum_{C_3\in\mathcal C_{R_1}(x)}\ind_{\{C_3\subseteq S\}}\).
Both records in this form satisfy the displayed inequality, so
\eqref{sds:group} gives the required power.

For the second term expand the square at a fixed realization.
Each product has connected sets \(C_1,C_2\) of size below \(R_1\),
both containing the output \(y\), and inputs \(x\in C_1\),
\(x'\in C_2\). Use \(2|v_xv_{x'}|\le|v_x|^2+|v_{x'}|^2\) and
symmetry of the summation. With the two sums over connected sets,
\[
 \begin{aligned}
 &\|\mathsf K^{<} E_{\rm big}v\|_{\ell^2(S)}^2\\
 &\quad\le\ct_{R_1}\sum_x |v_x|^2
    \sum_{y,x'}\ \sum_{\substack{x,y\in C_1,\ x',y\in C_2\\
                         |C_1|,|C_2|<R_1}}
    \ \sum_{C_3\in\mathcal C_{R_1}(x)}
    \ind_{\{C_1\cup C_2\cup C_3\subseteq S\}} .
 \end{aligned}
\]
The union contains a witness \(C_3\), is connected, and has size
at most \(3R_1\). For a given union there are at most
\((3R_1)^2 2^{9R_1}\) choices of the two positions and the three
subsets. Taking expectation and applying the multiplication
version of \eqref{sds:group} to this union proves \eqref{sds:big}.

Choose an integer \(B_1\) with \(3B_1/20>B+3\). Impose
\((R_1-K_1)/20>B+3\). Let \(\mathsf K_b\) denote the terms of
\(\mathsf K^{<}\) with \(j+k<B_1\) in the record coordinates.
We have
\begin{equation}\label{sds:Kapprox}
 \|(\mathsf K-\mathsf K_b)\mathcal F\|\le\ct d^{-B-2},
 \qquad \|\mathcal F\mathsf K_b\mathcal F-\mathsf K_0\|
                                          \le\ct\delta .
\end{equation}
Indeed the two discarded parts in the first estimate have combined
norm bounded by
\[
 \ct_{R_1}\left((dp_*)^{(R_1-K_1)/6}+(dp_*)^{B_1/2}\right)
 \le\ct_{R_1}\left(d^{-(R_1-K_1)/20}+d^{-3B_1/20}\right)
 \le \ct_{R_1}d^{-B-3}.
\]
The first exponent includes the square root in \eqref{sds:big}.
For the second estimate the terms \(j+k\ge1\) cost
\(O((dp_*)^{1/2})=O(\delta)\) by \eqref{sds:group}.
When \(j=k=0\), \(U'=U\). Replacing the \(E_c\)'s by identities
costs \(O(p_*)\) by the same finite counts. If a component in
\(U\) had size greater than \(K_1\), a connected subset \(C\)
of size \(K_1+1\le R_1\) would have score
\(3|U\cap C|-2|C|=K_1+1\), contrary to \eqref{sds:record}.
Thus all connected subsets of \(U\) occur in the remaining sum,
which equals \(\mathsf K_0\) by inclusion and exclusion. Finally,
\(|U'|-|U|=j-k\), so \(\mathsf K_b\) has layer width at most
\(B_1\).

\subsection{Eliminating terms on a layer}

On \(\mathcal F\) write
\[
 K_F=\mathcal F\mathsf K\mathcal F,\quad
 R_F=(\Id+K_FD_*)^{-1}K_F,\quad
 R_0=(\Id+\mathsf K_0D_*)^{-1}\mathsf K_0,\quad
 T_c=(\Id+m_zD_0)^{-1}.
\]
Since \(D_0\) is self-adjoint,
\[
 |1+m_z t'|^2=|m_z|^2(t'+\Re(1/m_z))^2
                +(\Im m_z)^2/|m_z|^2,\qquad
 |1+m_z t'|\ge |t'|\Im m_z\quad(t'\in\R).
\]
The spectral theorem gives \(\|T_c\|+\|D_0T_c\|\le\ct\).
For either \(K'=K_F,\mathsf K_0\),
or for \(K'=\mathcal F\mathsf K_b\mathcal F\), we have
\begin{equation}\label{sds:precond}
 (\Id+K'D_*)T_c
     =\Id+(K'-m_z\Id)D_0T_c+K'D_1T_c=\Id+O(\delta).
\end{equation}
In fact \eqref{sds:K0} and \eqref{sds:Kapprox} give
\[
 \|(K'-m_z\Id)D_0T_c\|
 \le \|Z_0\|\,\|N_1D_0\|\,\|T_c\|
       +\ct\delta\|D_0T_c\|=O(\delta)
\]
and the term with \(D_1\) is \(O(\sigma^{-1})\).
Denote the error in \eqref{sds:precond} by \(Q(K')\). For large
\(d\), \(\|Q(K')\|\le1/2\), and
\[
 \begin{aligned}
 (\Id+K'D_*)^{-1}&=T_c(\Id+Q(K'))^{-1},\\
 R_F-R_0&=(\Id+K_FD_*)^{-1}(K_F-\mathsf K_0)
                      (\Id+D_*\mathsf K_0)^{-1}.
 \end{aligned}
\]
The rightmost inverse is bounded by transposition. We obtain
\begin{equation}\label{sds:R}
 \|R_F-R_0\|\le\ct\delta,\quad
 \|R_F\|+\|R_0\|\le\ct,\quad
 \Im R_F\succeq(\eta+\Im m_z)R_F^*R_F.
\end{equation}
For the last assertion take \(u=R_Fv\) and \(w=v-D_*u\).
Then \(u=\mathcal F\mathsf K w\), and \eqref{sds:K} gives
\[
 \Im\langle v,u\rangle
  =\Im\langle w,\mathsf K w\rangle
  \ge(\eta+\Im m_z)\|\mathsf K w\|^2
  \ge(\eta+\Im m_z)\|u\|^2 ,
\]
using self-adjointness of \(D_*\) and the convention that the inner
product is linear in the second argument.

Each regular landing is at distance two from its preceding mark
and has no nearest neighbor in the record. Thus \(N_1J=0\) and
\(\|D_*J\|\le\ct\delta\) by \eqref{sds:Dloc}. In particular
\[
 \begin{aligned}
 K_FA_+-m_zJ
   &=K_F(A_+-J)+(K_F-\mathsf K_0)J+(\mathsf K_0-m_z\Id)J
     =O(\delta),\\
 R_FA_+-m_zJ
   &=(\Id+K_FD_*)^{-1}
       (K_FA_+-m_zJ-m_zK_FD_*J)=O(\delta).
 \end{aligned}
\]
Taking transposes and using \eqref{sds:J} we obtain
\begin{equation}\label{sds:linear}
 \begin{split}
 R_F A_+&=m_zJ+O(\delta),\qquad A_+^*R_F=m_zJ^*+O(\delta),\\
 A_+^*R_F A_+&=m_z\ind_{\{n<M_0\}}+O(\delta).
 \end{split}
\end{equation}
For the second formula use the transpose. The identity
\(R_F=K_F(\Id+D_*K_F)^{-1}\) shows that \(R_F\) is complex
symmetric in the real product coordinates. The coefficients of
\(J,A_+\) are real. In particular \(m_z\) is unchanged.

With \(K_b'=\mathcal F\mathsf K_b\mathcal F\) choose a fixed
\(n_0\) such that \(\delta^{n_0}\le d^{-B-3}\). Define
\[
 R_b=T_c\sum_{j=0}^{n_0-1}(-Q(K_b'))^jK_b'.
\]
Indeed
\[
 \begin{aligned}
 \|Q(K_F)-Q(K_b')\|&\le\|K_F-K_b'\|\|D_*T_c\|
                          \le\ct d^{-B-2},\\
 \left\|(\Id+Q(K_b'))^{-1}-\sum_{j=0}^{n_0-1}(-Q(K_b'))^j\right\|
   &\le2\|Q(K_b')\|^{n_0}\le\ct_{n_0}\delta^{n_0}.
 \end{aligned}
\]
Using the inverse difference identity for \(\Id+Q(K')\) we find
\begin{equation}\label{sds:Rb}
                     \|R_b-R_F\|\le\ct d^{-B-1}.
\end{equation}
The only factor involving the possibly large \(D_0\) in
\(Q(K')\) is \(D_0T_c\). Call sums and products of fixed length
formed from
\[
 T_c,\quad D_0T_c,\quad D_1,\quad \mathcal F\mathsf K_b\mathcal F,
 \quad A_+,\quad A_+^*,\quad \Id
\]
and bounded scalar functions of \(n/M_0\) with uniformly bounded
Lipschitz constants \emph{finite expressions}. Scalar coefficients
may depend on the deterministic parameters and are uniformly
bounded. The expressions have bounded norm and fixed layer width.
In particular \(R_b\) is such an expression.

\paragraph{Local replacements.}
For a regular path \(x_0,\ldots,x_l\) with \(10l<R_2\), the steps
use pairwise disjoint sets of axes. Indeed at each step the
displacement from \(x_0\), now in the record, contains all the
previous axes by induction. Consequently
\(|x_j-x_k|_1=2|j-k|\).
Every point of the initial record has distance at least \(2l\)
from \(x_l\), and the same statement holds for the origin.
This follows by the distance increase when the starting distance
is at most \(4l\), and by the triangle inequality otherwise.
Let \(\mathcal E_l\) be the span of the full color fibers at all
such terminal states for paths of length \(l\).

For each finite expression \(Z\) there is a fixed positive integer
\(b_Z\), independent of \(H_1,K_1,R_1,R_2\), and a matrix
\(Z^\circ\) obtained by finite local replacements, such that
\begin{equation}\label{sds:local}
 \begin{split}
 \|(Z-Z^\circ)P_{\mathcal E_l}\|&\le \ct d^{-B}
       \quad (l\ge100b_Z,\ 10l<R_2),\\
 \|(Z-Z^\circ)P_{\{x=0,U=\{0\}\}}\|&\le \ct d^{-B}.
 \end{split}
\end{equation}
In these replacements the total position movement, the number
of record modifications and the sum of the diameters of all
sets used are bounded by \(b_Z\). We include the corresponding
bounds for all prefixes and both endpoint distances to all
modified sites. The bounds are for the terms acting on the
specified subspaces. We may also discard any terms exceeding
the fixed total range on other inputs. This latter deletion
will only be used on the specified subspaces.

To construct the replacement, consider the factors successively
from right to left. For \(\epsilon=0,1\) use
\[
 D_0^\epsilon T_c
 = D_0^\epsilon\sum_{a=0}^{k-1}(-m_zD_0)^a
     +D_0^\epsilon T_c(-m_zD_0)^k .
\]
Suppose the preceding factors have total range \(b'\), measured
from the input position. For inputs at the origin the next \(k\)
powers act on positions in \(B_{b'+2k}(0)\). On a terminal string
choose a mark \(x_{l-r}\) with \(b'<2r\le b'+2\). This mark is
outside the modified ball and remains recorded throughout the
powers of \(D_0\). Every current position has distance at most
\(2b'+2+2k\) from that mark. These are precisely the two supporting
conditions of \eqref{sds:Dloc}. For the projection \(P'\) onto
the corresponding input coordinates of this factor we obtain
\[
 \begin{aligned}
 \|D_0^aP'\|&\le(\ct_{b',k}\sqrt p)^a
                   \qquad(0\le a\le k),\\
 \|D_0^\epsilon T_c(-m_zD_0)^kP'\|
       &\le\ct_{b',k}d^{-13k/20}.
 \end{aligned}
\]
Choose \(13k/20>B+1\). The polynomial in the replacement has
bounded norm on these inputs and contributes at most \(2k\) to
the displacement.

For \(\mathsf K_b\), grow a connected set from the current position
along a spanning tree. Before the first contact with the initial
record \(U_0\) of the terminal string, each connected prefix \(C'\)
contains at most \(B_1+b'\) points outside
\(\{x_1,\ldots,x_l\}\). Indeed at most \(B_1\) are missing from
the current record and at most \(b'\) have been added locally.
If \(C'\) contains \(a\ge1\) string points with smallest and
largest indices \(r,t\), then
\[
 |C'|-1\ge\dist(x_r,x_t)=2(t-r)\ge2(a-1).
\]
Combining this with \(|C'|-a\le B_1+b'\) gives
\(|C'|\le 2(B_1+b')+1\), also valid for \(a=0\). At a first
contact we would therefore have
\[
 2l\le\dist(x_l,U_0)\le b'+2(B_1+b')+1,
\]
which is impossible for the stated large \(l\). From the origin
the simpler bound \(|C|\le 1+b'+B_1\) follows by counting the
entire current record. Thus the bound on the size of each set
used in a replacement is independent of \(R_1\).

Each of \(D_1,A_+,A_+^*\) moves the position by two and changes
the record by at most one. These bounds give a finite recursion
for the ranges. Enlarge \(b_Z\) at the end to dominate the bounds
on movement, modifications, layer width and both endpoint
distances, so that \(l\ge100b_Z\) suffices at every stage.
For a monomial \(F_m\cdots F_1\) with replacements \(F_j^\circ\)
the error on either input projection \(P\) in \eqref{sds:local}
is
\[
 \sum_{j=1}^m F_m\cdots F_{j+1}(F_j-F_j^\circ)
                   F_{j-1}^\circ\cdots F_1^\circ P.
\]
The original factors on the left are bounded, and the replaced
prefix on the right is bounded on \(P\) by the preceding estimates.
The middle difference costs \(O(d^{-B-1})\) on the image of that
prefix. This proves \eqref{sds:local} in operator norm on the
whole input subspace.

We record precisely when the projection tests in a replacement
are automatic. Suppose first that the input layer plus \(b_Z\)
is at most \(M_0\). For inputs from the origin take \(H_1,K_1\)
larger than \(100(b_Z+1)\). On \(\mathcal E_l\) the terminal
count parameter is at most \((H_1-l)_+\).
At every stage, the count in a ball of radius \(r\) is at most
\[
 (2r+2b_Z+(H_1-l)_+)^{p_0}+b_Z+1
       \le (2r+H_1)^{p_0},
\]
since \(\min(l,H_1)\ge100b_Z\) and \(b_Z\ge1\). A connected
test set seeing \(a\) terminal string points and no initial record
has score at most \(3(a+b_Z)-2(2a-1)=2-a+3b_Z\le 2+3b_Z\).
A test set seeing no added point already passes.

In the remaining case \(C\) contains a locally added point
\(y\in B_{b_Z}(x_l)\) and an old point \(w\in U_0\).
Project the axes of the entire terminal string to their values
at \(x_0\), denoting the projection by \(\pi\). If
\(R_2>10(R_1+l+b_Z)\), each \(w\in C\cap U_0\) lies within
\(R_2\) of every step's starting position. Induction over the
steps, whose axes are disjoint, gives \(\pi w=w\).
The displacement from \(w\) to \(y\) along projected axes has
length at least \(2l-b_Z\). Contracting a spanning tree thus gives
\[
 \begin{aligned}
 |\pi C|&\le |C|-(2l-b_Z),\\
 |U_{\rm new}\cap C|&\le|U_0\cap\pi C|+l+b_Z,\\
 3|U_{\rm new}\cap C|-2|C|
  &\le K_1+3(l+b_Z)-2(2l-b_Z)=K_1-l+5b_Z\le K_1 .
 \end{aligned}
\]
Here \(U_{\rm new}\) denotes the record at the particular stage
of the replacement. These arguments justify omitting the geometric
tests throughout the local expansion. Without the layer margin we
still retain the layer projection.

The same local approximation and support argument applies with
\(J\) added as a possible factor, if only support and norms are
needed. Its tests can delete steps, and its norm is at most one.
We will exclude \(J\) from the expressions in the next argument,
where exact translation of retained matrix elements is needed.

\subsection{Summation of the transposed products}

Let \(\theta(n)\) be one up to \(M_0/3\), zero from \(2M_0/3\)
onwards, and linear between the two cutoffs. Define
\[
 A_\theta=A_+\theta(n),\qquad J_\theta=J\theta(n),\qquad
 \mathscr S Z=J_\theta^* ZJ_\theta,\qquad
 \mathscr B Z=A_\theta^* ZA_\theta .
\]
For any bounded \(Z\),
\[
 (\mathscr B-\mathscr S)Z
  =(A_\theta-J_\theta)^*ZA_\theta+
                       J_\theta^*Z(A_\theta-J_\theta).
\]
By \eqref{sds:J}, \(\|\mathscr B-\mathscr S\|\le\ct\delta\)
as maps on bounded operators. The next lemma compares two fixed
lengths of regular evolution.

\begin{lemma}\label{sds:stationary}
Let \(Z\) be a finite expression with \(\|Z\|\le\ct\delta^k\),
where \(k\ge0\) is a fixed integer. For some integer \(l_0\)
depending only on its fixed range bounds,
\[
 \|\mathscr S^{l_0+1}Z-\theta(n)^2\mathscr S^{l_0}Z\|
                       \le\ct(\delta^{k+1}+d^{-B}).
\]
The integer \(l_0\) is chosen before \(H_1,K_1,R_1,R_2\).
\end{lemma}

\begin{proof}
We first omit the weights. Denote the layer projections by
\(P_n\). For any bounded operator \(T\) extraction of one layer
difference is contractive, since
\[
 \left\|\sum_n P_{n+s}TP_nv\right\|^2
       =\sum_n\|P_{n+s}TP_nv\|^2\le\|T\|^2\|v\|^2 ,
\]
with out-of-range projections zero. We compare \((J^l)^*ZJ^l\)
at \(l=l_0,l_0+1\), one difference \(s\) at a time. There are at
most \(2b_Z+1\) of them. We restrict the input to \(n\le3M_0/4\).
Auxiliary comparisons use layers \(n\le3M_0/4+2l_0\), with
enough room for every fixed additional shift. This avoids any
comparison across the upper boundary of the unweighted shift.

Write \(b'=b_Z\), and take \(i>200(b'+1)\) and \(l_0>10i\).
Impose \(H_1>10l_0\) and \(R_2>10(R_1+2l_0+b')\).
Use the local replacement \(Z^\circ\), with the specified layer
difference. Write \(\operatorname{Diag}_{x,U}\) for retention of
the full diagonal blocks indexed by positions and records.
For \(j=i+s\) define
\[
 D_s=\operatorname{Diag}_{x,U}((J^j)^* Z^\circ J^i).
\]
For each of the two lengths \(l\) there is the exact identity
\begin{equation}\label{sds:cut}
                 (J^l)^* Z^\circ J^l=(J^{l-j})^* D_s J^{l-i}.
\end{equation}

\paragraph{Matching the two strings.}
Use backward indices \(a_r=x_{l-r}\) on the right and
\(b_t=y_{l-t}\) on the left, so \(a_0,b_0\) are the two
terminal positions. Write \(U,V\) for their terminal records.
A nonzero term of \(Z^\circ\) requires
\[
 \dist(a_0,b_0)\le b',\qquad
 U\triangle V\subset B_{b'}(a_0)\cup B_{b'}(b_0).
\]
Each point of \(U\) within distance strictly less than \(2l\)
of \(a_0\) is one of \(a_0,\ldots,a_{l-1}\), since the entire
initial record is at distance at least \(2l\). The analogous
description holds for \(V\). In particular
\[
 2i-b'\le\dist(a_i,b_0)\le2i+b'<2l,\qquad
 \dist(a_i,a_0)=2i .
\]
The point \(a_i\) lies outside both modification balls, hence
belongs to \(V\) and equals \(b_{t_*}\) for a unique
\(|t_*-i|\le b'/2\).

To identify the order of the common points let
\[
 \mathcal R=\{0\le r<l:a_r=b_t\ \text{for some }0\le t<l\},
 \qquad a_r=b_{\varphi(r)}\quad(r\in\mathcal R).
\]
For any \(r,u\in\mathcal R\),
\[
 2|\varphi(r)-\varphi(u)|=\dist(a_r,a_u)=2|r-u|,\qquad
 |2\varphi(r)-2r|\le b'.
\]
In particular \(r_1=2b'+2\) and \(r_2=5b'+5\) belong to
\(\mathcal R\) by the same distance test as for \(i\).
Since \(r_2-r_1>b'\), we have
\(\varphi(r_2)>\varphi(r_1)\). Distances to these two distinct
points determine every other index. It follows that
\(\varphi(r)=r+\varphi(r_1)-r_1\) on \(\mathcal R\),
excluding a reversal.

A point of \(U\setminus V\) is within \(2b'\) of \(a_0\), so it
has index \(r\le b'<i\). Likewise a point of \(V\setminus U\)
has index \(t\le b'<t_*\). Every common point in either removed
segment is within \(2l\) of both ends, strictly, by
\(2\max(i,t_*)+b'<2l\). For such a point the index relation gives
\(r<i\) if and only if \(t<t_*\). Consequently
\[
 U\setminus\{a_r:0\le r<i\}
   =V\setminus\{b_t:0\le t<t_*\},
 \qquad a_i=b_{t_*}.
\]
Taking cardinalities yields \(t_*-i=|V|-|U|=s\), so
\(t_*=j\). Thus the states at the two cuts coincide. Conversely
each summand through such a common state concatenates to a unique
pair of paths in the original product.

\paragraph{The color fibers at the cut.}
For a common cut record \(U_c\) all its points have distance
at least \(2i\) from \(a_0\) and at least \(2j\) from \(b_0\).
In particular no set used by the local replacement reaches
\(U_c\). The first step copies the cut position color to the mark
at that site, and all subsequent steps leave it there. With the
factors ordered by \(U_c\) and its complement, the maps of the
two terminal strings from the old fiber have the form
\[
 v\longmapsto w_a\,v\otimes e_0^{\otimes i},\qquad
 v\longmapsto w_b\,v\otimes e_0^{\otimes j},
\]
where the real numbers \(w_a,w_b\) are the products of step
coefficients. The block of \(Z^\circ\) between them is
\(\Id_{U_c}\otimes Z_{ba}^{\rm loc}\). Its contribution at the
cut equals
\[
 w_bw_a\langle e_0^{\otimes j},Z_{ba}^{\rm loc}e_0^{\otimes i}\rangle
          \Id_{U_c}.
\]
The diagonal blocks in \(D_s\) are therefore scalar, and the
unique concatenation proves \eqref{sds:cut} on the stated layers.

We next show that, on the indicated inner layers,
\begin{equation}\label{sds:ds}
 \begin{split}
 D_s&=d_s(n)\Id+O(\delta^{k+1}+d^{-B}),\\
 |d_s(n)|&\le\ct(\delta^k+d^{-B}),\qquad
 |d_s(n+1)-d_s(n)|\le\ct(\delta^{k+1}+d^{-B}).
 \end{split}
\end{equation}
\paragraph{Comparison of the scalar coefficients.}
Take two starting states \(\gamma,\gamma'\) on equal or consecutive
inner layers. For \(q=i,j\), use independent displacements with
the translation invariant law \(\pi_x\) from the column estimate.
Let \(E_q(\gamma)\) be the event that all \(q\) steps are regular
from \(\gamma\). Conditional on each successful prefix, the next
step fails with probability at most \(\ct\delta^2\). Therefore
\[
 \begin{aligned}
 \Pr(E_q(\gamma)^c)
 &=\sum_{r=0}^{q-1}
   \E_{\pi}\big[\ind_{E_r(\gamma)}
      \Pr(\text{step }r+1\text{ fails}\mid\text{first }r\text{ steps})\big]
 \le \ct q\delta^2 .
 \end{aligned}
\]
Here \(\Pr\) refers throughout to the displacement law. Restrict
the column \(V_q\) of \(J^q\) at \(\gamma\) to sequences regular
from both starts and call the resulting map \(\widetilde V_q\).
Distinct regular sequences from one start have distinct terminal
states by uniqueness of predecessors. For every input color vector
\(v\) we thus have
\[
 \|(V_q-\widetilde V_q)v\|^2
    =\Pr(E_q(\gamma)\setminus E_q(\gamma'))\|v\|^2
    \le\ct q\delta^2\|v\|^2,\qquad \|\widetilde V_q\|\le1.
\]
The lost part of the diagonal block satisfies
\[
 \begin{aligned}
 &\|V_j^*Z^\circ V_i-\widetilde V_j^*Z^\circ\widetilde V_i\|\\
 &\quad\le
 \big(\|V_j-\widetilde V_j\|\|V_i\|+
       \|\widetilde V_j\|\|V_i-\widetilde V_i\|\big)
       \|Z^\circ P_{\mathcal E_i}\|\\
 &\quad\le\ct\delta(\delta^k+d^{-B}),
 \end{aligned}
\]
using \eqref{sds:local}. In particular there is no factor counting
the possible paths of \(Z^\circ\).
Translation by the difference of the two starting positions
identifies the retained displacement sequences. For each start
the new strings avoid its initial record. All modified points are
farther than \(b'\) from that record before the local expansion
begins, and the earlier range bounds prevent any contact with it.
In a matching condition between terminal records one may therefore
cancel the common initial record. Every remaining membership test
uses the translated string and the local modifications alone.
The geometric projections are automatic by the margins following
\eqref{sds:local}. The component rule and color maps are translation
invariant, and the old color spaces contribute identities regardless
of their dimensions. This proves equality of the restricted scalar
coefficients for equal initial layers.

For starting layers \(n\) and \(n+1\), let \(Z^{+}\) replace
each scalar function \(f(n/M_0)\) of \(Z\) by
\(f((n+1)/M_0)\), continuing \(f\) constantly at the endpoints.
Telescoping the original bounded factors gives
\(\|Z^{+}-Z\|\le\ct/M_0\). The local replacements then satisfy
\[
 \|((Z^{+})^\circ-Z^\circ)P_{\mathcal E_i}\|
 \le \ct(d^{-B}+M_0^{-1})\le\ct d^{-B}.
\]
The shifted coefficient on the smaller layer agrees exactly with
the unshifted one on the larger layer after restriction. This
comparison needs no global bound on \(Z^\circ\).
All inner layers are nonempty, by induction from the vacuum using
\eqref{sds:J}. Choosing the scalar of one diagonal block on each
layer as \(d_s(n)\) proves \eqref{sds:ds}.

\paragraph{Restoring the layer weights.}
For each fixed \(r\) and on the inner layers, telescoping gives
\[
 (J^r)^*J^r-\Id
  =\sum_{a=0}^{r-1}(J^a)^*(J^*J-\Id)J^a=O_r(\delta^2).
\]
Insert \eqref{sds:ds} into \eqref{sds:cut}. The multiplier at
the cut acts on an input of layer \(n\) as \(d_s(n+l-i)\).
Since \((l-i)-(l-j)=s\), the remaining product is
\[
 (J^{l-j})^*J^{l-i}
 =\begin{cases}
 J^s+O_l(\delta^2),&s\ge0,\\
 (J^*)^{-s}+O_l(\delta^2),&s<0 .
 \end{cases}
\]
A lowering power gives zero when the output layer is negative.
Changing \(l\) by one costs
\(O(\delta^{k+1}+d^{-B})\), by \eqref{sds:ds} and
\(\delta^2\|d_s\|_\infty\le\ct(\delta^{k+1}+d^{-B})\).
The replacement of \(Z\) by \(Z^\circ\) costs \(O(d^{-B})\)
on the original terminal columns.

Finally let \(w_l(n)=\prod_{u=0}^{l-1}\theta(n+u)\).
The identity \(J_\theta^l=J^lw_l(n)\) supplies the multiplier
\(w_l(n+s)w_l(n)\) on the \(s\)-block. At length \(l+1\)
the two additional factors satisfy
\[
 |\theta(n+s+l)\theta(n+l)-\theta(n+s)^2|
       \le 3(l+|l-s|)/M_0 .
\]
Above \(3M_0/4\) the weighted columns are zero. Summing the
estimates over the fixed set of layer differences proves the lemma.
\end{proof}

On the interval under consideration \(|\mathfrak m(e)^2|=1\).
Its argument permits
a bounded endpoint correction. Indeed \(\Im\mathfrak m(e+\ii y)>0\)
for \(0\le y\le1\), so a real multiple \(u\mathfrak m(e+\ii y)\)
with \(u\in[0,1]\) cannot equal \(1\) or \(-1\). Compactness gives
\[
 \inf_{\substack{e\in[11/20,3/5]\\0\le y,u\le1}}
          |1-\mathfrak m(e+\ii y)^2u^2|>0 .
\]
For \(Z\) as in Lemma~\ref{sds:stationary} take \(\alpha=m_z^2\)
and define the finite expression
\begin{equation}\label{sds:sum}
 \mathscr L Z=\sum_{r=0}^{l_0-1}\alpha^r\mathscr B^r Z+
     \frac{\alpha^{l_0}}{1-\alpha\theta(n)^2}\mathscr B^{l_0}Z .
\end{equation}
The last multiplier acts on the left. The length \(l_0\) may
depend on \(Z\). Since \(\|\mathscr B-\mathscr S\|\le\ct\delta\),
\[
 \|(\mathscr B^r-\mathscr S^r)Z\|
 \le \sum_{a=0}^{r-1}
  \|\mathscr B\|^a\|\mathscr B-\mathscr S\|
        \|\mathscr S\|^{r-1-a}\|Z\|
 \le \ct_r\delta^{k+1}.
\]
Let \(\mathscr L_0\) denote the expression with all powers replaced
by those of \(\mathscr S\), and put \(h(n)=(1-\alpha\theta(n)^2)^{-1}\).
Then \(\mathscr S(h(n)T)=h(n+1)\mathscr S T\), where
\(h(n+1)-h(n)=O(M_0^{-1})\). From \(h-1=\alpha h\theta^2\)
we obtain
\[
 \begin{aligned}
 &(\Id-\alpha\mathscr S)\mathscr L_0Z-Z\\
 &\quad=\alpha^{l_0}\big((h(n)-1)\mathscr S^{l_0}Z
          -\alpha h(n+1)\mathscr S^{l_0+1}Z\big)\\
 &\quad=\alpha^{l_0+1}h(n)
        \big(\theta(n)^2\mathscr S^{l_0}Z-\mathscr S^{l_0+1}Z\big)
             +O(M_0^{-1}\|Z\|).
 \end{aligned}
\]
Lemma~\ref{sds:stationary} and \(C_0>4B\) now give
\begin{equation}\label{sds:sumerror}
 \|\mathscr L Z\|\le\ct\delta^k,\qquad
 (\Id-\alpha\mathscr S)\mathscr L Z
                       =Z+O(\delta^{k+1}+d^{-B}).
\end{equation}

\subsection{A factorization and the physical column}

For \(Z=O(\delta)\) let
\[
 X(Z)=\sum_{j=0}^{n_0}(R_b Z)^j R_b,\qquad
 \mathscr D(Z)=A_\theta^* X(Z) A_\theta-m_z\theta(n)^2-Z .
\]
The expression \(\mathscr D(0)\) is \(O(\delta)\) by
\eqref{sds:linear} and \eqref{sds:Rb}.
If \(\Delta=O(\delta^k)\), \(k\ge1\), then
\begin{equation}\label{sds:riccati}
 \mathscr D(Z+\Delta)-\mathscr D(Z)
     =-(\Id-\alpha\mathscr S)\Delta+O(\delta^{k+1}).
\end{equation}
In fact
\[
 R_bA_\theta=m_zJ_\theta+O(\delta),\qquad
 A_\theta^*R_b=m_zJ_\theta^*+O(\delta)
\]
by \eqref{sds:linear} and \eqref{sds:Rb}, so the terms linear in
\(\Delta\) and independent of \(Z\) are
\[
 A_\theta^*R_b\Delta R_bA_\theta-\Delta
   =m_z^2J_\theta^*\Delta J_\theta-\Delta+O(\delta^{k+1}).
\]
Both factors carry \(m_z\) because the second orientation comes
from transposition. Each other word in the difference contains
a factor \(\Delta\) and at least one additional factor \(Z\)
or \(\Delta\), for a total norm
\(O(\delta^{k+1}+\delta^{2k})=O(\delta^{k+1})\).

Start at \(Z_1=0\), and put
\[
                 Z_{k+1}=Z_k+\mathscr L\mathscr D(Z_k).
\]
Each time choose the length in \eqref{sds:sum} for the expression
\(\mathscr D(Z_k)\) already constructed. This requires no
regular-step tests inside that expression.
Let \(k_*\) be the first \(k\) with \(\delta^k\le d^{-B}\).
If \(\mathscr D(Z_k)=O(\delta^k+d^{-B})\) for \(k<k_*\),
then \(\Delta_k=\mathscr L\mathscr D(Z_k)=O(\delta^k)\).
Equations \eqref{sds:sumerror} and \eqref{sds:riccati} give
\[
 \begin{aligned}
 \mathscr D(Z_{k+1})
 &=\mathscr D(Z_k)-(\Id-\alpha\mathscr S)
                 \mathscr L\mathscr D(Z_k)+O(\delta^{k+1})\\
 &=O(\delta^{k+1}+d^{-B}).
 \end{aligned}
\]
This closes the induction from \(Z_1=0\), since
\(\|Z_{k+1}\|\le\sum_{r=1}^k\|\Delta_r\|\le\ct_k\delta\).
For \(Z=Z_{k_*}\), \(X=X(Z)\), cancellation of consecutive powers
also gives
\[
 (\Id-R_FZ)X=R_b-(R_b Z)^{n_0+1}R_b+(R_b-R_F)ZX.
\]
Together with \eqref{sds:Rb}, this yields
\begin{align*}
 X&=R_0+O(\delta), & X A_\theta&=m_zJ_\theta+O(\delta),\\
 (\Id-R_F Z)X&=R_F+O(d^{-B}),&
 A_\theta^* X A_\theta&=m_z\theta(n)^2+Z+O(d^{-B}).
\end{align*}
Write \(A'=A_\theta\) and \(Y=A'+(A')^*+m_z\theta(n)^2\).
The required order of the noncommuting factors is determined by
\[
 \begin{aligned}
 &(\Id-R_F Z)(\Id+X(A')^*)(\Id+XA')\\
 &\quad=\Id-R_F Z+(\Id-R_F Z)X
                   \big(A'+(A')^*+(A')^*XA'\big)\\
 &\quad=\Id-R_F Z+R_F
                   \big(A'+(A')^*+m_z\theta(n)^2+Z\big)+O(d^{-B})\\
 &\quad=\Id+R_FY+O(d^{-B}).
 \end{aligned}
\]
The substitutions cost \(O(d^{-B})\) since \(X,R_F,A'\) and
\(\theta\) have bounded norms. The two terms in \(R_FZ\) cancel
exactly, proving
\begin{equation}\label{sds:factor}
 \Id+R_FY=(\Id-R_F Z)(\Id+X A_\theta^*)(\Id+X A_\theta)
                                         +O(d^{-B}).
\end{equation}
All estimates are in the joint Hilbert space, with no volume factor.

\paragraph{The forward inverse.}
Let \(r=(\Id+R_FY)u\) and take the inner product linear in its
second variable. Since \(u-r=R_F(-Yu)\), \eqref{sds:R} gives
\[
 (\eta+\Im m_z)\|u-r\|^2
 \le \Im\langle -Yu,u-r\rangle
 \le (\Im m_z)\|u\|^2+\ct\|u\|\|r\|.
\]
Writing \(v_z=\Im m_z\), the lower bound
\(\|u-r\|^2\ge\|u\|^2-2\|u\|\|r\|\) gives
\[
 \eta\|u\|^2\le(\ct+2(\eta+v_z))\|u\|\|r\|.
\]
Thus \(\|r\|\ge c_1\eta\|u\|\). Using \eqref{sds:factor},
\[
 \ct\|(\Id+XA_\theta)u\|
 \ge(c_1\eta-\ct d^{-B})\|u\|\ge\tfrac12 c_1\eta\|u\| ,
\]
since \(B>a_1=A+H\). In finite dimension this proves
\begin{equation}\label{sds:forward}
                    \|(\Id+X A_\theta)^{-1}\|\le\ct/\eta .
\end{equation}

Let \(B_2\) bound the layer width of \(X\), and take an integer
\(j_*>n_0(B_2+2)\). Define
\[
 g_0=\sum_{j=0}^{j_*-1}(-X A_\theta^*)^j X f,\qquad
                 u=(\Id+X A_\theta)^{-1}g_0 .
\]
The operator \(A_\theta^*R_0\) strictly lowers the layer by one.
The error \(A_\theta^*(X-R_0)\) has norm \(O(\delta)\)
and can raise it by at most \(B_2+1\).
A word with \(r\) errors starting on layer zero ends at a layer
at most \(r(B_2+1)-(j_*-r)\). A nonzero word therefore requires
\(r\ge j_* /(B_2+2)>n_0\), giving
\[
 \|(A_\theta^*X)^{j_*}f\|\le
  \ct^{j_*}\sum_{r\ge n_0}\binom{j_*}r\delta^r
  \le\ct_{j_*}d^{-B-3}.
\]
Also \(\mathsf K_0 f=m_zf+O(T_0)\) is supported at the origin
in layer zero, and \(\|D_*\mathsf K_0 f\|\le\ct\sqrt p\) by
\eqref{sds:Dloc}. Hence \(R_0f=m_zf+O(\delta)\) and
\[
 \begin{split}
  (\Id+X A_\theta^*)g_0&=X f+O(d^{-B}),\qquad
                g_0=m_zf+O(\delta),\qquad \|u\|\le\ct/\eta,\\
             (\Id+R_FY)u&=R_F f+O(d^{-B+a_1}).
 \end{split}
\]
The first identity telescopes with remainder
\(-X(-A_\theta^* X)^{j_*}f\). For the second line substitute
\((\Id+XA_\theta)u=g_0\) into \eqref{sds:factor}, using
\(d^{-B}\|u\|=O(d^{-B+a_1})\).

For \(\vartheta=d^{-a_1-2}\) and \(T=XA_\theta\), decompose
\(T=\sum_{|s|\le B_2+1}T_s\) into layer differences. Then
\[
 \|e^{\vartheta n}Te^{-\vartheta n}-T\|
 \le\sum_{|s|\le B_2+1}|e^{\vartheta s}-1|\|T_s\|
 \le\ct\vartheta=o(\eta).
\]
By \eqref{sds:forward} the conjugated inverse has norm at most
\(2\ct/\eta\). The source \(g_0\) lies in a fixed number of
layers, so
\[
 \|e^{\vartheta n}u\|\le\ct/\eta,\qquad
 \|\ind_{\{n>M_0/4\}}u\|
 \le \ct d^{a_1}\exp(-d^{C_0-a_1-2}/4).
\]
Since \(C_0>a_1+2\), the tail is smaller than every prescribed
power of \(d^{-1}\). We may restore \(\theta=1\) in \(Y\) acting
on \(u\) and multiply on the left by \(\Id+K_FD_*\), whose norm
is \(O(d^2)\). With \(D_{\rm all}=(L_2)_{SS}+m_z\) denoting
the \emph{full} operator including all layers, we obtain
\begin{equation}\label{sds:inside}
 u+K_F(\mathcal F D_{\rm all}\mathcal F u-f)
                      =O(d^{-B+a_1+2}).
\end{equation}

\paragraph{The error outside the recorded states.}
We prove
\begin{align}
 \|\ind_{\{x=0\}}u-m_zf\|&\le\ct\delta,\nonumber\\
 \|(\Id-\mathcal F) D_{\rm all}u\|
 +\|(\Id-\mathcal F)\mathsf K\mathcal F
                 (\mathcal F D_{\rm all}\mathcal F u-f)\|
            &\le\ct d^{-B+a_1+4}.                                 \label{sds:outside}
\end{align}
The same argument constructs the local approximation in the theorem.
Write
\[
 W_*=m_zJ_\theta-X A_\theta,\qquad
 u=g_0-m_zJ_\theta u+W_*u,\qquad \|W_*\|\le\ct\delta .
\]
For a left factor \(T'\), iterate the pure regular term \(l\) times,
\begin{equation}\label{sds:expand}
 T'u=T'(-m_zJ_\theta)^l u+
       \sum_{j<l} T'(-m_zJ_\theta)^j g_0+
       \sum_{j<l} T'(-m_zJ_\theta)^j W_*u ,
\end{equation}
with both sums starting at zero. Initially take \(T'\) equal to
one of
\[
 \ind_{\{|x|\le R\}},\qquad
 (\Id-\mathcal F)D_{\rm all},\qquad
 (\Id-\mathcal F)\mathsf K_b\mathcal F D_{\rm all}\mathcal F
\]
for any fixed \(R\ge0\).
The last two expressions include at most one full \(D_{\rm all}\)
of norm \(O(d^2)\). Each of its four hopping blocks moves the
position by two and changes the record by at most one, so the
support argument of \eqref{sds:local} applies to these left
factors, including the external \(\mathsf K_b\mathcal F\).
The replacement error in subspace norm is \(O(d^{-B+2})\).
For the external block the bounds on the input are those of
\eqref{sds:Kapprox} and the connected-set argument in the proof
of \eqref{sds:local}.

For each current \(T'\) let \(b'\) be its range bound and choose
\(l>100(b'+R+1)\). On input layers at most \(M_0/4\) the first
term in \eqref{sds:expand} encounters a terminal string of length
\(l\) before the action of \(T'\). With the local replacements,
the final position is at distance at least \(2l-b'>R\) from the
origin. For either exterior projection the final state satisfies
\eqref{sds:record}, by the margins proved after \eqref{sds:local}.
In all three cases the replaced contribution is zero. Including
the higher layers, and using \(\Im m_z>0\) and
\(\Im m_z=(\eta+\Im m_z)|m_z|^2\), we have
\[
 \begin{aligned}
 \|T'(-m_zJ_\theta)^lu\|
 &\le\ct d^{-B+2}\|u\|
      +\ct d^2\|\ind_{\{n>M_0/4\}}u\|\\
 &\le\ct d^{-B+a_1+2}.
 \end{aligned}
\]
The same support argument applies to the source terms
\(T'(-m_zJ_\theta)^jg_0\) with the whole expression expanded
from \(f\). The record then lies in a fixed ball about \(0\),
and the exterior projections annihilate the local replacements.

In the last sum of \eqref{sds:expand} replace \(T'\) by
\(T'(-m_zJ_\theta)^j W_*\) and repeat. Regular-step tests here
can only reduce the support, and there is still at most one
unrestricted \(D_{\rm all}\). For each branch at depth \(r\) the
left factor has the form
\[
 T'\prod_{\nu=1}^{r}\big((-m_zJ_\theta)^{j_\nu}W_*\big),
\]
where \(T'\) now denotes the initial factor. Before any local
replacement its norm is bounded by \(\ct d^2(\ct\delta)^r\).
The branching numbers and depths are independent of \(d\), so
the total remainder after \(n_0\) rounds is bounded by
\[
 \ct_{n_0}d^2\delta^{n_0}/\eta\le\ct_{n_0}d^{-B+a_1-1}.
\]
The separate source \((\Id-\mathcal F)\mathsf K_b\mathcal F f\)
vanishes since the connected sets from \(f\) have size at most
\(B_1+1\). Restoring \(\mathsf K\) in the exterior expression
costs at most
\[
 \|(\mathsf K-\mathsf K_b)\mathcal F\|
         (\|D_{\rm all}\|\|u\|+1)
 \le\ct d^{-B-2}(d^2/\eta+1)
\]
by \eqref{sds:Kapprox}. This proves the exterior estimate in
\eqref{sds:outside}. For the position projection at \(R=0\)
the factor \(d^2\) is absent. The source terms containing \(W_*\)
therefore have total norm \(O(\delta)\). The initial source sum
can use \(g_0=m_zf+O(\delta)\). Since
\(\dist(x_j,0)=2j\) on a regular path from the origin for
\(0<j<l\), only its zeroth term contributes to the leading
coefficient, proving the first line of \eqref{sds:outside}.

\paragraph{Order of the choices.}
Choose \(B,C_0,p_0,B_1,n_0\) first. The bound for the length
of the expansion of \(R_b\) and its layer width are now fixed.
Compute in turn the ranges of the expressions
\(\mathscr D(Z_k)\), the lengths in \eqref{sds:sum}, the
bounds for \(X,j_*,g_0\), and all ranges and lengths in
\eqref{sds:expand}. This is a finite recursion, and the local
bounds preceding \eqref{sds:local} are independent of
\(H_1,K_1,R_1,R_2\). Take \(H_1,K_1\) more than one hundred
times all the resulting bounds and \(B_1+1\). Take \(R_1\)
larger than \(K_1+20(B+3)\) and finally \(R_2\) more than one
hundred times the sum of the preceding bounds. This satisfies
all the length and projection margins.

To return to the uncompressed operator, write
\(v=\mathcal F D_{\rm all}\mathcal F u-f\in\operatorname{ran}\mathcal F\).
Since \(\mathcal F u=u\), the residual splits exactly as
\[
 \begin{aligned}
 (\Id+\mathsf K D_{\rm all})u-\mathsf K f
   &=u+K_Fv+(\Id-\mathcal F)\mathsf K\mathcal F v
       +\mathsf K(\Id-\mathcal F)D_{\rm all}u .
 \end{aligned}
\]
Equations \eqref{sds:inside} and \eqref{sds:outside} bound its
norm by \(\ct d^{-B+a_1+4}\). Applying
\((\Id+\mathsf K D_{\rm all})^{-1}\), of norm at most
\(\ct d^{a_1+2}\) by \eqref{sds:K}, and using
\((\Id+\mathsf K D_{\rm all})^{-1}\mathsf K=\mathsf G\), we obtain
\begin{equation}\label{sds:recover}
          \|u-\mathsf Gf\|\le\ct d^{-B+2a_1+6}.
\end{equation}
As \(B>10a_1+100\), this proves \eqref{sds:weak}. For any fixed
\(R\) the source terms retained from \eqref{sds:expand} after
local replacement define a vector \(v_R\) supported on a fixed
ball, with all record variables in a fixed ball. Extend
\(v_R,\mathsf G\) by zero on \(S^c\). The equality
\(\sqrt{p_*}\mathsf Gf=\mathsf G\delta_0\) and the sign in
\eqref{sds:reduce} give
\[
 \|P_{B_R(0)}(F\delta_0+\sqrt{p_*}\,\overline{v_R})\|
  \le \ct\sqrt{p_*}\,d^{-B+2a_1+6}+O(d^{-B}).
\]
Here the norm is that of \(L^2\) of the product field with values
in \(\ell^2(\Lambda)\), including positions outside \(S\).
Increasing \(B\) at the outset gives the desired accuracy.
Translation gives the assertion at any specified root.
Multiplication by local anchor indicators is contractive and
only increases the required radius by a fixed amount.

\subsection{Positive path bounds and local matrices}

The estimate in \eqref{sds:recover} controls a column in mean square.
For fluctuations at one site we also need a pointwise majorant
stable under changes of the input. To obtain it, fix the radius
of the column restriction and its required precision. All lengths,
the multiplicities for a fixed sequence of sites and the constants
in the next argument may depend on these two choices. In particular
none of the bounds below involves the reciprocal of a color mass.

\begin{lemma}\label{sds:path}
In the approximation \(Z_{ji}\) to \(\ind_{\{i,j\in S\}}F_{ji}\),
group each product by its spatial path and successive records,
composing the color maps before taking absolute values.
Each resulting term follows a path from \(i\) to \(j\) made
of distance-two steps and moves within bounded
connected sets. A move inside a set may have the same initial
and final position. For a path with \(l\) distance-two steps,
counting all vertices of its connected sets as visited,
its absolute contribution is at most
\begin{equation}\label{sds:pathbound}
       \ct\,\sigma^{-l}
          \prod_{\substack{y\text{ visited}\\y\notin\{i,j\}}}
                         (s_y+p_*),
\end{equation}
where each vertex is counted once. The bound can be used for
each term on \(i,j\in S\). For diagonal entries conditional on
\(i\in S\), variation with respect to one other variable
\((s_y,\zeta_y)\) needs only the paths visiting \(y\), with its
factor removed from the product and the constant increased.
\end{lemma}

\begin{proof}
In the finite source terms, the factors \(T_c,D_0T_c\) have
already been expanded locally. The four blocks of \eqref{sds:split}
and the regular steps all pay \(O(1/\sigma)\) per step.
For each of their two endpoints missing in either the input
or output record they pay an additional factor \(\sqrt{p_*}\).
This follows from the four changes of coordinates in
\eqref{sds:embedding}. A regular step pays \(\sqrt p\le\sqrt{p_*}\)
for the missing point. For a connected term of \(\mathsf K_b\)
the corresponding cost is \(\sqrt{p_*}\) for each missing point
in its set on each side, by the computation in \eqref{sds:group}.
For pointwise bounds the remaining color maps are bounded in
the supremum norm of color functions. The maps \(P_0,E_c\)
are bounded in this norm, taking conditional averages costs at
most one, and for each fixed color configuration the entries of
\(\Delta_C\) are bounded by \(\ct 2^{|C|}\). The other colors
are left untouched. In particular no normalized indicator of a
rare color has to be bounded pointwise.

Here is the count allowing repeated visits. Let \(C_a\) be
the two endpoints of a step or the whole connected set for
a move, and let \(U_a\) be the record after operation \(a\).
Record-preserving diagonal factors need no charge. We have
\(U_0=\{i\}\), \(j\in U_n\) after the last operation, and
\(U_{a-1}\triangle U_a\subseteq C_a\). Put \(R=U_n\setminus\{j\}\)
and \(V=\bigcup_a C_a\). The number of factors \(\sqrt{p_*}\)
credited to \(v\) is
\[
 m_v=\sum_{a:v\in C_a}
   \big(\ind_{\{v\notin U_{a-1}\}}+\ind_{\{v\notin U_a\}}\big).
\]
For \(v\in V\setminus\{i,j\}\), its first input and last
output give \(m_v\ge 2-\ind_{\{v\in R\}}\), even if they
belong to the same operation. For \(i\ne j\) we have \(m_j\ge1\).
More explicitly, if \(V'=V\setminus\{i,j\}\), then
\[
 \begin{aligned}
 \sum_v m_v
 &\ge 2|V'\setminus R|+|V'\cap R|+\ind_{\{i\ne j\}}\\
 &\ge 2|V'\setminus R|+|R|,
 \end{aligned}
\]
since \(R\setminus V'\subseteq\{i\}\setminus\{j\}\). This last
inclusion also covers the path with no nontrivial step.
For each final mark use
\[
 |(W_1\phi)(s_y,\zeta_y)|
      \le\ct(s_y+p_*)p_*^{-1/2}\|\phi\|_\infty ,
\]
by \eqref{sds:embedding}. Evaluate the tensor product one color at
a time. Multiplication by \(\sqrt{p_*}\) in the physical column
cancels the normalization at the final position. The absolute
value of a term is therefore at most
\[
 \begin{aligned}
 \ct\sigma^{-l}p_*^{(\sum_v m_v-|R|)/2}
                    \prod_{v\in R}(s_v+p_*)
 &\le \ct\sigma^{-l}p_*^{|V'\setminus R|}
                    \prod_{v\in R\cap V'}(s_v+p_*)\\
 &\le \ct\sigma^{-l}\prod_{v\in V'}(s_v+p_*).
 \end{aligned}
\]
The possible factor \(s_i+p_*\le2\) is absorbed in the constant.
Before the last evaluation the coefficients and color maps are
deterministic. For \(i=j\), changing a variable away from \(i\)
therefore changes only terms visiting that variable. Bounding the
two evaluations separately removes its factor as claimed.
\end{proof}

\paragraph{Auxiliary occupation.}
Let \(S_{\rm aux}\) be an independent copy of \(S\) and
\(S^+=S\cup S_{\rm aux}\). We denote conditional probability and
expectation over \(S_{\rm aux}\) by \(\PP_+\) and \(\E_+\).
For any set \(D\) of internal vertices of a path we have
\[
 \prod_{y\in D}(s_y+p_*)
 \le (1+p_*)^{|D|}\prod_{y\in D}\big(s_y+(1-s_y)p_*\big)
 =(1+p_*)^{|D|}\E_+\ind_{\{D\subset S^+\}} .
\]
Counting each vertex only once is essential here. For occupied
endpoints in a fixed ball, the matrix of absolute values of the
approximating entries is consequently dominated entrywise by
\begin{equation}\label{sds:positive}
          \ct\,\E_+\sum_{\operatorname{length}(w)\le l_1}
                              w(T^+,A^+),\qquad
       T^+=(L_2)_{S^+ S^+},\qquad A^+=\mathcal A_{S^+ S^+} .
\end{equation}
The sum is over words, including the identity, and the matrices
are restricted to a larger fixed ball containing every possible
visited vertex. They are extended by zero at absent sites.
For each connected move choose a nearest-neighbor walk visiting
the entire set and joining its endpoints, of length at most a fixed
multiple of its size. For instance follow a spanning tree and
finish at the prescribed endpoint. Allowing all such walks gives
the bound. Each resulting walk has at most a fixed number of
decompositions into the original bounded steps and recorded
sets. Indeed for a fixed decomposition the set in a connected move
is the set visited in that segment, and the possible changes of
record occur only at the bounded number of visited sites.
Color operations were bounded before this counting.
The degree \(l_1\) can be chosen before any probability estimates
on the nonnegative words.

We specify the convention for exceptional events in this
domination. For fixed \(l_1\) the sum \(W^+\) in
\eqref{sds:positive} has norm at most \(d^b\) deterministically,
for some fixed \(b\), by the row sums. For an event \(\mathcal D\)
of the joint field,
\[
 \begin{aligned}
 \PP\big(\|\E_+[\ind_{\mathcal D}W^+]\|>d^{-P'}\big)
 &\le d^{P'}\E\E_+[\ind_{\mathcal D}\|W^+\|]\\
 &\le d^{P'+b}\PP(\mathcal D).
 \end{aligned}
\]
Thus one can take the joint failure exponent larger than
\(P'+b+P\) for a final failure bound \(d^{-P}\). An additional
union of \(O(d^a)\) tests costs \(a\) in this exponent, up to a
fixed slack. Conditioning on \(k\) prescribed occupations and
at most \(c_1 d\) vacancies at other sites of one product field
costs at most
\[
 p_*^{-k}(1-2p_*)^{-c_1d}\le \ct_{k,c_1}d^{13k/10}
\]
for the original or the enlarged field. We shall use these rules
only after the length of the words has been fixed.

\begin{lemma}\label{sds:word}
On any fixed ball the norms of \(T^+,A^+\) are bounded by a
constant with any prescribed polynomial failure exponent.
The same holds for each bounded-length word. For every fixed
\(\xi>0\), between occupied points in different nearest-neighbor
components the entries of all the indicated words are bounded by
\(\ct d^\xi/\sigma\) with arbitrary polynomial accuracy.
\end{lemma}

\begin{proof}
The enlarged field is independent from site to site with density
\(q_+=2p_*-p_*^2\). On a ball of fixed radius \(R\), the probability
of an occupied degree at least \(k\) anywhere is bounded by
\[
 |B_R|\binom{2d}{k}q_+^k
 \le \ct_R d^R (4dp_*)^k/k!=O_{R,k}(d^{R-3k/10}).
\]
Likewise a component of size at least \(k\) contains a connected
witness of size \(k\). To count witnesses through a specified vertex,
enumerate a rooted plane
tree with \(k\) vertices and assign directions to its edges.
There are at most \(4^k(2d)^{k-1}\) such encodings, and witnesses
with \(k\) distinct vertices cost \((2p_*)^k\). Choose \(k\)
after the radius and the probability exponent. All local counts
below may use a larger fixed ball to include the neighbors of
any vertex under consideration.

Split \(T^+\) by change of distance to the center. Denote the
outward part by \(U\), with inputs indexing columns. Each site has
\(O(d^2)\) possible children. Since \(d^2q_+\asymp \sigma^2\), the
probability that a specified column contains more than
\(\ct\sigma^2\) occupied children is at most \(\exp(-c_1\sigma^2)\)
for a sufficiently large constant. The last two steps of a geodesic
to a specified output use only its \(O_R(1)\) nonzero coordinates
relative to the center. Therefore on the joint event,
\[
 \max_x\sum_y U_{yx}\le\ct_R\sigma,\qquad
 \max_y\sum_x U_{yx}\le\ct_R/\sigma,
\]
so that
\[
 \|U\|^2\le \big(\max_x\sum_y U_{yx}\big)
                \big(\max_y\sum_x U_{yx}\big)\le\ct_R .
\]
The level-preserving part and the restriction to all steps using a
specified axis each have \(O_R(d)\) possible entries per row and
column. The preceding binomial bound, with \(2d\) replaced by
\(\ct_R d\), bounds the occupied counts by a constant, even after
a union over all \(d\) axes. Both restrictions have norm
\(O_R(1/\sigma)\). These bounds and the degree estimate for \(A^+\)
give the asserted estimates for words by submultiplicativity.

For the estimate on individual entries, we prove it also on
coordinate slices of the given ball. Such slices arise by fixing
some coordinates at prescribed values. A word of length \(l\)
will be tested on slices with at most \(l_1-l\) fixed coordinates.
The ball in this assertion is finite and each fixed coordinate
has only a bounded number of possible values within the ball.
There are therefore at most polynomially many tests. Induct on \(l\),
allowing the factor \(d^{l\zeta}\), with
\(0<\zeta<\xi/(l_1+1)\). The claim for \(l=0\) follows from
the identity matrix. Let \(i,j\) be occupied points in distinct
components in the slice. Choose a free coordinate on which they
differ. Decompose the word by the first step moving in that
coordinate. The earlier part is confined to the subslice of \(i\)
obtained by fixing that coordinate. If the first crossing is a
\(T^+\) step, its norm costs \(O(1/\sigma)\) as above.

For a nearest-neighbor crossing, let \(v\) be the earlier
subslice word applied to \(\delta_i\), and let its length be \(l'\).
There are a bounded number of sites in the subslice component
of \(i\). After the crossing any occupied site reached from
these belongs to the component of \(i\) in the original slice.
Apply the shorter-word induction to the remaining word from each
of these sites to \(j\). For the part \(v'\) outside this subslice
component, induction inside the subslice gives
\[
         \|v'\|_\infty\le \ct d^{l'\zeta}/\sigma,\qquad
         \|v'\|_2\le\ct .
\]
For one of the two directions \(u\) of the crossing write
\(\mathscr H\) for the input on the subslice, and omit terms for
which \(x+u\) is outside the slice in the ball. The squared norm
of the shifted vector after restriction to the occupied sites is
\[
 \begin{aligned}
 Y_u&=\sum_x |v'_x|^2\ind_{\{x+u\in S^+\}},&
 M&=\ct d^{2l'\zeta}/\sigma^2,\\
 \E[Y_u\mid\mathscr H]&\le q_+\|v'\|_2^2\le \ct p_*,&
 \Var(Y_u\mid\mathscr H)&\le q_+\sum_x |v'_x|^4\le \ct M p_*.
 \end{aligned}
\]
Here the variables at the distinct sites \(x+u\) remain independent
given \(\mathscr H\). Both estimates for \(v'\) are tested on
\(\mathscr H\), without conditioning on the endpoint \(j\) being
occupied or on any connectivity test outside the subslice.
As \(p_*\sigma^2=O(d^{-3/5})\), for \(t'=M d^{2\zeta}\) we get
\[
 \PP(Y_u>2t'\mid\mathscr H)
 \le \exp\!\left(-\frac{(t')^2}{\ct M p_*+2Mt'/3}\right)
 \le \exp(-c_1 d^{2\zeta})
\]
on the subslice tests, by Bernstein's inequality. The number
of free-coordinate choices, subslices, starting points, words
and crossing positions is bounded by a fixed power of \(d\).
Thus the contribution of \(v'\) after the two possible crossings
and the remaining word is bounded by
\(\ct\sum_{u}Y_u^{1/2}\le\ct d^{(l'+1)\zeta}/\sigma\)
on the joint event. Since \(l'+1\le l\), this closes the induction.
\end{proof}

The norm bound in \eqref{sds:gram} now follows from
\eqref{sds:positive}. To pass its entry estimate to points \(i,j\)
in distinct \emph{original} components, we check a possible
connection added by the auxiliary sites. On the event of bounded
local component sizes in the enlarged field, such a connection
inside the ball has a simple path of bounded length with at least
one vertex originally absent. If the number of missing internal
vertices is \(a'\ge1\), enumerate the original part from \(i\)
up to the first missing vertex, and the remainder backwards from
\(j\) until the same vertex is reached. Original occupied neighbors
give a bounded number of choices once the original degree test
passes, and each of the other \(a'-1\) missing sites gives at most
\(2d\) choices. The first missing vertex has at most two choices,
being adjacent to two specified distinct vertices. Thus the
conditional cost is at most
\[
                \ct\sum_{a'\ge1}(2d)^{a'-1}p_*^{a'}\le\ct p_* .
\]
The failure of the size or degree tests is handled by the
conditional expectation estimate after \eqref{sds:positive}.
In particular, if the conditional exceptional contribution is
at most \(d^{-P'}\), the off-component bound for the approximation
is at most \(\ct(d^{\xi/2}/\sigma+p_*+d^{-P'})\) on the original
tests. For the error matrix \(E_L\) of the approximation in a ball
of radius \(R\), choose the precision of \eqref{sds:recover} to
give \(L^2\) error \(d^{-L'}\) per column. Then
\[
 \PP\big(\|\,|E_L|\,\|>d^{-P'}\big)
 \le d^{2P'}\E\|E_L\|_{\HS}^2
 \le \ct_R d^{2P'+R-2L'}.
\]
Choose \(P'>1\) and then \(2L'>2P'+R+P+1\) for the requested
failure exponent \(P\). This proves \eqref{sds:gram}.

\subsection{Fluctuations at a singleton}

We require accuracy at the scale of a single distance-two edge.
The centering in the next estimate concerns the true conditional
mean, which we will compute to the same accuracy below.

\begin{lemma}\label{sds:concentration}
Let \(\gamma_h=\E[F^{[h]}_{ii}\mid i\in\mathcal I]\).
For any fixed \(l\ge2\) and \(\xi>0\),
\begin{equation}\label{sds:fluctuation}
 \|F^{[h]}_{ii}-\gamma_h\|_{L^l(i\in\mathcal I)}
                          \le \ct_{l,\xi} d^\xi/\sigma,\qquad
                     |\gamma_h-g|\le\ct\delta .
\end{equation}
\end{lemma}

\begin{proof}
The reduction \eqref{sds:reduce} contributes
\(O(d^{-B})\) for every fixed \(B\). By \eqref{sds:weak} and the
normalization of \(f\),
\[
 \begin{aligned}
 \E\big[|F_{ii}^{[h]}+\overline{m_z}|^2\mid i\in S\big]
   &\le \ct\delta^2,\\
 |\gamma_h-g|
   &\le \left(\frac{\ct\delta^2}
                  {\PP(i\in\mathcal I\mid i\in S)}\right)^{1/2}
                   +|m_z-\mathfrak m(e)|\le\ct\delta .
 \end{aligned}
\]
Indeed \(\PP(i\in\mathcal I\mid i\in S)=(1-p_*)^{2d}=1-o(1)\)
and \(\mathfrak m\) has bounded derivative in a neighborhood of
the specified interval on the chosen branch.

Condition on \(i\in\mathcal I\), fixing the unused root color
to zero. It has conditional probability at least one half and
does not affect the true inverse. The remaining independent
variables are \((s_j,\zeta_j)\) outside \(B_1(i)\).
Choose the finite approximation \(Z=Z_{ii}\) with precision to
be fixed below. Let \(\omega_j\) be its oscillation as the
single variable at \(j\) varies over its possible values, all
others fixed. For every fixed \(\epsilon>0\) we claim, with
arbitrary polynomial accuracy, that
\begin{equation}\label{sds:osci}
 \max_j\omega_j\le d^\epsilon/\sigma^2,\qquad
                 \sum_j(s_j+p_*)\omega_j\le d^\epsilon .
\end{equation}
Only sites in the fixed approximation ball occur. For a term
\(\pi\) of the diagonal approximation let \(D_\pi\) be its set
of visited sites other than \(i\) and \(l_\pi\) its number of
distance-two steps. Lemma~\ref{sds:path} gives
\[
 \begin{aligned}
 \sum_j(s_j+p_*)\omega_j
 &\le\ct\sum_\pi\sigma^{-l_\pi}
   \sum_{j\in D_\pi}(s_j+p_*)\!
    \prod_{v\in D_\pi\setminus\{j\}}(s_v+p_*)\\
 &\le\ct\sum_\pi\sigma^{-l_\pi}\prod_{v\in D_\pi}(s_v+p_*)
 \le \ct\,\E_+(W^+)_{ii}
 \end{aligned}
\]
because \(|D_\pi|\) is bounded. Apply \eqref{sds:positive} and
Lemma~\ref{sds:word} with the conditional exceptional-set estimate.

For the first estimate force \(j\) to be present in the
auxiliary occupation, including when originally absent.
The estimates for positive words still have arbitrary polynomial
accuracy since this one additional prescribed site costs at
most a fixed power of \(d\). In the positive path bound, the
selected site \(j\) is visited, possibly as part of a connected
set. Cut the resulting closed word at a visit to \(j\).
There are a fixed number of cut choices. Both resulting path
sums are entries of bounded-length words between \(i\) and \(j\).
If these sites are in different enlarged components, each costs
\(O(d^{\epsilon/4}/\sigma)\) by Lemma~\ref{sds:word}.
Since \(j\) is outside the nearest-neighbor ball of \(i\), adding
\(j\) alone leaves \(i\) isolated. The simple path count used
after that lemma bounds the cost of an auxiliary connection
by \(\ct p_*\), on the local degree and size tests, which suffice
by the conditional expectation estimate. The forced point
increases the original local degrees by at most one. Each cut
contributes at most the product of the two word entries, with
both entries bounded by the word norms on the connection event.
Consequently, uniformly over this polynomial list of \(j\)'s,
\[
 \omega_j\le\ct\big(d^{\epsilon/2}\sigma^{-2}+p_*+d^{-2}\big)
              \le d^\epsilon/\sigma^2 .
\]
This proves \eqref{sds:osci}.

Let \(Z^{(j)}\) result from independently resampling the variable
at \(j\), and let \(\E'_j\) average only that new variable. Then
\[
 V_Z=\sum_j\E'_j|Z-Z^{(j)}|^2
       \le\sum_j(s_j+p_*)\omega_j^2 .
\]
Indeed the reduced variable at a vacant site changes with
probability \(p_*\). Once the approximation is fixed, the number
of variables and the absolute values of the approximating
entries are bounded by powers of \(d\), by \eqref{sds:pathbound}.
Write \(V_Z\le d^{b_1}\) for the resulting deterministic bound.
On the event \(\mathcal G\) in \eqref{sds:osci},
\(V_Z\le(\max_j\omega_j)\sum_j(s_j+p_*)\omega_j
 \le d^{2\epsilon}/\sigma^2\).
Choosing the failure exponent \(P>(b_1+2)l'\) gives
\[
 \|V_Z\|_{l'}
 \le d^{2\epsilon}/\sigma^2+d^{b_1}\PP(\mathcal G^c)^{1/l'}
 \le \ct_{l'}d^{2\epsilon}/\sigma^2\qquad(l'\ge1).
\]

To pass to moments, decompose \(Y=\sum_D Y_D\) in the orthogonal
product subspaces with centered factors on \(D\) and constant
factors elsewhere. Then
\[
 \frac12\sum_j\E |Y-Y^{(j)}|^2
 =\sum_D |D|\,\E|Y_D|^2
 \ge\sum_{D\ne\varnothing}\E|Y_D|^2=\Var Y .
\]
For \(W=Z-\E Z\), \(Y=|W|^{l'}\), the power difference satisfies
\[
 |Y-Y^{(j)}|^2
 \le 2(l')^2\big(|W|^{2l'-2}+|W^{(j)}|^{2l'-2}\big)
                         |Z-Z^{(j)}|^2 .
\]
Since the two copies have exchangeable joint law, the two terms
make the same contribution in expectation. For \(l'>1\)
H\"older's inequality now gives
\[
 \begin{aligned}
 \|W\|_{2l'}^{2l'}&=\|W\|_{l'}^{2l'}+\Var Y\\
 &\le\|W\|_{l'}^{2l'}+2(l')^2\E |W|^{2l'-2}V_Z\\
 &\le\|W\|_{l'}^{2l'}+
          2(l')^2\|W\|_{2l'}^{2l'-2}\|V_Z\|_{l'} .
 \end{aligned}
\]
Dividing by \(\|W\|_{2l'}^{2l'-2}\) when nonzero and using
monotonicity yields
\(\|W\|_{2l'}^2\le\|W\|_{l'}^2+2(l')^2\|V_Z\|_{l'}\).
The starting bound is \(\|W\|_2^2\le \E V_Z/2\).
Iteration up to the next dyadic integer above \(l\) proves
\(\|W\|_l\le\ct_l d^\epsilon/\sigma\).
The mean of \(Z\) is bounded by \eqref{sds:weak} and
\eqref{sds:recover}. Applying the moment argument also at \(2l\)
and using the deterministic bound for the physical inverse on
\(S\) gives an \(L^{2l}\) bound \(\ct_l d^{a_1}\) for the
approximation error.
For \(D=F_{ii}^{[h]}-Z\), impose \(\|D\|_2\le d^{-L'}\)
in \eqref{sds:recover}, including the cost of conditioning.
Choose \(L'>(l-1)(a_1+4)\) before fixing the approximation.
With \(\vartheta=1/(l-1)\),
\[
 \begin{aligned}
 \frac1l&=\frac{\vartheta}{2}+\frac{1-\vartheta}{2l},\\
 \|D\|_l&\le\|D\|_2^\vartheta\|D\|_{2l}^{1-\vartheta}
       \le\ct_l d^{(a_1(l-2)-L')/(l-1)}\le\ct_l d^{-4}.
 \end{aligned}
\]
As \(|\gamma_h-\E Z|\le\|D\|_l\), adding twice this error and
taking \(\epsilon<\xi\) proves \eqref{sds:fluctuation}.
\end{proof}

\subsection{Deleting the component of a source}

Fix the intended site set \(P\) of one anchor component.
It is either a singleton or a specified three-site path.
The event prescribing that component is handled by first
deleting it. In the deleted sample all sites in
\(B_1(P)=\{x:\dist(x,P)\le1\}\) are vacant. The conditional law
outside this set agrees with that obtained by prescribing the
component and its required colors, since all constraints on the
component lie inside \(B_1(P)\). Moreover
\[
 \PP(S\cap B_1(P)=\varnothing)=(1-p_*)^{|B_1(P)|}
 \ge 1-|P|(2d+1)p_*=1-O(dp_*).
\]
Thus unconditional fixed-site tests of arbitrary polynomial
accuracy transfer to this deleted sample. In physical signs the
candidate matrix in \eqref{sds:reduce}, omitting \(E_\lambda\), is
\[
 e\Id+\diag y_S^{[h]}-(\lambda M'-M^2)/\sigma-(L_2)_{SS}.
\]
The matrices \(M,M'\) and \(M^2\) are block diagonal over the
candidate components, with rules determined on each component.
Hence the principal block complementary to \(P\) coincides
exactly with the matrix of the deleted sample. Denote its
inverse by \(C^-\). Restoring \(E_\lambda\) in either sample
changes the inverse in norm by at most
\(\ct d^3/(\lambda\sigma\eta^2)\), negligible to every fixed
polynomial order. In what follows the component and level
descriptions refer to the remaining candidates. The bounds
\eqref{sds:gram} apply to \(|C^-|\) on each fixed ball.
They do not require the endpoints to be anchors.

Put \(h_P(y)=\dist(y,P)\). Thus every remaining candidate is
at level at least two. In a sufficiently large fixed ball write
\(\mathcal V=\{y\in S:h_P(y)=2\}\) and
\(\mathcal V_1=\mathcal V\cap\mathcal I\).
We now prove two estimates on the geometry underlying the positive
words. Throughout these local arguments we enlarge the fixed ball
to include the support of all walks and their nearest neighbors.
The constants can depend on the initial ball and on the word
lengths. The case of a single starting shape suffices, since
the number of possible shapes about sites of a fixed ball is
polynomial in \(d\).

\paragraph{Radial edges.}
In the auxiliary field discard samples with a new point in \(P\)
or its nearest-neighbor boundary, for a conditional probability
cost \(O(dp_*)\). For estimates requiring better precision below,
we will instead discard only samples with a new point of \(P\).
We state the geometric estimates in a form valid in either case.
Call an oriented distance-two edge \(x\to y\) upward if
\(h_P(y)=h_P(x)+2\), and \(x\) a parent of \(y\). A point
\(u\in P\) attaining \(h_P(x)\) satisfies
\[
 h_P(y)\le\dist(y,u)\le2+\dist(x,u)=h_P(y).
\]
Thus \(x\) lies two steps along a geodesic from \(y\) to \(u\),
giving only a bounded number of possible parents in a fixed ball.
A distance-two step with absolute height
difference less than two uses at least one of a bounded number
of specified axes at its starting position, since using only
axes outside all displacements to \(P\) would increase every
distance to \(P\) by two. There are \(O(d)\) such steps.
Consequently their occupied submatrix in \(T^+\) has norm
\(O(1/\sigma)\) with any prescribed polynomial failure exponent,
by the local degree estimate of Lemma~\ref{sds:word}.

Remove also all upward edges to a child with two or more occupied
parents, and the transposed edges. This costs \(O(1/\sigma)\)
in operator norm with the same probability convention. To verify
the claim, fix one parent \(x\). An alternative parent sharing a
child is in its layer, at distance two or four. The numbers of
geometric choices are \(O(d)\) and \(O(d^2)\), respectively.
Indeed for a point of the same layer, take a point of \(P\)
realizing its distance to \(P\). Along a shortest path of length
two or four from \(x\), at least half the unit steps must reduce
the distance to this chosen point of \(P\). Thus the number of
new axes is at most one or two. By the binomial upper tail the
numbers of occupied choices are at most \(\ct\) and
\(\ct\sigma^2\), respectively. Each distance-two pair has
\(O(d)\) possible common children, and each distance-four
pair at most six. Given the parent layer, the prospective
shared children form a measurable set \(D_x\) with
\(|D_x|\le\ct(d+\sigma^2)\le\ct' d\), on the stated counts.
The child layer is independent of the parent layer, so that
\[
 \PP\big(|D_x\cap S^+|\ge k\mid \text{parent layer}\big)
 \le \binom{|D_x|}{k}q_+^k
 \le (\ct dp_*)^k/k!.
\]
Take \(k\) large enough to cover the polynomial list of \(x\)'s
and the desired failure exponent. Both row and column sums of
the removed matrix are \(O(1/\sigma)\).
All these arguments can be made on the unconditioned auxiliary
field first, followed by the local occupancy or vacancy restrictions.
The same geometric tests hold for the original field.

We shall use two different estimates for upward edges landing
at members of a component of size at least \(l\), for \(l=2,3\).
If \(U^+\) denotes the upward part of \(T^+\), and \(P_{\ge l}^+\)
denotes this restriction on the output, then, for every
\(\epsilon>0\), with arbitrary polynomial accuracy,
\begin{equation}\label{sds:landing}
 \|P_{\ge2}^+ U^+\|\le \ct d^\epsilon\delta,\qquad
 \|P_{\ge3}^+ U^+\|\le \ct d^\epsilon dp_* .
\end{equation}
For a given parent at most \(O(d^{l+1})\) connected witnesses
of size \(l\) can contain a child, by choosing a geometric
child and a rooted tree. On the bounded component size test
each component accounts for at most a fixed number of occupied
children, so a fixed fraction of the witnesses can be chosen in
distinct components. With \(b_l=d^{l+1}p_*^l\), the probability
of \(k\) disjoint occupied witnesses is at most
\[
 \frac{(\ct_l b_l)^k}{k!}
 \le \left(\frac{\ct_l\exp(1)b_l}{k}\right)^k .
\]
This estimate is made before conditioning on component sizes.
For \(k=\lceil d^\epsilon(1+b_l)\rceil\) it beats every fixed
power of \(d^{-1}\), also after summation over the parents.
The column count is at most \(\ct d^\epsilon(1+b_l)\), and
the row count is bounded by the geometric parent count. Thus
\[
 \begin{aligned}
 \|P_{\ge l}^+ U^+\|^2
 &\le \ct\, d^\epsilon(1+b_l)/\sigma^2,\\
 b_2/\sigma^2&\asymp d^{.40-.70}=d^{-.30}=\delta^2,\\
 b_3/\sigma^2&\asymp d^{.10-.70}=d^{-.60}\asymp (dp_*)^2.
 \end{aligned}
\]
Since \(b_l\to\infty\) in both cases, taking square roots proves
\eqref{sds:landing}, also for \(S\) in place of \(S^+\).

\subsection{The contribution of dimers and the scalar center}

\paragraph{Scale hierarchy guide.}
The estimate \eqref{sds:landing} for one arrival at a nonisolated
site loses \(\delta\). Even two such losses leave
\[
 \delta^2=d^{-3/10}\asymp dp_*,
 \qquad (dp_*)^2\asymp d^{-3/5}\ll\sigma^{-1}
             \asymp d^{-7/20}\ll dp_* .
\]
The deterministic shift of order \(dp_*\) must therefore be kept
in the mean. To obtain a return estimate below that scale, we
isolate genuine transitions within dimers and show that the other
off-diagonal contributions involve two arrivals at components of
size at least three, up to a cost of order \(\sigma^{-1}\).

\begin{lemma}\label{sds:refined}
In the deleted sample, with arbitrary polynomial accuracy,
for every fixed \(\xi>0\),
\begin{align}
 \|\off(|C^-|_{\mathcal V_1,\mathcal V_1})\|
                  &\le d^\xi(\sigma^{-1}+(dp_*)^2),\nonumber\\
 \||C^-|_{\mathcal V_{\ge3},\mathcal V_1}\|
                  &\le d^\xi(\sigma^{-1}+dp_*),
                                                        \label{sds:refinedcross}
\end{align}
where \(\mathcal V_{\ge3}\) denotes the sites of \(\mathcal V\)
in remaining candidate components of size at least three.
\end{lemma}

\begin{proof}
We refine \eqref{sds:positive} by keeping track of connected
moves on two sites. For an occupied pair its block in
\(\mathsf K[\{u,v\}]\), before inversion, has diagonal entries
\[
 d_0=-\sigma^{-1}-e-m_z-\ii h\eta_{\rm b}
           \quad\text{or}\quad d_1=d_0-\lambda^2/\sigma,
\]
and off-diagonal \(b'=\lambda/\sigma\), since the pair is
fully read. For \(a',c'\in\{0,1\}\) the inverse block is
\[
 \frac{1}{d_{a'}d_{c'}-(b')^2}
 \begin{pmatrix}d_{c'}&-b'\\-b'&d_{a'}\end{pmatrix}.
\]
As \(d_0=O(1)\) and \(-\Im d_0\ge c_1\), the three possible
determinants satisfy
\[
 \begin{aligned}
 |d_0^2-(b')^2|&\ge (b')^2-|d_0|^2\ge (b')^2/2,\\
 |d_1^2-(b')^2|&\ge |d_1|^2-(b')^2\ge c_2\lambda^4/\sigma^2,\\
 |d_0d_1-(b')^2|&\ge|\Im d_0|\,|2\Re d_0-\lambda^2/\sigma|
                      \ge c_2\lambda^2/\sigma .
 \end{aligned}
\]
Consequently the inverse off-diagonal is \(O(\sigma/\lambda)\)
in every case. Subtractions of singleton terms in
\(\Delta_{\{u,v\}}\) leave this entry unchanged. All terms moving
across a two-site set are thus negligible to every polynomial
order even after summing over the polynomially many paths, also
with the optional large-component modification.

A connected move on two sites beginning and ending at the same
position is dominated by a bounded diagonal in the auxiliary
field. It only asks for an occupied nearest neighbor, whose
number is bounded on the degree tests. Such a move is allowed
to change colors and marks in the original expansion. The claim
about the diagonal concerns the physical \emph{positive path bound}
after the product in \eqref{sds:pathbound} has been imposed.
Every move on a connected set of size at least three has both
endpoints in the auxiliary set of component size at least three.
The sum over its possible realizations has bounded norm on the
local size tests, by the bounded number of such connected subsets
and endpoints in a bounded component. We have therefore dominated
the absolute values by sums of bounded-length words with factors
\(T^+\), bounded nonnegative diagonal matrices, and bounded
nonnegative matrices supported at both ends on \(P_{\ge3}^+\).
This argument can equivalently be applied by first recording the
types of all moves and bounding the sums over choices of their
visited connected sets in the auxiliary sample. The polynomial
bound on exceptional samples is unchanged.

For this argument discard auxiliary fillings of \(P\) only, at
conditional cost \(O(p_*)\) times a bounded norm on the good
events. In particular there is no level zero. Remove from \(T^+\)
the nonradial steps and those at multiply parented children
as above, at cost \(O(1/\sigma)\) in each word, by telescoping
one replacement at a time between
bounded factors. Denote the retained upward matrix by \(U^+\).
For any diagonal multiplier \(D'\) and distinct \(x,x'\),
\[
 [(U^+)^*D'U^+]_{xx'}
    =\sum_y U^+_{yx}D'_{yy}U^+_{yx'}=0,
\]
because each retained child has at most one parent. In a word of
radial steps and diagonal factors, replace each consecutive ascent
and descent, including intervening diagonal factors, by this
diagonal product. When no such pair remains, the steps descend
and then ascend. From level two an initial descent would reach
the empty level zero. Thus any nonzero reduced word from level
two has only ascents, and its level-two compression is diagonal.

For a vector \(v\) supported on the original \(\mathcal V_1\),
the part of such a word reaching \(P_{\ge3}^+\) is bounded by
\begin{equation}\label{sds:hit}
       \ct\big(d^\epsilon dp_*\|v\|+\|P_{\ge3}^+ v\|\big).
\end{equation}
If an upward step remains, use the second estimate of
\eqref{sds:landing} at the last one. Otherwise use the diagonal
bound. For the second term of \eqref{sds:hit} we have
\begin{equation}\label{sds:extratriple}
            \E_+\|P_{\ge3}^+ v\|^2
                         \le\ct(dp_*)^2\|v\|^2
\end{equation}
on the original local tests. A connected triple through an original
singleton \(x\) must have two new sites or have one new neighbor
and an original site at distance two. In the second case there
are at most \(\ct\sigma^2\) such sites by the local tests and at
most two intermediate neighbors per site. Hence, writing
\(D^+_3\) for the support of \(P_{\ge3}^+\),
\[
 \begin{aligned}
 \PP_+(x\in D^+_3)&\le \ct d^2p_*^2+\ct\sigma^2p_*
                        \le\ct(dp_*)^2,\\
 \E_+\|P_{\ge3}^+v\|^2&=\sum_{x\in\mathcal V_1}|v_x|^2
                             \PP_+(x\in D^+_3).
 \end{aligned}
\]

For the first bound in \eqref{sds:refinedcross}, factor a word
with at least one move on \(P_{\ge3}^+\) as
\(W_2^*P_{\ge3}^+ K P_{\ge3}^+ W_1\), where \(K\) includes the first
and last such moves, possibly the same one. On the joint tests
\(\mathcal G\), \(\|K\|\le\ct\). For deterministic unit vectors
\(v_1,v_2\) on \(\mathcal V_1\), \eqref{sds:hit} and
\eqref{sds:extratriple} give
\[
 \begin{aligned}
 &\E_+\!\left[\ind_{\mathcal G}
   |\langle P_{\ge3}^+W_2v_2,K P_{\ge3}^+W_1v_1\rangle|\right]\\
 &\qquad\le\ct\prod_{a'=1}^2
   \big(\E_+[\ind_{\mathcal G}\|P_{\ge3}^+W_{a'}v_{a'}\|^2]\big)^{1/2}\\
 &\qquad\le\ct d^{2\epsilon}(dp_*)^2 .
 \end{aligned}
\]
Taking the supremum after the expectation bounds the norm of
the averaged kernel. Subtracting its diagonal costs at most a
factor two. For the second bound retain the input estimate only,
using \(P_{\mathcal V_{\ge3}}\le P_{\ge3}^+\) at the output also
for a word with no such move. This costs \(\ct d^\epsilon dp_*\).
The majorants are nonnegative, so the same estimates hold for
the corresponding entrywise absolute values. Adding the costs
\(O(\sigma^{-1}+p_*)\) of the discarded steps and fillings, and
the approximation and exceptional errors of arbitrary precision,
proves \eqref{sds:refinedcross} with \(2\epsilon<\xi\).
\end{proof}

\paragraph{The mass seen by a small component.}
Let \(V=(L_2)_{P,\mathcal V}\), and let \(V_1\) be this matrix
retaining only \(\mathcal V_1\) and extended by zero in the other
columns. With arbitrary polynomial accuracy, for every fixed
\(\xi>0\),
\begin{equation}\label{sds:shellmass}
 \begin{split}
  \|V\|&\le\ct,\qquad
  \|V-V_1\|\le d^\xi\delta,\qquad
  \|VP_{\mathcal V_{\ge3}}\|\le d^\xi dp_*,\\
  V_1 V_1^\trp&=\alpha_*\Id_P+O(d^\xi/\sigma).
 \end{split}
\end{equation}
Apply the child counts of \eqref{sds:landing} on the full
distance-two sphere of each prescribed \(x\in P\), without
requiring occupancy of \(x\). There are at most three input
sites. Summing the squared column bounds of the transposed
matrices gives the first line. For \(x\ne x'\in P\) at distance
one the two spheres are disjoint by parity. At distance two the
spheres have \(O(d)\) common sites and hence, by the binomial
test, only \(O(1)\) occupied common sites. Thus
\[
 |(V_1 V_1^\trp)_{xx'}|
 \le 4\sigma^{-2}|S\cap\partial B_2(x)\cap\partial B_2(x')|
 \le \ct\sigma^{-2},
\]
where \(\partial B_2\) denotes the distance-two sphere.

To treat a diagonal entry take \(w_y=L_2(x,y)^2\) and first
use the unconditioned product field, including \(B_1(P)\). For
\(Y=\sum_y w_y s_y\) we have
\[
 \E Y=p_*/p,\qquad
 \max_y w_y\le 4/\sigma^2,\qquad
 \Var Y=p_*(1-p_*)\sum_y w_y^2\le4p_*/(p\sigma^2).
\]
At deviation \(d^\epsilon/\sigma\), Bernstein's exponent is bounded
below by \(c_1 d^{2\epsilon}/(1+d^\epsilon/\sigma)\). To subtract
the nonisolated sites let \(n_y=\sum_{z'\sim y}s_{z'}\) and
\(\mathscr H_x\) be the sigma-field of the parity class of \(x\).
Every \(y\) contributing to \(Y\) lies in this class. Counting
neighbors with multiplicity gives
\[
 \begin{aligned}
 Z'&=\sum_y w_y s_y n_y=\sum_{z'}b_{z'}s_{z'},\qquad
 b_{z'}=\sum_{y\sim z'}w_y s_y,\\
 \E[Z'\mid\mathscr H_x]&=p_*\sum_{z'}b_{z'}=2dp_*Y,\\
 \Var(Z'\mid\mathscr H_x)&=p_*(1-p_*)\sum_{z'} b_{z'}^2
                  \le 2dp_*Y \max_{z'}b_{z'} .
 \end{aligned}
\]
The last two identities use independence on the opposite parity
class. Both \(Y\le\ct\) and \(\max_{z'}b_{z'}\le\ct/\sigma^2\)
are tested on \(\mathscr H_x\) alone. Conditional Bernstein
therefore gives the same deviation bound for \(Z'-2dp_*Y\).
On the degree and size-three landing tests,
\[
 \begin{aligned}
 0\le Z'-\sum_y w_y s_y\ind_{\{n_y\ge1\}}
    &=\sum_y w_y s_y(n_y-1)_+\\
    &\le \ct \sigma^{-2}d^\epsilon(1+d^4p_*^3)
    \le \ct d^\epsilon(dp_*)^2.
 \end{aligned}
\]
We may now impose the vacancies in \(B_1(P)\) at bounded
probability cost. All occupied sites with \(w_y\ne0\) then
belong to \(\mathcal V\), and hence
\[
 \begin{aligned}
 (V_1 V_1^\trp)_{xx}
   &=Y-Z'+O(d^\epsilon(dp_*)^2)\\
   &=(1-2dp_*)\,p_*/p+O\big(d^\epsilon(\sigma^{-1}+(dp_*)^2)\big)
     =\alpha_*+O(d^\epsilon/\sigma).
 \end{aligned}
\]
This establishes \eqref{sds:shellmass}.

\paragraph{Dimer rows.}
The union \(D_2\) of remaining two-site candidate components with
both colors low satisfies
\begin{equation}\label{sds:dimer}
                 \|P_{D_2} C^-\|
               \le \ct\frac{\sigma}{\lambda}
                          \big(1+d^2/(\sigma\eta)\big)
\end{equation}
when \(E_\lambda\) is omitted. In fact the restriction of the
strong part with the diagonal to each such component has
eigenvalues \(e+1/\sigma-\ii h\eta_{\rm b}\pm\lambda/\sigma\).
Write \(D'\) for the direct sum of these blocks. With \(P_{D_2}\)
interpreted as coordinate restriction the row equations give
\[
 \begin{aligned}
 D'P_{D_2} C^-&=P_{D_2}+P_{D_2}(L_2)_{S S} C^-,\\
 \|P_{D_2} C^-\|&\le \|(D')^{-1}\|
          (1+\|(L_2)_{S S}\|\|C^-\|)
 \le\ct\frac{\sigma}{\lambda}\left(1+\frac{d^2}{\sigma\eta}\right).
 \end{aligned}
\]
Here \(S\) denotes the mask in the deleted sample. Conditional on
that mask, different dimers have independent colors, with
probability \(1-(1-\tau)^2\le2\tau\) of a high color on each.
On the shell count event at most \(\ct\sigma^2\) dimers meet the
shell, so the probability that at least \(k\) of them have a high
color is at most
\[
 \binom{\lceil\ct\sigma^2\rceil}{k}(2\tau)^k
 \le(\ct'\sigma^2\tau)^k/k!=O_k(d^{(.70-A)k}).
\]
As \(A\ge2\), the number of these exceptions is bounded at any
prescribed polynomial accuracy.

We claim
\begin{equation}\label{sds:selfenergy}
       V C^-_{\mathcal V,\mathcal V} V^\trp
            =\alpha_*\gamma_h\Id_P+O(d^\xi/\sigma)
\end{equation}
with arbitrary polynomial accuracy. Denote the singleton shell
and the shell in components of size at least three by \(A_1,A_3\)
respectively. Let \(A_2\) be the remaining dimer shell after
discarding \(D_2\), and \(V_a=V|_{A_a}\) in the next calculation.
Terms meeting \(D_2\) are negligible by \eqref{sds:dimer} and
symmetry. Since \(|A_2|\le\ct\), the coefficient bound gives
\(\|V_2\|\le\|V_2\|_{\HS}\le\ct/\sigma\).
The remaining contributions satisfy
\[
 \begin{aligned}
 \|V_2 C^-_{A_2,\mathcal V}V^\trp\|
 &\le \ct d^\epsilon/\sigma,\\
 \|V_3 C^-_{A_3,A_3}V_3^\trp\|
 &\le d^\epsilon\|V_3\|^2\le d^{3\epsilon}(dp_*)^2,\\
 \|V_3 C^-_{A_3,A_1}V_1^\trp\|
 &\le\ct d^{2\epsilon}dp_*(\sigma^{-1}+dp_*),\\
 \|V_1\off(C^-_{A_1,A_1})V_1^\trp\|
 &\le\ct d^\epsilon(\sigma^{-1}+(dp_*)^2).
 \end{aligned}
\]
The first two bounds use \eqref{sds:gram}, the last two use
\eqref{sds:refinedcross}, and the transposed terms have the
same estimates. For the singleton diagonal apply
\eqref{sds:fluctuation} with loss \(\epsilon/2\) on the original
field, followed by conditioning on the vacancies. With the
negligible inverse error included,
\[
 \PP\left(\max_{j\in A_1}|C^-_{jj}-\gamma_h|>d^\epsilon/\sigma\right)
 \le \ct_{l,\epsilon} d^2 d^{-l\epsilon/2}.
\]
The count \(O(d^2)\) here is for deterministic geometric locations.
Take \(l>2(P'+3)/\epsilon\) for failure exponent \(P'\). Hence
\[
 \begin{aligned}
 \|V_1\diag(C^-_{A_1,A_1})V_1^\trp-\alpha_*\gamma_h\Id_P\|
 &\le \|V_1\|^2 d^\epsilon/\sigma
   +|\gamma_h|\,\|V_1V_1^\trp-\alpha_*\Id_P\|\\
 &\le \ct d^\epsilon/\sigma
 \end{aligned}
\]
by \eqref{sds:shellmass}. Since \((dp_*)^2=O(\sigma^{-1})\),
choosing \(3\epsilon<\xi\) proves \eqref{sds:selfenergy}.

We emphasize the ordering of precision choices here. The desired
failure exponent and the radius for the final estimates first
determine the moments needed in \eqref{sds:fluctuation} and the
precision in \eqref{sds:recover}. That precision fixes all radii
and word lengths used internally. The component-size and degree
thresholds in the probability estimates on the positive words
can then be taken as large as needed. They are independent of
the thresholds in the record projection and do not increase
the length or the number of factors in those words.

\paragraph{Determining the mean.}
Take \(P=\{i\}\) and restore the singleton. Its strong hopping
row vanishes and the report is \(O(T_0)\). The singleton Schur
formula yields
\[
 F_{ii}^{-1}
 =e+y_i^{[h]}-V C^-_{\mathcal V,\mathcal V} V^\trp+O(d^{-B})
 =e-\alpha_*\gamma_h+O(d^\xi/\sigma)
\]
by \eqref{sds:selfenergy}. The inverse perturbation in the
complement is multiplied on both sides by blocks of norm
\(O(d^2/\sigma)\), so it remains negligible. Take \(0<\xi<7/20\).
There is positive conditional probability that this formula and
\(|F_{ii}-\gamma_h|\le d^\xi/\sigma\) both hold. On the intersection
\(|F_{ii}|+|F_{ii}^{-1}|\le\ct\) since \(\gamma_h=g+O(\delta)\).
Thus the deterministic conditional mean satisfies
\[
 \begin{aligned}
 |\alpha_*\gamma_h^2-e\gamma_h+1|
 &=|F_{ii}F_{ii}^{-1}-\gamma_h(e-\alpha_*\gamma_h)|\\
 &\le |F_{ii}-\gamma_h|\,|F_{ii}^{-1}|
       +|\gamma_h|\,|F_{ii}^{-1}-(e-\alpha_*\gamma_h)|
 \le \ct d^\xi/\sigma .
 \end{aligned}
\]
The roots are \(g_*\) and \(\bar g_*\). The lower bound
\(|\gamma_h-\bar g_*|\ge \Im\gamma_h+\Im g_*\ge c_1\)
selects the upper half-plane root, giving
\begin{equation}\label{sds:center}
 |\gamma_h-g_*|=
 \frac{|\alpha_*\gamma_h^2-e\gamma_h+1|}
      {\alpha_*|\gamma_h-\bar g_*|}
 \le \ct d^\xi/\sigma .
\end{equation}
The shift from the semicircle value follows by subtracting
the two quadratic equations, which gives
\[
 \begin{aligned}
 1-\alpha_*&=\frac{2dp}{(1-\tau)^2}-\frac{\tau}{1-\tau}
                 =2dp+O(T_0),\\
 (g_*-g)(g_*+g-e)&=(1-\alpha_*)g_*^2,\qquad
 |g_*-g|\asymp dp.
 \end{aligned}
\]
Here \(|g_*+g-e|\) is bounded above and away from zero uniformly
on \(I\). In particular for \(\xi<1/20\) this shift exceeds
the allowed error \(d^\xi/\sigma\) for large \(d\).
This calculation holds at both heights and for every allowed
deterministic \(\widehat c\). In particular a common choice for
the initial cavities is \(\widehat c=1/g_*\).

\paragraph{The active leaf.}
Restore now the three sites of an activated path \(P=\{u,z',v\}\).
Write \(M_P=\mathcal A_{PP}\) and
\(w=(\delta_u-\delta_v)/\sqrt2\).
The two passive colors are low and the active potential is
\(O(T_0)\). All three sites have small diagonal reports.
There is no strong hopping to another component. Hence
\begin{align}
 (F_{P,P})^{-1}
    &=e\Id_P+\diag y_P^{[h]}-(L_2)_{PP}
       -(\lambda M_P-M_P^2)/\sigma
       -V C^-_{\mathcal V,\mathcal V}V^\trp
       +O(d^{-B})\nonumber\\
    &=g_*^{-1}\Id_P-(\lambda M_P-M_P^2)/\sigma
                         +O(d^\xi/\sigma).                        \label{sds:leaf}
\end{align}
In the first line the negligible Schur remainder may alternatively
be included only after inverting the main block, using
\eqref{sds:reduce}. To estimate it before inversion, apply the
resolvent identity to the complementary block with inverse norm
\(O(1/\eta)\) and use the bound \(O(d^2/\sigma)\) for the
unperturbed connecting block. The second line follows from
\eqref{sds:selfenergy}, \eqref{sds:center} and
\(e-\alpha_*g_*=g_*^{-1}\).
For the two nonzero eigenvalues of \(M_P\) use the projections
\(\Pi_\pm=(M_P^2\pm\sqrt2 M_P)/4\), so that
\(\Id_P=ww^\trp+\Pi_++\Pi_-\). With \(D'\) denoting the main
matrix in \eqref{sds:leaf}, its inverse is
\[
 (D')^{-1}=g_*ww^\trp+
 \sum_{s=\pm1}\frac{\Pi_s}{g_*^{-1}-(s\sqrt2\lambda-2)/\sigma}
 =g_*ww^\trp+O(\sigma/\lambda).
\]
For \(R'=(F_{P,P})^{-1}-D'\) one has
\(\|(D')^{-1}R'\|<1/2\) for small \(\xi\) and large \(d\). Thus
\[
 \|F_{P,P}-(D')^{-1}\|
 \le\frac{\|(D')^{-1}\|^2\|R'\|}{1-\|(D')^{-1}R'\|}
 \le \ct d^\xi/\sigma ,
\]
and consequently
\begin{equation}\label{sds:leafblock}
                   F_{P,P}=g_*ww^\trp+O(d^\xi/\sigma).
\end{equation}
The singleton case has the same formula with \(w=\delta_i\).
Thus \(F_{uu}=g_*/2+O(d^\xi/\sigma)\) on the activated path.
Only the singleton concentration and the component-independent
positive bounds were used in obtaining the self-energy.
This proves \eqref{sds:diag} with a smaller internal loss exponent
to absorb fixed constants. For an error \(Z'\) here, the deterministic
estimate \(|Z'|\le\ct/\eta\) gives
\[
 \E\big[|Z'|^l\mid\text{root type}\big]
 \le (\ct d^\xi/\sigma)^l+(\ct/\eta)^l d^{-P'}
\]
with \(P'>l(a_1+1)\), proving the conditional moment assertion.

\subsection{Cross estimates for a deleted source}

We record more detailed local estimates for use in the comparison
of boundary forms. Keep the deleted source \(P\), the levels \(h_P\)
and the set \(\mathcal V\). A target is a candidate component
meeting \(\mathcal V\) which has an anchor. Label its sites by
that component. From such a component, continue labels along
upward edges whose upper endpoint is an isolated candidate with
a unique candidate parent. Call these edges good. In this
definition parents are tested against the entire remaining
candidate mask, before any subsequent readings. Level two and
three have no candidate parents. A level-four point of a target
can only be the far leaf of a three-site component, in which
case the other leaf at level two is a parent. A nontrivial target
has no isolated site. These observations and the unique-parent
rule give disjoint labeled sets.

Select any subcollection of the targets and let \(H_2\) be their
anchors. Let \(Z_D\) be any subset of the union of the anchors of
unselected targets and the isolated sites reached from their
level-two sites by one or two good steps.
Let \(Z_B\) be any subset of the union of the level-two points
in components without anchors and the isolated sites reached
from such points by one or two good steps. Let \(Z_N\) be
any set of nonisolated
level-six sites not belonging to target components.
All these choices may be made after observing the matrix. We
may restrict any of these sets to coordinates retained after
passive elimination.

\begin{lemma}\label{lem:seed-domains}
With arbitrary polynomial accuracy at the prescribed source,
simultaneously for all these choices, and for every fixed \(\xi>0\),
\begin{align}
 \left\|\,\left|C^-_{H_2,H_2}-
         \diag_{j\in H_2}(g/r_j)\right|\,\right\|
              &\le d^\xi\delta,\nonumber\\
 \||C^-|_{H_2,Z_D}\|&\le d^\xi(\delta^2+\sigma^{-1}),\nonumber\\
 \||C^-|_{H_2,Z_B}\|+\||C^-|_{H_2,Z_N}\|&\le d^\xi\delta .
                                                               \label{sds:domains}
\end{align}
All estimates hold at both heights. For a fixed local ball the
norm of its compression of \(|C^-|\) is at most \(d^\xi\).
\end{lemma}

\begin{proof}
Use the positive word domination \eqref{sds:positive} on the
deleted field in a fixed ball large enough for all word
expansions, including the two prescribed good steps.
The estimates of the paragraph on radial edges permit discarding
all nonradial edges of \(T^+\), and all edges entering children
with multiple parents and their transposes, at cost \(O(1/\sigma)\)
in each bounded word. For the auxiliary expectation we may
discard new points in \(P\) or at distance one from \(P\),
at cost \(O(dp_*)=O(\delta^2)\) on the bounded norm tests.
Keep for the moment upward edges to children that have occupied
nearest neighbors.

An original target is intact if no new nearest neighbor of its
sites is added. For each intact target form its domain consisting
of the target and all descendants reached along upward edges of
unique parent and isolated child in the enlarged field. Domains
are taken in the fixed ball for purposes of computing words.
The local tests include all possible parents and nearest neighbors
just outside this ball. These domains are disjoint. Indeed an
isolated descendant has only one incoming edge. No incoming
edge at a level-two or level-three root is possible, and any
surviving incoming edge of a level-four root site must be from
the level-two leaf of its own component. Nearest-neighbor edges
from a domain remain within its root component. Any remaining
edge joining a domain to its complement must therefore go upwards
to a nonisolated child, or be the transpose of such an edge.
In particular there is no direct edge between distinct domains.
By the first estimate of \eqref{sds:landing}, the \emph{combined}
crossing matrix from all these domains to their common complement
has norm \(O(d^\epsilon\delta)\), for any fixed \(\epsilon>0\).
Here we use nonnegative domination, which also applies after
arbitrary entry deletions.

Let \(D\) be the union of the intact domains, \(E'=D^c\), and
let \(P_a\) project onto domain \(a\). For each retained factor
\(B\) of a word the decomposition is
\[
 B=\sum_a P_a B P_a+P_{E'}B P_{E'}
                 +P_{E'}B P_D+P_D B P_{E'}.
\]
The sum is a direct sum of norm at most \(\|B\|\), independent
of the number of domains. Each of the last two summands has norm
at most \(\ct d^\epsilon\delta\). Expanding a word \(W'\) of
length \(l\) gives at most \(4^l\) terms. Terms joining distinct
domains require two crossings and those joining \(D\) to \(E'\)
require one. Since matching-block extraction is a contraction,
\[
 \begin{aligned}
 \big\|P_D W' P_D-\sum_a P_a W'P_a\big\|
    &\le 2\cdot4^l\ct_l d^{2\epsilon}\delta^2,\\
 \|P_{E'} W' P_D\|+\|P_D W' P_{E'}\|
    &\le 2\cdot4^l\ct_l d^\epsilon\delta .
 \end{aligned}
\]

For a fixed originally labeled endpoint, mark it as damaged
if its root ceases to be intact or if on its specified path an
edge loses its unique parent or its isolated child. The probability
of damage under the auxiliary law is \(O(dp_*)\) for each endpoint
since there are at most a fixed number of sites in the root and on
the path, at most \(2d\) possible neighbors at each, and a bounded
number of possible parents at each of the levels in question.
With \(P_{\rm dam}\) the projection onto damaged endpoints and
\(v\) fixed given the original sample,
\[
 \E_+\|P_{\rm dam}v\|^2
 =\sum_x |v_x|^2\PP_+(x\text{ damaged})
 \le\ct dp_*\|v\|^2 .
\]
An original good path cannot switch to another intact domain.
Its previous parent remains occupied, so either that parent
remains unique or the whole incoming family at the child is
discarded. A damaged root with a new neighbor is nonisolated and
cannot become an isolated descendant in any domain. The endpoints
in \(Z_B\) are outside all intact domains by the same parent
argument starting at level two. Points of \(Z_N\) cannot be
isolated descendants, or members of any intact target.

For two unit vectors \(u,v\) on the originally labeled endpoints
let \(a_u=\|P_{\rm dam}u\|\), \(a_v=\|P_{\rm dam}v\|\). A damaged
endpoint lies in the complement of every intact domain. Indeed
at the first failed step the child has ceased to be isolated or
has lost uniqueness of its parent. At subsequent steps the old
parent persists, so no descendant can reenter another domain.
Consequently, after restriction to distinct original labels, the
averaged bilinear form of a positive word is bounded in modulus
on the retained tests by
\[
 \begin{aligned}
 &\ct\,\E_+\big[d^{2\epsilon}\delta^2
             +d^\epsilon\delta(a_u+a_v)+a_u a_v\big]\\
 &\qquad\le \ct\big[d^{2\epsilon}\delta^2
             +d^\epsilon\delta\sqrt{dp_*}+dp_*\big]
 \le\ct d^{2\epsilon}\delta^2 .
 \end{aligned}
\]
The three terms account for zero, one and two damaged ends.
Cauchy--Schwarz uses only the individual second moments.
For an endpoint in \(Z_B\) or \(Z_N\), the corresponding estimate
is \(\ct(d^\epsilon\delta+\E_+ a_u)\le \ct d^\epsilon\delta\).
Restoring discarded edges costs \(O(1/\sigma)\) in either case.
All these bounds hold for arbitrary choices of the
subsets on a common original sample, since the deterministic
word estimates and per-endpoint auxiliary probabilities used
no union bound over the subsets. Restore the errors of the
positive approximation with arbitrary prescribed precision.
Finally each target contributes just one anchor to \(H_2\).
On the matching diagonal apply \eqref{sds:diag} to the deleted
field and use \(|g_*-g|=O(dp_*)\). The last assertion follows
from \eqref{sds:gram}. Using sufficiently small internal
\(\epsilon\) proves \eqref{sds:domains}.
\end{proof}

\paragraph{The original star.}
Take all the targets, so that \(H_2=\mathcal N_i\). We give the
argument in physical site coordinates, permitting passive
vertices of any component in the inverse. On the block
\(H_2\times\mathcal V_1\) the matching labels are precisely the
singleton diagonal. The distinct-label estimate in the proof
of Lemma~\ref{lem:seed-domains} and the diagonal test thus give
\[
        C^-_{H_2,\mathcal V} V^\trp
           =g\,P_{H_2,\mathcal V_1}(V|_{\mathcal V_1})^\trp
                                          +O(d^\xi\delta).
\]
Here \(P_{H_2,\mathcal V_1}\) includes the singleton coordinates
in \(H_2\), and \(V|_{\mathcal V_1}\) means the columns there.
The remaining columns use \(\|V-V_1\|\) from
\eqref{sds:shellmass} and the norm on a fixed local ball.
As throughout, one first takes smaller internal loss exponents.

Let \(v=P_{H_2,\mathcal V_1}(V|_{\mathcal V_1})^\trp w\) with
\(w\) as in \eqref{sds:leafblock}. By \eqref{sds:shellmass},
\(\|v\|^2=\alpha_*+O(d^\xi/\sigma)=1+o(1)\) for small \(\xi\),
and \(v\) is real and supported on the singletons.
Restoring \(P\) by Schur complementation gives
\begin{align*}
 F_{H_2,H_2}
    &= C^-_{H_2,H_2}
       +C^-_{H_2,\mathcal V} V^\trp F_{P,P}
                              V C^-_{\mathcal V,H_2}
       +O(d^{-B})\\
    &= \diag_{j\in H_2}(g/r_j)+g^3 v v^\trp +O(d^\xi\delta).
\end{align*}
The error for finite \(\lambda\) is justified as in
\eqref{sds:leaf}. The column estimate uses \(g_*=g+O(dp_*)\),
and transposition of the off-diagonal block leaves the factor
\(g\) unchanged. Thus the coefficient of \(vv^\trp\) is \(g^3\).
Since \(g^3=(e^2-1)g-e\) and \(v\) is real, the rank-one term
contributes only on the singleton coordinates. For a unit vector
\(u\) write \(u_1,u_2\) for its singleton and trimer parts. Then
\[
 \begin{aligned}
 \langle u,(\Im F)_{H_2,H_2}u\rangle
 &\ge \Im g\left(\|u_1\|^2+\tfrac12\|u_2\|^2
                         -(1-e^2)|v^\trp u_1|^2\right)-o(1)\\
 &\ge \Im g\left(e^2\|u_1\|^2+\tfrac12\|u_2\|^2\right)-o(1)\\
 &\ge \sqrt{1-(3/5)^2/4}\,(11/20)^2-o(1)>\tfrac15 .
 \end{aligned}
\]
This proves \eqref{sds:star} and
completes the proof of Theorem~\ref{thm:seed-static}.

\begin{corollary}\label{cor:seed-cross}
In the original site coordinates, keep the hypotheses and notation
of Lemma~\ref{lem:seed-domains}. With arbitrary polynomial accuracy
at the specified anchor \(i\), for either height, for every fixed
\(\xi>0\) and simultaneously for the allowed sets, we have
\begin{equation}\label{sds:restored-cross}
       \big\|\,|F^{[h]}_{H_2,Z_B\cup Z_N}|\,\big\|\le d^\xi\delta .
\end{equation}
Here \(H_2\) can be all of \(\mathcal N_i\). The bound allows
level-two points of any candidate component without an anchor,
including a component with both low and high passive sites.
\end{corollary}

\begin{proof}
Take \(H_2=\mathcal N_i\), so that \(\mathcal V_1\subseteq H_2\),
and write \(Z'=Z_B\cup Z_N\). For a smaller exponent
\(\epsilon>0\), \eqref{sds:domains} and \eqref{sds:shellmass}
give
\[
 \begin{split}
 \|V |C^-_{\mathcal V,Z'}|\|
 &\le \|V_1\|\ \big\|\,|C^-_{H_2,Z'}|\,\big\|
    +\|V-V_1\|\ \big\|\,|C^-_{\mathcal V,Z'}|\,\big\|\\
 &\le \ct d^{2\epsilon}\delta .
 \end{split}
\]
In the first term we retained only singleton coordinates.
As in the restoration of the star, the block formula is
\[
 F_{H_2,Z'}=C^-_{H_2,Z'}
   + C^-_{H_2,\mathcal V} V^\trp F_{P,P}
                         V C^-_{\mathcal V,Z'}+O(d^{-B}) .
\]
The entries of \(V\) are nonnegative. The local norm of
\(|C^-|\) is at most \(d^\epsilon\) and \(\||F_{P,P}|\|\le\ct\)
by \eqref{sds:leafblock}. The last error can be made negligible
also in entrywise absolute norm since the two index sets lie in
fixed balls. This gives \eqref{sds:restored-cross} for
\(3\epsilon<\xi\). Restriction to a subset of the rows preserves
the estimate.
\end{proof}

\section{Static estimates with the realized colors}\label{sec:mixseed}

For the comparison with the evolution we need a field in which
the actual sign also enters at every anchor. Revealing those
signs in the evolution would change the conditional law of its
later observations. Instead we estimate the matrices on the full
product space, without adding the signs to the observations.
We retain the energy, masks, passive damping, ordering of the
leaves and optional removal of strong edges from
Section~\ref{sec:dilute-seed}, using the uncompensated convention
and \(A\ge100\).

Take any deterministic
\begin{equation}\label{mixseed:range}
         T_0 d^{-20000}\le \rho\le 3T_0 .
\end{equation}
The common reference cavity is \(1/g_*\) from
\eqref{sds:corrected}, with the factor \(r_i\) at each anchor.
For \(i\in\mathcal J\) write
\begin{equation}\label{mixseed:parameters}
 \begin{split}
 X_i&=2\zeta_i-1,\qquad \Xi_i=X_i\sqrt{1-\rho},
       \qquad \kappa_i^{\rm s}=r_i/g_*,\qquad k_i=\kappa_i^{\rm s}+b(1-\Xi_i),\\
 p_i&=b/k_i,\qquad S_i=\sqrt b\,
       \sqrt{\kappa_i^{\rm s}}\sqrt{\kappa_i^{\rm s}+2b}/k_i,\qquad
 y_i=b(1+\Xi_i)\kappa_i^{\rm s}/k_i .
 \end{split}
\end{equation}
Both square roots of lower half-plane arguments have arguments in
\((-\pi/2,0)\). Only the anchor values of \(y_i\) have changed from
Section~\ref{sec:dilute-seed}. Use \(F^{[h]}\) of
\eqref{sds:physical} with the new values, for \(h=1,2\), so the
second test doubles the damping at every candidate. Put
\begin{equation}\label{mixseed:def}
       Q=\diag p_i-(S_i F^{[1]}_{ij} S_j)_{i,j\in\mathcal J}
\end{equation}
and extend it by zero off \(\mathcal J\). Thus \(Q\) is the
normalized defect matrix at the first height. We do not normalize
the second test by the factors in \eqref{mixseed:parameters}.
In particular the second test at a positive report will not be
needed to control a diagonal defect.

\begin{theorem}[Static estimates at realized reports]\label{thm:mixseed}
Fix \(\xi>0\), a site \(i\) and a radius \(R<\infty\), and put
\(L=B_R(i)\). With arbitrary polynomial accuracy in the sense of
Section~\ref{sec:dilute-seed}, the following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For \(h=1,2\), the local estimates \eqref{sds:gram} hold
on \(L\cap S\). For every \(j\in L\cap\mathcal J\) with \(X_j=-1\),
\begin{equation}\label{mixseed:low}
               |F^{[h]}_{jj}-g_*/r_j|\le d^\xi/\sigma .
\end{equation}
\item For the realized colors, allowing either sign at each endpoint,
\begin{equation}\label{mixseed:q}
      \|P_L|Q|P_L\|\le d^\xi,\qquad
                   \max_{j,k\in L}|Q_{jk}|\le d^\xi/\sigma .
\end{equation}
These bounds include the diagonal. They also hold in every fixed
\(L^l\) norm with a constant depending on \(l,\xi,R\).
\item Suppose \(i\in\mathcal J\) and all anchors in \(B_{12}(i)\)
have \(X_j=-1\). The bound \eqref{sds:star} and the assertions of
Lemma~\ref{lem:seed-domains} and Corollary~\ref{cor:seed-cross}
hold at this source, for \(h=1,2\).
\end{enumerate}
These probability estimates also hold conditional on a specified
anchor type at \(i\) with negative report, or on that condition
together with negative reports at all anchors of \(B_{12}(i)\).
For any fixed \(L'>0\), column \(i\) on \(L\) of each of
\(F^{[h]},Q\) has an approximation depending only on the input in
a fixed ball about \(i\), with \(L^2\) error at most \(d^{-L'}\)
in Euclidean norm.

Suppose in addition that a random subset
\(\mathfrak U\subseteq\mathcal J\) is jointly translation invariant
in law with the input, with \(\PP(i\in\mathfrak U)\) smaller than
every fixed inverse power of \(d\). For any fixed \(L'>0\) the test
\begin{equation}\label{mixseed:localmass}
              \rho\sum_{l\in\mathfrak U}|Q_{jl}|^2\le d^{-L'}
                        \qquad(j\in L)
\end{equation}
has arbitrary polynomial accuracy. Assertions \textup{(i)--(iii)}
and \eqref{mixseed:localmass} hold simultaneously for all changes
of \(\rho\) at any subset of \(\mathfrak U\) to any site-dependent
values in \eqref{mixseed:range}, keeping the signs fixed. Use
the same coordinate changes at retained sites in a deleted matrix.
No measurability of the selected subset with respect to a revealed
part of the input is needed. The local approximation in the
theorem refers to the matrices with constant \(\rho\).
\end{theorem}

\begin{proof}
We first take a common deterministic \(\rho\). For
\(\ell_i=1-\Xi_i\), the identities
\[
 \ell_i(1+\Xi_i)=\rho,\qquad
 \ell_i\ge\rho/2,\qquad
 b\ell_i\ge \lambda^2d^{-A-20000}/(4\sigma)
\]
show that \(b\ell_i\) exceeds every fixed power of \(d\).
The cavities range over a compact subset of the lower half-plane,
so \(|k_i|\asymp b\ell_i\). Rationalizing the expression for the
report gives
\[
 y_i=b(1+\Xi_i)\,
      \frac{|\kappa_i^{\rm s}|^2+b\ell_i\kappa_i^{\rm s}}{|k_i|^2}.
\]
Consequently the following estimates have constants independent
of \(\lambda\),
\begin{equation}\label{mixseed:size}
 \begin{split}
   |p_i|+|S_i|&\le \ct/\ell_i,\qquad |y_i|\le\ct/\ell_i,\\
   -\Im y_i&=b^2\rho(-\Im\kappa_i^{\rm s})/|k_i|^2
                                      \asymp\rho/\ell_i^2 .
 \end{split}
\end{equation}
For negative reports \(1+\Xi_i=\rho/\ell_i\le\rho\), and
\(|y_i|\le\ct\rho\). Choose \(\eta=c_0d^{-a_1}\) with
\(a_1=A+H+20000\) and sufficiently small \(c_0>0\). The minimum
candidate damping is at least
\(\min\{\eta_{\rm b},c_1\rho\}\ge\eta\), so that
\eqref{sds:reduce} and \eqref{sds:K} apply. If
\(\rho_{\min}=T_0d^{-20000}\), then
\[
 \|F^{[h]}\|\le \ct/\eta,\qquad
 \|Q\|\le \ct(\rho_{\min}^{-1}+\rho_{\min}^{-2}\eta^{-1}).
\]
These deterministic polynomial bounds apply also to arbitrary
site-dependent choices in \eqref{mixseed:range}.

\paragraph{The singleton color in the layer argument.}
We verify precisely the change needed in the derivation of
\eqref{sds:weak}, \eqref{sds:recover} and the path bounds.
The component rule is still translation invariant. Every component
inverse \(\mathsf K[C]\) is bounded for each fixed choice of colors
by \eqref{sds:K}, so all inclusion and exclusion estimates from
\eqref{sds:mobius} through \eqref{sds:Kapprox} apply without a
change. In particular the estimate of \(\mathsf K_0\) by
\(\mathcal F\mathsf K_b\mathcal F\) uses its actual singleton
multiplier at each color. On a singleton this multiplier is
\(m_z+O(T_0)\) at color zero and \(O(1)\) at color one. Write
\(k(\zeta)\) for this singleton multiplier. With \(e_0=1\),
\[
 \|(k-m_z)e_0\|_{L^2(\nu)}^2
 =(1-\tau)|k(0)-m_z|^2+\tau|k(1)-m_z|^2
 \le\ct(T_0^2+\tau).
\]
If \(P_{\rm pos}\) projects onto constant position color on each
record, the replacement of \eqref{sds:K0} is
\begin{equation}\label{mixseed:kzero}
 \begin{split}
 \mathsf K_0 &=m_z\Id+N_1 Z_0 N_1+Z_{\rm sing},\\
 \|Z_0\|+\|Z_{\rm sing}\|&\le\ct,\qquad
 \|Z_{\rm sing}P_{\rm pos}\|\le\ct(T_0+\sqrt{\tau}) .
 \end{split}
\end{equation}
Here \(Z_{\rm sing}\) is supported on the singleton positions
of the occupied record. The bounds on \(N_1D_*\) are geometric
and unchanged.

The estimate \eqref{mixseed:kzero} enters in three places. The range of
\(D_0T_c\) is in the constant position color by \eqref{sds:split},
and \(J\) lands on such a color at a singleton, with \(N_1J=0\).
Also \(P_{\rm pos}f=f\) and \(N_1 f=0\). Thus
\[
 \begin{aligned}
 \|(\mathsf K_0-m_z\Id)D_0T_c\|
 &\le\ct\|N_1D_0\|\|T_c\|
       +\|Z_{\rm sing}P_{\rm pos}\|\|D_0T_c\|\\
 &\le\ct(\sqrt p+T_0+\sqrt\tau)\le\ct\delta,\\
 \|K_FA_+-m_zJ\|
 &\le\|K_F\|\|A_+-J\|+\|K_F-\mathsf K_0\|\|J\|\\
 &\quad+\|Z_{\rm sing}P_{\rm pos}\|\|J\|\le\ct\delta,\\
 \|\mathsf K_0 f-m_z f\|&\le \ct(T_0+\sqrt\tau).
 \end{aligned}
\]
The first two estimates preserve \eqref{sds:precond} and
\eqref{sds:linear}, including the transpose since the singleton
multiplier is symmetric in real color coordinates. In the last
estimate \(\mathsf K_0 f\) is still supported at the origin in
layer zero, giving the \(O(\delta)\) source error for \(g_0\)
in \eqref{sds:inside}.
All estimates for the finite replacements and the comparison
of translated paths in Lemma~\ref{sds:stationary} use the actual
color maps. Their bounds use the uniform component norms, and
the action on the old color factors at the cut is still the
identity. The factorization and recovery therefore give
\eqref{sds:weak} and \eqref{sds:recover} with the new \(a_1\).

The proof of Lemma~\ref{sds:path} bounds each connected move in
the supremum norm over the colors. That proof and
\eqref{sds:positive} apply also to the new singleton rule. In
particular there is a common positive matrix on a fixed ball
dominating the absolute values of the local approximations for
\emph{all} assignments of colors, as a function of \(S\) alone.
Write this matrix as \(D_L\), restricted to the original occupied
endpoints and extended by zero. By Lemma~\ref{sds:word} and the
auxiliary connection bound following it, for every \(\epsilon>0\)
with arbitrary polynomial accuracy,
\begin{equation}\label{mixseed:dominate}
   \|D_L\|\le d^\epsilon,\qquad
   (D_L)_{jk}\le d^\epsilon/\sigma
           \quad (j,k\in L\text{ in distinct components of } S).
\end{equation}
Only the approximation has this pointwise domination uniformly
in all colors. We will impose bounds for its error on explicitly
specified samples. Equations \eqref{sds:recover} and
\eqref{mixseed:dominate} give the physical local approximation
and \eqref{sds:gram}. To approximate \(Q\), the factors \(p_i,S_i\)
and the anchor indicators are local since a component of size
one or three is detected by checking its vertices and neighbors.
Replacing the physical column by an approximation with
\(L^2\) error \(d^{-B'}\) incurs error at most
\(\ct\rho_{\min}^{-2}d^{-B'}\) in the normalized column.
Thus \(B'>L'+2(A+20000)+1\) suffices.

\paragraph{The center for negative reports.}
In Lemma~\ref{sds:concentration} replace the conditional event by
\(i\in\mathcal I,\zeta_i=0\), and write \(\gamma_h\) for this
conditional mean. The condition has probability \(1-o(1)\) given
\(i\in S\), so \(|\gamma_h-g|=O(\delta)\) follows as before from
\eqref{sds:weak}. The proof of \eqref{sds:osci} already fixes
the root color to be zero. The remaining inputs and their
conditional law are unchanged, and the pointwise domination
just established gives the same oscillation estimates. The
resampling and interpolation proof gives \eqref{sds:fluctuation}
under the new conditioning.

For a deleted source, the bounds in \eqref{sds:refinedcross}
continue to hold. The only use of colors there beyond uniform
component bounds is the estimate of the inverse off-diagonal on
a pair. A pair is still fully read, and any changes to the two
singleton subtractions in \(\Delta_{\{u,v\}}\) are diagonal.
The proof of \eqref{sds:shellmass} involves only the masks.
In the argument for \eqref{sds:selfenergy} there are now also
positive reports among \(\mathcal V_1\). With any prescribed
polynomial failure exponent, their number is bounded by a
constant depending on that exponent. Indeed on the local count
event there are at most \(\ct\sigma^2\) sites in this set, and
conditional on the candidates their colors are independent.
Writing \(D_+\subseteq\mathcal V_1\) for these sites and
\(V_+=V|_{D_+}\), the conditional bound on the count event is
\[
 \PP(|D_+|\ge k\mid S)\le(\ct\sigma^2\tau)^k/k!
   \le \ct_k d^{-(A-.70)k}.
\]
Choose \(k\) large enough for the requested exponent. On
\(|D_+|<k\), the local tests give
\[
 \begin{aligned}
 \|V_+\|^2&\le\|V_+\|_{\HS}^2\le 4|P|k/\sigma^2,\\
 \|V_+ C^-_{D_+,\mathcal V}V^\trp\|
 &\le\|V_+\|\|C^-_{\mathcal V,\mathcal V}\|\|V\|
       \le \ct_k d^\epsilon/\sigma,\\
 \|V_1V_1^\trp-V_1 P_{\mathcal V_1\setminus D_+} V_1^\trp\|
 &=\|V_+V_+^\trp\|\le \ct_k/\sigma^2.
 \end{aligned}
\]
The same norm calculation applies with \(V\) on the right
restricted to the columns in \(\mathcal V\setminus D_+\),
and also to its transpose. On the other
singleton sites apply \eqref{sds:fluctuation} under the new
conditioning, before imposing the vacancies around the deleted
source. This proves \eqref{sds:selfenergy} with the new mean.

Restoring a singleton with \(\zeta_i=0\) now gives
\eqref{sds:center} since its potential is \(O(T_0)\). For an
activated trimer with \(\zeta_u=0\) all three diagonal reports
are small, so \eqref{sds:leaf} and \eqref{sds:leafblock} hold.
This proves \eqref{mixseed:low}. In particular, none of the
estimates discards all samples with positive reports near a
specified site.

In Lemma~\ref{lem:seed-domains}, the distinct-label estimates
use only the common positive domination and the mask geometry.
The matching diagonal on \(H_2\) uses the negative reports
there. These sites and \(\mathcal V_1\) are all in \(B_{12}(i)\),
since each source and target has diameter at most two and
the targets meet the distance-two sphere of the source.
For the restored star and Corollary~\ref{cor:seed-cross} the
only additional use of diagonal information is
\eqref{sds:leafblock} at the source itself. This proves
assertion \textup{(iii)} under its stated hypothesis.
In prescribing a particular admissible shape together with
a negative report at \(i\), the probability is bounded below by
\(p_*^3(1-p_*)^{6d}(1-\tau)^3\). Let \(\mathscr H\) consist
of the candidate mask and the passive color information used to
select the anchors. The colors at the selected sites remain
independent with law \(\nu\) given this information. On the root
event, with \(n=|\mathcal J\cap B_{12}(i)|\),
\[
 \PP(X_j=-1\text{ for all } j\in\mathcal J\cap B_{12}(i)
             \mid\mathscr H,X_i=-1)
 =(1-\tau)^{n-1}\ge1-\ct d^{12}\tau .
\]
Thus the additional conditioning costs a bounded factor.

\paragraph{Bringing endpoints to negative reports.}
The identity \(S_i^2=p_i(\kappa_i^{\rm s}+y_i)\) gives
\[
        Q_{ii}=p_i\big(1-(\kappa_i^{\rm s}+y_i)F^{[1]}_{ii}\big).
\]
At negative reports this is \(O(d^\epsilon/\sigma)\) by
\eqref{mixseed:low}, with arbitrary polynomial accuracy.
If two distinct endpoints are anchors with negative reports,
then \(|Q_{jk}|\le\ct|F^{[1]}_{jk}|\) by \eqref{mixseed:size}.
They are in distinct candidate components.

For \(j,k\in L\) let \(\mathcal L_{jk}\) be the law obtained
by forcing the colors at the distinct sites of \(I'=\{j,k\}\)
to zero, leaving all other inputs unchanged. With \(\mathcal L\)
the full product law,
\[
 \frac{\dd\mathcal L_{jk}}{\dd\mathcal L}
   =\frac{\prod_{u\in I'}\ind_{\{\zeta_u=0\}}}
          {(1-\tau)^{|I'|}}\le(1-\tau)^{-2}.
\]
This includes \(j=k\). If a fixed-pair failure estimate under
\(\mathcal L\) is \(d^{-P'}\), the corresponding union over the
modified samples costs at most
\(|L|^2(1-\tau)^{-2}d^{-P'}\le\ct_R d^{2R-P'}\).
We impose both the negative-report bounds and an approximation
error \(d^{-B'}\) on the required physical entries.
Here \(B'\) is any prescribed constant, chosen large compared
with \(R\). When the two endpoints were anchors to begin with,
this replacement leaves the whole anchor set and all remaining
potentials unchanged. In particular, it leaves the set of
removed strong edges unchanged, because anchors count as low
in that rule.

Write \(Q^-\) for the defect in the sample with negative
endpoints, and \(\Delta=\diag(\Xi-\Xi^-)\). In the rest of
this calculation the endpoints are anchors, so all changes are
supported on \(I'\). Subscripts in the next formula indicate
principal compression. The finite identity for returning to
the observed signs is
\begin{equation}\label{mixseed:return}
         Q_{I'}=(\Id-Q^-_{I'}\Delta_{I'})^{-1} Q^-_{I'} .
\end{equation}
To see this, write \(p,p^-,S,S^-\) for the diagonal coordinate
matrices in the two samples, and let \(D'=\Id-p^-\Delta\).
The scalar identity \(k_i=k_i^--b\Delta_{ii}\) implies
\(D'_{ii}=k_i/k_i^-\ne0\). Subtraction in
\eqref{mixseed:parameters} gives
\[
 \begin{aligned}
 p-p^-&=p^-\Delta p,\qquad S-S^-=p^-\Delta S=S^-\Delta p,\\
 y_i-y_i^-&=\frac{b^2\kappa_i^{\rm s}(\kappa_i^{\rm s}+2b)}
                     {k_i^-k_i}\Delta_{ii}
            =S_i^-\Delta_{ii} S_i .
 \end{aligned}
\]
Let \(F,F^-\) be the anchor compressions at height one. The
resolvent identity gives \(F^--F=F^- S^-\Delta S F\) because the
potential difference is supported on the anchors. Keeping the
order of the two compressed matrices fixed, we obtain
\[
 \begin{aligned}
 Q-Q^-&=p^-\Delta p-(S-S^-)FS
                  +S^-(F^--F)S-S^-F^-(S-S^-)\\
 &=p^-\Delta p-p^-\Delta SFS+
           S^-F^-S^-\Delta SFS-S^-F^-S^-\Delta p\\
 &=(p^--S^-F^-S^-)\Delta(p-SFS)=Q^-\Delta Q .
 \end{aligned}
\]
Since \(\Delta\) vanishes outside \(I'\), compression closes the
identity on \(I'\). For \(\epsilon<7/20\),
\(\|Q^-_{I'}\Delta_{I'}\|\le2\|Q^-_{I'}\|
 \le\ct d^\epsilon/\sigma<1/2\) on the imposed tests, proving
\eqref{mixseed:return}.

For a single endpoint this yields
\(|Q_{jj}|\le2|Q^-_{jj}|\le\ct d^\epsilon/\sigma\).
For distinct endpoints let \(u=Q^-_{jj}\), \(v=Q^-_{kk}\),
\(w=Q^-_{jk}\), and \(\Delta_{aa}=t_a\). Inverting the two by
two matrix gives
\[
 \begin{aligned}
 D''&=(1-ut_j)(1-vt_k)-w^2t_jt_k,\qquad |D''|\ge1/4,\\
 Q_{jk}&=\frac{(1-vt_k)w+wt_kv}{D''}=\frac{w}{D''}.
 \end{aligned}
\]
The determinant bound uses the lower bound \(1/2\) on both
singular values. The same \(D_L\) from \eqref{mixseed:dominate}
controls the approximations at every pair, and thus
\[
 \begin{aligned}
 |Q_{jk}|&\le\ct((D_L)_{jk}+d^{-B'})\qquad(j\ne k),\\
 \|P_L|Q|P_L\|&\le\max_j |Q_{jj}|+\ct\|D_L\|+\ct |L|d^{-B'}
               \le\ct(d^\epsilon+d^{R-B'}),
 \end{aligned}
\]
where the maximum is over \(L\). Taking \(B'>R+1\) and
\(\epsilon<\xi\) proves \eqref{mixseed:q} by the distinct-component
bound, as each component has at most one anchor.
The fixed moment bounds follow by increasing the failure
exponent and using the deterministic polynomial bound, with
the number of entries of the fixed ball included.

\paragraph{Uniform changes on a rare set.}
In this paragraph write \(O(d^{-\infty})\) for a bound by
every fixed inverse power of \(d\). For random local quantities
we use this notation with arbitrary polynomial accuracy, meaning
that both the size exponent and the failure exponent can be
prescribed. For a matrix \(M_1\) jointly translation invariant
in law with \(\mathfrak U\) and deterministically bounded in norm
by \(d^{c_1}\), translate each summand by \(j-l\). Since
\(l\mapsto 2j-l\) is a bijection of the torus, we obtain
\[
 \begin{aligned}
 \E\sum_{l\in\mathfrak U}|(M_1)_{jl}|^2
 &=\sum_l \E\left[\ind_{\{j\in\mathfrak U\}}
                       |(M_1)_{2j-l,j}|^2\right]\\
 &\le d^{2c_1}\PP(j\in\mathfrak U).
 \end{aligned}
\]
In particular, for every \(B'>0\),
\[
 \begin{aligned}
 \PP(\|P_L M_1 P_{\mathfrak U}\|>d^{-B'})
 &\le d^{2B'}\E\|P_LM_1P_{\mathfrak U}\|_{\HS}^2\\
 &\le \ct_R d^{2B'+2c_1+R}\PP(i\in\mathfrak U)
       =O(d^{-\infty}).
 \end{aligned}
\]
Apply this with \(M_1=Q,F^{[h]}\) at constant \(\rho\).
This proves \eqref{mixseed:localmass} even without the weight
\(\rho\), and gives
\(\|P_L F^{[h]} P_{\mathfrak U}\|=O(d^{-\infty})\).
We can freely enlarge the fixed ball, which is disjoint from
\(\mathfrak U\) with arbitrary polynomial accuracy. Under any
allowed change, write \(\widetilde F^{[h]}\) for the new inverse.
The potential difference \(D_h\) is supported on
\(\mathfrak U\) with \(\|D_h\|\le\ct/\rho_{\min}\). Hence
\[
 \begin{aligned}
 \|P_L(\widetilde F^{[h]}-F^{[h]})\|
 &\le\|P_L F^{[h]}P_{\mathfrak U}\|\|D_h\|\|\widetilde F^{[h]}\|
 =O(d^{-\infty}),\\
 \|P_L(\widetilde Q-Q)\|
 &\le\|P_L Q P_{\mathfrak U}\|\|\diag(\widetilde\Xi-\Xi)\|
                      \|\widetilde Q\|=O(d^{-\infty}).
 \end{aligned}
\]
The second line uses the uncompressed identity in the proof of
\eqref{mixseed:return}. The small factors on the right are tested
only for the constant parameter, and all other factors have
deterministic polynomial bounds. This yields simultaneity over
the full range of changes without discretizing their values.

It remains to check the deleted matrices, because the location
of the rare set need not be intrinsic to the deleted sample.
Use \eqref{sds:reduce} without \(E_\lambda\) and in the physical
sign convention. Its inverse \(F_0\) on \(S\) differs from
\(F^{[h]}_{SS}\) in norm by \(O(d^{-\infty})\) deterministically.
For the source component \(P\) write \(E'=S\setminus P\) and
let \(V'\) be the \(P,E'\) block of \(F_0^{-1}\). Its norm is
at most \(\ct d^2/\sigma\), since the strong terms are internal
to the components. By block multiplication,
\[
     C^-=(F_0)_{E',E'}+(F_0)_{E',P} V' C^-.
\]
For \(U'=\mathfrak U\cap E'\) and \(L'=L\cap E'\), compression
and transpose symmetry yield
\[
 \begin{aligned}
 \|C^-_{U',L'}\|
 &\le\|(F_0)_{L',U'}\|
   +\|(F_0)_{P,U'}\|\|V'\|\|C^-\|\\
 &\le O(d^{-\infty})(1+\ct d^2/(\sigma\eta))
      =O(d^{-\infty}),
 \end{aligned}
\]
using the preceding row estimates on a fixed ball enlarged to
contain \(P\). Thus the norm of the changed local block minus
the original one is at most
\(\|C^-_{L',U'}\|\|D_h\|\|\widetilde C^-\|
=O(d^{-\infty})\). This argument never conditions on the rare set
being determined by the deleted sample. Restoring the finite
\(\lambda\) error costs
\(O(d^{-\infty})\) by \eqref{sds:reduce}. A fixed local block
has only polynomially many entries, so the estimates transfer
also in norm after taking entrywise absolute values. Use smaller
loss exponents in the original bounds. The lower bound
\eqref{sds:star} has a strict constant margin in its proof, hence
also transfers. This establishes all the simultaneous assertions.
\end{proof}

\section{A phase gap from two diagonal tests}\label{sec:phase}

The phase of an off-diagonal entry matters because the derivative in
\eqref{algebra:jacobian} contains its square. A norm bound on the
matrix of absolute values will therefore be supplemented by an upper
bound on the Hermitian part of the matrix of complex squares. For
negative reports we derive the latter bound from two tests of the
diagonal Green function. The argument permits different moduli for the
two reference cavities, provided their arguments agree.

\subsection{The two tests}

Let \(G\) be an invertible complex symmetric matrix on a finite set
\(\Lambda\), with \(H=-\Im(G^{-1})\succeq0\). Fix \(J\subset\Lambda\).
At \(i\in J\) let \(b\ge1\), \(0<t_i<1\), \(\mu_i=-\sqrt{1-t_i}\)
and \(\Im\kappa_i<0\). We use
\begin{equation}\label{phase:coordinates}
\begin{aligned}
 k_i&=\kappa_i+b(1-\mu_i),&
 A_i&=\kappa_i(\kappa_i+2b)/k_i^2,&
 \varrho_i&=\frac{b(-\Im\kappa_i)}{|\kappa_i(\kappa_i+2b)|},\\
 y_i&=b(1+\mu_i)\kappa_i/k_i,&
 h_i&=-\Im y_i=b t_i|A_i|\varrho_i,&
 D_J&=\diag(\ind_{i\in J} h_i).
\end{aligned}
\end{equation}
In \(D_J\) the entries outside \(J\) are zero. Assume \(H\succeq D_J\).
In particular an additional positive semidefinite damping is allowed
after a real change of basis. On \(J\) put
\[
 W=\off(b\sqrt A\, G_{JJ}\sqrt A),\qquad
 \mathcal P_{ij}=\sqrt{t_i t_j}\,W_{ij}^2,\qquad
 P_{ij}=|\mathcal P_{ij}|.
\]
If \(S=\diag(\varepsilon_i)\), \(\varepsilon_i=\pm1\), a change of
branches acts by
\[
 \sqrt A\longmapsto S\sqrt A,\qquad W\longmapsto SWS,\qquad
 (SWS)_{ij}^{\,2}=(\varepsilon_i\varepsilon_j)^2 W_{ij}^2=W_{ij}^2 .
\]
Thus \(W\) is determined up to orthogonal similarity, whereas
\(\mathcal P\) and \(P\) are determined entry by entry. We use
\(\Re Z=(Z+Z^*)/2\) and \(\Im Z=(Z-Z^*)/(2\ii)\). These operations
agree with the entrywise ones for complex symmetric matrices.

\begin{theorem}[Two-height phase gap]\label{phase:low}
Let \(11/20\le e\le3/5\), \(g=(e+\ii\sqrt{4-e^2})/2\),
\(c=1/g\), and \(\theta=\arg g\). Let \(r_i\in\{1,2\}\) on \(J\).
Suppose that, uniformly in these indices,
\begin{equation}\label{phase:first}
 b^{-1}+\max_{i\in J}
 \big(t_i+|\kappa_i-r_i c|+|G_{ii}-g/r_i|\big)=o(1).
\end{equation}
Let \(L\) be any real symmetric matrix with \(D_J\preceq L\preceq H\).
For \(\zeta=\ii\) or \(\zeta=-\cot\theta+\ii\), define
\[
 G^{[2]}=(G^{-1}-\zeta L)^{-1}.
\]
Assume that
\begin{equation}\label{phase:second}
 |G^{[2]}_{ii}-G_{ii}|\le \tfrac1{10}\Im G_{ii}
                  \qquad(i\in J).
\end{equation}
Then for sufficiently small errors in \eqref{phase:first},
\begin{equation}\label{phase:out}
 \Re\mathcal P\preceq(1-1/200)\Id_J,\qquad
 \|\mathcal P\|\le\|P\|\le 1+o(1).
\end{equation}
All thresholds are absolute and independent of the size of the matrix.
No diagonal test is required outside \(J\). One may replace
\eqref{phase:second} by the single-height inequality
\begin{equation}\label{phase:derivative}
 \Re\big(e^{-2\ii\theta}(GLG)_{ii}\big)\le\tfrac{13}{20}\Im G_{ii}
                         \qquad(i\in J).
\end{equation}
\end{theorem}

For \(\zeta=\ii\), taking \(L=H\) doubles all damping, whereas
\(L=D_J\) changes only the tested diagonal entries. In particular one
may first compute the two inverses, using \(L=H\), and then select any
subset of the sites passing the tests. Throughout this section the second
inverse is a test on the same matrix and the same random configuration.

\subsection{A matrix inequality on a circle}

\begin{lemma}\label{phase:circle}
Suppose \(Z\) is complex symmetric and \(\Im Z\succeq Z^*Z\).
For a real diagonal matrix \(F=\diag(f_i)\), any real \(\theta\), and
\(\xi=\exp(2\ii\theta)\), one has
\begin{equation}\label{phase:circlebound}
 \sum_i f_i^2\Im Z_{ii}
 -\Re\left(\bar\xi\sum_{i,j}f_i f_j Z_{ij}^2\right)
 \ \ge\,
 \frac{\cos^2\theta}{4}\sum_i f_i^2
       \left(\Im Z_{ii}-\Re\big(\bar\xi(Z^2)_{ii}\big)\right).
\end{equation}
\end{lemma}

\begin{proof}
For \(U=\Id+2\ii Z\) the hypothesis reads
\[
  U^*U=\Id+2\ii(Z-Z^*)+4Z^*Z
       =\Id-4(\Im Z-Z^*Z)\preceq\Id.
\]
Let \(D_U=(\Id-U^*U)^{1/2}\) and \(D_{U^*}=(\Id-UU^*)^{1/2}\).
If \(U=V\Sigma W^*\) is a singular value decomposition, then
\[
 UD_U=V\Sigma(\Id-\Sigma^2)^{1/2}W^*
     =V(\Id-\Sigma^2)^{1/2}\Sigma W^*=D_{U^*}U .
\]
In order to preserve both the first and second powers under
compression, take three copies of the space and form
\[
 \widehat U=
 \begin{pmatrix}
 U&0&D_{U^*}\\ D_U&0&-U^*\\0&\Id&0
 \end{pmatrix}.
\]
With \(E\) the inclusion of the first copy, block multiplication gives
\[
 \begin{aligned}
 \widehat U^*\widehat U
 &=\begin{pmatrix}
 U^*U+D_U^2 &0& U^*D_{U^*}-D_U U^*\\
 0&\Id&0\\ D_{U^*}U-UD_U &0&D_{U^*}^2+UU^*
 \end{pmatrix}=\Id,\\
 E^*\widehat U E&=U,\qquad
 E^*\widehat U^2 E=U^2+0\cdot D_U+D_{U^*}\cdot0=U^2.
 \end{aligned}
\]
Consequently \(\widehat Z=(\widehat U-\Id)/(2\ii)\) is normal,
\(E^*\widehat Z^jE=Z^j\) for \(j=1,2\), and
\(\widehat Z^*\widehat Z=\widehat Z\widehat Z^*=\Im\widehat Z\).
With \(\widehat F=EFE^*\) the Hilbert--Schmidt expansion is
\[
 \begin{aligned}
 \tfrac12\|\widehat F\widehat Z-\xi\widehat Z^*\widehat F\|_{\HS}^2
 &=\Tr(\widehat F^2\Im\widehat Z)
   -\Re\big(\bar\xi\Tr(\widehat F\widehat Z\widehat F\widehat Z)\big)\\
 &=\sum_i f_i^2\Im Z_{ii}
       -\Re\Big(\bar\xi\sum_{i,j} f_i f_j Z_{ij}Z_{ji}\Big).
 \end{aligned}
\]
The product \(Z_{ij}Z_{ji}=Z_{ij}^2\) uses symmetry only on the
original space.

All eigenvalues \(w\) of \(\widehat Z\) lie on
\(\mathcal C=\{w:|w-\ii/2|=1/2\}\). Put \(w_0=e^{\ii\theta}\sin\theta\).
For \(w=e^{\ii\phi}\sin\phi\in\mathcal C\) we have
\begin{align*}
 \dist(w,\xi\overline{\mathcal C})
 &=\frac{\big|\,|w|^2+\Im(\bar\xi w)\,\big|}
          {|w+\ii\xi/2|+1/2}
 \ \ge\ |\cos\theta|\,|w|\,|w-w_0|,\\
 2|w|^2|w-w_0|^2&=\Im w-\Re(\bar\xi w^2).
\end{align*}
Indeed \(|w+\ii\xi/2|+1/2\le |w|+1\le2\). The numerator and
the chord length are given by
\[
 \begin{aligned}
  |w|^2+\Im(\bar\xi w)
    &=\sin\phi\big(\sin\phi+\sin(\phi-2\theta)\big)
      =2\sin\phi\cos\theta\sin(\phi-\theta),\\
  |w-w_0|&=\tfrac12|e^{2\ii\phi}-e^{2\ii\theta}|
                    =|\sin(\phi-\theta)| .
 \end{aligned}
\]
The second identity in the circle estimate follows from
\(1-\cos(2\phi-2\theta)=2\sin^2(\phi-\theta)\).
Let \(w_v\) be the eigenvalues of \(\widehat Z\) in an orthonormal
eigenbasis and let \(F'_{uv}\) be the entries of \(\widehat F\) in
that basis. Since \(\xi\bar w_u\in\xi\overline{\mathcal C}\),
\[
 \begin{aligned}
 &\tfrac12\|\widehat F\widehat Z-\xi\widehat Z^*\widehat F\|_{\HS}^2\\
 &\quad=\tfrac12\sum_{u,v}|F'_{uv}|^2|w_v-\xi\bar w_u|^2\\
 &\quad\ge \frac{\cos^2\theta}{4}\sum_v ((F')^2)_{vv}
               \big(\Im w_v-\Re(\bar\xi w_v^2)\big)\\
 &\quad=\frac{\cos^2\theta}{4}
   \Tr\big[F^2\big(\Im Z-\Re(\bar\xi Z^2)\big)\big].
 \end{aligned}
\]
The last line compresses the first two powers separately and gives
\eqref{phase:circlebound}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{phase:low}]
We may suppose \(J\ne\varnothing\). Factor \(L=R^{\trp}R\) with
\(R\) real, taking first the rows \(\sqrt{h_i}\delta_i^{\trp}\)
for \(i\in J\), followed by the rows of \((L-D_J)^{1/2}\). As
\(\Im G=G^*HG=GHG^*\), the symmetric matrix \(Z=RGR^{\trp}\)
satisfies
\[
 \begin{aligned}
 \Im Z-Z^*Z&=RG^*(H-L)GR^{\trp}\succeq0,\\
 \|Z\|^2&\le\|\Im Z\|\le\|Z\|,\qquad
 \|RG\delta_i\|^2=\delta_i^*G^*LG\delta_i\le\Im G_{ii}.
 \end{aligned}
\]
A null vector of \(G^{-1}-\zeta L\) lies in the kernel of
\(H+L\) by taking imaginary parts, hence in the kernels of \(L\)
and \(G^{-1}\). Thus \(G^{[2]}\) exists. For
\(Z_2=RG^{[2]}R^{\trp}\) the same computation gives
\(\Im Z_2\succeq 2Z_2^*Z_2\), since \(H+L\succeq2L\), so
\(\|Z_2\|\le1/2\). The two resolvent identities give
\[
 \begin{aligned}
 G^{[2]}-G&=\zeta GLG^{[2]}
            =\zeta GLG+\zeta^2 GLG^{[2]}LG,\\
 |(GLG^{[2]}LG)_{ii}|&=|(RG\delta_i)^{\trp}Z_2(RG\delta_i)|
           \le\tfrac12\Im G_{ii}.
 \end{aligned}
\]
Here the bilinear expression has a transpose on the left. Since
\(1\le|\zeta|\le1/\sin\theta\le10/\sqrt{91}\), we obtain
\begin{equation}\label{phase:difference}
 \frac{|(GLG)_{ii}|}{\Im G_{ii}}
 \le \frac{|G^{[2]}_{ii}-G_{ii}|}{|\zeta|\Im G_{ii}}
                   +\frac{|\zeta|}{1+\Im\zeta}
  \le\tfrac1{10}+\frac5{\sqrt{91}}<\frac{13}{20}.
\end{equation}
The denominators are positive by \eqref{phase:first}. This proves
\eqref{phase:derivative} from \eqref{phase:second}.

On the first \(|J|\) rows of \(Z\) set
\[
 N_i=t_i\varrho_i^2,\qquad d_i=A_i/|A_i|,\qquad
 u_i=\Im Z_{ii}=h_i\Im G_{ii}.
\]
Write \(\epsilon\) for the left side of \eqref{phase:first}.
Since \(k_i/b=1+\sqrt{1-t_i}+\kappa_i/b=2+O(\epsilon)\) and
\(c=e^{-\ii\theta}\), we have
\[
 \begin{aligned}
 b A_i&=\frac{\kappa_i(2+\kappa_i/b)}{(k_i/b)^2}
       =r_i c/2+O(\epsilon), &
 d_i&=e^{-\ii\theta}+O(\epsilon),\\
 \varrho_i&=\frac{-\Im\kappa_i}{|\kappa_i|\,|2+\kappa_i/b|}
       =\tfrac12\sin\theta+O(\epsilon),&
 h_i/t_i&=b|A_i|\varrho_i=\tfrac14r_i\sin\theta+O(\epsilon).
 \end{aligned}
\]
In particular \(\varrho_i\) stays bounded away from zero. Thus
\[
 \frac{u_i}{N_i}
  =\frac{b|A_i|}{\varrho_i}\Im G_{ii}=1+O(\epsilon),
 \qquad
 \frac{|Z_{ii}|^2}{N_i}=t_i(b|A_i|)^2 |G_{ii}|^2=O(\epsilon).
\]
Substituting \(Z_{ij}=\sqrt{h_i h_j}G_{ij}\) yields
\begin{equation}\label{phase:identity}
 \mathcal P_{ij}=\frac{d_i d_j Z_{ij}^2}{\sqrt{N_iN_j}}
                     \qquad(i,j\in J,\ i\ne j).
\end{equation}
By symmetry and \(\Im Z\succeq Z^*Z\), \(\sum_j |Z_{ij}|^2\le u_i\).
Consequently
\[
 (P\sqrt N)_i
  =\frac{1}{\sqrt{N_i}}\sum_{j\in J\setminus\{i\}}|Z_{ij}|^2
  \le\frac{u_i}{\sqrt{N_i}}\le(1+\ct\epsilon)\sqrt{N_i}.
\]
The weighted Schur test and entrywise domination now give
\(\|\mathcal P\|\le\|P\|\le1+\ct\epsilon\).

For \(v\in\R^J\) take \(f_i=v_i/\sqrt{N_i}\) on \(J\), zero elsewhere,
and \(\xi=e^{2\ii\theta}\).
In applying Lemma~\ref{phase:circle} the errors from the endpoint
phases and the diagonal are controlled by
\[
 \begin{aligned}
 \Big|\bar\xi\sum_{i,j} f_i f_j Z_{ij}^2-v^{\trp}\mathcal P v\Big|
 &\le \ct\epsilon\sum_{i,j}\tfrac12(f_i^2+f_j^2)|Z_{ij}|^2
                        +\sum_i f_i^2|Z_{ii}|^2\\
 &\le \ct\epsilon\sum_{i\in J}v_i^2 u_i/N_i+\ct\epsilon\|v\|^2
 \le\ct\epsilon\|v\|^2.
 \end{aligned}
\]
The identity \(Z^2=RGLGR^{\trp}\) yields
\((Z^2)_{ii}=h_i(GLG)_{ii}\) on \(J\). Hence
\eqref{phase:derivative} gives
\[
 \begin{aligned}
 v^{\trp}(\Id_J-\Re\mathcal P)v
 &\ge\frac{\cos^2\theta}{4}
       \sum_{i\in J} f_i^2(1-13/20)u_i-\ct\epsilon\|v\|^2\\
 &\ge\left(\frac{7}{80}\frac{121}{1600}-\ct\epsilon\right)\|v\|^2.
 \end{aligned}
\]
As \(847/128000-1/200=207/128000>0\), \eqref{phase:out} holds
for all sufficiently small \(\epsilon\). The real symmetric form
has the same lower bound on complex vectors by splitting into
real and imaginary parts.
\end{proof}

\subsection{Stability of the tests and of the kernel}

\begin{lemma}[Relative perturbations]\label{phase:stable}
Let \(G\) be as above and \(R\) real with \(R^{\trp}R\preceq H\).
Suppose \(E_1\) is complex symmetric with \(\|E_1\|\le\epsilon<1\).
Then \(\widetilde G=(G^{-1}-R^{\trp}E_1 R)^{-1}\) exists and
\begin{equation}\label{phase:perturb}
 \big|\widetilde G_{ij}-G_{ij}\big|
 \le\frac{\epsilon}{1-\epsilon}
           \sqrt{\Im G_{ii}\Im G_{jj}},\qquad
 \|(\widetilde G-G)_{i,:}R^{\trp}\|_2
 \le\frac{\epsilon}{1-\epsilon}\sqrt{\Im G_{ii}} .
\end{equation}
In Theorem~\ref{phase:low} the second test can also use
\((G^{-1}-\zeta L-R^{\trp}E_1R)^{-1}\) with \(\epsilon=o(1)\)
and \(R^{\trp}R\preceq H+(\Im\zeta)L\).
\end{lemma}

\begin{proof}
Let \(Z=RGR^{\trp}\). The calculation in the proof of
Theorem~\ref{phase:low} gives \(\|Z\|\le1\), so that
\(\|(\Id-ZE_1)^{-1}\|\le(1-\epsilon)^{-1}\).
Multiplication on the left by \(G^{-1}-R^{\trp}E_1R\) verifies
\[
 \widetilde G=G+GR^{\trp}E_1(\Id-ZE_1)^{-1}RG .
\]
In the correction term the left row has norm
\(\|RG\delta_i\|\le\sqrt{\Im G_{ii}}\). The right factor on
\(\delta_j\) has norm at most \(\sqrt{\Im G_{jj}}\) and on
\(R^{\trp}\) it has norm \(\|Z\|\le1\). This proves
\eqref{phase:perturb}. For the last assertion put
\(a_\epsilon=\epsilon/(1-\epsilon)\), and write \(\widetilde G^{[2]}\)
for the perturbed test. On each passing diagonal,
\[
 (1-a_\epsilon)\Im G^{[2]}_{ii}
 \le\Im\widetilde G^{[2]}_{ii}\le\tfrac{11}{10}\Im G_{ii},
 \quad
 \frac{|G^{[2]}_{ii}-G_{ii}|}{\Im G_{ii}}\le
 \tfrac1{10}+\frac{11a_\epsilon}{10(1-a_\epsilon)} .
\]
This extra \(o(1)\) is smaller than the strict margin in
\eqref{phase:difference}.
\end{proof}

For instance, with \(L=D_J\), a test replacing \(t_i\) by \(2t_i\)
at fixed \(\kappa_i,b\) changes the diagonal by
\[
 \frac{y_i(t_i)-y_i(2t_i)}{h_i(t_i)}
 =\frac{\kappa_i}{\Im\kappa_i}+O(t_i+b^{-1})
 =-\cot\theta+\ii+o(1).
\]
Indeed rationalizing \(1-\sqrt{1-t}\) gives
\[
 y_i(t)=\frac{t\kappa_i}
 {(1+\sqrt{1-t})(1+\sqrt{1-t}+\kappa_i/b)}
       =t\kappa_i/4+O\big(t(t+b^{-1})\big).
\]
The quotient is uniform since \(-\Im\kappa_i\) has a positive
lower bound. The resulting relative diagonal error satisfies
Lemma~\ref{phase:stable} with \(R=D_J^{1/2}\).

\begin{lemma}[Comparison on the retained indices]\label{phase:kernel}
For fixed \(q>0\) let \(0<qT\le t_i\le T\) on \(J\). Compare two symmetric
off-diagonal matrices \(W,\widetilde W\) on \(J\), with the same \(t_i\).
Suppose
\[
    \sqrt T\sup_i\|W_{i,:}\|_2\le M,\qquad
    \sqrt T\sup_i\|(\widetilde W-W)_{i,:}\|_2\le\epsilon .
\]
Then
\[
 \max\{\|\widetilde P-P\|,\|\widetilde{\mathcal P}-\mathcal P\|\}
 \le (2M+\epsilon)\epsilon .
\]
In particular, under \eqref{phase:first}, changing the cavities on \(J\)
by \(o(1)\) in maximum norm at fixed reports and fixed exterior
preserves the lower bound \(1/200\) for the phase gap if
\eqref{phase:second} held before the change.
\end{lemma}

\begin{proof}
For either kernel \(K\) the absolute row sums satisfy
\[
 \begin{aligned}
 \sum_j|\widetilde K_{ij}-K_{ij}|
 &\le T\sum_j|\widetilde W_{ij}-W_{ij}|
                   (2|W_{ij}|+|\widetilde W_{ij}-W_{ij}|)\\
 &\le T\|(\widetilde W-W)_{i,:}\|_2
      (2\|W_{i,:}\|_2+\|(\widetilde W-W)_{i,:}\|_2)
   \le(2M+\epsilon)\epsilon .
 \end{aligned}
\]
Symmetry gives the same column bound. To apply this estimate, let
\(S_i=\sqrt b\sqrt{A_i}\) with the square root continued locally.
On the negative branch \eqref{phase:coordinates} gives
\(|S_i|\asymp1\), \(h_i\asymp T\), and
\[
 \partial_{\kappa_i}y_i=b^2t_i/k_i^2=O(t_i),\qquad
 \partial_{\kappa_i}S_i
 =S_i\left(\frac1{2\kappa_i}+\frac1{2(\kappa_i+2b)}
                         -\frac1{k_i}\right)=O(1).
\]
Writing \(\eta=\max_{i\in J}|\widetilde\kappa_i-\kappa_i|\),
we have \(\|\widetilde S-S\|\le\ct\eta\) and can take
\(R=D_J^{1/2}\), \((E_1)_{ii}=(y_i-\widetilde y_i)/h_i\) on
\(J\), zero off \(J\), with \(\|E_1\|\le\ct\eta\). By the Ward
identity and \eqref{phase:perturb},
\[
 \sqrt T\|G_{i,J}\|_2\le\ct\sqrt{\Im G_{ii}},
 \qquad \sqrt T\|(\widetilde G-G)_{i,J}\|_2\le\ct\eta\sqrt{\Im G_{ii}} .
\]
For \(G_J=G_{JJ}\) the difference before deleting the diagonal is
\[
 \widetilde S(\widetilde G_J-G_J)\widetilde S
    +(\widetilde S-S)G_JS+ \widetilde S G_J(\widetilde S-S).
\]
Thus \(M=O(1)\) and \(\epsilon=O(\eta)\). The positive margin in
Theorem~\ref{phase:low} absorbs this perturbation as \(\eta\to0\).
\end{proof}

\section{Cavities on the product field of terminal signs}
\label{sec:mixboot}

For the moment all clock indicators have their original product law.
We shall construct a cavity at each anchor as a function of the entire
field. To use these cavities after a partial observation we need two
different controls. Small exceptional probabilities will follow from
local resolvent estimates, while deterministic bounds on the effect of
changing one input will give exponential moments for sums of the
exceptional weights. These two arguments use different norms.

\subsection{The reference field and its coordinates}

\paragraph{Scale hierarchy guide.}
Take \(A=10^{14}\), \(T=T_0=d^{-A}\) and \(b\) as in
\eqref{marks:grid}. In Theorem~\ref{thm:mixseed} choose the
large-component cutoff \(L_c=\lceil d^2\rceil\) and take
\(\eta_{\rm b}=T^{11}\) on the revealed candidates. Count anchors as
low in applying the cutoff, since their candidate components have
size at most three. The range of reference variances is
\begin{equation}\label{mix:levels}
 T d^{-20000}\le\rho\le3T .
\end{equation}
The iteration uses \(Td^{-10000}\), while the two comparison
tests use \(Td^{-.1}\) and \(2Td^{-.1}\). The hierarchy is
\[
 T^{11}\ll Td^{-20000}\ll
 \underbrace{Td^{-10000}}_{\text{iteration}}\ll
 Td^{-.1}<2Td^{-.1}\ll T .
\]
These are all fixed powers of \(d\). In particular,
\(b^{-1}\le 2\sigma e^{-2d^{100}}\) is smaller than every one of
them, uniformly in the terminal index \(m\).

Before any further changes of the geometry we use the notation
\[
 \Xi_i=X_i\sqrt{1-\rho},\qquad
 \kappa_i^{\rm s}=r_i/g_*,\qquad
 Q=\mathcal R_{\kappa^{\rm s}}(\Xi),\qquad G_0=G(\kappa^{\rm s},\Xi).
\]
Here \(g_*\) is defined by \eqref{sds:corrected}. Let \(G_0^{[2]}\)
be obtained by doubling the damping everywhere. We may compute the
anchor inverse entries before or after the trimer shear. Indeed, its
inverse changes a passive row by an anchor row and leaves the anchor
rows unchanged. For the norm and locality estimates define a diagonal
matrix \(\mathcal U_0\) with entries \(1/\lambda\) at known high sites
outside \(\mathcal J\) and one elsewhere. We work with
\[
 G_0^{[h]}=\big(\mathcal U_0^{\trp}(F^{[h]})^{-1}\mathcal U_0\big)^{-1}
     =\mathcal U_0^{-1}F^{[h]}\mathcal U_0^{-\trp},\qquad
 G_0^{[1]}=G_0,\quad h=1,2.
\]
In particular the scaling leaves the anchor block unchanged even at
a positive report.

For each configuration first restrict any input \(x\in\C^\Lambda\)
to its anchor set. Compute anchor coordinates, ratios, derivatives
and inverses on that set, and only then extend the outputs for
comparison between configurations. Use zero extension, except
that the cavity itself has value \(c\) elsewhere and diagonal
factors \(U,D,F,V\) below have value one elsewhere. In particular
\(\delta,C(x),Q,R(x)\) below vanish off the anchor space.
The product variables are the candidate indicators and a reserve
indicator for a nonempty clock at each site, including unused bits.
Write \(\omega^{(j)}\) for reversal of bit \(j\), counting the two
kinds separately, and \(\Delta_j u=u(\omega^{(j)})-u(\omega)\).
For an anchor sign flip we sometimes
index the flip by the site alone. The identification of anchors
and the values of \(r_i\) are unaffected by any number of flips of
the signs at the anchors. Denote by \(\mathscr A\) the information
in the candidate set and the revealed passive indicators. On each
atom of \(\mathscr A\), \(\mathcal J\) is fixed, and for disjoint
\(D_+,D_-\subseteq\mathcal J\) the remaining law is
\[
 \PP(X_i=1\ (i\in D_+),\ X_j=-1\ (j\in D_-)\mid\mathscr A)
       =\tau^{|D_+|}(1-\tau)^{|D_-|}.
\]
By \eqref{marks:weights} and \eqref{marks:raw},
\(\tau=(T-T_m)/(2\mathfrak v_m(\mathfrak v_m+\mathfrak v_0))\asymp T\)
since \(m\ge1\). This product law precedes all conflict observations.

For a vector \(u\) define
\begin{equation}\label{mix:both}
 \mathfrak b(u)=\sup_{\omega}
 \max\left\{\max_i\sum_j|\Delta_j u_i|,\ 
                 \max_j\sum_i|\Delta_j u_i|\right\}.
\end{equation}
Both sums are evaluated before the supremum. Write \(\|L\|_{\rm s}\)
for the maximum absolute row or column sum of a matrix and
\(\|L\|_{\mathfrak S_1}\) for its trace norm. We call a probability
negligible when for each fixed \(P>0\) it is at most \(d^{-P}\) for
sufficiently large \(d\). We use the same convention for nonnegative
numbers. This convention is unchanged on conditioning on membership
in \(\mathcal J\) since
\(\PP(i\in\mathcal J)\ge p_*(1-p_*)^{2d}\asymp p\).
The exponents of the deterministic polynomial bounds on variations
below are independent of \(P\).

Let \(p^0,A^0\) denote the scalar coordinates of
\eqref{algebra:coords} at \(\kappa^{\rm s},\Xi\). Use
\begin{equation}\label{mix:coordinates}
 \begin{aligned}
 p(x)&=p^0+A^0 x,& U&=\Id-\rho p^0 x,&
 D^2&=\Id+2(\Xi-\rho p^0)x-\rho A^0 x^2,\\
 \delta&=x/U,& F&=D/U,&
 C(x)&=Q(\Id+\rho\delta Q)^{-1}.
 \end{aligned}
\end{equation}
Here and below vectors in products with matrices stand for diagonal
matrices, the operations on diagonal factors are entrywise and
\(D(0)=\Id\). On fixed sufficiently small disks the identities of
Lemma~\ref{algebra:reset} give
\begin{equation}\label{mix:reset}
 \begin{split}
 R(x)&=\mathcal R_{\kappa(x)}(\Xi)=\delta+F C(x)F,\qquad
 y(x)-y^0=-b\rho A^0x,\\
 \kappa_i(x)-\kappa_i^{\rm s}
 &=-\frac{(2\kappa_i^{\rm s}+(\kappa_i^{\rm s})^2/b)x_i}
                 {1+(A_i^0/p_i^0)x_i}.
 \end{split}
\end{equation}
We have \(|F_i-1|+|\delta_i|\le\ct |x_i|\),
\(\delta_i'=1+O(|x_i|)\) and \(|F_i'|\le\ct\), since
\(\rho|p_i^0|+\rho|A_i^0|+|A_i^0/p_i^0|\le\ct\).
In particular these bounds also apply at positive reports.
The weights in \eqref{algebra:optical} have common value up to
\(1+O(b^{-1})\) at \(x=0\), since
\[
 \varrho_i^0=
 \frac{b(-\Im(1/g_*))}{|1/g_*|\,|2b+r_i/g_*|}.
\]
Consequently, for \(Q=R(0)\),
\begin{equation}\label{mix:optical}
 \rho\|Q\|\le\ct,\qquad
 \rho\sum_j |Q_{ij}|^2\le 1+\ct(|Q_{ii}|+b^{-1})
                                  \quad (i\in\mathcal J).
\end{equation}
We will also use, for every \(F_0\subset\mathcal J\),
\begin{equation}\label{mix:gramidentity}
 \rho\|Q P_{F_0}\|^2\le
                 \ct(1+\|P_{F_0}Q P_{F_0}\|).
\end{equation}
Indeed, with \(S^0=\sqrt b\sqrt{A^0}\), \(V=\overline{S^0}/S^0\)
and \(B^0=p^0-Q\), we have \(VB^0=(S^0)^*(G_0)_{\mathcal J\mathcal J}S^0\).
Since \(-\Im G_0^{-1}\) dominates the anchor damping
\(\rho|S^0|^2\varrho^0\), the Ward identity implies
\[
 \rho (B^0)^*\varrho^0 B^0\preceq \Im(VB^0).
\]
Here \(\Im\) denotes the Hermitian imaginary part, also when \(VB^0\)
is nonsymmetric. Using
\(\Im(Vp^0)=(1+\rho |p^0|^2)\varrho^0\), the diagonal terms cancel
and the inequality becomes
\[
 \rho Q^*\varrho^0 Q
 \preceq \varrho^0-\Im(VQ)+\rho\big((p^0)^*\varrho^0 Q
                                   +Q^*\varrho^0 p^0\big).
\]
For \(P=P_{F_0}\), \(\varrho^0\asymp\Id\) and
\(\rho\|p^0\|\le\ct\), so that
\[
 \rho\|QP\|^2\le\ct\rho\|P Q^*\varrho^0 QP\|
       \le\ct\big(1+(1+2\rho\|p^0\varrho^0\|)\|PQP\|\big).
\]
This proves \eqref{mix:gramidentity} without an estimate for the
norm of the entrywise modulus of the full matrix.

\subsection{Variation under the product inputs}

We record a norm bound suitable also for later tests involving
differences of functions of the signs. Say that a matrix \(Z\)
satisfies the variation estimates if, on every configuration,
\begin{equation}\label{mix:operatorvariation}
 \begin{gathered}
 \|Z\|+\max_j\|\Delta_j Z\|_{\mathfrak S_1}\le d^\ct,\\
 \sum_j\|\Delta_j Z\,v\|_2^2+
 \sum_j\|(\Delta_j Z)^*v\|_2^2\le d^\ct\|v\|_2^2,\qquad
 \sum_j |u^*\Delta_j Z\,v|\le d^\ct\|u\|_2\|v\|_2 .
 \end{gathered}
\end{equation}
These bounds are stable under sums, adjoints and products of a fixed
number of factors. Indeed,
\[
 \Delta_j(ZY)=(\Delta_jZ)Y+Z(\Delta_jY)+(\Delta_jZ)(\Delta_jY).
\]
For the only term with two differences one has
\[
 \begin{aligned}
 \sum_j|u^*(\Delta_jZ)(\Delta_jY)v|
 &\le\Big(\sum_j\|(\Delta_jZ)^*u\|_2^2
                      \sum_j\|(\Delta_jY)v\|_2^2\Big)^{1/2},\\
 \sum_j\|(\Delta_jZ)(\Delta_jY)v\|_2^2
 &\le 4\sup_\omega\|Z\|^2\sum_j\|(\Delta_jY)v\|_2^2 .
 \end{aligned}
\]
The trace bound follows by the ideal property of the trace norm.
For \(Z=\diag(u)\) the hypotheses
\(\|u\|_\infty+\mathfrak b(u)\le d^\ct\) suffice, since
\(\|\Delta_jZ\|_{\mathfrak S_1}=\sum_i|\Delta_j u_i|\) and
\(\sum_j|(\Delta_j Z)_{ii}|^2\le\mathfrak b(u)^2\).
In particular these estimates hold for bounded local functions
on balls of fixed radius.

\begin{lemma}\label{mix:fixedvariation}
The estimates \eqref{mix:operatorvariation} hold for \(G_0\),
\(G_0^{[2]}\), \(Q\), \(C(x)\) and \(R(x)\) at fixed \(x\) in the small
disk of \eqref{mix:reset}. They also hold for \(C(x),R(x)\) when \(x\)
is a function of the inputs in this disk and \(\mathfrak b(x)\le d^\ct\).
\end{lemma}

\begin{proof}
At fixed \(x\) let \(G\) be the inverse after scaling the known
high sites and before the trimer shear. In the decomposition into
those sites and their complement write
\[
 G^{-1}=\begin{pmatrix}D_h&B\\ B^{\trp}&D_l\end{pmatrix},
 \qquad \Re D_h\succeq (2\sigma)^{-1}\Id,\qquad
 \|B\|\le2d/\sigma,\quad -\Im D_l\succeq\ct^{-1}\eta_{\rm b}\Id.
\]
The high diagonal is \(1/\sigma+(2d+\sigma e)/(\lambda^2\sigma)\)
in real part, with off-diagonal absolute row sums at most
\(2d/(\lambda\sigma)\). The lower bound for the damping follows
from \eqref{algebra:compact} and
\(\rho/\eta_{\rm b}\ge d^{10A-20000}\). Since
\(\Im D_h^{-1}\succeq0\) and \(B\) is real, the Schur complement
\(S_l=D_l-B^{\trp}D_h^{-1}B\) has
\(-\Im S_l\succeq\ct^{-1}\eta_{\rm b}\Id\). Thus
\[
 \begin{aligned}
 G&=\begin{pmatrix}D_h^{-1}&0\\0&0\end{pmatrix}
       +\binom{-D_h^{-1}B}{\Id}S_l^{-1}
                        \begin{pmatrix}-B^{\trp}D_h^{-1}&\Id\end{pmatrix},\\
 \|G\|&\le 2\sigma+(1+4d)^2\ct T^{-11}\le d^{10}T^{-11}.
 \end{aligned}
\]
The same estimate holds at the doubled height at zero.
Write \(G^{-1}=D_{\rm b}+U_{\rm b}\) with \(D_{\rm b}\) consisting
of the retained strong low-low hoppings and \(-\ii\Id\). Then
\(\|D_{\rm b}^{-1}\|\le1\), and the blocks of \(D_{\rm b}\) have
size at most \(L_c\). The off-diagonal part of \(U_{\rm b}\) has
absolute sums bounded by \(d^{10}\), and
\(\|U_{\rm b}\|\le d^{10}/\rho\) since \(|y_i|\le\ct/\rho\).

For flip \(j\) the matrix change is supported in \(F_j\times F_j\)
with
\begin{equation}\label{mix:incidence}
 \max_j |F_j|+\max_l\#\{j:l\in F_j\}\le d^\ct .
\end{equation}
The types, low indicators and scaling factors change in a fixed
radius about the input. Include the local changes and the endpoints
of any strong edges whose retention changes. In the latter case the
small component on the side retaining the edge must meet a fixed
enlargement of that ball. This bounds the first count. For a point
in an old small component the flip must be near that component.
For a point in an old large component fix a connected subset of
\(L_c+1\) old low vertices containing it. If it now belongs to a
small component then the local change must meet that particular
subset. This proves the reverse bound even when a flip disconnects
an arbitrarily large component.

Let \(E_j\) be the union of the old blocks meeting \(F_j\).
It satisfies \eqref{mix:incidence} with a possibly larger exponent,
since both multiplicities increase by at most \(L_c\). Write
\[
 G=V_{\rm b}D_{\rm b}^{-1},\qquad
 V_{\rm b}=\Id-GU_{\rm b},\qquad
 V_{\rm b}^{-1}=\Id+D_{\rm b}^{-1}U_{\rm b}.
\]
Both \(\|V_{\rm b}\|\) and \(\|V_{\rm b}^{-1}\|\) are thus polynomial
in \(d\), independently of the size of the retained hopping.
Let \(P_j\) project orthogonally onto \(G\operatorname{ran}P_{F_j}\).
Since that space lies in \(V_{\rm b}\operatorname{ran}P_{E_j}\),
the least singular value of \(V_{\rm b}\) gives
\[
 \begin{aligned}
 P_j&\preceq\|V_{\rm b}^{-1}\|^2 V_{\rm b}P_{E_j}V_{\rm b}^*,\\
 \left\|\sum_j P_j\right\|
  &\le\|V_{\rm b}^{-1}\|^2\|V_{\rm b}\|^2
                         \max_l\#\{j:l\in E_j\}\le d^\ct.
 \end{aligned}
\]
The inverse identity
\(\Delta_jG=-G(\Delta_jG^{-1})G^{[j]}\), where \([j]\) denotes the
flipped field, places the range in \(\operatorname{ran}P_j\).
Transposing gives \(\Delta_jG=P_j(\Delta_jG)\overline{P_j}\), since
\(\Delta_jG\) is symmetric. For \(M=2d^{10}T^{-11}\) it follows that
\[
 \begin{aligned}
 \|\Delta_jG\|_{\mathfrak S_1}&\le M|F_j|,\qquad
 \sum_j\|\Delta_jG v\|_2^2\le M^2\Big\|\sum_j P_j\Big\|\|v\|_2^2,\\
 \sum_j|u^*(\Delta_jG)v|
 &\le M\Big(\sum_j\|P_j u\|_2^2\sum_j\|\overline{P_j}v\|_2^2\Big)^{1/2}
 \le M\Big\|\sum_j P_j\Big\|\|u\|_2\|v\|_2 .
 \end{aligned}
\]
The adjoint estimate interchanges \(P_j,\overline{P_j}\).
All anchor projections, endpoint factors
and trimer changes of basis satisfy \eqref{mix:operatorvariation}
by locality, the last ones being sums of fixed-range shifts with
local coefficients. Thus the estimates apply to the indicated
fixed-input matrices.

For variable \(x\), the matrices \(F,\delta\) of
\eqref{mix:coordinates} satisfy \eqref{mix:operatorvariation}
by their scalar derivative bounds and locality of the parameters.
If \(Y\) satisfies these estimates and \(\|Y^{-1}\|\le d^\ct\)
at every configuration, then so does \(Y^{-1}\).
For the squared-vector bound use
\(\Delta_jY^{-1}=-(Y^{[j]})^{-1}(\Delta_jY)Y^{-1}\),
and the corresponding identity for the adjoint. For the bilinear
bound expand once more as
\[
 \Delta_jY^{-1}=
 -Y^{-1}(\Delta_jY)Y^{-1}
 +Y^{-1}(\Delta_jY)(Y^{[j]})^{-1}(\Delta_jY)Y^{-1}.
\]
Writing \(M=\sup_\omega\|Y^{-1}\|\), the sum of the absolute
bilinear forms of the quadratic term is at most
\[
 M\Big(\sum_j\|(\Delta_jY)^*(Y^{-1})^*u\|_2^2
        \sum_j\|(\Delta_jY)Y^{-1}v\|_2^2\Big)^{1/2}
 \le d^\ct M^3\|u\|_2\|v\|_2 .
\]
For \(Y=\Id+\rho\delta Q\) the small disk can be chosen so that
\(\rho\|\delta\|\|Q\|\le1/2\), by \eqref{mix:optical}. Hence
\(M\le2\) and the result follows from \eqref{mix:reset}.
\end{proof}

We give two elementary consequences. For any matrix satisfying
\eqref{mix:operatorvariation}, the diagonal vector has polynomial
variation by the bilinear and trace bounds. For each fixed integer
\(l\ge1\), the same holds for the vector
\((\sum_k |Z_{ik}|^{2l})_i\).
For \(l=1\) use the diagonal of \(ZZ^*\). For \(l\ge2\) and fixed
\(i\), use
\[
 \sum_j\left|\Delta_j\sum_k|Z_{ik}|^{2l}\right|
 \le\ct_l\sum_k|Z_{ik}|^{2l-1}\sum_j|\Delta_jZ_{ik}|
      +\ct_l\sum_{j,k}|\Delta_j Z_{ik}|^{2l}.
\]
For the first term use \(\sum_k|Z_{ik}|^{2l-1}\le\|Z\|^{2l-1}\),
and for the second use the squared row changes. For fixed \(j\)
choose a matrix \(D\) with \(|D_{ik}|=|Z_{ik}|^{2l-1}\) and phases
matching \((\Delta_jZ)_{ik}\). Its Schur bound is at most
\(\|Z\|^{2l-1}\), so
\[
 \begin{aligned}
 \sum_{i,k}|Z_{ik}|^{2l-1}|(\Delta_jZ)_{ik}|
 &=\Tr(D^*\Delta_j Z)
   \le\|Z\|^{2l-1}\|\Delta_jZ\|_{\mathfrak S_1},\\
 \sum_{i,k}|(\Delta_j Z)_{ik}|^{2l}
 &\le\|\Delta_jZ\|_{\HS}^{2l}\le\|\Delta_j Z\|_{\mathfrak S_1}^{2l}.
 \end{aligned}
\]
The off-diagonal part of \(Z\) satisfies the same estimates by
subtracting its diagonal.

\subsection{A tail estimate and tests for sparse compressions}

For a prescribed nonnegative quantity \(Y\) and upper threshold
\(h>0\) we use the weight
\[
                   \psi_h(Y)=\min\{1,(2Y/h-1)_+\}.
\]
It covers failure of \(Y\le h\) and is zero at \(Y\le h/2\).
For the tests below the exponent in the variation bound will be
independent of the desired accuracy of the probability estimate.
The auxiliary radius used to prove a tail bound may depend on this
accuracy. It will not enter the definition of the weight.

\begin{lemma}\label{mix:tail}
For every fixed \(B,P>0\) there is a fixed radius \(s=s(B,P)\)
such that
\begin{equation}\label{mix:fartest}
 \PP\left\{\sum_{|j-i|_1>s}|Q_{ij}|^4>d^{-B}\right\}\le d^{-P}.
\end{equation}
At a prescribed anchor, both of the following estimates hold with
negligible failure probability.
\begin{equation}\label{mix:entry}
 \max_j |Q_{ij}|\le d^{-.34},\qquad \sum_j|Q_{ij}|^4\le d^{-.68}.
\end{equation}
\end{lemma}

\begin{proof}
Take a local approximation \(Z_i\) to \(Y_i=Q_{ii}\) from
Theorem~\ref{thm:mixseed} to arbitrary \(L^2\) accuracy \(d^{-B'}\).
Use a radius \(s\) containing its dependence. Fix the candidates
and revealed passive bits and let \(\E_j\) resample the bit at
anchor \(j\). On each such fiber put
\(\mathcal N=\sum_{j\in\mathcal J,\ |j-i|_1>s}(\Id-\E_j)\).
The one-site identity \eqref{algebra:single} gives
\begin{equation}\label{mix:one}
 \Delta_j Q_{il}=\alpha_j Q_{ij}Q_{jl},\qquad
 \alpha_j=\frac{-2\Xi_j}{1+2\Xi_jQ_{jj}},\qquad
              \ct^{-1}\rho\le|\alpha_j|\le\ct/\rho.
\end{equation}
Indeed \(1+2\Xi_jQ_{jj}\) has modulus at most \(1+\ct/\rho\) and
its reciprocal equals \(1-2\Xi_jQ^{[j]}_{jj}\). Since
\(|\Xi_j|\ge1/2\), \eqref{mix:optical} gives the bounds on
\(\alpha_j\) and
\[
 |\mathcal N Y_i|\le\sum_j|\Delta_j Y_i|
    \le \ct \rho^{-1}\sum_j|Q_{ij}|^2\le\ct\rho^{-3},
\]
where the sums range over the specified distant anchors.
On each fiber \(\Id-\E_j\) is an orthogonal projection and the
variance of a two-valued variable \(Y_i\) is
\(\tau(1-\tau)|\Delta_j Y_i|^2\) with the other signs fixed.
Since \(\mathcal N Z_i=0\), averaging over the fibers gives
\[
 \begin{aligned}
 \ct^{-1}\tau(1-\tau)\rho^2
   \E\sum_{|j-i|_1>s}|Q_{ij}|^4
 &\le \tau(1-\tau)\E\sum_{\substack{j\in\mathcal J\\|j-i|_1>s}}
                |\Delta_jY_i|^2\\
 &= \langle Y_i-Z_i,\mathcal N Y_i\rangle_{L^2}
 \le\ct\rho^{-3}d^{-B'} .
 \end{aligned}
\]
Markov's inequality bounds the left-hand probability in
\eqref{mix:fartest} by
\[
 \ct d^{B-B'}\tau^{-1}\rho^{-5}
      \le\ct d^{B-B'+6A+100000}.
\]
Thus it suffices to take \(B'>B+P+6A+100001\) before fixing the
approximation radius.
For a prescribed precision apply it first with \(B=10\) and suitably
increased \(P\). On the remaining fixed ball, the local modulus norm
and entry estimates of Theorem~\ref{thm:mixseed} give
\(\|P_{B_s(i)}|Q|P_{B_s(i)}\|\le d^{.001}\) and
\(\max_{j\in B_s(i)}|Q_{ij}|\le d^{-.348}\), including the diagonal.
The two parts of the fourth moment therefore satisfy
\[
 \sum_j|Q_{ij}|^4\le d^{-2(.348)}d^{2(.001)}+d^{-10}
        \le d^{-.68}.
\]
Outside the ball every entry has modulus at most \(d^{-10/4}\).
Conditioning on \(i\in\mathcal J\) costs \(O(d^{13/10})\), absorbed
by increasing \(P\), which proves \eqref{mix:entry}.
\end{proof}

Hereafter \(|Q|\) denotes the entrywise modulus. To test the
maximum entry it is enough to test
\(\sum_j|Q_{ij}|^{40}\le d^{-12.8}\), which implies
\(\max_j|Q_{ij}|\le d^{-.32}\). On \eqref{mix:entry},
\[
 \sum_j|Q_{ij}|^{40}
   \le\max_j|Q_{ij}|^{36}\sum_j|Q_{ij}|^4
   \le d^{-36(.34)-.68}=d^{-12.92}<d^{-12.8}/2 .
\]
The variation of the associated weight is polynomial by
Lemma~\ref{mix:fixedvariation} and the even-power estimate above.

\begin{lemma}\label{mix:sparse}
There is a translation-covariant set \(L_{\rm sp}\subset\mathcal J\)
whose exclusions among the anchors are covered by weights of
negligible mean and polynomial variation, such that for every sample
and every \(F_0\subset L_{\rm sp}\), \(|F_0|\le 2/\rho\),
\begin{equation}\label{mix:sparseQ}
 \|P_{F_0} Q P_{F_0}\|\le d^{.004},\qquad
                  \|\sqrt{\rho}\,Q P_{F_0}\|\le\ct d^{.002}.
\end{equation}
If \(\|x\|_\infty\le r=d^{-.32}\), then for the same sets,
\begin{equation}\label{mix:sparseR}
 \|P_{F_0} R(x) P_{F_0}\|\le d^{.01},\qquad
                 \|\sqrt{\rho}\,R(x)P_{F_0}\|\le d^{.01}.
\end{equation}
For every sufficiently small \(r>0\), \(\|x\|_\infty\le r\)
and \(L\subset\mathcal J\), without any tests,
\begin{equation}\label{mix:blockdiff}
 \|P_L(R(x)-Q)P_L\|\le\ct r(1+\|P_LQP_L\|).
\end{equation}
\end{lemma}

\begin{proof}
Set \(u=\rho^2d^{-10}\) and
\(H_{ij}=|Q_{ij}|\psi_{2u}(|Q_{ij}|)\). The support of this
nonnegative symmetric matrix satisfies
\[
 \#\{j:H_{ij}\ne0\}\le u^{-2}\sum_j|Q_{ij}|^2\le\ct u^{-2}\rho^{-2},
 \qquad \sum_j H_{ij}\le u^{-1}\sum_j|Q_{ij}|^2\le\ct u^{-1}\rho^{-2}.
\]
Bound both quantities by \(d^{C_1}\) with \(C_1\) fixed in terms
of \(A\). Take a fixed integer \(k>1000(A+20001)\) and test at \(i\)
\begin{equation}\label{mix:power}
                        \|(H^k)_{i,:}\|_2^2\le d^{.004k}.
\end{equation}
Let \(L_{\rm sp}\) be the anchors passing \eqref{mix:power}.
For a given precision \(P\), call a vertex exceptional if it
has an incident edge of length greater than \(s\), where \(s\)
in \eqref{mix:fartest} is chosen with
\(d^{-B}<u^4\) and precision \(P+(k+1)(C_1+2)\).
If \(\mathcal D\) is this exceptional set and \(\mathcal D_k\)
its \(k\)-neighborhood in the support graph of \(H\), then
\[
 \PP(i\in\mathcal D_k)=\frac{\E|\mathcal D_k|}{|\Lambda|}
    \le (1+d^{C_1})^k\frac{\E|\mathcal D|}{|\Lambda|}
    \le (1+d^{C_1})^k d^{-P-(k+1)(C_1+2)}=o(d^{-P}).
\]
Here translation covariance gives both identities between densities
and probabilities. Outside \(\mathcal D_k\) every walk of length
\(k\) starting at \(i\) lies in \(B=B_{ks}(i)\), so
\[
 \|(H^k)_{i,:}\|_2^2
 \le\|P_B|Q|P_B\|^{2k}\le d^{.002k}<d^{.004k}/2
\]
except on the exceptional event in \eqref{mixseed:q} for the
fixed ball \(B\).

We detail the variation because the auxiliary radius \(s\) may be
large. The map \(z\mapsto |z|\psi_{2u}(|z|)\) has a bounded
Lipschitz constant. In a fixed row, at most \(d^\ct\) entries
of \(Q\) have modulus greater than \(u/2\). For them use
\(\sup_{i,l}\sum_j|\Delta_jQ_{il}|\le d^\ct\). For all other
entries use
\(|\Delta_jH_{il}|\le\ct u^{-1}|\Delta_jQ_{il}|^2\).
Indeed a nonzero change at such an entry requires
\(|\Delta_j Q_{il}|>u/2\). Summing the squares over \(j,l\) uses
\eqref{mix:operatorvariation}. For a fixed flip \(j\), the union
\(D_j\) of the old and new supports has degree at most \(2d^{C_1}\).
Assign phases to its incidence matrix to match the entries of
\(\Delta_j Q\). Trace duality gives
\[
 \sum_{i,l}|\Delta_j H_{il}|
 \le\ct\sum_{(i,l)\in D_j}|\Delta_j Q_{il}|
 \le 2\ct d^{C_1}\|\Delta_j Q\|_{\mathfrak S_1}.
\]
Together these give
\[
 \sup_i\sum_{j,l}|\Delta_jH_{il}|+
                \sup_j\sum_{i,l}|\Delta_jH_{il}|\le d^\ct .
\]
The order of the factors in
\[
 \Delta_j(H^k)=\sum_{a=0}^{k-1}H^a(\Delta_jH)(H^{[j]})^{k-1-a}
\]
allows the left factor to be taken outside the sum over flips. For
example,
\[
 \sup_i\sum_{j,l}|\Delta_j(H^k)_{il}|
 \le k d^{(k-1)C_1}\sup_v\sum_{j,l}|\Delta_j H_{vl}|.
\]
For fixed \(j\), summation over both indices uses the column bound
of the left factor and the row bound of the right factor. The
difference of the squared row norms costs at most a further
\(2d^{kC_1}\) by the triangle inequality. The resulting variation
exponent is independent of \(s\) and \(P\).

For \(F_0\) in the assertion, nonnegative domination and symmetry give
\[
 \|P_{F_0}H P_{F_0}\|^k
 \le \|(P_{F_0}H P_{F_0})^k\|_{\HS}
 \le\sqrt{|F_0|}\,d^{.002k}.
\]
Since \(|Q_{ij}|-H_{ij}\le2u\), this yields
\[
 \begin{aligned}
 \|P_{F_0}QP_{F_0}\|
 &\le(2/\rho)^{1/(2k)}d^{.002}+4u/\rho\\
 &\le d^{.002+(A+20001)/(2k)}+4\rho d^{-10}
 <d^{.004}.
 \end{aligned}
\]
The second bound in \eqref{mix:sparseQ} follows from
\eqref{mix:gramidentity}. To compare the remaining kernels write
\begin{equation}\label{mix:middle}
 C(x)=Q+\rho Q Y Q,\qquad
          Y=-(\Id+\rho\delta Q)^{-1}\delta,\qquad \|Y\|\le\ct r.
\end{equation}
For \(P=P_L\), symmetry of \(Q\) and \eqref{mix:gramidentity}
give
\[
 \begin{aligned}
 \|P(C(x)-Q)P\|&\le\ct r\rho\|QP\|^2\le\ct r(1+\|PQP\|),\\
 \|(C(x)-Q)P\|&\le\ct r\rho\|Q\|\|QP\|\le\ct r\|QP\|.
 \end{aligned}
\]
In \eqref{mix:reset} the difference has the decomposition
\[
 R(x)-Q=\delta+F(C(x)-Q)F+(F-\Id)QF+Q(F-\Id).
\]
Since \(F,\delta\) commute with \(P\), the first estimate yields
\eqref{mix:blockdiff} and the second gives
\(\|R(x)P\|\le\ct r+(1+\ct r)\|QP\|\).
With \(P=P_{F_0}\) these bounds are respectively \(O(d^{.004})\)
for the compression of \(R(x)\) and \(O(d^{.002})\) for
\(\sqrt\rho R(x)P\), proving \eqref{mix:sparseR}.
\end{proof}

\begin{lemma}\label{mix:fourth}
Set \(r=d^{-.32}\). For every translation-covariant choice
of \(\|x\|_\infty\le r\) and every fixed \(l\ge1\),
\begin{equation}\label{mix:fourthmoment}
 \left\|\sum_{j\in\mathcal J}|R(x)_{ij}|^4
          \right\|_{L^l(i\in\mathcal J)}\le\ct_l d^{-.66}.
\end{equation}
Moreover at a prescribed anchor the probability that the sum exceeds
\(d^{-.66}\) is negligible.
\end{lemma}

\begin{proof}
At \(i\) satisfying \eqref{mix:entry} the row \(v\) of \(\rho QYQ\)
in \eqref{mix:middle} has
\[
 \|v\|_2\le\ct r/\sqrt\rho,\qquad
 \|vP_{F_0}\|_2\le\ct r d^{.002}
\]
for every set in \eqref{mix:sparseQ}. Choose the
\(\lceil1/\rho\rceil\) largest entries in modulus in \(L_{\rm sp}\),
or all entries there if fewer, as \(F_0\). The largest squared
modulus outside \(F_0\) in that set is at most
\(\rho\|vP_{F_0}\|_2^2\). Thus
\[
 \sum_{j\in L_{\rm sp}}|v_j|^4
 \le\|vP_{F_0}\|_2^4+\rho\|vP_{F_0}\|_2^2\|v\|_2^2
                                    \le\ct r^4 d^{.008}.
\]
Since \(r^4d^{.008}=d^{-1.272}\), \eqref{mix:entry} and
\eqref{mix:reset} bound the retained fourth moment by
\(\ct(d^{-.68}+d^{-1.272}+r^4)\le\ct d^{-.68}\).
For the omitted part write \(D=\mathcal J\setminus L_{\rm sp}\).
Translation covariance and summation over columns give
\[
 \begin{aligned}
 \E\sum_{j\in D}|R(x)_{ij}|^4
 &=|\Lambda|^{-1}\E\sum_{j\in D}\sum_k|R(x)_{kj}|^4\\
 &\le|\Lambda|^{-1}\E\big[|D|\|R(x)\|^4\big]
 \le\ct\rho^{-4}\PP(i\in D).
 \end{aligned}
\]
This is negligible even after conditioning on anchor membership and
applying Markov's inequality at \(d^{-.66}/2\). The full sum is
bounded deterministically by \(\ct\rho^{-4}\). Its \(l\)-th moment
on the exceptional event is therefore negligible for every fixed
\(l\), which proves both assertions.
\end{proof}

\subsection{The mass of positive reports}

\begin{lemma}\label{mix:high}
Put \(J_+=\{j\in\mathcal J:X_j=1\}\). At every prescribed anchor
the probability of
\begin{equation}\label{mix:highmass}
                 \rho\sum_{j\in J_+}|Q_{ij}|^2>d^{-20}
\end{equation}
is negligible. Its covering weight has polynomial variation.
\end{lemma}

\begin{proof}
Let \(L\) consist of anchors satisfying \(\max_j|Q_{ij}|\le d^{-.32}\).
The exclusions are negligible at each anchor by \eqref{mix:entry}.
By translation covariance and the deterministic norm bound,
\[
 \E\sum_{j\in\mathcal J\setminus L}\rho |Q_{ij}|^2
 \le\ct\rho^{-1}\PP(i\in\mathcal J\setminus L).
\]
We may therefore assume \(i\in L\) and consider only \(j\in L\),
\(j\ne i\). The diagonal costs at most \(\rho d^{-.64}\).

Fix an integer \(k\ge1\). For an ordered list of \(k\) distinct
positive anchors in \(L\setminus\{i\}\), let \(F_0\) be their set.
Reverse them all to negative signs and denote the new matrix by \(Q'\).
This changes neither the anchor set nor the passive data.
Write \(\Delta\) for the diagonal report increment on \(F_0\).
The identity \eqref{algebra:mobius} and its reverse give
\begin{equation}\label{mix:flipset}
 \begin{split}
 Q'_{:,F_0}&=Q_{:,F_0}(\Id-\Delta Q_{F_0F_0})^{-1},\\
 Q_{i,F_0}&=Q'_{i,F_0}(\Id+\Delta Q'_{F_0F_0})^{-1}.
 \end{split}
\end{equation}
On the original sample \(\|Q_{F_0F_0}\|\le k d^{-.32}\) and
\(\|\Delta\|\le2\). For \(2kd^{-.32}\le1/2\) we therefore have
\[
 \begin{aligned}
 \|(\Id-\Delta Q_{F_0F_0})^{-1}-\Id\|&\le4kd^{-.32},\\
 |Q'_{ab}-Q_{ab}|
 &=\left|Q_{a,F_0}(\Id-\Delta Q_{F_0F_0})^{-1}\Delta Q_{F_0,b}\right|
 \le4k d^{-.64}
 \end{aligned}
\]
whenever \(a\in\{i\}\cup F_0\), with \(b\) arbitrary. Hence
\(\{i\}\cup F_0\subset L'\), where \(L'\) consists of all anchors
passing the relaxed row test \(\max_b|Q'_{ab}|\le2d^{-.32}\)
in the new configuration.

Let \(D=\Delta Q'_{F_0F_0}\) and write
\(\det(\Id+tD)=\sum_{a=0}^k c_a t^a\). Since
\(\operatorname{adj}(\Id+tD)\) has degree at most \(k-1\),
expanding at \(t=0\) and evaluating the resulting polynomial at
one gives
\[
 (\Id+D)^{-1}
 =\frac{\sum_{a+b\le k-1}c_a(-D)^b}{\det(\Id+D)},\qquad
 |c_a|\le\binom{k}{a}\|D\|^a,\quad
 |\det(\Id+D)|\ge(1-\|D\|)^k .
\]
Here \(\|D\|\le4kd^{-.32}<1/2\) for large \(d\). Thus for \(j\in F_0\)
the second identity of \eqref{mix:flipset} and Cauchy--Schwarz give
\[
 |Q_{ij}|^2\le\ct_k
 \sum_{b=0}^{k-1}\ \sum_{v_1,\ldots,v_b\in F_0}
 \prod_{a=0}^{b}|Q'_{v_a v_{a+1}}|^2,\qquad v_0=i,\quad v_{b+1}=j .
\]
The number of terms is bounded by \(\sum_{b<k}k^b\), independently
of the volume. On multiplying over \(j\in F_0\), every resulting
union of paths connects the \(k+1\) vertices. Retain a spanning
tree and discard the other factors, each at most one on \(L'\).
There are exactly \(k\) tree edges to which the \(k\) factors
of \(\rho\) can be assigned. This gives
\begin{equation}\label{mix:tree}
 \prod_{j\in F_0}\rho |Q_{ij}|^2
       \le\ct_k\sum_{\mathcal T_0}
             \prod_{\{a,b\}\in\mathcal T_0}\rho |Q'_{ab}|^2
\end{equation}
over trees on the \(k+1\) labeled vertices. In particular no
comparison of individual pre- and post-flip entries is needed.

For an ordered list \(\boldsymbol j\) of distinct anchors other
than \(i\), denote by \(D_{\boldsymbol j}\) the event
\(\{i\}\cup F_0\subset L\), \(F_0\subset J_+\).
Condition on \(\mathscr A\) with \(i\in\mathcal J\). For each fixed
list, reversing its signs is a bijection onto a subset of the event
that they are all negative. The ratio of the probabilities of an
original atom and its image is \((\tau/(1-\tau))^k\). Applying
\eqref{mix:tree} and dropping the sign constraints on the image gives
\[
 \begin{aligned}
 &\E\left[\sum_{\boldsymbol j}\ind_{D_{\boldsymbol j}}
           \prod_{j\in F_0}\rho|Q_{ij}|^2\ \middle|\ \mathscr A\right]\\
 &\quad\le \ct_k\left(\frac{\tau}{1-\tau}\right)^k
  \E\left[\sum_{\mathcal T_0}\sum_{\boldsymbol j}
       \ind_{\{\{i\}\cup F_0\subset L'\}}
       \prod_{\{a,b\}\in\mathcal T_0}\rho|Q'_{ab}|^2
       \,\middle|\,\mathscr A\right].
 \end{aligned}
\]
On the right \(Q',L'\) are functions of a single integration
variable with the original product law. In particular the relaxed
test does not depend on the list. For a leaf with parent \(a\in L'\)
the sum over all possible labels of that leaf is at most
\[
 \sum_{v\in L'}\rho|Q'_{av}|^2
       \le 1+\ct(2d^{-.32}+b^{-1})\le2,
\]
by \eqref{mix:optical}. Summing successively from the leaves to the
root and bounding the number of labeled trees by
\(2^{\binom{k+1}{2}}\) gives a conditional expectation
\(\le\ct_k\tau^k\) on the left.

If \(i\in L\) and the retained mass off the diagonal exceeds
\(d^{-20}/4\), the ordered sum is at least
\((d^{-20}/4-k\rho d^{-.64})^k\ge(d^{-20}/8)^k\).
The probability of this event is bounded by
\(\ct_k(d^{20}\tau)^k\le\ct_k d^{-k(A-20)}\).
For each prescribed accuracy choose \(k\) first and then \(d\).
Together with the diagonal and omitted mass estimates this proves
negligible failure, even at half threshold.
Finally the mass is the diagonal of
\(\rho Q P_{J_+}Q^*\). The local projector and the two other
factors satisfy \eqref{mix:operatorvariation}, giving the stated
variation bound for the linear cutoff.
\end{proof}

\begin{corollary}\label{mix:phase}
Let \(L_{\rm ph}\) be the anchors where \eqref{mix:highmass} does
not occur, with \(|Q_{ii}|\le 2d^{-.33}\) and, at negative reports,
\[
 \max_{h=1,2}|(G_0^{[h]})_{ii}-g_*/r_i|\le d^{-.1},
                     \qquad G_0^{[1]}=G_0 .
\]
The failures have negligible covering weights of polynomial variation.
For every subset \(L'\subset L_{\rm ph}\), setting
\(\mathcal P_0=\rho(\off Q)^{\circ2}\), we have
\begin{equation}\label{mix:phasebound}
         \Re (\mathcal P_0)_{L'L'}\preceq(1-1/220)\Id .
\end{equation}
\end{corollary}

\begin{proof}
The weight assertion follows from Theorem~\ref{thm:mixseed},
Lemmas~\ref{mix:fixedvariation} and \ref{mix:high}, and the same
tests at half threshold. Write \(N=L'\setminus J_+\) and
\(D=L'\cap J_+\). On \(N\) we have \(1/g_*=c+o(1)\), and
\[
 \frac{|(G_0^{[2]})_{ii}-(G_0)_{ii}|}{\Im(G_0)_{ii}}
 \le\frac{2d^{-.1}}{\Im(g_*)/r_i-d^{-.1}}=o(1).
\]
Taking \(\zeta=\ii\), \(L=-\Im G_0^{-1}\) in
Theorem~\ref{phase:low} gives the gap \(1/200\) on \(N\), since
\(\off Q=-W\). For \(K=(\mathcal P_0)_{L'L'}\),
\[
 \|KP_D\|^2\le
 \Big(\max_{i\in L'}\rho\sum_{j\in D}|Q_{ij}|^2\Big)
 \Big(\max_{j\in D}\rho\sum_{i\in L'}|Q_{ij}|^2\Big)
 \le 2d^{-20}
\]
by the positive-mass test and \eqref{mix:optical}, with the
empty block understood as zero. Since
\(K-P_NKP_N=KP_D+P_DKP_N\) and \(K\) is symmetric, the cost is at
most \(2\sqrt2d^{-10}<1/200-1/220\), proving
\eqref{mix:phasebound}.
\end{proof}

\subsection{Fixed-radius tests and the two larger variances}

\begin{lemma}\label{mix:localtests}
Fix a radius \(s\). At each root one may use a polynomially
bounded scalar test of the restrictions of \(Q,G_0,G_0^{[2]}\)
to \(B_s(i)\), with polynomial Lipschitz constant for the operator
norm at every fixed value of a mask determined by the product
bits in \(B_{s+4}(i)\). This enlargement allows the full candidate
component test up to size three at the boundary of \(B_s(i)\).
The resulting vector has polynomial variation \eqref{mix:both}.
The same holds for the entrywise modulus norm of the restrictions.
In particular the mask may contain all anchor signs in the ball.
\end{lemma}

\begin{proof}
Changing the mask costs a polynomial for each change, with both
multiplicities at most twice the volume of \(B_{s+4}(i)\).
For fixed masks, use the sum of entrywise changes on the ball to bound
the operator norm change. For fixed offsets \(a,b\) and a matrix \(Z\)
being tested, the two relevant bounds are
\[
 \begin{aligned}
 \sup_i\sum_j|(\Delta_jZ)_{i+a,i+b}|&\le d^\ct,\\
 \sum_i|(\Delta_jZ)_{i+a,i+b}|
      &=\Tr(D_{a,b}^*\Delta_j Z)\le\|\Delta_j Z\|_{\mathfrak S_1}.
 \end{aligned}
\]
In the second line \(D_{a,b}\) is the corresponding permutation
matrix with phases matching the selected entries. These bounds
follow from \eqref{mix:operatorvariation}. Summing over at most
\((1+2d)^{2s}\) pairs is polynomial for fixed \(s\), and the
entrywise modulus is 1-Lipschitz on each entry.
\end{proof}

\begin{lemma}\label{mix:hot}
Let \(\mathfrak U_{\rm env}\subseteq\mathcal J\) be jointly
translation invariant in law with the input, with negligible
membership probability and membership determined by the candidate
and reserve bits in a fixed radius at each point. At either of
the two variances
\[
               \rho=T d^{-.1},\qquad \rho=2T d^{-.1},
\]
there are tests on the constant-variance input, with negligible
covering weights of polynomial variation, such that each retained
anchor \(i\) satisfies
\begin{equation}\label{mix:hotdiag}
                     |Q'_{ii}|\le d^{-.33}
\end{equation}
simultaneously for all changes of variances on any subset of
\(\mathfrak U_{\rm env}\) to any values in \eqref{mix:levels},
keeping signs and reference cavities fixed. The variation exponents
depend only on \(A\) and the fixed membership radius. In particular
no test of the actual choice of subset is required.
\end{lemma}

\begin{proof}
Require \(|Q_{ii}|\le d^{-.33}/2\) and
\[
           \rho\sum_{l\in\mathfrak U_{\rm env}}|Q_{il}|^2\le d^{-100A}.
\]
Both tests have negligible failure even at half threshold by
\eqref{mixseed:q} and \eqref{mixseed:localmass}. Their weights
have polynomial variation by Lemma~\ref{mix:fixedvariation} and
the diagonal of \(Q P_{\mathfrak U_{\rm env}}Q^*\).
Let \(\Delta\) denote the diagonal change of the reports and
\(P=P_{\mathfrak U_{\rm env}}\). With \(\rho'_j\) the new
variances we have
\[
 \|\Delta\|=\max_j\frac{|\rho'_j-\rho|}
   {\sqrt{1-\rho'_j}+\sqrt{1-\rho}}\le\ct T,\qquad
 \|Q'\|\le\ct(\min_j\rho'_j)^{-1}\le\ct d^{20000}/T
\]
by \eqref{algebra:optical}. The two forms of
\eqref{algebra:mobius} yield
\[
 Q'-Q=Q\Delta Q'=Q(\Delta+\Delta Q'\Delta)Q,\qquad
 \Delta+\Delta Q'\Delta=P(\Delta+\Delta Q'\Delta)P .
\]
Hence for every such choice, using symmetry,
\[
 \begin{aligned}
 |Q'_{ii}-Q_{ii}|
 &\le(\|\Delta\|+\|\Delta\|^2\|Q'\|)\sum_{l\in\mathfrak U_{\rm env}}
        |Q_{il}|^2\\
 &\le\ct d^{20000}(T/\rho)d^{-100A}
 \le\ct d^{20000.1-100A}=o(d^{-.33}).
 \end{aligned}
\]
All quantities on the right are controlled by the original tests.
\end{proof}

\subsection{The iteration at the smaller variance}

For the remainder of this section take
\[
 \rho=\rho_*=T d^{-10000},\qquad r=d^{-.32},\qquad
 \delta_0=d^{-.33},\qquad n_*=\lceil(\log d)^2\rceil.
\]
Let \(\chi_i\) be one for \(|Q_{ii}|\le\delta_0\), decrease
linearly to zero on \([\delta_0,2\delta_0]\) in the modulus,
and vanish above this interval. Set \(\chi_i=0\) off
\(\mathcal J\), \(I_+=\{i:\chi_i>0\}\).
Let \(\Pi_r\) be Euclidean projection onto the disk of radius \(r\).
Use
\begin{equation}\label{mix:iterate}
 \begin{gathered}
 \Psi_i(x)=x_i-\tfrac12 R(x)_{ii},\qquad
 x^0=0,\qquad x_i^{n+1}=\chi_i\Pi_r\Psi_i(x^n),\\
 \Theta=\kappa(x^{n_*}),\qquad R_*=R(x^{n_*}).
 \end{gathered}
\end{equation}
No phase test enters the map. This is useful when comparing
two sign fields. In particular the estimates below on the
changes at excluded anchors need only the original scalar cutoff.

\begin{lemma}\label{mix:iterate-est}
For every prescribed anchor and every fixed \(M>1\), the
probability of the union of the events
\begin{equation}\label{mix:residualtest}
 \chi_i<1,\qquad |x_i^{n_*}|>r/3,\qquad
                 |x_i^{n_*+1}-x_i^{n_*}|>d^{-M}
\end{equation}
is negligible. In particular
\(|(R_*)_{ii}|\le 2d^{-M}\) outside that union.
On \(I_+\times I_+\), for arbitrary \(\|x\|_\infty\le r\),
\begin{equation}\label{mix:rows}
 \begin{aligned}
 &\sqrt\rho\,\|(C(x)-Q)_{i,:}\|_2+
       \sqrt\rho\,\|(R(x)-Q)_{i,:}\|_2\le\ct r,\\
 &|C(x)_{ij}-Q_{ij}|\le\ct r,\qquad
       |R(x)_{ij}|\le (1+\ct r)|Q_{ij}|+\ct r.
 \end{aligned}
\end{equation}
The row norms include every anchor.
\end{lemma}

\begin{proof}
For \(i\in I_+\), \eqref{mix:optical} gives
\(\sqrt\rho\|Q_{i,:}\|_2\le 1+\ct\delta_0\).
By \eqref{mix:middle} we obtain
\[
 \begin{aligned}
 \sqrt\rho\|(C(x)-Q)_{i,:}\|_2
 &\le \rho^{3/2}\|Q_{i,:}\|_2\|Y\|\|Q\|\le\ct r,\\
 |C(x)_{ij}-Q_{ij}|
 &\le \rho\|Q_{i,:}\|_2\|Y\|\|Q_{:,j}\|_2\le\ct r
             \qquad(j\in I_+).
 \end{aligned}
\]
Equation \eqref{mix:reset} and \(F=\Id+O(r)\) give
\eqref{mix:rows}. In particular \(|C(x)_{ii}|\le\ct r\) on \(I_+\).
Differentiating the inverse gives
\(\partial_j C=-\rho\delta'_j C_{:,j}C_{j,:}\), whence
\[
 \partial_j\Psi_i=
 \ind_{\{i=j\}}\left(1-\tfrac12\delta'_i-F_iF_i'C(x)_{ii}\right)
                   +\tfrac12 F_i^2\,\rho\, C(x)_{ij}^2\delta_j'.
\]
For \(i\in I_+\), Cauchy--Schwarz gives
\[
 \rho\sum_j|C(x)_{ij}^2-Q_{ij}^2|
 \le\rho\|(C(x)-Q)_{i,:}\|_2
       (\|C(x)_{i,:}\|_2+\|Q_{i,:}\|_2)\le\ct r .
\]
The column estimate follows by symmetry. Since
\(F_i^2\delta'_j=1+O(r)\), \(\rho|Q_{ii}|^2\le4\rho\delta_0^2\),
and \(F_iF_i'C(x)_{ii}=O(r)\), these bounds yield
\begin{equation}\label{mix:derivative}
 \big\|P_{I_+}\big[D\Psi(x)-\tfrac12(\Id+\mathcal P_0)\big]
                                    P_{I_+}\big\|_{\rm s}\le\ct r .
\end{equation}
The absolute row and column sums of \(\mathcal P_0\) on that set
are at most \(1+\ct\delta_0\) by \eqref{mix:optical}.
Interpolation between the \(\ell^1\) and \(\ell^\infty\) bounds,
integration along a segment and the nonexpansiveness of \(\Pi_r\)
give a Lipschitz constant \(1+\ct r\) on each \(\ell^l\),
\(1\le l\le\infty\), for inputs supported in \(I_+\) in the disk.
At zero the map has \(\ell^l\) norm at most
\(\delta_0|\mathcal J|^{1/l}\). Since
\(\sum_{j<n}(1+\ct r)^j\le n e^{\ct n r}\le2n\)
for \(n\le n_*+1\), we obtain
\begin{equation}\label{mix:iterate-uniform}
 \|x^n\|_l\le 2n\delta_0|\mathcal J|^{1/l}
                         \quad(n\le n_*+1).
\end{equation}
In particular \(\|x^{n_*}\|_\infty\le2n_*\delta_0=o(r)\)
deterministically for large \(d\).

For \(L=I_+\cap L_{\rm ph}\) let \(K=(\mathcal P_0)_{LL}\).
Using \eqref{mix:phasebound} and the preceding Schur bound,
\[
 \begin{aligned}
 \big\|(\Id+K)/2\big\|^2
 &=\tfrac14\|\Id+2\Re K+K^*K\|\\
 &\le\tfrac14\big(1+2(1-1/220)+(1+\ct\delta_0)^2\big)\\
 &=1-1/440+O(\delta_0)\le1-1/700 .
 \end{aligned}
\]
It follows from \eqref{mix:derivative} that
\(\|P_LD\Psi(x)P_L\|\le\theta<1\) for a fixed \(\theta\).
For \(v^n=x^{n+1}-x^n\) and \(D=I_+\setminus L\), integration
along the segment and the coordinatewise Lipschitz bound give
\[
 \|P_Lv^{n+1}\|_2\le\theta\|P_Lv^n\|_2
                           +(1+\ct r)\|P_Dv^n\|_2,\qquad
 \|P_Dv^n\|_2\le 2r\sqrt{|D|}.
\]
Consequently
\[
 \|v^{n+1}\|_2\le\theta\|v^n\|_2+
                    \ct r\sqrt{|I_+\setminus L|}.
\]
Every increment is zero off the anchors and translation covariant.
Writing \(\pi=\PP(i\in\mathcal J)\), we have
\[
 \E\|v^n\|_2^2=|\Lambda|\pi\,\E[|v_i^n|^2\mid i\in\mathcal J],
 \quad
 \E|D|=|\Lambda|\pi\,\PP(i\in D\mid i\in\mathcal J).
\]
Taking the \(L^2\) norm, dividing by \(\sqrt{|\Lambda|\pi}\), and
using \(\sum_{j\ge0}\theta^j=(1-\theta)^{-1}\) yields
\[
 \|v_i^{n_*}\|_{L^2(i\in\mathcal J)}
 \le\theta^{n_*}\delta_0+
       \ct r\sqrt{\PP(i\in I_+\setminus L\mid i\in\mathcal J)} .
\]
The second term is negligible by Corollary~\ref{mix:phase}.
The first is bounded by
\(\delta_0\exp(-|\log\theta|(\log d)^2)\), also negligible. Thus
\(\PP(|v_i^{n_*}|>d^{-M}\mid i\in\mathcal J)
\le d^{2M}\E[|v_i^{n_*}|^2\mid i\in\mathcal J]\) is negligible
for fixed \(M\). The event \(\chi_i<1\) is controlled by
\eqref{mixseed:q}. This proves the assertion on
\eqref{mix:residualtest}. When \(\chi_i=1\), the bound
\(\|x^{n_*+1}\|_\infty<r\) shows that the projection is inactive
and \(v_i^{n_*}=-(R_*)_{ii}/2\).
\end{proof}

\subsection{Variation of the iterates}

Put \(C^n=C(x^n)\), \(R^n=R(x^n)\). In the next statement the
matrix \(H^n\) uses only reversals of anchor signs. The estimate
on \(\mathfrak b\) includes the candidate bits and passive signs
as well.

\begin{lemma}\label{mix:variation}
Uniformly for \(n\le n_*+1\),
\[
        \mathfrak b(x^n)+\mathfrak b(\kappa(x^n))\le d^\ct ,
\]
and \(C^n,R^n\) satisfy \eqref{mix:operatorvariation}.
For \(i,j\in\mathcal J\) put \(H^n_{ij}=|\Delta_j x_i^n|\).
For \(n\le n_*\) one has
\begin{equation}\label{mix:rec}
 \begin{aligned}
 H^{n+1}_{ij}
 &\le U^n_{ij}
 +(\tfrac12+\ct r)\ind_{\{i\in I_+\}}
     \sum_{k\in\mathcal J}
       \big(\ind_{\{i=k\}}+\rho |C^n_{ik}|^2\big) H^n_{kj},\\
 U^n_{ij}
 &=\ct d\big(1+\rho^{-3}\ind_{\{j\notin I_+\}}\big)
           \big(\ind_{\{i=j\}}+|Q_{ij}|^2+|R^n_{ij}|^2\big).
 \end{aligned}
\end{equation}
If \(k\notin I_+\), then \(H^n_{kj}\le r|\Delta_j\chi_k|\).
\end{lemma}

\begin{proof}
We first give an estimate at fixed signs, for any two arguments
\(x,y\) of maximum norm at most \(C_4r\), with \(C_4\) a fixed
constant. Let \(w=y-x\), \(E=\delta(y)-\delta(x)\). We have
\[
 C(y)-C(x)=-\rho C(x)E(\Id+\rho C(x)E)^{-1}C(x).
\]
The middle factor equals
\(E^{1/2}(\Id+\rho E^{1/2}C(x)E^{1/2})^{-1}E^{1/2}\), including
at zero diagonal entries of \(E\) by continuity. Since
\(\rho\|C(x)\|\le\ct\) and
\(E_k=w_k/(U_k(y)U_k(x))\), the inverse has norm at most
\(1+\ct r\). Thus symmetry implies
\[
 |(C(y)-C(x))_{ii}|
 \le(1+\ct r)\rho\sum_k|C(x)_{ik}|^2|E_k|
 \le(1+\ct r)\rho\sum_k|C(x)_{ik}|^2|w_k|.
\]
The remaining terms can be separated without replacing the central
row \(C(x)_{i,:}\) by one depending on \(y\). In fact
\[
 \begin{aligned}
 \Psi_i(y)-\Psi_i(x)
 &=w_i-\tfrac12 E_i
  -\tfrac12(F_i(y)^2-F_i(x)^2)C(x)_{ii}\\
 &\hspace{12mm}-\tfrac12 F_i(y)^2(C(y)-C(x))_{ii}.
 \end{aligned}
\]
Here \(w_i-E_i/2=(1/2+O(r))w_i\) and
\(|F_i(y)^2-F_i(x)^2|\le\ct|w_i|\). Therefore for \(i\in I_+\),
\begin{equation}\label{mix:finite}
 |\Psi_i(y)-\Psi_i(x)|
 \le(\tfrac12+\ct r)\left(|w_i|+
            \rho\sum_k |C(x)_{ik}|^2|w_k|\right),
\end{equation}
since \(|C(x)_{ii}|\le\ct r\) by the proof of \eqref{mix:rows}.

For an arbitrary bit flip write primes for the new field.
Keep \(x=x^n\) fixed first, using its zero extension if the
anchor set changes. Put \(y=(x^n)'\). A change of cutoff costs
at most \(r|\Delta_j\chi_i|\), which suffices by itself if either
cutoff vanishes. Otherwise charge
\(\tfrac12|R'(x)_{ii}-R(x)_{ii}|\) for changing the field at
fixed \(x\), and apply \eqref{mix:finite} in the new field.
Here and below a prime on the name of a matrix indicates the
changed field. The costs so far other than \eqref{mix:finite}
have polynomial absolute row and column sums by
Lemma~\ref{mix:fixedvariation}, uniformly in the argument fixed
at the old configuration. In particular, the same \(x^n\)
from that configuration is used for every \(j\) in the flip sum.
In \eqref{mix:finite} use
\[
 |C'(x)_{ik}|^2\le (1+r)|C(x)_{ik}|^2+
              (1+r^{-1})|C'(x)_{ik}-C(x)_{ik}|^2.
\]
For fixed \(i\), summing the last term against \(\rho|w_k|\)
over \(k,j\) costs at most
\[
 2(1+r)\rho\sum_j\|(\Delta_j C(x))^*\delta_i^{\rm vec}\|_2^2
 \le d^\ct,
\]
where \(\delta_i^{\rm vec}\) is the \(i\)-th coordinate vector.
For fixed \(j\) the sum over \(i,k\) is bounded by
\(2(1+r)\rho\|\Delta_j C(x)\|_{\HS}^2\le d^\ct\).
The uniformity in the fixed argument \(x\) is essential here.
For \(k\notin I_+\) one has \(|w_k|\le r|\Delta_j\chi_k|\),
since the old iterate vanishes. Thus in the first term the
contribution from these \(k\)'s has both absolute sums bounded by
\(\ct r\rho\|C(x)\|^2\mathfrak b(\chi)\le d^\ct\).
On the remaining square \(I_+\times I_+\) the coefficient matrix
has Schur bound
\[
  (\tfrac12+\ct r)\left(1+\rho\sup_{i\in I_+}\|C(x)_{i,:}\|_2^2\right)
 \le(\tfrac12+\ct r)(2+\ct r)\le1+\ct r
\]
by \eqref{mix:rows} and \eqref{mix:optical}. We conclude that
\[
 \mathfrak b(x^{n+1})\le (1+\ct r)\mathfrak b(x^n)+d^\ct,\qquad
 \mathfrak b(x^n)\le n e^{\ct nr}d^\ct\le d^{\ct}
\]
uniformly for \(n\le n_*+1\), because \(n_*r=o(1)\).
The scalar formula \eqref{mix:reset} and
Lemma~\ref{mix:fixedvariation} give the remaining claims for
general flips.

We now refine the estimate for reversal of an anchor sign \(j\).
We can assume \(i\ne j\), since \(2r\) suffices when \(i=j\).
The cutoff cost is bounded by
\[
 r|\Delta_j\chi_i|
 \le\ct d(1+\rho^{-1}\ind_{\{j\notin I_+\}})|Q_{ij}|^2
\]
by \eqref{mix:one} and \(r/\delta_0\le d\). Again it remains
to consider the case of two positive cutoffs at \(i\).
This time change the report keeping the \emph{cavity} fixed.
In \eqref{mix:reset} the numerator of the cavity change is the
same for the two signs. If \(a_j=A_j^0/p_j^0\) and \(a'_j\)
denotes its value in the new field, the coordinate with unchanged
cavity is given by
\[
 \widetilde x_k=x_k\quad(k\ne j),\qquad
 \widetilde x_j=\frac{x_j}{1+(a_j-a'_j)x_j},\qquad
 \|\widetilde x\|_\infty\le2r .
\]
The last bound follows from \eqref{algebra:compact}. By
\eqref{algebra:single},
\[
 \widetilde R=R'(\widetilde x)
       =R^n+\alpha R^n_{:,j}R^n_{j,:},\qquad
 \alpha=\frac{-2\Xi_j}{1+2\Xi_jR^n_{jj}},\qquad
 |\alpha|\le\ct(1+\rho^{-1}\ind_{\{j\notin I_+\}}).
\]
Use \eqref{mix:rows} at a passing \(j\), and otherwise express
the reciprocal denominator by the new diagonal and use
\(\|\widetilde R\|\le\ct/\rho\).
The change of \(\Psi_i\) costs at most
\(\tfrac12|\alpha||R^n_{ij}|^2\).
For \(\widetilde C=C'(\widetilde x)\), the endpoint factors in
\eqref{mix:reset} are unchanged off \(j\), so
\[
 \begin{aligned}
  |\widetilde C_{ik}-C^n_{ik}|
      &\le\ct|\alpha|\,|R^n_{ij} R^n_{jk}| &&(k\ne j),\\
  |\widetilde C_{ij}|&\le\ct|\alpha|\,|R^n_{ij}|.
 \end{aligned}
\]
For the last bound use
\(\widetilde R_{ij}=R^n_{ij}/(1+2\Xi_jR^n_{jj})\).
Apply \eqref{mix:finite} to \(\widetilde x,y\) in the new field,
and split squares for \(k\ne j\) with the same factors \(1+r\)
and \(1+r^{-1}\) as before. The resulting error, including the
\(k=j\) term, is at most
\[
 \ct\rho|\alpha|^2 |R^n_{ij}|^2
                \left(r+\sum_k|R^n_{jk}|^2\right).
\]
For \(j\in I_+\) we have \(|\alpha|\le\ct\) and
\(\rho\|R^n_{j,:}\|_2^2\le1+\ct r\). Otherwise the coefficient
in this error is bounded by
\[
 \ct\rho|\alpha|^2(r+\|R^n_{j,:}\|_2^2)
 \le\ct\rho\cdot\rho^{-2}(r+\rho^{-2})\le\ct\rho^{-3}.
\]
These errors, the direct change of \(\Psi_i\), and the cutoff cost
are all included in \(U^n_{ij}\) in \eqref{mix:rec}.
\end{proof}

\subsection{The passing set and its covering weights}

\begin{theorem}\label{mix:initial}
Take the smaller variance \(\rho=\rho_*\) in \eqref{mix:iterate},
and use the two larger variances with an envelope as in
Lemma~\ref{mix:hot}. On all configurations,
\[
       \|\Theta-\kappa^{\rm s}\|_\infty\le\ct n_*\delta_0=o(r),\qquad
       R_*=R_*^{\trp},\qquad \rho\|R_*\|\le\ct .
\]
There are weights \(0\le a_i\le1\), \(b_i=a_i^2\) such that,
with \(L_{\rm good}=\{i\in\mathcal J:b_i<1\}\), the following
estimates hold for each \(i\in L_{\rm good}\), for every
\(L\subset L_{\rm good}\), and every \(F_0\subset L_{\rm good}\)
of size at most \(2/\rho\),
\begin{equation}\label{mix:final}
 \begin{gathered}
 |(R_*)_{ii}|\le d^{-1000A},\qquad
       \sum_{j\in\mathcal J}|(R_*)_{ij}|^4\le d^{-.63},
       \qquad \max_{j\in L_{\rm good}}|(R_*)_{ij}|\le d^{-.31},\\
 \Re\big[\rho(\off R_*)^{\circ 2}\big]_{LL}
                                 \preceq (1-1/300)\Id_L,\\
 \|P_{F_0}R_*P_{F_0}\|\le d^{.01},\qquad
                    \|\sqrt\rho\,R_*P_{F_0}\|\le d^{.01}.
 \end{gathered}
\end{equation}
In addition \eqref{mix:hotdiag} holds at \(i\) for both larger
variances and all the changes allowed there.

For some fixed \(C_0\), every fixed \(P>0\) and all sufficiently
large \(d\),
\[
 \sup_i\E a_i\le d^{-P},\qquad
 \mathfrak b(a)+\mathfrak b(b)\le d^{C_0}.
\]
For every deterministic \(F_0\subset\Lambda\) and
\(0\le z\le d^{-C_0}\),
\begin{equation}\label{mix:mgf}
 \E\exp\left(z\sum_{i\in F_0}b_i\right)
                       \le\exp(2z|F_0|d^{-P}).
\end{equation}
The same conclusions hold if we include any fixed number of
additional tests of the product indicators above, each with
a covering weight in \([0,1]\)
equal to one on failure, with negligible mean and polynomial
variation \eqref{mix:both}. The exponent \(C_0\) may depend on
the variation exponents of these weights, \(A\) and the fixed
envelope radius, and is independent of \(P\).
The weights use no reserve bit off \(S\) provided the envelope
and additional tests use no such bits. With no additional tests
they vanish off \(\mathcal J\).
\end{theorem}

\begin{proof}
The unconditional bounds follow from \eqref{mix:reset},
\eqref{mix:coordinates}, \eqref{mix:optical} and
\eqref{mix:iterate-uniform}. At each anchor
use the tests of \(L_{\rm ph}\), \(L_{\rm sp}\) and
Lemma~\ref{mix:hot}, together with
\[
 \begin{array}{rlrl}
 |Q_{ii}|&\le\delta_0,&
 \sum_j|Q_{ij}|^{40}&\le d^{-12.8},\\
 |x_i^{n_*+1}-x_i^{n_*}|&\le d^{-1000A}/2,&
 \sum_j|(R_*)_{ij}|^4&\le d^{-.63}.
 \end{array}
\]
The first test ensures \(\chi_i=1\). Since
\(\|x^{n_*+1}\|_\infty\le 2(n_*+1)\delta_0<r\)
by \eqref{mix:iterate-uniform}, the last projection has no
effect at such a site. The diagonal in \eqref{mix:final}
follows. For two passing sites \eqref{mix:rows} bounds the
entry by \((1+\ct r)d^{-.32}+\ct r\le d^{-.31}\). Apply
\eqref{mix:sparseR} for the sparse bounds. On a passing set \(L\)
the change in the complex squares satisfies
\[
 \begin{aligned}
 &\big\|P_L\big[\rho(\off R_*)^{\circ2}-\mathcal P_0\big]P_L
                                                    \big\|_{\rm s}\\
 &\quad\le \rho\sup_{i\in L}\|(R_*-Q)_{i,:}\|_2
                      (\|(R_*)_{i,:}\|_2+\|Q_{i,:}\|_2)\\
 &\quad\le\ct r<1/220-1/300
 \end{aligned}
\]
by symmetry and \eqref{mix:rows}. This and \eqref{mix:phasebound}
give the phase estimate.

The extra tests displayed in this proof have negligible failure
even at half threshold by Lemmas~\ref{mix:tail}, \ref{mix:fourth}
and \ref{mix:iterate-est}. Their weights \(\psi_h\) have
polynomial variation by Lemmas~\ref{mix:fixedvariation} and
\ref{mix:variation} and the estimates on even powers following
\eqref{mix:operatorvariation}. Include all weights, adding the
optional ones, and set \(a_i\) to their sum capped at one.
All required estimates then hold at \(b_i=a_i^2<1\). We have
\(\mathfrak b(a)\le d^{C'}\) for some fixed \(C'\), and
\(\mathfrak b(b)\le 2\mathfrak b(a)\). All operations on the
reference matrices use only candidate colors.

It remains to control the exponential moment. For \(f>0\)
write \(\Ent(f)=\E(f\log f)-\E f\log\E f\) and use the same
convention for the expectation in a single bit. Let a real
function \(Y\) have values \(v\ge w\) at that bit, the first
with probability \(\pi_0\) when the other bits are fixed.
For \(z\ge0\), concavity gives
\(\Ent_j(e^{zY})\le\Cov_j(e^{zY},zY)\), whence
\[
 \Ent_j(e^{zY})\le
 \pi_0(1-\pi_0)z(v-w)(e^{zv}-e^{zw})
 \le z^2\E_j[e^{zY}(Y-Y^{[j]})_+^2].
\]
Here \(Y^{[j]}\) is evaluated at the opposite bit and the last
inequality uses \(1-e^{-z(v-w)}\le z(v-w)\). To tensorize, let
\(D\) denote all bits other than \(j\). Independence yields
\[
 \Ent(f)=\E_D\Ent_j(f)+\Ent_D(\E_j f)
 \le \E_D\Ent_j(f)+\E_j\Ent_D(f).
\]
Indeed the second derivative of \(\Ent_D\) at \(f>0\) in direction
\(u\) is \(\E_D(u^2/f)-(\E_Du)^2/\E_D f\ge0\). Inducting on
the number of bits proves \(\Ent(f)\le\sum_j\E\Ent_j(f)\).
With \(Y=\sum_{i\in F_0}a_i^2\), the Schur bound for the matrix
\((|\Delta_j a_i|)_{ij}\) at the original configuration gives
\[
 \sum_j (Y-Y^{[j]})_+^2\le
 4\sum_j\left(\sum_{i\in F_0}a_i|\Delta_j a_i|\right)^2
                                     \le4d^{2C'}Y.
\]
For \(\phi(z)=\log\E e^{zY}\) we obtain
\[
 \begin{aligned}
 z\phi'(z)-\phi(z)
 &=\frac{\Ent(e^{zY})}{\E e^{zY}}
 \le4z^2d^{2C'}\frac{\E[Ye^{zY}]}{\E e^{zY}}
 =4z^2d^{2C'}\phi'(z),\\
 \frac{\phi(z)}{z}-\E Y
 &=\int_0^z\frac{u\phi'(u)-\phi(u)}{u^2}\,\dd u
 \le 4d^{2C'}\phi(z).
 \end{aligned}
\]
Since \(4zd^{2C'}\le1/2\) for \(0<z\le d^{-2C'-3}\), it follows
that \(\phi(z)\le2z\E Y\le2z|F_0|d^{-P}\). This proves
\eqref{mix:mgf} with \(C_0=2C'+3\), including \(z=0\).
\end{proof}

\subsection{Local dependence on the unrevealed signs}

\begin{lemma}\label{mix:ct}
Keep the candidate and passive data fixed. Change arbitrarily
many anchor signs outside \(Q_{T^{-16}}(i)\), with all other
data the same. At the smaller variance let primes denote the
outputs after recomputing the iteration. Then, for every sample,
\[
 |\Theta'_i-\Theta_i|+
       \max_{j\in Q_{T^{-2}}(i)}|(R'_*)_{ij}-(R_*)_{ij}|
                                                    \le e^{-d^3}.
\]
Thus one may replace all unrevealed signs outside the larger
cube by \(+1\) to obtain local approximations to these entries
with the stated error.
\end{lemma}

\begin{proof}
Use the physical inverse \(G(x)\) before the trimer shear,
with the known high-site scaling as in
Lemma~\ref{mix:fixedvariation}. Its retained strong edges and
the blocks of \(D_{\rm b}\) do not depend on the anchor signs.
For a site \(u\) let \(\varphi_u(v)\) be the maximum-coordinate
distance from \(u\) to the block of \(v\). Conjugating
\(G(x)^{-1}\) by \(e^{\pm T^{12}\varphi_u}\) leaves \(D_{\rm b}\)
unchanged. For each off-diagonal entry of \(U_{\rm b}\) the
two values of \(\varphi_u\) differ by at most \(2L_c+1\).
With \(D_\pm=\exp(\pm T^{12}\varphi_u)\) the Schur bound for
the change of the coefficient matrix is
\[
 \|D_\pm G(x)^{-1}D_\pm^{-1}-G(x)^{-1}\|
 \le d^{10}(e^{T^{12}(2L_c+1)}-1)\le d^{14}T^{12}.
\]
Multiplying by \(\|G(x)\|\le d^{10}T^{-11}\) gives at most
\(d^{24}T<1/2\). Both conjugated inverses therefore have norm
at most \(2d^{10}T^{-11}\). With \(h=\lceil T^{-15}\rceil\),
the weight satisfies \(\varphi_u(v)\ge h-L_c\) outside \(Q_h(u)\),
so
\[
 \|G(x)_{u,:}P_{\Lambda\setminus Q_h(u)}\|_2
 \le 2d^{10}T^{-11}\exp(-T^{12}(h-L_c))\le e^{-T^{-3}/2}.
\]
This holds uniformly in the disk of the iteration.

Suppose two sign fields agree on \(Q_s(i)\), \(s\ge h\), and the
two arguments of the inverse differ there by at most \(\epsilon\)
in maximum norm. The change of the matrix being inverted is
diagonal, bounded by \(d^\ct\epsilon\) in the cube and by \(d^\ct\)
elsewhere, by \eqref{mix:reset} and \eqref{mixseed:size}.
Let \(D=(G')^{-1}-G^{-1}\) and \(P=P_{Q_s(i)}\). For
\(u,v\in Q_{s-h}(i)\) we have \(Q_h(u)\subseteq Q_s(i)\) and
\[
 \begin{aligned}
 |G'_{uv}-G_{uv}|
 &\le |(GPDG')_{uv}|+|(G(\Id-P)DG')_{uv}|\\
 &\le\|G\|\|PD\|\|G'\|
     +\|G_{u,:}(\Id-P)\|_2\|D\|\|G'\|\\
 &\le d^\ct(\epsilon+e^{-T^{-3}/2}).
 \end{aligned}
\]
The same bound with a larger fixed exponent holds for the
normalized matrices \(R\), since the endpoint factors are local
and have polynomial bounds and derivatives.

Apply this first at zero with \(s=T^{-16}\) to compare the
cutoffs in \(Q_{s-h}(i)\). Their difference is bounded by
\(d^\ct e^{-T^{-3}/2}\). At step \(n\) let \(\epsilon_n\) be
the maximum difference of the two iterates in \(Q_{s-nh}(i)\).
The same comparison and the nonexpansive projection give
\[
 \epsilon_{n+1}\le d^\ct(\epsilon_n+e^{-T^{-3}/2}),\qquad
                  \epsilon_0=0 .
\]
After \(n_*\) steps and one last comparison, the available
radius and the error satisfy
\[
 \begin{aligned}
 T^{-16}-(n_*+1)h&\ge T^{-16}(1-2(n_*+1)T)>T^{-2},\\
 d^{\ct(n_*+2)}e^{-T^{-3}/2}
 &=\exp\big(O((\log d)^3)-d^{3A}/2\big)\le e^{-d^3}.
 \end{aligned}
\]
The polynomial factors here include the conversion to \(\Theta_i\).
\end{proof}

\subsection{Gradients in the hidden signs}\label{sec:grad}

Keep the potential anchors \(\mathcal J\) and the passive data fixed
when taking a hidden difference \(\partial_z\), \(z\in\mathcal J\).
It replaces the indicator of a nonempty raw clock at \(z\) by its
opposite, thus reversing \(X_z\) in
\(\Xi_z=X_z\sqrt{1-\rho}\), where \(\rho=T d^{-10000}\).
This operation is defined on the full product space before any
conflict reads. The differences \(\Delta_j\) used in
the variation \(\mathfrak b\) of covering weights range over
\emph{all} input bits, including the candidate indicators.
Write
\begin{equation}\label{grad:defs}
 \Gamma_i=\sum_{z\in\mathcal J}|\partial_z\Theta_i|^2,\qquad
 \Gamma'_i=\sum_{z\in\mathcal J}|\partial_i\Theta_z|^2
                  \qquad(i\in\mathcal J).
\end{equation}
Both quantities are extended by zero outside \(\mathcal J\).
An empty maximum in the next proposition is zero.

\begin{proposition}\label{grad:main}
On every configuration,
\begin{equation}\label{grad:rough}
 \max_{i\in\mathcal J}
 \left(\Gamma_i+\Gamma'_i+\sum_{z\in\mathcal J}
     (|\partial_z\Theta_i|+|\partial_i\Theta_z|)\right)\le d^{8A}.
\end{equation}
There is a translation-covariant covering weight
\(0\le a_i^{\rm grad}\le1\), supported on \(\mathcal J\), with
\(\mathfrak b(a^{\rm grad})\le d^\ct\) and
\(\E a_i^{\rm grad}\le d^{-P}\) for every fixed \(P\) and
all sufficiently large \(d\). Its variation exponent depends only
on \(A\) and the fixed radii used in identifying the anchor types.
At every anchor with \(a_i^{\rm grad}<1\),
\begin{equation}\label{grad:tests}
 \Gamma_i\le d^{100},\qquad
 \Gamma'_i\le d^{100},\qquad
 \sum_{\substack{l\in\mathcal J\\\Gamma_l>d^{100}}}
                       |(R_*)_{il}|^2\le d^{-100A}.
\end{equation}
In particular the same covering estimates apply if the hidden
differences are restricted to a smaller set of coordinates.
\end{proposition}

\begin{proof}
All vectors and kernels below are indexed by the torus, with the
resolvents on the anchors extended by zero. Set
\[
 R^n=R(x^n),\qquad R^0=Q,\qquad R^{n_*}=R_*,\qquad
 P_Z=(|Z_{ik}|^2)_{ik}.
\]
We construct upper bounds for the two gradient norms and estimate
the variation of these upper bounds. This avoids taking second
differences of the projected iteration.

\paragraph{A weighted variation estimate.}
By Lemma~\ref{mix:variation} the estimates \eqref{mix:operatorvariation}
hold for \(Z=R^n\), including \(Q\) and \(R_*\).
In particular, for each configuration and unit vectors
\(u,v\),
\begin{equation}\label{grad:op}
 \|Z\|+\max_j\|\Delta_j Z\|_{\mathfrak S_1}
     +\sum_j\big(|u^*\Delta_j Z v|+\|(\Delta_j Z)v\|_2^2\big)
                 \le d^\ct .
\end{equation}
By symmetry this includes the sum of squared row changes at each
fixed row. The constants below are uniform in \(n\le n_*\).

Let \(s\) have entries in \([0,1]\) with
\(\mathfrak b(s)\le d^\ct\), and let
\[
 L=\diag(s)(\alpha\Id+\beta P_Z)\diag(s),
      \qquad 0\le\alpha,\beta\le 2
\]
with deterministic coefficients. Suppose \(\|L\|_{\rm s}\le M\)
at all configurations. For any vector \(f\) with
\(\sup_\omega\|f\|_\infty\le d^{C_0}\) one has
\begin{equation}\label{grad:weighted}
 \mathfrak b(L f)\le (1+r)M\mathfrak b(f)+d^{C_1}.
\end{equation}
Here \(C_1\) depends only on \(C_0\) and the fixed polynomial
bounds just stated. In particular the additive term does not involve
\(\mathfrak b(f)\).

To prove this, use primes for the result of flipping bit \(j\) and
put \(B=\alpha\Id+\beta P_Z\). At site \(i\) expand
\[
 \Delta_j(Lf)_i
   =(\Delta_j s_i)\sum_k B'_{ik}s'_k f'_k
     +s_i\sum_k B'_{ik}(\Delta_j s_k)f'_k
     +s_i\sum_k B'_{ik}s_k\Delta_j f_k
     +s_i\sum_k(\Delta_j B_{ik})s_k f_k.
\]
For the third term use
\[
 B'_{ik}\le (1+r)B_{ik}
                  +2(1+r^{-1})|(\Delta_j Z)_{ik}|^2.
\]
The first part gives \((1+r)M\mathfrak b(f)\) for either sum.
For the remainder use \(2d^{C_0}\) for \(|\Delta_j f_k|\), then
\eqref{grad:op} for the sum over \(j,k\) at fixed \(i\), or the
squared Hilbert--Schmidt norm at fixed flip. The first two terms
of the expansion cost at most a fixed power of \(d\), using the
same bound on \(B'\), \(\|B\|_{\rm s}\le 2+2\|Z\|^2\) and
\(\mathfrak b(s)\le d^\ct\).

For the last term write \(D=\diag(s_k f_k)_k\).
The vector with entries \(\sum_k(\Delta_j B_{ik})s_k f_k\)
is \(\beta\) times the diagonal of
\[
 (\Delta_j Z)D Z^*+ ZD(\Delta_j Z)^*
                         +(\Delta_j Z)D(\Delta_j Z)^* .
\]
For \(\Delta=\Delta_j Z\), the sum over \(i\) at fixed \(j\) is
bounded by
\[
 \beta\|D\|\big(2\|Z\|\|\Delta\|_{\mathfrak S_1}
                                 +\|\Delta\|_{\HS}^2\big)\le d^\ct .
\]
At fixed \(i\), summing the first two diagonal terms over \(j\) in
absolute value costs at most
\[
 \sum_j\big(|e_i^*(\Delta_jZ)DZ^*e_i|
            +|e_i^*(\Delta_jZ)D^*Z^*e_i|\big)
 \le d^\ct \|D\|\|Z\|
\]
by \eqref{grad:op}, since the vectors on the right of
\(\Delta_jZ\) are independent of the flip index. The quadratic term
is bounded by \(\|D\|\sum_j\|(\Delta_j Z)^*e_i\|_2^2\).
These estimates prove \eqref{grad:weighted}.

The fourth-power consequence of \eqref{mix:operatorvariation} gives
\begin{equation}\label{grad:fourthvar}
 \mathfrak b\left(\left(\sum_k|Z_{ik}|^4\right)_i\right)\le d^\ct.
\end{equation}

\paragraph{A common positive kernel for hidden differences.}
For \(z\in\mathcal J\) put \(H^n_{iz}=|\partial_z x_i^n|\) and
fill the other columns by zero. Define two soft cutoffs by
\[
 w_i=\min\{1,(|Q_{ii}|/\delta_0-1)_+\},\qquad
 s_i=\min\{1,(3-|Q_{ii}|/\delta_0)_+\}.
\]
Thus \(w_i=1-\chi_i\) on \(\mathcal J\) and \(s_i=1\) on
\(I_+=\{i\in\mathcal J:\chi_i>0\}\).
Both variations are polynomial by \eqref{grad:op}.
For suitable fixed constants \(C_2,C_3\), set
\[
 F^n=\Id+P_Q+P_{R^n},\qquad
 L^n=(1/2+C_2r)\diag(s)(\Id+\rho P_{R^n})\diag(s).
\]
We claim
\begin{align}
 \|L^n\|_{\rm s}&\le 1+C_3r,\label{grad:schur}\\
 H^{n+1}&\le L^n H^n+\ct d F^n+
            \ct d\rho^{-3} F^n\diag(w)F^n \qquad (n<n_*).
                                      \label{grad:prop}
\end{align}
The matrix inequality is entrywise.

At an anchor with \(s_i>0\) one has \(|Q_{ii}|\le3\delta_0\).
By \eqref{algebra:optical}, \(\rho\|Q\|\le\ct\) and
\(\rho\|Q_{i,:}\|_2^2\le1+\ct(\delta_0+b^{-1})\).
Here the initial weights \(\varrho_k^0\) agree to relative error
\(O(b^{-1})\) because \(\kappa_k^{\rm s}=r_k/g_*\) with \(r_k=1,2\).
In \eqref{algebra:rreset} the middle kernel \(C(x^n)\) differs
from \(Q\) by \(QYQ\) with \(\|Y\|\le\ct\rho r\).
Thus its diagonal at \(i\) changes by \(O(r)\) and the row changes
by at most \(\ct r/\sqrt\rho\) in Euclidean norm. The endpoint
factors equal \(1+O(r)\) and the additive diagonal is \(O(r)\).
It follows that \(\rho\|(R^n)_{i,:}\|_2^2\le1+\ct r\).
Symmetry proves \eqref{grad:schur}.

For \eqref{grad:prop} apply \eqref{mix:rec}. Its propagating
kernel on \(I_+\times I_+\) is bounded by \(L^n\) after choosing
\(C_2\) sufficiently large. Indeed
\[
 |C(x^n)_{ik}|^2\le (1+\ct r)|R^n_{ik}|^2+
                                         \ct r\ind_{\{i=k\}},
\]
by the same endpoint and diagonal estimates. Its source is bounded
by \(\ct d F^n_{iz}\) when \(z\in I_+\), and by
\(\ct d\rho^{-3} F^n_{iz}\) otherwise.
For the latter sites \(w_z=1\), so this loss is included
in the last term of \eqref{grad:prop} since \(F^n_{zz}\ge1\).
For an input \(k\in\mathcal J\setminus I_+\),
\[
 H^n_{kz}\le r|\partial_z\chi_k|\le \ct d\rho^{-1} F^n_{kz}.
\]
The first inequality uses the vanishing old cutoff, and the second
follows from \eqref{algebra:single} for \(Q\), since the reciprocal
denominator is bounded by \(1+\ct/\rho\) using the flipped diagonal.
The kernel multiplying this input is at most \(\ct F^n_{ik}\).
Summing over \(k\) gives the remaining part of \eqref{grad:prop}.

Since \(\|F^n\|_{\rm s}\le 1+\|Q\|^2+\|R^n\|^2\le\ct\rho^{-2}\),
the last term of \eqref{grad:prop} has Schur norm at most
\(\ct d\rho^{-3}(\ct\rho^{-2})^2\). Starting from \(H^0=0\) gives
\[
 \begin{aligned}
 \|H^n\|_{\rm s}&\le\ct n_*(1+C_3r)^{n_*} d\rho^{-7},\\
 d^{-8A}\|H^n\|_{\rm s}&\le\ct n_* e^{C_3 n_*r}
                   d^{-A+70001}=o(1).
 \end{aligned}
\]
The scalar conversion in \eqref{mix:reset} is uniformly Lipschitz,
and changing the sign at fixed \(x\) changes only its own cavity by
at most \(\ct r\). Thus
\[
 |\partial_z\Theta_i|\le\ct(H^{n_*}_{iz}+r\ind_{\{i=z\}}),\qquad
 \Gamma_i+\Gamma'_i\le\ct r\sum_z(|\partial_z\Theta_i|+|\partial_i\Theta_z|).
\]
Together these prove \eqref{grad:rough}.

\paragraph{Propagation of the exceptional contributions.}
Put
\[
 v_i^n=\min\left\{1,\left(\sum_k
             (|Q_{ik}|^4+|R^n_{ik}|^4)-1\right)_+\right\},
 \qquad z^n=v^n+F^n w.
\]
Each \(z^n\) has a polynomial deterministic supremum and polynomial
variation by \eqref{grad:weighted} and \eqref{grad:fourthvar}.
For every fixed \(P\), uniformly in \(n\le n_*\),
\begin{equation}\label{grad:small}
 \E z^n_i\le d^{-P}
\end{equation}
for all sufficiently large \(d\). In fact \(w_i>0\) has negligible
probability by \eqref{mix:entry}, and \(v_i^n>0\) has
negligible probability by \eqref{mix:fourthmoment} with sufficiently high
fixed moments. For \(F^n w\) use
\[
 \E(F^nw)_i=\frac1{|\Lambda|}\E\sum_j w_j\sum_k F^n_{kj}
 \le \ct\rho^{-2}\frac1{|\Lambda|}\sum_j\E w_j
 =\ct\rho^{-2}\E w_i .
\]
This is negligible by translation covariance and the deterministic
Schur bound, with no independence between the kernel and the weight.

Both the row and the column Euclidean norms at \(i\) of the source
\(\ct d F^n+\ct d\rho^{-3}F^n\diag(w)F^n\) in \eqref{grad:prop} are
at most
\[
 d^2+d^{C_4}z_i^n .
\]
Indeed when \(v_i^n<1\) the Euclidean row norm of \(F^n\) is at
most \(3\), and otherwise we use its polynomial Schur bound.
The absolute row sum of \(F^n\diag(w)F^n\) is at most
\(\|F^n\|_{\rm s}(F^n w)_i\). Both matrices are symmetric.

Start two nonnegative vectors at \(\mathfrak a^0=\mathfrak c^0=0\) and iterate
\[
 \mathfrak a^{n+1}=L^n \mathfrak a^n+z^n,\qquad
 \mathfrak c^{n+1}=(1+C_3r)\mathfrak c^n+z^n.
\]
For \(a_i^n=\|H^n_{i,:}\|_2\), \(c_i^n=\|H^n_{:,i}\|_2\)
the two triangle inequalities in \eqref{grad:prop} read
\[
 \begin{aligned}
 a_i^{n+1}&\le\sum_k L^n_{ik}a_k^n+d^2+d^{C_4}z_i^n,\\
 c_i^{n+1}&\le\|L^n\|_{2\to2} c_i^n+d^2+d^{C_4}z_i^n
       \le(1+C_3r)c_i^n+d^2+d^{C_4}z_i^n .
 \end{aligned}
\]
Induction, bounding the contribution of \(d^2\) by a geometric
sum, gives
\[
 \|H^n_{i,:}\|_2\le d^3+d^{C_4}\mathfrak a_i^n,\qquad
 \|H^n_{:,i}\|_2\le d^3+d^{C_4}\mathfrak c_i^n .
\]
Here \(n_*(1+C_3r)^{n_*}d^2\le d^3\), as
\(n_*=\lceil(\log d)^2\rceil\) and \(r=d^{-.32}\).
The same summation gives polynomial supremum bounds for both
vectors. Using \eqref{grad:schur} to sum over the output sites
and then translation covariance yields
\[
 \begin{aligned}
 \E(\mathfrak a_i^{n+1}+\mathfrak c_i^{n+1})
 &\le(1+C_3r)\E(\mathfrak a_i^n+\mathfrak c_i^n)+2\E z_i^n,\\
 \E(\mathfrak a_i^n+\mathfrak c_i^n)
 &\le2n_*e^{C_3rn_*}\sup_{j<n_*}\E z_i^j .
 \end{aligned}
\]
By \eqref{grad:small} the last expression is negligible.
Finally \eqref{grad:weighted} gives
\[
 \mathfrak b(\mathfrak a^{n+1})\le
 (1+r)(1+C_3r)\mathfrak b(\mathfrak a^n)+d^\ct .
\]
The additive exponent is uniform since the supremum estimates
have already been proved. The analogous estimate for \(\mathfrak c^n\)
is immediate, so both variations remain polynomial throughout.

At fixed reports the change of variables \eqref{algebra:kreset}
is uniformly Lipschitz on the iteration disks, and changing the
report itself costs at most \(\ct r\) at its own site. Thus for a
fixed \(C_5\),
\[
 \sqrt{\Gamma_i}+\sqrt{\Gamma'_i}
     \le d^4+d^{C_5}(\mathfrak a_i^{n_*}+\mathfrak c_i^{n_*}).
\]
Define \(h_i=\min\{1,d^{C_5}(\mathfrak a_i^{n_*}+\mathfrak c_i^{n_*})\}\).
It equals one whenever either squared gradient exceeds \(d^{100}\).
It has polynomial variation and negligible expectation. The same
two properties hold for \(P_{R_*}h\), by \eqref{grad:weighted} and
the column summation used in \eqref{grad:small}. The choice
\[
 a_i^{\rm grad}=\ind_{\{i\in\mathcal J\}}
            \min\{1,h_i+d^{100A}(P_{R_*}h)_i\}
\]
has polynomial variation because anchor membership is local. Its
mean is negligible by the same column summation, with
\(\|P_{R_*}\|_{\rm s}\le\ct\rho^{-2}\).
If \(a_i^{\rm grad}<1\) at an anchor, then \(h_i<1\) and
\[
 \sum_{l:\Gamma_l>d^{100}} |(R_*)_{il}|^2
 \le\sum_l |(R_*)_{il}|^2 h_l=(P_{R_*}h)_i<d^{-100A}.
\]
This proves the final test and completes the proof.
\end{proof}

In applying Theorem~\ref{mix:initial} we include \(a^{\rm grad}\)
among its additional weights. It uses no reserve bits outside \(S\).
Thus \eqref{grad:tests} holds throughout \(L_{\rm good}\)
and \eqref{mix:mgf} remains in force.

\section{Two-step observations in a sparse candidate field}\label{sec:dark}

We construct many rows of the two-step adjacency matrix on which
all further candidate sites, apart from two explicitly identified
exceptions, lie strictly farther from the source. These rows will
allow us to recover a vector from equations on a subset of the
singletons. We shall need the construction simultaneously for
several sources and for choices of coordinate axes made after
the configuration is known.

Write \(S_j(x)\) for the lattice sphere of graph radius \(j\),
\(N(x)=S_1(x)\), and \(N(F)=\bigcup_{x\in F}N(x)\). We work in
balls which lift to the lattice. A direction is a signed coordinate
unit vector, and \(\mathrm{ax}(v)\) denotes the support of a
displacement in the coordinate axes. Recall that the singletons
of \(S\) form \(\mathcal I\) and the components of size at least
four have union \(\mathcal B_{\ge4}\). With \(L_-=\{X=-1\}\), the
input to this section is the product law, over sites, of
\((\ind_S,\ind_{L_-})\). At a given site its masses are
\[
 \PP(1,1)=p,\qquad \PP(1,0)=p_*-p,\qquad \PP(0,0)=1-p_*,
 \qquad p=d^{-13/10},\quad p\le p_*\le2p .
\]
In particular the two indicators at one site need not be
independent. We use the scale \(D=d^2p=d^{.70}\).

\subsection{Local tests}

Fix two positive integers \(L,R_0\) before increasing \(d\). Set
\[
 \begin{gathered}
 n(w)=|N(w)\cap S|,\qquad
 \mathcal H_*=\{w:n(w)\ge d^{.995}\},\qquad
 \mathcal M_*=\{w:n(w)>d^{.30}\},\\
 k=\lceil d^{.315}\rceil,\qquad h_*=\lceil d^{.009}\rceil .
 \end{gathered}
\]
\paragraph{Scale hierarchy guide.}
There are two different uses of sparsity. For the control of
intersections, \(k d^{.30}=o(D)\). For the choice of directions we
need a larger exponent in the final tail than in the preliminary
estimates. In fact,
\[
 h_*d^{.995}\asymp d^{1.004},\qquad
 d^{2-.995}=d^{1.005},\qquad
 dh_*\asymp d^{1.009},\qquad kD\asymp d^{1.015}.
\]
The first two powers will suffice before we prescribe the directions.
The logarithm of the number of simultaneous choices is of order
at most the third power, and we use the fourth power to sum over
these choices.

We call the vertices in \(\mathcal H_*\) star centers.
If \(x\) has exactly one neighboring star center, denote it by \(z(x)\).
We test sites \(x\notin\mathcal H_*\) with at most one neighboring star center.

First form the graph on \(S\) with edges between vertices at distance
two for which every common nearest neighbor lies outside \(\mathcal M_*\).
Let \(E_{\rm deg}\) be the set of its vertices of degree greater than \(C_0D\),
with \(C_0\) a sufficiently large fixed constant. Delete these vertices and
let \(P_0\) be the adjacency of the resulting graph, extended by zero.

Let \(V\subset\mathcal I\) be a set of available rows. To each star
center \(z\) assign a set \(J_z\) of at least \(d/100\) directions,
at most one per axis. For a tested \(x\) use \(J_{z(x)}\) if \(z(x)\)
exists and all positive directions otherwise. One may also specify a
set \(W_x\) of at most \(R_0\) forbidden axes.
A row for \(x\) is a point \(y=x+\alpha+\beta\in V\), where
\(\alpha,\beta\) are different directions from the specified set, avoiding
\(W_x\) and also the axis of \(i=x-z(x)\) when \(z(x)\) exists.
We require the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(y\notin N(\mathcal H_*)\) and \(N(y)\cap\mathcal M_*=\varnothing\).
\item Every member of \((S_2(y)\cap S)\setminus\{x\}\) is either
      \(z(x)+\alpha\) or \(z(x)+\beta\) if the center exists, or a point
      \(u\) satisfying
      \begin{equation}\label{dark:forward}
       u\in S_4(x)\setminus(\mathcal B_{\ge4}\cup N(\mathcal H_*)),
       \qquad \mathrm{ax}(u-x)\cap W_x=\varnothing.
      \end{equation}
\end{enumerate}
In particular the route \(x,y,u\) in \eqref{dark:forward} has lattice
length four and is shortest. We count a point \(y\) only once.

\begin{proposition}[Simultaneous row tests]\label{dark:local}
There is an absolute \(c_0>0\) with the following properties. At a
center \(o\) require
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(|B_{L+8}(o)\cap\mathcal H_*|<h_*\),
      \(|B_L(o)\cap E_{\rm deg}|<2k\).
\item For every simultaneous assignment of the direction sets and
      forbidden axes, fewer than \(2k\) tested sites in \(B_L(o)\)
      have fewer than \(c_0D\) rows.
\end{enumerate}
Call the test \(\mathcal G(o,V)\), and write \(\mathcal G^+(o,V)\)
for the same test with threshold \(2c_0D\) in place of \(c_0D\).
Both are increasing in \(V\) and use only
data in \(B_{L+30}(o)\). For \(V=\mathcal I\cap L_-\) and
sufficiently large \(d\),
\begin{equation}\label{dark:tail}
 \PP\bigl(\mathcal G^+(o,\mathcal I\cap L_-)^{\rm c}\bigr)
                      \le \exp(-d^{1.002}).
\end{equation}
In (b) the sites with no neighboring star center that fail for
\emph{some} \(W_x\) can be counted together. Their definition uses no
direction assignment at the star centers.
\end{proposition}

\begin{proof}
Locality follows since membership in \(\mathcal B_{\ge4}\) can be
certified by a connected four-point subset at the tested vertex.
The last assertion follows by choosing a failing \(W_x\) separately
at each such site. We prove the probability estimate.

\paragraph{Counting large neighborhoods.}
For a sum \(Z\) of independent indicators with mean \(\mu\), the
factorial moment and exponential moment bounds give, for integer
\(t\ge1\),
\[
 \PP(Z\ge t)\le\E\binom{Z}{t}\le\frac{\mu^t}{t!}
 \le(\mathrm e\mu/t)^t,\qquad
 \PP(Z\le\mu/2)\le\exp(-\mu/8).
\]
Indeed \(\E\,2^{-Z}\le\exp(-\mu/2)\), which proves the second
inequality by Markov's inequality. We round upper-tail thresholds
up to integers.
Any \(h_*\) star centers force at least
\[
 h_*d^{.995}-2\binom{h_*}{2}\ge d^{1.004}/2
\]
candidates in the union of their nearest neighborhoods. Indeed two
distinct centers share at most two neighbors. For fixed centers \(z_1,\ldots,z_{h_*}\)
the set \(\bigcup_iN(z_i)\) is deterministic and the corresponding
mean is at most \(2dh_*p_*\le4h_*d^{-.30}\). The union bound is
therefore at most
\[
 |B_{L+8}|^{h_*}
       \big(\ct d^{-1.295}\big)^{d^{1.004}/2}
 \le \exp(-c d^{1.004}\log d).
\]
On the complementary event at most
\(h_*+2\binom{h_*}{2}=O(d^{.018})=o(k)\) points of \(B_{L+4}(o)\)
are star centers or neighbors of more than one such center.

Two spheres \(S_2(x),S_2(x')\) with distinct centers can meet only
at center distances two and four. At distance four there are at most
six common points. At distance two, every common point neighbors a
common midpoint of \(x,x'\). Indeed one of the two signed steps from
\(x\) to that point must agree with a signed step from \(x\) to \(x'\).
Consequently the sets of graph neighbors before the deletion of
\(E_{\rm deg}\) have pairwise intersections of size at most
\(2d^{.30}+6\). For \(k\) prescribed vertices of excessive degree
their two-step spheres would then contain at least
\[
 k C_0D-\binom{k}{2}(2d^{.30}+6)\ge kC_0D/2
\]
distinct candidates, since \(k d^{.30}/D=O(d^{-.085})\).
This event implies a lower bound on the occupation of a
\emph{deterministic} union of two-step spheres, each of size
\(2d(d-1)+2d=2d^2\). Its mean is at most \(4kD\), so the probability
of finding such a list is bounded by
\[
 |B_L|^k(8\mathrm e/C_0)^{k C_0D/2}\le \exp(-c kD)
\]
for \(C_0>16\mathrm e\) and large \(d\).

Write \(\mathcal M'=\{w:n(w)>d^{.30}/2\}\).
For all \(x\in B_L(o)\) require
\begin{equation}\label{dark:rough}
 \begin{aligned}
 |S_1(x)\cap\mathcal M'|&\le d^{.99},&
 |S_3(x)\cap\mathcal M'|&\le d^{1.95},\\
 |S_3(x)\cap S|&\le d^{1.95},&
 |S_4(x)\cap\mathcal B_{\ge4}|&\le d^{1.95},\\
 \big|\{u\in S_4(x)\cap S:\mathrm{ax}(u-x)\cap W\ne\varnothing\}\big|
 &\le d^{1.95} && (|W|\le R_0).
 \end{aligned}
\end{equation}
For the first bound a failure forces at least
\(d^{.99}(d^{.30}/2-1)/2\) occupied sites of \(S_2(x)\).
Here we have removed \(x\) and used the fact that a point of
\(S_2(x)\) neighbors at most two points of \(S_1(x)\). For the
second bound choose \(r=\lceil d^{1.95}\rceil\) offending midpoints
in \(S_3(x)\). Each has at most three neighbors in \(S_2(x)\),
whereas each point of \(S_4(x)\) has at most four neighbors in
\(S_3(x)\). Their outer neighborhoods must contain at least
\(r(d^{.30}/2-3)/4\) candidates. The bounds for the two failure
probabilities at \(x\) are consequently
\[
 \big(\ct d^{.70-1.29}\big)^{c d^{1.29}},\qquad
 (\ct d^3)^r\big(\ct d^{-.30-.30}\big)^{c r d^{.30}} .
\]
For the latter estimate the mean on the prescribed union is at most
\(2drp_*\). For the third and last bounds the number of possible
sites is at most \(\ct_{R_0}d^3\). Indeed, in the last count mark
one of the four steps and specify its direction on \(W\), leaving
at most \(4(2R_0)(2d)^3\) choices. The mean is \(O_{R_0}(d^{1.70})\)
and the upper bound for each tail is
\((\ct_{R_0}d^{-.25})^{d^{1.95}}\). The number of pairs \(x,W\)
is \(O_{L,R_0}(d^{L+R_0})\).

For the fourth bound, take \(r\) different offending roots, choose a
connected four-point witness through each and take their union.
Its \(m'\) connected components have total size \(t'\ge\max(r,4m')\).
Use the least chosen root in each component as its representative and
order them by representatives. Given a root, a connected set of size
\(b'\) has at most \(4^{b'-1}(2d)^{b'-1}\) choices. A traversal of
a rooted ordered spanning tree records \(2(b'-1)\) up and down
moves, with a signed axis on each first traversal of an edge.
Counting all size compositions by \(2^{t'}\), and using independence
at the \(t'\) distinct sites, gives the bound
\[
\begin{aligned}
 &\binom{\lceil\ct d^4\rceil}{m'}\ct^{t'}d^{t'-m'}p_*^{t'}\\
 &\quad\le\ct_1^{t'} (t'/m')^{m'}
       d^{(4-1.95-1)m'-.30t'}
 \le \ct_2^{t'}d^{(1.05/4-.30)t'}
 =\ct_2^{t'}d^{-.0375t'} .
\end{aligned}
\]
We used \(t'\ge d^{1.95}\), \(4m'\le t'\), and
\(m'\log(t'/m')\le t'\). The representatives and their sets
certify the large occupation without specifying the original
list of offending roots. Hence the fourth bound fails anywhere
with probability at most
\[
 |B_L|\sum_{t'\ge r}t'(\ct_2 d^{-.0375})^{t'}
       \le \exp(-c d^{1.95}\log d).
\]
Together these estimates bound the probability of any failure in
\eqref{dark:rough} by \(\exp(-d^{1.1})\) for large \(d\).

\paragraph{Overlapping two-step spheres.}
For each tested \(x\) let
\[
 U_x=(S_2(x)\cap S)\setminus N(z(x))
\]
with the subtraction omitted if there is no such center. Fix a
sufficiently small absolute \(a_0>0\). Except with probability at most
\(\exp(-c_{a_0}d^{1.005}\log d)\) there are fewer than
\(r=\lceil k/4\rceil\) tested sites in \(B_L(o)\) with
\(|U_x|\ge a_0 d\).
To see this, fix \(r\) locations. On the event that they are all tested,
the preceding sphere-intersection argument gives
\[
 |U_x\cap U_{x'}|\le2d^{.995}+6.
\]
The neighbors of any common midpoint that is a star center have
already been removed. Suppose all \(r\) sets have size at least
\(a_0d\), and write \(b_v=\sum_x\ind_{\{v\in U_x\}}\). Then
\(\sum_v b_v\ge a_0rd\). If \(\sum_{b_v=1} b_v\ge a_0rd/2\),
the entire sphere union contains at least \(a_0rd/2\) candidates
against a mean at most \(4rD\). Otherwise
\[
\begin{aligned}
 \sum_{b_v\ge2} b_v^2
 &\le 4\sum_v\binom{b_v}{2}
   =4\sum_{x<x'}|U_x\cap U_{x'}|
   \le\ct r^2d^{.995},\\
 \#\{v:b_v\ge2\}
 &\ge\frac{(\sum_{b_v\ge2}b_v)^2}{\sum_{b_v\ge2}b_v^2}
 \ge \frac{(a_0 rd/2)^2}{\ct r^2d^{.995}}
 \ge c_{a_0}d^{1.005}.
\end{aligned}
\]
In the second alternative we count candidates in
\(\bigcup_{x<x'}(S_2(x)\cap S_2(x'))\). This deterministic set has
at most \(\ct r^2d\) points and mean occupancy
\(O(r^2d^{-.30})=O(d^{.33})\). Thus the two alternatives together
have probability at most
\[
 |B_L|^r\left[
   (\ct_{a_0}d^{-.30})^{a_0rd/2}
  +(\ct_{a_0}d^{.33-1.005})^{c_{a_0}d^{1.005}}\right]
 \le\exp(-c'_{a_0}d^{1.005}\log d).
\]
Using the full sphere union in the second alternative would give
a mean of order up to \(d^{1.015}\), too large for this argument.
No direction sets have been chosen in either estimate.

\paragraph{Sampling the rows.}
If (b) fails at the stronger threshold, at least \(k\) distinct
failing locations \(x_j\) have the same parity. Fix such locations
and their forbidden axes, a list of fewer than \(h_*\) star centers
in \(B_{L+8}(o)\), and the direction set of each of them. There are
three choices per axis at a star center, namely omission, the
positive sign and the negative sign. The number \(N_{\rm list}\)
of prescriptions satisfies
\[
\begin{aligned}
 N_{\rm list}
 &\le |B_L|^k\Big(\sum_{a\le R_0}\binom da\Big)^k
         \sum_{\ell<h_*}|B_{L+8}|^\ell 3^{d\ell},\\
 \log N_{\rm list}
 &\le \ct_{L,R_0}\big((k+h_*)\log d+dh_*\big)=o(kD).
\end{aligned}
\]
The prescription now determines the putative centers \(z(x_j)\),
where present, and the subtraction in \(U_{x_j}\). We may omit
prescriptions for which some \(x_j\) is not tested. We seek an upper
bound for the event that the prescription is correct and every
location fails. In the sampling below we never condition on
correctness.

From all the direction sets first remove the axes in the differences of
any two prescribed locations at distance at most eight. At most
\(O(k^2)=o(d)\) axes are removed. At each \(x_j\) remove also the
forbidden axes and the axes of differences to star centers at
distance at most five. This costs at most \(R_0+5h_*=o(d)\) axes.
For \(y=x_j+\alpha+\beta\) thus obtained and
\(u\in S_4(x_j)\cap S_2(y)\), the geodesic through \(y\) retains
both new signed steps at \(u\). If \(z\) is a prescribed center at
distance at most five from \(x_j\), the two new axes have zero
coordinate in \(z-x_j\), whence
\[
 |y-z|_1=|x_j-z|_1+2,\qquad |u-z|_1\ge2 .
\]
Centers farther away cannot neighbor \(y\) or \(u\). Moreover, for
\(j'\ne j\) with \(|x_j-x_{j'}|_1\le8\),
\(|y-x_{j'}|_1=2+|x_j-x_{j'}|_1>2\), and for larger separations the
triangle inequality suffices. Consequently the output families are
disjoint, with no output belonging to another prescribed sphere.

First reveal the candidate indicators of the opposite parity.
They determine the set \(F\) of sites on the side of the \(x_j\)
that have a candidate neighbor. Reveal also the indicators on
\(F\) and denote the resulting information by \(\mathscr F_1\).
Every edge between candidates has both endpoints revealed, so
all nonsingletons, including \(\mathcal B_{\ge4}\), are determined.
The preliminary family \(\mathcal Y\) consists of the outputs still
under consideration for which
\[
 y\notin F,\qquad
 S_4(x_j)\cap S_2(y)\cap\mathcal B_{\ge4}=\varnothing .
\]
This family is \(\mathscr F_1\)-measurable. Next reveal all
remaining candidate indicators outside \(\mathcal Y\), obtaining
\(\mathscr F_2\). On each atom of \(\mathscr F_2\) the unrevealed
pairs indexed by \(\mathcal Y\) have the original product law,
because both rounds select their sites using earlier answers only.
For a midpoint
\(w\) use the number of its candidate neighbors \emph{outside} the
preliminary family, and disqualify outputs adjacent to \(w\) if this
number exceeds \(d^{.30}/2\). Also disqualify outputs seeing either an
exposed candidate of \(U_{x_j}\) at distance two or an exposed
candidate in \(S_4(x_j)\cap S_2(y)\) using an axis in \(W_{x_j}\).
We defer all obstructions from other preliminary outputs to the
final neighbor test below. In particular this includes an output
from another location lying in \(S_4(x_j)\) at distance two from
\(y\) and using a forbidden axis.

Let \(\mathcal Y_{\rm e}\subseteq\mathcal Y\) denote the resulting
eligible positions. Each location initially has at least
\(\binom{\lfloor d/200\rfloor}{2}\ge c_*d^2\) outputs. A neighbor in
\(S_1(x_j)\) can eliminate at most \(2d\) of these, while one in
\(S_3(x_j)\) can eliminate at most three by the last step of a
shortest path. Each point of \(S_4(x_j)\) can eliminate at most
\(\binom42=6\) outputs, by the first two steps. A point of
\(U_{x_j}\) sharing a two-step neighbor with \(x_j\) eliminates
at most \(4d\), by the common signed step. Hence, on the preceding
good events with a correct prescription, the following bounds hold for
the respective losses at \(x_j\).
\[
\begin{aligned}
 \text{neighbors in }S &\le 2d^{1.995}+3d^{1.95},\\
 \text{midpoints in }\mathcal M'&\le 2d^{1.99}+3d^{1.95},\\
 \text{obstructions in }S_4(x_j)&\le 12d^{1.95},\\
 \text{obstructions in }U_{x_j}&\le4d|U_{x_j}|.
\end{aligned}
\]
Outside fewer than \(\lceil k/4\rceil\) locations the last bound is
at most \(4a_0d^2\). Taking \(4a_0<c_*/4\), we obtain the necessary
condition \(E=\{|\mathcal Y_{\rm e}|\ge c_1kd^2\}\) for some
absolute \(c_1>0\).

Crucially, \(E\in\mathscr F_2\), even though the earlier good
events need not be measurable there. With
\(Z=|\mathcal Y_{\rm e}\cap L_-|\), we have
\[
\begin{aligned}
 \mathcal L(Z\mid\mathscr F_2)
   &=\operatorname{Bin}(|\mathcal Y_{\rm e}|,p),\\
 \PP(E,\ Z<c_1kD/2)
 &=\E[\ind_E\PP(Z<c_1kD/2\mid\mathscr F_2)]
 \le \mathrm e^{-c_1 kD/8}.
\end{aligned}
\]

Join outputs of \(\mathcal Y\) at distance two. Outputs from the
same location must share a signed new direction. For distinct
locations, distance two is possible only if
\(|x_j-x_{j'}|_1\le6\). The axes removed at the outset give
\[
  |y-y'|_1=|x_j-x_{j'}|_1+
       |(\alpha+\beta)-(\alpha'+\beta')|_1.
\]
Since the locations have the same parity, equality to two forces
identical signed increments and distance two between the locations.
The graph therefore has maximum degree at most \(4d+k\).
Discard every candidate output having a candidate neighbor in this
graph, using the entire preliminary family. If there are at least
\(c_1 kD/4\) discarded vertices, the graph they induce has
\(m'\) components of total size \(t'\ge\max(c_1kD/4,2m')\).
The same rooted-tree enumeration as before gives, for fixed \(t',m'\),
\[
\begin{aligned}
 &\binom{\lceil\ct kd^2\rceil}{m'}\ct^{t'}d^{t'-m'}p_*^{t'}\\
 &\qquad\le\ct_1^{t'}
    \left(\frac{k d^{.70}}{m'}\right)^{m'}d^{.30m'-.30t'}
 \le\ct_2^{t'} d^{-.15 t'}.
\end{aligned}
\]
We used \(kd^{.70}\le4t'/c_1\), \((t'/m')^{m'}\le\exp(t')\)
and \(2m'\le t'\). The estimate is conditional on \(\mathscr F_2\) and
it does not require independence between the low count and the
discard count. After averaging, the total cost over prescriptions
is bounded by
\[
 N_{\rm list}\left[\mathrm e^{-c_1 kD/8}
   +\sum_{t'\ge c_1 kD/4}t'(\ct_2d^{-.15})^{t'}\right]
 \le \exp(-c_2 kD).
\]

For each retained true low row, any adjacent midpoint has gained at
most one candidate over its exposed count, so its final count is
at most \(d^{.30}/2+1\). Every other candidate at distance two has
already been checked except for the permitted star neighbors.
If \(x=z+i\) and \(y=z+i+\alpha+\beta\), the members of \(N(z)\)
at distance two from \(y\) are precisely \(x,z+\alpha,z+\beta\).
The retained true low positions thus give at least \(c_1 kD/4\)
rows in all, impossible for \(k\) failures at the stronger
threshold if \(c_0<c_1/8\).
The preliminary exceptional events were taken before summing
over directions. Thus the entire failure probability is at most
\[
 \mathrm e^{-c d^{1.004}\log d}+\mathrm e^{-c kD}
 +\mathrm e^{-d^{1.1}}+\mathrm e^{-c_{a_0}d^{1.005}\log d}
 +\mathrm e^{-c_2 kD}\le\mathrm e^{-d^{1.002}},
\]
as claimed in \eqref{dark:tail}.
\end{proof}

\begin{corollary}[Visible tests]\label{dark:visible}
For any list \(U\) on which the true signs have been read, put
\[
  V(U)=\mathcal I\setminus\{x\in U:X_x=+1\}.
\]
At \(o\), a failure of \(\mathcal G^+(o,V(U))\), for any such list during
the entire run, implies the event
\(F_o^{\rm mask}=\mathcal G^+(o,\mathcal I\cap L_-)^{\rm c}\).
Write \(F^{\rm mask}\) for the random set of all such centers
\(o\) at which \(F_o^{\rm mask}\) occurs.
For centers at pairwise graph distances greater than \(2(L+30)\),
\begin{equation}\label{dark:joint}
 \PP\left(\bigcap_{j=1}^b F_{o_j}^{\rm mask}\right)
                         \le \exp(-b d^{1.002}).
\end{equation}
\end{corollary}
\begin{proof}
For every realization and each list of readings,
\(\mathcal I\cap L_-\subseteq V(U)\). Monotonicity therefore gives
\[
 \{\exists U:\mathcal G^+(o,V(U))\text{ fails}\}
 \subseteq F_o^{\rm mask},\qquad
 \PP\Big(\bigcap_jF_{o_j}^{\rm mask}\Big)
  =\prod_j\PP(F_{o_j}^{\rm mask}).
\]
In the equality it is the disjointness of the original balls
\(B_{L+30}(o_j)\) that gives independence. No independence of the
adaptively chosen lists is used.
\end{proof}

\section{Observation on a thin set with passive components}\label{sec:peel}

The observation uses two different radii. The larger one allows many
rounds of deletion, whereas the smaller one controls paths ending
in the second class by conditioning on their last segment. A site
of either class need only obey the count at its own radius.

\paragraph{Scale hierarchy guide.}
For the two classes \(U_A,U_D\) we choose
\begin{equation}\label{peel:radii}
 \begin{gathered}
 l_A=R\ge10^7,\qquad l_D=47000,\qquad K_\nu=l_\nu/100,\qquad
 s_\nu=\lceil5000K_\nu\rceil,\qquad R_\nu=2s_\nu(l_\nu+1),\\
 L=100(R_A+R_D+R+100),\qquad R_0=4R+10,\qquad \nu\in\{A,D\}.
 \end{gathered}
\end{equation}
These are fixed integers before increasing \(d\), with \(R\) taken
divisible by \(100\). Use \(L,R_0\) in Proposition~\ref{dark:local}.
In particular \(R_D<10^{12}\). We require
\begin{equation}\label{peel:counts}
  |U_\nu\cap B_{R_\nu}(x)|\le \ct_R d^{K_\nu}\quad
                  \text{for all }x,\quad \nu=A,D.
\end{equation}
Write \(U_{\rm thin}=U_A\cup U_D\), resolving any overlap by assigning
a point to just one class. In applications that charge both endpoints
of a three-site component to its anchor, one can check counts of
anchors in balls of radii \(R_\nu+2\) and double the constant.
The two-step matrix and its normalization will be denoted by
\(A_2=A_{\adj}^2-2d\Id\) and \(\sigma=\sqrt{(8d^2-6d)p}\asymp\sqrt D\).
Three numerical relations explain the choice of parameters. For
\(r_\nu=\lfloor l_\nu/5\rfloor=l_\nu/5\) we have
\[
   K_\nu-.70r_\nu=-.13l_\nu,\qquad
   \frac{K_\nu}{2s_\nu}=\frac1{10000},\qquad
   4(2r_\nu+2)s_\nu\le R_\nu .
\]
The first relation controls the endpoints of the paths. The other
two relations allow us to estimate every matrix power arising from
the deletion by a moment of order \(2s_\nu\).

\subsection{The observation inequality on the low coordinates}

\begin{lemma}[Partial observation]\label{peel:partial}
Suppose \(V\subset\mathcal I\), \(v\) is a complex vector supported on
\(S\cap(\mathcal B_{\ge4}\cup U_{\rm thin})\) and
\(\mathcal G(o,V)\) holds at every center within distance \(10R+100\)
of \(\supp v\). Assume \eqref{peel:counts} and, for \(0\le e\le1\),
\begin{equation}\label{peel:row}
       |e v_y-\sigma^{-1}(A_2v)_y|\le f_y\quad(y\in V),
                    \qquad f\ge0 .
\end{equation}
There is a set \(\mathcal D_v\subset\supp v\) such that
\begin{equation}\label{peel:partialout}
 \sup_x|\mathcal D_v\cap B_2(x)|\le\ct k,\qquad
                 \|P_{\mathcal D_v^c}v\|\le d^9\|f\|.
\end{equation}
The set may depend on the vector. Here \(P_F\) denotes coordinate
projection and vector norms without a subscript are Euclidean.
\end{lemma}

\begin{proof}
We first record estimates for the nonnegative symmetric matrix
\(P=P_0/\sqrt D\) from Section~\ref{sec:dark}. For every fixed positive integer \(a'\)
and for the indicated fixed powers \(j\),
\begin{equation}\label{peel:walk}
 \sup_x(P^{2a'})_{xx}\le\ct_{a'},\qquad
 \|P_{U_\nu}P^j\|\le\ct_R d^{.0001}
                   \quad\text{if }4j s_\nu\le R_\nu .
\end{equation}
Classify each step of a closed walk of \(2a'\) edges by its
change \(2,-2,0\) in distance from the initial point. There are
at most \(C_0D\) outward choices and \(O_{a'}(1)\) inward choices,
since an inward step decreases two units of the displacement on
at most \(4a'\) axes. A step of zero change admits an ordering
of its two unit steps with the first inward. This holds also for
a double step crossing a coordinate hyperplane. At most \(4a'\)
first steps are possible, and the common midpoint of the retained
edge has at most \(d^{.30}\) candidate neighbors. If there are \(b'\)
outward steps then there are \(b'\) inward steps, so that
\[
 D^{a'}(P^{2a'})_{xx}
 \le 3^{2a'}\max_{0\le b'\le a'}
      (C_0D)^{b'}\ct_{a'}^{b'}(\ct_{a'}d^{.30})^{2a'-2b'}
 \le \ct'_{a'}D^{a'} .
\]
Here \(d^{.30}\le\sqrt D=d^{.35}\). For a unit vector \(w\)
supported in \(U_\nu\), let \(\mu_w\) be its spectral measure for
\(P\), and put \(Q=P^{2js_\nu}\). Then
\[
\begin{aligned}
 \|P^jw\|^{2s_\nu}
 &=\left(\int t^{2j}\,\dd\mu_w(t)\right)^{s_\nu}
 \le\int t^{2js_\nu}\,\dd\mu_w(t)=\langle w,Qw\rangle\\
 &\le\sup_{x\in U_\nu}\sum_{y\in U_\nu}|Q_{xy}|
 \le\sup_{x\in U_\nu}|U_\nu\cap B_{4js_\nu}(x)|\max_z Q_{zz}
 \le\ct_R d^{K_\nu}.
\end{aligned}
\]
We used positivity of \(Q\) as a quadratic form, which gives
\(|Q_{xy}|\le\sqrt{Q_{xx}Q_{yy}}\), and its lattice range.
Taking the \(2s_\nu\)-th root and using
\(\|P_{U_\nu}P^j\|=\|P^j P_{U_\nu}\|\) proves \eqref{peel:walk}.
The unrestricted row sum gives only \(\|P\|\le C_0\sqrt D\).

\paragraph{Rows away from star centers.}
Let \(G_{\rm ord}\) be the set of candidates outside
\(\mathcal H_*\cup N(\mathcal H_*)\cup E_{\rm deg}\)
that have at least \(c_0D\) rows for every choice of forbidden axes.
For \(x\in G_{\rm ord}\cap\supp v\), keep only rows with
\(y\in G_{\rm ord}\) and with all the successors \(u\) in
\eqref{dark:forward} in \(G_{\rm ord}\).
The definition of the rows already excludes \(N(\mathcal H_*)\)
for these points. The number in \(B_4(x)\) lost to the other
tests is at most \(h_*+2k+2k\), by
Proposition~\ref{dark:local} and its final assertion. Each
excluded \(y\) costs a single row and a point of \(S_4(x)\) at
most \(\binom42\) rows. For every forbidden set at least
\[
     c_0 D-7(h_*+4k)\ge c_1D,\qquad c_1=c_0/2,
\]
remain, since \(k/D=O(d^{-.385})\). The midpoint test at \(y\)
makes \(x,y\) and \(y,u\) edges of \(P_0\). The coefficient of
\(v_x\) in \((A_2v)_y\) is two. By \eqref{peel:row},
\begin{equation}\label{peel:one}
 2|v_x|\le \sigma f_y+\sigma|v_y|
       +2\sum_{u\in S_4(x)\cap S_2(y)\cap S}|v_u|.
\end{equation}
All nonzero terms involving \(v\) on the right belong to
\(G_{\rm ord}\cap U_{\rm thin}\), since \(y\in\mathcal I\)
and the other successors avoid \(\mathcal B_{\ge4}\).

\paragraph{Deletion in finitely many rounds.}
Start with \(G_{\rm ord}\cap U_{\rm thin}\cap\supp v\). In one
round delete simultaneously all current \(x\) for which a choice
of forbidden axes leaves at least \(c_1D/2\) of the retained rows
with neither \(y\) nor any of their successors \(u\) in the current set.
After \(r_A=\lfloor l_A/5\rfloor\) rounds the set is empty.

Suppose a point \(b_0\) survives. With the configuration and the
deletion sets fixed, trace the deletions backwards. At a point \(x\)
forbid \(\mathrm{ax}(x-b_0)\), which has size at most \(4j\le R_0\)
after \(j\) moves. Survival leaves at least \(c_1D/2\) rows for
which either \(y\) or a successor \(u\) was present immediately
before the deletion in question. Select a row uniformly and choose
one such point by a fixed rule. For the selected point \(x'\),
\[
 \mathrm{ax}(x'-x)\cap\mathrm{ax}(x-b_0)=\varnothing,\qquad
 |x'-b_0|_1=|x-b_0|_1+|x'-x|_1,\qquad |x'-x|_1\in\{2,4\}.
\]
Expansion into unit steps through \(y\) produces a geodesic, so
every segment is a geodesic as well.

Write \(b_i\) for the successive points and \(\mathscr H_i\)
for the choices made through time \(i\) in this auxiliary path
law. For fixed \(b_i,z\), there are at most \((4j)!\) orderings
of the signed displacement steps leading to \(z\) in \(j\)
moves, and at most \(2^{4j}\) divisions into segments of length
two or four. Each divided path specifies every selected row.
Successive conditioning therefore yields
\[
 \PP_{\rm path}(b_{i+j}=z\mid\mathscr H_i)
 \le (4j)!\,2^{4j}\left(\frac2{c_1D}\right)^j
 \le \ct_R D^{-j}.
\]
All endpoints in \(U_A\) lie in \(B_{4r_A}(b_0)\), while the
endpoints in \(U_D\) lie in the random ball
\(B_{4r_D}(b_{r_A-r_D})\). Using \eqref{peel:counts} conditionally
in the latter ball gives
\[
\begin{aligned}
 1&\le\PP_{\rm path}(b_{r_A}\in U_A)
    +\E_{\rm path}\PP_{\rm path}(b_{r_A}\in U_D\mid\mathscr H_{r_A-r_D})\\
  &\le\ct_R\big(d^{K_A}D^{-r_A}+d^{K_D}D^{-r_D}\big)
   =\ct_R\big(d^{-.13l_A}+d^{-.13l_D}\big)<1 .
\end{aligned}
\]
This contradiction proves termination for every configuration
obeying the count and row hypotheses.

At a deleted \(x\) let \(Y_x\) denote its witnessing rows and
\(F_{<}\) the strictly earlier deletions. With \(u=P_{F_{<}}|v|\),
averaging \eqref{peel:one} gives
\[
\begin{aligned}
 |v_x|
 &\le\frac{\sigma}{2|Y_x|}\sum_{y\in Y_x}(f_y+u_y)
     +\frac1{|Y_x|}\sum_{y\in Y_x}\sum_{s:(P_0)_{ys}=1}u_s\\
 &\le \frac{\sigma\sqrt D}{c_1D}(P(f+u))_x
         +\frac{2D}{c_1D}(P^2u)_x
 \le\ct(Pf+(P+P^2)u)_x .
\end{aligned}
\]
Because each substitution strictly decreases the deletion time,
positivity of all the majorants gives the entrywise bound
\[
 P_{G_{\rm ord}\cap U_A}|v|
 \le \ct P_{G_{\rm ord}\cap U_A}
       \sum_{j=0}^{r_A-1}\big(\ct(P+P^2)\big)^j P f .
\]
The polynomial has degree at most \(2r_A+1\), and the sum of
its coefficients depends only on \(R\). Hence
\(\|P_{G_{\rm ord}\cap U_A}v\|\le\ct_R d^{.0001}\|f\|\)
by \eqref{peel:walk}. Now delete from \(G_{\rm ord}\cap U_D\cap\supp v\)
alone, treating all of \(G_{\rm ord}\cap U_A\) as known from the
start. The terminal count using \(U_D\) alone proves termination in
\(r_D\) rounds. The extra source is dominated by
\(\ct(P+P^2)P_{G_{\rm ord}\cap U_A}|v|\).
The largest power is at most \(2r_D+2\) and
\(4(2r_\nu+2)s_\nu\le R_\nu\). Thus
\[
 \|P_{G_{\rm ord}\cap U_D}v\|
   \le\ct_Rd^{.0001}(\|f\|+\|P_{G_{\rm ord}\cap U_A}v\|)
   \le\ct_Rd^{.0002}\|f\|.
\]
For the remaining sites of \(G_{\rm ord}\cap\mathcal B_{\ge4}\)
one averaging step in \eqref{peel:one} only uses
\(G_{\rm ord}\cap U_{\rm thin}\) on the right. Using
\(\|P\|\le C_0\sqrt D\), this last step costs at most
\[
 \ct_R\big(\sqrt D+(\sqrt D+D)d^{.0002}\big)\|f\|
 \le\ct'_R d^{.7002}\|f\|.
\]
Adding the contributions from the two thin classes gives
\[
                    \|P_{G_{\rm ord}}v\|\le d^2\|f\|.
\]

\paragraph{Triple sums on a star.}
Consider \(x=z+i\in\supp v\) with \(z=z(x)\) and
\(x\notin\mathcal H_*\cup E_{\rm deg}\). For any assigned direction set
for which \(x\) has at least \(c_0D\) rows, again discard those with
\(y\) or a successor \eqref{dark:forward} outside \(G_{\rm ord}\).
Only \(O(k)\) rows are lost. For every remaining \(y=z+i+\alpha+\beta\),
\begin{equation}\label{peel:star}
 \begin{aligned}
 |v_x+v_{z+\alpha}+v_{z+\beta}|&\le b_x,\\
 b_x&=10d^2(\|P_{B_4(x)}f\|+\|P_{G_{\rm ord}\cap B_4(x)}v\|).
 \end{aligned}
\end{equation}
Indeed the three coefficients in \(A_2\) are two. The remaining
entries of the row have Euclidean norm at most
\(2\sqrt{|S_2(y)|}=2\sqrt2\,d\), and their nonzero inputs lie
in \(G_{\rm ord}\cap B_4(x)\). Thus Cauchy--Schwarz gives
\eqref{peel:star}. Defining \(b_x\) by this formula everywhere,
we obtain by changing the order of summation
\[
 \|b\|^2\le 200d^4|B_4(0)|
      \big(\|f\|^2+\|P_{G_{\rm ord}}v\|^2\big)
 \le\ct d^{12}\|f\|^2 ,
\]
so \(\|b\|\le d^7\|f\|\).
For each \(z\) put \(b^*_z=\max_{x:z(x)=z} b_x\), using zero on
an empty set.

For \(w=\Re v\), a star that meets \(\supp v\) cannot have
\(d/20\) or more directions with \(w_{z+i}>2b_z^*\).
Otherwise retain one such direction per axis, obtaining at least
\(d/40\) directions. Use them as the direction set at \(z\).
At most \(O(k)\) of these leaves have multiple star centers, lie
in \(\mathcal H_*\cup E_{\rm deg}\), or fail the row test of
Proposition~\ref{dark:local} in the ball centered at \(z\).
For any remaining leaf \(x=z+i\) the triple sum has real part
strictly greater than \(6b_z^*\), contradicting \eqref{peel:star}.
Applying the argument to \(-w\) excludes \(d/20\) directions with
\(w_{z+i}<-2b_z^*\). Thus at least \(2d-d/10\) directions satisfy
\(|w_{z+i}|\le2b_z^*\). We can choose at least \(d/100\) of these
on distinct axes simultaneously at every star meeting \(\supp v\),
and choose arbitrary sets at all other stars. At each passing leaf,
\[
 |w_x|\le b_x+|w_{z+\alpha}|+|w_{z+\beta}|\le5b^*_{z(x)}.
\]
In every ball of radius two meeting
\(\supp v\), at most \(O(k)\) leaves fail this bound, counted
together across all stars by the simultaneous assertion in
Proposition~\ref{dark:local}. Repeat the argument for \(w=\Im v\).

Include in \(\mathcal D_v\) the points of \(\supp v\) that are star
centers, have multiple neighboring star centers, belong to
\(E_{\rm deg}\), fail the ordinary test for some choice of axes
when there is no star, or violate either of the two leaf bounds.
The count just proved and the ordinary counts imply the first
bound of \eqref{peel:partialout}. The sets defining the maxima
are disjoint, so \(\sum_z(b^*_z)^2\le\|b\|^2\). Counting at
most \(2d\) leaves per star, with both real and imaginary parts,
we obtain
\[
  \|P_{\mathcal D_v^c}v\|^2
   \le d^4\|f\|^2+2d\cdot 2\cdot25\sum_z(b^*_z)^2
   \le (d^4+100d^{15})\|f\|^2\le d^{18}\|f\|^2.
\]
All centers used for these tests are within \(10R+100\) of
\(\supp v\), and the walk bound uses only deterministic truncation.
\end{proof}

\subsection{Real coordinates and the support test}

Write \(\zeta=2d+\sigma e\), \(e\in I=[11/20,3/5]\), and
\(\mathcal H=(\lambda/\sigma)(H_{\lambda,\omega}-E)\) with
\(E=2d-\zeta/\lambda\) and \(\lambda\ge\exp(d^{100})\).
Recall that \(\mathcal J=\mathcal I\cup\mathcal T\). A site
\(u_0\in\mathcal T\) is one leaf of a component \(u_0,b_0,v_0\)
of three candidates with the middle site and other leaf both known
low. Let \(\mathcal U_0\) be the diagonal scaling by \(1/\lambda\)
on the known high sites outside \(\mathcal J\) and by one elsewhere.
Define
\begin{equation}\label{peel:coordinates}
 \mathcal U_1=I-\sum_{u_0\in\mathcal T}
                       \delta_{v_0}\delta_{u_0}^{\trp},\qquad
 \mathcal U=\mathcal U_0\mathcal U_1,\qquad
 \mathcal B_{\rm true}=\mathcal U^{\trp}\mathcal H\mathcal U .
\end{equation}
The shearing term \(N_1=\Id-\mathcal U_1\) has disjoint
initial and final coordinates and disjoint summands. Hence
\(N_1^2=0\), \(\|N_1\|\le1\) and
\(\mathcal U_1^{-1}=\Id+N_1\). Both norms are at most two.
The column \(\delta_{u_0}-\delta_{v_0}\) has opposite
coefficients on the two leaves, so the terms at the middle site
are \(-\lambda/\sigma+\lambda/\sigma=0\). Leaves from distinct
trimers cannot be adjacent. Thus no off-diagonal entry has
range greater than three, and
\[
 \mathcal B_{\rm true}=K+\diag(d_i),\qquad
 d_i=\frac{\lambda^2}{2\sigma}(1+X_i)\ \ (i\in\mathcal J),
 \qquad d_i=0\ \ (i\notin\mathcal J),
\]
where \(K\) uses no anchor signs. The restriction of
\(|K|\) to the anchor columns has row and column sums at most \(\ct d\).
Here and below absolute values of matrices in row estimates are entrywise.
Indeed each known high edge to an unscaled point has size \(1/\sigma\),
the bounded low diagonal is \(\zeta/\sigma\), and the disjoint
changes of leaf coordinates increase these bounds on sums by at most
four. The only unbounded off-diagonal entries are the edges of size
\(\lambda/\sigma\) between known low sites in the same candidate
component. Upon excluding these edges the entire off-diagonal matrix
has absolute row and column sums at most \(\ct d\).

We use the following convention for an initial permanent set \(U\).
Permanence concerns support in the real test. The numerical diagonal
on an installed anchor may still have terminal dissipation.
\begin{enumerate}[label=\textup{(\roman*)}]
\item All known high sites outside \(\mathcal J\) may be included.
      The anchor signs on \(U\cap\mathcal J\) have been read.
      Include the installed anchors and, for each installed three-site
      anchor, its opposite leaf in \(U_{\rm thin}\).
\item A pair of adjacent known low sites in a two-site component,
      and the fixed pair \(b_0,v_0\) of a component with anchor in
      \(\mathcal T\), may be included without a thin count. For a
      component of size two or three split by a high answer and
      having no remaining anchor, an isolated residual low site
      included in \(U\) is also included in \(U_{\rm thin}\).
      It is harmless to count all retained residual sites this way.
\item In a component of \(\mathcal B_{\ge4}\) the low sites can be
      included without a thin count. At this stage any such component
      meeting \(U\) at a low site must have size at most \(d^2\).
\end{enumerate}
For the numerical procedure we take any passive low block selected for
postponement as a whole, with no unbounded edge to its complement.
All its low coordinates are then omitted from \(U\). Even when the
initial decision concerns an entire candidate component, split its
postponed low sites into nearest-neighbor connected components of
true low sites. These are the indivisible blocks for restoration.
Known high sites separating them remain permanent.
The fixed pairs of the retained three-site anchors are kept throughout.

Set
\[
 V_U=\mathcal I\setminus\{x\in U:X_x=+1\},\qquad
 C_U=U_{\rm thin}\cup(U\cap L_-\cap\mathcal B_{\ge4}).
\]
The set \(C_U\) is known before the test. We require
\begin{equation}\label{peel:visible}
 \mathcal G(o,V_U)\quad\text{for all }o\in B_{10R+100}(C_U),
 \qquad B_j(F)=\bigcup_{x\in F}B_j(x).
\end{equation}
The requirements involve only the visible signs. The same \(V_U\)
can be used throughout a proof on a smaller support.

\begin{proposition}[Thin support with known passive sites]\label{peel:thin}
Under \eqref{peel:counts}, \eqref{peel:visible} and the component
rules above,
\begin{equation}\label{peel:realbound}
        \|z\|\le d^{18}\|\mathcal B_{\rm true}z\|
                                  \quad(\supp z\subset U).
\end{equation}
For an individual vector the component size bound is needed only
for components meeting its low support after \(\mathcal U_1\).
In \eqref{peel:visible} it suffices to check centers near the support
of the vector \(v\) defined in the proof.
\end{proposition}

\begin{proof}
For this proof only, assign the low value to every anchor outside
\(U\). This changes no column acting on \(z\). Write \(L'\) for
the resulting low set and \(Y=(L')^c\). Now \(V_U=\mathcal I\cap L'\).
Set
\[
 w=\mathcal U_1z,\quad \xi=w_{L'},\quad
 F=\mathcal U_0\mathcal H\mathcal U_0 w,\quad
 Q=\lambda(\mathcal U_0)_{YY},\quad
 M_-= (A_{\adj})_{L'L'} .
\]
The matrix \(Q\) has diagonal entries \(1\) at known high
nonanchors and \(\lambda\) at high anchors. In particular
\(\|Q^{-1}\|\le1\). Write \(A_{FG}\) for the blocks of
\(A_{\adj}\) and \(D_Y=\Id-A_{YY}/\lambda+\zeta\Id/\lambda^2\).
The scaled equations, in their actual order of multiplication, are
\[
 \begin{aligned}
  \sigma F_Y&=Q D_Y Qw_Y-Q A_{YL'}\xi,\\
  \sigma F_{L'}&=(\zeta\Id-\lambda M_-)\xi-A_{L'Y}Qw_Y .
 \end{aligned}
\]
Since \(\|\Id-D_Y\|\le3d/\lambda\), we have
\(\|D_Y^{-1}\|\le2\) and
\(\|D_Y^{-1}-\Id\|\le6d/\lambda\). It follows that
\[
 Qw_Y=D_Y^{-1}(A_{YL'}\xi+\sigma Q^{-1}F_Y),\qquad
 \|w_Y\|\le4d\|\xi\|+2\sigma\|F\|.
\]
After substitution the contribution from the identity part of
\(D_Y^{-1}\) uses
\[
 A_{L'Y}A_{YL'}=(A_{\adj}^2)_{L'L'}-M_-^2
    =2d\Id+A'_2-M_-^2,\qquad A'_2=(A_2)_{L'L'}.
\]
In particular the \(2d\Id\) cancels the constant part of
\(\zeta\Id\). We claim
\begin{equation}\label{peel:loweq}
 \begin{aligned}
 g_0&=\left(eI+\frac{M_-^2-\lambda M_-}{\sigma}
                              -\frac{A'_2}{\sigma}\right)\xi,\\
 \|g_0\|&\le6d\|F\|+\frac{32d^3}{\lambda\sigma}\|\xi\|,\qquad
 \|M_-\xi\|\le\frac{\ct d^2}{\lambda}(\|g_0\|+\|\xi\|).
 \end{aligned}
\end{equation}
Indeed the exact right hand side is
\[
 g_0=F_{L'}+A_{L'Y}D_Y^{-1}Q^{-1}F_Y
      +\sigma^{-1}A_{L'Y}(D_Y^{-1}-\Id)A_{YL'}\xi .
\]
The first two terms have combined norm at most \((1+4d)\|F\|\)
and the third at most \(24d^3\|\xi\|/(\lambda\sigma)\).
Finally
\[
 \lambda\|M_-\xi\|
 \le \sigma\|g_0\|+(\sigma+4d^2+4d^2)\|\xi\|,
\]
which proves the second estimate in \eqref{peel:loweq}.

Extend \(\xi\) by zero and put
\(v=P_{\mathcal B_{\ge4}\cup U_{\rm thin}}\xi\).
Then
\begin{equation}\label{peel:discard}
                    \|\xi-v\|\le 2\|M_-\xi\|.
\end{equation}
On a two-point component the adjacency interchanges coordinates.
For a three-point low path with coordinates \((s,t,u)\) on the
two leaves and middle site in path order,
\[
  M_-(s,t,u)^\trp=(t,s+u,t)^\trp,\qquad
  \|M_-(s,t,u)^\trp\|^2=2|t|^2+|s+u|^2.
\]
When the anchor is uninstalled, \(s=0\) in \(w\), and both
remaining coordinates are controlled by this expression. At an
installed low anchor both leaves have been retained. At an
installed high anchor the remaining two sites form a pair.
Every isolated low coordinate with possibly nonzero input has
been retained. Summing the squared bounds on disjoint components
proves \eqref{peel:discard}.

On each \(y\in V_U\), the row of \(M_-\) vanishes. Thus
\eqref{peel:row} holds with
\[
 f=|g_0|+|e|\,|\xi-v|+\sigma^{-1} A_2|\xi-v|,\qquad
 \|f\|\le\|g_0\|+\ct d^2\|M_-\xi\|
\]
with zero extensions as needed. Its geometric hypotheses follow
from \(\supp v\subset C_U\). The short count in
Lemma~\ref{peel:partial} gives \(\mathcal D_v\) with
\[
\begin{aligned}
 \|P_{\mathcal D_v^c}\xi\|
 &\le d^9\|f\|+2\|M_-\xi\|\\
 &\le d^9\|g_0\|+\ct d^{13}\lambda^{-1}(\|g_0\|+\|\xi\|)\\
 &\le \big(6d^{10}+\ct d^{14}/\lambda\big)\|F\|
          +\ct d^{13}\lambda^{-1}\|\xi\|.
\end{aligned}
\]
For large \(d\) this implies
\[
       \|P_{\mathcal D_v^c}\xi\|
           \le d^{11}\|F\|+d^{16}\lambda^{-1}\|\xi\|.
\]

\paragraph{The remaining coordinates.}
Let \(\Pi\) be the orthogonal projection onto \(\ker M_-\).
Every low component meeting \(\supp \xi\) has size at most \(d^2\).
The product in absolute value of the nonzero eigenvalues of its
adjacency is at least one, by the first nonzero coefficient of its
integer characteristic polynomial. Each absolute eigenvalue is
at most \(2d\). It follows from \eqref{peel:loweq} that
\[
 \|(I-\Pi)\xi\|\le(2d)^{d^2}\|M_-\xi\|
           \le \exp(-d^{10})(\|\xi\|+\|F\|).
\]
By the short count and the entry bound two,
\[
  \sigma^{-1}\|P_{\mathcal D_v}A'_2 P_{\mathcal D_v}\|
                  \le\ct k/\sigma=O(d^{-.035}).
\]
Use the full component projection in the exact identity
\[
 e\|\Pi\xi\|^2=\langle\Pi\xi,g_0\rangle+
                        \sigma^{-1}\langle\Pi\xi,A'_2\xi\rangle.
\]
Set \(\epsilon=\exp(-d^{10})\). When \(\|F\|\le\|\xi\|\)
we have \(\|(I-\Pi)\xi\|\le2\epsilon\|\xi\|\). To estimate
the last term, write \(P=P_{\mathcal D_v}\) and split
\(A'_2=PA'_2P+(\Id-P)A'_2+PA'_2(\Id-P)\).
By \(\|A'_2\|\le4d^2\) and the short count,
\[
\begin{aligned}
 \frac{|\langle\Pi\xi,A'_2\xi\rangle|}{\sigma}
 &\le\frac{8d^2\epsilon+\ct k}{\sigma}\|\xi\|^2+
    \frac{8d^2}{\sigma}\|P_{\mathcal D_v^c}\xi\|\|\xi\|,\\
 \frac{11}{20}(1-4\epsilon^2)\|\xi\|^2
 &\le \left(6d+\frac{8d^{13}}{\sigma}\right)\|F\|\|\xi\|\\
 &\quad+\left(\frac{8d^2\epsilon+\ct k}{\sigma}
          +\frac{32d^3+8d^{18}}{\lambda\sigma}\right)\|\xi\|^2.
\end{aligned}
\]
The last coefficient is \(O(d^{-.035})+O(d^{18}\mathrm e^{-d^{10}})\).
It is less than \(1/10\) for sufficiently large \(d\).
We deduce \(\|\xi\|\le d^{15}\|F\|\), which holds also when
\(\|F\|>\|\xi\|\). The high equations yield
\(\|w\|\le(1+4d)\|\xi\|+2\sigma\|F\|\le d^{17}\|F\|\).
Since \(\mathcal B_{\rm true}z=\mathcal U_1^\trp F\), we conclude
\[
 \|z\|\le 2\|w\|\le4d^{17}\|\mathcal B_{\rm true}z\|
       \le d^{18}\|\mathcal B_{\rm true}z\|.\qedhere
\]
\end{proof}

\subsection{Initial postponements and local tests}\label{peel:init}

The following choice of starting support works without a simultaneous
good event on the entire torus. Use the preliminary disclosures of
raw conflicts at the anchors, so any two still unrevealed high
singletons have graph distance greater than \(40\). Indeed a pair
at distance at most \(40\) carrying raw labels at any two times
would have been disclosed as a conflict. Let \(V_{\rm in}\) be
all singleton candidates except those already disclosed high at
this step. Put
\[
       F_{\rm in}=\{o:\mathcal G^+(o,V_{\rm in})\text{ fails}\}.
\]
These are observable sets. Include the known high sites, the
intact low pairs and the fixed pairs of the retained three-site
anchors. For a component of \(\mathcal B_{\ge4}\) postpone all its
low sites if the component has size greater than \(d^2\) or if a center
within \(10R+100\) of one of its low sites belongs to \(F_{\rm in}\).
Otherwise include all its low sites.
Residual low sites charged to a thin class may initially be left
out. Let \(D_{\rm p}\) be the union of the postponed passive low
blocks, including any postponed residual blocks, and let \(A_{\rm p}\)
be their internal nearest-neighbor adjacency, extended by zero.
The corresponding change to the real matrix, before the anchor
diagonals are added, is
\[
 K\longmapsto K+\frac{\lambda}{\sigma} A_{\rm p}
                 -\ii T_0 P_{D_{\rm p}}.
\]
The signs on these blocks are known. All deleted edges were
internal, with original coefficient \(-\lambda/\sigma\). At
installation of a whole block \(D'\subseteq D_{\rm p}\) its
contribution to the displayed change is reversed.

For the initial geometric choice just made, a fixed site in a
postponed large component is either in a candidate component of
size greater than \(d^2\) or is at distance at most \(d^2+10R+100\)
from a center of \(F^{\rm mask}\). For any \(r\ge1\),
\begin{equation}\label{peel:animal}
 \PP\{\text{a candidate component at }x\text{ has size at least }r\}
                       \le p_*(\ct d p_*)^{r-1}.
\end{equation}
The event in \eqref{peel:animal} implies occupancy of a connected
set of exactly \(r\) sites through \(x\), counted by at most
\((8d)^{r-1}\) ordered trees with directions. The bound remains
valid with \(p_*\) replaced by \(2p\) for independent inclusions of
that density. For \(b=d^2+10R+100\), \(|B_b|\le(2b+1)^d\).
Consequently the probability of geometric postponement at a
specified site is bounded by
\[
 \begin{aligned}
 p_*(8dp_*)^{d^2}+|B_b|\exp(-d^{1.002})
 &\le(16d^{-.30})^{d^2}+\exp\big(\ct d\log d-d^{1.002}\big)\\
 &\le\exp(-d^{1.001}).
 \end{aligned}
\]
This estimate concerns the geometric choice
alone. Further vetoes caused by the thin counts require separate
count estimates.

\begin{corollary}[A base support retained for later comparisons]\label{peel:history}
Use the preceding geometric choice. Initially postpone residual
low sites that are within \(10R+110\) of \(F_{\rm in}\), keeping
each passive block indivisible. Withhold the anchors within
\(10R+110\) of \(F_{\rm in}\) from initial and ordinary installation
in this base support, freezing any that would otherwise remain
active. They can still be installed by a later protection, whose
additions are not counted in the base support. Outside these
neighborhoods add any thin installations satisfying
\eqref{peel:counts}, charging both leaves whenever appropriate.
At any time the base support alone satisfies \eqref{peel:realbound}.
The additional initial losses in this rule are covered by the
\((10R+114)\)-neighborhood of the centers of \(F^{\rm mask}\).
\end{corollary}

\begin{proof}
Each center outside \(F_{\rm in}\) passes the stronger row test
on \(V_{\rm in}\). In passing to \(\mathcal I\cap L_-\), at most
one row at any \(x\) is lost, since \(S_2(x)\) has diameter four
and the unrevealed high singletons are separated. Thus the ordinary
test \(\mathcal G(o,\mathcal I\cap L_-)\) holds there, for every
assignment in that test. Any visible set \(V_U\) is larger.
Each newly charged site is within two steps of the corresponding
anchor or belongs to a retained residual component. Consequently
every required center in \eqref{peel:visible} lies outside
\(F_{\rm in}\). Apply Proposition~\ref{peel:thin}. Finally
\(V_{\rm in}\supseteq\mathcal I\cap L_-\) gives the claimed
domination by the events in Corollary~\ref{dark:visible}.
\end{proof}

For each failing count ball at initialization one can reject
the new items charged in that ball. Subsequent tests on one
proposal at a time can simply veto the proposal. An answer at
a rejected site stays known and that site need not be installed.

\paragraph{A local form of the estimate.}
For \(s'\) a positive integer and \(h'>0\), denote by
\(\mathcal O(U,x,s',h')\) the condition that every \(z\) supported
on \(U\) satisfies
\begin{equation}\label{admit:obs}
 |z_x|\le \mathrm{e}^{-h'}\max_{B_{s'}(x)}|z|
            +\mathrm{e}^{32h'}\max_{B_{s'}(x)}|\mathcal B_{\rm true}z|.
\end{equation}
Only the support within \(B_{s'+3}(x)\) and the true signs of its
installed anchors in \(B_{s'}(x)\) enter, given the initial geometry
and the passive signs. This follows from the range-three property
and the diagonal dependence on anchor signs. The test persists
under shrinking the support. For measurability one may test only
vectors on these finitely many coordinates with rational real
and imaginary parts, by continuity of both sides.

Use the graph of all pairs at positive lattice distance at most three.
For the present paragraph only, give cost zero to the nearest-neighbor
edges internal to candidate components of size at most \(d^2\), and
cost one to all other edges. Write \(r_0\) for the resulting path
pseudometric. Between paid edges a path can move freely in at most
one such component, giving
\begin{equation}\label{peel:metric}
 d_1(x,y)\le 4d^2(r_0(x,y)+1).
\end{equation}
On a thin support as above any edge of size \(\lambda/\sigma\)
with nonzero input is free, even when the true operator includes
strong edges deleted in the numerical state.

\begin{lemma}[Localization of the real test]\label{peel:local}
Let
\[
 s_\dagger=\lceil d^{100}\rceil,\qquad h_\dagger=10^5d\log d .
\]
The thin support hypotheses imply \(\mathcal O(U,x,s',h')\)
whenever
\begin{equation}\label{peel:window}
 s'\ge s_\dagger,\qquad
 \log(2+d^{21})+\log |B_{s'}|\le h'/10,\qquad
 h'\le d^{33}\log s'.
\end{equation}
In particular these inequalities hold at
\((s_\dagger,h_\dagger)\).
It suffices that the hypotheses hold locally on
\(B_{s'+10R+2L+200}(x)\), with counts checked on the charged
sites in that ball and component sizes checked for components
meeting \(B_{s'}(x)\) on a permitted low coordinate.
\end{lemma}

\begin{proof}
Set \(\alpha=d^{-24}\), \(J_0=\lfloor s'/(10d^2)\rfloor\) and
\[
 \psi(y)=\exp(-\alpha r_0(x,y))\ind_{\{r_0(x,y)\le J_0\}} .
\]
The support of \(\psi\) and its three-step neighborhood are in
\(B_{s'}(x)\) by \eqref{peel:metric}. The vector \(\psi z\)
satisfies the hypotheses needed for \eqref{peel:realbound} even
in the local version. In that case one can restrict all charged
sites to the enlarged ball, since the two leaves differ by two
lattice steps. One can also include all its relevant known high
and fixed pair coordinates. Missing anchor sites have zero input,
so replacing their signs by low values changes no relevant column.
The local visible tests only improve when omitted anchor signs are
replaced this way.
On edges internal to the cutoff the weight changes by at most
\(2\alpha\) times the input weight, and on boundary edges by at most
\(\exp(-\alpha J_0)\). A strong edge either has zero input or has
constant weight. Thus
\[
 \|[\mathcal B_{\rm true},\psi]z\|
    \le \ct d\alpha\|\psi z\|+
       \ct d \mathrm{e}^{-\alpha J_0}|B_{s'}|^{1/2}\max_{B_{s'}(x)}|z|.
\]
Indeed the absolute row and column sums of the nonconstant
part of the commutator, after removal of the weight at the input,
are \(O(d\alpha)\) on internal edges. Boundary edges are estimated
with the unweighted row and column sums \(O(d)\).
By \eqref{peel:realbound},
\[
\begin{aligned}
 \|\psi z\|&\le d^{18}(\|\psi\mathcal B_{\rm true}z\|
                      +\|[\mathcal B_{\rm true},\psi]z\|),\\
 \ct d^{19}\alpha&=\ct d^{-5}<1/2 .
\end{aligned}
\]
Since \(\psi(x)=1\), the resulting upper bound for \(|z_x|\) is
\[
 2d^{18}|B_{s'}|^{1/2}
 \left(\max_{B_{s'}(x)}|\mathcal B_{\rm true}z|
                  +\ct d \mathrm{e}^{-\alpha J_0}\max_{B_{s'}(x)}|z|\right).
\]
The function \(s/\log s\) is increasing here. Uniformly for
\(s'\ge d^{100}\),
\[
 \frac{\alpha J_0}{d^{33}\log s'}
 \ge \frac{s'}{20d^{59}\log s'}
 \ge\frac{d^{41}}{2000\log d}.
\]
Thus \(\alpha J_0\ge2h'\), whereas
\(\log(2\ct d^{19}|B_{s'}|^{1/2})\le h'/10\) by
\eqref{peel:window} for large \(d\). These two comparisons prove
\eqref{admit:obs}. At \(s'=s_\dagger\) one may use
\(\log|B_{s'}|\le d\log(2s'+1)\le102d\log d\) to verify the
window with \(h'=h_\dagger\).
\end{proof}

\subsection{A short candidate test}

Use \(R_0\) in \eqref{peel:radii}. In the next lemma all directions
are positive coordinate directions and an axis of a displacement is
one on which the displacement is nonzero.

\begin{lemma}\label{goodobs:geometry}
At \(x\) perform the following test. For each set \(W_x\) of at most
\(R_0\) axes there are at least \(D/10\) singletons
\(y=x+\alpha+\beta\in\mathcal I\) on two distinct axes outside
\(W_x\) such that every \(u\in(S_2(y)\cap S)\setminus\{x\}\) satisfies
\[
  u\in S_4(x)\setminus\mathcal B_{\ge4},\qquad
              \mathrm{ax}(u-x)\cap W_x=\varnothing .
\]
This test only uses \(S\) in \(B_7(x)\). For every fixed \(M>0\) its
failure probability is at most \(d^{-M}\) for all sufficiently large \(d\).
\end{lemma}

\begin{proof}
Fix \(M\), allowing an additional \(R_0+10\) in all polynomial
exponents to sum over \(\sum_{j\le R_0}\binom dj\) forbidden sets.
Expose first the parity opposite to \(x\), with information
\(\mathscr A\). For \(j=1,3\) the corresponding counts \(N_j\) in
\(S_j(x)\) have means at most \(\ct d^{j-1.30}\). Hence
\[
 \PP(N_1>d^{.1})+\PP(N_3>d^{1.8})
 \le (\ct d^{-.4})^{d^{.1}}+(\ct d^{-.1})^{d^{1.8}}.
\]
On the complementary event the set \(Y\) of possible outputs
avoiding \(W_x\) and having no candidate neighbor satisfies
\[
 |Y|\ge\binom{d-|W_x|}2-2d N_1-3N_3\ge(1/2-o(1))d^2.
\]
The subtractions count the first or last unit steps of shortest
paths. Thus conditionally on \(\mathscr A\) the count
\(|Y\cap\mathcal I|\) has law \(\operatorname{Bin}(|Y|,p_*)\)
with conditional mean at least \(5D/12\) for large \(d\).
The lower tail at \(D/3\) is at most \(\mathrm e^{-cD}\).

We now use unconditional estimates to exclude three obstructions.
For each \(u\ne x\) within four steps, \(S_2(u)\cap S_2(x)\) has
size \(O(d)\) and its occupied count is at most a constant \(C_M\)
with the required accuracy, simultaneously for all such \(u\).
Indeed its mean is \(O(d^{-.30})\), so one may take a sufficiently
large fixed cutoff. For a pair comprising one of the outputs \(y\)
and a candidate \(u\in S_2(x)\cap S_2(y)\), both endpoints are in
\(S_2(x)\). The preceding count bounds the incidences at either
endpoint. The sum of the occupancy probabilities of the possible
pairs is \(O(d^3p_*^2)=O(d^{.40})\). For the second obstruction take
\(u\in S_4(x)\cap S_2(y)\) using at least one forbidden axis.
There are \(O_{R_0}(d)\) such positions per allowed \(y\), since
one of the two steps after \(y\) must use a forbidden axis.
Their occupied counts per \(y\) are again bounded by a constant with
the required accuracy. Each such \(u\) can affect at most six outputs
by shortest paths. The sum for the second family of pairs is again
\(O_{R_0}(d^{.40})\).

The third obstruction is \(u\in S_4(x)\cap S_2(y)\cap\mathcal B_{\ge4}\).
With the required accuracy the size of each candidate component
meeting \(B_4(x)\) is bounded by a constant, by \eqref{peel:animal}.
Each such component affects at most a constant number of outputs.
Use a witness made of the singleton position and a connected
four-site set through \(u\) disjoint from it. The sum of the
probabilities that all five sites of a witness are occupied is at most
\[
  \ct d^2\cdot d^2\cdot(8d)^3p_*^5=O(d^{7-6.50})
      =O(d^{.50}).
\]
Here the choices specify \(y\), then \(u\), then a rooted tree
through \(u\). For either of the first two obstructions, bounded
incidence at each endpoint gives a matching of size at least
\(c_M D\) if \(D/20\) rows are lost. For the third obstruction
assign each lost row to one of its blocking components. Choose
one assigned row from each nonempty class. A component
of size at most \(C_M\) affects at most \(6C_M\) rows and none
of its vertices is a singleton. Thus the same number of pairwise
disjoint witnesses is available after decreasing \(c_M\).

For \(h=\lfloor c_M D\rfloor\), sum first over ordered disjoint
witnesses and divide by \(h!\). Independence on their disjoint
site sets and then removal of the disjointness constraint in
the sum of products give
\[
 \frac1{h!}\sum_{\text{disjoint }(E_1,\ldots,E_h)}
    p_*^{|\cup_j E_j|}
 \le\frac1{h!}\left(\sum_E p_*^{|E|}\right)^h
 \le\left(\frac{\ct_{R_0}d^{.50}}h\right)^h
 \le(\ct_{M,R_0}d^{-.20})^h .
\]
This argument uses the unconditional product law. In particular
we have not conditioned on the number of available singletons or
on the component size bound. At least \(D/3-3D/20>D/10\)
outputs survive. The component size cutoff was used
only in estimating the probability. Membership in
\(\mathcal B_{\ge4}\) is tested by a four-site witness.
\end{proof}

\subsection{Geometry of the directed cut}

We use the notation of \eqref{sds:scales} and \eqref{sds:physical}.
All balls in this subsection use the lattice graph distance. Set
\(\varsigma=10^{-3}\). For an anchor \(x\in\mathcal J\), let \(P_x\)
be its candidate component and put \(h_x(w)=\dist(w,P_x)\).
The vectors attached to the anchors are
\[
 a_i=\delta_i\quad(i\in\mathcal I),\qquad
 a_u=\delta_u-\delta_v\quad(u\in\mathcal T,\ P_u=\{u,z,v\}),
\]
where \(z\) is the middle site. Write \(\mathcal B_{\ge4}\)
for the union of the candidate components of size at least four.
Use \(\mathcal B_*\) for the passive low sites left after taking
out the high sites, the low dimer blocks and the two satellite
coordinates \(z,v\) of each eligible triple. A passive dimer inside
a larger candidate component can also be left in \(\mathcal B_*\).
Locally we require \(\mathcal B_*\subseteq\mathcal B_{\ge4}\).
This excludes, for instance, a fixed low site left by a reversal
in a two-site candidate component. Such a site must be included
among the installation exceptions. Set \(a_j=\delta_j\) for
\(j\in\mathcal B_*\).

We use the following notation for the real rows indexed by anchors.
\begin{equation}\label{cutrow:leading}
 K^\flat_{ij}=e r_i\ind_{\{i=j\}}-a_i^\trp L_2 a_j
       \quad (i,j\in\mathcal J),\qquad
 R^\flat_{ib}=-a_i^\trp L_2\delta_b
       \quad (i\in\mathcal J,\ b\in\mathcal B_*).
\end{equation}
They give the leading rows after eliminating the high sites and the
dimer blocks. To see the normalization, let \(M\) be nearest-neighbor
adjacency on the anchors and the known low sites, in the original
site coordinates, with the anchors counted as low. The high-site
Schur complement at scale \(\lambda/\sigma\), before the anchor
potentials, is
\[
 e\Id-L_2\big|_{\rm low}-(\lambda M-M^2)/\sigma+E_\lambda,
 \qquad \|E_\lambda\|_{\rm rc}\le \ct d^3/(\lambda\sigma).
\]
Here \(\|\cdot\|_{\rm rc}\) is the larger of the maximum absolute
row and column sums. Indeed, for the high block \(Y\) and
\(D_Y=\Id-A_{YY}/\lambda+\zeta\Id/\lambda^2\) as above, the exact
error on the low set \(L'\) is
\[
 E_\lambda=-\sigma^{-1}A_{L'Y}(D_Y^{-1}-\Id)A_{YL'},\qquad
 \|E_\lambda\|_{\rm rc}
 \le \sigma^{-1}(2d)^2\frac{3d/\lambda}{1-3d/\lambda}.
\]
At every anchor \(M a_i=0\). In the changed basis the block on
the removed dimers, including the two remaining coordinates
of each eligible triple, is
\(-(\lambda/\sigma)J_2+E_2\), where \(J_2\) is a direct sum
of exchanges and \(\|E_2\|_{\rm rc}\le\ct d^2/\sigma\).
As \(J_2^2=\Id\),
\[
 \|(-(\lambda/\sigma)J_2+E_2)^{-1}\|_{\rm rc}
 \le\frac{\sigma}{\lambda}
    (1-\ct d^2/\lambda)^{-1}\le 2\sigma/\lambda .
\]
The two coupling blocks have row and column sums \(O(d^2/\sigma)\).
Their Schur correction consequently costs at most
\(\ct(d^2/\sigma)^2\sigma/\lambda=O(d^4/(\lambda\sigma))\).
In particular \(K^\flat_{uu}=2e+2(A_{\adj}^2)_{uv}/\sigma\).
The true potential variation on \(u\) is still \(2a=\lambda^2/\sigma\).
These estimates describe the real leading rows. We state the errors
needed after multiplication by the current inverse separately below.

An arrow from \(x\) may go to a singleton \(y\in\mathcal I\) of
the form \(x+\epsilon_1 e_j+\epsilon_2 e_k\), where \(j\ne k\),
\(\epsilon_1,\epsilon_2\in\{-1,1\}\), and the two axes avoid the
arms of \(P_x\). Such a row entry is \(-2/\sigma\). For a triple
the other leaf is then at distance four from \(y\). This restriction
matters. For example, for leaves \(e_1,e_2\) with center \(0\),
the singleton at \(e_1+e_2+e_3\) would give zero coupling.

\paragraph{Local geometry.}
We give tests at a specified anchor \(x\). In this paragraph the
variable \(b'\) denotes a site and has no relation to the potential
parameter \(b\). Put
\[
 B(x)=\{b'\in\mathcal B_*:R^\flat_{xb'}\ne0\},\qquad
 H_x=\mathcal N_x .
\]
Thus \(h_x(b')=2\) for \(b'\in B(x)\). A site \(v\) in layer \(j\)
is a parent of a site \(w\) in layer \(j+2\) if both are candidates
outside \(P_x\) and \(|v-w|_1=2\). A step to a child is called
good if the child is a singleton and has exactly one parent. We
require the following conditions, with fixed positive constants
\(c_1,C_1\).
\begin{enumerate}[label=\textup{(\alph*)},ref=\thesubsection\textup{(\alph*)}]
\item\label{cutrow:geo1}
For \(v\in B_{16}(x)\) the number of candidates at distance two
is at most \(C_1D\) and the number among them in
\(\mathcal B_{\ge4}\) is at most \(d^\varsigma\).
\item\label{cutrow:geo2}
For each \(b'\in B(x)\) there is a set \(Y_{x,b'}\) of at least
\(c_1D\) singletons \(w\), reached by a good two-axis step from
\(b'\) to layer four, with
\[
 \{z\in\mathcal B_{\ge4}: |z-w|_1=2\}=\{b'\}.
\]
\item\label{cutrow:geo3}
For \(w\) in one of these sets, all the candidate two-step
neighbors except \(b'\) and the good children in layer six number
at most \(C_1d^{.40}\). The matrix of the discarded incidences,
with rows \(w\) and columns these exceptional sites, has norm
at most \(C_1d^{.20+\varsigma}\).
\end{enumerate}

\begin{lemma}\label{lem:cutrow-geometry}
At a specified anchor the tests \ref{cutrow:geo1}--\ref{cutrow:geo3}
have arbitrary polynomial accuracy. They use the candidate field
only in \(B_{24}(x)\). The assertion is made for all possible
\(B(x)\subseteq\mathcal B_{\ge4}\) of the indicated form.
\end{lemma}

\begin{proof}
Fix a source shape \(E\) through \(x\), of size one or three.
With \(\partial E=N(E)\setminus E\), its probability of being
an exact candidate component satisfies
\[
  p_*^{|E|}(1-p_*)^{|\partial E|}
       \ge p^3(1-2p)^{6d}\ge \tfrac12 d^{-3.9}.
\]
We may therefore prove the estimates before conditioning and
increase the required polynomial exponent by four. There are
\(O(d^2)\) shapes and orientations at \(x\), and polynomially
many sites in each fixed ball. We will use the tests for every
eligible \(b'\) simultaneously, so no summation over subsets
\(B(x)\) is needed.

The upper bound on candidates in a two-step sphere follows from a
binomial tail bound. For fixed failure exponent, with that accuracy
every nearest-neighbor candidate component meeting the local ball
has bounded size. Indeed the probability of an occupied tree with \(k\)
vertices through a specified root is at most
\(p_*(8dp_*)^{k-1}\) by \eqref{peel:animal}. For a target
failure bound \(d^{-M}\), take \(k\) large enough to pay for
the volume and the conditioning just described. On this size
event more than \(d^\varsigma\) sites from large components in
a two-step sphere force \(l=\lfloor d^\varsigma/k\rfloor\)
disjoint four-site witnesses, one per component. The computation
in Lemma~\ref{goodobs:geometry} gives
\[
 \frac{(\ct d^2(8d)^3p_*^4)^l}{l!}
       \le \frac{(\ct_1d^{5-5.20})^l}{l!}
       =o(d^{-M})
\]
for fixed \(M,k\). This proves \ref{cutrow:geo1} without
including a component size bound in the local test.

We record further counts for the layers about \(P_x\). The
candidate mask at \(P_x\) itself is omitted when counting parents.
At any fixed layer the geometric number of parents is bounded
by a constant, by taking the two steps toward a nearest site of
\(P_x\). For any site, two-step neighbors for which the absolute
height change is less than two have \(O(d)\) possibilities. Indeed
two steps on axes outside the union of the supports of the
displacements to the at most three sites of \(P_x\) increase the
distance to every one of them by two. Thus the number of occupied
neighbors with absolute height change less than two is bounded by
a constant with any prescribed polynomial accuracy, both in rows
and in columns.

For a fixed parent, the possible other parents sharing a child
are at distance two or four in the same layer. The numbers of
geometric possibilities are \(O(d)\) and \(O(d^2)\), respectively.
For the second count, at least two of the four steps must decrease
distance to a site of \(P_x\) nearest the other parent. The
displacement of the starting parent from this site has bounded
support. Equivalently, in a shortest four-step path the two
decreasing steps use only this support. The expected counts of
occupied competing parents are \(O(d^{-.30})\) and \(O(D)\),
respectively, so the upper tails give bounds \(O_M(1)\) and
\(O(D)\) with the required accuracy. Given the candidate
indicators on this layer, the union of possible shared children
has cardinality at most
\[
       \ct d\cdot O_M(1)+6\cdot O(D)=O_M(d+D)
\]
by the sphere intersection counts in Proposition~\ref{dark:local}.
The child layer is disjoint from this layer. The probability of
\(s\) or more occupied shared children is conditionally at most
\((\ct_M(d+D)p_*/s)^s\le(\ct'_M d^{-.30}/s)^s\).
Choosing \(s\) sufficiently large proves the desired constant
bound with arbitrary polynomial accuracy.

It remains to estimate the children that are not singletons.
Expose the parity class of a given parent, denoting the resulting
information by \(\mathscr A\). On the good counts for this
parity there are at most \(C_1' D\) occupied children. For a site
\(z\) of the opposite parity let \(m_z\) count the occupied
children adjacent to it. Since each \(m_z\) is bounded above by
a binomial count of mean \(2dp_*=O(d^{-.30})\), we may require
\(\max_z m_z\le C_M\) with arbitrary polynomial accuracy. The
number of nonsingleton children is at most
\(Z=\sum_z m_z\ind_{\{z\in S\}}\). Conditional independence gives
\[
 \begin{aligned}
  \mu=\E(Z\mid\mathscr A)
    &=p_*\sum_z m_z\le 2dp_* C_1'D\le C_2 d^{.40},\\
  \Var(Z\mid\mathscr A)
    &=p_*(1-p_*)\sum_z m_z^2\le C_M\mu,\\
  \PP(Z\ge 2C_2d^{.40}\mid\mathscr A)
    &\le\exp\left(-\frac{(C_2d^{.40})^2}
      {2(C_M C_2d^{.40}+ C_M C_2d^{.40}/3)}\right).
 \end{aligned}
\]
The last line is Bernstein's inequality. The constant \(C_2\) is
independent of \(M\). For any selected row \(w\) its only inward
parent is \(b'\). Its other exceptional incidences consist of
steps with height change of absolute value less than two, shared
children, and nonsingleton children. The first class has bounded
column counts by the same height argument. The last two classes
have bounded column counts by the geometric bound on parents.
Thus their combined incidence matrix \(D_{\rm exc}\) satisfies
\[
  \|D_{\rm exc}\|^2\le
  \max_w\sum_z(D_{\rm exc})_{wz}
      \max_z\sum_w(D_{\rm exc})_{wz}
  \le (2C_2 d^{.40}+\ct_M)\ct_M.
\]
Absorbing the fixed constants in \(d^{2\varsigma}\) proves
\ref{cutrow:geo3} with \(C_1\) chosen independently of \(M\).

For each possible \(b'\), there are at least \(cD\) occupied
two-axis children, by a binomial lower tail bound. We may use
only axes avoiding the supports relative to \(P_x\). The preceding
counts discard \(o(D)\) of them. To see the cost of the privacy
test, a blocked singleton \(w\) has a site \(z\ne b'\) at distance
two that belongs to a candidate component of size at least four.
For a fixed \(z\) the number of such occupied \(w\)'s is bounded
with arbitrary polynomial accuracy by the common-neighbor count
and a binomial upper tail bound. We use again the component size
estimate in the local ball. Assign each blocked singleton to one
blocking component and retain the first singleton in each nonempty
class. A family of \(l\) blocked singletons therefore supplies
at least \(l/\ct_M\) disjoint witnesses, each a
singleton and a four-point connected set containing \(z\).
The singleton sites cannot belong to any of the four-point sets.
The sum of single-witness probabilities is at most
\(\ct d^4(8d)^3p_*^5=O(d^{.50})\). Thus for
\(l=\lceil d^{.60}\rceil\) and \(s=\lfloor l/\ct_M\rfloor\)
the cost of this many blocked singletons on the count events is
\[
    \frac{(\ct d^{.50})^s}{s!}
    \le(\ct'_M d^{-.10})^s .
\]
The total losses are bounded by
\(\ct_M+\ct d^{.40}+d^{.60}=o(d^{.70})\), leaving \(c_1 D\)
rows as in \ref{cutrow:geo2}. A four-point witness extends from
its root by at most three steps. All required tests therefore
use only \(B_{24}(x)\).
\end{proof}

\subsection{Local candidate tests and directed paths}\label{cut:initial}

Use \(R\) from \eqref{peel:radii}. Fix
\[
 k_{\mathrm{gr}}=10^5,\quad a_{\mathrm{bl}}=201,\quad
 r_{\mathrm{cut}}=10^5,\quad n_{\mathrm{ax}}=\lfloor d^{3/4}\rfloor .
\]
Partition the axes as evenly as possible into \(k_{\mathrm{gr}}\)
groups and each group into \(a_{\mathrm{bl}}\) blocks. All partitions
used below are deterministic. Balls \(B_j\) and spheres \(S_j\)
in this subsection are in lattice graph distance. Throughout the
local arguments we take \(N\) even and sufficiently large that all
the fixed balls lift to \(\Z^d\). In particular we may require
\(N>10^4(R+R_A+R_D)^2\). A two-axis step uses a pair of distinct
axes and a signed unit step on each. Put \(\alpha=1/20\).

We specify the tests defining a set \(\mathfrak B\) of bad centers.
They also apply to centers outside the candidate field \(S\).
\begin{enumerate}[label=\textup{(\roman*)},ref=\thesubsection\textup{(\roman*)}]
\item\label{colors:local}
At \(w\) at least \(D/2\) two-axis steps lead to singletons in
\(\mathcal I\). The number of sites of \(S\) in \(S_2(w)\) is at
most \(10D\). On any prescribed signed first axis, at most
\(D^\alpha\) choices of a second signed unit step lead to a candidate.
There are at most \(D^\alpha\) candidates in the set
\(\{w\pm2\delta_j:1\le j\le d\}\), where \(\delta_j\) denotes
a coordinate vector.
The last three upper bounds are required throughout \(B_{148}(w)\).
Also require
\[
 \max_{v\in B_2(w)}|B_1(v)\cap S|\le D^\alpha,\qquad
 \max_g |\{z\in S_2(w)\cap S:z+g\in S\}|\le D^\alpha,
\]
where \(g\) runs over the two-axis increments.
The preliminary observations must give
\(\,|C_{\rm site}\cap B_2(w)|\le D^\alpha\).
Require also the short candidate test of Lemma~\ref{goodobs:geometry}
at \(w\).

\item\label{colors:private}
For \(w\in\mathcal B_{\ge4}\), at least \(D/10\) two-axis steps
from \(w\) lead to a singleton \(z\) with
\(S_2(z)\cap\mathcal B_{\ge4}=\{w\}\).
At a potential anchor \(w\) require the candidate tests
\ref{cutrow:geo1}--\ref{cutrow:geo3} of
Lemma~\ref{lem:cutrow-geometry} for all admissible choices of
the local passive set in that lemma. Test the triple shape even
if its two other sites have not been retained as low sites.

\item\label{colors:path}
For every block, every forbidden set of at most two axes, and
every assignment of a sign to each axis of the block, there must
exist a probability measure on paths
\[
 w=v_0,\ v_1,\ldots,v_{74},\qquad v_j\in\mathcal I\quad(j\ge1).
\]
Each edge is a two-axis step in that block. The first edge must
avoid the forbidden axes. The net displacement has exactly \(140\)
nonzero coordinates, each equal to the sign assigned to its axis.
The measure must satisfy
\begin{equation}\label{colors:spread}
       \max_z\PP_{\mathrm{path}}\{v_j=z\}\le C_* D^{-.855j}
                                \qquad (1\le j\le74)
\end{equation}
for a fixed sufficiently large \(C_*\).
The measure concerns paths in a given configuration. It uses
no additional observations.
\end{enumerate}

Define \(\mathfrak B\) by failure of at least one test and put
\begin{align}
 B_*&=B_{8002}(\mathfrak B),&
 \mathcal C&=\{x:|\mathfrak B\cap B_{30R}(x)|>d^{390}\},\nonumber\\
 \mathcal L_{\mathrm{fr}}&=B_{200R}(\mathcal C),&
 B_*^{\mathrm{sp}}&=B_*\setminus B_{21R}(\mathcal C).
 \label{cut:crowding}
\end{align}
We take the enlargement of the empty set to be empty.

\begin{lemma}[Initial color estimates]\label{cut:color}
For every fixed \(L_1>0\), for all sufficiently large \(d\),
\[
 \PP(w\in\mathfrak B)+\PP(w\in B_*)\le d^{-L_1}.
\]
In fact the event \(w\in\mathfrak B\) is contained in an event of
probability at most \(d^{-L_1}\) involving only the independent
candidate and raw clock fields in \(B_{152}(w)\).
For every fixed radius \(b_0\), at \(l\) prescribed centers
separated by more than \(2b_0+304\),
\begin{equation}\label{cut:manybad}
 \PP\{|\mathfrak B\cap B_{b_0}(x_j)|>d^{390}
                  \text{ for all }1\le j\le l\}\le e^{-l d^{85}} .
\end{equation}
For \(l\) prescribed sites separated by more than \(600R\),
the probability that all belong to \(\mathcal L_{\mathrm{fr}}\)
is at most \(e^{-l d^{84}}\). Deterministically,
\begin{equation}\label{cut:sparsecolor}
 \sup_x |B_*^{\mathrm{sp}}\cap B_{20R}(x)|
                     \le \ct_R d^{8392}\le d^{8393}.
\end{equation}
\end{lemma}

\begin{proof}
We call a bound of the form \(O_L(d^{-L})\) for every fixed \(L\)
an arbitrary polynomial bound. It is stable under any fixed
polynomial number of union bounds. The sums of independent
indicators below use the binomial upper estimate
\((\mathrm e\mu/h)^h\) for at least \(h\) successes of mean
\(\mu\), and the lower estimate \(e^{-c\mu}\) for fewer than
half the mean.

First consider \ref{colors:local}. In \(S_2(u)\) the mean is
\(2d^2p_*=2D(1+O(T_0))<3D\) by \eqref{marks:raw}.
A prescribed signed axis, the double steps, and a unit ball
each give at most \(2d+1\) possible positions. For
\(h_0=\lceil D^\alpha\rceil\), the respective upper tails are
bounded by
\[
  (3\mathrm e/10)^{10D},\qquad
  (\ct d^{-.30}/h_0)^{h_0}.
\]
For fixed \(g\) the pairs \((z,z+g)\) have maximum incidence
two. Greedily selecting an occupied pair removes at most three
pairs, so a violation supplies \(h=\lfloor D^\alpha/3\rfloor\)
disjoint occupied pairs. The probability of this event is at most
\[
  \binom{2d^2}{h}p_*^{2h}
  \le (2\mathrm e d^2p_*^2/h)^h
  \le (\ct d^{-.60}/h)^h .
\]
For the conflict test use the inclusion
\(C_{\rm site}\cap B_2(w)\subseteq
 \{u\in B_2(w):\mathfrak t_u\ne\varnothing\}\).
The dominating count has mean \(|B_2|z_0/(1+z_0)\le\ct d^{2-A}\)
and upper tail at most \((\ct d^{2-A}/h_0)^{h_0}\).
This use of all raw clocks in a probability bound requires
no extra observations. Since \(D^\alpha=d^{.035}\), all these
bounds allow any fixed polynomial number of tests.
Lemma~\ref{goodobs:geometry} gives an arbitrary polynomial bound
for failure of its short test, which reads only \(S\) in \(B_7(w)\).

Fix the parity of \(w\) and first expose the opposite parity
of \(S\). Let \(F\) be the sites of the first parity adjacent
to an exposed candidate. Except on an event with an arbitrary
polynomial bound, every center \(u\) of the first parity in
\(B_{148}(w)\) has
\begin{equation}\label{colors:holes}
             |F\cap S_2(u)|\le 10d^{1.8}.
\end{equation}
Indeed each candidate in \(S_1(u)\) accounts for at most \(2d\)
sites and each in \(S_3(u)\) for at most three. Their respective
counts have means \(O(d^{-.3})\) and \(O(d^{1.7})\) and we may
take upper cutoffs \(d^{.1}\) and \(d^{1.8}\). Off \(F\) the
singleton indicators of the first parity are conditionally
independent with probability \(p_*\). In particular the number
at two-axis increments from \(w\) has mean at least
\((2d(d-1)-10d^{1.8})p_*\), which proves the required lower bound.

The private count in \ref{colors:private} follows by taking the
empty set of forbidden axes in the short test of
Lemma~\ref{goodobs:geometry}. Indeed that test permits no member
of \(\mathcal B_{\ge4}\setminus\{w\}\) at distance two from the
chosen singleton. The other candidate tests have the
asserted accuracy by Lemma~\ref{lem:cutrow-geometry}, whose
proof uses only the independent candidate field. There are only
polynomially many choices of the source shape.

For \ref{colors:path}, work conditionally under \eqref{colors:holes}.
Subdivide each block into \(144\) disjoint subblocks as evenly
as possible. Use one axis from each of two new subblocks at
each of the first \(72\) steps. All subblocks have size at least
\(c_*d\) even after deleting the at most two forbidden axes,
for a fixed \(c_*>0\). The first two steps use positive signs.
The next \(70\) steps use the prescribed signs. Finally undo the
first two steps, in reverse order, with the opposite signs. In
choosing the middle \(70\) steps, require the new site and
both sites obtained by undoing the initial steps in this order
to avoid \(F\). This removes at most \(30d^{1.8}\) choices per
parent by \eqref{colors:holes}, applied at the corresponding
three geometric parent sites. In the first two steps only the
new site must avoid \(F\). Thus each parent has at least
\(c_*^2d^2/2\) admissible geometric children.

\paragraph{Conditional construction of the paths.}
For a fixed block and forbidden set let \(\mathscr A_0\) be the
opposite-parity information, and work on the event
\eqref{colors:holes}, which belongs to \(\mathscr A_0\).
Order the admissible children geometrically at each parent. We
inspect their occupancies and retain the first
\(m_*=\lfloor c_*^2D/8\rfloor\) occupied positions, declaring a
failure if there are too few. Each new pair of subblocks records
its axes in the displacement, so two distinct prefixes yield
distinct positions even before the choice of children. The
nonzero subblocks determine the length of the prefix as well.
For the first \(72\) steps of a fixed construction this proves
that the sites to be inspected at a new parent have never been
inspected. With \(\mathscr A\) the information available just
before that inspection and \(n\) the number of admissible positions
at this parent, the number \(Z\) of occupied children satisfies
\[
 \mathcal L(Z\mid\mathscr A)=\operatorname{Bin}(n,p_*),\qquad
 np_*\ge c_*^2D/2\ge4m_*,\qquad
 \PP(Z<m_*\mid\mathscr A)\le\exp(-cD).
\]
For each choice of directions the calculation starts from the
same information \(\mathscr A_0\).

The first two steps, taken with positive signs, are common to
all sign assignments. For this part only \(1+m_*\) parents are
queried and the failure probability is at most
\((1+m_*)\exp(-cD)\). Let \(\mathscr A_2\) contain the resulting
history. On success there are \(m_*^2\) distinct initial leaves.
Fix a sign assignment and grow the next \(70\) generations from
each leaf. For a given leaf the number of parents actually queried
is at most \(\sum_{j=0}^{69}m_*^j\le d^{144}\). Stopping at the first
failure and using the preceding conditional estimate gives a
failure probability at most
\(\epsilon_d=d^{144}\exp(-cD)\le\exp(-c'D)\).
Different initial leaves have distinct restrictions of their
displacements to the first four subblocks. These restrictions
are unchanged throughout the middle generations.
Consequently the sets of all possible sites inspected from the
different leaves are disjoint, and their indicators remain
independent given \(\mathscr A_2\). If \(N_{\rm s}\) counts the
successful initial leaves, then
\[
 \PP(N_{\rm s}<m_*^2/2\mid\mathscr A_2)
 \le 2^{m_*^2}\epsilon_d^{m_*^2/2}
 \le\exp(-c''D^3).
\]

Let \(\mathscr A_{72}\) record the middle trees actually obtained
for this sign assignment. At each successful leaf, a given prefix
of \(64\) middle steps has \(m_*^6\) completions in that tree.
The two sites needed to undo the initial increments contain
all \(70\) middle increments but lack one or both of the initial
increments. They were excluded from all the previous inspections
and are outside \(F\). For this prefix the pairs belonging to
different completions are disjoint because the last six middle
increments remain visible in both sites. Thus
\[
 \PP(\text{no completion for this prefix}\mid\mathscr A_{72})
 =(1-p_*^2)^{m_*^6}
 \le\exp(-cD^6p^2)=\exp(-c d^{1.60}).
\]
There are at most \(m_*^2m_*^{64}\) prefixes in the realized
trees. This is a conditional count on \(\mathscr A_{72}\), so
it incurs no factor for the number of possible trees. We may
sum over the prefixes without assuming independence between them.
Averaging and summing over sign assignments bounds the failure
probability for this block and forbidden set, given
\(\mathscr A_0\), by
\[
 (1+m_*)\mathrm e^{-cD}
 +2^d\big(\mathrm e^{-c''d^{2.10}}+
                   m_*^{66}\mathrm e^{-c d^{1.60}}\big).
\]
Only the second term carries the factor \(2^d\). Multiplication by
\(k_{\rm gr}a_{\rm bl}\sum_{a=0}^2\binom da\), followed by addition
of the failure probability in \eqref{colors:holes}, preserves
arbitrary polynomial accuracy.

For each sign assignment choose a successful initial leaf
uniformly, choose one of its \(m_*^{64}\) prefixes uniformly, and
complete it by the first successful choice in a fixed order.
A first-step position accounts for at most \(m_*\) leaves.
For \(2\le j\le66\) a position determines both its leaf and its
\(j-2\) middle steps. Later it still determines the first
\(64\) middle increments, even if the leaf is no longer recoverable.
Consequently
\[
 \max_z\PP_{\rm path}(v_j=z)\le
 \begin{cases}
  2m_*^{-j},&1\le j\le66,\\
  m_*^{-64},&67\le j\le74 .
 \end{cases}
\]
Since \(m_*\asymp D\) and \(.855\cdot74=63.27<64\), this proves
\eqref{colors:spread}. Removing the first four axes leaves
\(2\cdot70=140\) signed coordinates. The tests just used are
covered by events on \(B_{152}(w)\) in the original independent
fields. For the conflict test it is the dominating event that has
this locality.

\paragraph{Counting crowded balls.}
Greedy packing of more than \(d^{390}\) bad centers in
\(B_{b_0}(x)\) yields at least
\(s=\lfloor c d^{390-304}\rfloor\) centers at mutual distances
greater than \(304\), since each choice removes at most
\(\ct d^{304}\) sites. For the \(l\) balls of \eqref{cut:manybad}
the \(ls\) selected centers all have disjoint radius-\(152\)
neighborhoods. Use the dominating events with exponent \(b_0+10\).
The probability of simultaneous crowding is at most
\[
 |B_{b_0}|^{ls}d^{-(b_0+10)ls}
 \le(\ct_{b_0} d^{-10})^{ls}
 \le\exp(-l d^{85}).
\]
For \(l\) sites separated by more than \(600R\), their possible
centers within \(200R\) are separated by more than
\(200R>60R+304\). Taking \(b_0=30R\) therefore gives the upper
bound \(|B_{200R}|^l\exp(-l d^{85})\le\exp(-l d^{84})\).
Finally, a point of \(B_{20R}(x)\cap B_*^{\rm sp}\) implies
\(x\notin\mathcal C\). Every bad center contributing to this
intersection belongs to \(B_{20R+8002}(x)\subset B_{30R}(x)\).
It follows that
\[
 |B_{20R}(x)\cap B_*^{\rm sp}|
 \le |B_{8002}|\,|\mathfrak B\cap B_{30R}(x)|
 \le\ct_R d^{8002+390}\le d^{8393}.\qedhere
\]
\end{proof}

\section{Observation at installed anchors outside the initial bad set}
\label{sec:goodobs}

The real support estimate gives a polynomial bound for the
entire vector. On installed anchors outside the exceptional
neighborhood, we obtain a much smaller loss on the data at
uninstalled sites. This distinction matters because such data
can persist through many successive changes of the diagonal.
We use only deterministic hypotheses on the installed set and
its visible signs.

\subsection{The estimate with reciprocal high coordinates}

Use the coordinates of \eqref{peel:coordinates} and the support \(U\)
of Proposition~\ref{peel:thin}, including all known high sites outside
\(\mathcal J\) and the fixed pairs of the retained three-site anchors.
Assume \eqref{peel:counts}, \eqref{peel:visible} and the component
rules there. The omitted passive low sites are whole postponed blocks
as in Section~\ref{peel:init}. In particular no strong edge crosses
from such a block to its complement. Denote by \(K_{\rm p}\) the real
matrix \(K\) with the strong edges internal to postponed blocks
deleted. Put
\[
 O=\Lambda\setminus U,\quad
 L=\{i\in U\cap\mathcal J:X_i=-1\},\qquad
 H=\{i\in U\cap\mathcal J:X_i=+1\}.
\]
Thus \(O\) contains the uninstalled anchors, including the active
ones, and all temporarily soft passive sites. For a set \(F\) write
\(\iota_F\) for extension by zero and use \(v_F\) for restriction.

Let \(U_{\rm good}\) be any subset of \(L\cup H\) outside
\(B_{8002}(\mathfrak B)\), with the short test of
Lemma~\ref{goodobs:geometry} included among the tests defining
\(\mathfrak B\) in Section~\ref{cut:initial}. In particular all
anchors in the initial enlargement can be read first and left out
of \(U_{\rm good}\). These tests ensure
\begin{equation}\label{goodobs:ordinary}
  B_4(U_{\rm good})\cap S\subset G_{\rm ord},\qquad
  \text{all two-step candidate edges starting in this set belong to }P_0 .
\end{equation}
Here \(G_{\rm ord}\) is the ordinary set in the proof of
Lemma~\ref{peel:partial}, using \(V=V_U\).
Indeed, throughout \(B_{12}(U_{\rm good})\) the tests
\ref{colors:local} imply \(n(w)\le D^{1/20}=d^{.035}<d^{.30}\)
and \(|S_2(w)\cap S|\le10D<C_0D\). These bounds exclude all
large midpoints and degree deletions for the indicated edges.
Moreover, any installed high singleton in \(S_2(x)\) is either
a conflict site or a site with a remaining raw mark. By
\eqref{marks:conflicts} the latter are at distances greater than
\(40\). Thus
\[
 |S_2(x)\cap(\mathcal I\setminus V_U)|
    \le |B_2(x)\cap C_{\rm site}|+1\le D^{1/20}+1.
\]
For every forbidden set the short test leaves at least
\(D/10-D^{1/20}-1\ge D/20\) rows. We choose the constant
\(c_0\) in Proposition~\ref{dark:local} at most \(1/20\).
Only the local tests and the already revealed high signs are used.

\begin{proposition}\label{goodobs:main}
Suppose \(y_i\) on \(O\) are arbitrary complex numbers and
\[
   |y_i|\le d^{-2000}\quad (i\in L),\qquad
   |r'_i|\le d^{-2000}\quad (i\in H).
\]
Consider the equations for \(v\in\C^\Lambda\), \(q_H\in\C^H\)
\begin{equation}\label{goodobs:eq}
\begin{aligned}
 K_{\rm p} v+\iota_{L\cup O}(yv)_{L\cup O}+\iota_H q_H&=w,\\
                       v_H-r' q_H&=f .
\end{aligned}
\end{equation}
Extend \(q\) to \(L\) by \(q_i=y_i v_i\). Under the above
assumptions, uniformly in the period and \(\lambda\),
\begin{equation}\label{goodobs:bound}
 \|v_{U_{\rm good}}\|+\|q_{U_{\rm good}}\|
 \le d^{100}(\|w\|+\|f\|)+d^{.005}\|(1+|y|)v_O\|.
\end{equation}
In particular \(r'_i=1/y_i\) and \(f=0\) give the assertion
for the physical matrix with the installed and soft diagonals.
The estimate also includes \(r'_i=0\). The true installed
coefficients \(y_L=0,\ r'_H=\sigma/\lambda^2\) are real.
\end{proposition}

\begin{proof}
Put \(a_w=\|w\|+\|f\|\), \(a_O=\|(1+|y|)v_O\|\)
and \(a_0'=a_w+a_O\).

\paragraph{A preliminary bound.}
The columns of \(K_{\rm p}\) on \(O\cup H\) and its rows on \(H\)
have norm at most \(\ct d\) as rectangular matrices, by
\eqref{peel:coordinates} and deletion of the internal strong edges
on the postponed blocks. In particular \(\|q_H\|\le\|w\|+\ct d\|v\|\).
Set \(z_O=0,\ z_H=(\sigma/\lambda^2)q_H\), leaving all other
coordinates of \(v\) unchanged. On this support
\[
 \mathcal B_{\rm true}z
    =w-\iota_{L\cup O}(yv)_{L\cup O}
                         +K_{\rm p}(z-v).
\]
Indeed \(K_{\rm p}z=Kz\) because \(z_O=0\), and the true high
diagonal produces \(q_H\) exactly. The second equation in
\eqref{goodobs:eq} gives
\[
 \begin{aligned}
 (z-v)_H&=(\sigma/\lambda^2-r')q_H-f,\\
 \|z-v\|&\le a_0'+2d^{-2000}\|q_H\|,\\
 \|\mathcal B_{\rm true}z\|
 &\le a_0'+d^{-2000}\|v\|+\ct d\|z-v\|.
 \end{aligned}
\]
Write \(C_{\rm obs}\) for the constant in \eqref{peel:realbound}.
As \(\|q_H\|\le a_0'+\ct d\|v\|\), it follows that
\[
 \begin{aligned}
 \|v\|&\le\|v-z\|+C_{\rm obs}\|\mathcal B_{\rm true}z\|\\
 &\le\ct C_{\rm obs}d\,a_0'+\ct C_{\rm obs}d^{-1998}\|v\|.
 \end{aligned}
\]
For \(C_{\rm obs}=d^{18}\) the second coefficient tends to
zero. Moving this term to the left and using the row bound for
\(q_H\) once more gives
\begin{equation}\label{goodobs:rough}
            \|v\|+\|q_H\|\le d^{25}a_0'.
\end{equation}
The same proof works with a preliminary observation constant of
\(d^{500}\), replacing \(25\) by \(510\) in this estimate and in
the negligible errors below.

\paragraph{Equations at singletons and at the two leaves.}
In this calculation count all anchors, including \(H\), as low.
Let \(Y\) be the known high sites outside the anchors,
\(L'=\Lambda\setminus Y\subseteq S\), and write
\[
 \xi=(\mathcal U_1 v)_{L'},\quad
 F=\mathcal U_1^{-\trp}w,\quad
 M=(A_{\adj})_{L'L'} .
\]
Let \(M_{\rm p}\) be \(M\) with the postponed strong edges removed.
Extend low arrays by zero. For blocks of \(A_{\adj}\) abbreviate
the matrix by \(A\) in this proof. A source on \(O\cup L\cup H\)
is unchanged by the inverse transpose shear since the opposite
leaves of retained triples all belong to \(U\setminus(L\cup H)\).
Let \(s=\iota_O(yv)_O+\iota_{L\cup H}q\) in the low coordinates.
With \(D_Y=\Id-A_{YY}/\lambda+\zeta\Id/\lambda^2\), the equations
before elimination are
\[
 \begin{aligned}
 D_Y v_Y&=A_{YL'}\xi+\sigma F_Y,\\
 (\zeta\Id-\lambda M_{\rm p})\xi-A_{L'Y}v_Y+\sigma s
     &=\sigma F_{L'} .
 \end{aligned}
\]
Deleting internal edges does not change the two rectangular
blocks coupling \(Y\) to \(L'\). Consequently the product to
be subtracted is
\[
 A_{L'Y}A_{YL'}=(A^2)_{L'L'}-M^2,
\]
with the full \(M\). Substituting \(v_Y\) therefore yields
\begin{equation}\label{goodobs:low}
 \left(eI-\frac{(A_2)_{L'L'}}{\sigma}
                +\frac{M^2-\lambda M_{\rm p}}{\sigma}\right)\xi
     +\iota_{O}(yv)_O+\iota_{L\cup H}q
          =b_0,\qquad
 \|b_0\|\le\ct d\|w\|+d^{-1200}a_0'.
\end{equation}
In fact the right hand side and its error satisfy
\[
\begin{aligned}
 b_0&=F_{L'}+A_{L'Y}F_Y
   + A_{L'Y}(D_Y^{-1}-\Id)(F_Y+\sigma^{-1}A_{YL'}\xi),\\
 \|b_0-F_{L'}-A_{L'Y}F_Y\|
 &\le2d\frac{6d}{\lambda}
                 \big(2\|w\|+4d\|v\|/\sigma\big)
 \le d^{-1200}a_0' .
\end{aligned}
\]
Here \eqref{goodobs:rough} is used only at a fixed polynomial
scale. In particular, even with the larger exponent \(510\), the
error is \(O(d^{513}\mathrm e^{-d^{100}})a_0'\). To isolate the
large term in \eqref{goodobs:low}, use
\(\|A_2\|,\|M^2\|\le4d^2\) to obtain
\[
 \frac{\lambda}{\sigma}\|M_{\rm p}\xi\|
 \le\|b_0\|+\|q_H\|+a_O+d^{-2000}\|v\|
       +(1+8d^2/\sigma)\|\xi\|.
\]
Once again \eqref{goodobs:rough} and \(\lambda\ge\exp(d^{100})\)
give
\begin{equation}\label{goodobs:small}
                   \|M_{\rm p}\xi\|\le d^{-1200}a_0'.
\end{equation}

For \(z\in V_U\) the \(z\)-rows of \(M\) and \(M_{\rm p}\)
vanish and there is no high source. Hence
\begin{equation}\label{goodobs:singleton}
 |e\xi_z-\sigma^{-1}(A_2\xi)_z|\le b_z,\qquad
 b=|b_0|+\iota_O |(yv)_O|+\iota_L|q_L|,\qquad
 \|b\|\le \ct d a_w+\ct a_O .
\end{equation}
For any \(i\in H\) put \(a_i=\delta_i\) for a singleton and
\(a_i=\delta_i-\delta_{v_0}\) for the other leaf \(v_0\)
of a triple anchored at \(i\). Since \(M a_i=M_{\rm p}a_i=0\),
the exact other equation we use is
\begin{equation}\label{goodobs:high}
 q_i=a_i^\trp\big(b_0-e\xi+\sigma^{-1}A_2\xi\big).
\end{equation}
This avoids an estimate of any individual large hopping at a triple.

\paragraph{Separating observed values before averaging.}
Let \(Z=\mathcal B_{\ge4}\cup U_{\rm thin}\). Put
\[
 \xi_{\rm obs}=(\mathcal U_1\iota_O v_O)_{L'},\qquad
 u=P_Z(\xi-\xi_{\rm obs}),\qquad
 r=\xi-\xi_{\rm obs}-u,\qquad m=|\xi_{\rm obs}|+|r|.
\]
The three vectors satisfy
\[
 \supp u\subset C_U,\qquad
 \|\xi_{\rm obs}\|\le2a_O,\qquad
 \|r\|\le2\|M_{\rm p}\xi\|.
\]
For the last inequality, on an uninstalled trimer with anchor \(i\),
middle site \(z\) and opposite leaf \(j\), the three restrictions
in physical path order are
\[
 \begin{aligned}
 \xi&=(v_i,v_z,v_j-v_i)^\trp,\qquad
 \xi_{\rm obs}=(v_i,0,-v_i)^\trp,\\
 \xi-\xi_{\rm obs}&=(0,v_z,v_j)^\trp,\qquad
 M_{\rm p}\xi=(v_z,v_j,v_z)^\trp .
 \end{aligned}
\]
For an installed trimer both leaves belong to \(U_{\rm thin}\)
and only the middle coordinate can enter \(r\). On a retained
dimer the adjacency exchanges the two coordinates. The postponed
blocks cancel from \(\xi-\xi_{\rm obs}\), and every other
possibly nonzero isolated input is charged to \(U_{\rm thin}\)
or lies in \(\mathcal B_{\ge4}\). Orthogonality of the components
now proves the bounds.

Use \(P=P_0/\sqrt D\) from \eqref{peel:walk} and put
\(G=G_{\rm ord}\), \(J_1=G\cap U_{\rm thin}\).
For \(x\in G\cap\supp u\), retain the rows of the ordinary
argument in Lemma~\ref{peel:partial}, with \(y\) and all the
successors in \(G\). Its count of at least \(c_1D\) rows for each
forbidden set applies by \eqref{peel:visible} and \(\supp u\subset C_U\).
For such a row, \eqref{goodobs:singleton} gives
\[
 2|u_x|\le 2m_x+\sigma b_y+\sigma(|u_y|+m_y)
            +2\sum_{s\in S_4(x)\cap S_2(y)\cap S}(|u_s|+m_s).
\]
On the right the \(u\)-terms can only occur in \(J_1\), since
the row is a singleton and the successors avoid \(\mathcal B_{\ge4}\).
Every bond \(x,y\) and \(y,s\) so used belongs to \(P_0\).
For any choice of at least \(c_1D/2\) of the retained rows the
average therefore yields
\begin{equation}\label{goodobs:average}
 |u_x|\le\ct\left(m+P b+(P+P^2)m+
                                (P+P^2)P_{J'}|u|\right)_x ,
\end{equation}
where \(J'\) may be any subset of \(J_1\) containing the nonzero
\(u\)-terms on the right in those rows.

Apply the same deletion rule as in the proof of
Lemma~\ref{peel:partial} to \(J_1\cap\supp u\), using only the
unknown \(u\)-terms in the rule. The proof of termination applies
because a surviving path has endpoints in \(U_A\) or \(U_D\), with
probability bounded above by
\(\ct_R(d^{K_A}D^{-r_A}+d^{K_D}D^{-r_D})<1\)
after \(r_A=\lfloor l_A/5\rfloor\) rounds, using the last
\(r_D=\lfloor l_D/5\rfloor\) steps for the second alternative.
Let \(s=m+Pb+(P+P^2)m\) and \(D_1=\ct(P+P^2)\). Using earlier
deletions for \(J'\) in \eqref{goodobs:average} and dropping
intermediate projections from nonnegative majorants gives
\[
 P_{G\cap U_A}|u|\le
       \ct P_{G\cap U_A}\sum_{j=0}^{r_A-1}D_1^j s,\qquad
 \|P_{G\cap U_A}u\|\le\ct_R d^{.0001}(\|b\|+\|m\|).
\]
The second bound uses \eqref{peel:walk} for the powers of \(P\)
of degrees at most \(2r_A+2\). Now apply the deletion to \(U_D\)
alone, treating \(U_A\) as given. The new source is bounded by
\(s+D_1 P_{G\cap U_A}|u|\). Using powers of degree at most
\(2r_D+2\) yields
\[
 \|P_{G\cap U_D}u\|
   \le\ct_R d^{.0001}\big(\|b\|+\|m\|+\|P_{G\cap U_A}u\|\big).
\]
Adding the two estimates gives
\begin{equation}\label{goodobs:thin}
         \|P_{J_1}u\|\le\ct_R d^{.0002}(\|b\|+\|m\|).
\end{equation}
Both power bounds are within \(4js_\nu\le R_\nu\).
Keeping the observed inputs inside the averages avoids a full
operator norm estimate on \(P\) acting on these inputs.

\paragraph{Recovery on the selected high rows.}
Let \(H_1\subset U_{\rm thin}\) be the union of the supports of
\(a_i\) for \(i\in H\cap U_{\rm good}\). Its sites are in \(G\),
and so are all their candidate neighbors at distance two, by
\eqref{goodobs:ordinary}. On \(H_1\) the absolute two-step term
in \eqref{goodobs:high} is bounded by \(\ct P|\xi|\).
To handle its passive neighbors, apply \eqref{goodobs:average}
once with \(J'=J_1\) everywhere in \(G\cap\supp u\).
These rows see no other passive component of size at least four
through their successors. In particular
\[
 |P_G u|\le \ct\big(m+P b+(P+P^2)(m+P_{J_1}|u|)\big)
\]
entrywise. It follows that
\[
 \|P_{H_1}P|\xi|\|
 \le \ct\sum_{j=1}^3
      \|P_{H_1}P^j\|\big(\|b\|+\|m\|+\|P_{J_1}u\|\big)
 \le \ct_R d^{.0003}(\|b\|+\|m\|).
\]
Here \eqref{peel:walk} applies separately to the two thin classes.
The disjoint supports and lengths of the vectors \(a_i\) give
\(\sum_{i\in H\cap U_{\rm good}}|a_i^\trp u'|^2
 \le 2\|P_{H_1}u'\|^2\) for every \(u'\). Since
\(H_1\subseteq J_1\), \(\|P_{H_1}\xi\|\le\|P_{J_1}u\|+\|m\|\).
Equations \eqref{goodobs:high} and \eqref{goodobs:thin} imply
\[
 \|q_{H\cap U_{\rm good}}\|\le\ct_R d^{.0003}
                          (\|b_0\|+\|b\|+\|m\|).
\]
Every selected anchor satisfies \(v_i=\xi_i\), whence
\(\|v_{U_{\rm good}}\|\le\|P_{J_1}u\|+\|m\|\).
To keep the two losses separate, use \eqref{goodobs:rough},
\eqref{goodobs:low} and \eqref{goodobs:small} to write
\[
\begin{aligned}
 \|m\|+\|q_L\|&\le 2a_O+(2d^{-1200}+d^{510-2000})a_0',\\
 \|b_0\|+\|b\|&\le \ct d a_w+\ct a_O,\\
 \|v_{U_{\rm good}}\|+\|q_{U_{\rm good}}\|
 &\le\ct_R(d^{1.0003}a_w+d^{.0003}a_O)
 \le d^{100}a_w+d^{.005}a_O .
\end{aligned}
\]
In the last line \(R\) has already been fixed. This proves
\eqref{goodobs:bound}.
\end{proof}

\begin{remark}\label{goodobs:real}
One may use the high reciprocal variables in a symmetric enlarged
matrix with off-diagonal blocks \(\iota_H,\iota_H^\trp\) and bottom
block \(-\diag(r')\), as in \eqref{goodobs:eq}. On the observed
sites first transfer \(\iota_O(yv)_O\) to the right hand side.
All remaining coefficients are real for real installed data, so
the real and imaginary parts then satisfy the same real system,
with the corresponding parts of the transferred source. In using
\eqref{goodobs:bound} for either part one may take \(y_O=0\) and
account for the transferred source directly in
\eqref{goodobs:singleton}. More precisely any source \(\iota_O h_O\)
can replace \(\iota_O(yv)_O\) on the left of \eqref{goodobs:eq},
with \(a_O=\|v_O\|+\|h_O\|\) throughout the proof.
To compare with data perturbed by an amount at most \(\rho\)
on the installed coordinates, the transferred source on the two
lines of \eqref{goodobs:eq} has combined norm at most
\(\rho(\|v_L\|+\|q_H\|)\), also when a reference reciprocal is zero.
No estimate here grows with the high diagonal itself.
\end{remark}

\subsection{A directed cut at an anchor with passive columns}
\label{sec:cutrow}

We return to the rows in \eqref{cutrow:leading} and the candidate
tests \ref{cutrow:geo1}--\ref{cutrow:geo3}. The argument has two
distinct comparisons. We first pass from a static inverse to the
initial state on a fixed ball. We then propagate a lower bound on
the squared norm of one combined row by evaluating its Gram matrix
only at active coordinates.

\paragraph{The static comparison set.}
Let \(Z_x\) consist of the singletons reached from \(B(x)\) by
one or two good steps. Thus \(Y_{x,b'}\subseteq Z_x\).
The sets \(H_x,Z_x\) are disjoint and both belong to
\(A_x=\mathcal J\cap B_{12}(x)\). In fact \(h_x=4,6\)
on \(Z_x\) and the maximum distance from \(x\) to a site in
\(P_x\) is at most two. Write \(F^{\rm s}\) for the first inverse of
\eqref{sds:physical} at the constant initial cavity, allowing
the deterministic corrected cavity in Theorem~\ref{thm:seed-static}.
Alternatively use the first inverse in Theorem~\ref{thm:mixseed},
under the local negative-report condition of part \textup{(iii)}.
In this case keep the anchor parameters fixed at all surviving
sites when deleting the source. The assertions about arbitrary
polynomial accuracy in this alternative are conditional on the
local negative reports, as in that theorem.

\begin{lemma}\label{lem:cutrow-gram}
In addition to the geometry tests, the following estimates have
arbitrary polynomial accuracy at a specified anchor.
\begin{equation}\label{cutrow:gram}
 \begin{split}
 \|F^{\rm s}_{A_x,A_x}\|&\le d^\varsigma,\qquad
 (\Im F^{\rm s})_{H_x,H_x}\succeq \tfrac1{10}\Id,\\
 \|F^{\rm s}_{H_x,Z_x}\|&\le d^{-.13}.
 \end{split}
\end{equation}
\end{lemma}

\begin{proof}
The first two estimates follow from \eqref{sds:gram} and
\eqref{sds:star}. In the notation of Corollary~\ref{cor:seed-cross}
take \(H_2=\mathcal N_x\). Every \(b'\in B(x)\) is in a candidate
component without an anchor and has \(h_x(b')=2\). Thus every
element of \(Z_x\) belongs to an allowed \(Z_B\), and
\eqref{sds:restored-cross} with \(\xi=\varsigma\) bounds the last
norm by \(d^{-.15+\varsigma}\). The relevant matrix entries agree
in the site and anchor coordinates, since the inverse of the
trimer shear has unchanged anchor rows. The same proof of the
static Gram estimates applies when a passive component contains
both signs, including isolated residual lows from a split dimer
or triple. This does not extend the private-row requirement
\ref{cutrow:geo2} to those residuals. We retain the local
restriction \(\mathcal B_*\subseteq\mathcal B_{\ge4}\)
for the geometric argument. For the reference
with realized signs, all three estimates are available in
parts \textup{(i)} and \textup{(iii)} of Theorem~\ref{thm:mixseed}.
\end{proof}

\paragraph{Conditioning and inversion of the normalization.}
We now give a version of the local Gram test for realized signs.
Here \(T=T_0=d^{-A}\), \(\rho_{\rm c}=T d^{-10000}\), and
\(F^{\rm s},Q\) are the reference matrices of
\eqref{mixseed:parameters}--\eqref{mixseed:def} at \(\rho_{\rm c}\),
with the passive regularization of Section~\ref{sec:mixboot}.
Write \(\kappa_i^{\rm s}=r_i/g_*\). All sign tests on the complete
input below will be used inside conditional expectations.

For these tests enlarge \(Z_x\) to \(Z_x^+\) by using every
\(b'\in\mathcal B_{\ge4}\) with \(h_x(b')=2\) in the definition
of its level-four and level-six descendants. Then
\(Z_x\subseteq Z_x^+\subseteq A_x\), and \(H_x,Z_x^+\) are
disjoint. The larger set uses the candidate field in a fixed
ball. In the proof of Lemma~\ref{lem:cutrow-gram}, all these
descendants can be included in \(Z_B\) of
Lemma~\ref{lem:seed-domains}. The proof gives the stronger
bound \(\|F^{\rm s}_{H_x,Z_x^+}\|\le d^{-.14}\), since
\(-.15+\varsigma<-.14\).

Let \(\mathcal N_x^-\) be the event that every anchor in
\(B_{12}(x)\) has negative sign. There is a weight
\(0\le\beta_x\le1\), zero off the anchors, satisfying
\begin{equation}\label{cutrow:mixweight}
 \mathfrak b(\beta)\le d^{\ct},\qquad
 \E\beta_x\le d^{-M}\quad\text{for each fixed }M>0
                    \text{ and all sufficiently large }d .
\end{equation}
The variation in \eqref{mix:both} has exponent independent of \(M\).
At an anchor with \(\beta_x<1\) we have \(\|Q_{A_x,A_x}\|\le d^\varsigma\)
at the realized reports, without any sign restriction.
On \(\mathcal N_x^-\) we have in addition
\begin{equation}\label{cutrow:mixevent}
 \|F^{\rm s}_{A_x,A_x}\|\le d^\varsigma,\quad
 (\Im F^{\rm s})_{H_x,H_x}\succeq\tfrac1{10}\Id,\quad
             \|F^{\rm s}_{H_x,Z_x^+}\|\le d^{-.13}.
\end{equation}
For \(u\in\R\) and \(a>0\) define the truncations
\[
 \phi_a(u)=\min(1,\max(0,2u/a-1)),\qquad
 \psi(u)=\min(1,\max(0,3-20u)).
\]
Let \(M_x=(\Im F^{\rm s})_{H_x,H_x}\), taking
\(\psi(\lambda_{\min}(M_x))=0\) on the empty block. At an
anchor define
\[
\begin{aligned}
 b_F&=\max\big\{\phi_{d^\varsigma}(\|F^{\rm s}_{A_x,A_x}\|),
     \phi_{d^{-.13}}(\|F^{\rm s}_{H_x,Z_x^+}\|),
                     \psi(\lambda_{\min}(M_x))\big\},\\
 \beta_x&=\max\big\{\phi_{d^\varsigma}(\|Q_{A_x,A_x}\|),
                          \ind_{\mathcal N_x^-} b_F\big\}.
\end{aligned}
\]
All masks depend on the inputs in a fixed ball. At a fixed mask
the norm and smallest eigenvalue are \(1\)-Lipschitz in operator
norm. The two truncations have Lipschitz constants \(2/a\) and
\(20\). Lemma~\ref{mix:localtests} therefore yields the first
bound of \eqref{cutrow:mixweight}. For the mean, use
Theorem~\ref{thm:mixseed} with an exponent smaller than
\(\varsigma/2\). On the resulting good event the first
truncation at threshold \(d^\varsigma\) vanishes because
\(d^{\varsigma/2}\le d^\varsigma/2\). On \(\mathcal N_x^-\)
the same is true of all three terms of \(b_F\), since also
\(d^{-.14}<d^{-.13}/2\) and \(1/5>3/20\). This proves the
second bound. For the failure event
\(\mathcal D_x^{\rm cut}=\{\beta_x=1\}\) we have
\(\ind_{\mathcal D_x^{\rm cut}}\le\beta_x^2\). Thus one may include
\(\beta_x\) in the covering weights before squaring them in the
exponential moment estimate.

\begin{lemma}[Transfer from a conditional average]\label{cutrow:mixtransfer}
Let \(\pi\) be a conditional law under which the candidate and
passive data defining the anchors are fixed. Let \(x\) be an
anchor. Use the defect
\(R_*=\mathcal R_\Theta(X\sqrt{1-\rho_{\rm c}})\) of
Section~\ref{sec:mixboot}, in the small disk of
\eqref{mix:blockdiff}, with
\[
 \|\Theta-\kappa^{\rm s}\|_{\infty,\mathcal J}\le d^{-.32},
       \qquad \rho_{\rm c}\|R_*\|\le\ct .
\]
On a set \(J'\supseteq A_x\) let the initial physical state have
defect \(R^0\), cavities \(\kappa^0\) and reports \(-\sqrt{1-T}\).
Sites in \(J'\) may subsequently be frozen with the same numerical
values. Suppose \(N_0\ge 3(A+10001)\) and
\begin{equation}\label{cutrow:mixinput}
\begin{split}
 \pi(\mathcal D_x^{\rm cut})&\le d^{-N_0},\qquad
 \pi((\mathcal N_x^-)^c)\le T d^{40},\\
 \|\kappa^0-\pi\Theta\|_{\infty,A_x}&\le d^{-100},\qquad
            \|(\pi R_*-R^0)_{A_x,A_x}\|\le d^{-3000}.
\end{split}
\end{equation}
The last condition follows from the corresponding bound for all
subsets of \(J'\) of cardinality at most \(2/T\), since
\(|A_x|\le\ct d^{12}\). There is a complex symmetric matrix
\(F_x^{\rm av}\) on \(A_x\) satisfying \eqref{cutrow:gram},
with positive semidefinite imaginary part, such that
\[
       \|G^0_{A_x,A_x}-F_x^{\rm av}\|\le d^{-.29}.
\]
In particular, with this choice of \(F_x^{\rm av}\),
\[
 (\Im G^0)_{A_x,A_x}\succeq
       \tfrac12\Im F_x^{\rm av}-d^{-.03}\Id,\qquad
 \max_{i\in A_x}|y_i^0|\le\ct T .
\]
\end{lemma}

\begin{proof}
Write \(A'=A_x\) and
\(\mathcal C_x=\{\beta_x<1\}\cap\mathcal N_x^-\).
Then \(1-\pi(\mathcal C_x)\le d^{-N_0}+T d^{40}\). Define
\[
   F_x^{\rm av}=\pi(F^{\rm s}_{A',A'}\mid\mathcal C_x),\qquad
   Q_x^{\rm av}=\pi(Q_{A',A'}\mid\mathcal C_x).
\]
The Gram bounds hold on this conditional average because norms
are convex and the positive cone is closed under averaging.
The row and column sets are fixed or contained in the larger
fixed sets in \eqref{cutrow:mixevent}. To apply \eqref{mix:blockdiff}
write \(\widetilde k_i=\Theta_i+b(1-\Xi_i)\) and
\(k_i^{\rm s}=\kappa_i^{\rm s}+b(1-\Xi_i)\). In the coordinates
of \eqref{mix:coordinates} the displacement is
\[
 x_i'=\frac{b/\widetilde k_i-b/k_i^{\rm s}}{A_i^0}
 =-\frac{b}{\kappa_i^{\rm s}(\kappa_i^{\rm s}+2b)}
       \frac{k_i^{\rm s}}{\widetilde k_i}
       (\Theta_i-\kappa_i^{\rm s}),\qquad
 \|x'\|_\infty\le \ct d^{-.32}\le d^{-.31}.
\]
Both ratios are bounded by \eqref{algebra:compact}. Thus on
\(\{\beta_x<1\}\), including samples with positive local signs,
\eqref{mix:blockdiff} gives
\[
 \|(R_*-Q)_{A',A'}\|\le \ct d^{-.31+\varsigma},\qquad
                       \|(R_*)_{A',A'}\|\le 2d^\varsigma .
\]
Let \(E_0=\{\beta_x=1\}\) and
\(E=\{\beta_x<1\}\cap(\mathcal N_x^-)^c\) for the following
calculation. With all matrices restricted to \(A'\) in this
display, the identity
\[
 \begin{aligned}
 \pi R_*-Q_x^{\rm av}
 &=\pi\big[\ind_{\mathcal C_x}(R_*-Q)\big]
       +\pi\big[\ind_E R_*\big]+\pi\big[\ind_{E_0} R_*\big]\\
 &\quad-\big(1-\pi(\mathcal C_x)\big) Q_x^{\rm av}
 \end{aligned}
\]
shows that only \(E_0\) requires the full norm
\(\ct/\rho_{\rm c}\). Inserting the three probabilities and
using \eqref{cutrow:mixinput} yields
\begin{equation}\label{cutrow:avgdefect}
 \|R^0_{A',A'}-Q_x^{\rm av}\|
 \le d^{-3000}+\ct\big(
 d^{-.31+\varsigma}+d^\varsigma(T d^{40}+d^{-N_0})
                            +d^{-N_0}/\rho_{\rm c}\big).
\end{equation}
In particular the error involving the full norm is bounded by
\(\ct d^{-N_0+A+10000}\le\ct d^{-2A-20003}\). The probability
\(Td^{40}\) is multiplied only by a local norm, so that the
right side of \eqref{cutrow:avgdefect} is \(O(d^{-.309})\).

To invert the normalization, for a list \((\kappa_i,\mu_i)\)
on \(A'\) let \(p,S\) be diagonal with entries
\[
 p_i=(\kappa_i/b+1-\mu_i)^{-1},\qquad
 S_i=\frac{\sqrt{\kappa_i}\sqrt{2+\kappa_i/b}}
                      {\kappa_i/b+1-\mu_i}.
\]
Use the same analytic square roots as in \eqref{mixseed:parameters}.
Take superscripts \({\rm s}\) for
\((\kappa^{\rm s},-\sqrt{1-\rho_{\rm c}})\) and \(0\) for
\((\kappa^0,-\sqrt{1-T})\). On \(\mathcal C_x\) every anchor
of \(A'\) has the first, fixed normalization in \(Q\). Hence
\[
 Q_x^{\rm av}=p^{\rm s}-S^{\rm s}F_x^{\rm av}S^{\rm s},\qquad
 R^0_{A',A'}=p^0-S^0G^0_{A',A'}S^0 .
\]
These identities allow different exterior matrices. The
normalization factors satisfy
\[
 \|\kappa^0-\kappa^{\rm s}\|_{\infty,A'}
 \le d^{-100}+d^{-.32},\qquad
 |\sqrt{1-T}-\sqrt{1-\rho_{\rm c}}|
 =\frac{T-\rho_{\rm c}}{\sqrt{1-T}+\sqrt{1-\rho_{\rm c}}}\le T.
\]
The denominators in \(p,S\) are separated from zero in the compact
negative-report range. The factors and \(S^{-1}\) have bounded
first derivatives there. In particular, for \(U=(S^0)^{-1}S^{\rm s}\),
\(\|U-\Id\|+\|p^0-p^{\rm s}\|\le \ct(d^{-.32}+T)\).
Subtracting in the given order gives
\[
\begin{aligned}
 G^0_{A',A'}-F_x^{\rm av}
 &=(S^0)^{-1}\big(p^0-p^{\rm s}-R^0_{A',A'}+Q_x^{\rm av}\big)(S^0)^{-1}\\
 &\quad+(U-\Id)F_x^{\rm av}U+F_x^{\rm av}(U-\Id).
\end{aligned}
\]
By \eqref{cutrow:avgdefect} its norm is at most
\(\ct[d^{-.309}+(1+d^\varsigma)(d^{-.32}+T)]\le d^{-.29}\).
Since \(\Im F_x^{\rm av}\succeq0\), this also proves the stated
comparison of imaginary parts. The estimate for \(y_i^0\) follows
from \eqref{algebra:coords} and \(1-\sqrt{1-T}\le T\).
\end{proof}

For clarity, suppose \(J'=\mathcal J\setminus D'\) is the set
on which the numerical comparison holds before a last freezing
step. Distance greater than \(40\) from \(D'\) ensures
\(A_x\subseteq J'\). If each of these anchors has
positive-sign probability at most \(\ct T\), then
\[
 \pi\big((\mathcal N_x^-)^c\big)
 \le\sum_{i\in A_x}\pi(X_i=1)\le\ct |A_x|T
 \le\ct' d^{12}T\le T d^{40}.
\]
This establishes that part of \eqref{cutrow:mixinput}
without requiring subsequent activity throughout \(B_{40}(x)\).

\paragraph{The combined rows.}
From now on \(T\) is the current height and the initial height
is \(T_0\). Use the conductances at height \(T\), with their full
inactive part, in \(\mathscr E\) from \eqref{algebra:dirichlet}.
Let \(F\subseteq J\subseteq\mathcal J\) and put
\(\Pi=\diag\ind_F\). Use \(X\subseteq F\) for the set of
sources under consideration. Every \(x\in X\) has at least
one arrow to a singleton outside \(F\). Require the preceding
geometry and static tests at every \(x\in X\).
Define a row \(\ell_{x,b'}\) on \(\mathcal J\) and a matrix
\(P\) from the anchors to the sources by
\begin{equation}\label{cutrow:project}
 \ell_{x,b'}=-\frac{\sigma}{2|Y_{x,b'}|}
                   \ind_{Y_{x,b'}}^\trp,\qquad
 P_{x,\cdot}=\delta_x^\trp-\sum_{b'\in B(x)}
                      R^\flat_{xb'}\ell_{x,b'}.
\end{equation}
The symbol \(P\) in this subsection denotes only the matrix of
combined rows. It is unrelated to the normalized conductance kernel.
Privacy means that each \(w\in Y_{x,b'}\) has only one
nonzero entry in \(R^\flat\), of value \(-2/\sigma\). Consequently,
for every passive column \(s\),
\[
 \begin{aligned}
 \ell_{x,b'}R^\flat_{\cdot s}
 &= -\frac{\sigma}{2|Y_{x,b'}|}
      \sum_{w\in Y_{x,b'}}\frac{-2}{\sigma}\ind_{\{s=b'\}}
  =\ind_{\{s=b'\}},\\
 (P R^\flat)_{xs}
 &= R^\flat_{xs}-\sum_{b'\in B(x)}
       R^\flat_{xb'}\ind_{\{s=b'\}}=0 .
 \end{aligned}
\]
We shall use
\begin{equation}\label{cutrow:rowbounds}
 \begin{split}
 \|P_{x,\cdot}-\delta_x^\trp\|_2
   &\le\ct d^{\varsigma/2}/\sigma,\qquad
 \|P_{x,\cdot}\|_1\le\ct d^\varsigma,\qquad \|P\|\le\ct d^{\varsigma/2},\\
 \|P_{\mathcal V}K^\flat\|_{\rm rc}&\le\ct\sigma,
 \qquad \mathcal V=\bigcup_{x\in X}\supp P_{x,\cdot}.
 \end{split}
\end{equation}
Here \(P_{\mathcal V}\) is coordinate projection.
Each \(B(x)\) contains at most \(2d^\varsigma\) sites by
\ref{cutrow:geo1} at the source leaves. The private sets in a
single row are disjoint. Since \(|R^\flat_{xb'}|\le4/\sigma\)
and \(|Y_{x,b'}|\ge c_1 D\), we obtain
\[
\begin{aligned}
 \|P_{x,\cdot}-\delta_x^\trp\|_2^2
 &=\sum_{b'\in B(x)}
       \frac{\sigma^2|R^\flat_{xb'}|^2}{4|Y_{x,b'}|}
      \le\ct d^\varsigma/D,\\
 \|P_{x,\cdot}\|_1
 &\le1+\tfrac{\sigma}{2}\sum_{b'\in B(x)}|R^\flat_{xb'}|
      \le\ct d^\varsigma.
\end{aligned}
\]
A selected singleton determines at most one \(b'\) by privacy.
For any such \(b'\), \ref{cutrow:geo1} bounds the number of
source leaves at distance two from \(b'\) by \(C_1 D\), using the
test at any contributing source. Each coefficient off the
source is at most \(\ct/D\). Thus
\[
 \sup_j\sum_x|P_{xj}|\le 1+C_1D\cdot\ct/D,\qquad
 \|P\|^2\le\sup_x\sum_j|P_{xj}|\sup_j\sum_x|P_{xj}|
          \le\ct d^\varsigma.
\]
For \(P_{\mathcal V} K^\flat\) the row and column counts are at
most \(\ct D\) by \ref{cutrow:geo1} on the at most two leaves
per anchor. A contributing row is within six steps of a source and
a contributing column within ten. The leaf tests are therefore
within the prescribed radius of sixteen. Off-diagonal entries
are bounded by \(8/\sigma\), and the diagonals are bounded, giving
the asserted \(\ct(1+D/\sigma)\le\ct'\sigma\) bound.

Let \(G=\mathcal B^{-1}\), \(h=\diag(-\Im y)\) and
\(g_{\rm row}=G\sqrt h\) in the full coordinates of the problem.
Write \(G^0,h^0,g_{\rm row}^0\) for the initial state.
The active entries of \(G\) are unchanged on passing from the
original coordinates to the prescribed congruence. We use the
following abbreviations for matrices with the indicated rows.
\[
 \begin{split}
 B^\flat&=K^\flat+\diag_{\mathcal J} y,\qquad
 g_{\mathcal J}=(g_{\rm row})_{\mathcal J,:},\qquad
 H_{\mathcal J}=(\sqrt h)_{\mathcal J,:},\\
 L&=P(B^\flat \Pi_{\mathcal J} g_{\mathcal J}
                  -\Pi_{\mathcal J}H_{\mathcal J}),\qquad
 \mathcal R=P(B^\flat g_{\mathcal J}-H_{\mathcal J}),
 \qquad\Pi_{\mathcal J}=\Pi|_{\mathcal J}.
 \end{split}
\]
Each colon in a subscript here denotes all column indices.
Since \(\sqrt h\) commutes with \(\Pi\), we have
\(H_{\mathcal J}\Pi=\Pi_{\mathcal J}H_{\mathcal J}\) and
\[
 \Pi_{\mathcal J}g_{\mathcal J}
   =g_{\mathcal J}\Pi+
         ((\Pi G-G\Pi)\sqrt h)_{\mathcal J,:}.
\]
Subtracting the complementary rows in the definition of
\(\mathcal R\), or substituting this decomposition into \(L\),
gives the two identities
\begin{equation}\label{cutrow:twoforms}
 \begin{split}
 L &= -P B^\flat(\Id-\Pi_{\mathcal J})g_{\mathcal J}
           + P(\Id-\Pi_{\mathcal J})H_{\mathcal J}+\mathcal R,\\
 L &= P B^\flat\big((\Pi G-G\Pi)\sqrt h\big)_{\mathcal J,:}
              + \mathcal R\Pi .
 \end{split}
\end{equation}
The first line will be used at initialization and the second at
the current time. Both equalities are exact. In particular no
inverse norm at the current time has been used to discard the
finite-barrier remainder.

\begin{proposition}[Directed cut at the retained sources]
\label{prop:cutrow-dir}
Assume the source and private-row tests above. Suppose the two
states are coherent on \(J\), with their cavity parameters in a
fixed compact subset of the lower half-plane. For all \(i,j\in J\)
suppose
\begin{equation}\label{cutrow:stable}
 \begin{split}
 |W_{ij}|+|W^0_{ij}|&\le\ct,\\
 |\kappa_i-\kappa_i^0|+|\mu_i-\mu_i^0|+|t_i-t_i^0|
                   +|W_{ij}-W^0_{ij}|&\le\ct d^{-12}.
 \end{split}
\end{equation}
For each source \(x\), require
\begin{equation}\label{cutrow:transfer}
 (\Im G^0)_{A_x,A_x}\succeq
    \tfrac12(\Im F^{\rm s})_{A_x,A_x}-d^{-.03}\Id,\qquad
            \max_{i\in A_x}|y_i^0|\le\ct T_0 .
\end{equation}
In the realized-sign construction use
Lemma~\ref{cutrow:mixtransfer} and take the local reference
\(F_x^{\rm av}\) separately at each source. The proof uses only
the block bounds in \eqref{cutrow:gram} and its positivity there.
At the current time require
\begin{equation}\label{cutrow:height}
 h_i\ge c_0(T/D_{\rm damp})(1+|y_i|^2)
 \quad\text{on }\ \mathcal J\cap\bigcup_{x\in X}B_{12}(x),
 \qquad D_{\rm damp}\ge1 .
\end{equation}
For geometric exclusion it suffices that the sources have distance
greater than \(24\) from all installation and history exceptions
and from any failed local tests required there. The comparison
\eqref{cutrow:transfer} and the following residual estimates are
separate hypotheses.
\begin{equation}\label{cutrow:tail}
 \max_{x\in X}\|\mathcal R^0_{x,\cdot}\|_2\le d^{-2},
 \qquad
 \|\mathcal R\Pi\|_{\HS}
       \le \lambda^{-1/10}
          \left(\sqrt{|X|}+\sqrt{\mathscr E(\ind_F)}\right).
\end{equation}
Then for all \(x\in X\) and all sufficiently large \(d\),
\begin{equation}\label{cutrow:dir}
 \|L_{x,\cdot}\|_2^2\ge c_2/\sigma^2,\qquad
 \#\{\text{arrows from }X\text{ to }\mathcal I\setminus F\}
        \le\ct d^3D_{\rm damp}\mathscr E(\ind_F).
\end{equation}
An arrow is counted once for each ordered pair of endpoints.
In particular, if a historical count provides at least
\(k|U|^{1-1/k}\) such arrows, where \(U\subseteq F\) and
\(|F|\le T^{-4}\), then
\[
       k T^{4/k}|U|\le\ct d^3D_{\rm damp}\mathscr E(\ind_F).
\]
The constants are independent of the period, the terminal clock
level and the finite barrier in the stated range.
\end{proposition}

\begin{proof}
First fix \(x\in X\), and set
\[
 v=P_{x,\cdot}(B^\flat)^0(\Id-\Pi_{\mathcal J}),\qquad
 v_H=\delta_x^\trp K^\flat(\Id-\Pi_{\mathcal J}).
\]
Then \(v_H\) is supported in \(H_x\) and
\(\|v_H\|_2\ge 2/\sigma\) because an arrow exits \(F\).
The identity \(x\in F\) removes the source diagonal. We claim
there is a decomposition on \(A_x\)
\begin{equation}\label{cutrow:split}
 v=v_H+v_Z+v_{\rm err},\qquad \supp v_Z\subseteq Z_x,\qquad
 \|v_Z\|_2\le\ct d^{\varsigma/2}/\sigma,\qquad
 \|v_{\rm err}\|_2\le\ct d^{-.13}/\sigma .
\end{equation}
To see this, let \(p_x=P_{x,\cdot}-\delta_x^\trp\).
Its support consists of selected singletons in layer four. In
these rows split \((B^\flat)^0\) as \(D_0+C_6+C_{\rm e}\),
keeping diagonal entries in \(D_0\) and the edges to good
children in layer six in \(C_6\). The initial diagonal estimate
and \ref{cutrow:geo1} give
\[
 \|D_0\|\le\ct,\qquad
 \|C_6\|^2\le(2C_1D/\sigma)(2/\sigma)\le\ct ,
\]
since each good child has only one parent. The unique inward
parent is passive and hence absent from \(K^\flat\). To estimate
the remaining anchor columns, use the exceptional incidence
matrix in \ref{cutrow:geo3} followed by the map from anchor
values to their absolute leaf values. The latter has norm at
most \(\sqrt2\) by disjointness of the supports. Thus
\(\|C_{\rm e}\|\le(2\sqrt2/\sigma) C_1d^{.20+\varsigma}\).
In particular,
\[
\begin{aligned}
 v_Z&=p_x(D_0+C_6)(\Id-\Pi_{\mathcal J}),&
 \|v_Z\|_2&\le\ct d^{\varsigma/2}/\sigma,\\
 v_{\rm err}&=p_x C_{\rm e}(\Id-\Pi_{\mathcal J}),&
 \|v_{\rm err}\|_2&\le\frac{\ct}{\sigma}d^{.20+3\varsigma/2-.35}.
\end{aligned}
\]
The last exponent is \(-.1485<-.13\). All retained layer-four
and layer-six columns lie in \(Z_x\), proving \eqref{cutrow:split}.

Write \(M=(\Im F^{\rm s})_{A_x,A_x}\). By \eqref{cutrow:gram}
and \(M\succeq0\),
\[
 (v_H+v_Z)M(v_H+v_Z)^*
 \ge \tfrac1{10}\|v_H\|_2^2
           -2d^{-.13}\|v_H\|_2\|v_Z\|_2 .
\]
Here the cross block of \(M\) is the entrywise imaginary part
of the corresponding block of \(F^{\rm s}\), by complex symmetry,
and its operator norm is at most \(\|F^{\rm s}_{H_x,Z_x}\|\).
Normalize all losses by \(\|v_H\|_2^2\), putting
\(s=\|v_Z\|_2/\|v_H\|_2\) and \(r=\|v_{\rm err}\|_2/\|v_H\|_2\).
Then \(s\le\ct d^{\varsigma/2}\) and \(r\le\ct d^{-.13}\).
The lower bound \eqref{cutrow:transfer} and Ward's identity give
\[
\begin{aligned}
 \frac{\|v g_{\mathcal J}^0\|_2^2}{\|v_H\|_2^2}
 &=\frac{v(\Im G^0)_{A_x,A_x}v^*}{\|v_H\|_2^2}\\
 &\ge \tfrac1{20}-d^{-.13}s
    -\tfrac12 d^\varsigma(2(1+s)r+r^2)
    -d^{-.03}(1+s+r)^2\\
 &\ge \tfrac1{20}-\ct(d^{-.13+3\varsigma/2}+d^{-.03+\varsigma})
 \ge c_3>0.
\end{aligned}
\]
In the first line of \eqref{cutrow:twoforms} the diagonal source
term vanishes because \(x\in F\). Hence
\[
 \begin{aligned}
 \|L^0_{x,\cdot}\|_2
 &\ge\sqrt{c_3}\|v_H\|_2
      -\|p_x\|_2\max_{i\in A_x}\sqrt{h_i^0}
      -\|\mathcal R^0_{x,\cdot}\|_2\\
 &\ge \sigma^{-1}
       \big(2\sqrt{c_3}-\ct d^{\varsigma/2}\sqrt{T_0}
                                   -\sigma d^{-2}\big)
 \ge \sqrt{c_4}/\sigma
 \end{aligned}
\]
for some absolute \(c_4>0\).

We compare this row at the two times without comparing inverse
entries at any inactive site. Write \(g_i^{\rm row}\) for row \(i\)
of \(g_{\rm row}\), \(k'_i=K^\flat_{ii}\), and
\[
 d_i^{\rm row}=(k'_i+y_i)g_i^{\rm row}
                  -\sqrt{h_i}\delta_i^\trp .
\]
Expanding the definition of \(L\) gives
\[
 L_{x,\cdot}=
 \sum_{i\in F}P_{xi}d_i^{\rm row}
 +\sum_{j\in F}\Big(\sum_{i\ne j}P_{xi}K^\flat_{ij}\Big)g_j^{\rm row}.
\]
Only active rows occur. Their coefficients do not change with
time, and the sum of the absolute coefficients is at most
\(\|P_{x,\cdot}\|_1(1+\|P_{\mathcal V}K^\flat\|_{\rm rc})
 \le\ct d^\varsigma(1+\sigma)\).
Symmetry together with Ward's identity
gives
\begin{align*}
 g_i^{\rm row}(g_j^{\rm row})^*&=\Im G_{ij},\\
 d_i^{\rm row}(g_j^{\rm row})^*&=\Im((k'_i+y_i)G_{ij}),\\
 d_i^{\rm row}(d_j^{\rm row})^*
   &=\Im((k'_i+y_i)(k'_j+y_j)G_{ij})
                         +\ind_{\{i=j\}}h_i .
\end{align*}
For example, with \(c_i=k'_i+y_i\), \(z=G_{ij}\) and
\(h_i=(\overline c_i-c_i)/(2\ii)\), the expansion of the last
inner product, less its term \(\ind_{\{i=j\}}h_i\), is
\[
\begin{aligned}
 &c_i\overline c_j\Im z-c_i h_j z-h_i\overline c_j\overline z\\
 &\quad=\frac{c_i\overline c_j(z-\overline z)
      -c_i(\overline c_j-c_j)z
      -(\overline c_i-c_i)\overline c_j\overline z}{2\ii}
 =\Im(c_i c_j z).
\end{aligned}
\]
For \(i\ne j\) the coherent entry is
\[
 G_{ij}=\frac{(k_i/b)(k_j/b)}
                 {(\sqrt{R_i}/\sqrt b)(\sqrt{R_j}/\sqrt b)} W_{ij},
 \quad k_i=\kappa_i+b(1-\mu_i),\qquad
 R_i=\kappa_i(\kappa_i+2b).
\]
Multiplying by \(k'_i+y_i\) replaces \(k_i/b\) by
\(k'_ik_i/b+(1+\mu_i)\kappa_i\). All these functions and the
reciprocals of the normalized root factors have uniformly bounded
first derivatives on the compact parameter range. On the diagonal
one uses \(G_{ii}=k_i/R_i\) and
\[
 \|d_i^{\rm row}\|_2^2
 =\frac{-\Im\kappa_i}{|R_i/b|^2}
    \left(t_i|\kappa_i-k'_i|^2+
       |(1+\mu_i)\kappa_i+k'_ik_i/b|^2\right).
\]
Indeed \(G_{ii}=1/(\kappa_i+y_i)\) by coherence. The
\(i\)-th entry of \(d_i^{\rm row}\) equals
\(\sqrt{h_i}(k'_i-\kappa_i)G_{ii}\), and
\[
 \begin{aligned}
  \sum_{j\ne i}h_j|G_{ij}|^2
   &=\Im G_{ii}-h_i|G_{ii}|^2=(-\Im\kappa_i)|G_{ii}|^2,\\
  h_i|G_{ii}|^2
   &=\frac{b^2t_i(-\Im\kappa_i)}{|k_i|^2}
        \frac{|k_i|^2}{|R_i|^2}
     =\frac{t_i(-\Im\kappa_i)}{|R_i/b|^2}.
 \end{aligned}
\]
These two expressions yield the diagonal formula without taking
a difference of large terms. The mixed diagonal expression uses
\((k'_i+y_i)G_{ii}
 =(k'_i k_i/b+(1+\mu_i)\kappa_i)/(R_i/b)\).
All normalized denominators are uniformly separated from zero,
and \(|k'_i|\le\ct\). Thus every required inner product changes
by at most \(\ct d^{-12}\) under \eqref{cutrow:stable}.
Consequently
\[
 \left|\|L_{x,\cdot}\|_2^2-\|L^0_{x,\cdot}\|_2^2\right|
     \le\ct d^{-12+2\varsigma}(1+\sigma)^2=o(\sigma^{-2}).
\]
Indeed the error relative to \(\sigma^{-2}\) is
\(O(d^{-12+2\varsigma+1.40})=O(d^{-10.598})\).
This proves the first bound in \eqref{cutrow:dir} without
requiring the outgoing target to remain active.

Finally, put \(h^{-1/2}=0\) at vanishing diagonal entries.
Every column used by \(P B^\flat\) is within ten steps of a source.
On these columns \eqref{cutrow:height} bounds both
\(h_i^{-1/2}\) and \(|y_i|h_i^{-1/2}\) by
\(\ct\sqrt{D_{\rm damp}/T}\). Consequently
\[
\begin{aligned}
 \|P B^\flat h_{\mathcal J}^{-1/2}\|
 &\le\ct\|P\|(\|P_{\mathcal V}K^\flat\|_{\rm rc}+1)
            \sqrt{D_{\rm damp}/T}\\
 &\le\ct d^{\varsigma/2}\sigma\sqrt{D_{\rm damp}/T}.
\end{aligned}
\]
Here \(h_{\mathcal J}=h|_{\mathcal J}\). The full conductance
sum, including edges to inactive sites, is
\[
\begin{aligned}
 \|\sqrt h(\Pi G-G\Pi)\sqrt h\|_{\HS}^2
 &=\sum_{i,j} h_i h_j |G_{ij}|^2
                     |\ind_F(i)-\ind_F(j)|^2\\
 &=2T\mathscr E(\ind_F)
\end{aligned}
\]
by \eqref{algebra:kernels} and \eqref{algebra:dirichlet}.
The second line of \eqref{cutrow:twoforms} and
\eqref{cutrow:tail} now give
\[
 \frac{c_2}{\sigma^2}|X|
       \le\|L\|_{\HS}^2\le\ct d^\varsigma\sigma^2D_{\rm damp}
                                   \mathscr E(\ind_F)
                                  +\ct\lambda^{-1/5}|X| .
\]
Since \(\sigma^2\lambda^{-1/5}\le
8d^{.70}\exp(-d^{100}/5)\), the coefficient of \(|X|\) on
the right is at most \(c_2/(2\sigma^2)\) for large \(d\).
Using \ref{cutrow:geo1} and \(\sigma^2\le8D\), we obtain
\[
\begin{aligned}
 \#\{\text{arrows from }X\text{ to }\mathcal I\setminus F\}
 &\le C_1D|X|
 \le \ct d^\varsigma D\sigma^4D_{\rm damp}\mathscr E(\ind_F)\\
 &\le\ct' d^{.001+3\cdot .70}D_{\rm damp}\mathscr E(\ind_F).
\end{aligned}
\]
The exponent \(2.101\) is below \(3\). Finally, for nonempty
\(U\subseteq F\) the assumed cardinality bound implies
\(k|U|^{1-1/k}=k|U|\cdot|U|^{-1/k}\ge k|U|T^{4/k}\),
which proves the last assertion.
\end{proof}

\begin{remark}\label{cutrow:residual-budget}
The proof uses the first condition in \eqref{cutrow:tail}
only through an \(o(1/\sigma)\) bound in each initial row.
For the second condition it suffices to control the error in the
second line of \eqref{cutrow:twoforms} directly. In particular a
bound \(o(\sigma^{-1})\sqrt{|X|}+d^L\sqrt{\mathscr E(\ind_F)}\)
there changes the energy
coefficient in the arrow count to
\(\ct(d^\varsigma D\sigma^4D_{\rm damp}+D\sigma^2d^{2L})\).
The small norm of the omitted real matrix by itself does not imply
either residual estimate when the final damping tends to zero.
\end{remark}

\section{Screening by conditional expectations}\label{sec:screen}

\subsection{Information and input estimates}\label{screen:laws}

Screening chooses which anchors to read before any ordinary
observation. Two quantities govern the choice. One is the
conditional probability of a failed test at a single anchor.
The other is an entry of the conditional mean of a matrix on
two unread anchors. Both quantities change with the history.
The estimates below control the number of such choices without
conditioning on their eventual locations.

\paragraph{Scale hierarchy guide.}
In the notation of Section~\ref{sec:marks}, let \(T=T_0=d^{-A}\)
and take the terminal index sufficiently large that
\begin{equation}\label{screen:clock}
 \rho_* = T d^{-10000},\qquad T_m\le\rho_*,\qquad
 N_0=200(A+10001),\qquad \epsilon_{\mathrm{risk}}=d^{-N_0}.
\end{equation}
All constants and probability estimates are uniform in the allowed
period, terminal time and energy. We work at one fixed energy.
In particular, an observation taken for one energy supplies no
extra data to a procedure at another energy.

After observing \eqref{marks:conflicts}, read in full every anchor
in \(B_*\) of \eqref{cut:crowding}. The choice of \(B_*\) uses the
candidate data and recorded conflicts. A local event that dominates
a failure in the proof of Lemma~\ref{cut:color} need not be observed.
On a nonempty answer include in the same operation all forced
short-range answers, as in Section~\ref{sec:marks}. Skip sites
already read and use a fixed ordering. Write \(\mathscr H_{\rm g}\)
for the resulting history. In the later use of two heights take
\begin{equation}\label{screen:georead}
 U_{\rm pre}=\mathcal J\cap B_*,\qquad
 \rho_i(s)=
 \begin{cases}
 \rho_* & i\in U_{\rm pre},\\
 s & i\in\mathcal J\setminus U_{\rm pre}.
 \end{cases}
\end{equation}
This includes anchors of \(B_*\) read earlier because of a
conflict. A read outside \(B_*\) alone does not lower its height.
For each \(i\), membership in \(U_{\rm pre}\) has a dominating
event in the independent raw fields on \(B_{8154}(i)\) of
probability \(O_{L_1}(d^{-L_1})\) for every fixed \(L_1>0\).
In fact, if \(E_w\) is the event in Lemma~\ref{cut:color}
covering \(w\in\mathfrak B\) with exponent \(L_1+8004\), then
\[
 \{i\in U_{\rm pre}\}\subseteq\bigcup_{w\in B_{8002}(i)}E_w,
 \qquad
 \sum_{w\in B_{8002}(i)}\PP(E_w)
 \le (2d)^{8003}d^{-L_1-8004}.
\]
The radius of this union is at most \(8002+152=8154\).
An answer implying only the loss of
a final segment of remote labels leaves a site undecided, and we
record the deletion for removal from the active set before the
first ordinary layer. This includes deletions caused by
\eqref{marks:conflicts}.

In the rest of screening, the permitted operations are full reads
of undecided anchors and pair tests of distinct undecided anchors,
with the degree and distance restrictions of \eqref{marks:table}.
Record negative pair answers permanently in \(H_0\).
An occupied answer at \(i\) includes all forced short-range answers
in \(B_{40}(i)\cup H_0(i)\). A positive pair answer includes both
full reads and all resulting forced answers.

For precision, condition on the history \(\mathscr H\) immediately
before the answer, including any auxiliary choice of the query.
Write \(\Gamma\) for the residual graph of Lemma~\ref{marks:graph},
\(L_i\) for its list at \(i\) and
\[
 \mathcal Z(\Gamma)=
 \sum_{D\ {\rm independent\ in}\ \Gamma}\prod_{(i,l)\in D}\mathfrak w_l.
\]
If \(D\) runs through the independent sets of \(\Gamma\), the
query partitions these sets into classes \(\mathcal A_\alpha\)
indexed by the possible answers. For each nonempty class and any
function \(f\) of the remaining configuration,
\[
 \begin{aligned}
 \PP(\alpha\mid\mathscr H)
   &=\frac{\sum_{D\in\mathcal A_\alpha}w(D)}{\mathcal Z(\Gamma)},
   & w(D)&=\prod_{(i,l)\in D}\mathfrak w_l,\\
 \E[f\mid\mathscr H,\alpha]
   &=\frac{\sum_{D\in\mathcal A_\alpha}f(D)w(D)}
           {\sum_{D\in\mathcal A_\alpha}w(D)} .
 \end{aligned}
\]
For a full read the classes specify the empty choice or one
occupied label. For a pair the negative class forbids simultaneous
occupation, and each positive class specifies two occupied labels.
The forced answers are constant within the class. In the second
quotient the factors of specified occupied labels cancel and
their closed neighborhoods are deleted. For the negative pair
class one adds all edges between the two lists. In particular, if
\(A_i\) denotes occupation of \(L_i\), \eqref{marks:deletion} gives
\[
 \PP(A_i\mid\mathscr H)\le\sum_{(i,l)\in L_i}\mathfrak w_l\le z_0,
 \qquad
 \PP(A_i\cap A_j\mid\mathscr H)
 \le\sum_{\substack{(i,l)\in L_i\\ (j,r)\in L_j}}\mathfrak w_l\mathfrak w_r
 \le z_0^2 .
\]

At a current history let \(U_{\mathrm{rd}}\subseteq\mathcal J\)
consist of the fully read anchors, put \(J=\mathcal J\setminus
U_{\mathrm{rd}}\), and let \(\pi\) denote conditional probability
or expectation. In particular \(J\) can contain a site with some
very late labels deleted. Fixed passive sites carry no queries
and are outside this partition. For \(T_m\le\rho\le T\), write
\(\Xi_i^\rho=X_i\sqrt{1-\rho}\). The reports
\(\mu_i^\rho=\mu_i^{(\rho)}\) of \eqref{marks:initialreport}
are \(\Xi_i^\rho\) on \(U_{\mathrm{rd}}\), while
\begin{equation}\label{screen:reports}
 \mu^\rho_i=-\mathfrak v_0\sqrt{1-\rho}/\mathfrak v_m,\qquad
 T\le 1-(\mu^\rho_i)^2
  =T+(1-T)\frac{\rho-T_m}{1-T_m}\le T+\rho
       \quad(i\in J).
\end{equation}
The discrepancy at the smallest auxiliary variance is
\[
 |\mu_i^{\rho_*}+\mathfrak v_0|
 =\frac{\mathfrak v_0(\rho_*-T_m)}
        {\mathfrak v_m(\mathfrak v_m+\sqrt{1-\rho_*})}
 \le\ct\rho_*\qquad (i\in J).
\]
Let \(\bar\mu_i^\rho,V_i^\rho\) be the mean and variance of
\(\Xi_i^\rho\) conditional on \(\mathscr H\) and on all marks
away from \(i\). With \(p_i^{\rm rev}\) the resulting occupation
probability at an unread site,
\[
 \bar\mu_i^\rho-\mu_i^\rho
 =2\sqrt{1-\rho}\left(p_i^{\rm rev}-\frac{z_0}{1+z_0}\right),
 \qquad V_i^\rho=4(1-\rho)p_i^{\rm rev}(1-p_i^{\rm rev}).
\]
At read sites the left sides vanish by definition. Thus \eqref{marks:init} gives
\begin{equation}\label{screen:mom}
 V_i^\rho\le\ct T,\qquad
 |\bar\mu_i^\rho-\mu_i^\rho|\le\ct T,\qquad
 \pi|\bar\mu_i^\rho-\mu_i^\rho|\le\ct T^{7/4}.
\end{equation}

We choose the constants in the following order. First fix
\(C_0\ge1\) large enough for the moment and variation bounds
below. Its independence of \(R\) and the desired precision \(P\)
will follow from Theorem~\ref{mix:initial}. Next take \(R\) in
\eqref{peel:radii} divisible by \(200\), and finally take \(P\),
subject to
\begin{equation}\label{screen:radii}
 \begin{gathered}
 C_2=2C_0+N_0+10,\qquad \lambda_0=d^{-C_2},\qquad
 R/200>C_2+N_0+65,\qquad P>2R_A+2N_0+100,\\
 l_A=R,\quad l_D=47000,\quad K_\nu=l_\nu/100,\qquad
 R_\nu=2\lceil5000K_\nu\rceil(l_\nu+1)\quad(\nu=A,D).
 \end{gathered}
\end{equation}
In particular \(R_D=220904700000<10^{12}\). The exponents and
radii here are fixed before \(d\) is taken large. The symbol
\(\lambda_0\) in this section denotes an exponential tilt parameter.

\begin{proposition}[Inputs for screening]\label{screen:inputs}
There is a constant \(C_0\) independent of \(R\) and \(P\)
for which the following holds with \eqref{screen:radii}.
There are weights \(0\le b_i\le1\) and a random set
\(L_{\rm good}\subseteq\mathcal J\) of passing anchors.
The weights, the set, the cavities \(\Theta\) of
\eqref{mix:iterate} and \(R_*=\mathcal R_{\Theta}(\Xi^{\rho_*})\)
are fixed functions of the candidate indicators and the
indicators of nonempty raw clocks at candidates. Given
\(\mathscr H_{\rm g}\) the only unresolved arguments are the
true signs at the remaining anchors. One choice of these functions
works throughout screening.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every site \(i\) and deterministic \(F\subseteq\Lambda\),
\begin{align}
  \ind_{\{i\in\mathcal J\setminus L_{\rm good}\}}&\le b_i,
     \label{screen:cover}\\
 \E\exp\Big(z\sum_{i\in F}b_i\Big)
       &\le\exp(2z|F|d^{-P})\qquad(0\le z\le d^{-C_0}).
     \label{screen:mgf}
\end{align}
This expectation precedes all observations. In particular
\(\E b_i\le 2d^{-P}\). For fixed preliminary data and on
every configuration,
\begin{equation}\label{screen:sensitivity}
  \max_i\sum_{j\in J}|\partial_j b_i|\le d^{C_0},\qquad
  \max_{j\in J}\sum_i|\partial_j b_i|\le d^{C_0}.
\end{equation}
Here \(\partial_j\) is the hidden sign difference of
Section~\ref{sec:grad}.
\item On every configuration \(R_*\) is symmetric and
\(\rho_*\|R_*\|\le\ct\). In particular
\begin{equation}\label{screen:rowinput}
 \begin{gathered}
 \|R_*\|\le d^{2(A+10001)},\qquad
  \sum_{j\in\mathcal J}|(R_*)_{ij}|^4\le d^{-.63},\\
 |(R_*)_{ii}|\le d^{-1000A},\qquad
 |(R_*)_{il}|\le d^{-.31}
                 \qquad (i,l\in L_{\rm good}).
 \end{gathered}
\end{equation}
The fourth-power sum requires only \(i\in L_{\rm good}\).
All conclusions of \eqref{mix:final} hold on \(L_{\rm good}\),
including the phase estimate and \eqref{mix:sparseR} for every
\(F_0\subseteq L_{\rm good}\) of size at most \(2/\rho_*\).
At each \(i\in L_{\rm good}\) the gradient tests
\eqref{grad:tests} hold and \(\beta_i<1\) in
\eqref{cutrow:mixweight}. In particular \eqref{cutrow:mixevent}
holds there on \(\mathcal N_i^-\). Finally, put
\(\rho_h=T d^{-.1}\), \(\Xi_i(s)=X_i\sqrt{1-\rho_i(s)}\) for
\(\rho_i(s)\) in \eqref{screen:georead}. With
\(\kappa_i^{\rm s}=r_i/g_*\), the larger variances satisfy
\begin{equation}\label{screen:hotinput}
 |(\mathcal R_{\kappa^{\rm s}}(\Xi(s)))_{ii}|\le d^{-.33}
       \qquad (i\in L_{\rm good},\ s=\rho_h,2\rho_h).
\end{equation}
\item For each anchor \(i\), put
\(\mathcal C_i=(\mathcal J\setminus\{i\})\cap Q_{T^{-2}}(i)\).
There are variables \(Y_{ij}\), \(j\in\mathcal C_i\), depending,
given \(\mathscr H_{\rm g}\), only on the remaining signs in
\(Q_{T^{-16}}(i)\), such that everywhere
\begin{equation}\label{screen:ct}
 \max_{j\in\mathcal C_i}|Y_{ij}-(R_*)_{ij}|\le \exp(-d^3).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
First make a set for use in Lemma~\ref{mix:hot}.
Write \(\zeta_i\) for the reserve bit of a nonempty raw clock,
using it only through \(\ind_{\{i\in S\}}\zeta_i\).
In the tests for \(\mathfrak B\), replace
\(|C_{\rm site}\cap B_2(w)|\) by
\(\sum_{j\in B_2(w)\cap S}\zeta_j\), leaving all the other
tests unchanged. Denote the resulting set of failures by
\(\widehat{\mathfrak B}\). Then
\begin{equation}\label{screen:envelope}
 U_{\rm pre}\subseteq\mathfrak U_{\rm env}
 :=\mathcal J\cap B_{8002}(\widehat{\mathfrak B}).
\end{equation}
Indeed every conflict endpoint carries a nonempty clock. This is
exactly the replacement used in the proof of Lemma~\ref{cut:color}.
For \(n=|S\cap B_2(w)|\), the substituted count conditional on
\(S\) has distribution \(\operatorname{Bin}(n,z_0/(1+z_0))\).
Uniformly in \(S\), for \(k=\lfloor D^\alpha\rfloor+1\),
\[
 \PP\left\{\sum_{j\in B_2(w)\cap S}\zeta_j\ge k\,\middle|\,S\right\}
 \le \binom nk z_0^k
 \le \left(\frac{\ct d^2T}{k}\right)^k .
\]
Since \(k\) grows as a positive power of \(d\), this bound
survives multiplication by any fixed power of \(d\). The
other tests use the local candidate field. Lemma~\ref{cut:color}
therefore gives negligible membership probability in the sense
of Section~\ref{sec:mixboot}, even after the enlargement in
\eqref{screen:envelope}.
The envelope is translation covariant and uses a ball of
radius \(8154\) at each site. Its indicator has polynomial
variation \eqref{mix:both} since a bit can affect membership
only within that radius and the converse bound holds as well.
The envelope is used in estimates without being revealed.

Apply Theorem~\ref{mix:initial} with this envelope, including the two
additional weights \(a_i^{\rm grad}\) of
Proposition~\ref{grad:main} and \(\beta_i\) of
\eqref{cutrow:mixweight}. Both are in \([0,1]\), have negligible
mean, and satisfy the polynomial bound on \(\mathfrak b\)
on the full product space. Both use only the candidate field
and the nonempty clock indicators at candidates. In the gradient
test even the terms computed on flipped inputs use only these
bits, since flipping the hidden indicator at an anchor keeps
the mask and the passive sites fixed. No choice of a label
time is needed. In the local matrix test the negative-sign
condition has the same property.

Use the combined weight \(b_i=a_i^2\) of \eqref{mix:mgf}, with
\(a_i\) the capped sum that includes these two weights, and let
\(L_{\rm good}=\{i\in\mathcal J:b_i<1\}\). A failed test forces
\(a_i=1\). The bound \eqref{screen:mgf} is the product-law
estimate \eqref{mix:mgf}. The map \(a\mapsto a^2\) on \([0,1]\)
is \(2\)-Lipschitz. At any fixed history, a change of sign at
an unread anchor changes precisely one reserve bit while the
passive data stay fixed. If \(\Delta_j\) denotes a difference
in that bit on the original product space, then
\[
 \sum_{j\in J}|\partial_j b_i|
 \le 2\sum_{j\in J}|\Delta_j a_i|,\qquad
 \sum_i|\partial_j b_i|\le 2\sum_i|\Delta_j a_i| .
\]
The sums on the right are evaluated at a common input. Bounds
on the product space thus apply also when a proposed change
violates the current constraints. We use the functions on the
whole product space for these differences.

The powers in these estimates can be chosen before \(R\) and
\(P\). The radii of the envelope and the local matrix tests are
absolute constants. The larger balls in \eqref{peel:radii} are
absent from the weights. In particular, the auxiliary radius
used to prove the probability estimate of Lemma~\ref{mix:sparse}
does not enter the power test \eqref{mix:power}. The same
independence for the gradient weight is part of
Proposition~\ref{grad:main}. Take \(C_0\) to dominate the powers
for both the moment estimate and the variation. This proves
that the order of choice in \eqref{screen:radii} is possible.

The norm bound follows from \eqref{mix:optical},
\eqref{mix:reset} and \eqref{mix:middle} on the disk of the
iteration. The symmetry follows from the symmetric inverse and
diagonal factors. Apply \eqref{mix:final} and the two added
tests to obtain the stated conclusions at passing anchors.
In \eqref{mix:hotdiag} both larger variances allow simultaneous
changes on any subset of the envelope. Taking this subset to be
\(U_{\rm pre}\) yields \eqref{screen:hotinput}, even though
membership in \(U_{\rm pre}\) can use the times in the conflict
record. Finally, set all still hidden signs outside
\(Q_{T^{-16}}(i)\) to \(-1\) at the preliminary history and
compute the entries in row \(i\) of \(R_*\) at this modified
input. The approximation in Lemma~\ref{mix:ct} gives the required
bound for these \(Y_{ij}\).
\end{proof}

The risk at \(i\) is the conditional probability that it fails.
The prerequisite for a numerical pair test is
\begin{equation}\label{screen:risk}
  \pi\{i\notin L_{\rm good}\}\le\epsilon_{\mathrm{risk}}\quad(i\in J).
\end{equation}
Use the conditional expectations
\begin{equation}\label{screen:average}
 \kappa^*=\pi\Theta,\qquad W^{\rm pre}=-\off(\pi R_*)_{JJ}.
\end{equation}
On the finite state space these are measurable from the history
by summation over compatible completions. They and the risk
are also Borel functions of the energy at each fixed history.
Indeed \eqref{sds:corrected} is continuous, all finite matrix
operations and threshold tests used in the weights are Borel,
and the conditional sums are finite. With a fixed order for
ties, induction over the finite decision tree therefore gives
joint measurability in the energy and the input signs and clocks.

\begin{proposition}\label{screen:pre}
At a history satisfying \eqref{screen:risk},
\begin{equation}\label{screen:preest}
  W^{\rm pre}_{ij}=-\pi[(R_*)_{ij}]\quad(i,j\in J,\ i\ne j),
  \qquad
  \sup_{i\in J}\sum_{j\in J}|W^{\rm pre}_{ij}|^4\le2d^{-.63}.
\end{equation}
Moreover, in the notation of \eqref{cutrow:mixinput},
\begin{equation}\label{screen:cutprob}
 \pi(\mathcal D_i^{\rm cut})\le d^{-N_0},\qquad
 \pi((\mathcal N_i^-)^c)\le T d^{40}\qquad(i\in J).
\end{equation}
\end{proposition}
\begin{proof}
The first identity is \eqref{screen:average}. For the second,
conditional Jensen's inequality and the bound on the entire row give
\[
 \begin{aligned}
 \sum_{j\in J}|W^{\rm pre}_{ij}|^4
 &\le \pi\sum_{j\in\mathcal J}|(R_*)_{ij}|^4\\
 &\le d^{-.63}+
   \pi\left[\ind_{\{i\notin L_{\rm good}\}}
          \left(\sum_{j\in\mathcal J}|(R_*)_{ij}|^2\right)^2\right]\\
 &\le d^{-.63}+d^{-N_0+8(A+10001)}\le2d^{-.63}.
 \end{aligned}
\]
Here \(-N_0+8(A+10001)=-192(A+10001)\). By the test on
\(\beta_i\), the event \(\mathcal D_i^{\rm cut}=\{\beta_i=1\}\) excludes
\(i\) from \(L_{\rm good}\), giving the first bound in
\eqref{screen:cutprob}. No known
positive anchor can lie in \(B_{32}(i)\), since the conflict
record and every subsequent occupied answer settle all anchors
within distance \(40\). At each remaining anchor the conditional
probability of a positive sign is at most \(z_0\) by
\eqref{marks:deletion}. Summing over the ball gives
\(\ct d^{32}z_0\le T d^{40}\).
\end{proof}

\subsection{Conditional variance and changes of measure}

At the present history let \(\mathsf D=(\mathsf D_{ji})\) be the symmetric
matrix in \eqref{marks:influence} with \(n=0\) on the unread
sites and zero diagonal. It bounds the influence of changing the mark at \(i\)
on the conditional law at \(j\). For boundary conditions
differing at several sites, sum these bounds. Indeed every
time whose availability changes is affected by at least one
such site. Deleting or adding a time in a single-site list
changes the distribution by at most its weight, so there is
no need to interpolate through feasible global configurations.
We have
\begin{equation}\label{screen:dob}
 \max_i\sum_j \mathsf D_{ij}=\max_j\sum_i \mathsf D_{ij}
          \le\ct(d^{400}T+T^{1-\beta})\le\ct T^{7/8}.
\end{equation}
Indeed the two ratios to \(T^{7/8}\) are \(d^{400-A/8}\)
and \(d^{-A(1/8-\beta)}\), which tend to zero. For all the
histories under consideration we may take
\(\eta:=\max_i\sum_j\mathsf D_{ji}\le1/32\).

For \(j\in J\) let \(P_j\) be conditional averaging at \(j\) given
all the other sites and let \(\Var_j(g)=P_j|g|^2-|P_j g|^2\).
The rate-one heat bath at each unread site has joint generator
\(\mathcal G=\sum_{j\in J}(P_j-I)\), self-adjoint in \(L^2(\pi)\).
The chain is irreducible since one may first empty every site and
then insert the specified marks. If \(J=\varnothing\) the
configuration space consists of one point.

\begin{lemma}\label{screen:poincare}
For any function \(g\) on this space,
\[
          \Var_\pi(g)\le 2\sum_j\pi\Var_j(g).
\]
For any scalar function \(f\) of the remaining true signs,
\begin{equation}\label{screen:variance}
        \Var_\pi(f)\le2 z_0\,\pi\sum_{j\in J}|\partial_jf|^2 .
\end{equation}
In particular this applies to \(f=\Theta_i\), with variance
\(\pi|\Theta_i-\kappa_i^*|^2\), even at a fully read anchor.
\end{lemma}
\begin{proof}
For a one-point space both sides vanish. Otherwise let \(g\)
be real, \(u_t=e^{t\mathcal G}g\), and let \(\alpha(t)\) be the
maximum of \(u_t(\omega)-u_t(\omega')\) over ordered pairs of
configurations differing at only one site. For a maximizing
pair differing at \(i\), the term \(P_i-I\) contributes
\(-\alpha(t)\) to the derivative of this difference. Couple
the updates at \(j\ne i\) maximally. On agreement the new
difference is at most \(\alpha(t)\). On disagreement one
can empty \(j\), change \(i\), and restore the new value at
\(j\). These three changes are admissible since deletion
preserves the independent-set constraint. Hence, with
\(p_{ji}\le\mathsf D_{ji}\) the probability of disagreement,
\[
 \begin{aligned}
 &(P_j-I)u_t(\omega)-(P_j-I)u_t(\omega')\\
 &\qquad \le (1-p_{ji})\alpha(t)+3p_{ji}\alpha(t)-\alpha(t)
 \le2\mathsf D_{ji}\alpha(t).
 \end{aligned}
\]
Taking the upper right derivative of the finite maximum gives
\[
 D^+\alpha(t)\le
 \Big(-1+2\sup_i\sum_j\mathsf D_{ji}\Big)\alpha(t)\le-\alpha(t)/2
\]
by \eqref{screen:dob}. If \(-\mathcal G g=\nu g\) and \(g\)
is a nonconstant real eigenfunction, then
\(\alpha(t)=e^{-\nu t}\alpha(0)\) with \(\alpha(0)>0\) by
irreducibility. Therefore \(\nu\ge1/2\). The spectral theorem
and the orthogonal projection property of conditional
expectations give, also for complex \(g\),
\[
 \tfrac12\Var_\pi(g)\le-\pi[\bar g\mathcal Gg]
                       =\sum_j\pi\Var_j(g).
\]
For a function \(f\) of the true signs,
\(\Var_j(f)=p_j^{\rm rev}(1-p_j^{\rm rev})|\partial_j f|^2\),
where \(p_j^{\rm rev}\le z_0\) is the conditional probability
of a mark at \(j\) given the other sites. Put the difference
equal to zero on a forced empty site if the alternative sign is
undefined. This proves \eqref{screen:variance}.
\end{proof}

\paragraph{Exponential tilts of the posterior law.}

Let \(\mathcal F\) be any set of positions, with no requirement
that their marks remain unread.  At the current history put
\[
    H=\frac{\exp(\lambda_0\sum_{i\in\mathcal F} b_i)}
               {\pi\exp(\lambda_0\sum_{i\in\mathcal F} b_i)} .
\]
Here \(b_i\) is the covering weight in \eqref{screen:cover}.
The parameter \(\lambda_0\) is unrelated to the disorder.

\begin{lemma}\label{screen:tilt}
For \(0\le\lambda_0 d^{C_0}\le1/4\) and any position \(z\),
\[
               |\pi(H b_z)-\pi b_z|\le \ct\lambda_0 d^{2C_0}.
\]
\end{lemma}
\begin{proof}
The assertion is trivial on a one-point space. Otherwise, for a
positive function \(h\) let \(L(h)\) be the oscillation of
\(\log h\) over single-site changes.  We claim
\[
        L(e^{t\mathcal G}h)\le e^{-t/2}L(h)
                                   \quad\text{if }L(h)\le1/4.
\]
Write \(u=e^{t\mathcal G}h\) and choose a pair
\(\omega,\omega'\) differing at \(i\) with
\(u(\omega)=e^\alpha u(\omega')\), \(\alpha=L(u)\).
The \(i\) update has the same mean \(m_i\) in both states.
Every admissible resampling differs from \(\omega'\) in at
most that site, so \(m_i\ge e^{-\alpha}u(\omega')\). The
contribution to the derivative of the log difference is
\[
 \frac{m_i-u(\omega)}{u(\omega)}
 -\frac{m_i-u(\omega')}{u(\omega')}
 =-(1-e^{-\alpha})\frac{m_i}{u(\omega')}
 \le-(1-e^{-\alpha})e^{-\alpha}.
\]
Under a maximal coupling at \(j\ne i\), on agreement the ratio of
the two updated values is at most \(e^\alpha\).  Thus the contribution
on this event is nonpositive.  On disagreement both ratios of an
updated value to its own old value belong to
\([e^{-\alpha},e^\alpha]\).  Hence the upper right derivative is at
most
\[
    -(1-e^{-\alpha})e^{-\alpha}
        +(e^\alpha-e^{-\alpha})\sum_{j\ne i}\mathsf D_{ji}
                  \le-\alpha/2\qquad(0\le\alpha\le1/4).
\]
For the last step use
\((1-e^{-\alpha})e^{-\alpha}\ge\alpha e^{-2\alpha}\)
and \(e^\alpha-e^{-\alpha}\le2e^{1/4}\alpha\) together with
\eqref{screen:dob}. The upper derivative is strictly negative
at \(1/4\), so the estimate persists for all \(t\ge0\).

The coefficient in the derivative estimate is at most
\(-e^{-1/2}+2e^{1/4}/32<-1/2\). Since \(b\) depends only on
signs, for configurations differing at \(j\),
\[
 |\log H(\omega)-\log H(\omega')|
 \le\lambda_0\sum_{i\in\mathcal F}|\partial_j b_i|
 \le\lambda_0d^{C_0}.
\]
Irreducibility and finiteness give \(e^{t\mathcal G}H\to\pi H=1\).
Hence
\[
     \pi[b_z(H-1)]=-\int_0^\infty
                       \pi[b_z\mathcal G e^{t\mathcal G}H]\,\dd t .
\]
For \(u_t=e^{t\mathcal G}H\) and a single resampling at \(j\),
write \(b'_z,u'_t\) for the resulting values. Reversibility and
the oscillation estimate give
\begin{align*}
 -\pi[b_z\mathcal G u_t]
 &=\frac12\sum_j\pi\big[(b'_z-b_z)(u'_t-u_t)\big],\\
 |\pi[b_z\mathcal G u_t]|
 &\le \ct\lambda_0 d^{C_0}e^{-t/2}
       \pi\Big[u_t\sum_j|\partial_j b_z|\Big]
 \le\ct\lambda_0 d^{2C_0}e^{-t/2}.
\end{align*}
The expectation in the first line includes the resampling.
In the second we used
\[
 |u'_t-u_t|\le(e^{L(u_t)}-1)u_t
 \le e^{1/4}\lambda_0d^{C_0} e^{-t/2}u_t,\qquad
 |b'_z-b_z|\le|\partial_j b_z|
\]
at the original configuration. The row bound in
\eqref{screen:sensitivity}, \(\pi u_t=1\) and
\(\int_0^\infty e^{-t/2}\,\dd t=2\) finish the proof.
\end{proof}

\paragraph{Influence of distant observations.}
Let the deterministic sites \(x_1,\ldots,x_k\) have pairwise
graph distances greater than \(T^{-24}/2\). For each \(l\) consider
a set \(S_l\subset Q_{2T^{-16}}(x_l)\) and a \([0,1]\)-valued
function \(Z_l\) of the remaining marks in \(S_l\). At any history,
let \(\mathscr F_{-l}\) denote the information supplied by the marks
on all the other sets \(S_{l'}\). Then for every feasible value
of those marks,
\begin{equation}\label{screen:boundary}
    \big|\pi(Z_l\mid\mathscr F_{-l})-\pi Z_l\big|
                                      \le \epsilon_{\mathrm{risk}}/4 .
\end{equation}
The functions and sets may be chosen on the basis of the
history, which we now fix.

Compare two feasible boundary conditions on the other sets.
Couple the interior heat baths by updating the
same site with a maximal coupling.  The finite coupled chain has
a stationary distribution whose marginals are the two desired
conditional laws by irreducibility. Let \(B\) be the union of
the other supports intersected with \(J\), and let \(I=J\setminus B\).
In the stationary coupling let \(p_i\) be the probability
of disagreement at \(i\), so \(p_B\le\mathbf 1_B\).
Stationarity of the disagreement indicator at a site in \(I\)
identifies its mean with the mean after its own update, since
the other updates leave that indicator fixed. The total
variation comparison preceding \eqref{screen:dob} gives
\[
 \begin{aligned}
 p_I&\le \mathsf D_{II}p_I+\mathsf D_{IB}\mathbf 1_B\\
    &\le\sum_{r=0}^{n-1}\mathsf D_{II}^r\mathsf D_{IB}\mathbf 1_B
             +\mathsf D_{II}^n p_I,\qquad
 \|\mathsf D_{II}^n p_I\|_\infty\le2^{-n}.
 \end{aligned}
\]
Thus we may sum the path weights for paths first entering \(B\)
on the last step. At already read sites \(p_i=0\).
By the tail estimate after \eqref{marks:influence}, the row
sum for steps longer than \(2T^{-3}\) in the maximum coordinate
metric is at most
\[
 \ct(1+4T^{-3})^{-d(1-\beta)/\beta}
 \le\ct T^{3d(1-\beta)/\beta}\le T^{40d}.
\]
Distinguish paths by their first such step. The row sums of
the prefix and suffix matrices of lengths \(u,v\) are bounded
by \(2^{-u}\) and \(2^{-v}\), even without the restriction
on first entry. The weight of all paths with a long step is
therefore at most
\(\sum_{u,v\ge0}2^{-u-v}T^{40d}=4T^{40d}\) per starting point.
For paths with no long step, the graph distance between the
supports bounds their length \(n\) from below by
\[
 2ndT^{-3}\ge T^{-24}/2-4dT^{-16}\ge T^{-24}/4,
 \qquad n\ge n_0:=\lceil T^{-21}/(8d)\rceil.
\]
A union bound for disagreement on \(S_l\) now gives
\[
 \begin{aligned}
 \sum_{i\in S_l}p_i
 &\le T^{-17d}\left(4T^{40d}+\sum_{n\ge n_0}2^{-n}\right)\\
 &\le 4d^{-23Ad}+
    2\exp\big(17Ad\log d-(\log 2)d^{21A-1}/8\big)
 \le\epsilon_{\mathrm{risk}}/4 .
 \end{aligned}
\]
This bounds the difference of the two conditional means of
\(Z_l\) since \(0\le Z_l\le1\). Averaging one boundary condition
proves \eqref{screen:boundary}. In particular, for every
nonnegative \(\mathscr F_{-l}\)-measurable \(H'\) with
\(\pi H'>0\),
\[
 \left|\frac{\pi(H'Z_l)}{\pi H'}-\pi Z_l\right|
 =\frac{\big|\pi[H'(\pi(Z_l\mid\mathscr F_{-l})-\pi Z_l)]\big|}{\pi H'}
 \le\epsilon_{\mathrm{risk}}/4 .
\]

\subsection{Counting full reads caused by conditional risk}
\label{screen:alarms}

\begin{lemma}\label{screen:alarm}
After \(\mathscr H_{\rm g}\), consider any finite sequence of
the permitted operations.
Count a site at most once, deciding just before its answer
whether to count it. It may be counted only if selected for
a full read with conditional risk exceeding
\(\epsilon_{\mathrm{risk}}\). Let \(Z\) be the set so counted.
For deterministic lattice balls \(S_l=B_{R_A+2}(x_l)\),
\(1\le l\le k\), with centers separated by lattice distance
greater than \(T^{-24}/2\),
\begin{equation}\label{screen:alarmprob}
 \PP\{|Z\cap S_l|\ge d^{R/200}\ \text{for every }l\}
                                  \le \exp(-k d^{55}).
\end{equation}
This probability is unconditional. It permits preliminary reads
and intervening pair answers under the information rules above.
The sequence may stop at a history-dependent time.
\end{lemma}
\begin{proof}
Fix a deterministic set \(F\). Denote the information through
operation \(j\) by \(\mathscr F_j\), with
\(\mathscr F_0=\mathscr H_{\rm g}\), and the information after
choosing the next query but before its answer by
\(\mathscr F_{j-}\) for operation \(j\ge1\). Hence
\[
 \mathscr F_{j-1}\subseteq\mathscr F_{j-}\subseteq\mathscr F_j.
\]
Only fresh auxiliary randomness may be added at the choice stage. The query, including its endpoints
and the decision whether to count it, is
\(\mathscr F_{j-}\)-measurable. All forced answers are included
in \(\mathscr F_j\).

Let \(\mathcal F_0=F\) and \(C_0(F)=0\). Write \(I_j=1\)
when we count a site \(z\in\mathcal F_{j-1}\) at operation \(j\),
and \(I_j=0\) otherwise. For \(I_j=1\) delete \(z\) from
\(\mathcal F_{j-1}\) to obtain \(\mathcal F_j\). For \(I_j=0\)
retain the whole set, even if other sites are read. Then
\(\mathcal F_j\) and \(C_j(F)=\sum_{u\le j}I_u\) are both known
before the answer. Define
\[
 Y(D)=\exp\Big(\lambda_0\sum_{i\in D}b_i\Big),
 \qquad c=1+\lambda_0\epsilon_{\mathrm{risk}}/4.
\]
The random variables \(b_i\) are the original functions of the
full field throughout this argument.

On an atom of \(\mathscr F_{j-}\) with \(I_j=1\), let
\(\pi=\E[\,\cdot\mid\mathscr F_{j-}]\). By \eqref{screen:cover}
and Lemma~\ref{screen:tilt} with \(\mathcal F=\mathcal F_j\),
\[
 \frac{\pi[Y(\mathcal F_j)b_z]}{\pi Y(\mathcal F_j)}
 \ge\pi b_z-\ct\lambda_0d^{2C_0}
 \ge\epsilon_{\mathrm{risk}}(1-\ct d^{-10})
 \ge\epsilon_{\mathrm{risk}}/4 .
\]
The tilt hypothesis follows from
\(\lambda_0d^{C_0}=d^{-C_0-N_0-10}\). On this atom,
\[
 \begin{aligned}
 \pi Y(\mathcal F_{j-1})
 &=\pi[Y(\mathcal F_j)e^{\lambda_0 b_z}]\\
 &\ge\pi Y(\mathcal F_j)+\lambda_0\pi[Y(\mathcal F_j)b_z]
 \ge c\,\pi Y(\mathcal F_j).
 \end{aligned}
\]
For \(I_j=0\) the two sets coincide. Consequently the
nonnegative adapted process
\(M_j=c^{C_j(F)}\E[Y(\mathcal F_j)\mid\mathscr F_j]\)
satisfies
\[
 \begin{aligned}
 \E[M_j\mid\mathscr F_{j-}]
 &=c^{C_{j-1}(F)}c^{I_j}
          \E[Y(\mathcal F_j)\mid\mathscr F_{j-}]\\
 &\le c^{C_{j-1}(F)}
          \E[Y(\mathcal F_{j-1})\mid\mathscr F_{j-}],\\
 \E[M_j\mid\mathscr F_{j-1}]&\le M_{j-1}.
 \end{aligned}
\]
In the first line the multiplier can be taken outside the
conditional expectation precisely because the deletion precedes
the answer. At the initial history the tower property gives
\[
 \E M_0=\E\big[\E[Y(F)\mid\mathscr H_{\rm g}]\big]
 =\E Y(F)\le e^{2\lambda_0 |F|d^{-P}}
\]
by the unconditional estimate \eqref{screen:mgf}. At termination
let \(N_b(F)=|Z\cap F|\). Since \(Y(D)\ge1\),
Markov's inequality and \(\log c\ge\lambda_0\epsilon_{\mathrm{risk}}/8\)
give, for \(h>0\),
\begin{equation}\label{screen:ordinary}
  \PP\{N_b(F)\ge h\}\le
       \exp\left(2\lambda_0 |F|d^{-P}-\lambda_0\epsilon_{\mathrm{risk}} h/8\right).
\end{equation}
For a bounded stopping time this follows by leaving \(M_j\)
constant after the last operation. For an almost surely finite
sequence use the same bound through operation \(n\) and let
\(n\) increase, since \(\{C_n(F)\ge h\}\uparrow\{N_b(F)\ge h\}\).

Take \(F=\bigcup_l S_l\).  The balls are disjoint and
\(|F|\le \ct_{R_A+2}k d^{R_A+2}\). On the
event in \eqref{screen:alarmprob} we may take
\(h=k d^{R/200}\). The exponent in \eqref{screen:ordinary}
is at most
\[
 \ct_{R_A+2} k d^{R_A+2-P-C_2}
       -\tfrac{k}{8} d^{R/200-C_2-N_0}\le-kd^{60}
\]
by \eqref{screen:radii}. This proves \eqref{screen:alarmprob}.
\end{proof}

\subsection{The screening procedure and the record of pair tests}
\label{screen:heat}

For the rest of the initialization put
\[
 u=d^{-48},\qquad M=d^{35},\qquad
 s_0=\frac{1}{2000A(M+1)},\qquad
 \varpi_{ij}=(1+\dist_\infty(i,j))^{s_0}.
\]
All the arguments here allow any \(0\le s_0\le(2000A)^{-1}\).
A pair \(i,j\) is eligible for a new test if its endpoints
are distinct and unread, the pair has never been tested, all
risks pass \eqref{screen:risk}, and
\begin{equation}\label{screen:hot}
 \dist_\infty(i,j)\le T^{-2},\qquad
              \varpi_{ij}|W^{\mathrm{pre}}_{ij}|>u/2 .
\end{equation}
Thus every new edge has maximum coordinate length at most
\(T^{-2}<T^{-3}\). We impose no pair condition beyond this range.

The set of pairs queried is empty at \(\mathscr H_{\rm g}\).
Choose in fixed order whenever necessary. Perform the
following operations in order, returning to (i) after each
individual read or pair test and any resulting forced reads.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If any unread site fails \eqref{screen:risk}, select one
for a full read, including the resulting forced reads.
\item Otherwise, if any unread site has already been involved
in \(\lfloor d^{400}\rfloor\) pair queries, select one such
site for a full read, again including the forced reads.
\item If neither rule applies, compute \(\kappa^*\) and
\(W^{\mathrm{pre}}\). Query one eligible pair if there is one.
Count this query permanently at both endpoints, for either
answer, and complete the operation as in Section~\ref{screen:laws}.
\item When no rule applies, stop.
\end{enumerate}
Every operation permanently reads at least one new site or
queries a previously untested pair. Thus there are at most
\(V_{\vol}+\binom{V_{\vol}}2\) operations. The degree bound
in \eqref{marks:table} holds at every stage, since a site at
the threshold is read before any further pair query.
The graph \(H_0\) retains every negative answer even when
one or both endpoints leave the unread set. At termination
all previously tested pairs within \(J\) have negative answers,
and
\begin{equation}\label{screen:unqueried}
 \varpi_{ij}|W^{\mathrm{pre}}_{ij}|\le u/2
 \quad(i,j\in J,\ i\ne j,\ j\notin H_0(i),\
                    \dist_\infty(i,j)\le T^{-2}).
\end{equation}
We retain the separate record of all lost final segments
of label lists. Freezing the sites in that record before
the first ordinary observation leaves all times available
to each remaining active site as far as the known marks are
concerned. Frozen unread sites retain the information clock
of Section~\ref{sec:marks}.

\paragraph{Local variables for the queried pairs.}
Use the same \(Y_{ij}\) of \eqref{screen:ct} throughout screening,
setting them to zero when \(i\notin\mathcal J\) or
\(j\notin\mathcal C_i\). Put \(\mathcal C_i=\varnothing\) when
\(i\notin\mathcal J\).
Define the fixed local variables
\begin{equation}\label{screen:localheat}
 Z_{ij}=
 \frac{\ind_{\{j\in\mathcal C_i,\ |Y_{ij}|\ge d^{-48.1}\}}|Y_{ij}|}
                 {1+\sum_{k\in\mathcal C_i}|Y_{ik}|^4}.
\end{equation}
They satisfy \(0\le Z_{ij}\le1\) and
\(\sum_j Z_{ij}\le d^{145}\) at every configuration, by
\(|Y_{ij}|\le d^{144.3}|Y_{ij}|^4\) in the numerator's range.
Whenever \eqref{screen:hot} is queried, in either orientation
\begin{equation}\label{screen:heatmean}
                            \pi Z_{ij}\ge d^{-49}.
\end{equation}
Indeed \(\varpi_{ij}\le d^{.002}\) on \(\mathcal C_i\) in large
dimension.  Equations \eqref{screen:preest} and \eqref{screen:ct}
give
\(\pi |Y_{ij}|\ge \tfrac12 d^{-48.002}-e^{-d^3}\).
When \(i\in L_{\mathrm{good}}\), the denominator in
\eqref{screen:localheat} is bounded by
\[
 1+8d^{-.63}+8T^{-3d}e^{-4d^3}\le3
\]
by \eqref{screen:rowinput}, \eqref{screen:ct} and
\(|\mathcal C_i|\le T^{-3d}\). On the remaining event the
contribution to \(\pi |Y_{ij}|\) is at most
\(\epsilon_{\mathrm{risk}}(d^{2(A+10001)}+1)\).
Removing also the range \(|Y_{ij}|<d^{-48.1}\) leaves
\[
 \pi Z_{ij}\ge\tfrac13\big(\tfrac12 d^{-48.002}-e^{-d^3}
     -\epsilon_{\mathrm{risk}}(d^{2(A+10001)}+1)-d^{-48.1}\big)
      \ge d^{-49}.
\]
This argument uses the local approximation only in the proof of
the count. The actual test uses the exact conditional expectation.

\paragraph{The accumulated degree.}
For \(k\) specified sites \(i_l\) separated by lattice distance
greater than \(T^{-24}/2\), the probability that every one of them
reaches the degree threshold is at most
\begin{equation}\label{screen:full}
                              \exp(-k d^{100}).
\end{equation}
The estimate holds conditionally on \(\mathscr H_{\rm g}\).
Condition on this preliminary history and use the filtration
of Lemma~\ref{screen:alarm}. For each \(l\), initially take
\(\mathcal F_l=\mathcal C_{i_l}\). Remove \(j\) from
\(\mathcal F_l\) precisely when the query \(\{i_l,j\}\) is
chosen, before its answer. Keep the terms of sites that leave
without such a query. Since the graph length of a tested pair is
at most \(dT^{-2}<T^{-24}/2\), each query causes at most one
of these deletions.

Suppose an entry \(Z_{i_l j}\) is being removed. With all
lists evaluated after this deletion and \(\lambda_1=d^{-146}\),
the remaining exponential factors as \(H' H_l\), where
\[
 H'=\exp\Big(\lambda_1\sum_{r\ne l}
             \sum_{v\in\mathcal F_r} Z_{i_r v}\Big),
 \qquad H_l=\exp\Big(\lambda_1\sum_{v\in\mathcal F_l}Z_{i_l v}\Big).
\]
Conditional on the information before the answer, the lists
are fixed. Each \(Z_{i_r v}\) is a function of the marks in
\(Q_{T^{-16}}(i_r)\) by \eqref{screen:ct}. Thus \(H'\) is a
tilt of the other supports in \eqref{screen:boundary}, and
\(1\le H_l\le\exp(\lambda_1 d^{145})=e^{1/d}\) everywhere.
By \eqref{screen:heatmean},
\[
 \begin{aligned}
 \frac{\pi(H'H_l Z_{i_l j})}{\pi(H'H_l)}
 &\ge e^{-1/d}\frac{\pi(H' Z_{i_l j})}{\pi H'}\\
 &\ge e^{-1/d}(d^{-49}-\epsilon_{\rm risk}/4)\ge d^{-49}/3 .
 \end{aligned}
\]
In particular \(\pi(H'H_l e^{\lambda_1 Z_{i_l j}})
\ge(1+\lambda_1d^{-49}/3)\pi(H'H_l)\).
Let \(N\) be the number of removals so far. The same conditional
expectation calculation as for \(M_j\) in Lemma~\ref{screen:alarm}
now applies with multiplier \(1+\lambda_1 d^{-49}/3\) and
residual exponential \(\exp(\lambda_1\sum_l\sum_{j\in\mathcal F_l}
Z_{i_l j})\). At termination, since this exponential is at least
one, we have
\[
 \E[(1+\lambda_1d^{-49}/3)^N\mid\mathscr H_{\rm g}]
 \le \exp(\lambda_1 k d^{145}).
\]
On the stated event \(N\ge k\lfloor d^{400}\rfloor\).
Markov's inequality then bounds the probability by
\[
 \exp(\lambda_1 k d^{145}-c\lambda_1 k d^{400-49})
       =\exp(k/d-ckd^{205})\le\exp(-kd^{100}),
\]
as claimed in \eqref{screen:full}. The number of times a pair
can cross the numerical threshold before it is tested is
irrelevant to the estimate.

\subsection{The size and spatial distribution of the read set}

Let \(U_0=U_{\mathrm{rd}}\) at the end of screening. Partition
it as
\[
 \mathscr A_0=U_{\rm pre}\cup
 \{\text{anchors selected in steps (i) or (ii)}\},
 \qquad \mathscr D_0=U_0\setminus\mathscr A_0 .
\]
This counts only anchors. For the spatial estimates put
\begin{equation}\label{screen:prelist}
 \mathscr D_{\rm pre}
    =\widehat{\mathscr D}_{\rm init}\cup\mathscr D_{\rm list}
\end{equation}
with both sets from Section~\ref{marks:counting}. The set may
be taken at the end of screening or at any prefix of the initial
ordinary layers without protections, with
\(R_n^{\mathrm{mark}}=0\). It contains \(\mathscr D_0\).
Indeed, the conflict operation is covered by
\eqref{marks:costset}. All other anchors outside \(\mathscr A_0\)
read in screening are positive pair endpoints or forced answers
to operations with kept lists. The cover also counts the passive
changes in \eqref{marks:costset}, and \(F_n(i)\) on ordinary
hits even at pending sites or on a rejected proposal. As in
Section~\ref{marks:counting}, the enlargement imposes no extra
observation or installation.

\begin{proposition}\label{screen:counts}
Uniformly over the permitted energies, periods and terminal times,
\begin{equation}\label{early:initialmean}
                      \E |U_0|/V_{\vol}=o_d(p).
\end{equation}
Fix \(c_*>0\) and radii \(L_*,r_{\mathrm{col}}>0\) independent of \(d\).
For \(k\) specified sites \(x_l\) separated by graph distance
greater than \(T^{-24}\), the probability that for every \(l\)
some \(y_l\in B_{L_*}(x_l)\) satisfies at least one of
\begin{equation}\label{early:heavy}
 \begin{aligned}
  |\mathscr A_0\cap B_{R_A+2}(y_l)|&>c_*d^{K_A},\\
  |\mathscr D_{\mathrm{pre}}\cap B_{R_D+2}(y_l)|&>c_*d^{K_D},\\
  |\mathfrak B\cap B_{r_{\mathrm{col}}}(y_l)|&>d^{390}
 \end{aligned}
\end{equation}
is at most \(\exp(-kd^{50})\).
The radii allow counting the other leaf of each three-site
path represented in a set. Indeed, at radius \(R_\nu\) this
enlarged count is at most twice the original count at radius
\(R_\nu+2\).
\end{proposition}

\begin{proof}
For a given \(i\), let \(I_j\) indicate selection at the \(j\)th
operation for excessive conditional risk at \(i\). It is known
before that answer and \(\sum_j I_j\le1\). With \(\pi_{j-}\)
denoting the corresponding conditional expectation,
\begin{align*}
 \epsilon_{\mathrm{risk}}\,\PP\{\text{a risk read at }i\}
 &\le \sum_j \E[I_j\pi_{j-}\{i\in\mathcal J\setminus L_{\mathrm{good}}\}]\\
 &=\E\big[\ind_{\{i\in\mathcal J\setminus L_{\mathrm{good}}\}}\sum_j I_j\big]
 \le 2d^{-P}
\end{align*}
by \eqref{screen:cover} and \eqref{screen:mgf}.
Lemma~\ref{cut:color}, \eqref{screen:full} for one root and
\eqref{marks:costmean} now give
\[
 \frac{\E|U_0|}{V_{\vol}}
 \le d^{-10}+2d^{N_0-P}
                  +e^{-d^{100}}+o_d(p)=o_d(p).
\]
Here \(d^{-10}/p=d^{-8.7}\), \(d^{N_0-P}/p=d^{N_0-P+1.3}\)
and \(e^{-d^{100}}/p=\exp(1.3\log d-d^{100})\) all tend to zero
by \eqref{screen:radii}.

Fix \(y_l\in B_{L_*}(x_l)\) and consider one type of excess
in all \(k\) balls. Apply \eqref{cut:manybad} with
\(b_0=\max(r_{\mathrm{col}},R_A+8004)\).
If \(|\mathfrak B\cap B_{b_0}(y_l)|\le d^{390}\), then
\[
 \begin{aligned}
 B_*\cap B_{R_A+2}(y_l)
 &\subseteq\bigcup_{w\in\mathfrak B\cap B_{b_0}(y_l)}B_{8002}(w),\\
 |B_*\cap B_{R_A+2}(y_l)|
 &\le d^{390}|B_{8002}(0)|\le\ct d^{8392}.
 \end{aligned}
\]
If fewer than \(d^{R/200}\) risk reads occur in the same ball,
their combined contribution with \(B_*\) is at most
\[
                 \ct d^{8392}+d^{R/200}=o(d^{K_A}).
\]
The risk excess is covered by \eqref{screen:alarmprob}.
For the degree contribution, one site reaching the threshold
in each ball costs at most
\((2d)^{(R_A+3)k}\exp(-kd^{100})\) by \eqref{screen:full}.
The separations used in these two estimates are greater than
\(T^{-24}/2\) even after all the fixed-radius choices.
For the second line of \eqref{early:heavy} use
\eqref{marks:costtail} with \(h=R_D+2<10^{12}\), giving the
upper bound \(\exp(-kd^{65})\). The balls are disjoint.

For each center choose a witness among the four events of
excessive bad centers, excessive risk reads, existence of a
site at the degree threshold and excessive list size. At least
\(\lceil k/4\rceil\) witnesses have one type. Each of the four
joint estimates on a prescribed subfamily of \(j\) centers is
at most \(e^{-jd^{55}}\) for large \(d\), since the logarithm of
the extra degree factor per center is only
\((R_A+3)\log(2d)\). Summing over the type, subfamily and the
choices of \(y_l\) yields
\[
 4\cdot 2^k(2d)^{(L_*+1)k}\exp(-kd^{55}/4)
                   \le\exp(-kd^{50}).
 \qedhere
\]
\end{proof}

\section{The phase after installation of the read anchors}
\label{sec:phasebridge}

At the two heights used in screening the variance change on an
unread site is small compared with its original variance. The
read sites change as well, and a large positive diagonal need
not have a bounded derivative. We introduce one additional
coordinate at each such site, making its reciprocal the variable
diagonal. The finite difference in the enlarged matrix then has
the same sign of its imaginary part on every moving coordinate.
This sign converts the two diagonal tests into a lower bound
for the phase deficit of each column.

\subsection{Hypotheses and conclusion}

\paragraph{Scale hierarchy guide.}
Let \(T=T_0=d^{-A}\), \(A\ge10^{14}\), and take
\[
 \rho=T d^{-.1},\qquad
 0\le t=T_m\le\rho_{\rm p}\le T d^{-5000},\qquad
 b=a/\sqrt{1-t},\quad b^{-1}\le T .
\]
The first comparison has size \(\rho/T=d^{-.1}\) relative to
the unread damping. The scale \(\rho_{\rm p}/T\le d^{-5000}\)
is reserved for columns on which only a weaker observation
inequality is available. None of the estimates will require
a lower bound for \(t\).

Consider disjoint subsets \(J,U,V\) of a finite index set \(\Lambda\).
The sites in \(J\) have negative reports. On the read sets \(U,V\)
the signs are known. Write \(U_\pm,V_\pm\) for their two classes,
with the plus sign corresponding to the high value. The set \(V\)
is optional. Its values remain fixed during the two tests.

Consider \(\mathcal B_s=K+\diag y(s)\), \(G_s=\mathcal B_s^{-1}\) for
\(s=\rho,2\rho\), with \(K\) real symmetric. On \(J\cup U\) put
\begin{equation}\label{phasebridge:reports}
 \begin{aligned}
 y_i(s)&=\frac{b(1+\mu_i(s))\kappa_i}{\kappa_i+b(1-\mu_i(s))},\\
 \mu_i(s)&=
 \begin{cases}
 -\sqrt{1-T}\sqrt{(1-s)/(1-t)}& i\in J,\\
    X_i\sqrt{1-\omega_i s}&i\in U,\quad X_i\in\{-1,1\}.
 \end{cases}
 \end{aligned}
\end{equation}
The \(\kappa_i\) belong to a fixed compact subset of \(\C_-\)
and are the same for both tests. Each \(0\le\omega_i\le1\) is fixed
throughout the two tests. A read site may instead have its true
value \(0\) or \(2a\) in both tests, in which case set \(\omega_i=0\).
All other \(y_i\) are fixed with
\(\Im y_i\le0\). Assume \(y_i\ne0\) on \(V_+\). For the coordinate
inclusion \(\iota_F:\C^F\longrightarrow\C^\Lambda\), assume
\begin{equation}\label{phasebridge:columns}
    \|K\iota_{U_+\cup V_+}\|\le d^{10}.
\end{equation}
This condition involves only anchor columns. It imposes no bound on
large real entries between passive sites.

Write \(h_i=-\Im y_i(\rho)\). Let \(\mathcal S\) be a further set,
disjoint from \(J,U,V\), and put
\[
   \mathcal O(v)=\|(1+|y(\rho)|)v\|_{\ell^2(J\cup\mathcal S)} .
\]
The heights on this set must satisfy
\begin{equation}\label{phasebridge:soft}
    h_i\ge c_1 T d^{-.001}(1+|y_i(\rho)|)^2
                             \qquad(i\in J\cup\mathcal S).
\end{equation}
The set \(\mathcal S\) may be empty. Assume the following observation
inequality for all \(v\in\C^\Lambda\), at the first test only,
\begin{equation}\label{phasebridge:observe}
 \|v_U\|+\|(y(\rho)v)_U\|
   \le \ct d^{100}\|\mathcal B_\rho v\|+\ct d^{.005}\mathcal O(v).
\end{equation}
It suffices to use this inequality for the fixed configuration at
which the two tests are made. In particular there is no requirement
on the smallest height outside \(J\cup\mathcal S\).
For the installed anchors, Proposition~\ref{goodobs:main}
gives \eqref{phasebridge:observe} by taking \(f=0\)
in \eqref{goodobs:bound} with \(O=J\cup\mathcal S\)
and the present \(U\) equal to \(U_{\rm good}\).
For the additional coordinates in \(V\), the rough estimate
\eqref{goodobs:rough} permits a loss of order \(d^{550}\).

Let \(c_\bullet\) belong to a fixed compact subset of \(\C_-\)
and write \(\theta=\arg(1/c_\bullet)\). Suppose
\(|\cos\theta|\ge1/5\), as holds for \(c_\bullet=c+o(1)\) with
\(c=1/g\), \(g=(e+\ii\sqrt{4-e^2})/2\), \(11/20\le e\le3/5\).
Choose any \(J_0\subseteq J\), possibly after computing both inverses.
The reports at all sites in \(J\) vary according to
\eqref{phasebridge:reports}, including the untested set
\(J\setminus J_0\). For \(r_i\in\{1,2\}\) on \(J_0\) the only
diagonal hypotheses are
\begin{equation}\label{phasebridge:tests}
 \begin{aligned}
 \max_{i\in J_0}\left(
   |\kappa_i-r_i c_\bullet|+
   |(G_\rho)_{ii}-(r_i c_\bullet)^{-1}|
                \right)&\le\ct d^{-.12},\\
 \max_{i\in J_0}|(G_{2\rho})_{ii}-(G_\rho)_{ii}|
                                      &\le\ct d^{-.13}.
 \end{aligned}
\end{equation}
Changing the first diagonal target to
\((\kappa_i+y_i(\rho))^{-1}\) is equivalent up to the constant.
We use zero for empty maxima of nonnegative quantities. Existence
of the second inverse follows from the first test alone under the
preceding hypotheses, as shown in the proof below.

\begin{theorem}[Phase at the first test]\label{phasebridge:main}
Assume that the first inverse exists and that
\eqref{phasebridge:reports}--\eqref{phasebridge:tests} hold.
With \(t_i=1-\mu_i(\rho)^2\) on \(J\), use
\eqref{phase:coordinates} and define the kernels on \(J_0\) by
\[
 W=\off\big(b\sqrt A\,(G_\rho)_{J_0J_0}\sqrt A\big),\qquad
 \mathcal P_{ij}=\sqrt{t_i t_j}\,W_{ij}^2 .
\]
For a constant \(c_2>0\), uniformly for large \(d\),
\begin{equation}\label{phasebridge:gap}
       \Re(\Id_{J_0}-\mathcal P)\succeq c_2 d^{-.011}\Id_{J_0} .
\end{equation}
All constants may depend on the compact sets and the constants in
the hypotheses, independently of the period and of the two heights.
\end{theorem}

\begin{theorem}[Installation]\label{phasebridge:install}
Assume the hypotheses of Theorem~\ref{phasebridge:main}. If we
also change values on \(V\), suppose that for all \(v\)
\begin{equation}\label{phasebridge:totalobs}
 \|v_V\|+\|(y(\rho)v)_V\|\le
        \ct d^{550}\big(\|\mathcal B_\rho v\|+\mathcal O(v)\big).
\end{equation}
On \(U_-\) and \(V_-\) change \(y\) by at most \(\ct\rho\) and
\(\ct\rho_{\rm p}\), respectively. On \(U_+\) and \(V_+\) allow
changes of the same respective sizes in \(1/y\), with the final
values finite and nonzero. On \(J\) return to
\(\mu_i=-\sqrt{1-T}\), with a change of at most \(\ct d^{-.089}\)
in each \(\kappa_i\). On \(J\setminus J_0\) one can more generally
change \(y_i\) by at most \(\ct T d^{-.089}\).
Leave all remaining values fixed. With
superscript \({\rm f}\) denoting the new state, its inverse exists and
\begin{equation}\label{phasebridge:rowtransfer}
 \begin{aligned}
 \max_{i,j\in J_0}|G^{\rm f}_{ij}-(G_\rho)_{ij}|
       + T\|(G^{\rm f}-G_\rho)_{JJ}\|&\le\ct d^{-.089},\\
 \sqrt T\sup_{i\in J_0}\|(G^{\rm f}-G_\rho)_{i,J}\|_2+
                 \|\mathcal P^{\rm f}-\mathcal P\|&\le\ct d^{-.089},\\
 \Re(\Id_{J_0}-\mathcal P^{\rm f})&\succeq d^{-.025}\Id_{J_0} .
 \end{aligned}
\end{equation}
These conclusions also apply on any further principal compression
with the physical diagonal fixed. The allowed replacements include
the true potentials \(0,2a\) on \(U\), or their terminal reports
\(X_i\sqrt{1-t}\) at any cavities in a fixed compact set.
The same conclusion holds on \(V\) if its initial values are
reports \(X_i\sqrt{1-\rho_{\rm p}}\) with cavities in that
compact subset of \(\C_-\).
\end{theorem}

\subsection{High values as reciprocal diagonal entries}

Let \(F=U_+\cup V_+\), \(P=\iota_F\), and let \(Y_s\) denote
\(\diag y(s)\) with zeros on \(F\). Enlarge the matrix to
\begin{equation}\label{phasebridge:lift}
 \mathbb B_s=
 \begin{pmatrix}
   K+Y_s & P\\ P^{\trp}&-\diag(1/y_i(s): i\in F)
 \end{pmatrix},\qquad \mathbb G_s=\mathbb B_s^{-1}.
\end{equation}
Use a hat to distinguish the extra copies of the high indices.
With \(D_s=\diag(y_i(s):i\in F)\) the Schur complement of
\(-D_s^{-1}\) is \(K+Y_s+PD_sP^{\trp}=\mathcal B_s\). In
particular, the two matrices are invertible simultaneously,
and block multiplication gives
\[
 \mathbb G_s=
 \begin{pmatrix}
 G_s & G_sPD_s\\
 D_sP^{\trp}G_s & -D_s+D_sP^{\trp}G_sPD_s
 \end{pmatrix}.
\]
This formula identifies the original block without requiring
a bound on \(D_s\). Define
\[
   X=J\cup U_-\cup\widehat U_+,\qquad
   Y=V_-\cup\widehat V_+,\qquad
   H=-\Im\mathbb B_\rho,\quad D_0=\diag(h_i\ind_{i\in J_0}).
\]
Here \(Y\) as an index set is distinct from the diagonal \(Y_s\).
The matrix \(H\) is diagonal and nonnegative. Its entry at
\(\widehat i\) for \(i\in F\) is
\(\Im(1/y_i(\rho))=h_i/|y_i(\rho)|^2\), and its entry at the
original copy of \(i\) is zero. We write \(\Pi_Z\) for the
coordinate projection onto a set \(Z\) in the enlarged space.

Write \(\mathbb B=\mathbb B_\rho,\ \mathbb G=\mathbb G_\rho\).
For \(\mathbb B(v,q)^{\trp}=(w,z)^{\trp}\), put \(u=v-Pz\).
The lower block equation gives
\(P^{\trp}u=P^{\trp}v-z=D_\rho^{-1}q\). Since \(Y_\rho P=0\),
\[
 \begin{aligned}
 \mathcal B_\rho u
 &=(K+Y_\rho)(v-Pz)+PD_\rho P^{\trp}u\\
 &=(K+Y_\rho)v+Pq-KPz=w-KPz.
 \end{aligned}
\]
For \(f=(v,q)^{\trp}\) the sets \(J,\mathcal S\) are disjoint
from \(F\). Hence \eqref{phasebridge:columns} and
\eqref{phasebridge:soft} give
\[
 \begin{aligned}
 \|\mathcal B_\rho u\|&\le\|w\|+d^{10}\|z\|
                     \le2d^{10}\|\mathbb B f\|,\\
 \mathcal O(u)&=\mathcal O(v)
   \le\ct d^{.0005}T^{-1/2}\|\Pi_{J\cup\mathcal S}\sqrt H f\|.
 \end{aligned}
\]
For \(X\), the three terms to control are
\[
 \begin{aligned}
 \|\Pi_X f\|
 &\le \|u_J\|+\|u_{U_-}\|+\|(y(\rho)u)_{U_+}\|\\
 &\le \ct d^{100}\|\mathcal B_\rho u\|
         +(1+\ct d^{.005})\mathcal O(u)
 \end{aligned}
\]
by \eqref{phasebridge:observe}. For \(Y\), when
\eqref{phasebridge:totalobs} holds, its right side bounds
\(\|u_{V_-}\|+\|(y(\rho)u)_{V_+}\|\).
Since \(100+10,550+10\le600\), \(.005+.0005=.0055\) and
\(550+.0005<551\), both estimates take the form
\begin{equation}\label{phasebridge:lifting}
 \|\Pi_Z f\|\le
 \ct d^{600}\|\mathbb B f\|+
 \frac{\ct d^{a_Z}}{\sqrt T}\|\Pi_{J\cup\mathcal S}\sqrt H f\|,
 \qquad a_X=.0055,\qquad a_Y=551 .
\end{equation}
All assertions involving \(Z=Y\) as an observed set are
omitted when \(V\) is kept fixed and
\eqref{phasebridge:totalobs} is unavailable.

The Ward identities give
\begin{equation}\label{phasebridge:ward}
 \Im\mathbb G=\mathbb G^*H\mathbb G
             =\mathbb G H\mathbb G^*,\qquad
           \|\sqrt H\mathbb G\sqrt H\|\le1 .
\end{equation}
In fact the two factorizations
\[
 \begin{aligned}
 \mathbb G-\mathbb G^*
 &=\mathbb G^*(\mathbb B^*-\mathbb B)\mathbb G
 =\mathbb G(\mathbb B^*-\mathbb B)\mathbb G^*,\\
 \mathbb B^*-\mathbb B&=2\ii H
 \end{aligned}
\]
give the identities. With \(Q=\sqrt H\mathbb G\sqrt H\) this
implies \(Q^*Q=\Im Q\), whence
\(\|Q\|^2=\|\Im Q\|\le\|Q\|\). For the observed sets \(Z,Z'\)
we also have
\begin{equation}\label{phasebridge:inverse}
 \begin{aligned}
  \|\Pi_Z\mathbb G\Pi_{Z'}\|&\le
                 \ct d^{a_Z+a_{Z'}}/T,\\
  \|\sqrt H\mathbb G\Pi_Z\|+\|\Pi_Z\mathbb G\sqrt H\|
      +\sup_{i\in J_0}\|\Pi_Z\mathbb G\delta_i\|
             &\le\ct d^{a_Z}/\sqrt T .
 \end{aligned}
\end{equation}
To see this, let \(v=\mathbb G u\) for a unit \(u\) supported on
\(Z'\). Then \(\|\sqrt H v\|^2\le\|\Pi_{Z'}v\|\).
Applying \eqref{phasebridge:lifting} first at \(Z'\) gives
\[
   \|\Pi_{Z'}v\|\le\ct d^{600}
          +\ct d^{a_{Z'}}T^{-1/2}\|\Pi_{Z'}v\|^{1/2}
           \le \tfrac12\|\Pi_{Z'}v\|+\ct d^{2a_{Z'}}/T .
\]
Thus
\[
 \begin{aligned}
 \|\sqrt H\mathbb G\Pi_{Z'}\|^2
 &\le\|\Pi_{Z'}\mathbb G\Pi_{Z'}\|\le\ct d^{2a_{Z'}}/T,\\
 \|\Pi_Z\mathbb G\Pi_{Z'}\|
 &\le\ct d^{600}+\ct d^{a_Z}T^{-1/2}\|\sqrt H\mathbb G\Pi_{Z'}\|
 \le\ct d^{a_Z+a_{Z'}}/T .
 \end{aligned}
\]
The transpose of \(\sqrt H\mathbb G\Pi_Z\) is
\(\Pi_Z\mathbb G\sqrt H\). For \(u=\delta_i\), \(i\in J_0\), use
\(\|\sqrt H\mathbb G\delta_i\|^2=\Im(G_\rho)_{ii}=O(1)\)
directly in \eqref{phasebridge:lifting}. The unweighted term
is harmless since \(d^{600}\sqrt T=d^{600-A/2}=o(1)\).

\subsection{Control of the phase of a column}

Fix \(i\in J_0\). Put
\[
  w=e^{-\ii\theta}\mathbb G\delta_i,\qquad
  D_i=\Im(G_\rho)_{ii}
       -\Re\big(e^{-2\ii\theta}(\mathbb G D_0\mathbb G)_{ii}\big).
\]
The two terms are \(w^*Hw\) and \(\Re(w^{\trp}D_0w)\),
respectively, by \eqref{phasebridge:ward} and symmetry. Their
difference uses \(|z|^2-\Re(z^2)=2(\Im z)^2\) on \(J_0\), so
\begin{equation}\label{phasebridge:deficit}
   D_i=\|(H-D_0)^{1/2}w\|^2+
                    2\|\sqrt{D_0}\Im w\|^2\ge0.
\end{equation}
We claim that
\begin{equation}\label{phasebridge:orient}
             T\|\Pi_X\Im w\|^2\le\ct d^{.011}D_i+\ct d^{1200}T.
\end{equation}
In particular a large damping on a passive site must not
appear in an unweighted norm. Writing
\(\mathbb B=B_{\rm r}-\ii H\) with \(B_{\rm r}\) real and using
\(\mathbb B w=e^{-\ii\theta}\delta_i\), we obtain
\[
 \begin{aligned}
 B_{\rm r}\Im w-H\Re w&=-\sin\theta\,\delta_i,\\
 \mathbb B\Im w&=-\sin\theta\,\delta_i+H\bar w .
 \end{aligned}
\]
Remove the part of the right side involving the heights off \(J_0\),
including the heights on \(J\setminus J_0\), by putting
\(z=\mathbb G(H-D_0)\bar w\) and \(f=\Im w-z\).
Because \(D_0\) is the restriction of \(H\) to \(J_0\), we have
\(z=\mathbb G\sqrt H\,g\) with
\(g=(H-D_0)^{1/2}\bar w\) and \(\|g\|\le\sqrt{D_i}\).
Equations \eqref{phasebridge:ward} and \eqref{phasebridge:inverse}
give
\[
 \begin{aligned}
 \|\sqrt H z\|&\le\|\sqrt H\mathbb G\sqrt H\|\,\|g\|\le\sqrt{D_i},\\
 \|\Pi_X z\|&\le\|\Pi_X\mathbb G\sqrt H\|\,\|g\|
 \le\ct d^{a_X}T^{-1/2}\sqrt{D_i}.
 \end{aligned}
\]
Also \(\|\sqrt H\Im w\|\le\sqrt{D_i}\) by
\eqref{phasebridge:deficit}. The remaining source satisfies
\[
  \|\mathbb B f\|=\|-\sin\theta\,\delta_i+D_0\bar w\|
     \le 1+\|\sqrt{D_0}\|\sqrt{\Im(G_\rho)_{ii}}\le\ct
\]
because \(h_j\asymp T\) on \(J\) by
\eqref{phase:coordinates} and \eqref{phasebridge:reports}.
Since \(\|\sqrt Hf\|\le2\sqrt{D_i}\), \eqref{phasebridge:lifting}
now yields
\[
 \begin{aligned}
 \sqrt T\|\Pi_X\Im w\|
 &\le\sqrt T\big(\|\Pi_X f\|+\|\Pi_X z\|\big)\\
 &\le\ct d^{600}\sqrt T+\ct d^{a_X}\sqrt{D_i}.
 \end{aligned}
\]
Squaring and using \(2a_X=.011\) proves \eqref{phasebridge:orient}.

\subsection{A finite difference with a common sign}

The difference \(\mathbb B_{2\rho}-\mathbb B_\rho\) is supported on
\(X\). Denote it by \(\rho D\), with \(D\) diagonal. Let \(M\)
be diagonal with entries one on \(J\), \(\omega_i\) on the
corresponding \(U_-\) and \(\widehat U_+\) coordinates, and zero
elsewhere. There are constants \(c_3,\ct>0\) such that
\begin{equation}\label{phasebridge:sign}
     -\Im D\ \succeq\ c_3 M,\qquad |D|\preceq\ct M .
\end{equation}
To see this, write \(r=\sqrt{1-v}\) and suppress the index
on \(\kappa\). For negative and positive signs respectively the
diagonal and the negative reciprocal in \eqref{phasebridge:lift}
are
\[
 y_-(v,\kappa)=\frac{\kappa(1-r)}{1+r+\kappa/b},
 \qquad
 z_+(v,\kappa)=-\frac{1}{b(1+r)}-\frac{1-r}{(1+r)\kappa}.
\]
Using \(r'=-1/(2r)\) and \(1-r=v/(1+r)\) gives, uniformly for
\(0\le v\le 3T\),
\[
 \begin{aligned}
 \partial_v y_-&=\frac{\kappa(2+\kappa/b)}{2r(1+r+\kappa/b)^2}
               =\frac{\kappa}{4}+O(v+b^{-1}),\\
 \partial_v z_+&=-\frac{1/(2b)+1/\kappa}{r(1+r)^2}
               =-\frac{1}{4\kappa}+O(v+b^{-1}),
 \\
 \partial_\kappa y_-&=\frac{v}{(1+r+\kappa/b)^2},\qquad
 \partial_\kappa z_+=\frac{v}{(1+r)^2\kappa^2}.
 \end{aligned}
\]
Here \(y_-(0,\kappa)=0\) and \(z_+(0,\kappa)=-1/(2b)\).
On \(J\) the variance satisfies
\(v(s)=T+(1-T)(s-t)/(1-t)\), so \(v'(s)\in[1/2,1]\).
On the moving read coordinates \(v(s)=\omega_i s\).
The leading derivatives have negative imaginary parts bounded
away from zero, since
\(-\Im(-1/\kappa)=(-\Im\kappa)/|\kappa|^2\).
For an affected coordinate, denote its lifted diagonal by
\(\phi(v(s))\). The formula
\[
 D_{ii}=\frac1\rho\int_\rho^{2\rho}
               \partial_v\phi(v(s))v'(s)\,\dd s
\]
proves \eqref{phasebridge:sign}. Fixed coordinates have
\(D_{ii}=M_{ii}=0\).

\begin{proof}[Proof of Theorem~\ref{phasebridge:main}]
Fix \(i\in J_0\) and take \(w\) as above. On \(X\) let \(L_X=\rho\Pi_X\mathbb G\Pi_XD\).
By \eqref{phasebridge:inverse},
\[
 \|L_X\|\le\ct(\rho/T)d^{2a_X}
 =\ct d^{-.1+.011}\le1/2
\]
for large \(d\). A null vector of \(\mathbb B+\rho D\)
would satisfy \(v=-\rho\mathbb G D\Pi_Xv\), hence
\((\Id+L_X)\Pi_X v=0\), and consequently \(v=0\).
This proves existence of the second inverse. Let
\(b_i=\sqrt T\Pi_X w\) and
\(b_i'=\sqrt T e^{-\ii\theta}\Pi_X\mathbb G_{2\rho}\delta_i\).
Restricting \(\mathbb G_{2\rho}=\mathbb G-\rho\mathbb G D
\mathbb G_{2\rho}\) to the rows of \(X\) yields
\[
 \begin{aligned}
 b_i'&=(\Id+L_X)^{-1}b_i,\qquad
 \|b_i'\|\le2\|b_i\|\le\ct d^{a_X},\\
 \|b_i'-b_i\|&\le\|L_X\|\,\|b_i'\|
                  \le\ct d^{-.1+3a_X}.
 \end{aligned}
\]
By transposition,
\[
 \frac{T}{\rho}e^{-2\ii\theta}
             \big((G_\rho)_{ii}-(G_{2\rho})_{ii}\big)
       = b_i^{\trp}D b'_i
       = b_i^{\trp}D b_i+O(d^{-.1+4a_X}).
\]
The left side is \(O(d^{-.03})\) by \eqref{phasebridge:tests},
and \(-.1+4a_X=-.078\). Decompose \(b_i=x+\ii y\) with \(x,y\)
real, and write \(D=D_{\rm r}-\ii D_{\rm h}\). The transpose
in the quadratic form gives
\begin{align*}
 -\Im(b_i^{\trp}D b_i)
 &=x^{\trp}D_{\rm h}x-y^{\trp}D_{\rm h}y-2x^{\trp}D_{\rm r}y\\
 &\ge c_3\|\sqrt M x\|^2-\ct\|\sqrt M y\|^2
                    -2\ct\|\sqrt M x\|\|\sqrt M y\|\\
 &\ge (c_3/2)\|\sqrt M x\|^2
        -(\ct+2\ct^2/c_3)\|\sqrt M y\|^2\\
 &\ge (c_3/2)\|\Pi_J b_i\|^2-\ct'\|y\|^2 ,
\end{align*}
where \eqref{phasebridge:sign} and \(\Pi_J\preceq M\preceq\Id\)
were used.
In particular \eqref{phasebridge:orient} implies
\[
   \|\Pi_J b_i\|^2\le \ct d^{.011}D_i+O(d^{-.03}).
\]
On \(J_0\) compactness and the first diagonal test give
a uniform \(c_0>0\) such that
\[
 \begin{aligned}
 c_0&\le\Im(G_\rho)_{ii}
 \le D_i+\|\sqrt{D_0}w\|^2\\
 &\le D_i+\ct T\|\Pi_J w\|^2
 \le(1+\ct d^{.011})D_i+\ct d^{-.03}.
 \end{aligned}
\]
Here the first upper bound uses \eqref{phasebridge:deficit}.
Taking \(d\) so large that the last error is at most \(c_0/2\)
gives
\begin{equation}\label{phasebridge:rowgap}
                  D_i\ge c_4 d^{-.011}\qquad(i\in J_0)
\end{equation}
for a fixed \(c_4>0\).

To pass from the column estimate to a quadratic form, let
\(Z=(\sqrt{D_0}\mathbb G\sqrt{D_0})_{J_0J_0}\).
By \eqref{phasebridge:ward},
\[
 \Im Z-Z^*Z
 =\big[\sqrt{D_0}\mathbb G^*(H-D_0)\mathbb G\sqrt{D_0}\big]_{J_0J_0}
 \succeq0 .
\]
In particular \(\sum_k|Z_{jk}|^2\le u_j:=\Im Z_{jj}\) by symmetry.
With \(N_j=t_j\varrho_j^2\) and \(d_j=A_j/|A_j|\),
\eqref{phase:identity} holds exactly, and
\[
 u_j=h_j\Im(G_\rho)_{jj},\qquad
 u_j-\Re(e^{-2\ii\theta}(Z^2)_{jj})=h_j D_j .
\]
By \eqref{phase:coordinates} and the first test,
\[
 \frac{u_j}{N_j}=1+O(d^{-.12}),\qquad
 d_j=e^{-\ii\theta}+O(d^{-.12}),\qquad
 \frac{|Z_{jj}|^2}{N_j}=O(T),\qquad \frac{h_j}{N_j}\asymp1 .
\]
Indeed \(bA_j=\kappa_j/2+O(T+b^{-1})\),
\(\varrho_j=(-\Im\kappa_j)/(2|\kappa_j|)+O(b^{-1})\) and
\[
 \begin{aligned}
 \frac{h_j}{N_j}
 &=\frac{|b A_j|}{\varrho_j}
 =\frac{|\kappa_j|^2}{-\Im\kappa_j}+O(T+b^{-1}),\\
 \Im(G_\rho)_{jj}
 &=\frac{-\Im\kappa_j}{|\kappa_j|^2}+O(d^{-.12}).
 \end{aligned}
\]
Also \(h_j,N_j\asymp T\), which bounds
\(|Z_{jj}|^2/N_j=h_j^2|(G_\rho)_{jj}|^2/N_j\).
For \(v\in\R^{J_0}\), take \(f_j=v_j/\sqrt{N_j}\) in
\eqref{phase:circlebound}. The errors in the two quadratic
terms of that inequality satisfy
\[
 \begin{aligned}
 \left|\sum_j f_j^2u_j-\|v\|^2\right|
       &\le\ct d^{-.12}\|v\|^2,\\
 \left|\sum_{j,k}e^{-2\ii\theta} f_j f_kZ_{jk}^2
                  -v^{\trp}\mathcal P v\right|
 &\le\sum_j f_j^2|Z_{jj}|^2
     +\ct d^{-.12}\sum_{j,k}\tfrac12(f_j^2+f_k^2)|Z_{jk}|^2\\
 &\le\ct T\|v\|^2+\ct d^{-.12}\sum_j f_j^2u_j
 \le\ct d^{-.12}\|v\|^2.
 \end{aligned}
\]
It follows that
\[
 v^{\trp}(\Id_{J_0}-\Re\mathcal P)v
 \ge \frac{\cos^2\theta}{4}\sum_{j\in J_0}
                 v_j^2\frac{h_j}{N_j}D_j-\ct d^{-.12}\|v\|^2 .
\]
Together with \eqref{phasebridge:rowgap} and
\(|\cos\theta|\ge1/5\), this proves \eqref{phasebridge:gap}.
\end{proof}

\subsection{Returning to the reports used by the evolution}

\begin{proof}[Proof of Theorem~\ref{phasebridge:install}]
Write \(\varepsilon=d^{-.089}\) and define
\[
 L=\sqrt{T\varepsilon}\,\Pi_J+
          \sqrt\rho\,(\Pi_X-\Pi_J)+\sqrt{\rho_{\rm p}}\,\Pi_Y .
\]
Omit the last term if the values on \(V\) are fixed. In the
enlargement \eqref{phasebridge:lift}, the final matrix has the form
\(\mathbb B^{\rm f}=\mathbb B+LEL\) with \(E\) diagonal,
\(\|E\|\le\ct\). For the read sites this is the assumed bound on the
change of each low value and each reciprocal high value. At \(j\in J\),
\[
 |t_j-T|=(1-T)(\rho-t)/(1-t)\le\ct\rho .
\]
The derivative formulas for \(y_-\) and \(z_+\) above give
\[
 |y_-(T,\kappa_j^{\rm f})-y_-(t_j,\kappa_j)|
 \le\ct(\rho+T|\kappa_j^{\rm f}-\kappa_j|)
 \le\ct T\varepsilon .
\]
Here we may join the nearby cavities within a compact subset
of the lower half-plane. For arbitrary allowed read cavities,
the expansions about variance zero yield
\[
 |y_-(v,\kappa)|+\left|z_+(v,\kappa)+\frac1{2a}\right|
 \le\ct(v+|b^{-1}-a^{-1}|)\le\ct(v+t/b).
\]
In the last step we used \(b^{-1}=\sqrt{1-t}/a\).
Both the initial report and a terminal report are therefore
within \(O(\rho)\) of the true low value or the negative
reciprocal high value on \(U\), and within \(O(\rho_{\rm p})\)
on \(V\) when the stated report hypothesis holds there.

The estimates \eqref{phasebridge:inverse} also hold with \(Z\) or
\(Z'\) replaced by \(J\) and \(a_J=0\). Indeed \(h_j\asymp T\)
on \(J\), so we can use \eqref{phasebridge:ward} with
\(\Pi_J\preceq\ct H/T\), and the second line of
\eqref{phasebridge:inverse} for cross terms. Put
\[
 \delta=\sqrt\varepsilon+
    d^{a_X}\sqrt{\rho/T}+d^{a_Y}\sqrt{\rho_{\rm p}/T}
      \le \ct\sqrt\varepsilon .
\]
Here \(a_X-.05=-.0445\) and \(a_Y-2500=-1949\).
When \(V\) stays fixed we omit the last term in \(\delta\)
and the corresponding summands below.
To apply the block bounds, let \(Z\) range over \(J,X\setminus J,Y\),
let \(a_{X\setminus J}=a_X\), and denote by \(l_Z\) the
coefficient of \(\Pi_Z\) in \(L\). Then
\[
 \begin{aligned}
 \|L\mathbb G L\|
 &\le\sum_{Z,Z'}l_Z l_{Z'}\|\Pi_Z\mathbb G\Pi_{Z'}\|
 \\
 &\le\frac{\ct}{T}\Big(\sum_Z l_Z d^{a_Z}\Big)^2
 =\ct\delta^2,\\
 \sqrt T\|L\mathbb G\Pi_J\|
 +\sup_{i\in J_0}\|L\mathbb G\delta_i\|
 &\le\frac{\ct}{\sqrt T}\sum_Z l_Z d^{a_Z}
 =\ct\delta.
 \end{aligned}
\]
Since \(\|L\mathbb G LE\|=O(\delta^2)\), the inverse
exists and satisfies
\[
 \mathbb G^{\rm f}-\mathbb G
     =-\mathbb G L E(\Id+L\mathbb G L E)^{-1}L\mathbb G .
\]
The inverse in the middle has norm at most two for large \(d\).
Let \(R=L\mathbb G\Pi_J\) and \(\xi_i=L\mathbb G\delta_i\).
Restricting the formula to the original block and using symmetry
on the left, we obtain for \(i,j\in J_0\)
\[
 \begin{aligned}
 |G^{\rm f}_{ij}-(G_\rho)_{ij}|
 &\le2\|E\|\|\xi_i\|\|\xi_j\|\le\ct\delta^2,\\
 \sqrt T\|(G^{\rm f}-G_\rho)_{i,J}\|_2
 &\le2\|E\|\|\xi_i\|\sqrt T\|R\|\le\ct\delta^2,\\
 T\|(G^{\rm f}-G_\rho)_{JJ}\|
 &\le2\|E\|T\|R\|^2\le\ct\delta^2.
 \end{aligned}
\]

It remains to change the endpoint factors and the variances. Define
\[
   \widehat W_{ij}=(t_i/T)^{1/4}\,W_{ij}\,(t_j/T)^{1/4}.
\]
Then \(\mathcal P_{ij}=T\widehat W_{ij}^{\,2}\), while
\(\mathcal P^{\rm f}_{ij}=T(W^{\rm f}_{ij})^2\).
For a local continuation of the square roots in \eqref{phase:coordinates},
\[
   \big|\sqrt{bA_j^{\rm f}}-(t_j/T)^{1/4}\sqrt{bA_j}\big|
        \le\ct\varepsilon .
\]
Indeed
\[
 bA_j=\frac{\kappa_j(2+\kappa_j/b)}
              {(1+\sqrt{1-t_j}+\kappa_j/b)^2}
\]
is bounded above and away from zero, its derivatives in
variance and cavity are bounded, and
\(|t_j/T-1|\le\ct d^{-.1}\). The sign of each square root
may be fixed by continuation since the squared kernel is
independent of those signs. Denote the two diagonal factors
in the preceding comparison by \(D_{\rm f}\) and \(D_{\rm o}\),
respectively. On \(J_0\times J_0\), before removing the diagonal,
\[
 \begin{aligned}
 D_{\rm f}G^{\rm f}D_{\rm f}-D_{\rm o}G_\rho D_{\rm o}
 &=D_{\rm f}(G^{\rm f}-G_\rho)D_{\rm f}\\
 &\quad +(D_{\rm f}-D_{\rm o})G_\rho D_{\rm f}
        +D_{\rm o}G_\rho(D_{\rm f}-D_{\rm o}).
 \end{aligned}
\]
Since \(T\sum_{j\in J}|(G_\rho)_{ij}|^2
\le\ct\Im(G_\rho)_{ii}\) by \eqref{phasebridge:ward}, the
row comparison yields
\[
 \sqrt T\sup_{i\in J_0}\|\widehat W_{i,:}\|_2\le\ct,\qquad
 \sqrt T\sup_{i\in J_0}\|(W^{\rm f}-\widehat W)_{i,:}\|_2
       \le\ct\varepsilon .
\]
In particular, with \(\Delta W=W^{\rm f}-\widehat W\),
\[
 \begin{aligned}
 \sum_{j\in J_0}|\mathcal P^{\rm f}_{ij}-\mathcal P_{ij}|
 &\le T\|\Delta W_{i,:}\|_2
        \big(2\|\widehat W_{i,:}\|_2+\|\Delta W_{i,:}\|_2\big)\\
 &\le\ct\varepsilon .
 \end{aligned}
\]
Symmetry gives the same column bound, so the Schur test controls
the operator norm, also for the difference of the unsigned
kernels as in Lemma~\ref{phase:kernel}. The lower bound for the
real part persists because
\[
 c_2d^{-.011}-\ct\varepsilon
 =d^{-.025}\big(c_2d^{.014}-\ct d^{-.064}\big)
 \ge d^{-.025}
\]
for large \(d\). Restricting the quadratic form and the rows
to a further subset of \(J_0\) preserves every estimate while
the inverted matrix stays fixed.
\end{proof}

\section{The first permanent columns}\label{sec:firstselection}

There are two distinct uses of sparsity in selecting the initial
support. Local counts restrict which read anchors can be retained
as permanent columns. Later, when the postponed sites change the
matrix, the number of affected rows of the inverse in any set
can be bounded in terms of the number of postponed sites in an
enlargement of that set. We begin with this deterministic bound.

\begin{lemma}[Localization of a rank comparison]\label{pending:localrank}
Let \(A_0,A_1\) be invertible matrices on the torus with
\(\|G_i\|\le d^b\) for \(G_i=A_i^{-1}\), where \(b\ge1\).
Suppose
\[
 A_0-A_1=M+E,\qquad M=\ind_D M,\qquad
 \|E\|\le d^{-2b-h-2},\qquad h\ge0 .
\]
All off-diagonal entries of \(A_0\) have range at most three.
After excluding entries on \(D\times D\) and entries internal to
a partition into blocks of diameter at most \(d^2\), the remaining
off-diagonal entries have absolute row and column sums at most \(d^a\),
where \(a\ge0\).
Neither the excluded entries nor the diagonal need a size bound.
Write \(r=\lceil d^{a+b+4}\rceil\), \(n=\lceil b+h+2\rceil\),
\(R'=n(r+d^2+3)\) and
\(Q_j(F)=\bigcup_{x\in F}Q_j(x)\).
For every \(F\subseteq\Lambda\) and large \(d\),
\[
 \big|\{i\in F:\|(G_1-G_0)_{i,:}\|_2>d^{-h}\}\big|
 \le 32d^{2b+2h}|D\cap Q_{R'}(F)|.
\]
This holds simultaneously for all \(F\), including random sets.
\end{lemma}

\begin{proof}
We can assume \(F\ne\varnothing\). Write \(L'=G_1-G_0\),
\(\rho=r+d^2+3\), \(F_j=Q_{j\rho}(F)\) and \(D'=D\cap F_n\).
We impose two families of constraints on the input. Let \(P\)
be the orthogonal projection onto
\[
 \ker(\ind_{D'} M G_1)\cap\ker(\ind_{D'} L').
\]
Each family takes values in a space of dimension \(|D'|\),
so \(\rank(\Id-P)\le2|D'|\). The first kernel eliminates the
local part of the coefficient change, while the second will
eliminate large terms in a commutator. For \(0\le j<n\) take
\[
 \chi(x)=\big(1-\dist_\infty(F_j,C(x))/r\big)_+,
\]
where \(C(x)\) is the partition block containing \(x\).
If \(\chi(x)>0\), then \(x\) is within \(r+d^2\) of \(F_j\).
Consequently
\[
 \begin{gathered}
 \ind_{F_j}\chi=\ind_{F_j},\qquad
 Q_3(\supp\chi)\subseteq F_{j+1}\subseteq F_n,\\
 \chi M G_1P=\chi\ind_{D'} M G_1P=0 .
 \end{gathered}
\]
The last identity uses \(M=\ind_D M\). The resolvent equation
and commutation with \(\chi\) now give
\[
 \begin{aligned}
 A_0 L'&= A_0G_1-\Id=(A_0-A_1)G_1=(M+E)G_1,\\
 A_0\chi L'P&=[A_0,\chi]L'P+\chi E G_1P,\\
 \chi L'P&=G_0[A_0,\chi]L'P+G_0\chi E G_1P .
 \end{aligned}
\]
In the commutator,
\[
 [A_0,\chi]_{xy}=(A_0)_{xy}\big(\chi(y)-\chi(x)\big).
\]
The difference vanishes inside each block. A nonzero entry has
both endpoints in \(F_{j+1}\), by the range assumption. Thus the
part supported on \(D\times D\) has columns in \(D'\) and its
product with \(L'P\) vanishes. For a remaining hop from \(x\)
to \(y\) the two block distances from \(F_j\) differ by at most
\(d^2+3+d^2\). The absolute row and column sums of the remaining
commutator are therefore at most \(d^a(2d^2+3)/r\).
The Schur test and \(\|\chi\|\le1\) yield
\[
 \begin{aligned}
 \|\ind_{F_j}L'P\|
 &\le \frac{d^{a+b}(2d^2+3)}{r}\|\ind_{F_{j+1}}L'P\|
                       +d^{2b}d^{-2b-h-2}\\
 &\le d^{-1}\|\ind_{F_{j+1}}L'P\|+d^{-h-2},
 \end{aligned}
\]
since \(d^{a+b}(2d^2+3)/r\le2d^{-2}+3d^{-4}\).
Here \(F_0=F\) and \(\|L'\|\le2d^b\), whence
\[
 \|\ind_F L'P\|
 \le 2d^{b-n}+d^{-h-2}\sum_{j=0}^{n-1}d^{-j}
 \le4d^{-h-2}\le d^{-h}/2 .
\]
Let \(E_F\) be the set of rows counted in the statement. For
\(i\in E_F\) the row of \(L'(\Id-P)\) has norm greater than
\(d^{-h}/2\). Hence
\[
 \begin{aligned}
 \tfrac14 d^{-2h}|E_F|
 &\le \sum_{i\in E_F}\|[L'(\Id-P)]_{i,:}\|_2^2
 \le \|L'(\Id-P)\|_{\HS}^2\\
 &\le \rank(\Id-P)\|L'\|^2\le 8|D'|d^{2b}.
 \end{aligned}
\]
Multiplying by \(4d^{2h}\) proves the assertion. All choices,
including \(P\), can be made separately for each \(F\).
\end{proof}

\subsection{Selection of the initial permanent columns}\label{early:install}

Write \(T=T_0\). For a set \(F\), use
\(Q_b(F)=\bigcup_{x\in F}Q_b(x)\).
Recall the fully read anchors
\(U_0=\mathscr A_0\sqcup\mathscr D_0\subseteq\mathcal J\)
at the end of screening. The preliminary observation used in
Section~\ref{peel:init} has already been made. Keep its
\(V_{\rm in},F_{\rm in}\) fixed through all further observations
and put
\[
              \mathcal F_{\rm in}=B_{10R+110}(F_{\rm in}).
\]
All these sets are measurable from the current history. In
particular the test at \(F_{\rm in}\) continues to use the
mask from the preliminary observation, irrespective of subsequent
changes to the set of unread sites.

Include all known high sites outside the anchor set, intact two-site
low components of \(S\) and the fixed low pairs at retained
three-site anchors. In \(\mathcal B_{\ge4}\) take the geometric
selection of Section~\ref{peel:init}. Thus a candidate component
contributes all its low sites to the postponed set if its size
exceeds \(d^2\) or a low site in it is within \(10R+100\) of
\(F_{\rm in}\). Denote these postponed low sites by
\(\mathcal D_{\rm big}\). There is no change to known high sites
in the same component.

Let \(\mathscr R_0\) consist of all remaining known low sites in
the two-site candidate components with a reversal and in three-site
candidate components that lost their anchor. These components have
been read in full and \(\mathscr R_0\subset P_{\rm small}\).
Use as the two lists of possible additions
\[
           \mathscr A_0,\qquad \mathscr D_0\sqcup\mathscr R_0.
\]
Each anchor is one item. The other items are the true low
nearest-neighbor components of \(\mathscr R_0\), of size at most two.
An item of the latter kind is always counted by all its sites.
For a pair of lists \(A',D'\) use the inequalities
\begin{equation}\label{early:counts}
 \begin{aligned}
  |A'\cap B_{R_A+2}(z)|&\le d^{K_A}/10,\\
  |D'\cap B_{R_D+2}(z)|&\le d^{K_D}/10
 \end{aligned}
 \qquad(z\in\Lambda)
\end{equation}
with the parameters of \eqref{peel:radii}. Denote the two
original lists by \(L_A=\mathscr A_0\) and
\(L_D=\mathscr D_0\sqcup\mathscr R_0\). Form the sets
\[
 \begin{aligned}
 H_\nu&=\{z:|L_\nu\cap B_{R_\nu+2}(z)|>d^{K_\nu}/10\},\\
 E_\nu&=\mathcal F_{\rm in}\cup B_{R_\nu+2}(H_\nu)
       \qquad(\nu=A,D).
 \end{aligned}
\]
Reject an entire item of \(L_\nu\) if it meets \(E_\nu\).
The tests defining \(H_A,H_D\) use the full lists, prior
to any rejection. Write
\[
 \begin{gathered}
  V=\{\text{retained anchors in }U_0\},\qquad B_0=U_0\setminus V,\\
  \mathcal D=\mathcal D_{\rm big}\cup
          \{\text{rejected sites of }\mathscr R_0\},\qquad
  U_{\rm in}=V\sqcup\big((\Lambda\setminus\mathcal J)\setminus\mathcal D\big).
 \end{gathered}
\]
The permanent columns at initialization will be exactly \(U_{\rm in}\).
The lists
\[
  A'=V\cap\mathscr A_0,\qquad
  D'=(V\cap\mathscr D_0)\sqcup(\mathscr R_0\setminus\mathcal D)
\]
now satisfy \eqref{early:counts} at every center. Indeed for
\(L_A'=A'\) and \(L_D'=D'\) we have
\[
 |L_\nu'\cap B_{R_\nu+2}(z)|
 \le\ind_{\{z\notin H_\nu\}}|L_\nu\cap B_{R_\nu+2}(z)|
 \le d^{K_\nu}/10 .
\]
For each retained three-site anchor include its opposite leaf
in the same thin class \(U_\nu\). Since the leaf is at distance
two and is already a member of the fixed pair, this adds no
permanent column and gives
\[
 |U_\nu\cap B_{R_\nu}(z)|
 \le2|L_\nu'\cap B_{R_\nu+2}(z)|\le d^{K_\nu}/5 .
\]
For \(x\in U_\nu\), the retained item giving rise to \(x\)
is disjoint from \(B_{10R+110}(F_{\rm in})\). Hence
\(\dist(x,F_{\rm in})>10R+108\). In the retained components
of \(\mathcal B_{\ge4}\) every low site is at distance greater
than \(10R+100\) from \(F_{\rm in}\) by construction. This
verifies the distance condition of Corollary~\ref{peel:history},
and the last count verifies \eqref{peel:counts}. We obtain
\begin{equation}\label{early:base}
       \|v\|\le d^{18}\|\mathcal B_{\rm true}v\|
                         \qquad(\supp v\subseteq U_{\rm in}).
\end{equation}
In particular all installed components carrying strong edges
have size at most \(d^2\).

Each rejected item has diameter at most two and meets
\(E_\nu\), so
\[
 L_\nu\setminus L_\nu'\subseteq B_2(E_\nu)
 \subseteq B_2(\mathcal F_{\rm in})\cup B_{R_\nu+4}(H_\nu).
\]
Every low site in \(\mathcal D_{\rm big}\) belongs to a candidate
component of size greater than \(d^2\) or one that meets
\(\mathcal F_{\rm in}\).
The indivisible units for restoration of \(\mathcal D\) are its
connected components in the true low nearest-neighbor graph,
as in Section~\ref{peel:init}. All strong edges meeting \(\mathcal D\)
are internal to these units. In particular there is no requirement
that the remaining low sites of a candidate component split by
high sites be restored at the same time.

Write \(K_{\rm s}\) for the strong edge part of \(K\) and
\(P_C\) for a coordinate projection. If \(\mathfrak C_{\mathcal D}\)
is the family of these true low blocks in \(\mathcal D\), the
absence of crossing strong edges gives
\[
 P_{\mathcal D}K_{\rm s}(\Id-P_{\mathcal D})=0,\qquad
 P_{\mathcal D}K_{\rm s}P_{\mathcal D}
 =\sum_{C\in\mathfrak C_{\mathcal D}}P_CK_{\rm s}P_C .
\]
The real background and the full numerical matrix are
\begin{equation}\label{early:background}
 \begin{aligned}
 K_{\rm p}&=K-P_{\mathcal D}K_{\rm s}P_{\mathcal D},\\
 \mathcal B&=K_{\rm p}-\ii T P_{\mathcal D}
                         +\diag_{\mathcal J}(y_i).
 \end{aligned}
\end{equation}
Here the anchor diagonal is extended by zero. If \(a=\lambda^2/(2\sigma)\)
as in \eqref{marks:grid}, the difference from the real matrix
in \eqref{peel:coordinates} is
\[
 \mathcal B-\mathcal B_{\rm true}
 =\diag_{\mathcal J}\big(y_i-a(1+X_i)\big)
  -\sum_{C\in\mathfrak C_{\mathcal D}}
        P_C(K_{\rm s}+\ii T\Id)P_C .
\]
In particular the entire passive change is supported on
\(\mathcal D\times\mathcal D\). Restoring a block \(C\)
adds \(P_C(K_{\rm s}+\ii T\Id)P_C\), with no assertion that
its norm is small. On \(V\) use terminal reports at the known
signs. On \(B_0\) use the negative report
\(-\sqrt{1-T}\) with a fixed compact cavity, including when the
known true sign is positive. Every other anchor uses this same
negative report at initialization. Frozen anchors keep the value
at their time of freezing. These numerical choices make no change
to any recorded answer or conditional law.

\section{From conditional estimates to the physical initial state}
\label{sec:bridge}

We condition on the history at the end of screening. Denote the
conditional law by \(\pi\), the read anchors by \(U_0=U_{\rm rd}\)
and the unread ones by \(J=\mathcal J\setminus U_0\). The choice
of \(V\subseteq U_0\), \(B_0=U_0\setminus V\) and \(\mathcal D\)
is made as in Section~\ref{early:install}. In particular
\[
 U_{\rm in}=V\sqcup((\Lambda\setminus\mathcal J)\setminus\mathcal D),
 \qquad O:=U_{\rm in}^c=J\sqcup B_0\sqcup\mathcal D.
\]
Equation \eqref{early:base} controls the real matrix on
\(U_{\rm in}\). No strong edge crosses its boundary. In the
background \(K_{\rm p}\) of \eqref{early:background} all strong
edges internal to \(\mathcal D\) have been removed, so the remaining
strong components have diameter at most \(d^2\). The aim is to use
conditional expectations to select the cavities on \(J\) for this
background. No further signs will be read.

\subsection{Three comparisons of inverses}\label{bridge:actual}

\paragraph{Scale hierarchy guide.}
With \(T=T_0=d^{-A}\) the scales satisfy
\[
 T^{11}\ll \rho_*=T d^{-10000}\ll\rho_h=T d^{-.1}
       <2\rho_h<T,\qquad 0<t=T_m\le\rho_* .
\]
Here \(T^{11}/\rho_*=d^{10000-10A}\), whereas no comparison
of \(t\) with \(T^{11}\) from below is available. We use
\(T^{11}\) only for the static inverse. The two larger test
variances give a phase bound, and \(\rho_*\) gives an approximation
on sets of size \(2/T\) that will survive the change to variance
\(t\) on \(V\).

For \(s\in\{\rho_*,\rho_h,2\rho_h\}\) define
\[
  s_i=\begin{cases}
  \rho_* & i\in U_0\cap B_*,\\
  s & \text{otherwise},
  \end{cases}
  \qquad
  \xi_i=X_i\sqrt{1-s_i},\qquad
  \nu_i=\begin{cases}
   \mu_i^s & i\in J,\\
   \xi_i & i\in U_0,
  \end{cases}
\]
where \(\mu_i^s\) is given by \eqref{screen:reports}.
Set \(c_i=r_i c_*\), with \(c_*=1/g_*\) from
\eqref{sds:corrected}. Use fixed cavities
\[
 k_i^\circ=\begin{cases}
    \kappa_i^*=\pi\Theta_i & (s=\rho_*),\\
    c_i & (s=\rho_h,2\rho_h).
 \end{cases}
\]
The symbol \(k^\circ\) denotes the cavity argument, as distinct
from the denominator \(k_i\) of \eqref{algebra:coords}.
On \(\mathcal J\) define
\begin{equation}\label{bridge:aux}
   Q_s=\mathcal R_{k^\circ}(\nu),\qquad
   Z_s=\mathcal R_{k^\circ}(\xi).
\end{equation}
Both inverses have the truncated background of
Section~\ref{sec:mixboot}. The cavity in \(Z_{\rho_*}\) is
\(\kappa^*\) even when the signs are varied. In particular,
\(Z_{\rho_*}\) and \(R_*\) differ by a change of cavities.
We abbreviate \(Q=Q_{\rho_*}\).

In the coordinates \eqref{peel:coordinates}, let \(P_D\) denote the
diagonal projection onto a set \(D\). The passive damping is the
matrix
\[
 H_{\rm b}=T^{11}\mathcal U^{\trp}P_{S\setminus\mathcal J}\mathcal U,
 \qquad 0\preceq H_{\rm b}\preceq 4T^{11}\Id .
\]
Indeed the static damping is imposed before the congruence and
\(\|\mathcal U\|\le2\). For either report vector \(v=\nu,\xi\)
write \(t_i=1-v_i^2\), \(L=\mathcal R_{k^\circ}(v)\), and let
\(G\) denote the associated full inverse. Since the anchor rows of
\(\mathcal U\) are unchanged, the imaginary part of the coefficient
matrix satisfies
\[
 -\Im G^{-1}=H_{\mathcal J}+H_{\rm b},\qquad
 H_{\mathcal J}=\diag_{\mathcal J}(b t_i|A_i|\varrho_i)
\]
with zero extension to the other sites. Consequently
\begin{equation}\label{screen:opt}
  \|\sqrt t L\sqrt t\|\le\ct,\qquad
  \sum_{j\in\mathcal J}t_j\varrho_j |L_{ij}|^2
                     \le\varrho_i+\ct|L_{ii}|.
\end{equation}
Indeed, the inverse difference identity gives
\[
 \Im G=G^*(H_{\mathcal J}+H_{\rm b})G\succeq G^*H_{\mathcal J}G .
\]
For \(D=H_{\mathcal J}^{1/2}GH_{\mathcal J}^{1/2}\) we obtain
\(D^*D\preceq\Im D\), whence \(\|D\|^2\le\|D\|\). The
diagonal estimate follows as in Lemma~\ref{algebra:ward},
using the same inequality in each diagonal entry. Both estimates
include the read anchors.

Use \(G_s^{\rm b}\) for a second, physical inverse. It has real
background \(K_{\rm p}\), passive diagonal \(-\ii T\) on
\(\mathcal D\) and zero on all other non-anchors. On \(J\cup V\)
use the same \(k^\circ,\nu\) as for \(Q_s\). On \(B_0\) use
\(c_i\) and the fixed negative report \(-\sqrt{1-T}\) at
all three heights. Write \(Q_s^{\rm b}\) for its \(\mathcal R\)
matrix on \(\mathcal J\) with these coordinates.
For the final return to \(T\) we denote by \(G^{\rm a}\) the
inverse obtained from the cold \(G_{\rho_*}^{\rm b}\) by making
the changes
\begin{equation}\label{bridge:changes}
   \nu_i\longmapsto
   \begin{cases}
     -\sqrt{1-T} & i\in J,\\
     X_i\sqrt{1-t} & i\in V ,
   \end{cases}
\end{equation}
at fixed cavities. Here and below \(t=T_m\). Write \(Q^{\rm a}\)
for the corresponding matrix of defects and negative off-diagonals.

\begin{lemma}[Observation at installation]\label{bridge:obs}
The four physical inverses just defined exist, with norm
\(\le T^{-1.1}\). For any one of them, denoted by \(G\),
\begin{equation}\label{bridge:obsform}
   \|v\|+\|y v\|\le d^{30}\big(\|w\|+T^{-1/2}
                \|\sqrt h v\|\big),
   \qquad v=Gw,\qquad h=-\Im y .
\end{equation}
The assertions continue to hold at arbitrary cavities in a
fixed compact neighborhood of the initial ones.
\end{lemma}
\begin{proof}
Write \(H=\{i\in V:X_i=+1\}\). On \(V\setminus H\) one has
\(|y_i|\le\ct T\) and on \(H\) one has
\(|1/y_i|\le\ct(T+b^{-1})\) by \eqref{algebra:coords}. Both
upper bounds are less than \(d^{-2000}\). On \(O\),
\eqref{screen:reports} and \eqref{algebra:compact} yield
\[
 |y_i|\le\ct T,\qquad h_i\ge c T,\qquad
 \|(1+|y|)v_O\|\le \ct T^{-1/2}\|\sqrt h\,v\|.
\]
Apply \eqref{goodobs:rough} with \(q_H=(yv)_H\), \(f=0\) and
\(w=(K_{\rm p}+\diag y)v\). Since \(y=0\) on passive sites
outside \(\mathcal D\), this gives \eqref{bridge:obsform} for
every \(v\), before inversion. In particular
\[
\begin{aligned}
 \|\sqrt h\,v\|^2&=-\Im(v^*w)\le\|v\|\|w\|,\\
 \|v\|+\|yv\|
 &\le d^{30}\|w\|+d^{30}T^{-1/2}\sqrt{\|v\|\|w\|}\\
 &\le \tfrac12\|v\|+(d^{30}+d^{60}/(2T))\|w\|.
\end{aligned}
\]
The kernel is trivial and \(2d^{30}+d^{60}/T<T^{-1.1}\) since
\(A/10>60\). These bounds depend on the cavities only through
the fixed compact set.
\end{proof}

\begin{lemma}[Rows lost at the three heights]\label{bridge:rank}
There is a set \(\mathcal E\subset J\), measurable from the
history and the installation, such that simultaneously for all
sets \(F\subset\Lambda\)
\begin{equation}\label{bridge:rankcombined}
  |\mathcal E\cap F|\le T^{-100}
    |(B_0\cup\mathcal D)\cap Q_{\lceil T^{-16}\rceil}(F)|.
\end{equation}
On \(J'=J\setminus\mathcal E\),
\begin{equation}\label{bridge:goodends}
       \max_s\|(Q_s-Q_s^{\rm b})_{i,\mathcal J}\|_2\le T^2
                                      \qquad(i\in J').
\end{equation}
\end{lemma}

\begin{proof}
Let \(G_0\) be the full inverse defining \(Q_s\), in the
coordinates of \(\mathcal U\). To estimate its norm, first
omit the shear \(\mathcal U_1\), ordering the known high sites
outside \(\mathcal J\) last. In this ordering the matrix is
\[
 \begin{pmatrix}D&C\\ C^{\trp}&H\end{pmatrix},
 \qquad
 \Re H\succeq(2\sigma)^{-1}\Id,\quad
 -\Im H\succeq0,\quad \|C\|\le\ct d .
\]
In fact \(\Re H\) has diagonal at least \(1/\sigma\) and
off-diagonal absolute row sums at most \(2d/(\lambda\sigma)\).
The coupling \(C\) is real. Since the anchor heights are at
least \(c\rho_*\), the Schur complement \(D_1=D-CH^{-1}C^{\trp}\)
satisfies
\[
 \begin{aligned}
 -\Im D_1
 &=-\Im D+CH^{-*}(-\Im H)H^{-1}C^{\trp}
       \succeq cT^{11}\Id,\\
 \|G_0\|
 &\le \|\mathcal U_1^{-1}\|^2
 \big[(1+\|C\|\|H^{-1}\|)^2\|D_1^{-1}\|+\|H^{-1}\|\big]\\
 &\le 4\big[(1+\ct d\sigma)^2 c^{-1}T^{-11}+2\sigma\big]
 \le d^{11A+100}.
 \end{aligned}
\]
Here the inverse before the shear has the factorization
\[
 \begin{pmatrix}\Id\\-H^{-1}C^{\trp}\end{pmatrix}
 D_1^{-1}\begin{pmatrix}\Id&-CH^{-1}\end{pmatrix}
      +\begin{pmatrix}0&0\\0&H^{-1}\end{pmatrix}.
\]

\paragraph{Matching the passive damping.}
Write \(K_{\rm cut}\) for the static real background in these
coordinates, excluding the anchor diagonals. Let \(y^{(0)}\)
and \(y^{(\rm b)}\) be the respective anchor values for \(G_0\)
and \(G_s^{\rm b}\). Introduce \(G_1\) by the last of the following
three coefficient matrices.
\[
 \begin{aligned}
 G_0^{-1}&=K_{\rm cut}+\diag_{\mathcal J} y^{(0)}
                                   -\ii H_{\rm b},\\
 (G_s^{\rm b})^{-1}&=K_{\rm p}+\diag_{\mathcal J} y^{(\rm b)}
                                   -\ii T P_{\mathcal D},\\
 G_1^{-1}&=(G_s^{\rm b})^{-1}-\ii H_{\rm b}
       =K_{\rm p}+\diag_{\mathcal J} y^{(\rm b)}
                   -\ii T P_{\mathcal D}-\ii H_{\rm b}.
 \end{aligned}
\]
The damping \(T P_{\mathcal D}\) remains in force. Indeed,
\(\|G_s^{\rm b}H_{\rm b}\|\le4T^{11-1.1}<1/2\), so
\[
 \begin{aligned}
 G_1&=(\Id-\ii G_s^{\rm b}H_{\rm b})^{-1}G_s^{\rm b},\\
 G_1-G_s^{\rm b}&=\ii G_1H_{\rm b}G_s^{\rm b},\qquad
 \|G_1-G_s^{\rm b}\|\le8T^{11-2.2}<T^8.
 \end{aligned}
\]
Every low component cut in the static background belongs to a
candidate component of size greater than \(d^2\), hence is
postponed. The trimer shear acts outside \(\mathcal D\). It follows
that, with \(D_0=B_0\cup\mathcal D\),
\[
 \begin{aligned}
 G_0^{-1}-G_1^{-1}
   &=K_{\rm cut}-K_{\rm p}
       +\diag_{B_0}(y^{(0)}-y^{(\rm b)})+\ii T P_{\mathcal D}\\
   &=P_{D_0}(G_0^{-1}-G_1^{-1})P_{D_0}.
 \end{aligned}
\]
The retained strong entries of \(G_0^{-1}\) lie within blocks of
diameter at most \(d^2\). All other off-diagonal entries have
range at most three and absolute row and column sums at most
\(d^{10}\). Thus Lemma~\ref{pending:localrank} applies with
\(a=10,\ b=11A+100,\ h=5A\) and \(E=0\) in its notation.
Its radius and counting factor satisfy
\[
 R'=O_A(d^{11A+114})<T^{-16}/2,\qquad
 32d^{2b+2h}=32d^{32A+200}<T^{-34}.
\]
Writing \(r=\lceil T^{-16}\rceil\), we obtain
\[
 \#\{i\in F:\|(G_1-G_0)_{i,:}\|_2>T^5\}
       \le T^{-34}|D_0\cap Q_r(F)|.
\]

\paragraph{Changes of column factors.}
For the partition just used, let \(\phi_i(x)\) be the minimum
distance from \(i\) to the block of \(x\) in the maximum norm.
Across a hop of range three, \(|\phi_i(x)-\phi_i(y)|\le2d^2+3\),
and the difference vanishes on strong edges. For
\(D_\pm=\diag(\exp(\pm T^{12}\phi_i))\), the Schur bound gives
\[
 \begin{aligned}
 \|D_- G_0^{-1} D_+ - G_0^{-1}\|
 &\le d^{10}\big(\exp((2d^2+3)T^{12})-1\big)
 \le4d^{12}T^{12},\\
 4d^{12}T^{12}\|G_0\|&\le 4d^{112-A}<1/2 .
 \end{aligned}
\]
Hence \(\|D_-G_0D_+\|\le2d^{11A+100}\). Since \(\phi_i(i)=0\)
and \(\phi_i(x)\ge d_\infty(i,x)-d^2\),
\[
 \|(G_0)_{i,\Lambda\setminus Q_{\lceil T^{-16}\rceil}(i)}\|
   \le 2d^{11A+100}\exp\{-T^{12}(T^{-16}-d^2)\}<T^6 .
\]
With \(D_F=B_0\cap Q_r(F)\) it follows that
\[
 \begin{aligned}
 T^{10}\#\{i\in F:\|(G_0)_{i,B_0}\|_2>2T^5\}
 &\le\sum_{i\in F}\|(G_0)_{i,D_F}\|_2^2\\
 &=\|P_F G_0P_{D_F}\|_{\HS}^2
 \le d^{22A+200}|D_F| .
 \end{aligned}
\]
Here the omitted part of each row has norm at most \(T^6\).
For each height discard the two sets of rows failing the tests
on \(G_1-G_0\) and \((G_0)_{:,B_0}\), restricted to \(J\).
These tests do not involve \(F\), and their union over all three
heights has the bound \eqref{bridge:rankcombined} since
\(6T^{-34}\le T^{-100}\).

Finally, let \(D,\widetilde D\) be the diagonal multipliers
\(\sqrt b\sqrt{A_i}\) for \(G_0,G_s^{\rm b}\), respectively,
extended by zero. They coincide off \(B_0\), are bounded on
\(J\), and have norms at most \(\ct/\rho_*\) by
\eqref{algebra:compact}. For a retained row \(i\in J'\) the
\(p_i\) terms cancel. We have
\[
 \begin{aligned}
 (Q_s-Q_s^{\rm b})_{i,\mathcal J}
  &=D_i\big[(G_s^{\rm b}-G_0)\widetilde D
                        +G_0P_{B_0}(\widetilde D-D)\big]_{i,\mathcal J},\\
 \|(Q_s-Q_s^{\rm b})_{i,\mathcal J}\|_2
 &\le\ct\rho_*^{-1}(T^8+T^5+2T^5)
    \le \ct T^2d^{10000-2A}\le T^2 .
 \end{aligned}
\]
\end{proof}

Here is a consequence used for the cold comparison. If
\(F\subset J'\), \(|F|\le 2/T\), write
\(M_F=(1+\|Q_{FF}\|)^{1/2}\). Then
\begin{equation}\label{bridge:col}
   \|\sqrt T\,Q P_F\|\le d^{32} M_F .
\end{equation}
Indeed, symmetry and \eqref{bridge:goodends} give
\[
 \|(Q-Q_{\rho_*}^{\rm b})P_F\|
 \le\|(Q-Q_{\rho_*}^{\rm b})P_F\|_{\HS}\le\sqrt{2/T}\,T^2.
\]
In the physical matrix let \(D=\diag_{\mathcal J}(\sqrt b\sqrt{A_i})\).
Take \(\|f\|=1\) supported on \(F\) and put
\(v=G_{\rho_*}^{\rm b}D f\). Since \(D^*\) differs from \(D\) by
a unitary diagonal factor and the reports on \(F\) are negative,
\[
 \begin{aligned}
 \|\sqrt h\,v\|^2
 &=\Im((Df)^*G_{\rho_*}^{\rm b}Df)
 \le \|(D G_{\rho_*}^{\rm b}D)_{FF}\|\\
 &\le \max_{i\in F}|p_i|+\|Q_{FF}\|+\sqrt{2/T}\,T^2
 \le \ct M_F^2.
 \end{aligned}
\]
The factors on the output side may be large at read sites.
Using \(|D_i|\le\ct(1+|y_i|)\) there and \eqref{bridge:obsform}
gives
\[
 \|Q f\|\le\sqrt{2/T}\,T^2+\ct+\|D v\|
 \le \ct+\ct d^{30}(1+T^{-1/2}M_F),
\]
which proves \eqref{bridge:col} with \(T\) in place of the
smaller variance \(\rho_*\).

\subsection{The two larger heights}\label{bridge:hotsection}

For \(s=\rho_h,2\rho_h\) the screening tests imply
\begin{equation}\label{bridge:hotdiag}
       \max_{i\in J'}|(G_s^{\rm b})_{ii}-1/c_i|\le d^{-.25}.
\end{equation}
To compare the averaged inverse with the inverse at the prescribed
reports, let \(\mathscr F_{-z}\) be the screening history together
with the marks at all sites except \(z\in J\). A superscript
\([z]\) reverses \(X_z\), keeping the history, the mask and the
heights fixed, even when the reversed configuration has zero
conditional probability. For a function \(f\) of the signs we
claim
\begin{equation}\label{bridge:twoval}
 \pi[(\xi_z-\nu_z)f]=
 \pi\left[(\bar\mu_z^s-\nu_z)f+
           V_z^s\frac{f^{[z]}-f}{\xi_z^{[z]}-\xi_z}\right].
\end{equation}
To verify this, denote the two values of \(\xi_z\) by \(x_\pm\)
and the corresponding values of \(f\) by \(f_\pm\). For
\(\alpha=\pi(X_z=1\mid\mathscr F_{-z})\) one has
\[
\begin{aligned}
 \bar\mu_z^s&=\alpha x_++(1-\alpha)x_-,\\
 V_z^s&=\alpha(1-\alpha)(x_+-x_-)^2,\\
 \pi[(\xi_z-\bar\mu_z^s)f\mid\mathscr F_{-z}]
 &=\alpha(1-\alpha)(x_+-x_-)(f_+-f_-)\\
 &=V_z^s\frac{f^{[z]}-f}{\xi_z^{[z]}-\xi_z}.
\end{aligned}
\]
The last quotient has the same value at both signs. If one sign is
forced, the variance vanishes. Taking conditional expectation back
to the screening history gives \eqref{bridge:twoval}.
For \(Z=Z_s\), the one-site formula \eqref{algebra:mobius} gives
\[
  Z^{[z]}-Z=Z^{[z]}(\xi_z^{[z]}-\xi_z)e_z e_z^{\trp}Z.
\]
In particular \(Z^{[z]}_{zz}=Z_{zz}/(1-(\xi_z^{[z]}-\xi_z)Z_{zz})\).
On \(z\in L_{\rm good}\) the denominator has modulus at least
\(1-2d^{-.33}\) by \eqref{screen:hotinput}. On the complement,
of conditional probability at most \(\epsilon_{\rm risk}\), both
matrix norms are at most \(\ct/\rho_*\) by \eqref{screen:opt}.
Thus for \(u_z=\bar\mu_z^s-\nu_z\), \eqref{screen:mom} yields
\[
 \begin{aligned}
 \pi|u_z|^2&\le\|u_z\|_\infty\pi|u_z|\le\ct T^{11/4},\\
 \|u_z+V_z^s Z_{zz}^{[z]}\|_{L^2(\pi)}
 &\le\ct T^{11/8}+\ct T
      (2d^{-.33}+\sqrt{\epsilon_{\rm risk}}/\rho_*)
 \le\ct T d^{-.33}.
 \end{aligned}
\]
Here \(\sqrt{\epsilon_{\rm risk}}/\rho_*=
d^{-N_0/2+A+10000}\), with \(N_0\) from \eqref{screen:clock}.
For \(i\in J\), apply \eqref{screen:opt} to the rows restricted
to \(J\), where the variances are at least \(T\) for \(Q_s\)
and equal to \(s\) for \(Z\). This gives
\[
  T\|(Q_s)_{i,J}\|^2\le\ct(1+|(Q_s)_{ii}|),\qquad
             s\pi\|Z_{i,J}\|^2\le\ct .
\]
In the resolvent identity \(Z-Q_s=Q_s\diag(\xi-\nu)Z\) only
\(J\) contributes. The \(zi\) entry of the sign difference gives
\((Z_{zi}^{[z]}-Z_{zi})/(\xi_z^{[z]}-\xi_z)=Z_{zz}^{[z]}Z_{zi}\).
By \eqref{bridge:twoval} and Cauchy--Schwarz, first under \(\pi\)
and then on \(J\),
\[
 \begin{aligned}
 \pi Z_{ii}-(Q_s)_{ii}
 &=\sum_{z\in J}(Q_s)_{iz}\,\pi[(u_z+V_z^s Z_{zz}^{[z]})Z_{zi}],\\
 |\pi Z_{ii}-(Q_s)_{ii}|
 &\le \ct T d^{-.33}\|(Q_s)_{i,J}\|\,(\pi\|Z_{i,J}\|^2)^{1/2}\\
 &\le \ct d^{-.33}\sqrt{T/s}\sqrt{1+|(Q_s)_{ii}|}
 \le\ct d^{-.28}\sqrt{1+|(Q_s)_{ii}|}.
 \end{aligned}
\]
Since \(|\pi Z_{ii}|\le d^{-.33}+\ct\epsilon_{\rm risk}/\rho_*
\le2d^{-.33}\), the inequality \(\sqrt{1+x}\le1+x/2\)
implies \(|(Q_s)_{ii}|\le\ct d^{-.28}\) by absorption. For
\(i\in J'\) use \eqref{bridge:goodends} and
\[
  (G_s^{\rm b})_{ii}=\frac1{c_i+y_i}
                    -\frac{(Q_s^{\rm b})_{ii}}{b A_i},
       \qquad |b A_i|\asymp 1,\quad |y_i|\lesssim T
                              \quad(i\in J')
\]
to bound the left hand side of \eqref{bridge:hotdiag} by
\(\ct(T+d^{-.28}+T^2)\le d^{-.25}\).

\subsection{Sparse compressions at the smallest height}
\label{screen:conditional}

We now take \(\rho=\rho_*\), \(s=\rho\), with the notation
\(\xi,\nu\) of \eqref{bridge:aux}. Thus \(\xi=\Xi^{\rho_*}\)
on the entire anchor set. The estimate needed later is
\begin{equation}\label{bridge:coldcomp}
  \sup_{\substack{F\subset J'\\|F|\le 2/T}}
           \|(Q-\pi R_*)_{FF}\|\le d^{-4200}.
\end{equation}
All the compressions here may be chosen from the conditional
history. No probability union over sets \(F\) will be used.

\paragraph{Resetting the true cavities.}
Apply \eqref{mix:coordinates}--\eqref{mix:reset} with base
cavity \(\kappa^*\), fixed even under sign reversal. Write
\[
  p(\Theta,\xi)=p(\kappa^*,\xi)+A(\kappa^*,\xi)x,\quad
  \delta=x/(1-\rho p(\kappa^*,\xi)x),\quad
  C_X=Z_\rho(\Id+\rho\diag(\delta)Z_\rho)^{-1}.
\]
Use \(S_X\) for the diagonal factor denoted by \(F\) in
\eqref{mix:coordinates}. Uniformly in all configurations
\begin{equation}\label{screen:coords}
 R_*=\diag(\delta)+S_X C_X S_X,\qquad
 \|C_X\|\le\ct/\rho,\qquad
 \|\Theta-c_\cdot\|_\infty+\|\kappa^*-c_\cdot\|_\infty
                                                \le\ct d^{-.32}.
\end{equation}
The last inequality is the deterministic projection bound and
its average. In particular \(x\) is small by the last formula
in \eqref{mix:reset}. Use \(\partial_z\) for the hidden
difference at \(z\) of \eqref{grad:defs}. At all anchors
\begin{equation}\label{screen:delta}
 \begin{split}
  |\delta_l|+|(S_X)_{ll}-1|&\le\ct|\Theta_l-\kappa_l^*|,\\
  |\partial_z\delta_l|&\le\ct\big(\ind_{\{z=l\}}+
                                        |\partial_z\Theta_l|\big).
 \end{split}
\end{equation}
For example, with \(p^0=p(\kappa^*,\xi)\), \(A^0=A(\kappa^*,\xi)\),
\(w_l=\Theta_l-\kappa_l^*\), the inverse scalar change is
\[
 x_l=-\frac{w_l}
 {2\kappa_l^*+(\kappa_l^*)^2/b+(A_l^0/p_l^0)w_l}.
\]
The denominator stays bounded away from zero and
\(\rho |p_l^0|+\rho |A_l^0|\le\ct\). All scalar derivatives
in \(w_l\) are therefore bounded for fixed sign. If \(z=l\),
the two values of \(\delta_l\) are separately \(O(d^{-.32})\).
In particular \(\|\partial_z\delta\|_\infty\le\ct d^{-.32}\).
By \eqref{screen:variance} and \eqref{grad:defs},
\[
 \pi|\Theta_l-\kappa_l^*|^2
 \le 2z_0\pi\sum_{z\in J}|\partial_z\Theta_l|^2
 \le\ct T\,\pi\Gamma_l .
\]
Using \eqref{grad:rough}--\eqref{grad:tests} and
\eqref{screen:risk}, for \(l\in J\) we obtain
\begin{equation}\label{bridge:variance}
  \pi\big(|\delta_l|^2+|(S_X)_{ll}-1|^2\big)
     \le\ct T\,\pi\Gamma_l
     \le\ct T(d^{100}+\epsilon_{\rm risk}d^{8A}) .
\end{equation}
No such estimate will be needed on \(U_0\).

The exact identities are
\begin{align}
  C_X&=Q+Q\diag(\xi-\nu-\rho\delta)C_X,
                        \label{screen:resexp}\\
  C_X^{[z]}-C_X
    &=C_X^{[z]}\big((\partial_z\xi_z)e_z e_z^{\trp}
                      -\rho\diag(\partial_z\delta)\big) C_X.
                        \label{screen:flipC}
\end{align}
Indeed, abbreviate \(Z=Z_\rho,\ C=C_X,\ D=\rho\diag(\delta)\)
and use primes for reversal at \(z\). Then \(C=Z(\Id-DC)\)
and
\[
 C=(Q+Q\diag(\xi-\nu)Z)(\Id-DC)
   =Q-QDC+Q\diag(\xi-\nu)C.
\]
For the second identity, clear the denominators on opposite sides
and apply \eqref{algebra:mobius} before undoing the multiplication.
\[
 \begin{aligned}
 (\Id+Z'D')(C'-C)(\Id+DZ)
 &= Z'(\Id+DZ)-(\Id+Z'D')Z\\
 &=Z'-Z-Z'(D'-D)Z\\
 &=Z'\big((\partial_z\xi_z)e_z e_z^{\trp}-(D'-D)\big)Z .
 \end{aligned}
\]
Both identities also hold in transposed order by symmetry.

\paragraph{A reversed row.}
Write \(L_{\rm good}\) for the combined test set in
\eqref{screen:cover}. On \(z\in J\cap L_{\rm good}\),
\eqref{screen:coords}, the small diagonal and fourth-power tests,
\eqref{grad:tests} and the Ward bound yield
\[
 \begin{aligned}
   |(C_X)_{zz}|&\le\ct(d^{-100000}+|\delta_z|),&
    \sup_l|(C_X)_{zl}|&\le\ct,\\
   \sqrt\rho\,\|(C_X)_{z,:}\|&\le\ct,&
    \|\partial_z\delta\|&\le\ct d^{50}.
 \end{aligned}
\]
No estimate on the testing event at the reversed configuration
is required. In fact, if \(C=C_X\), \(C'=C_X^{[z]}\) and
\(a_z=\partial_z\xi_z\), the transpose of \eqref{screen:flipC} gives
\[
 \begin{aligned}
 (1-a_z C_{zz})C'_{z,:}
    &=C_{z,:}-\rho C_{z,:}\diag(\partial_z\delta)C',\\
 |1-a_zC_{zz}|\,\|C'_{z,:}\|
    &\le\|C_{z,:}\|\big(1+\rho\|\partial_z\delta\|_\infty\|C'\|\big)
    \le\ct/\sqrt\rho .
 \end{aligned}
\]
The left coefficient is at least \(1-\ct d^{-.32}\), so
\(\sqrt\rho\,\|C'_{z,:}\|\le\ct\). Taking the \(zz\) entry in
the original order and using Cauchy--Schwarz yields
\[
  |(C_X^{[z]})_{zz}|
  \le\ct |(C_X)_{zz}|+
      \ct\rho\|(C_X^{[z]})_{z,:}\|\,\|\partial_z\delta\|
                                 \sup_l|(C_X)_{lz}|
  \le\ct(d^{-100000}+|\delta_z|+\sqrt\rho\, d^{50}).
\]
On failure at \(z\) we use the deterministic bound \(\ct/\rho\).
With \(\epsilon=\epsilon_{\rm risk}\), \eqref{bridge:variance}
gives
\[
 \begin{aligned}
 \pi|C'_{zz}|^2
 &\le\ct\big[d^{-200000}+T(d^{100}+\epsilon d^{8A})
                       +\rho d^{100}+\epsilon\rho^{-2}\big],\\
 \pi\|C'_{z,:}\|^2&\le\ct(\rho^{-1}+\epsilon\rho^{-2}).
 \end{aligned}
\]
Since \(\epsilon\rho^{-2}=d^{-N_0+2A+20000}\) and
\(T=d^{-A}\), this proves for every \(z\in J\)
\begin{equation}\label{screen:reverse}
 \pi|(C_X^{[z]})_{zz}|^2\le d^{-150000},
    \qquad \pi\|(C_X^{[z]})_{z,:}\|^2\le\ct/\rho .
\end{equation}
Applying \eqref{bridge:twoval} to a row of \(C_X\) and using
\eqref{screen:flipC}, we obtain, for every fixed vector \(g_1\),
\begin{equation}\label{screen:cov}
 \begin{split}
 \pi[(\xi_z-\nu_z)(C_Xg_1)_z]
 &=\pi[\zeta_z(C_Xg_1)_z]\\
 &\quad-\pi\left[
  \frac{V_z^\rho\rho}{\partial_z\xi_z}\sum_l
           (C_X^{[z]})_{zl}(\partial_z\delta_l)(C_Xg_1)_l\right],\\
 \zeta_z&=\bar\mu_z^\rho-\nu_z+V_z^\rho(C_X^{[z]})_{zz},
      \qquad \|\zeta_z\|_{L^2(\pi)}\le T d^{-50000}.
 \end{split}
\end{equation}
Indeed \eqref{screen:mom} and \eqref{screen:reverse} give
\[
 T^{-1}\|\zeta_z\|_{L^2(\pi)}
 \le \ct\big(T^{3/8}+d^{-75000}\big)\le d^{-50000}.
\]

\paragraph{A sum of squared differences.}
Choose \(F\subseteq J'\), \(|F|\le 2/T\), from the history
before averaging over hidden signs. The event
\(F\subset L_{\rm good}\) has conditional failure probability
at most \(2\epsilon_{\rm risk}/T\). On this event the
compression estimate \eqref{mix:sparseR} applies to \(R_*\).
By \eqref{screen:coords} it gives
\begin{equation}\label{bridge:small}
 \|(C_X)_{FF}\|+\|\sqrt\rho\, C_X P_F\|\le\ct d^{.01}.
\end{equation}
Write \(\mathcal G_F=\{F\subset L_{\rm good}\}\). The same
bounds in \(L^2(\pi)\) follow by using
\[
 \pi\big[\ind_{\mathcal G_F^c}
    (\|(C_X)_{FF}\|^2+\rho\|C_XP_F\|^2)\big]
 \le \ct\epsilon_{\rm risk}T^{-1}\rho^{-2}
 =\ct d^{-N_0+3A+20000}.
\]
For a unit vector \(g_1\) supported by \(F\), we claim that
\begin{equation}\label{screen:besselsum}
  \pi\sum_l |(C_Xg_1)_l|^2
           \sum_{z\in J}|\partial_z\delta_l|^2\le d^{110}/\rho .
\end{equation}
By \eqref{screen:delta} the inner sum is bounded by
\(\ct(1+\Gamma_l)\), so the terms with \(\Gamma_l\le d^{100}\)
are controlled by \eqref{bridge:small}. On the joint good
event for \(F\), none of its sites has \(\Gamma_l>d^{100}\).
For the projection \(P_{\rm bad}\) on the remaining large
gradients, \eqref{grad:tests} and \eqref{screen:coords} give
\[
   \|P_{\rm bad} C_X P_F\|^2
    \le\ct\|P_{\rm bad} R_* P_F\|_{\HS}^2
    \le\ct |F|d^{-100A}.
\]
The diagonal in \eqref{screen:coords} disappears in this
compression because \(P_{\rm bad}P_F=0\). Splitting off the event
\(\mathcal G_F^c\), and using \eqref{grad:rough} on all sites
with large gradients, gives the following bound for the left
side of \eqref{screen:besselsum}.
\[
 \begin{aligned}
 &\ct(1+d^{100})\,\pi\|C_Xg_1\|^2
    +\ct d^{8A}|F|d^{-100A}
    +\ct d^{8A}(2\epsilon_{\rm risk}/T)\rho^{-2}\\
 &\qquad\le\ct\big[d^{100.02}/\rho+d^{-91A}
                          +d^{-N_0+11A+20000}\big]
 \le d^{110}/\rho .
 \end{aligned}
\]
The summation in \(l\) includes the read sites, at which no
pointwise conditional risk bound was imposed.

\paragraph{Closing the comparison.}
For unit vectors \(f,g_1\) supported on \(F\), use the bilinear
pairing \(f^{\trp}(\pi C_X-Q)g_1\). The coefficient of
\(-\rho\delta\) on the right in \eqref{screen:resexp} is
summed on all anchors. Since \(\|\delta\|_\infty\le\ct\),
its contribution is bounded, by \eqref{bridge:col}
and \eqref{bridge:small}, by
\[
 \ct\rho\|Qf\|\,(\pi\|C_Xg_1\|^2)^{1/2}
    \le\ct d^{33} M_F\sqrt{\rho/T}.
\]
This bound uses the observation estimate only on the fixed
matrix \(Q\). The first term of \eqref{screen:cov} costs at most
\[
   \|Qf\|\sup_{z\in J}\|\zeta_z\|_{L^2(\pi)}
                              (\pi\|C_Xg_1\|^2)^{1/2}
         \le\ct d^{33-50000}M_F\sqrt{T/\rho}.
\]
For the remaining term apply Cauchy--Schwarz over \(l\), then
over \(z\) and the conditional space. Since
\(|\partial_z\xi_z|\ge1\), the bound is
\[
 \begin{split}
  &\ct T\rho
    \Big(\sum_{z\in J}|(Qf)_z|^2
                      \pi\|(C_X^{[z]})_{z,:}\|^2\Big)^{1/2}
    \Big(\pi\sum_l |(C_Xg_1)_l|^2
                   \sum_{z\in J}|\partial_z\delta_l|^2\Big)^{1/2}\\
  &\hspace{10mm}\le\ct T\rho\,d^{32} M_F(T\rho)^{-1/2}
                              d^{55}\rho^{-1/2}
       =\ct d^{87}\sqrt T\,M_F
 \end{split}
\]
by \eqref{screen:reverse} and \eqref{screen:besselsum}.
It remains to remove the diagonal and endpoint factors in
\eqref{screen:coords}. Let \(E_X=S_X-\Id\). For \(f,g_1\) as
above, \eqref{bridge:variance} and the support condition give
\[
 \begin{aligned}
 \pi\|E_X f\|^2
   &=\sum_{i\in F}|f_i|^2\pi|(E_X)_{ii}|^2
   \le\ct T d^{100},\\
 S_X C_X S_X-C_X&=E_X C_X S_X+C_X E_X.
 \end{aligned}
\]
The same bound holds for \(E_Xg_1\) and \(\diag(\delta)f\).
Since both diagonal factors preserve \(F\), Cauchy--Schwarz
bounds the normalized difference by
\[
 \begin{aligned}
 |f^{\trp}\pi(R_*-C_X)g_1|
 &\le\ct\sqrt T\,d^{50}
        \big(1+(\pi\|(C_X)_{FF}\|^2)^{1/2}\big)
 \le\ct\sqrt T\,d^{52}.
 \end{aligned}
\]
Taking the supremum of the bilinear forms and substituting
\(\rho/T=d^{-10000}\), we conclude
\[
 \|(Q-\pi R_*)_{FF}\|
 \le\ct M_F\big(d^{-4967}+d^{-44967}+d^{87-A/2}+d^{52-A/2}\big)
 \le d^{-4800}M_F .
\]
Finally, \eqref{mix:final} gives
\(\|(\pi R_*)_{FF}\|\le d^{.01}+\ct\epsilon_{\rm risk}/(T\rho)
\le2d^{.01}\). Thus
\[
 M_F^2\le1+2d^{.01}+d^{-4800}M_F
       \le1+2d^{.01}+\tfrac12 M_F^2+\tfrac12d^{-9600}.
\]
This yields \(M_F\le3d^{.005}\) and proves
\eqref{bridge:coldcomp}. The argument holds at every fixed
history and the upper bound is independent of \(F\).

\subsection{Installing the terminal reports}

We change the reports by \eqref{bridge:changes} in the matrix
\(G_{\rho_*}^{\rm b}\). In the enlarged coordinates of
\eqref{phasebridge:lift} use an extra copy of
\(H=\{i\in V:X_i=+1\}\). Denote the two enlarged inverses by
\(\mathbb G\) and \(\mathbb G'\), before and after the change.
Then
\[
 \begin{aligned}
 X&=J\cup(V\setminus H)\cup\widehat H,\\
 \Delta&=(\mathbb G')^{-1}-\mathbb G^{-1}
   =\diag_{J\cup(V\setminus H)}(y'-y)
           -\diag_{\widehat H}(1/y'-1/y).
 \end{aligned}
\]
Here \(X\) indexes the changed coordinates, all disjoint from
the original high coordinates. To bound \(\Delta\), write
\(y=y(\kappa,v)\) with \(v\) the report. Direct differentiation
gives
\[
 \begin{aligned}
 \partial_v y&=\frac{b\kappa(\kappa+2b)}{(\kappa+b(1-v))^2},
 &\partial_\kappa y&=\frac{b^2(1-v^2)}{(\kappa+b(1-v))^2},\\
 \partial_v(1/y)&=-\frac{\kappa+2b}{b(1+v)^2\kappa},
 &\partial_\kappa(1/y)&=-\frac{1-v}{(1+v)\kappa^2}.
 \end{aligned}
\]
For negative reports use the first row and for positive reports
the second. The respective \(v\)-derivatives are uniformly bounded,
and the cavity derivatives are \(O(1-v^2)\). At fixed cavities on
\(J\) the report changes by at most \(\ct\rho_*\) by
\eqref{screen:reports}. On \(V\) its change in modulus equals
\((\rho_*-t)/(\sqrt{1-t}+\sqrt{1-\rho_*})\).
Thus \(\|\Delta\|\le\ct\rho_*\).

For \(F\subseteq J'\), \(|F|\le2/T\), we need the following
two bounds, where \(P_F\) acts on the original coordinates.
\begin{equation}\label{bridge:auxop}
   \|\Pi_X\mathbb G\Pi_X\|\le d^{100}/T,\qquad
   \|\Pi_X\mathbb G P_F\|\le d^{40}/\sqrt T .
\end{equation}
Indeed, for \((v,q)=\mathbb G(w,z)\) and \(P=\iota_H\), the
block equations give
\[
 v_0=v-Pz,\qquad v_0=G_{\rho_*}^{\rm b}(w-K_{\rm p}Pz),
 \qquad q=(yv_0)_H .
\]
For a unit input on \(X\), \(a_0=\|w-K_{\rm p}Pz\|\le1+d^{10}\)
by the column bound in \eqref{peel:coordinates}. As
\(\|\sqrt h\,v_0\|^2\le a_0\|v_0\|\), the argument of
Lemma~\ref{bridge:obs} shows that
\[
 \|\Pi_X(v,q)\|\le\|v_0\|+\|yv_0\|
 \le (2d^{30}+d^{60}/T)a_0\le d^{100}/T .
\]
For a unit input on \(F\), \(z=0\) and \(a_0=1\).
The negative-report multipliers and their inverses are bounded
on \(F\), so \eqref{bridge:goodends} and
\eqref{bridge:coldcomp} imply
\[
 \begin{aligned}
 \|\sqrt h\,v_0\|^2
 &\le \|(G_{\rho_*}^{\rm b})_{FF}\|\\
 &\le\ct\big(1+\|(\pi R_*)_{FF}\|+d^{-4200}
                                +\sqrt{2/T}\,T^2\big)
 \le\ct d^{.01}.
 \end{aligned}
\]
Equation \eqref{bridge:obsform} yields the second assertion of
\eqref{bridge:auxop}. In particular
\(\|\Pi_X\mathbb G\Pi_X\Delta\|\le\ct d^{100-10000}<1/2\).
Solving the resolvent equation first on \(X\) gives
\[
 \begin{aligned}
 P_F(\mathbb G'-\mathbb G)P_F
  &=-P_F\mathbb G\Pi_X\Delta
       (\Id+\Pi_X\mathbb G\Pi_X\Delta)^{-1}\Pi_X\mathbb G P_F,\\
 \|(G^{\rm a}-G_{\rho_*}^{\rm b})_{FF}\|
  &\le2\|\Delta\|\,\|\Pi_X\mathbb G P_F\|^2
  \le\ct d^{80}\rho_*/T .
 \end{aligned}
\]
The two rectangular norms agree by transposition. The original
blocks of the enlarged inverses are the physical inverses by the
Schur formula. On \(F\), \(p_i\) and \(\sqrt b\sqrt{A_i}\)
change by \(O(\rho_*)\) by \eqref{algebra:mobius}. Consequently
\[
 \begin{aligned}
 \|(Q^{\rm a}-\pi R_*)_{FF}\|
 &\le \|(Q^{\rm a}-Q_{\rho_*}^{\rm b})_{FF}\|
           +\sqrt{2/T}\,T^2+d^{-4200}\\
 &\le\ct(d^{80-10000}+d^{.01}\rho_*)+\sqrt2T^{3/2}+d^{-4200}.
 \end{aligned}
\]
This proves
\begin{equation}\label{bridge:coldtransfer}
 \sup_{\substack{F\subset J'\\|F|\le 2/T}}
       \|(Q^{\rm a}-\pi R_*)_{FF}\|\le d^{-4100}.
\end{equation}

We next transfer the phase. Apply
Theorems~\ref{phasebridge:main} and~\ref{phasebridge:install}
to the two hot physical matrices. In their notation take
\[
 J_0=J',\quad U=V\setminus B_*,\quad
 V_{\rm there}=V\cap B_*,\quad \mathcal S=B_0\cup\mathcal D,
 \quad\omega_i=1\ (i\in U),\quad c_\bullet=c_* .
\]
The parameter \(\rho_{\rm p}=\rho_*\) satisfies
\(t\le\rho_{\rm p}\le Td^{-5000}\). By \eqref{sds:corrected},
\[
 |\cos(\arg g_*)|=e/(2\sqrt{\alpha_*})\ge 1/5,
 \qquad \alpha_*=1+O(d^{-.30}).
\]
The first diagonal test in \eqref{phasebridge:tests} has error at
most \(d^{-.25}\) by \eqref{bridge:hotdiag}, and the difference
of the two diagonals is at most \(2d^{-.25}\). The column
hypothesis follows from \eqref{peel:coordinates}. The observed
soft set is \(J\cup\mathcal S=O\), where \(h_i\gtrsim T\) and
\(|y_i|\le\ct T\). The set \(U\) is outside
\(B_{8002}(\mathfrak B)\), so \eqref{goodobs:bound} with \(f=0\)
gives \eqref{phasebridge:observe}, while \eqref{goodobs:rough}
gives \eqref{phasebridge:totalobs} on \(V_{\rm there}\).
On \(B_0\cup\mathcal D\) no values change. On the two parts of \(V\)
the displayed derivatives of \(y,1/y\) bound the changes by
\(\ct\rho_h,\ct\rho_*\), respectively, including the changes of
cavities. On \(J\) the cavity displacement is
\(O(d^{-.32})\) by \eqref{screen:coords}.
Thus \eqref{phasebridge:rowtransfer} applies and gives the
first of the following bounds with
\(W^{\rm a}=-\off (Q^{\rm a})_{J'J'}\).
\begin{equation}\label{bridge:correctiondata}
   \Re\big(\Id-T (W^{\rm a})^{\circ 2}\big)\succeq
                                   d^{-.025}\Id,\qquad
   \max_{i\in J'} |Q^{\rm a}_{ii}|\le d^{-4000}.
\end{equation}
For the second, apply \eqref{bridge:coldtransfer} to singletons
and \eqref{screen:rowinput} on \(L_{\rm good}\), obtaining
\[
 |Q^{\rm a}_{ii}|
 \le d^{-4100}+d^{-1000A}+\ct\epsilon_{\rm risk}/\rho_*
 \le d^{-4000}.
\]
The superscript \(\circ 2\) denotes entrywise squaring.

\subsection{Exact correction in the maximum norm}\label{screen:physical}

We correct all of \(J'\) before imposing the remaining freezing
rules. The exterior values stay fixed. Empty active sets require
no correction. For nonempty \(J'\), use \(F_i\) of
\eqref{algebra:cavity}, with the report fixed at
\(-\sqrt{1-T}\) on \(J\). Let \(\mathcal A\) denote the derivative
of \(F_{J'}\) with respect to \(\kappa_{J'}\) at \(\kappa^*\)
in the state \(G^{\rm a}\). Equations
\eqref{algebra:physicalerror}, \eqref{algebra:cavder} and
\eqref{bridge:correctiondata} give
\begin{equation}\label{screen:sub}
 \|F_{J'}(\kappa^*)-\kappa^*_{J'}\|_\infty\le\ct d^{-4000},
 \qquad |\mathcal A|\upsilon\le(1+\ct d^{-4000})\upsilon,
 \qquad \upsilon_i=-\Im\kappa_i^*\asymp1 .
\end{equation}
Here \(|\mathcal A|\) denotes entrywise modulus.
Write \(\mathcal P=T(W^{\rm a})^{\circ2}\) and
\(D_R=\diag(R_i/b:i\in J')\). For \(i\ne j\), the identities
\(G^{\rm a}_{ii}=(p_i-Q^{\rm a}_{ii})/(bA_i)\) and
\(b^2 A_i=p_i^2R_i\) turn \eqref{algebra:cavder} into
\[
 \begin{aligned}
 (D_R^{-1}\mathcal A D_R)_{ij}
 &=\frac{R_j}{R_i}
     \frac{\mathcal P_{ij}}{(G^{\rm a}_{ii})^2 A_i R_j}\\
 &=\frac{b^2 A_i}{R_i(p_i-Q^{\rm a}_{ii})^2}\,\mathcal P_{ij}
   =(1-Q^{\rm a}_{ii}/p_i)^{-2}\mathcal P_{ij}.
 \end{aligned}
\]
Both diagonals vanish. The norms of \(D_R\) and \(D_R^{-1}\)
are bounded by \eqref{algebra:compact}.
On \(J'\), \eqref{screen:opt} gives
\(|\mathcal P|\varrho\le(1+\ct d^{-4000})\varrho\).
The Schur bound with this weight yields
\(\|\mathcal P\|\le1+\ct d^{-4000}\).
Let \(\eta=d^{-.025}\). For \(\|u\|=1\) it follows from
\eqref{bridge:correctiondata} that
\[
 \begin{aligned}
 \tfrac14\|(\Id+\mathcal P)u\|^2
 &\le\tfrac14\big[1+(1+\ct d^{-4000})^2
                           +2(1-\eta)\big]\\
 &\le1-\eta/2+\ct d^{-4000}.
 \end{aligned}
\]
The defect multiplier in \(D_R^{-1}\mathcal A D_R\) differs
from \(\Id\) by \(O(d^{-4000})\) since \(|p_i|\gtrsim1\).
For \(\mathcal L=(\Id+\mathcal A)/2\), taking square roots
and adding this error gives
\begin{equation}\label{bridge:lazy}
     \|D_R^{-1}\mathcal L D_R\|\le 1-\tfrac1{10} d^{-.025}.
\end{equation}

We now pass to the maximum norm with a constant independent of the period.
By Lemma~\ref{bridge:obs} and the retained component diameters,
the conjugation argument of Lemma~\ref{bridge:rank} with coefficient
\(T^{5/4}\) gives
\[
    |G^{\rm a}_{ij}|\le 3T^{-1.1}\exp\{-T^{5/4}d_\infty(i,j)\}.
\]
Indeed the perturbation is at most \(4d^{12}T^{5/4}=o(T^{1.1})\)
and the shift of the distance costs a factor
\(\exp(d^2T^{5/4})=1+o(1)\). Hence the part of
\(\mathcal L\) at distances greater than \(T^{-2}\) has
absolute row sum at most \(\exp(-T^{-.7})\). To verify this,
bound the entries by \(\ct T^{-1.2}\exp(-2T^{5/4}d_\infty)\),
use one exponential on the tail and sum the other by
\(\sum_x \exp(-T^{5/4}d_\infty(0,x))\le
(\ct d T^{-5/4})^d\). The last inequality follows from
\(d_\infty\ge d_1/d\). The cost in the logarithm is
\(O_A(d\log d)\).

Now let \(n=\lceil d^2\rceil\). By \eqref{screen:sub} and the
two-sided bounds on \(\upsilon\),
\[
 \||\mathcal L|^k\|_{\infty\to\infty}
 \le\frac{\max\upsilon_i}{\min\upsilon_i}(1+\ct d^{-4000})^k
 \le\ct \qquad(0\le k\le n).
\]
Let \(E_{\rm far}\) consist of the entries of \(\mathcal L\) at
distances greater than \(T^{-2}\), and \(D=\mathcal L-E_{\rm far}\).
The identity
\[
 \mathcal L^n-D^n
 =\sum_{k=0}^{n-1}\mathcal L^k E_{\rm far} D^{n-1-k}
\]
bounds the absolute row sums outside distance \(nT^{-2}\) by
\(\ct n\exp(-T^{-.7})\), as \(D^n\) vanishes there and
\(|D|\le|\mathcal L|\) entrywise. On the inner cube Cauchy--Schwarz
costs at most \((3nT^{-2})^{d/2}\) times the Euclidean row norm,
which is bounded by \(\ct(1-d^{-.025}/10)^n\) by
\eqref{bridge:lazy}. Hence
\[
 \|\mathcal L^n\|_{\infty\to\infty}
 \le\ct n\exp(-T^{-.7})
    +\ct(3nT^{-2})^{d/2}\exp(-n d^{-.025}/10)<1/2 .
\]
Indeed \((d/2)\log(3nT^{-2})=O_A(d\log d)=o(nd^{-.025})\).
Using \(\Id-\mathcal A=2(\Id-\mathcal L)\),
\[
 \|(\Id-\mathcal A)^{-1}\|_{\infty\to\infty}
 \le\frac{\sum_{k=0}^{n-1}\|\mathcal L^k\|_{\infty\to\infty}}
           {2(1-\|\mathcal L^n\|_{\infty\to\infty})}
 \le \ct n .
\]
In particular, uniformly in the period,
\begin{equation}\label{screen:maxinverse}
      \|(\Id-\mathcal A)^{-1}\|_{\infty\to\infty}\le d^3 .
\end{equation}

The entry bound \(\|(Q^{\rm a})_{J'J'}\|_{\max}\le\ct\)
follows from \eqref{bridge:coldtransfer} for pairs and
\eqref{mix:final}, with the deterministic bound on failure.
By Lemma~\ref{algebra:analytic} the second derivative of
\(F_{J'}\) is bounded in maximum norm on a fixed small ball.
Extend \(z\) by zero off \(J'\) and iterate
\[
 z\longmapsto(\Id-\mathcal A)^{-1}
             (F_{J'}(\kappa^*+z)-\kappa^*_{J'}-\mathcal A z).
\]
Write \(\Psi\) for this map. The uniform second derivative
bound and \eqref{screen:maxinverse} imply for
\(r=d^{-3900}\) and \(\|z\|_\infty,\|z'\|_\infty\le r\)
\[
 \begin{aligned}
 \|\Psi(z)-\Psi(z')\|_\infty
 &\le\ct d^3 r\|z-z'\|_\infty\le \tfrac12\|z-z'\|_\infty,\\
 \|\Psi(z)\|_\infty
 &\le\ct d^{3-4000}+\ct d^3 r^2<r.
 \end{aligned}
\]
The iterates from zero converge to a measurable fixed point
\(z\). Thus \(\kappa^0=\kappa^*+z\) satisfies \(F_i=\kappa_i^0\)
on \(J'\), with the cavities on \(J\setminus J'\) unchanged.
Let \(G^0\) be the corresponding physical inverse and \(R^0\)
its \(\mathcal R\) on \(J'\).
The diagonal equation \(R^0_{ii}=0\) holds on \(J'\) by
\eqref{algebra:cavity}.

The perturbation also preserves the sparse approximation,
\begin{equation}\label{bridge:physicalaverage}
  \sup_{\substack{F\subset J'\\ |F|\le 2/T}}
       \|(R^0-\pi R_*)_{FF}\|\le d^{-3000},\qquad
  \|\kappa^0_{J'}-\kappa^*_{J'}\|_\infty\le d^{-3900}.
\end{equation}
Indeed \(\|(G^{\rm a})_{FF}\|\le\ct d^{.01}\) by
\eqref{bridge:coldtransfer}. With \(h\) the physical height at
this stage, \(h\succeq c T P_{J'}\), so the Ward identity gives
\[
 \begin{aligned}
 cT\|P_{J'}G^{\rm a}P_F\|^2
 &\le\|\sqrt h\,G^{\rm a}P_F\|^2
   =\|\Im (G^{\rm a})_{FF}\|\le\ct d^{.01},\\
 cT\|P_{J'}G^{\rm a}P_{J'}\|
 &\le\|\sqrt h\,G^{\rm a}\sqrt h\|\le1 .
 \end{aligned}
\]
Let \(D_y\) be the diagonal change on \(J'\).
The derivative bound above gives \(\|D_y\|\le\ct T d^{-3900}\),
so the product with the full \(J'\) compression has norm less
than \(1/2\). As in the comparison on \(X\),
\[
 \begin{aligned}
 \|(G^0-G^{\rm a})_{FF}\|
 &\le\frac{\|P_{J'}G^{\rm a}P_F\|^2\|D_y\|}
        {1-\|P_{J'}G^{\rm a}P_{J'}\|\|D_y\|}\\
 &\le\ct(d^{.01}/T)(T d^{-3900})=\ct d^{.01-3900}.
 \end{aligned}
\]
The factors \(\sqrt b\sqrt A\) and \(p\) change by \(O(d^{-3900})\)
on \(J'\). Multiplying out the two endpoint changes and applying
\eqref{bridge:coldtransfer} gives a total error at most
\(d^{-4100}+\ct d^{.01-3900}\le d^{-3000}\).

\begin{theorem}[Initial state]\label{bridge:final}
For every remaining active set \(J_{\rm in}\subseteq J'\)
freeze the other sites of \(J\) at their current values. On
\(J_{\rm in}\) use \(W^0=-\off R^0\) restricted to this set.
One has
\begin{equation}\label{bridge:finalbounds}
 \begin{gathered}
  B_{ii}^0=p_i^0,\quad t_i=T,\qquad
  |\kappa_i^0-c_i|\le\ct d^{-.32},\qquad
  \|W^0\|_{\max}\le3d^{-.31},\quad
    \sup_i\sum_j|W^0_{ij}|^4\le d^{-.60},\\
  \Re(\Id-T(W^0)^{\circ2})\succeq d^{-.03}\Id,\qquad
  T\|W^0\|+\sqrt T\sup_i\|W^0_{i,:}\|\le\ct,\qquad
  \|G^0\|\le T^{-1.1}.
 \end{gathered}
\end{equation}
In particular the initial phase bound holds with \(g_{\rm ph}=d^{-.05}\).
The screened graph and weights satisfy
\begin{equation}\label{bridge:hot}
   \sup_{i,j}\varpi_{ij}|W^0_{ij}|\le d^{-.30},\qquad
   \varpi_{ij}|W^0_{ij}|\le d^{-48}\quad(j\notin H_0(i)).
\end{equation}
The local comparison \eqref{bridge:physicalaverage} at all
of \(J'\) is unchanged by the freezing.
\end{theorem}

\begin{proof}
All conclusions can be restricted after proof on \(J'\) because
freezing changes only the set of active equations. The norm
bounds follow from Lemmas~\ref{algebra:ward} and~\ref{bridge:obs}.
On \(J'\) let \(D=W^0-W^{\rm a}\).
The entrywise difference of squares is symmetric, so
\eqref{algebra:pert} and the Ward bounds give
\[
 \begin{aligned}
 T\|(W^0)^{\circ2}-(W^{\rm a})^{\circ2}\|
 &\le T\sup_i\sum_j|D_{ij}||W^0_{ij}+W^{\rm a}_{ij}|\\
 &\le T\sup_i\|D_{i,:}\|_2\sup_i\|(W^0+W^{\rm a})_{i,:}\|_2
 \le \ct d^{-3900}.
 \end{aligned}
\]
This leaves a gap of at least
\(d^{-.025}-\ct d^{-3900}\ge d^{-.03}\).
For \(i\ne j\) the two endpoint tests in \eqref{mix:final}
and \eqref{bridge:physicalaverage} imply
\[
 |W^0_{ij}|
 \le d^{-3000}+d^{-.31}+2\epsilon_{\rm risk}\ct/\rho_*
 \le3d^{-.31}.
\]
At distance \(s\le T^{-2}\), \(\varpi_{ij}\le d^{.002}\).
In particular for \(j\notin H_0(i)\), \eqref{screen:unqueried}
gives \(\varpi_{ij}|W^0_{ij}|\le d^{-48}/2+d^{.002-3000}
\le d^{-48}\). At \(s>T^{-2}\) the preceding conjugation
estimate applies to \(G^0\) as well. Since
\(s_0/(1+s)<T^{5/4}\), we have
\[
 \varpi_{ij}|W^0_{ij}|
 \le\ct T^{-1.1}(1+s)^{s_0}\exp(-T^{5/4}s)
 \le\ct T^{-1.1}d^{.002}\exp(-T^{-3/4})\le d^{-48}.
\]

Finally set \(U=R^0-(\pi R_*)_{J'J'}\). For a fixed row \(i\)
keep its \(\lfloor1/T\rfloor\) largest entries of \(U\) in
absolute value, or the whole row if shorter. By
\eqref{bridge:physicalaverage} with \(i\) added to these
indices, the sum of their squares in modulus is at most
\(d^{-6000}\). On all remaining sites \(|U_{ij}|^2\le
2T d^{-6000}\). At any site \(j\) either
\(|R^0_{ij}|\le2|(\pi R_*)_{ij}|\) or
\(|R^0_{ij}|\le2|U_{ij}|\).
In the latter case use the fourth powers of the retained
errors, and on the remaining sites multiply the pointwise
squared error by \(4|R^0_{ij}|^2\).
Thus, by Jensen's inequality and the stronger fourth-power
test in \eqref{mix:final},
\[
 \sum_j |R^0_{ij}|^4
 \le 16(d^{-.63}+\epsilon_{\rm risk}\ct\rho_*^{-4})
     +16d^{-12000}+8T d^{-6000}\sum_j|R^0_{ij}|^2
 \le d^{-.60}.
\]
Here the last sum is at most \(\ct/T\) by coherence.
This argument avoids an estimate of the whole row of
\(\pi R_*\) at the larger height \(T\).
\end{proof}

\section{Admission before the first protection}\label{sec:early}

\subsection{Protection times and exceptional events}\label{early:times}

\paragraph{Scale hierarchy guide.}
A protection is a simultaneous attempt to install the components
of the pending set that meet the size and separation requirements.
Here we specify its times and the estimates needed on arrival
at the first such time. With \(q=3/4\) in \eqref{marks:grid},
write
\[
 u_i=\log(1/T_i)=A\log d+i\log(1/q)
\]
and continue the grid beyond \(m\) for indexing. Fix
\(L_{\rm pas}=L+200\) with \(L\) from \eqref{peel:radii}.
After fixing all initial radii and exponents, choose
\(A_1>10^8(L_{\rm pas}+A+1)\), independently of the period and
terminal time, and only then take \(d\) sufficiently large.
Define
\begin{equation}\label{pending:times}
 \begin{aligned}
 g_{\rm pr}&=d^4,\qquad \chi_{\rm cap}=10^{-3},\qquad
 N_i^{\rm cap}=\lfloor T_i^{-\chi_{\rm cap}}\rfloor,\\
 s_1&=\min\{i:T_i\le d^{-A_1}\},\\
 s_{h+1}&=\min\{i:u_i\ge g_{\rm pr}u_{s_h}\},\qquad
 \theta_h=T_{s_h}\quad(h\ge1).
 \end{aligned}
\end{equation}
By minimality and the constant increment in \(u_i\),
\[
 \begin{aligned}
 A_1\log d &\le u_{s_1}<A_1\log d+\log(1/q),\\
 d^4 u_{s_h}&\le u_{s_{h+1}}<d^4 u_{s_h}+\log(1/q).
 \end{aligned}
\]
Thus \(qd^{-A_1}<\theta_1\le d^{-A_1}\) and
\(q\theta_h^{d^4}<\theta_{h+1}\le\theta_h^{d^4}\). Taking
\(m\ge2s_1\) ensures
\[
 T_m\le T_{2s_1}=\theta_1^2/T_0\le d^{-2A_1+A}
 \le T_0d^{-10000}=\rho_*.
\]
In particular the three comparisons of Section~\ref{sec:bridge}
apply throughout this range of \(m\).
Protect only at \(j=s_h\le\lfloor m/2\rfloor\), on arrival
at \(T_j\) before the ordinary layer to \(T_{j+1}\).
Write \(\mathcal B_j^-\) for the pending set on arrival,
\(\mathcal B_j^+\) for the pending set after protection and
\(\mathcal B_m^-\) for the terminal remainder. Each protection
treats components of at most \(N_j^{\rm cap}\) sites.

For the support, comparison and separation of events indexed
by \(0\le t\le m\), use the radii
\begin{equation}\label{pending:scales}
 \mathscr H_t=T_t^{-50d^2},\qquad
 \mathscr W_t=T_t^{-60d^2},\qquad
 \mathscr S_t=T_t^{-100d^2}.
\end{equation}
For a random set of centers \(Y_t\) a joint bound with exponent
\(P'\) means that at any \(k\) deterministic sites with pairwise
maximum coordinate distances greater than \(\mathscr S_t\),
\begin{equation}\label{pending:joint}
      \PP(z_1,\ldots,z_k\in Y_t)\le T_t^{P'k}.
\end{equation}
This concerns the union of all discoveries at this index and
center, including repeated tests. An event assigned to center
\(z\) at \(t\) has support \(Q_{\mathscr H_t}(z)\) for counting
its costs. It may be discovered at a different time and may
depend on data outside this support. No joint bound at distinct
indices is required.

Here is a union estimate used repeatedly below. Suppose that
\(b_0=O_q(A_1\log d)\) types of centers \(Y_t^{(r)}\) each
satisfy \eqref{pending:joint} with exponent \(c d^{23}\).
For an assignment \(\alpha\colon\{1,\ldots,k\}\to\{1,\ldots,b_0\}\)
let \(I_\alpha\) be a largest fiber and \(r_\alpha\) its type.
For the prescribed separated sites,
\[
 \begin{aligned}
 \PP\Big(\bigcap_{j=1}^k\{z_j\in\bigcup_r Y_t^{(r)}\}\Big)
 &\le\sum_\alpha\PP\Big(\bigcap_{j\in I_\alpha}
                               \{z_j\in Y_t^{(r_\alpha)}\}\Big)\\
 &\le b_0^k T_t^{c d^{23}k/b_0}
  =T_t^{k(c d^{23}/b_0-(\log b_0)/u_t)}
  \le T_t^{d^{22}k}.
 \end{aligned}
\]
Indeed \(|I_\alpha|\ge k/b_0\), \(u_t\ge A\log d\), and
\(b_0/d\to0\). This argument imposes no independence across types.

\subsection{Final exclusions and ordinary proposals}
Recall \(\mathcal E\) from Lemma~\ref{bridge:rank}. We use
\eqref{bridge:rankcombined}
for every \(F\subseteq\Lambda\),
\begin{equation}\label{early:rank}
 |\mathcal E\cap F|\le T_0^{-100}
   |(B_0\cup\mathcal D)\cap Q_{\lceil T_0^{-16}\rceil}(F)|.
\end{equation}
In addition to \(B_0\) and \(\mathcal D\), freeze all remaining
active anchors in
\begin{equation}\label{early:collar}
       B_{40}(B_0\cup\mathcal D\cup\mathcal E)
        \ \cup\ \mathcal F_{\rm in}\ \cup\ \mathcal L_{\rm fr}.
\end{equation}
Previously frozen sites retain their values. We also freeze any
site still active at which a final segment of the mark list has
been deleted by a remote observation. If \(l\) is the label
causing that deletion, \eqref{marks:geometry} implies
\[
 R_l^{\rm mark}\ge1\ \Longrightarrow\
 \exp(u_l/d^{101})\ge3\ \Longrightarrow\
 u_l\ge d^{101}\log3>d^{40}u_0.
\]
Record the source at \(t(l)\) as in Lemma~\ref{marks:late}.
Freezing removes equations and leaves the diagonal unchanged.
Undecided pending anchors retain their information slots.
Write \(J^0\) for the remaining active set. The estimates of
Theorem~\ref{bridge:final} on the active
coordinates persist by restriction. Since
\(\mathcal J\cap B_*\subseteq U_0\), every later active set \(J\)
satisfies
\begin{equation}\label{early:exclude}
 \begin{aligned}
  J&\subseteq J^0,\qquad
  J\cap(B_*\cup\mathcal L_{\rm fr}\cup\mathcal F_{\rm in})=\varnothing,\\
  \dist_1(J,B_0\cup\mathcal D\cup\mathcal E)&>40 .
 \end{aligned}
\end{equation}
An empty set here has infinite distance. In particular, if one
uses active sources farther than \(40\) from all installed thin
sites, one can restrict the source list without freezing the
other active sites near those installations.

Initially the permanent set is \(U_{\rm in}\), with lists
\(A',D'\) as in Section~\ref{early:install}. Before \(s_1\)
one has \(u_n<A_1\log d\), whence
\[
 T_n^{-\beta/d}=\exp(u_n/d^{101})
 \le d^{A_1/d^{101}}<3,\qquad R_n^{\rm mark}=0.
\]
Thus the recipients of an ordinary hit at \(i\) are exactly
\(B_{40}(i)\cup H_0(i)\) on the anchor set.
Use the ordinary slots of Section~\ref{sec:marks}. Within a batch
with disjoint recipient sets order the hits deterministically.
For an active source, the proposed addition \(D_{\rm new}\)
consists of the affected active anchors. They are all fully
read by \eqref{marks:recipients} and the rules following it.
At the turn of this proposal, \(D'\) includes all earlier
approvals. The update of the list is
\[
 D'\ \longmapsto\
 \begin{cases}
 D'\cup D_{\rm new},
 &\displaystyle\sup_z |(D'\cup D_{\rm new})\cap B_{R_D+2}(z)|
                \le d^{K_D}/10,\\
 D',&\text{otherwise}.
 \end{cases}
\]
In the second case record the first offending center and freeze
the whole proposal at its temporary values. Install the approved
proposals together. A hit at a pending anchor entails no proposal
and freezes all affected active sites, fully read. Every answer
is retained. A numerical freeze also leaves the diagonal unchanged.
No pending site is cleared before the first protection.

All additions are outside \(\mathcal F_{\rm in}\) by
\eqref{early:exclude}. Counting also the opposite leaves,
each class of thin sites satisfies
\[
 |U_\nu\cap B_{R_\nu}(z)|
  \le2|L_\nu\cap B_{R_\nu+2}(z)|\le d^{K_\nu}/5,
 \qquad (L_A,L_D)=(A',D').
\]
This is \eqref{peel:counts}. By Corollary~\ref{peel:history},
after every approval and on arrival at \(s_1\) we have
\begin{equation}\label{early:thin}
 \|z\|\le d^{18}\|\mathcal B_{\rm true}z\|
                    \qquad(\supp z\subseteq U)
\end{equation}
on the resulting permanent support \(U\). No new strong edge
is introduced by adding an anchor in the sheared coordinates.
In particular the bound \(d^2\) on the sizes of retained strong
components persists. Denote the support and lists just before
the first protection by
\(U^\circ,\mathscr A^\circ,\mathscr D^\circ\), respectively.
In these lists each opposite leaf is still represented only by
its anchor. They satisfy \eqref{early:counts}. In addition
\(\mathscr A^\circ\cup B_*^{\rm sp}\) has at most
\(d^{K_A}/10+d^{8393}\le d^{K_A}\) points in any \(B_{20R}\),
by \eqref{cut:sparsecolor} and \(K_A>8393\). Only
\(\mathscr A^\circ\) is installed in this class. Later additions
to the base support between \(\theta_1\) and \(\theta_2\)
will be subject to a separate short count.

\begin{lemma}[Initial passive blocks]\label{pending:passiveinitial}
Write \(\theta=\theta_1\) and fix a positive integer \(L_{\rm pas}\) before choosing
\(A_1\) and the dimension threshold. Let \(E_x\) be events determined by
the original independent site variables in \(B_{L_{\rm pas}}(x)\), including the
candidate and true colors, with
\(\PP(E_x)\le \exp(-c d^{1+\delta})\) for fixed \(c,\delta>0\).
Use the nearest-neighbor components of the candidate set \(S\) of
density \(p_*\le2d^{-13/10}\). Let \(Z\) be the union of
\begin{enumerate}[label=\textup{(\roman*)}]
\item every component with at least \(d^2\) sites,
\item the balls \(B_{L_{\rm pas}}(x)\) for which \(E_x\) occurs and every
      smaller component meeting one of these balls.
\end{enumerate}
Uniformly in the permitted periods and the terminal layer, with
\(\delta'=\min(\delta,1)\), one has
\[
 \E |Z|/V_{\vol}\le \exp(-c' d^{1+\delta'}).
\]
There are events \(Y^{\mathrm{pas}}(z)\) such that
\[
 |Z\cap Q_{\theta^{-40}}(z)|>d^{4L_{\rm pas}+200}
     \quad\Longrightarrow\quad Y^{\mathrm{pas}}(z).
\]
For every deterministic list of \(k\) centers at pairwise maximum
coordinate distances greater than \(\mathscr S_{s_1}\),
\[
 \PP\left(\bigcap_{j=1}^k Y^{\mathrm{pas}}(z_j)\right)
 \le \theta^{d^{23}k}.
\]
These assertions still cover every adaptive subset of \(Z\).
\end{lemma}

\begin{proof}
For \(b\ge1\) let \(\mathcal A_b(x)\) consist of connected
\(b\)-site sets containing \(x\). Root a spanning tree at \(x\)
and order its children. A depth-first traversal has \(b-1\)
forward and \(b-1\) backward steps, so at most
\(\binom{2b-2}{b-1}\) words encode the shape. The \(b-1\)
forward directions determine the embedding. Counting also words
that fail to embed a tree gives
\[
 \begin{aligned}
 |\mathcal A_b(x)|&\le4^{b-1}(2d)^{b-1},\\
 \PP(\exists D\in\mathcal A_b(x):D\subseteq S)
 &\le (8d)^{b-1}p_*^b\le d^{-b/4}.
 \end{aligned}
\]
The last bound uses \(8dp_*\le16d^{-.30}\le d^{-1/4}\)
for large \(d\). A component of size at least \(b\) through \(x\)
contains such a witness by initial exploration of a spanning tree.
Each center in class (ii) contributes at most
\((1+d^2)|B_{L_{\rm pas}}(0)|\) sites, even if all its points
lie in different components. Hence
\[
 \frac{\E|Z|}{V_{\vol}}
 \le d^{-d^2/4}+(1+d^2)(2d+1)^{L_{\rm pas}}\exp(-c d^{1+\delta})
 \le\exp(-c'd^{1+\delta'}).
\]

In \(Q_{\theta^{-60}}(z)\) use the following three tests, taking their
union for \(Y^{\mathrm{pas}}(z)\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item Some root has a connected \(d^{30}\)-site witness in \(S\).
\item There are \(d^{60}\) roots with pairwise disjoint connected
      \(d^2\)-site witnesses in \(S\).
\item There are at least \(d^{3L_{\rm pas}+80}\) sites where \(E_x\) occurs.
\end{enumerate}
The roots or centers must lie in the indicated cube, while the
witnesses may extend outside it. The logarithm of the number of choices
per root is at most \(d\log(3\theta^{-60})=O_q(A_1d\log d)\).
In (a) this costs less than half the exponent
\(\tfrac14 d^{30}\log d\). In (b) count ordered roots and their
ordered tree witnesses. For each disjoint choice the probability
of the required occupations is \(p_*^{d^{62}}\). Hence the total
probability in (b) is at most
\[
 \big[(3\theta^{-60})^d d^{-d^2/4}\big]^{d^{60}}.
\]
In (c) one may greedily select \(d^{70}\) failed centers separated in
graph distance by more than \(2L_{\rm pas}\), since
\(d^{70}|B_{2L_{\rm pas}}(0)|<d^{3L_{\rm pas}+80}\). The union bound for these centers
costs at most
\[
 \big[(3\theta^{-60})^d\exp(-c d^{1+\delta})\big]^{d^{70}}.
\]
Writing \(p_a,p_b,p_c\) for the suprema over \(z\) of the three
probabilities just estimated, we obtain for large \(d\)
\[
 \begin{aligned}
 \log p_a&\le d\log(3\theta^{-60})-\tfrac14d^{30}\log d
              \le-\tfrac18d^{30}\log d,\\
 \log p_b&\le d^{60}\big[d\log(3\theta^{-60})
                          -\tfrac14d^2\log d\big]
              \le-\tfrac18d^{62}\log d,\\
 \log p_c&\le d^{70}\big[d\log(3\theta^{-60})
                          -c d^{1+\delta}\big]
              \le-\tfrac c2d^{71+\delta}.
 \end{aligned}
\]
Each upper bound is less than \(-d^{23}u_{s_1}-\log 3\)
since \(u_{s_1}\le2A_1\log d\), with \(\delta>0\) fixed.
The localized events use only the original independent inputs
in \(Q_r(z)\) for \(r=\theta^{-60}+d^{30}+L_{\rm pas}\).
As \(2r<\mathscr S_{s_1}\), their unconditional joint law at the
specified centers gives
\[
 \PP\Big(\bigcap_{j=1}^kY^{\rm pas}(z_j)\Big)
   =\prod_{j=1}^k\PP(Y^{\rm pas}(z_j))
   \le(p_a+p_b+p_c)^k\le\theta^{d^{23}k}.
\]
Only the dominating events have been multiplied. An adaptive
choice of sites within \(Z\) does not affect the implication.

Outside these events, components of size at least \(d^2\) meeting
\(Q_{\theta^{-40}}(z)\) contribute at most \(d^{90}\) sites.
Indeed each is smaller than \(d^{30}\) by (a), and distinct components
give disjoint witnesses in (b). Every smaller component in (ii) meeting
the inner cube has a failed center in the outer cube, since
\(\theta^{-40}+d^2+L_{\rm pas}<\theta^{-60}\). Its class contributes at most
\((1+d^2)|B_{L_{\rm pas}}(0)|d^{3L_{\rm pas}+80}\) sites, including the balls themselves.
The sum is less than \(d^{4L_{\rm pas}+200}\).
\end{proof}

\begin{corollary}[Additional first-arrival costs]\label{pending:passivecost}
Let \(\mathcal X\) be a union of exceptional supports
\(Q_{\mathscr H_t}(z)\). Suppose a set \(\mathcal P\) of extra
first-arrival positions, including descendants, satisfies
\[
 |\mathcal P\cap D'|\le d^{C_1}|Z\cap Q_{\theta^{-35}}(D')|
               \qquad(D'\subseteq\mathcal X^c),
\]
where \(C_1\) is fixed before \(A_1\) and
\(.001A_1>C_1+4L_{\rm pas}+205\).
Then \(\mathcal P\) occupies at most \(N_{s_1}^{\rm cap}/2\)
sites in \(Q_{\theta^{-30}}(z)\) unless this cube meets
\(\mathcal X\) or \(Y^{\rm pas}(z)\) occurs. Moreover
\[
 \E|\mathcal P\setminus\mathcal X|/V_{\vol}
 \le d^{C_1}\exp(-c'd^{1+\delta'}).
\]
\end{corollary}

\begin{proof}
For \(D'=Q_{\theta^{-30}}(z)\subseteq\mathcal X^c\) one has
\(Q_{\theta^{-35}}(D')\subseteq Q_{\theta^{-40}}(z)\). Outside
\(Y^{\rm pas}(z)\), Lemma~\ref{pending:passiveinitial} gives
\[
 |\mathcal P\cap D'|\le d^{C_1+4L_{\rm pas}+200}
 \le d^{.001A_1-5}\le\tfrac12\lfloor\theta^{-.001}\rfloor .
\]
For the mean choose \(D'=\mathcal X^c\) in the simultaneous
bound and use \(|Z\cap Q_{\theta^{-35}}(D')|\le |Z|\).
This introduces no neighborhood volume factor.
\end{proof}

\subsection{The pending set at the first protection}

Use Lemma~\ref{pending:passiveinitial} with \(L_{\rm pas}=L+200\)
and the events of Corollary~\ref{dark:visible},
\[
 E_x=F_x^{\rm mask}
    =\{\mathcal G^+(x,\mathcal I\cap L_-)\text{ fails}\}.
\]
They use only the original site variables in \(B_{L+30}(x)\),
and \(\delta=.002\) is allowed by \eqref{dark:tail}.
In fact monotonicity in the mask gives the deterministic inclusion
\[
 V_{\rm in}\supseteq\mathcal I\cap L_-
 \quad\Longrightarrow\quad
 F_{\rm in}\subseteq\{x:E_x\text{ occurs}\}.
\]
The event on the right is used for counting only. Decisions still
use the visible set \(F_{\rm in}\).

Let \(\mathcal C_{\rm exc}\) be the set of centers in
\eqref{early:heavy} with \(c_*=1/20\), \(r_{\rm col}=30R\),
and \(\mathscr D_{\rm pre}\) taken through the first arrival.
This includes \(\mathcal C\) from \eqref{cut:crowding}.
Proposition~\ref{screen:counts}, with \(y_l=x_l\), gives
\begin{equation}\label{pending:excessinput}
 \PP(z_1,\ldots,z_k\in\mathcal C_{\rm exc})\le e^{-kd^{50}}
 \qquad\big(\min_{i\ne j}\dist_\infty(z_i,z_j)>T_0^{-24}\big).
\end{equation}
It applies to all the lists needed in \eqref{early:counts}.
Indeed \(\mathscr R_0\subset P_{\rm small}\subset
\widehat{\mathscr D}_{\rm init}\), and \eqref{screen:prelist}
also covers \(\mathscr D_0\) and all ordinary additions, even the
ones vetoed. Hence every count rejection at initialization has
a site of its item in the offending ball of such a center, and
every count veto of an ordinary proposal has a new member in
that ball.

Put
\[
 \mathcal R_{\rm in}=B_0\cup\mathcal D\cup
       \mathcal F_{\rm in}\cup\mathcal L_{\rm fr},
 \qquad r_{\rm loc}=\lceil T_0^{-17}\rceil .
\]
We claim the pathwise containment
\[
 \mathcal R_{\rm in}\subset Z\cup Q_{r_{\rm loc}}(\mathcal C_{\rm exc}).
\]
The set \(\mathcal F_{\rm in}\) and every rejected item within two
steps of it are in a ball counted in \(Z\), as
\(10R+112<L_{\rm pas}\). For \(\mathcal D_{\rm big}\) use the
entire large component in class (i), or the smaller component
meeting such a ball in class (ii). Rejections by a count and all
points of \(\mathcal L_{\rm fr}\) lie within distance
\(\max(R_A+4,R_D+4,200R)<r_{\rm loc}\) of
\(\mathcal C_{\rm exc}\).
Let \(\mathcal P_{\rm in}\) consist of all initially pending
sites except those attributable solely to remote deletions.
For every set \(F\subseteq\Lambda\), \eqref{early:rank} and
\eqref{early:collar} give
\begin{equation}\label{pending:rankinput}
 \begin{aligned}
 |\mathcal P_{\rm in}\cap F|
 &\le (1+d^{41}+d^{41}T_0^{-100})
                 |\mathcal R_{\rm in}\cap Q_{r_{\rm loc}}(F)|\\
 &\le d^{101A+100}|\mathcal R_{\rm in}\cap Q_{r_{\rm loc}}(F)|.
 \end{aligned}
\end{equation}
Indeed, with \(B=B_0\cup\mathcal D\), the nonremote pending sites
are covered by \(\mathcal R_{\rm in}\cup B_{40}(B\cup\mathcal E)\).
The latter contribution is bounded by
\[
 \begin{aligned}
 |F\cap B_{40}(B\cup\mathcal E)|
 &\le |B_{40}(0)|\big[|B\cap B_{40}(F)|
                         +|\mathcal E\cap B_{40}(F)|\big]\\
 &\le d^{41}(1+T_0^{-100})|B\cap Q_{r_{\rm loc}}(F)|
 \end{aligned}
\]
by \eqref{early:rank}, since
\(\lceil T_0^{-16}\rceil+40\le r_{\rm loc}\).
The estimate holds simultaneously for all \(F\).

\begin{proposition}\label{early:snapshot}
Suppose every numerical freeze before the first protection is
within \(\mathscr H_t/2\) of its alarm center, with
\(0\le t\le m\), and the sets of these centers obey
\eqref{pending:joint} with exponent \(d^{23}\), including all
repeated discoveries at each index. Use the preceding rules.
Then one can choose \(Y_t\) satisfying \eqref{pending:joint}
with exponent \(P_{\rm pend}=d^{22}\) and a number
\(\epsilon_1\) such that
\begin{equation}\label{pending:firstmean}
 \E|\mathcal B_{s_1}^-|\le\epsilon_1 V_{\vol},\qquad
 \epsilon_1\le \ct\exp(-c d^{1.002}).
\end{equation}
For every \(x\) one has
\begin{equation}\label{pending:light}
\begin{aligned}
 &|\mathcal B_{s_1}^-\cap Q_{\theta_1^{-30}}(x)|>N_{s_1}^{\rm cap}\\
 &\hspace{10mm}\Longrightarrow\quad
 \dist_\infty(x,z)\le 2\mathscr W_{s_1}+\mathscr H_t
       \quad\text{for some }0\le t\le m,\ z\in Y_t .
\end{aligned}
\end{equation}
Moreover the active set \(J^0\) after initialization satisfies
\begin{equation}\label{early:survival}
             \E|\mathcal I\setminus J^0|=o_d(p)V_{\vol}.
\end{equation}
\end{proposition}

\begin{proof}
At \(t=s_1\) take the centers in \(\mathcal C_{\rm exc}\) and the
events \(Y^{\rm pas}(z)\). Since \(\mathscr S_{s_1}>T_0^{-24}\)
and \(u_{s_1}\le2A_1\log d\), each type obeys
\eqref{pending:joint} with exponent \(d^{23}\).
Include also numerical alarms at their original indices and
remote sources at the indices \(t(l)\) of Lemma~\ref{marks:late}.
The latter bound has exponent \(d^{38}\).
The union over these types obeys \eqref{pending:joint} with
exponent \(d^{22}\). When combining with later events keep the
individual types and take the union just once.
Put \(\mathcal X=\bigcup_{t=0}^m\bigcup_{z\in Y_t}Q_{\mathscr H_t}(z)\).
By the single-center estimates,
\begin{equation}\label{early:heavymean}
 \E|\mathcal X|/V_{\vol}\le\sum_{t\ge0}(3\mathscr H_t)^d T_t^{d^{22}}
 \le\sum_{t\ge0} T_t^{d^{22}-51d^3}\le e^{-d^{21}}.
\end{equation}
In fact \(3^d\le T_t^{-d^3}\) and, for \(P=d^{22}-51d^3\),
\[
 \sum_{t\ge0}T_t^P=\frac{d^{-AP}}{1-q^P}
          \le 2\exp(-AP\log d)\le e^{-d^{21}}.
\]
The infinite sum bounds every finite horizon.

Let \(F\) be any subset of \(\mathcal X^c\) and put
\(a_0=40+\lceil T_0^{-3}\rceil\). Before \(s_1\) the variable
mark radius is zero. Each ordinary hit has at most \(d^{401}\)
recipients within \(a_0\) of the source. By
Lemma~\ref{pending:offspring}, an undecided pending site can
create only one generation, and its children are fully read.
A passive site creates none. For all \(0\le t\le m\),
\[
 3r_{\rm loc}+5a_0+T_t^{-2/d^{61}} <\mathscr H_t/2 .
\]
A numerical freeze and one generation of its children are
within \(\mathscr H_t/2+a_0<\mathscr H_t\) of the alarm.
For a remote deletion and its children the corresponding distance
is at most \(T_t^{-2/d^{61}}+a_0\) by Lemma~\ref{marks:late}.
Neither class can contribute to \(F\).
If an ordinary proposal is vetoed at \(z\), then
\[
 |D'\cap B_{R_D+2}(z)|\le d^{K_D}/10
       <|(D'\cup D_{\rm new})\cap B_{R_D+2}(z)|.
\]
Thus \(z\in\mathcal C_{\rm exc}\) and at least one member of
\(D_{\rm new}\) belongs to the offending ball. All members are
within \(a_0\) of the source in the maximum norm, whence
\[
 D_{\rm new}\subset Q_{R_D+2+2a_0}(z)
                 \subset Q_{\mathscr H_{s_1}}(z)\subseteq\mathcal X .
\]
These members are fully read and create no descendants. By
Corollary~\ref{peel:history} there is no separate visibility test
during these layers.

Every remaining pending site in \(F\) descends from
\(\mathcal P_{\rm in}\cap Q_{a_0}(F)\), with a site counted as
its own descendant. In \eqref{pending:rankinput} with
\(Q_{a_0}(F)\) in place of \(F\) we have
\[
 \mathcal R_{\rm in}\cap Q_{r_{\rm loc}+a_0}(F)\subseteq Z.
\]
Otherwise a point of \(F\) would be within
\(2r_{\rm loc}+a_0<\mathscr H_{s_1}\) of a center in
\(\mathcal C_{\rm exc}\). With \(\theta=\theta_1\) this proves
\begin{equation}\label{early:small}
\begin{aligned}
 |\mathcal B_{s_1}^-\cap F|
 &\le (1+d^{401})d^{101A+100}|Z\cap Q_{r_{\rm loc}+a_0}(F)|\\
 &\le d^{101A+600}|Z\cap Q_{\theta^{-35}}(F)|.
\end{aligned}
\end{equation}
This holds simultaneously for all \(F\subseteq\mathcal X^c\).
Using \(F=\mathcal X^c\) and
Lemma~\ref{pending:passiveinitial} together with \eqref{early:heavymean},
\[
 \begin{aligned}
 \frac{\E|\mathcal B_{s_1}^-|}{V_{\vol}}
 &\le\frac{\E|\mathcal X|}{V_{\vol}}
               +d^{101A+600}\frac{\E|Z|}{V_{\vol}}\\
 &\le e^{-d^{21}}+
       \exp\big((101A+600)\log d-c'd^{1.002}\big)
 \le\ct e^{-c d^{1.002}}.
 \end{aligned}
\]
This is \eqref{pending:firstmean}.
If \(Q_{\theta^{-30}}(x)\) meets \(\mathcal X\), the conclusion
in \eqref{pending:light} follows from
\(\theta^{-30}<2\mathscr W_{s_1}\). Otherwise apply
\eqref{early:small} to this cube. By Corollary~\ref{pending:passivecost}
with \(C_1=101A+600\), an excess would force \(Y^{\rm pas}(x)\),
which is impossible off \(\mathcal X\). Indeed
\(.001A_1>C_1+4L_{\rm pas}+205\).
Finally no pending site is cleared before the first protection, so
\[
  |\mathcal I\setminus J^0|\le |U_0|+|\mathcal B_{s_1}^-|.
\]
Dividing by \(pV_{\vol}\) and taking expectations gives
\[
 \frac{\E|\mathcal I\setminus J^0|}{pV_{\vol}}
 \le\frac{\E|U_0|}{pV_{\vol}}
       +\ct \exp\big((13/10)\log d-cd^{1.002}\big)=o_d(1)
\]
by \eqref{early:initialmean} and \eqref{pending:firstmean}.
This proves \eqref{early:survival}.
\end{proof}

\section{Enlargement of the permanent set and decay of the inverse}\label{sec:admit}

A real column estimate controls the inverse of a matrix with damping on
the complementary coordinates. The estimate needed on a newly installed
set may deteriorate with the layer. We shall obtain a stronger estimate
on the part of the old support far from the new columns. This distinction
will allow us to conjugate the inverse by exponential weights even when
the global bound on its norm is too large for that purpose.

Distances \(d_1,d_\infty\) on the torus are periodic. In the coordinates
\eqref{peel:coordinates} a \emph{strong edge} is an off-diagonal entry
of modulus \(\lambda/\sigma\). Each connected component of the strong
edges is installed as a unit. A permanent set \(U\) contains all
undamped passive sites, in particular the known high sites outside
\(\mathcal J\). A permanent anchor can still carry terminal damping.
Only the strong edges internal to postponed blocks are omitted from
the current matrix. All tests of real columns use the unchanged matrix
\(\mathcal B_{\rm true}\) and the inequality \eqref{admit:obs}.

\subsection{Covers for proposed sets}\label{admit:cover}

\paragraph{Scale hierarchy guide.}
Fix \(q=3/4\), \(A=10^{14}\) and \(T_n=d^{-A}q^n\) as in
\eqref{marks:grid}. We use \eqref{pending:times} with
\(A_1>10^7(L+A+1)\), where \(L\) is given by \eqref{peel:radii}.
The larger choice there satisfies this lower bound. The argument
also allows a larger fixed \(A\) if \(A_1\) is increased accordingly.
Writing \(\theta=\theta_1=T_{s_1}\), we have
\[
 qd^{-A_1}<\theta\le d^{-A_1},\qquad
 q\theta_j^{d^4}<\theta_{j+1}\le\theta_j^{d^4}.
\]
Thus \(\log(1/\theta)\) has order \(A_1\log d\), whereas the
logarithm at each successive protection is at least \(d^4\) times
as large. Take \(m\ge2s_1\) and an even period \(N>T_m^{-30d^2}\).
All probability bounds below are uniform in \(m,N\).

Let \(U^\circ\) be the permanent set before the first protection,
satisfying the hypotheses of Proposition~\ref{peel:thin}. At
\(n\ge s_1\) we allow any subset of the following cover, subject to
installing strong components as units. This cover is used to dominate
the bad events. Actual tests use only the installed signs.
Fix the predictable rule for the successive recipient lists
in advance. The simultaneous bounds refer to all supports and
protection groups under this rule in the given realization.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Start with \(U^\circ\). The passive sites of
      \(\mathcal B_{\ge4}\) can even all be added to this cover.
      Other passive low sites omitted at the start, if they need
      a thin count, must be covered by one of the following additions.
\item For an ordinary slot at \(i\) in layer \(n'\ge s_1\), take its
      fixed recipients \(B_{40}(i)\cup H_0(i)\), including the site
      itself. For counting, attach the opposite leaf to any trimer
      anchor in this list. More generally take any lists chosen
      before the corresponding answers, with size and reverse
      multiplicity at most \(d^{402}\) per layer on every history
      after adjoining opposite leaves.
      There is at most one slot per site per layer, and an unknown
      slot has conditional hit probability at most \(\ct T_{n'}\).
      Let \(\mathscr D^+\) be the union of these lists over actual
      hits, including those at pending sites and those followed
      by vetoes. One can use this set from the entire finite run.
      The stated bounds for the indicated recipients follow from
      the additional degree bound \(d^{400}\), symmetry of the
      lists and the disjointness of the three-site components.
\item At a site \(i\) with a nonempty raw label of time \(l'\), set
      \(r(i)=\lfloor(T_{l'}^{-\beta/d}-1)/2\rfloor\), where
      \(\beta=d^{-100}\). Set \(r(i)=0\) at all other sites.
      For \(r(i)>0\) allow the cube of radius
      \(\min(r(i),\lfloor T_n^{-1/(80d^2)}\rfloor)+2\) at \(i\).
      The extra two cover opposite leaves. These cubes suffice
      also for labels read early with \(T_{l'}\ge T_n^{d^{40}}\)
      since \(T_{l'}^{-\beta/d}\le T_n^{-1/d^{61}}\).
      Exceptionally late labels used only for freezing need no
      installation.
\item At each protection height \(\theta_j\) already reached, allow
      arbitrary groups \(C_{j,b}\), possibly empty, with
      \begin{equation}\label{admit:groups}
       \begin{gathered}
       |C_{j,b}|\le\ct\theta_j^{-1.185},\qquad
       d_\infty(C_{j,b},C_{j,b'})\ge\Delta_j\quad(b\ne b'),\\
       \Delta_1=c_*\theta^{-20},\qquad
       \Delta_j=c_*\theta_j^{-20d^2}\quad(j\ge2)
       \end{gathered}
      \end{equation}
      with fixed \(c_*>0\). Include all sites restored in a group,
      in particular every member of a restored passive block.
      Separation concerns the sets themselves. There is no
      diameter bound on a group and no separation assumption
      between different indices.
\end{enumerate}
To make the conditioning explicit, let \(\mathscr H\) contain the past
and the choice of a slot, but not its answer. For an undecided label
\(v=(i,n')\) let \(\Gamma\) be the residual graph and let
\(\mathfrak Z(\Gamma)\) be the total weight of its independent sets.
With \(N_\Gamma[v]\) the closed neighborhood of \(v\),
\[
 \PP(v\text{ occupied}\mid\mathscr H)
 =\mathfrak w_{n'}\,
   \frac{\mathfrak Z(\Gamma\setminus N_\Gamma[v])}
        {\mathfrak Z(\Gamma)}
 \le\mathfrak w_{n'}\le\ct T_{n'} .
\]
The first equality is \eqref{marks:posterior} with \(v\) deleted
from each set containing it. A deleted slot or a fully read site
contributes no new hit. For
the radii in (c) we shall instead use the \emph{unconditional} law
\eqref{marks:raw}. The groups in (d) can depend on the entire
proposal, since the bounds for them will be deterministic.

\subsection{Simultaneous tests and a common energy set}

At \(n\ge s_1\) write \(T=T_n\) and set
\begin{equation}\label{admit:scales}
 \begin{aligned}
 P_{\rm geo}&=10^8,\quad B_{\rm geo}=10^4P_{\rm geo},\qquad
 L_0=\lceil\theta^{-4}\rceil,\quad L_{\alpha+1}=L_\alpha^2,\\
 l&=\min\{L_\alpha:L_\alpha\ge T^{-1}\},\qquad
 h(l)=B_{\rm geo}d\log l,\qquad N_f=\lceil d^{36}\rceil,\\
 b_n&=\lceil T^{-5}\rceil,\quad H_n=d^{32}\log(1/T),\quad
 R_n'=\lceil T^{-10d^2}\rceil,\qquad D_n'=T^{-d^2}.
 \end{aligned}
\end{equation}
The fine length \(l\) satisfies \(T^{-1}\le l\le2T^{-4}\).
Indeed \(L_0\le2T^{-4}\), and when \(l=L_{\alpha+1}\) minimality gives
\(l=L_\alpha^2<T^{-2}\). For \(u=\log(1/T)\) the relative scales obey
\[
 B_{\rm geo}du\le h(l)\le5B_{\rm geo}du,\qquad
 \frac{H_n}{h(l)}\ge\frac{d^{31}}{5B_{\rm geo}},\qquad
 \frac{b_n}{l}\ge\frac1{2T}.
\]
The separation of heights permits repeated application of the fine
test within the radius of a single coarse test.
Let \(\mathcal E_n(U)\) consist of centers failing
\(\mathcal O(U,x,l,h(l))\) and put
\[
 Y_n(U)=\{x:d_1(x,\mathcal E_n(U))>N_f l\}.
\]
Use the graph of all pairs at positive \(d_1\)-distance at most
three. For a set \(\mathcal X\) and support \(U\) a graph edge
costs one if both ends belong to \(\mathcal X\) and it is not a
strong edge in \(U\). All other edges cost zero. Denote the path
pseudometric by \(r_{\mathcal X,U}\). Every true strong edge with
an endpoint in the installed set has both endpoints there.

\begin{theorem}[Geometric exceptions]\label{admit:events}
There is a Borel set \(I'=I'(d,\lambda)\subset I\), independent of
\(m,N\), with
\begin{equation}\label{admit:energy}
 |I\setminus I'|\le 2L_0^{-2B_{\rm geo}d}
                  +\frac{\theta^{2d^{32}}}{1-q^{2d^{32}}}=o_d(1).
\end{equation}
For every fixed \(e\in I'\) and \(s_1\le n\le m\) there are events
\(Z_n(x)\) with
\begin{equation}\label{admit:joint}
 \PP\left(\bigcap_{i=1}^k Z_n(x_i)\right)\le T^{d^{25} k}
 \quad\text{if}\quad d_\infty(x_i,x_j)>T^{-20d^2}/10\quad(i\ne j).
\end{equation}
They cover, simultaneously for every permitted proposal, either
of the following events at \(x\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item The coarse test \(\mathcal O(U,x,b_n,H_n)\) fails.
\item A path from \(x\) reaches \(d_\infty\)-distance at least
      \(R_n'/3\) at cost at most \(D_n'\) in \(r_{Y_n(U),U}\).
\end{enumerate}
The first event alone has a simultaneous cover with joint bound
\(T^{d^{27}k}\) for \(d_1\)-separations greater than \(300b_n\).
\end{theorem}

\begin{proof}
We first establish the spectral test on an enlarged domain, then
transfer the row estimates and count paths.

\paragraph{Domains that keep the strong edges intact.}
Although the true signs have the same law for all \(m\), the
geometry of the candidate field depends on \(m\). We construct a
larger field in which the domains can be chosen with an invariant
joint law. Let \(L_-=\{i:X_i=-1\}\), and augment \(S\) by adding
each site of \(S^c\) independently, conditionally on the initial field
and all clocks, with probability
\(\pi_+=(2p-p_*)/(1-p_*)\). This belongs to \([0,1]\) because
\(p_*=p(1+z_0)\le 2p<1\). The resulting set \(S^+\) satisfies
\(L_-\subseteq S\subseteq S^+\). At any one site the law is
\[
\begin{aligned}
 \PP(i\in L_-\cap S^+)&=p_*/(1+z_0)=p,\\
 \PP(i\in S^+\setminus L_-)
    &=p_*z_0/(1+z_0)+(1-p_*)\pi_+=p,\\
 \PP(i\notin S^+)&=(1-p_*)(1-\pi_+)=1-2p .
\end{aligned}
\]
These pairs are independent over sites, since each is a function of
the candidate indicator, the raw clock and the extra independent
draw at that site. Thus the law of \((S^+,L_-)\) is independent of
the horizon. None of the extra draws enters a decision.

Use a target scale \((J,H')=(L_\alpha,h(L_\alpha))\) or
\((b_n,H_n)\). For each \(J/3\le b'\le2J/3\) integer and each
center \(x\), let \(\Omega_{b'}\) be \(B_{b'}(x)\) together with
the components of \(S^+\cap B_{J-4}(x)\) meeting this ball.
Test the Dirichlet matrix in the original coordinates by requiring
\begin{equation}\label{admit:spec}
     \dist(0,\spec\mathcal H_{\Omega_{b'}})\ge \exp(-5H')
                                     \qquad\text{for every }b'.
\end{equation}
For fixed \(S^+,L_-\) the matrix is
\(\mathcal H_{\Omega_{b'}}(0)+e\Id\). If \(\mu_k\) are the eigenvalues
at zero, counted with multiplicity, the length of the exceptional set
for this domain is bounded by
\[
 \sum_{k=1}^{|\Omega_{b'}|}
 \left| I\cap(-\mu_k-\mathrm e^{-5H'},-\mu_k+\mathrm e^{-5H'})\right|
 \le 2|B_J|\mathrm e^{-5H'}.
\]
Let \(p_{J,H'}(e)\) be the lattice probability of a failure of
\eqref{admit:spec} at the origin for at least one \(b'\).
It is Borel as a finite sum over local configurations. Summing over
the radii, integrating and applying Markov's inequality gives
\begin{align*}
 \int_I p_{J,H'}(e)\,\dd e
    &\le 2(J+1)|B_J|\mathrm e^{-5H'},\\
 E_{J,H'}&=\{e\in I:p_{J,H'}(e)>\mathrm e^{-2H'}\},\\
 |E_{J,H'}|
    &\le \mathrm e^{2H'}\int_I p_{J,H'}(e)\,\dd e
     \le 2(J+1)|B_J|\mathrm e^{-3H'}\le\mathrm e^{-2H'} .
\end{align*}
Indeed \(|B_{J+3}|\le(2J+7)^d\) and both choices of target satisfy
\(\log(2+d^{21})+\log|B_{J+3}|\le H'/10\)
and \(\log(2(J+1))\le H'/10\) for large \(d\).
Take the complement in \(I\) of the union of all \(E_{L_\alpha,h(L_\alpha)}\),
\(\alpha\ge0\), and \(E_{b_n,H_n}\), \(n\ge s_1\), to define \(I'\).
With \(a'=L_0^{-2B_{\rm geo}d}\) we obtain
\[
\begin{aligned}
 |I\setminus I'|
 &\le\sum_{\alpha\ge0}(a')^{2^\alpha}+
       \sum_{n\ge s_1}(\theta q^{n-s_1})^{2d^{32}}\\
 &\le \frac{a'}{1-a'}+
          \frac{\theta^{2d^{32}}}{1-q^{2d^{32}}}
 \le 2L_0^{-2B_{\rm geo}d}+
          \frac{\theta^{2d^{32}}}{1-q^{2d^{32}}}.
\end{aligned}
\]
This proves \eqref{admit:energy} with no dependence on the last
index used. The set itself can depend on \(\lambda\). Its measure
bound is uniform since the interval estimate used only the slopes
of the eigenvalues. For every test used by time \(m\),
\(J\le 2T_m^{-5}\ll N\), so the relevant ball lifts isometrically
to the lattice. At a fixed \(e\in I'\) disjoint test balls therefore
give independent spectral events with the stated probabilities.

Suppose that every component of \(S^+\) meeting \(B_{J+3}(x)\)
has at most \(s'\) sites, with \(s'<J/10\). Each \(\Omega_{b'}\)
is then closed under the full candidate components, and
\[
 B_{b'}(x)\subset\Omega_{b'}\subset B_{b'+s'}(x).
\]
In particular the restriction of \(\mathcal U\) in
\eqref{peel:coordinates} acts within this domain and its complement,
and the boundary hopping of \(\mathcal B_{\rm true}\) has norm
at most \(\ct d\). Under \eqref{admit:spec},
\begin{equation}\label{admit:dirinv}
   \|(\mathcal B_{\rm true})_{\Omega_{b'}}^{-1}\|
                         \le\ct d^2 \mathrm{e}^{5H'} .
\end{equation}
To prove this uniformly in the contrast, work on \(\Omega_{b'}\) and
temporarily omit the shear \(\mathcal U_1\). Write \(L'=L_-\cap
\Omega_{b'}\), \(Y=\Omega_{b'}\setminus L'\), \(Q=\lambda
(\mathcal U_0)_{YY}\), and \(A_{EF}=(A_{\adj})_{E,F}\). For
\[
 (\mathcal U_0\mathcal H_{\Omega_{b'}}\mathcal U_0) w=F,\qquad
 \xi=w_{L'},\qquad D_Y=\Id-A_{YY}/\lambda+\zeta\Id/\lambda^2
\]
all coordinate changes are restricted to the domain.
Since \(\|D_Y-\Id\|\le3d/\lambda\) and \(\|Q^{-1}\|\le1\),
the high equation and the reduced low equation read
\[
\begin{aligned}
 Qw_Y&=D_Y^{-1}(A_{YL'}\xi+\sigma Q^{-1}F_Y),\\
 S_{L'}\xi&=F_{L'}+A_{L'Y}D_Y^{-1}Q^{-1}F_Y,\\
 S_{L'}&=\sigma^{-1}
 (\zeta\Id-\lambda A_{L'L'}-A_{L'Y}D_Y^{-1}A_{YL'}).
\end{aligned}
\]
The factors \(Q\) have cancelled from the Schur complement.
Eliminating the high coordinates in the original matrix therefore
gives \(S_{L'}^{-1}=(\mathcal H_{\Omega_{b'}}^{-1})_{L'L'}\). Hence
\[
 \|\xi\|\le \mathrm e^{5H'}(1+4d)\|F\|,\qquad
 \|w_Y\|\le 4d\|\xi\|+2\sigma\|F\|.
\]
The second bound applies alone when \(L'\) is empty. As the final
inverse is obtained by multiplying on the left and right by
\(\mathcal U_1^{-1}\) and \(\mathcal U_1^{-\trp}\), respectively,
the extra factor is at most four. This gives \eqref{admit:dirinv}.

\paragraph{Passage across a shell.}
At the target \((J,H')\) one may truncate \(U\) and \(z\) to
\(B_{J+3}(x)\), leaving both \(z\) and \(\mathcal B_{\rm true}z\)
unchanged on \(B_J(x)\). Suppose \(h'\ge1\), \(H'\ge3h'/2\),
\(p'=\lceil12H'/h'\rceil\) and \((p'+3)s'+10<J/4\).
Assume the component condition just used and \eqref{admit:spec}.
If for one \(b'\) all centers satisfying
\[
            |d_1(x,y)-b'|\le(p'+3)s'+10
\]
pass the test at \((s',h')\) for this truncated support, the target
test holds. Indeed let \(Z_{\max},F_{\max}\) be the two maxima in
\eqref{admit:obs} for radius \(J\). Every exterior point coupled
to \(\Omega_{b'}\) has distance in \((b',b'+s'+3]\).
For such a point \(y\) put \(y_0=y\) and choose \(y_{a+1}\)
maximizing \(|z|\) in \(B_{s'}(y_a)\). Up to the last test
\[
 |d_1(x,y_a)-b'|\le (a+1)s'+3,\qquad
 B_{s'}(y_a)\subset B_J(x)\quad(0\le a<p').
\]
The assumed shell width contains all these centers. Thus
\[
 |z_y|\le \mathrm e^{-p'h'} Z_{\max}
          +\mathrm e^{32h'}\sum_{a=0}^{p'-1}\mathrm e^{-ah'}F_{\max}
 \le \mathrm e^{-12H'}Z_{\max}+2\mathrm e^{32h'}F_{\max}.
\]
Writing \(\Omega=\Omega_{b'}\), the equation restricted to this set is
\[
 z_\Omega=(\mathcal B_{\rm true})_\Omega^{-1}
 \big((\mathcal B_{\rm true}z)_\Omega
    -(\mathcal B_{\rm true})_{\Omega,\Omega^c}z_{\Omega^c}\big).
\]
By \eqref{admit:dirinv}, the boundary hopping bound and the volume
estimate for \(B_{J+3}\),
\[
\begin{aligned}
 |z_x|
 &\le \ct d^2\mathrm e^{5H'}|B_{J+3}|^{1/2}
   \big(F_{\max}+\ct d(\mathrm e^{-12H'}Z_{\max}
                             +2\mathrm e^{32h'}F_{\max})\big)\\
 &\le \mathrm e^{(5+1/5-12)H'}Z_{\max}
      +\mathrm e^{(5+1/5+64/3)H'}F_{\max}\\
 &\le \mathrm e^{-H'}Z_{\max}+\mathrm e^{32H'}F_{\max}.
\end{aligned}
\]
Here \(h'\le2H'/3\), and the allowance \(H'/5\) absorbs the fixed
factors, powers of \(d\) and square root of the volume.
A ball of exceptional centers of
radius \(w\) forbids at most \(2w+2(p'+3)s'+21\) choices of the
integer \(b'\), by the triangle inequality. Fewer than \(J/4\)
forbidden integers suffice.

\paragraph{Counts of ordinary answers and large radii.}
For \(k\) prescribed disjoint balls of radius \(R_D\), the event
that each contains more than \(d^{470}/10\) points of
\(\mathscr D^+\) has probability at most \(\exp(-k d^{65})\).
Indeed at least \(k d^{68}/10\) successful answers must have
recipient sets meeting their union. Select all trials whose
recipient sets meet that union, including trials that fail.
This is predictable before the answer. By the reverse
multiplicity bound the sum of conditional probabilities along any
history is at most
\[
      \ct k |B_{R_D}|d^{402}\sum_{n'\ge s_1}T_{n'}
             \le\ct_R k d^{R_D+402}\theta\le k .
\]
In detail, enumerate the slots in the order of disclosure, padding
with null trials to a deterministic length \(M'\) if necessary.
Let \(\mathscr F_{a-1}\) include all choices made before answer \(a\),
and let \(J_a\) be the predictable indicator that the recipients
intersect the given union. Let \(I_a=J_a\ind_{\{\text{hit at }a\}}\)
and \(\pi_a=\E(I_a\mid\mathscr F_{a-1})\). Then
\[
\begin{aligned}
 \E(\exp(I_a)\mid\mathscr F_{a-1})&=1+(\exp(1)-1)\pi_a
                 \le \exp((\exp(1)-1)\pi_a),\\
 M_b&=\exp\!\left(\sum_{a\le b} I_a
                      -(\exp(1)-1)\sum_{a\le b}\pi_a\right),\\
 \E(M_b\mid\mathscr F_{b-1})&\le M_{b-1}.
\end{aligned}
\]
The event in question forces \(\sum I_a\ge kd^{68}/10\).
Since \(\sum\pi_a\le k\) on each history, its probability is at most
\[
 \exp\!\left(-kd^{68}/10+(\exp(1)-1)k\right)\E M_{M'}
 \le \exp(-kd^{65}).
\]
The bound on each \(\pi_a\) is applied before the corresponding
answer, even when the future lists depend on that answer.
For distinct specified sites \(i_j\) and positive integer radii \(v_j\)
the original clock law gives
\begin{equation}\label{admit:mark}
 \PP\{r(i_j)\ge v_j\text{ for all }j\}
                    \le\prod_j\ct(2v_j+1)^{-d/\beta}.
\end{equation}
In fact put \(a(v)=\min\{a\ge0:T_a\le(2v+1)^{-d/\beta}\}\).
When \(a(v)<m\), the probability of the requisite raw clock is
\[
 \sum_{b=a(v)}^{m-1}\frac{\mathfrak w_b}{1+z_0}
   =\frac{z_{a(v)}}{1+z_0}
   \le\ct T_{a(v)}\le\ct(2v+1)^{-d/\beta}.
\]
It is zero otherwise. Independence of the original clocks gives
\eqref{admit:mark} even for labels read in the preliminary stage.

\paragraph{An induction on the fine lengths.}
Start with (a) and (b) of the cover. At the first \(L_\alpha\)
with \(L_\alpha\ge12d r(i)\) insert the full cube of radius
\(r(i)+2\) for each \(r(i)>0\). Insert the first protection groups
at \(L_0\). For \(j\ge2\) insert all groups of that index at the
first \(L_\alpha\) satisfying
\[
               \theta_j^{-1.185}\le L_\alpha^{1/4}.
\]
There is no such insertion at \(L_0\) since
\(\theta_2\le\theta^{d^4}\). Only the available groups need be
used. For each length reached we construct a set \(\mathcal F_\alpha\)
of exceptional centers independent of the group choices, satisfying
\begin{equation}\label{admit:fine}
 \PP(x_i\in\mathcal F_\alpha,\ 1\le i\le k)\le
                  L_\alpha^{-P_{\rm geo}dk}
 \quad\text{if }d_1(x_i,x_j)>300L_\alpha\quad(i\ne j).
\end{equation}
Off this set the test at \((L_\alpha,h(L_\alpha))\) holds for
every subset of the cover through that length. For this conclusion
alone no condition on cutting strong components by the support is
needed. The shell domain, which is different from the support,
always keeps them intact.

At \(J=L_\alpha\) flag a center \(x\) if \(B_{J+3}(x)\) meets
a newly inserted cube. Its center is within \(B_{2J}(x)\), with
at most \(J^{2d}\) choices. For separated roots the centers are
distinct. Apply \eqref{admit:mark} with
\(v=1\) for \(\alpha=0\) and
\(v=\lfloor\sqrt J/(12d)\rfloor+1\) otherwise. The joint bound is
\[
     \left(\ct J^{2d}(2v+1)^{-d^{101}}\right)^k
                                 \le J^{-100P_{\rm geo}dk}.
\]
Here \(d\log L_0=O(A_1d\log d)\), and
\(\log(2v+1)\ge(\log J)/3\) at subsequent levels.
Flag also the spectral failure at \(J,h(J)\) and the existence
of an \(S^+\)-component meeting \(B_{2J}(x)\) with more than
\(d^2\) vertices at \(L_0\), or more than \(\sqrt J\) vertices at
subsequent levels. The latter event has a witness within
\(B_{3J}(x)\). By \eqref{peel:animal} each of these two flag
types also has joint probability at most \(J^{-100P_{\rm geo}dk}\)
at the indicated separations. For the component bound the
single-root estimates are \(J^{2d}\exp(-c d^2\log d)\) and
\(J^{2d}\exp(-c\sqrt J\log d)\), respectively.

At \(J=L_0\) flag also any \(F_y^{\rm mask}\) at \(y\in B_{2J}(x)\)
and any excess over \(d^{470}/10\) of \(\mathscr D^+\) on a ball
of radius \(R_D\) centered there. Each has joint bound at most
\(J^{-100P_{\rm geo}dk}\), by \eqref{dark:joint} and the preceding
ordinary count. Indeed the location cost is at most \(J^{2dk}\),
the selected test balls from distinct roots are disjoint, and
\(d^{1.002}\gg d\log L_0\). Off the flags, prior to inserting
the first protection groups the tests of Lemma~\ref{peel:local}
at \((s_\dagger,h_\dagger)\) hold at all required interior
centers. To apply the lemma, enlarge to the permitted passive
support in (a), charging any old split residual sites as before.
The ordinary recipients, with their attached opposite leaves,
are added to the short class. All counts are valid within the
localization balls. We use the true singleton row set since
\(F_y^{\rm mask}\) does not occur, or the larger visible set.
Shrinking the tested support preserves the conclusion.

By \eqref{admit:groups} at most one first group meets
\(B_{2J}(x)\). Temporarily exclude the \((s_\dagger+3)\)-balls
about its sites. The earlier tests elsewhere are unchanged, by
the range-three property. In the shell argument
\(p'=\lceil12h(J)/h_\dagger\rceil=O_{A_1}(1)\).
Summing the bound on forbidden integers over the sites of that
group, and using \(J\ge\theta^{-4}\), gives
\[
 \frac{\#\{\text{forbidden radii}\}}{J}
 \le\ct_{A_1}(1+\theta^{-1.185})(s_\dagger+3)\theta^4
 \le\ct_{A_1}d^{100-2.815 A_1}=o_d(1).
\]
Thus the target test holds, using \eqref{admit:spec} for whichever
radius is chosen for that group.

At \(\alpha\ge1\) put \(s'=\sqrt J\). Flag in addition a root
whose \(B_J\) contains \(100\) points of \(\mathcal F_{\alpha-1}\)
at pairwise \(d_1\)-distances greater than \(300s'\).
By induction this flag has joint bound
\[
                  (J^{2d}(s')^{-P_{\rm geo}d})^{100k}
                              \le J^{-40P_{\rm geo}dk}.
\]
Lists at the separated roots remain mutually separated at the
smaller length. Otherwise \(99\) balls of radius \(300s'\)
suffice to cover the old flags. For every group index newly inserted
we have
\[
  J^{1/8}<\theta_j^{-1.185}\le J^{1/4},\qquad
  \Delta_j>c_*J^{20d^2/(8\cdot1.185)}>4J .
\]
Thus at most one group of each such index meets \(B_{2J}(x)\).
Their combined cardinality is at most
\(\ct J^{1/4}/(1-q^{1.185})\), by the geometric grid. Exclude the
\((s'+3)\)-balls about their sites. The smaller tests hold
everywhere else off the old flags. Here \(p'=24\). The old flags and the newly inserted groups together forbid
at most
\[
 99\big(600s'+2(24+3)s'+21\big)
 +\frac{\ct J^{1/4}}{1-q^{1.185}}
       \big(2(s'+3)+2(24+3)s'+21\big)
 \le \ct J^{3/4}
\]
radii, a fraction at most \(\ct L_0^{-1/4}=o_d(1)\) of \(J\). The shell argument proves the induction step.

Take the union of the described flags as \(\mathcal F_\alpha\).
There are at most five types, each with joint bound
\(J^{-40P_{\rm geo}dk}\) or better. For a map \(\tau:\{1,\ldots,k\}\to\{1,\ldots,5\}\) let
\(I_\tau\) be a largest fiber, with constant value \(a_\tau\).
Denoting the five events at \(x\) by \(F_a(x)\), padding with
empty events when necessary, we have
\[
 \PP\left(\bigcap_{i=1}^k\bigcup_a F_a(x_i)\right)
 \le\sum_\tau\PP\left(\bigcap_{i\in I_\tau}F_{a_\tau}(x_i)\right)
 \le 5^k J^{-8P_{\rm geo}dk}\le J^{-P_{\rm geo}dk}.
\]
This proves \eqref{admit:fine} without independence between types.
We use this largest-class bound again below.

\paragraph{The current lengths.}
At \(l=L_\alpha=l(n)\), enlarge \(\mathcal F_\alpha\) by the
centers whose \(B_{l+3}\) meets a clipped cube not yet inserted.
The full radius parameter exceeds \(l/(12d)\), whereas the
clipped radius is at most \(l^{1/(80d^2)}+2<l/(12d)\).
There are at most \(l^{2d}\) choices of its center. Applying
\eqref{admit:mark} and the largest-class argument gives a set
\(F'_n\) with
\begin{equation}\label{admit:flags}
 \PP(x_i\in F'_n,\ 1\le i\le k)\le l^{-10^7dk}
      \quad\text{at pairwise }d_1\text{-distances greater than }300l .
\end{equation}
Let \(C_*\) consist of the sites of current groups with indices
not yet inserted. Then for every support in the cover
\begin{equation}\label{admit:dom}
 \mathcal E_n(U)\subset F'_n\cup B_{l+3}(C_*).
\end{equation}
For each of these indices \(l<\theta_j^{-4.74}\), so
\(\Delta_j\ge c_* T^{-20d^2/4.74}\gg T^{-6}\).
If \(C_*\ne\varnothing\), then \(T\le\theta_2\le\theta^{d^4}\)
and \(l\le T^{-2}\). Each \(B_{2b_n}\) meets at most one such
group of each index, with at most \(\ct T^{-1.185}\) sites in all.

Use \(K_*=\lceil d^{27}\rceil\) and
\(p'=\lceil12H_n/h(l)\rceil\le\ct d^{31}\).
At a root \(x\) whose \(B_{b_n}(x)\) contains fewer than \(K_*\)
mutually \(300l\)-separated flags of \(F'_n\), with strict
separations, cover the flags by \(K_*\) balls of radius \(300l\).
Also exclude the balls at \(C_*\) in \eqref{admit:dom}. The forbidden
radial length is at most
\[
 \ct d^{31}l(d^{27}+\ind_{\{C_*\ne\varnothing\}}T^{-1.185})
 \le \ct d^{31}(2d^{27}T^{-4}+T^{-3.185})=o_d(b_n).
\]
The shell argument therefore proves the coarse test unless there
is the indicated flag event, a spectral failure at \(b_n,H_n\),
or an \(S^+\)-component larger than \(l\) meeting \(B_{b_n+3}(x)\).
For roots at pairwise \(d_1\)-distances greater than \(300 b_n\),
the three joint bounds are respectively
\[
 \big(T^{-6d}l^{-10^7d}\big)^{K_* k}
       \le T^{10^6d^{28}k},\qquad
 T^{2d^{32}k},\qquad
 \big(T^{-6d}\mathrm{e}^{-c l\log d}\big)^k\le T^{2d^{32}k}.
\]
For the last bound use \eqref{peel:animal} and disjoint witness
balls. Indeed, writing \(u=\log(1/T)\) as before,
\[
 \frac{(2d^{32}+6d)u}{l\log d}
 \le\frac{(2d^{32}+6d)u\exp(-u)}{\log d}
 \le (2d^{32}+6d)A_1d^{-A_1}=o_d(1)
\]
since \(u\ge A_1\log d\) and \(u\exp(-u)\) is decreasing.
Thus the three types together have probability at most
\(3^k T^{\min(10^6d^{28},2d^{32})k/3}\le T^{d^{27}k}\)
by the largest-class bound.

\paragraph{Paths of small cost.}
Put \(P_*=\lceil4(N_f+3)l\rceil\). By \eqref{admit:dom} each
edge of zero cost in \(r_{Y_n(U),U}\) either has both ends in a
cube of radius \(P_*\) about a point of \(F'_n\) or \(C_*\), or
is internal to a candidate component of size at most \(l\).
Indeed the part of the cost rule involving \(Y_n(U)\) only uses
distances up to \(N_f l+l+3+3\). A strong edge in a larger
component has its own fine flag by the \(S^+\)-component test.

Make an auxiliary graph with free jumps in every indicated cube
and in each candidate component of size at most \(l\), and a paid
edge between each pair at positive \(d_1\)-distance at most three.
In case (ii) take a path of least cost reaching the indicated distance,
breaking ties by the least number of edges, and stop at its first exit.
Let \(p_1\) count paid edges and \(k_F,k_C,k_B\) the jumps certified
by flag cubes, group-site cubes, and small components. Choose a
single certificate for each jump. No cube is used twice, and
there are no two successive small-component jumps since the
components are disjoint and one jump would suffice. Thus
\[
   p_1\le D_n',\qquad k_B\le1+p_1+k_F+k_C.
\]
Replace each cube jump by a walk via its center of length at most
\(2dP_*\), each component jump by an internal path and each paid
edge by at most three lattice steps. The resulting walk has length
at most
\[
 m_0=3p_1+2dP_*(k_F+k_C)+l k_B\ge R_n'/3 .
\]
A group supplies separate cubes at its sites, without any jump
connecting distant members merely by their group membership.

For each uninserted index \(j\), order the first encounters of
distinct groups along this same walk, using the chosen cube centers.
By \eqref{admit:groups} at most \(1+m_0/\Delta_j\) groups of
that index occur. Therefore
\begin{align*}
 2dP_* k_C
 &\le \ct dP_*\sum_{j\ {\rm uninserted}}\theta_j^{-1.185}
                                   (1+m_0/\Delta_j)\\
 &\le \ct dP_*T^{-1.185}
       +\ct d^{37}m_0\sum_{j\ge2}\theta_j^{20d^2-1.185-4.74}
 \le T^{-6}+o_d(1)m_0 .
\end{align*}
Indeed, using \(l<\theta_j^{-4.74}\) only for the uninserted
indices, we can extend the resulting positive sum and estimate both
contributions separately. With \(a'=20d^2-1.185-4.74>0\),
\[
 \frac{\ct dP_*T^{-1.185}}{T^{-6}}
 \le\ct d^{37}T^{.815}\le\ct d^{37-.815 A_1},\qquad
 \ct d^{37}\sum_{j\ge2}\theta_j^{a'}
 \le\frac{\ct d^{37}\theta_2^{a'}}{1-q^{a'}}=o_d(1).
\] Moreover
\[
 l k_B\le l(1+D_n')+l(k_F+k_C)=o_d(1)m_0
\]
since \(l(1+D_n')=o_d(R_n')\) and \(l/(2dP_*)=o_d(1)\).
It follows that \(2dP_*k_F\ge m_0/2\).

Keep every other flag jump starting with the first. The retained
flag cubes are pairwise disjoint. If two intersected, the part
from the first start to the second end, containing at least three
jumps, could be replaced by two free jumps through an intersection
point. For the retained centers \(y_1,\ldots,y_j\), \(y_0=x\), this gives
\[
 \begin{gathered}
 d_1(y_i,y_{i'})>2P_*>300l\quad(1\le i<i'\le j),\\
 j\ge R_n'/(24dP_*),\qquad
      \sum_{i=1}^j d_1(y_{i-1},y_i)\le m_0\le8dP_*j .
 \end{gathered}
\]
Record the signs and absolute values of the \(dj\) components
of successive shortest displacements. The number of lists is at most
\[
 2^{dj}\binom{\lfloor8dP_*j\rfloor+dj}{dj}
        \le[2\exp(1)(1+8P_*)]^{dj}\le l^{3dj}.
\]
Every listed center is within \(R_n'/3+P_*+3\) in maximum distance
of its starting root, since the path ends at the first exit and each
center is within \(P_*\) of the start of its jump. Lists at the separated roots in
\eqref{admit:joint} therefore also have the required mutual
separation in \eqref{admit:flags}. A simultaneous cover of (ii)
using only these lists has joint probability at most
\[
 \left(\sum_{j\ge R_n'/(24dP_*)} l^{-(10^7-3)dj}\right)^k
                                  \le T^{d^{27}k},
\]
since \(R_n'/(24dP_*)\ge T^{-d^2}\), \(l\ge T^{-1}\) and
\[
 \sum_{j\ge T^{-d^2}}l^{-(10^7-3)dj}
 \le 2T^{(10^7-3)d T^{-d^2}}\le T^{d^{27}}.
\]
The coarse exceptions and the path exceptions together cost at most
\(2^kT^{d^{27}k/2}\le T^{d^{25}k}\) by the largest-class bound.
The construction on the enlarged probability space with \(S^+\)
is simultaneous in all proposals. All events to be dominated are
unchanged by the extra randomness.
\end{proof}

\subsection{Testing an increase in the permanent set}

The first protection is completed before other proposals are made
at that layer. During it, let \(C^{(1)}\) denote the union of the
additions accepted so far. Set
\[
 U_*=U^\circ\cup C^{(1)},\qquad
 \mathcal X_\circ=\{x:d_\infty(x,C^{(1)})>\theta^{-1}\}.
\]
When this protection ends keep both sets fixed for the remainder
of the layer.

\begin{proposition}[Admission at the current height]\label{admit:rule}
At layer \(n\ge s_1\) require for every center \(x\) a passing
\(\mathcal O(U,x,b_i,H_i)\) at some \(s_1\le i\le n\).
During the first protection use just this coarse condition.
Thereafter put
\begin{equation}\label{admit:carry}
 \begin{aligned}
 \mathcal X_{s_1}(U)
  &=Y_{s_1}(U)\cup
       \{x\in\mathcal X_\circ:d_\infty(x,U\setminus U_*)>\theta^{-3}\},\\
 \mathcal X_n(U)
  &=Y_n(U)\cup
       \{x\in\mathcal X_-:d_\infty(x,U\setminus U_-)>R_{n-1}'\}
                              \qquad(n>s_1),
 \end{aligned}
\end{equation}
where \(U_-,\mathcal X_-\) are the preceding layer's final sets,
kept fixed as reference during the entire layer. Require also
\begin{equation}\label{admit:path}
 d_\infty(x,y)\ge R_n'-2
        \quad\Longrightarrow\quad r_{\mathcal X_n(U),U}(x,y)>D_n' .
\end{equation}
Distance to an empty set is infinite.

The coarse condition holds initially, the path condition starts
without a new veto, and advancing the clock alone preserves admission.
For a proposed addition \(A'\) in the allowed cover that violates
a required condition, there is a witness \(x\) for \(Z_n(x)\) with
\(d_\infty(x,A')\le2R_n'\). During the first protection one can
use the coarse exception alone at distance at most \(b_n+3\).
A veto leaves the old support intact, and all observations are kept.
\end{proposition}

\begin{proof}
The initial coarse tests follow from Lemma~\ref{peel:local},
since \eqref{peel:window} holds by \eqref{admit:scales}.
First consider a partial state of the first protection. Use the
auxiliary graph from the preceding proof with free cubes of radius
\(P_\circ=3\lceil\theta^{-1}\rceil\) centered on \(C^{(1)}\)
and free jumps on candidate components of size at most \(d^2\).
These suffice for \(r_{\mathcal X_\circ,U_*}\). Every newly
restored strong edge has both ends in the additions. For a shortest
auxiliary path its paid length \(p_1\), cube count \(k_C\) and
component count \(k_B\) give
\[
 \begin{gathered}
 m_0=3p_1+2dP_\circ k_C+d^2 k_B\ge d_\infty(x,y),
      \qquad k_B\le1+p_1+k_C,\\
 2dP_\circ k_C\le\ct d\theta^{-2.185}(1+m_0\theta^{20}/c_*)
                                  =o_d(1)(\theta^{-3}+m_0).
 \end{gathered}
\]
Indeed successive first encounters with distinct groups are at least
\(c_*\theta^{-20}\) steps apart, and each group supplies at most
\(\ct\theta^{-1.185}\) centers. When \(d_\infty(x,y)\ge\theta^{-3}\),
the second line is \(o_d(m_0)\). The first line then gives
\[
 m_0\le (3+d^2)p_1+d^2+
    \left(1+\frac{d}{2P_\circ}\right)2dP_\circ k_C
 \le (3+d^2)p_1+o_d(m_0).
\]
Thus
\begin{equation}\label{admit:shortmetric}
 r_{\mathcal X_\circ,U_*}(x,y)\ge p_1\ge
          d_\infty(x,y)/(10d^2)\qquad(d_\infty(x,y)\ge\theta^{-3}).
\end{equation}
This proves \eqref{admit:path} at the end of the first protection,
since \(\mathcal X_{s_1}(U_*)\supset\mathcal X_\circ\).

At an ordinary change of layer the same support retains its old
coarse witnesses and its good set can only grow. Split a path at
the first attainment of maximum-coordinate distance at least
\(R_{n-1}'-2\) from the preceding cut. Since every edge has length
at most three, each completed segment has endpoint displacement
at most \(R_{n-1}'\), and the final remainder has displacement
less than \(R_{n-1}'-2\). In particular a path with endpoint
distance at least \(R_n'-2\) has at least
\(\lfloor(R_n'-2)/R_{n-1}'\rfloor\) completed segments. Their cost
suffices since
\[
  \lfloor(R_n'-2)/R_{n-1}'\rfloor\,D_{n-1}'/D_n'
                      \ge(\tfrac12q^{-10d^2}-1)q^{d^2}>1 .
\]

Any newly failing coarse condition fails at \(i=n\), and a
previous passing test of that center changed, putting the center
within \(b_n+3\) of the addition. For a newly violating path,
truncate it when its diameter first reaches at least \(R_n'-2\).
Start the retained portion at a point realizing this diameter
with the last point. Its diameter is at most \(R_n'\) and its
old cost exceeded \(D_n'\). Some edge has lost unit cost.
If this was caused by a newly restored strong edge, take an
endpoint \(x\) in the addition. Otherwise take an endpoint
that left \(\mathcal X_n\). By \eqref{admit:carry} and locality
of the fine tests this implies
\[
 d_\infty(x,A')\le
   \max\{(N_f+1)l+3,R_{n-1}'\}\le2R_n'
\]
with \(\theta^{-3}\) replacing \(R_{n-1}'\) at the first layer.
One end of the retained path is at distance at least
\((R_n'-2)/2\ge R_n'/3\) from \(x\). The cost to that end for
\(Y_n(U)\subseteq\mathcal X_n(U)\) is at most \(D_n'\).
This proves the witness assertion.
\end{proof}

The extracted path and the centers whose tests it uses can be
checked within \(6R_n'\) of a proposed addition. Proposals at
mutual distances greater than \(20R_n'\) may therefore be tested
separately against the same old support. At the first protection
the coarse tests need only a \(2(b_{s_1}+3)\)-neighborhood.
For deterministic anchors at pairwise maximum distances greater
than \(T^{-20d^2}\), allowing a witness within \(T^{-15d^2}\)
of each costs at most \(T^{-16d^3}\) per anchor. The resulting
joint bound is at most \(T^{d^{24}k}\) by \eqref{admit:joint}.
This estimate makes no conditioning on a random choice of anchors.

\begin{corollary}[An additional count through the second height]\label{admit:earlyextra}
Suppose a base support is needed which includes \(U^\circ\) and
all approved ordinary installations in \(\theta_2<T_n\le\theta_1\)
but excludes protection additions. Use Corollary~\ref{peel:history}
at initialization. In this interval also veto an ordinary proposal
if the new ordinary sites since \(s_1\), including this proposal
and their opposite leaves, would have more than \(d^{470}/10\)
points in some \(B_{R_D}\). Then this base support has the
bound \eqref{peel:realbound}. All these extra vetoes have a
simultaneous cover by centers \(z\) valid over the entire interval.
Every site affected by the veto is within maximum distance
\(R_D+2T_0^{-3}+100\) of the corresponding \(z\). For prescribed
centers with pairwise maximum distances greater than \(2R_D\)
the joint probability is at most \(\exp(-k d^{65})\).
An extra veto occurring in layer \(n\) may therefore be recorded
at index \(t=n\) with joint bound \(T_n^{d^{24}k}\).
\end{corollary}

\begin{proof}
In the indicated interval \(T_n^{-\beta/d}\le
\exp(O_{A_1}(d^{-97}\log d))<3\), so all variable radii of the
ordinary labels are zero. Every such proposal is contained in the
fixed recipient list of an actual hit. Attach the opposite leaf
for the thin count. The bound for the base support now follows
from \eqref{peel:counts} and Corollary~\ref{peel:history}. A new
violation must involve a newly charged site, whose distance to
the source is at most \(T_0^{-3}+42\) in maximum distance.
Take \(z\) to be the center of a failing ball. The joint bound
is precisely the ordinary excess estimate in the proof of
Theorem~\ref{admit:events}, which counts all hits including
those followed by vetoes. In particular it also bounds the
union over all observations in the interval, without a factor
for the number of layers. For the last assertion use
\(\log(1/T_n)\le\log(1/\theta_2)\le2d^4 A_1\log d\).
\end{proof}

\subsection{Observation on the installed columns}

Let \(z\) be supported on \(U\), \(F=\mathcal B_{\rm true}z\).
For an admitted coarse state, assign to each center one passing
index \(i\). For \(M_{s'}v(x)=\max_{y\in B_{s'}(x)}|v_y|\), translation
invariance of the metric gives
\[
 \|M_{s'}v\|^2\le\sum_x\sum_{y\in B_{s'}(x)}|v_y|^2
 =\sum_y|v_y|^2|\{x:y\in B_{s'}(x)\}|=|B_{s'}|\|v\|^2 .
\]
Apply \eqref{admit:obs} separately to the centers assigned each index.
Summing the resulting norms gives
\[
 \|z\|\le\sum_{i=s_1}^n |B_{b_i}|^{1/2}
                     (\mathrm{e}^{-H_i}\|z\|+\mathrm{e}^{32H_i}\|F\|).
\]
The factor \(|B_{b_i}|^{1/2}\le T_i^{-4d}\) entails two
geometric sums in opposite directions,
\[
\begin{aligned}
 \sum_{i=s_1}^n |B_{b_i}|^{1/2}\mathrm e^{-H_i}
 &\le\sum_{i=s_1}^n T_i^{d^{32}-4d}
 \le\frac{\theta^{d^{32}-4d}}{1-q^{d^{32}-4d}}=o_d(1),\\
 \sum_{i=s_1}^n |B_{b_i}|^{1/2}\mathrm e^{32H_i}
 &\le T^{-32d^{32}-4d}\sum_{a=0}^{n-s_1}q^{a(32d^{32}+4d)}
 \le 2T^{-33d^{32}} .
\end{aligned}
\]
Moving the first term to the left proves
\begin{equation}\label{admit:full}
      \|z\|\le4T^{-33d^{32}}\|F\|\le T^{-34d^{32}}\|F\|.
\end{equation}
This applies to every subset of the admitted support.

We will use an estimate from a former support \(U_{\rm old}\subset U\)
on a set \(\mathcal X_0\). Suppose
\(\|P_{\mathcal X_0}v\|\le A_0\|\mathcal B_{\rm true}v\|\) on
that old support. Write \(D'=U\setminus U_{\rm old}\) and
\(r_*=r_{\mathcal X_0,U_{\rm old}}\). For \(0<\alpha\le1\) put
\[
 b_0=\mathrm{e}^{-\alpha D_0},\qquad
 \psi(x)=\min(1,b_0\mathrm{e}^{\alpha r_*(x,D')})-b_0,
\]
taking \(\psi=1-b_0\) if \(D'\) is empty. Then \(\psi z\) has
the old support. On an old strong edge the multiplier is constant.
On a new strong edge with nonzero input both ends lie in \(D'\),
so both multipliers vanish. All remaining nonzero commutator
entries come from bounded edges internal to \(\mathcal X_0\), with
\[
 |\psi(x)-\psi(y)|\le 2\alpha(\psi(y)+b_0).
\]
Indeed \(\log(\psi+b_0)\) varies by at most \(\alpha\) along an
edge, and \(\exp(\alpha)-1\le2\alpha\). Using the absolute row
and column sums of the bounded hopping part,
\[
\begin{aligned}
 \mathcal B_{\rm true}(\psi z)&=\psi F+[\mathcal B_{\rm true},\psi]z,\\
 ([\mathcal B_{\rm true},\psi]z)_x
   &=\sum_y(\mathcal B_{\rm true})_{xy}(\psi(y)-\psi(x))z_y,\\
 \|[\mathcal B_{\rm true},\psi]z\|
   &\le\ct d\alpha\big(\|P_{\mathcal X_0}\psi z\|+b_0\|z\|\big).
\end{aligned}
\]
It follows from the old estimate that
\[
 \|P_{\mathcal X_0}\psi z\|\le
 A_0\big(\|F\|+\ct d\alpha(\|P_{\mathcal X_0}\psi z\|+b_0\|z\|)\big).
\]
If \(d\alpha A_0=o_d(1)\) and \(b_0T^{-34d^{32}}=o_d(1)\),
\eqref{admit:full} yields
\begin{equation}\label{admit:persist}
 \|P_{\mathcal X_0\cap\{r_*(\cdot,D')\ge D_0\}}z\|\le 3A_0\|F\|.
\end{equation}
Indeed the factor multiplying \(A_0\) after absorption is at most
\((1+4\ct d\alpha b_0T^{-33d^{32}})/
 ((1-b_0)(1-\ct d\alpha A_0))\).

During the first protection use \(U_{\rm old}=U^\circ\),
\(\mathcal X_0=\Lambda\), \(A_0=d^{18}\),
\(\alpha=d^{-24}\) and \(D_0=\theta^{-1}/(10d^2)\).
The old metric dominates the one in \eqref{peel:metric}.
Both smallness requirements hold since
\(d\alpha A_0=d^{-5}\) and
\[
 b_0\theta^{-34d^{32}}=
 \exp\big(34d^{32}\log(1/\theta)-\theta^{-1}/(10d^{26})\big)=o_d(1).
\]
This proves
\begin{equation}\label{admit:firstlocal}
            \|P_{\mathcal X_\circ}z\|\le3d^{18}\|F\|.
\end{equation}
In all states subject to \eqref{admit:path} we claim
\begin{equation}\label{admit:local}
 \|P_{\mathcal X_n(U)}z\|\le A_n'\|F\|,\qquad
                       A_n'=T^{-d^{3/2}/10}.
\end{equation}
At each point of \(Y_n(U)\) iterate the fine test \(N_f\) times
at successive maximizing sites. All centers stay within \(N_fl\)
of the first point. Summing local maxima as before yields
\[
 \|P_{Y_n(U)}z\|\le |B_{N_fl}|^{1/2}
        (\mathrm{e}^{-N_fh(l)}\|z\|+2\mathrm{e}^{32h(l)}\|F\|)
                    \le T^{-d^{3/2}/20}\|F\|.
\]
Indeed with \(u=\log(1/T)\) one has
\(\log |B_{N_fl}|\le \ct d u\) and, by \eqref{admit:full},
the coefficients after substitution are bounded by
\[
 \exp\big((\ct d+34d^{32}-B_{\rm geo}d^{37})u\big)
   +2\exp\big((\ct+160B_{\rm geo})du\big)
 \le\exp(d^{3/2}u/20).
\]
Here \(B_{\rm geo}\) is a fixed constant as \(d\to\infty\).

For the extra sites retained from the first protection apply
\eqref{admit:persist} with \(U_*,\mathcal X_\circ\),
\(A_0=3d^{18}\), \(\alpha=\theta^{3/2}\) and
\(D_0=\theta^{-3}/(10d^2)\). The distance follows from
\eqref{admit:shortmetric} and \(\alpha D_0=\theta^{-3/2}/(10d^2)\)
dominates \(34d^{32}\log(1/\theta)\). Thus the extra coefficient
is at most \(9d^{18}\). At a later layer apply \eqref{admit:persist}
with \(U_-,\mathcal X_-\), \(A_0=A_{n-1}'\),
\(\alpha=T_{n-1}^{2d^{3/2}}\) and \(D_0=D_{n-1}'/2\).
The old path condition gives the required distance in
\eqref{admit:carry}. We have \(d\alpha A_0=dT_{n-1}^{1.9d^{3/2}}=o_d(1)\)
and
\[
 b_0 T^{-34d^{32}}=
 \exp\big(34d^{32}\log(1/T)-T_{n-1}^{-d^2+2d^{3/2}}/2\big)=o_d(1).
\]
The bounds are uniform since
\(\log(1/T)\le2\log(1/T_{n-1})\).
Finally \(3A_{n-1}'/A_n'+T^{d^{3/2}/20}
=3q^{d^{3/2}/10}+T^{d^{3/2}/20}<1\). This proves
\eqref{admit:local} with one application of the old estimate per
layer, independently of the number of proposals.

\subsection{The physical inverse}

Write \(K=K_{\rm b}+K_{\rm s}\), where \(K_{\rm s}\) consists
of just the strong edges. Then \(|K_{\rm b}|\) has row and
column sums at most \(\ct d\), and \(K_{\rm s}\) has no row
or column on \(\mathcal J\). The numerical matrix at an admitted
state and the damping are
\[
 \mathcal B=K_{\rm b}+P_U K_{\rm s}P_U+\diag(y),\qquad
 h_i=-\Im y_i .
\]
The same argument permits a real symmetric change on \(U^c\times U^c\)
of range at most three and absolute row sums at most \(\ct d\).
At permanent non-anchor sites the usual value is \(y_i=0\).
We also permit small auxiliary damping on them. For any
\(0\le a_{\rm soft}\le10^6\) impose
\begin{equation}\label{admit:y}
 \begin{array}{ll}
 h_i\ge0,\quad |y_i-d_i|^2/(1+d_i^2)\le\ct T h_i,
                                    &i\in U,\\
 h_i\ge c_*T d^{-a_{\rm soft}},\quad
                  |y_i|^2\le\ct d^{a_{\rm soft}}h_i/T,
                                    &i\notin U .
 \end{array}
\end{equation}
A postponed passive block has \(y_i=-\ii T_0\), which meets
the second line. An auxiliary \(y_i=-\ii\rho\), \(0\le\rho\le T\),
at a permanent non-anchor satisfies the first line since \(d_i=0\).
For an anchor with cavity in a fixed compact
subset of the open lower half-plane recall
\[
 k_i=\kappa_i+b(1-\mu_i),\quad
 y_i=\frac{b(1+\mu_i)\kappa_i}{k_i},\quad
 h_i=\frac{b^2(1-\mu_i^2)(-\Im\kappa_i)}{|k_i|^2},
 \qquad b=\frac{a}{\sqrt{1-T_m}}.
\]
Here \(h_i/(1+|y_i|^2)\asymp1-\mu_i^2\) since
\(|k_i|^2+b^2(1+\mu_i)^2|\kappa_i|^2\asymp b^2\).
Consequently the second line applies to anchors at retained
heights \(1-\mu_i^2\gtrsim Td^{-a_{\rm soft}}\). For permanent reports
\(\mu_i=X_i a/b\), \(d_i=a(1+X_i)\),
\[
 y_i-d_i=
 \begin{cases}
   (b-a)\kappa_i/k_i,&X_i=-1,\\
   (b-a)(\kappa_i-2a)/k_i,&X_i=+1 .
 \end{cases}
\]
In both cases the compactness assumption and
\(b-a=bT_m/(1+\sqrt{1-T_m})\) give
\[
 \frac{|y_i-d_i|^2}{1+d_i^2}
 =\frac{(b-a)^2}{|k_i|^2}\frac{|\kappa_i-d_i|^2}{1+d_i^2}
 \le\frac{\ct b^2 T_m^2}{|k_i|^2}
 =\frac{\ct T_m h_i}{-\Im\kappa_i}\le\ct T h_i .
\]
Thus the true support estimates apply with the small terminal
errors present, including those on the high reports.

\begin{theorem}[Inverse and spatial decay]\label{admit:physical}
Suppose \eqref{admit:y} holds, \(T=T_n\) and \(M=d^{35}\).
In the following cases \(G=\mathcal B^{-1}\) exists. Write
\(s=d_\infty(x,y')\) and \(Z=\sqrt h\,G\sqrt h\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item Before the first protection, assume the thin support estimate
      of Proposition~\ref{peel:thin} and its bound on the sizes
      of installed strong components. Then
      \[
      \|G\|\le d^{a_{\rm soft}+50}/T\le T^{-1.1},\qquad
      |G_{xy'}|\le2T^{-1.1} \mathrm{e}^{-T^{5/4}s}.
      \]
\item During the first protection, use \(T=\theta\), the groups
      in \eqref{admit:groups} of index one, and the coarse condition
      of Proposition~\ref{admit:rule}. Then
      \[
      \|G\|\le\theta^{-M},\qquad
      |G_{xy'}|\le\theta^{-3M}\mathrm{e}^{-\theta^{3/2}s/2}
                                     \quad(s\ge\theta^{-3}).
      \]
\item After that protection, including all subsequent protections,
      use the full rule in Proposition~\ref{admit:rule}. Then
      \[
      \|G\|\le T^{-M},\qquad
      |G_{xy'}|\le T^{-3M}
       \exp(-T^{2d^{3/2}-d^2}\lfloor s/R_n'\rfloor)
                                    \quad(s\ge R_n').
      \]
\end{enumerate}
In each case \(\|Z\|\le1\) and the entrywise bound holds for
\(Z\) with prefactor \(2\).
\end{theorem}

\begin{proof}
We use the real estimate only on the permanent columns.

\paragraph{Repair on the anchor columns.}
For \(u\) arbitrary let \(w=\mathcal B u\) and
\[
 f_*=\|w\|+d^{a_{\rm soft}/2}T^{-1/2}\|\sqrt h\,u\|.
\]
Define \(z=0\) on \(U^c\), \(z=u\) on \(U\setminus\mathcal J\),
and
\[
    z_i=u_i-\frac{w_i+(d_i-y_i)u_i}{d_i-\ii}
                        \qquad(i\in U\cap\mathcal J).
\]
The first line of \eqref{admit:y} controls this change by
\(\|w\|+\ct\sqrt T\|\sqrt h\,u\|\). On \(U^c\), the norms of
both \(u\) and \(yu\) are at most \(\ct f_*\) by the second line.
Crucially, \(K_{\rm s}z=P_U K_{\rm s}P_U u\), since the repair
inside \(U\) changes only anchors and no strong edge crosses the
support. On repaired coordinates,
\[
 d_i z_i-y_iu_i=
     -\frac{d_i w_i}{d_i-\ii}
     -\frac{\ii(d_i-y_i)u_i}{d_i-\ii}.
\]
On permanent passive coordinates \(d_i=0\) and
\(|y_i|\le\ct\sqrt{T h_i}\).
Denote the optional bounded change on \(U^c\times U^c\) by
\(E_{\rm b}\), taking it to be zero otherwise. The exact difference is
\[
 \mathcal B_{\rm true}z-w
     =K_{\rm b}(z-u)+\diag(d_i)z-\diag(y_i)u-E_{\rm b}P_{U^c}u .
\]
In particular the strong hopping does not multiply \(z-u\) here.
The estimates above imply
\[
\begin{aligned}
 \|\diag(d_i)z-\diag(y_i)u\|
 &\le\|w\|+\ct\sqrt T\|\sqrt h\,u\|+\|P_{U^c}\diag(y_i)u\|
 \le\ct f_*,\\
 \|\mathcal B_{\rm true}z\|
 &\le\|w\|+\ct d\big(\|z-u\|+\|P_{U^c}u\|\big)+\ct f_* .
\end{aligned}
\]
Since all non-diagonal terms of \(\mathcal B\) are real symmetric,
we conclude that
\begin{equation}\label{admit:repair}
 \|z-u\|\le\ct f_*,\qquad
 \|\mathcal B_{\rm true}z\|\le\ct d f_*,\qquad
 \|\sqrt h\,u\|^2=-\Im\langle u,w\rangle\le\|u\|\|w\|.
\end{equation}
In particular the unbounded internal hoppings and the unbounded
anchor potentials do not enter the constants.

If \(\|u\|\le B(\|w\|+\|\sqrt h\,u\|)\) with \(B\ge1\),
then \eqref{admit:repair} and Young's inequality give
\[
 \|u\|\le B\|w\|+B\sqrt{\|u\|\|w\|}
 \le (B+B^2/2)\|w\|+\tfrac12\|u\|,
 \qquad \|u\|\le4B^2\|w\|.
\]
In (i) use
\eqref{peel:realbound}, taking
\(B=\ct d^{19+a_{\rm soft}/2}T^{-1/2}\).
In (ii) and (iii) use \eqref{admit:full}, taking
\(B=\ct d^{1+a_{\rm soft}/2}T^{-1/2-34d^{32}}
\le T^{-35d^{32}}\). In finite volume this proves invertibility
and the asserted norm bounds. In particular a retained height
\(\gtrsim T d^{-120}\) in (i) gives \(\|G\|\le d^{170}/T\).

For the good regions
\(\mathcal X=\mathcal X_\circ,\mathcal X_n(U)\) in (ii), (iii),
combine \eqref{admit:repair} with \eqref{admit:firstlocal} and
\eqref{admit:local}, respectively. We get
\[
 \|P_{\mathcal X}u\|\le B_{\mathcal X}(\|w\|+\|\sqrt h\,u\|),
 \qquad
 B_{\mathcal X_\circ}\le\theta^{-.6},\qquad
 B_{\mathcal X_n(U)}\le T^{-d^{3/2}/8}.
\]
When \(w\) is supported in \(\mathcal X\) the last inequality
of \eqref{admit:repair} holds with \(\|P_{\mathcal X}u\|\)
instead of \(\|u\|\). The same quadratic estimate then gives
\[
 \|P_{\mathcal X}GP_{\mathcal X}\|\le4B_{\mathcal X}^2,\qquad
 \|\sqrt h\,G P_{\mathcal X}\|^2\le\|P_{\mathcal X}GP_{\mathcal X}\|.
\]
The latter estimate holds for any \(\mathcal X\), as follows
also from \(\Im G=G^*hG\). By transposition
\(\|P_{\mathcal X}G\sqrt h\|=\|\sqrt h\,G P_{\mathcal X}\|\).
In particular
\[
 \Im Z=\sqrt h\,G^*hG\sqrt h=Z^*Z,\qquad
 \|Z\|^2=\|\Im Z\|\le\tfrac12(\|Z\|+\|Z^*\|)=\|Z\|.
\]
This proves contractivity without a positive lower bound on \(h\).

\paragraph{Exponential conjugation.}
For a function \(\varphi\) that is one-Lipschitz in \(r_{\mathcal X,U}\)
write \(D_\varphi=\diag(\exp(\alpha\varphi(x)))\), \(0<\alpha\le1\),
and \(Q=P_{\mathcal X}\). The perturbation
\(\Delta=D_\varphi\mathcal B D_\varphi^{-1}-\mathcal B\) satisfies
\[
 \Delta_{xy}=\mathcal B_{xy}
       \big(\exp(\alpha(\varphi(x)-\varphi(y)))-1\big),\qquad
 \Delta=Q\Delta Q,\qquad \|\Delta\|\le\ct d\alpha .
\]
Indeed the weight is constant on every installed strong edge and
on every graph edge with an endpoint outside \(\mathcal X\).
On the remaining edges the exponential difference has modulus at most
\(2\alpha\), and the same row and column sum bounds apply as before.
For \(\widetilde G=D_\varphi G D_\varphi^{-1}\) we have
\[
 \widetilde G=G-GQ\Delta Q\widetilde G,\qquad
 (\Id+QGQ\Delta)Q\widetilde G=QG .
\]
If \(\|\Delta\|\|QGQ\|\le1/2\), the second equation has inverse
norm at most two on \(\operatorname{ran} Q\). Substitution into the
first equation gives
\[
 \mathrm{e}^{\alpha\varphi}G \mathrm{e}^{-\alpha\varphi}
 =G-GP_{\mathcal X}\Delta(I+P_{\mathcal X}GP_{\mathcal X}\Delta)^{-1}
                                        P_{\mathcal X}G .
\]
Its norm is at most \(\|G\|+2\|\Delta\|\|G\|^2\).
Multiplying both sides by \(\sqrt h\) on both ends gives
\[
 \|\mathrm{e}^{\alpha\varphi}Z \mathrm{e}^{-\alpha\varphi}\|
       \le 1+2\|\Delta\|\|P_{\mathcal X}GP_{\mathcal X}\|\le2 .
\]

In (i), (ii) and (iii) use respectively
\[
 (\mathcal X,\alpha)=(\Lambda,10d^2T^{5/4}),\qquad
 (\mathcal X_\circ,10d^2\theta^{3/2}),\qquad
 (\mathcal X_n(U),T^{2d^{3/2}}).
\]
The smallness condition for the compressed inverse becomes
\[
 \|\Delta\|\|QGQ\|
 \le
 \begin{cases}
  \ct d^3 T^{5/4-1.1}=\ct d^3T^{.15},&\text{in (i)},\\
  \ct d^3\theta^{3/2-2(.6)}=\ct d^3\theta^{.3},&\text{in (ii)},\\
  \ct d\, T^{(2-1/4)d^{3/2}},&\text{in (iii)} .
 \end{cases}
\]
Each bound is \(o_d(1)\) uniformly over the specified layers.
The conjugated \(G\) has norm at most \(2T^{-1.1}\) in (i)
and \(T^{-3M}\) in the other cases.
Choose \(\varphi=r_{\mathcal X,U}(\cdot,y')\).
In (i) the metric dominates \eqref{peel:metric}, giving
\(r_{\mathcal X,U}(x,y')\ge s/(10d^2)\) for \(s\ge8d^2\).
For \(s<8d^2\) the inequalities follow from
\(\exp(T^{5/4}s)\le\exp(8d^{2-5A/4})<2\), the unweighted
bound on \(G\) and contractivity of \(Z\). In (ii) apply \eqref{admit:shortmetric}. In (iii) cut
any path at successive attainments of distance at least \(R_n'-2\)
from the last cut. The completed displacements are at most \(R_n'\)
and the remainder is shorter, so there are at least
\(\lfloor s/R_n'\rfloor\) completed segments. By \eqref{admit:path},
\[
 \alpha r_{\mathcal X,U}(x,y')\ge
  T^{2d^{3/2}}D_n'\lfloor s/R_n'\rfloor
      =T^{2d^{3/2}-d^2}\lfloor s/R_n'\rfloor.
\]
This proves all decay estimates.
\end{proof}

\subsection{Summable tails}

For the three cases of Theorem~\ref{admit:physical}, respectively, put
\begin{equation}\label{admit:decay}
 (R_{\rm phys},\gamma)=
 \begin{cases}
   (\lceil T^{-2}\rceil,T^3),\\
   (\lceil\theta^{-3}\rceil,\theta^4),\\
   (R_n',T^{11d^2}).
 \end{cases}
\end{equation}
For every fixed \(c_1>0\), consider absolute row and column sums of
\(|G|+|Z|\) at \(s>R_{\rm phys}\) with weight \(\exp(c_1\gamma s)\).
One may take the supremum separately for each entry over all
admitted states of the specified layer and stage. The respective
bounds are
\begin{equation}\label{admit:tails}
    \exp(-T^{-.7}),\qquad
    \exp(-\theta^{-1.4}),\qquad \exp(-T^{-3}).
\end{equation}
In (i) at cutoff \(T^{-3}\) one has \(\exp(-T^{-1.6})\).
In (ii) at cutoff \(\theta^{-4}\) one has \(\exp(-\theta^{-2})\).

Indeed, for (i) and (ii) write \(\xi=T^{5/4}\) and
\(\xi=\theta^{3/2}/2\), respectively. For any of the stated cutoffs
\(R'\) the sum without the inverse prefactor is bounded by
\[
 \sum_{j>R'}(2j+1)^d\exp(-(\xi-c_1\gamma)j)
      \le \mathrm{e}^{-\xi R'/3}(\ct d/\xi)^{d+1}.
\]
Indeed \(c_1\gamma\le\xi/2\) at large \(d\), and
\[
 \sup_{j\ge1}(2j+1)^d\mathrm e^{-\xi j/6}\le(\ct d/\xi)^d,\qquad
 \sum_{j>R'}\mathrm e^{-\xi j/3}
 \le\frac{\mathrm e^{-\xi R'/3}}{1-\mathrm e^{-\xi/3}}
 \le\frac{\ct}{\xi}\mathrm e^{-\xi R'/3}.
\]
At the two short cutoffs \(\xi R'\) is at least \(T^{-.75}\) or
\(\theta^{-1.5}/2\), respectively, and at the larger cutoffs
it is at least \(T^{-1.75}\) or \(\theta^{-2.5}/2\).
The logarithms of the prefactors, even after multiplying by
\(T^{-\ct_0 M}\) for a fixed \(\ct_0\), are
\(O_{\ct_0}(d^{35}\log(1/T))=o_d(T^{-.7})\).
In (iii) sum on \(j R_n'\le s<(j+1)R_n'\) for \(j\ge1\).
The spatial sum is at most
\[
 \sum_{j\ge1}(5(j+1)R_n')^d
     \exp\big(2c_1(j+1)T^{d^2}-jT^{2d^{3/2}-d^2}\big).
\]
With \(a_d=d^2-2d^{3/2}>4\), the logarithm of the \(j\)-th term
is bounded above by
\[
 \ct d^3\log(1/T)+d\log(j+1)+2c_1(j+1)T^{d^2}-jT^{-a_d}
                                  \le -jT^{-a_d}/2 .
\]
The sum is at most \(2\exp(-T^{-a_d}/2)\) for large \(d\).
This gives the claimed bound including the prefactor and
\(T^{-\ct_0M}\). At the common cutoff \(R_n'\) the first two
cases also give \(\exp(-T^{-3})\) for the weight
\(\exp(c_1 T^{11d^2}s)\), since \(\xi R_n'\ge T^{3/2-10d^2}/2\).
Use the same definition of \(R_n'\) at earlier layers.

For active endpoints write
\(A_i=\kappa_i(\kappa_i+2b)/k_i^2\), \(t_i=1-\mu_i^2\asymp T\).
In the ratio for a single endpoint the factor \(|k_i|^{-2}\)
cancels, giving
\[
 \frac{b|A_i|}{h_i}
  =\frac{|\kappa_i|\,|\kappa_i+2b|}{bt_i(-\Im\kappa_i)}
  \le\frac{\ct}{T}.
\]
Thus for the off-diagonal
\(W_{ij}=b\sqrt{A_i}\sqrt{A_j}G_{ij}\) and its two squares,
\begin{equation}\label{admit:active}
 |W_{ij}|\le\ct T^{-1}|Z_{ij}|,\qquad
 |\mathcal P_{ij}|=P_{ij}\le\ct T^{-1}|Z_{ij}|^2
 \quad(i\ne j),
\end{equation}
where the squares use the variance factor \(\sqrt{t_it_j}\).
The same tail estimates apply with zero extension off the active
set. In particular outside \(R_n'\) the entrywise supremum of \(P\)
can be summed with weight \(\exp(T^{10d^2+1}s)\) at cost at most
\(\exp(-T^{-1})\). In the last spatial sum the positive term
\(2c_1(j+1)T^{d^2}\) is then replaced by \(2(j+1)T\).
Only states with the asserted inverse hypotheses are included.
A trial performed before admission must supply its own justification
of invertibility, for example by a perturbation argument.

\begin{corollary}\label{admit:kernel}
Just before the first protection take \(T=\theta\) and assume
Theorem~\ref{admit:physical}(i) and \eqref{admit:active}.
Suppose \(\|P\|\le1\), \(\sup_j\|P\delta_j\|^2\le\ct\theta^{3/2}\),
and \(D'\) has at most \(\theta^{-1.25}\) points in every cube
of radius \(\theta^{-3}\). For any diagonal \(c'\le w\le1\),
\(c'>0\) fixed, we have
\[
 \|P P_{D'}\|+\|\Gamma_w(P)P_{D'}\|\le\ct_{c'}\theta^{.125},
 \qquad
 \Gamma_w(P)=\sqrt w\,(I-P(I-w))^{-1}P\sqrt w.
\]
\end{corollary}

\begin{proof}
The part at distances greater than \(\theta^{-3}\) has norm at most
\(\exp(-\theta^{-1.6})\) by the absolute row and column bounds.
For the remaining part put \(D'_i=D'\cap Q_{\theta^{-3}}(i)\).
By Cauchy--Schwarz, for a unit vector \(v\),
\[
\begin{aligned}
 \sum_i\left|\sum_{j\in D'_i}P_{ij}v_j\right|^2
 &\le\sum_i |D'_i|\sum_{j\in D'_i}|P_{ij}|^2|v_j|^2\\
 &\le\theta^{-1.25}\sum_{j\in D'}|v_j|^2\|P\delta_j\|^2
 \le\ct\theta^{1.5-1.25}=\ct\theta^{.25}.
\end{aligned}
\]
Since \(\|P(I-w)\|\le1-c'\) and \(\sqrt w\) commutes with
\(P_{D'}\), the second term is at most \(1/c'\) times the first.
\end{proof}

The count in this corollary applies, for example, to the first
groups in \eqref{admit:groups} after enlargement by any fixed number
of lattice steps \(r'\) with \(r'+2<.06 A_1\).
Indeed a cube enlarged by this radius meets at most one group,
and the enlargement costs at most \(\ct_{r'}d^{r'}\).
It also applies to an enlargement with at most
\(\ct(n+n^{200/199})\) points in a cube if \(n\) is the original
count in the cube with radius increased by \(8\theta^{-2}\).
For groups of size at most \(\theta^{-1.19}\) the resulting
count is at most
\(\ct(\theta^{-1.19}+\theta^{-1.19\cdot200/199})\le\theta^{-1.25}\).

\section{Local control of the permanent columns}\label{sec:historylift}

In passing from the physical equations to an equation on the anchors,
one encounters coefficients of order \(\lambda^{-1}\). A global
estimate of order \(T^{-M}\) for the inverse cannot control these
coefficients uniformly as \(T\downarrow0\) at fixed \(\lambda\).
We shall restrict a left inverse of the permanent columns to rows
away from recent additions. The estimate on these rows is independent
of both the layer and the period.
Write \(\Pi_U\) for coordinate projection onto \(U\), using either
restriction or extension by zero as determined by the spaces. For a
matrix \(M\), \(\|M\|_{\rm rc}\) denotes the maximum of the absolute
row and column sums. The symbol \(C(d)\) may depend on all fixed
parameters and on \(d\), uniformly in the period, the terminal layer,
the contrast and the current time.

\subsection{The history sets}\label{lift:sets}
\paragraph{Scale hierarchy guide.}
Use the heights of Section~\ref{sec:admit}, continuing the list for
indexing even beyond the terminal time. Write
\[
 \widehat u_j=\log(1/\theta_j),\qquad
 \ell_0=1,\qquad \ell_j=2^{\lceil2\log_2(1/\theta_j)\rceil},
 \qquad \nu_j=\theta_j^{-1.19}.
\]
In particular \(A_1\log d\le \widehat u_1\le A_1\log d+\log(4/3)\)
and \(d^4\widehat u_j\le \widehat u_{j+1}\le d^4\widehat u_j+\log(4/3)\).
The length \(\ell_j\) is dyadic and satisfies
\(\theta_j^{-2}\le\ell_j<2\theta_j^{-2}\).
In particular \(\nu_j/\ell_j\le\theta_j^{.81}\). It is the ratio
to the length that will control the amount of a path spent near
the added sites. No bound on the mass of a kernel on these sites
follows from this ratio alone.

Fix one time. Write \(U\) for the current permanent set. Partition
it into an initial part \(U^{[0]}\) and additions at levels \(1,\ldots,n_{\rm hist}\).
Write \(U^{[j]}\) for the union through level \(j\), \(U^{[n_{\rm hist}]}=U\).
The ordering of the parts is as follows.
\begin{itemize}
\item Include in \(U^{[0]}\) all initial permanent columns and
ordinary installations at \(T>\theta_2\).
\item Level \(j\ge1\) includes the installations by protection at
\(\theta_j\) and the ordinary installations at
\(\theta_{j+2}< T\le\theta_{j+1}\). In particular ordinary
installations in the interval indexed by \(j+1\) are included at
level \(j\).
\end{itemize}
Only installations already made are used. These sets at a fixed time
need not be successive states of the process. Each component of
strong edges is included as a unit when installed.

Let \(\mathcal A_j\supseteq U^{[j]}\setminus U^{[j-1]}\) be the recorded
locations at that level, allowing additional locations. Use the
following enlargements, in which \(Q_s\) denotes a coordinate cube
of radius \(s\) and \(B_s\) a lattice graph ball of radius \(s\).
\begin{equation}\label{lift:enlargement}
 \begin{gathered}
 H_{\rm hist}=5R+200,\qquad
 \rho_1=0,\qquad \rho_j=\lceil\theta_j^{-.0001/d}\rceil\quad(j\ge2),
 \qquad \mathcal W_j=B_{H_{\rm hist}}(Q_{\rho_j}(\mathcal A_j)),\\
 H_{\rm exc}=\bigcup_{j\ge1}Q_{\rho_j}(\mathcal A_j),\qquad
 X_\diamond=\Lambda\setminus\bigcup_{j\ge2}Q_{\rho_j}(\mathcal A_j).
 \end{gathered}
\end{equation}
Unreached levels have empty sets. We require
\begin{equation}\label{history:count}
 \sup_x|\mathcal W_j\cap Q_{4\ell_j}(x)|\le\nu_j,\qquad
 \mathcal W=\bigcup_j\mathcal W_j .
\end{equation}
In particular the same counts hold for \(\mathcal A_j\).
Only the later levels are removed in \(X_\diamond\).

\begin{lemma}[Volume cost of the enlargements]\label{lift:volume}
At \(s=\theta_j\) the enlargement in \eqref{lift:enlargement}
of one site has at most \(s^{-.0005}\) sites. The enlargement
\(\mathcal W_j^0\) of the groups in \eqref{admit:groups} satisfies
\begin{equation}\label{lift:protection}
  \sup_x|\mathcal W_j^0\cap Q_{4L^-+4\ell_j}(x)|\le s^{-1.186}
\end{equation}
if \(L^-\le2s^{-3}\) for \(j=1\) and \(L^-\le2s^{-10d^2}\) later.
An ordinary addition at \(\theta_{j+2}<T
\le\theta_{j+1}\) with at most \(\ct d^{402}+T^{-\beta}\)
sites in \(Q_{T_0^{-3}+2+R_n^{\rm mark}}(\alpha)\), \(T=T_n\),
has enlargement of size at most \(s^{-.001}\) contained in
\(Q_{\ell_j/2}(\alpha)\). Thus \eqref{history:count} holds if
there are at most \(\lfloor s^{-1.18}\rfloor\) approved ordinary
centers in the \(10\ell_j\)-enlargement of each aligned
\(\ell_j\)-box at this level.
\end{lemma}

\begin{proof}
The fixed ball has at most \(\ct_R d^{5R+200}\le s^{-.0002}\)
sites because \(.0002A_1>5R+200\). At the first level the cube is
a singleton. For \(j\ge2\) we have
\[
 (2\rho_j+1)^d\le 5^d s^{-.0001}
 \le s^{-.0002},\qquad
 d\log5\le .0001d^4\widehat u_1\le.0001\widehat u_j .
\]
Thus \(|B_{H_{\rm hist}}(Q_{\rho_j}(x))|\le s^{-.0004}
\le s^{-.0005}\). Any group contributing to the left side of
\eqref{lift:protection} meets the cube about \(x\) of radius
\(4L^-+4\ell_j+\rho_j+H_{\rm hist}\). Twice this radius is
\(O(s^{-3})\) at the first level and \(O(s^{-10d^2})\) later.
In either case it is less than \(\Delta_j\). Hence at most one
group contributes, with at most
\(\ct s^{-1.185}s^{-.0005}\le s^{-1.186}\) sites.

For an ordinary addition,
\[
\begin{aligned}
 \log(1/T)&\le\widehat u_{j+2}\le
 d^8\widehat u_j+(d^4+1)\log(4/3)\le2d^8\widehat u_j,\\
 T^{-\beta}&\le s^{-2d^{-92}},\qquad
 R_n^{\rm mark}\le T^{-\beta/d}\le s^{-2d^{-93}},\\
 s^{-.0005}(\ct d^{402}+T^{-\beta})
 &\le s^{-.0005}(\ct s^{-402/A_1}+s^{-2d^{-92}})\le s^{-.001}.
\end{aligned}
\]
The ratio of \(T_0^{-3}+2+R_n^{\rm mark}+\rho_j+H_{\rm hist}\)
to \(\ell_j\) is bounded by
\[
 \ct_R\big(s^{2-3A/A_1}+s^{2-2d^{-93}}+s^{2-.0001/d}\big)
 =o_d(1).
\]
Thus a center contributing to \(Q_{4\ell_j}(x)\) is within
\(4\ell_j+\ell_j/2\) of \(x\), in particular in the stated
enlargement of its aligned box. The count is bounded by
\[
 s^{-1.186}+s^{-1.18}s^{-.001}
 =s^{-1.19}(s^{.004}+s^{.009})\le s^{-1.19}.
\]
\end{proof}

\subsection{Bounds for each prefix of columns}

Write \(\mathcal B\) for the current matrix in the coordinates
\eqref{peel:coordinates}, with numerical potential \(y\) on
anchors and the prescribed modifications on postponed blocks.
Use \(h=-\Im\mathcal B\), diagonal and nonnegative. On the
permanent set only anchor diagonals may differ from their true
values, with
\begin{equation}\label{lift:deviation}
      |y_i-d_i|^2/(1+d_i^2)\le\ct T h_i
                      \qquad(i\in U\cap\mathcal J).
\end{equation}
Let \(K_{\rm cur}\) be the matrix with all anchor potentials
removed and with the current passive modifications. In particular
its anchor columns have absolute row and column sums \(O(d)\).
All edges have lattice length at most three. Apart from strong
edges the absolute off-diagonal row and column sums are at most
\(S_0=d^2\). We assume that strong components in \(U^{[0]}\) have
intrinsic diameter at most \(L_{\rm comp}=d^2\), as in the initial component
rule. No diameter bound is imposed on components installed later.

Suppose the real test \eqref{peel:realbound} holds on \(U^{[0]}\).
This includes ordinary installations in the interval
\(\theta_2<T\le \theta_1\) by Corollaries~\ref{peel:history}
and~\ref{admit:earlyextra} with their initial exclusions and
additional short count.
For each \(j\ge1\) assume the real support estimate
\[
 \|z\|\le \exp(d^{42}\widehat u_j)\|\mathcal B_{\rm true}z\|
                         \qquad(\supp z\subseteq U^{[j]}).
\]
For example, \eqref{admit:full} at the latest installation in
\(U^{[j]}\) gives this estimate. Indeed all the columns in this
prefix are contained in the permanent set at that time, when
\(T\ge\theta_{j+2}\), and
\[
 34d^{32}\log(1/T)\le34d^{32}\widehat u_{j+2}
 \le68d^{40}\widehat u_j\le d^{42}\widehat u_j.
\]
An earlier bound on a larger support can always be restricted to
the prefix because the true columns stay fixed. If the last
installation precedes the first protection, the thin estimate
suffices.

\begin{lemma}\label{lift:prefix}
Under these hypotheses,
\begin{equation}\label{lift:prefixbound}
 \|v\|\le a_j\|\mathcal Bv\|\quad(\supp v\subseteq U^{[j]}),
 \qquad a_0=d^{40},\qquad a_j=\exp(d^{43}\widehat u_j)\quad(j\ge1).
\end{equation}
\end{lemma}
\begin{proof}
Write \(w=\mathcal Bv\) and \(I_j=U^{[j]}\cap\mathcal J\).
Correct only the coordinates in \(I_j\) by defining
\[
 z_i-v_i=-\frac{w_i+(d_i-y_i)v_i}{d_i-\ii}
       \quad(i\in I_j),\qquad z_i=v_i\quad(i\notin I_j).
\]
By \eqref{lift:deviation},
\[
 \|z-v\|\le\|w\|+
    \left(\sum_{i\in I_j}\frac{|d_i-y_i|^2}{1+d_i^2}|v_i|^2\right)^{1/2}
 \le\|w\|+\ct\sqrt T\|\sqrt h\,v\|.
\]
The passive modifications act on no column of \(U^{[j]}\).
Since \(d_i(z_i-v_i)+(d_i-y_i)v_i=-w_i+\ii(z_i-v_i)\) on \(I_j\),
we obtain
\[
\begin{aligned}
 \mathcal B_{\rm true}z-w
    &=K_{\rm cur}(z-v)+\diag(d_i)z-\diag_{\mathcal J}(y_i)v\\
    &=(K_{\rm cur}+\ii\Id)(z-v)-\Pi_{I_j}w,\\
 \|\mathcal B_{\rm true}z\|&\le\|w\|+\ct d\|z-v\|.
\end{aligned}
\]
Here the diagonal on \(\mathcal J\) is extended by zero. Only the
anchor columns of \(K_{\rm cur}\) enter the last estimate.
If the real estimate has constant \(a\ge1\), then
\[
\begin{aligned}
 \|v\|&\le\|z-v\|+a\|\mathcal B_{\rm true}z\|
    \le \ct da\big(\|w\|+\|\sqrt h\,v\|\big),\\
 \|\sqrt h\,v\|^2&=-\Im\langle v,w\rangle\le\|v\|\|w\|.
\end{aligned}
\]
The quadratic estimate used after \eqref{admit:repair} now gives
\(\|v\|\le\ct d^2a^2\|w\|\). At \(j=0\) the coefficient is at most
\(\ct d^{38}\le d^{40}\). At \(j\ge1\) its logarithm is bounded by
\(\log(\ct d^2)+2d^{42}\widehat u_j\le d^{43}\widehat u_j\).
\end{proof}

\subsection{A weighted rectangular inverse}

Write \(\mathsf R=\mathcal B_{:,U}\) for the permanent columns,
and \(\mathsf R^+=(\mathsf R^*\mathsf R)^{-1}\mathsf R^*\),
mapping vectors on \(\Lambda\) to vectors on \(U\). We identify
the latter with their zero extensions when applying a spatial
weight or projection, and use their restrictions when applying
\(\mathsf R\). Take the zero operator for empty \(U\).
\begin{proposition}\label{lift:inverse}
Under \eqref{history:count} and \eqref{lift:prefixbound}, with
the edge hypotheses above, for any Hilbert space \(\mathscr H\),
\begin{equation}\label{lift:norm}
 \|\Pi_{X_\diamond}\mathsf R^+\|_{2\to2}+
 \|\Pi_{X_\diamond}\mathsf R^+\|_{\ell^\infty(\mathscr H)
                       \to\ell^\infty(\mathscr H)}\le C(d).
\end{equation}
One can take \(C(d)\le \exp(d^{50})\) for all sufficiently large \(d\).
\end{proposition}

\begin{proof}
We first use larger auxiliary exclusions at the first level and
smaller ones later. Put
\[
 b_1=\lceil d^{260}\widehat u_1\rceil,\qquad
 b_j=\lceil\theta_{j-1}^{-3/2}\rceil\quad(j\ge2),\qquad
 D_j=Q_{b_j}(\mathcal A_j),\qquad X^{[i]}=\Lambda\setminus
                                    \bigcup_{j\le i}D_j .
\]
Here \(X^{[0]}=\Lambda\). For distance \(r_i\) use all pairs of
distinct sites of graph distance at most three as edges. An edge
costs one if both ends are in \(X^{[i]}\) and it is not a strong
edge of \(U^{[0]}\). Every other edge costs zero. Minimize cost,
then minimize the number of edges among the minimizing paths.

\paragraph{Length of the paths.}
If a subpath has \(n\) edges and cost \(t\), and \(h'\le i\) is
the highest index of an auxiliary set met along it, then
\begin{equation}\label{lift:path}
 n\le \ct(L_{\rm comp}+1)\big(t+1+\theta_{h'}^{-1.21}\big).
\end{equation}
Omit the last term if no set is met. Indeed a subpath minimizes
both quantities in the same order. Between its first and last
visits to a particular \(Q_{b_j}(z)\), \(z\in\mathcal A_j\),
there are at most \(2d b_j\) edges. The two sites can be joined
inside that cube for zero cost with this many unit steps.
A segment with at most \(\lfloor\ell_j/3\rfloor\) edges stays
within \(\ell_j\) of its start \(y\). The center \(z\) of any
level-\(j\) cube encountered there satisfies
\[
 d_\infty(z,y)\le b_j+\ell_j\le4\ell_j,\qquad
 z\in\mathcal A_j\subseteq\mathcal W_j .
\]
By \eqref{history:count} there are at most \(\nu_j\) choices
per segment. The number of different cubes met on the subpath
is therefore at most
\((1+n/\lfloor\ell_j/3\rfloor)\nu_j\le\ct(1+n/\ell_j)\nu_j\).
Delete the edges incident to these cubes and the \(t\) paid
edges. Each remaining run is in a single strong component of
\(U^{[0]}\) and has at most \(L_{\rm comp}\) edges. Thus
\[
 n\le \ct(L_{\rm comp}+1)\left(t+1+
    \sum_{j\le h'}(2d b_j+2)\nu_j(1+n/\ell_j)\right).
\]
At level one \(\log(2d b_1+2)\le .02\widehat u_1\) follows
from \(A_1\) fixed and sufficiently large. At all later levels
\[
 \log(2d b_j+2)
 \le \log(6d)+1.5\widehat u_{j-1}
 \le\log(6d)+1.5d^{-4}\widehat u_j\le .02\widehat u_j .
\]
Hence, using the geometric grid in both directions,
\[
\begin{aligned}
 \sum_{j\le h'}(2d b_j+2)\nu_j
 &\le\sum_{j\le h'}\theta_j^{-1.21}
 \le \theta_{h'}^{-1.21}/(1-q^{1.21}),\\
 (L_{\rm comp}+1)\sum_{j\le h'}(2d b_j+2)\nu_j/\ell_j
 &\le(d^2+1)\sum_{j\ge1}\theta_j^{.79}
 \le(d^2+1)\theta_1^{.79}/(1-q^{.79})=o_d(1).
\end{aligned}
\]
The last line absorbs the term proportional to \(n\), proving
\eqref{lift:path}. In particular, for an absolute \(c_*>0\),
\[
 r_{j-1}(x,\mathcal A_j)\ge D_j^*:=c_* b_j/(L_{\rm comp}+1)
                                               \qquad(x\in X^{[j]}).
\]
Such a path requires at least \(b_j/3\) edges, and for \(j\ge2\)
we have \((L_{\rm comp}+1)\theta_{j-1}^{-1.21}=o_d(b_j)\).

\paragraph{Successive cutoffs.}
For vectors supported on \(U^{[j]}\) we claim
\begin{equation}\label{lift:iterate}
 \|\Pi_{X^{[j]}}v\|\le K_j\|\mathcal Bv\|,\qquad
 K_j=a_0\prod_{i=1}^j(1+1/(100(i+1)^2))<2a_0 .
\end{equation}
The assertion for \(j=0\) is \eqref{lift:prefixbound}. Skip empty
additions if \(\mathcal A_j=\varnothing\). Otherwise take
\[
 \delta_j=d^{-88}(j+1)^{-2},\qquad
 \eta_j=e^{-\delta_jD_j^*},\qquad
 \psi(x)=\min(1,\eta_j e^{\delta_j r_{j-1}(x,\mathcal A_j)})-\eta_j .
\]
The cutoff equals \(1-\eta_j\) on \(X^{[j]}\) and \(\psi v\) is
supported on \(U^{[j-1]}\). All strong edges acting on \(v\) have
equal endpoint values of \(\psi\). Indeed the new components have
both endpoints in \(\mathcal A_j\), and earlier components lie
on edges of cost zero. On all other edges where \(\psi\) varies,
both endpoints are in \(X^{[j-1]}\) and
\(|\psi(x)-\psi(y)|\le2\delta_j(\psi(y)+\eta_j)\).
For \(Z=\|\Pi_{X^{[j-1]}}\psi v\|\), the row and column sum
bound applied to the commutator gives
\[
 \|[\mathcal B,\psi]v\|
 \le 2S_0\delta_j\|\Pi_{X^{[j-1]}}(\psi+\eta_j)v\|
 \le 2S_0\delta_j(Z+\eta_j a_j\|\mathcal Bv\|).
\]
Applying \eqref{lift:iterate} at level \(j-1\) to \(\psi v\) gives
\[
 Z\le K_{j-1}\big(\|\mathcal Bv\|+
             2S_0\delta_j(Z+\eta_j a_j\|\mathcal Bv\|)\big).
\]
For the required uniform bound \(\eta_j a_j\le\delta_j\),
it suffices that
\[
 \delta_j D_j^*
 \ge d^{43}\widehat u_j+88\log d+2\log(j+1).
\]
At \(j=1\) the left side is at least \(c d^{170}\widehat u_1\).
For \(j\ge2\), write \(u=\widehat u_{j-1}\).
Since \(j+1\le\ct u\) and \(\widehat u_j\le2d^4u\),
\[
 \frac{\delta_jD_j^*}{d^{43}\widehat u_j+88\log d+2\log(j+1)}
 \ge \frac{c\,d^{-90}\exp(1.5u)}{(j+1)^2 d^{47}u}
 \ge \frac{c\exp(1.5u)}{d^{137}u^3}.
\]
The right side increases for \(u\ge A_1\log d\) and diverges
already at that endpoint.
After absorption of the \(Z\) term, division by \(1-\eta_j\)
costs in total the factor
\[
 \frac{1+2S_0\delta_j\eta_j a_j}
 {(1-\eta_j)(1-2K_{j-1}S_0\delta_j)}
 \le 1+\frac1{100(j+1)^2}.
\]
Indeed \(\eta_j\le\delta_j\), \(2K_{j-1}S_0\delta_j
\le4d^{-46}(j+1)^{-2}\), and \(2S_0\delta_j\eta_j a_j
\le2d^{-174}(j+1)^{-4}\). The product bound follows from
\(1+x\le\exp(x)\) and \(\sum_{i\ge1}(i+1)^{-2}\le1\).
This proves \eqref{lift:iterate}.

\paragraph{Recovery of the first level.}
Set \(X=X^{[n_{\rm hist}]}\), \(r=r_{n_{\rm hist}}\). A component of zero-cost
edges meeting \(D_1\cap X_\diamond\) meets no \(D_j\) with
\(j\ge2\). Otherwise take a shortest zero-cost path to the union
of those \(D_j\), starting from a point of \(D_1\cap X_\diamond\).
Up to just before its first contact with \(D_j\) it has at most
\(\ct(L_{\rm comp}+1)(1+\theta_1^{-1.21})\) edges by
\eqref{lift:path}, but at least \((\rho_j-b_j)/3-1\).
This is impossible since
\(\rho_j\ge\exp(.0001d^3\widehat u_{j-1})\). Let \(\Omega\) be the
union of these components, empty if there is no first level.
Then \(U\cap\Omega\subseteq U^{[1]}\). Every crossing edge acting
on a vector supported on \(U\) is a bounded paid edge with both
ends in \(X\). Consequently, when there is a first level,
\[
 \|\Pi_\Omega v\|\le a_1\|\mathcal B\Pi_\Omega v\|
 \le a_1(\|\mathcal Bv\|+2S_0\|\Pi_Xv\|)
 \le a_1(1+4S_0a_0)\|\mathcal Bv\|.
\]
For \(j\ge2\) we have \(b_j<\rho_j\), so a point in
\(X_\diamond\setminus X\) must be in \(D_1\), and hence in \(\Omega\).
The prefix bound makes \(\mathsf R\) injective. Consequently
\(Q=\mathsf R\mathsf R^+\) is the orthogonal projection onto
\(\operatorname{ran}\mathsf R\), since \(Q^*=Q\), \(Q^2=Q\)
and \(Q\mathsf R=\mathsf R\). Taking \(v=\mathsf R^+f\) yields
\[
 \|\Pi_{X_\diamond}v\|
 \le\|\Pi_X v\|+\|\Pi_\Omega v\|
 \le\big(2a_0+a_1(1+4S_0a_0)\big)\|Qf\|.
\]
This proves the \(\ell^2\) estimate. If there are no additions,
\eqref{lift:prefixbound} alone suffices.

\paragraph{The row norm.}
Fix \(x\in X_\diamond\), set \(\alpha_0=d^{-88}\), and now
use \(\psi(z)=\exp(-\alpha_0 r(x,z))\). Then
\begin{equation}\label{lift:weight}
                         \sum_z\psi(z)^2\le\exp(d^{10}).
\end{equation}
Indeed a minimizing path from \(x\) of cost \(t\) meeting at
most the first level has length at most
\(\ct(L_{\rm comp}+1)(1+\theta_1^{-1.21})(1+t)\). If its highest level
is \(h'\ge2\), apply \eqref{lift:path} up to just before its first
visit to \(D_{h'}\). The lower bound \((\rho_{h'}-b_{h'})/3-1\)
for this length implies \(\rho_{h'}\le\ct(L_{\rm comp}+1)(1+t)\) by the
same scale separation. Since
\(\theta_{h'}^{-1.21}\le\rho_{h'}^{12100d}\), another application
of \eqref{lift:path} bounds the number \(N_x(t)\) of endpoints at cost \(t\), by counting
the lattice sites in a cube of radius three times the resulting
length bound. In the second case, and also in the first for sufficiently large \(d\)
since \(1.21\widehat u_1=O_{A_1}(\log d)\), we obtain
\[
\begin{aligned}
 N_x(t)
 &\le \left[\ct(d^2+1)\big(1+t+(\ct(d^2+1)(1+t))^{12100d}\big)\right]^d\\
 &\le \exp(d^4)(1+t)^{13000d^2}.
\end{aligned}
\] Taking \(b'=13000d^2\),
\[
\begin{aligned}
 \sum_z\psi(z)^2
 &=\sum_{t\ge0}N_x(t)\mathrm e^{-2\alpha_0t}\\
 &\le\frac{\exp(d^4)}{1-\mathrm e^{-\alpha_0}}
     \sup_{t\ge0}(1+t)^{b'}\mathrm e^{-\alpha_0t}\\
 &\le\frac{2}{\alpha_0}
   \exp\big(d^4+\alpha_0+b'\log(b'/\alpha_0)-b'\big)
 \le\exp(d^{10}).
\end{aligned}
\]
Here the supremum is taken over real \(t\ge0\) in the upper bound.

Let \(v=\mathsf R^+ f,\ r'=f-\mathsf Rv\), so
\(\mathsf R^*r'=0\). Put \(Z=\|\Pi_X\psi v\|_2\).
Use \(\psi\) also on the domain restricted to \(U\), and set
\(\mathsf E=\mathsf R\psi-\psi\mathsf R\).
The weight is constant along zero-cost edges, and on every paid
edge its ratio is in \([e^{-\alpha_0},e^{\alpha_0}]\). Hence
\[
 \mathsf R\psi v=\psi f-\psi r'+\mathsf Ev,\qquad
 \|\mathsf Ev\|,\ \|\psi^{-1}\mathsf E\psi v\|\le2\alpha_0 S_0 Z .
\]
By orthogonality,
\[
 |\langle\mathsf R\psi v,\psi r'\rangle|
 =|\langle\mathsf R\psi^2v-\mathsf E\psi v,r'\rangle|
 \le 2\alpha_0 S_0 Z\|\psi r'\| .
\]
In fact, taking the inner product of
\(\psi r'=\psi f+\mathsf Ev-\mathsf R\psi v\) with \(\psi r'\)
shows that
\[
 \|\psi r'\|^2\le
 \big(\|\psi f\|+\|\mathsf Ev\|+2\alpha_0S_0Z\big)\|\psi r'\|
 \le (\|\psi f\|+4\alpha_0S_0Z)\|\psi r'\| .
\]
It follows that
\[
 \|\psi r'\|\le\|\psi f\|+4\alpha_0 S_0 Z,\qquad
 Z\le2a_0\|\mathsf R\psi v\|
      \le2a_0(2\|\psi f\|+6\alpha_0 S_0 Z)
\]
by \eqref{lift:iterate}. Since \(12a_0\alpha_0S_0=12d^{-46}<1/2\), we obtain
\[
 Z\le8a_0\|\psi f\|,\qquad
 \|\psi\mathsf Rv\|\le\|\psi f\|+\|\psi r'\|
 \le(2+32a_0\alpha_0S_0)\|\psi f\|\le3\|\psi f\|.
\]
If \(x\in X\), this
already bounds \(\|v_x\|_{\mathscr H}\). Otherwise apply the
first-level recovery just to the component containing \(x\).
On that component \(\psi=1\), and at its neighbors
\(\psi\ge e^{-\alpha_0}\). This gives
\[
 \|v_x\|_{\mathscr H}\le
 a_1\big(\|\psi\mathsf Rv\|+2e^{\alpha_0}S_0 Z\big).
\]
All square norm estimates extend to Hilbert-valued rows by
summing over an orthonormal basis of the span of the input rows.
Finally \eqref{lift:weight} gives
\[
 \|\psi f\|\le
 \bigg(\sum_z\psi(z)^2\bigg)^{1/2}\sup_z\|f_z\|_{\mathscr H}
 \le\exp(d^{10}/2)\|f\|_{\ell^\infty(\mathscr H)} .
\]
Both terms of \eqref{lift:norm} therefore have sum at most
\(\exp(d^{50})\), since \(a_1=\exp(d^{43}\widehat u_1)
\le\exp(d^{44})\) and \(S_0a_0=d^{42}\).
\end{proof}

\subsection{Exact local equations at a finite barrier}

Let \(\mathcal Y\) consist of the known high sites outside
\(\mathcal J\) and put \(\mathcal L=\Lambda\setminus\mathcal Y\).
Thus \(\mathcal L\subseteq S\) includes every anchor, even one
installed high. Write \(\mathcal D_2\) for the two sites of each
intact low two-site candidate component and the two fixed sites of
each retained three-site component. Put
\(\mathcal P_{\rm low}=\mathcal L\setminus(\mathcal J\cup\mathcal D_2)\).
Require \(\mathcal Y\cup\mathcal D_2\subseteq U\), with the real
equations unchanged on these sites. Pending passive blocks in
\(\mathcal P_{\rm low}\) may have a modified diagonal and deleted internal
strong edges. Write
\[
 a_i=\mathcal U_1\delta_i\quad(i\in\mathcal J),\qquad
 \mathsf C=(a_i)_{i\in\mathcal J},\qquad
 L_2=(A_{\adj}^2-2d\,\Id)/\sigma,\quad \zeta=2d+\sigma e .
\]
We use zero extension for the physical vector
\(\xi=(\mathcal U_1 u)_{\mathcal L}\). Thus
\[
 \xi=\mathsf C u_{\mathcal J}+
       \Pi_{\mathcal P_{\rm low}}^{\trp}u_{\mathcal P_{\rm low}}
       +\Pi_{\mathcal D_2}^{\trp}u_{\mathcal D_2}.
\]
In particular a satellite leaf in an eligible triple carries
the value of its own coordinate minus the value on the anchor.

For index sets \(I,J'\) abbreviate
\(A_{IJ'}=(A_{\adj})_{I,J'}\). For \(w=\mathcal Bu\) one has
the identities
\begin{align}
 y_i u_i+a_i^\trp(e\Id-L_2)\xi
   &=w_i+a_i^\trp A_{\mathcal L\mathcal Y}w_{\mathcal Y}
                   +(\mathsf E_\lambda u_{\mathcal Y})_i
                            &&(i\in\mathcal J),\label{lift:row}\\
 u_{\mathcal D_2}
   &=(\zeta\Id-\lambda M_2)^{-1}
      \big(\sigma w_{\mathcal D_2}
       +A_{\mathcal D_2\mathcal Y}u_{\mathcal Y}
       -\zeta(\mathsf C u_{\mathcal J})_{\mathcal D_2}\big),
                       \label{lift:pair}
\end{align}
where \(M_2=A_{\mathcal D_2\mathcal D_2}\) is a sum of disjoint
two-site exchanges. Here and below \(a_i\) and \(\mathsf C\)
in restricted formulas have their site indices restricted to
\(\mathcal L\). Explicitly
\begin{equation}\label{lift:tailmatrix}
 \mathsf E_\lambda=\frac{1}{\lambda\sigma}\mathsf C^\trp
    A_{\mathcal L\mathcal Y}
           (A_{\mathcal Y\mathcal Y}-\zeta\Id/\lambda),
 \qquad
 \|\mathsf E_\lambda\|_{\rm rc}\le d^3/\lambda,\qquad
 \|(\zeta\Id-\lambda M_2)^{-1}\|_{\rm rc}\le 2/\lambda .
\end{equation}
Indeed \(A_{\mathcal L\mathcal L}a_i=0\) by the singleton and
triple rules. The original anchor row, before combining it with
the high equations, reads
\[
  w_i=y_i u_i+\sigma^{-1}
             a_i^\trp(\zeta\xi-A_{\mathcal L\mathcal Y}u_{\mathcal Y}).
\]
Substitute
\[
 u_{\mathcal Y}=\sigma w_{\mathcal Y}
        +A_{\mathcal Y\mathcal L}\xi
        +\lambda^{-1}(A_{\mathcal Y\mathcal Y}-\zeta\Id/\lambda)
                                                u_{\mathcal Y}.
\]
On \(\mathcal L\) the two-step term is exactly the required one,
since
\[
 a_i^\trp A_{\mathcal L\mathcal Y}A_{\mathcal Y\mathcal L}
 =a_i^\trp\big((A_{\adj}^2)_{\mathcal L\mathcal L}
                 -A_{\mathcal L\mathcal L}^2\big)
 =a_i^\trp(A_{\adj}^2)_{\mathcal L\mathcal L}.
\]
Consequently
\[
\begin{aligned}
 w_i-y_iu_i
 &=\sigma^{-1}a_i^\trp(\zeta\Id-A_{\adj}^2)\xi
 -a_i^\trp A_{\mathcal L\mathcal Y}w_{\mathcal Y}
 -(\mathsf E_\lambda u_{\mathcal Y})_i\\
 &=a_i^\trp(e\Id-L_2)\xi
 -a_i^\trp A_{\mathcal L\mathcal Y}w_{\mathcal Y}
 -(\mathsf E_\lambda u_{\mathcal Y})_i,
\end{aligned}
\]
which proves \eqref{lift:row}. The contribution of the strong edges to the part of \(\xi\)
in \(\operatorname{ran}\mathsf C\) vanishes by
\(A_{\mathcal L\mathcal L}\mathsf C=0\), and no edge in
\(A_{\mathcal L\mathcal L}\) joins a fixed pair to
\(\mathcal P_{\rm low}\). Hence
\[
 \sigma w_{\mathcal D_2}=
   \zeta\big(u_{\mathcal D_2}+(\mathsf C u_{\mathcal J})_{\mathcal D_2}\big)
   -\lambda M_2 u_{\mathcal D_2}
   -A_{\mathcal D_2\mathcal Y}u_{\mathcal Y}.
\]
This gives \eqref{lift:pair}. As \(M_2^2=\Id\) on the pair space,
\[
\begin{aligned}
 (\zeta\Id-\lambda M_2)^{-1}
 &=\frac{\zeta\Id+\lambda M_2}{\zeta^2-\lambda^2},\\
 \|(\zeta\Id-\lambda M_2)^{-1}\|_{\rm rc}
 &\le\frac{1}{\lambda-\zeta}\le\frac2\lambda,\\
 \|\mathsf E_\lambda\|_{\rm rc}
 &\le\frac{2(2d)(2d+\zeta/\lambda)}{\lambda\sigma}
 \le\frac{d^3}{\lambda}.
\end{aligned}
\]
The estimates use \(\zeta\le3d\) for large \(d\) and
\(\|\mathsf C\|_{\rm rc}\le2\). Each equation holds column by
column for matrix inputs.

\subsection{The errors in a directed cut}

Use an active set \(J\subseteq\mathcal J\setminus U\), and let
\(G=\mathcal B^{-1}\), \(g_{\rm row}=G\sqrt h\). Suppose that on \(J\)
the cavities are in a fixed compact subset of the lower half-plane
and \(G_{ii}=1/(\kappa_i+y_i)\). Put
\(\mathcal D_0=\Lambda\setminus U\). Use \(y_i\) on postponed
passive sites for the auxiliary diagonal increment there. Assume
\begin{equation}\label{lift:damping}
     h_i\ge cT(1+|y_i|^2)/D_{\rm damp}\quad(i\in\mathcal D_0),
       \qquad 1\le D_{\rm damp}\le d^{120}.
\end{equation}
We require \(\|\mathcal B_{:,\mathcal D_0}
 -(\diag y)_{:,\mathcal D_0}\|_{\rm rc}\le d^2\), as follows
from the removal of strong edges on postponed blocks.
For \(F\subseteq J\), let \(\Pi=\Pi_F\) act as a diagonal
projection. Put
\[
 W'=[G,\Pi]\sqrt h,\qquad
 L'=[\mathcal B,\Pi]g_{\rm row},\qquad
 \mathscr E_F=\sum_{i\in F,\ j\notin F}
                            h_i h_j |G_{ij}|^2/T.
\]
Using \(\mathcal B G=\Id\) and \(\Pi\sqrt h=\sqrt h\,\Pi\) gives
\[
 \mathcal B W'=\Pi\sqrt h-\mathcal B\Pi G\sqrt h
 =(\Pi\mathcal B-\mathcal B\Pi)G\sqrt h=-L'.
\]
The following bound on the input is uniform in \(F\),
\begin{equation}\label{lift:input}
        \|L'\|_{\ell^\infty(\ell^2)}\le \ct d^2 .
\end{equation}
For rows outside \(F\) use only columns of \(\mathcal B\) in
\(F\), the anchor column bound and
\(\|(g_{\rm row})_{i,:}\|^2=\Im G_{ii}\le\ct\) there on \(F\).
For rows in \(F\) use
\[
       L'=\mathcal B\Pi g_{\rm row}-\Pi\sqrt h .
\]
In row \(i\in F\) the Ward identity separates the diagonal
contribution,
\[
 \sum_{j\ne i}h_j|G_{ij}|^2
 =\Im G_{ii}-h_i|G_{ii}|^2
 =(-\Im\kappa_i)|G_{ii}|^2.
\]
The diagonal term of \(\mathcal B\Pi g_{\rm row}\) after the
subtraction of \(\sqrt h\) equals
\((K_{ii}+y_i)(g_{\rm row})_{i,:}-\sqrt{h_i}\delta_i^\trp\).
Its \(i\)-th entry is
\(\sqrt{h_i}(K_{ii}-\kappa_i)G_{ii}\). Thus its squared norm is
\[
 h_i|(K_{ii}-\kappa_i)G_{ii}|^2+
       |K_{ii}+y_i|^2(-\Im\kappa_i)|G_{ii}|^2\le\ct d^2 ,
\]
by the Ward identity, \(|G_{ii}|\le\ct/(1+|y_i|)\) and
\(|K_{ii}|\le\ct d\). The other terms use the same anchor
bound. This proves \eqref{lift:input} without requiring bounds
on the individual rows of \(G\sqrt h\) at frozen sites.

Since \(G^\trp=G\), the two orientations of the cut have equal
weight. Indeed
\[
\begin{aligned}
 \|\sqrt h\,W'\|_{\HS}^2
 &=\sum_{i,j}h_i h_j|G_{ij}|^2
         |\ind_F(j)-\ind_F(i)|^2=2T\mathscr E_F,\\
 \sum_{i\in\mathcal D_0}(1+|y_i|^2)\|W'_{i,:}\|^2
 &\le\frac{D_{\rm damp}}{cT}\|\sqrt h\,W'\|_{\HS}^2
 =\frac{2D_{\rm damp}}c\mathscr E_F .
\end{aligned}
\]
In particular
\begin{equation}\label{lift:comm}
 \|W'_{\mathcal D_0,:}\|_{\HS}+
 \|(\diag y\,W')_{\mathcal D_0,:}\|_{\HS}
          \le\ct\sqrt{D_{\rm damp}\mathscr E_F}.
\end{equation}
As \(\mathsf R^+\mathsf R=\Id\) on the permanent columns,
\[
\begin{aligned}
 \mathsf R W'_{U,:}
   &=-L'-\mathcal B_{:,\mathcal D_0}W'_{\mathcal D_0,:},\\
 W'_{U,:}&=-\mathsf R^+L'
           -\mathsf R^+\mathcal B_{:,\mathcal D_0}W'_{\mathcal D_0,:}.
\end{aligned}
\]
Restricting to \(X_\diamond\), the first term has maximum row
norm at most \(C(d)\) by \eqref{lift:norm} and \eqref{lift:input}.
For the second term we must keep the diagonal increment separate.
By \eqref{lift:norm} and \eqref{lift:comm} its Hilbert--Schmidt
norm on \(X_\diamond\) is at most
\[
 C(d)\left(d^2\|W'_{\mathcal D_0,:}\|_{\HS}
             +\|(\diag y\,W')_{\mathcal D_0,:}\|_{\HS}\right)
 \le \ct C(d)(1+d^2)\sqrt{D_{\rm damp}\mathscr E_F}.
\]
Here \(D_{\rm damp}\le d^{120}\) and polynomial factors in \(d\)
can be included in \(C(d)\). Since
\(g_{\rm row}\Pi=W'+\Pi g_{\rm row}\) and the latter summand has
bounded row norm, for every \(V\subseteq X_\diamond\),
\begin{equation}\label{lift:tested}
 \|\Pi_V g_{\rm row}\Pi\|_{\HS}\le
           C(d)\big(\sqrt{|V|}+\sqrt{\mathscr E_F}\big).
\end{equation}

To state the application put
\[
 B^\flat=\mathsf C^\trp(e\Id-L_2)\mathsf C+\diag_{\mathcal J}y,
 \qquad R^\flat=\mathsf C^\trp(e\Id-L_2)\Pi_{\mathcal P_{\rm low}}^{\trp},
 \qquad Q^\flat=\mathsf C^\trp(e\Id-L_2)\Pi_{\mathcal D_2}^{\trp}.
\]
These are the leading anchor, passive and pair blocks. On a row
\(i\in\mathcal J\), the physical sites used before grouping
leaves in the input are within distance four of \(i\). The
resulting range in the anchor indices can be as large as six.

\begin{corollary}\label{lift:finite}
Let \(X'\subset F\). Consider a matrix \(\mathsf P\) with rows
in \(X'\), columns in \(\mathcal J\), range at most six, absolute
row and column sums at most \(d^5\), and \(\mathsf P R^\flat=0\).
Require \(B_{20}(X')\subseteq X_\diamond\). Put
\[
 \mathcal R=\mathsf P\big(B^\flat(g_{\rm row})_{\mathcal J,:}
                                  -(\sqrt h)_{\mathcal J,:}\big).
\]
At an initial state with the same relevant blocks, real equations
on \(\mathcal Y\cup\mathcal D_2\) and
\(\|G^0\|\le2T_0^{-1.1}\), use the corresponding \(\mathcal R^0\).
For \(\lambda\ge\exp(d^{100})\),
\begin{equation}\label{lift:residual}
 \max_{x\in X'}\|\mathcal R^0_{x,:}\|_2\le d^{-2},\qquad
 \|\mathcal R\Pi\|_{\HS}\le\lambda^{-1/10}
                  \big(\sqrt{|X'|}+\sqrt{\mathscr E_F}\big).
\end{equation}
\end{corollary}

\begin{proof}
Use \(u=g_{\rm row}\Pi\), \(w=\sqrt h\,\Pi\) in
\eqref{lift:row}--\eqref{lift:pair}. The high and pair rows
of \(w\) vanish. Hence
\[
   \mathcal R\Pi=\mathsf P\big(
       \mathsf E_\lambda u_{\mathcal Y}-Q^\flat u_{\mathcal D_2}\big).
\]
Let \(D=(\zeta\Id-\lambda M_2)^{-1}\). Substituting
\eqref{lift:pair} gives \(\mathcal R\Pi=\mathsf Tu\), where, as a
map from the full lattice to \(X'\),
\[
 \mathsf T=\mathsf P\big(
    \mathsf E_\lambda\Pi_{\mathcal Y}
    -Q^\flat D A_{\mathcal D_2\mathcal Y}\Pi_{\mathcal Y}
    +\zeta Q^\flat D\Pi_{\mathcal D_2}\mathsf C\Pi_{\mathcal J}\big).
\]
The three terms before left multiplication have ranges at most
\(4\), \(4+1+1\), and \(4+1+2\), respectively. Thus
\(\mathsf T=\mathsf T\Pi_V\) with \(V=B_{20}(X')\), as its
range is at most \(6+4+1+2<14\). By \eqref{lift:tailmatrix},
\[
 \|\mathsf T\|_{\rm rc}
 \le d^5\left(\frac{d^3}{\lambda}
           +d^3\frac2\lambda(2d+2\zeta)\right)
 \le d^{15}/\lambda .
\]
We have \(V\subseteq X_\diamond\) by hypothesis and
\(|V|\le\ct d^{20}|X'|\). Since \(u=g_{\rm row}\Pi\),
\eqref{lift:tested} now yields
\[
\begin{aligned}
 \|\mathcal R\Pi\|_{\HS}
 &\le \|\mathsf T\|_{\rm rc}\|\Pi_V g_{\rm row}\Pi\|_{\HS}\\
 &\le \frac{\ct d^{25} C(d)}{\lambda}
             \big(\sqrt{|X'|}+\sqrt{\mathscr E_F}\big)
 \le \lambda^{-1/10}\big(\sqrt{|X'|}+\sqrt{\mathscr E_F}\big).
\end{aligned}
\]
Indeed \(\log(\ct d^{25} C(d))\le d^{51}\le (9/10)\log\lambda\)
by Proposition~\ref{lift:inverse} and the polynomial factors above.

At the initial time use \(u=G^0\sqrt{h^0}\), \(w=\sqrt{h^0}\)
without a right projection. The high and pair rows of \(w\) still
vanish, and the same identity gives \(\mathcal R^0=\mathsf Tu\).
Since \(\|u\|^2=\|\Im G^0\|\le2T_0^{-1.1}\),
\[
 \max_{x\in X'}\|\mathcal R^0_{x,:}\|_2\le\|\mathsf T\|\|u\|
 \le\sqrt2\,d^{15+.55A}\exp(-d^{100})\le d^{-2}.
\]
This proves the first inequality in \eqref{lift:residual}, the only
one using the fixed initial height. The second holds down to every
terminal scale with \(\lambda\) fixed.
\end{proof}

\section{A Nash inequality on the active sites}\label{sec:cut}

The degree of an active site includes its conductances to all
inactive sites. Consequently a path that leaves the active set
can contribute to a lower bound on the Dirichlet form. We first
count directed exits from a given set of active sites, allowing
for the loss of part of the set near earlier installations. We
then use the equations of the resolvent to estimate the mass of
the vertices omitted from this count. All arguments in this
section concern a fixed configuration.

\subsection{Closure of the two sparse sets under directed paths}

\paragraph{Scale hierarchy guide.}
Fix the partition of Section~\ref{cut:initial}, with
\[
 r=r_{\rm cut}=10^5,\qquad k=k_{\rm gr}=10^5,\qquad
 \alpha=1/20,\qquad R\ge100r .
\]
These numbers are fixed before \(d\) is chosen. The degrees of
the two-step graph have scale \(D=d^{7/10}\), and
\(\sigma\asymp\sqrt D\). The radii \(R,r\) govern two classes
of early exceptions. Later installations will be treated in
the aligned boxes of sides \(\ell_j\) of
Section~\ref{lift:sets}. We work at a height
\(T_m\le T\le T_0\), with \(J\subseteq\mathcal J\) the current
active set. The early exceptional sets \(\mathscr A,\mathscr D\)
may change with the state. We require the bounds
\begin{equation}\label{cut:counts}
 \sup_x|\mathscr A\cap B_{20R}(x)|\le d^{R/100},\qquad
 \sup_x|\mathscr D\cap B_{2r}(x)|\le d^{r/100}.
\end{equation}
and the exclusion
\begin{equation}\label{cut:exclude}
          J\cap(B_*\cup\mathcal L_{\mathrm{fr}})=\varnothing .
\end{equation}
We allow the addition of \(B_*^{\rm sp}\) to the first class
whenever the initial counts leave the margin in
\eqref{cut:sparsecolor}. These exclusions involve only the
choice of active equations. All uninstalled sites may retain
their damping.

Let \(S'\subseteq S\) consist of the sites satisfying the three
upper bounds in \ref{colors:local} on their own two-step
sphere, on each signed first step and on single-axis double
steps. Write \(A'\) for the adjacency matrix of the graph
on \(S'\) joining vertices at lattice distance two, extended by
zero to \(\Lambda\). Every path in \ref{colors:path} starting
at \(x\in S\setminus\mathfrak B\) lies in this graph, since
each of its vertices is within \(2\cdot74=148\) of \(x\).

For each choice of a block, forbidden axes and signs, fix a
measure as in \ref{colors:path} at every such \(x\). Start
with \(Z_A^0=B_{40}(\mathscr A)\) and
\(Z_D^0=B_{40}(\mathscr D)\). For each class separately,
adjoin to the current set \(Z'\) a point
\(x\in S\setminus(\mathfrak B\cup Z')\) whenever one of its
measures satisfies
\[
 \PP_{\rm path}\{\exists\,j\in\{1,\ldots,74\}:v_j\in Z'\}
 \ge 1/3 .
\]
This increasing procedure terminates on the finite torus.
For the resulting sets \(Z_A,Z_D\) write
\[
 Z=Z_A\cup Z_D,\qquad Y=\Lambda\setminus Z .
\]
We allow overlaps between the two classes. Taking these
closures leaves all entries of the matrix unchanged.

\begin{lemma}\label{cut:closure}
The final sets obey
\begin{equation}\label{cut:closed}
 \sup_x |Z_A\cap B_{8R}(x)|\le d^{R/50},\qquad
 \sup_x |Z_D\cap B_r(x)|\le d^{r/50}.
\end{equation}
For every \(x\in J\cap Y\), each block and each assignment of
signs therein, there is a path as in \ref{colors:path} entirely
in \(Y\), avoiding the axes of the arms of the source triple in
the first step when applicable.
\end{lemma}
\begin{proof}
For each fixed \(j\ge1\) we claim that
\begin{equation}\label{cut:walk}
 \sum_z (A'^j)_{xz}\le (10D)^j,\qquad
             \max_{x,z}(A'^j)_{xz}\le \ct_j D^{j/2}.
\end{equation}
The first inequality follows from the degree bound. To prove
the second, classify a closed walk of \(2j\) edges from \(x\)
by the changes in its distance from \(x\). An increase costs
at most \(10D\) choices. A decrease uses two unit steps on
the at most \(4j\) coordinates in the support of the current
displacement, so has cost \(O_j(1)\). For a step preserving
the distance, order the two unit steps with the decreasing step
first. Its axis and sign have \(O_j(1)\) choices, and the
second step has at most \(D^\alpha\) possible endpoints.
This includes a double step reversing the sign of one coordinate.
If there are \(h\) increases, there are \(h\) decreases. Hence
\[
 \begin{aligned}
 \max_z |(A'^j)_{xz}|^2
 &\le \sum_z |(A'^j)_{xz}|^2=(A'^{2j})_{xx}\\
 &\le \ct_j \sum_{h=0}^j D^{h+\alpha(2j-2h)}
 \le \ct'_j D^j ,
 \end{aligned}
\]
as \(2\alpha<1\).

Use \((s,n_0,n_1)=(R,20R,8R)\) for class \(A\) and
\((s,n_0,n_1)=(r,2r,r)\) for class \(D\). Denote the
corresponding exceptional set by \(E_\nu\).
Since \(B_{n_0+40}(x)\) is covered by the \(B_{n_0}(x+w)\)
with \(w\in B_{40}(0)\), \eqref{cut:counts} yields
\[
 |Z_\nu^0\cap B_{n_0}(x)|
 \le |B_{40}(0)|\,|E_\nu\cap B_{n_0+40}(x)|
 \le \ct_R d^{s/100+80}.
\]
At any intermediate stage, each point added earlier has a
witness measure for which the hitting probability of the
current set \(Z'\) is at least \(1/3\). For such a point,
\[
 \frac13
 \le\sum_{j=1}^{74}\sum_{z\in Z'}\PP_{\rm path}(v_j=z)
 \le C_*\sum_{j=1}^{74}D^{-.855j}(A'^j\ind_{Z'})(x).
\]
Here \eqref{colors:spread} bounds the probability of an endpoint,
and a reachable endpoint has \((A'^j)_{xz}\ge1\).
With \(K_j=3C_*D^{-.855j}A'^j\), this proves the pointwise
inequality
\[
 \ind_{Z'}\le\ind_{Z_\nu^0}+\sum_{j=1}^{74} K_j\ind_{Z'} .
\]

Suppose that a single addition first violates \eqref{cut:closed},
so that every \(B_{n_1}\) contains at most \(d^{s/50}+1\) points
of \(Z'\). Let \(a_*=\lfloor .086s\rfloor\). Expand the inequality
until reaching \(\ind_{Z_\nu^0}\) or a cumulative length of at
least \(a_*\). A product with lengths \(j_1,\ldots,j_b\) and
total length \(h\) equals \((3C_*)^bD^{-.855h}A'^h\).
All terms have \(h<a_*+74\), so their number and their scalar
prefactors \((3C_*)^b\) are bounded in terms of \(R,C_*\).
Writing \(U_{\rm end}\) and \(V_{\rm rem}\) for the sums ending at \(\ind_{Z_\nu^0}\)
and \(\ind_{Z'}\), respectively, gives
\[
 \begin{aligned}
 \ind_{Z'}&\le U_{\rm end}+V_{\rm rem},\qquad
 U_{\rm end}\le \ct_R\sum_{h<a_*}D^{-.855h}A'^h\ind_{Z_\nu^0},\\
 \|V_{\rm rem}\|_\infty
 &\le \ct_R\sum_{h=a_*}^{a_*+73}
 D^{-.855h+h/2}(d^{s/50}+1)\\
 &\le \ct'_R d^{-(.355)(.7)(.086s-1)+s/50}=o_d(1).
 \end{aligned}
\]
Indeed \(2(a_*+74)\le n_1\), and \((.355)(.7)(.086)=.021371\).
On \(Z'\) we therefore have \(U_{\rm end}\ge 1/2\).
Since \(n_1+2(a_*+74)\le n_0\), the column bound in
\eqref{cut:walk} now implies
\[
 \begin{aligned}
 |Z'\cap B_{n_1}(x)|
 &\le 2\sum_{y\in B_{n_1}(x)}U_{\rm end}(y)\\
 &\le \ct_R\sum_{h<a_*}D^{-.855h}(10D)^h
                 |Z_\nu^0\cap B_{n_0}(x)|\\
 &\le \ct'_R d^{(.145)(.7)(.086)s+s/100+80}<d^{s/50}.
 \end{aligned}
\]
The last exponent divided by \(s\) is at most
\(.008729+.01+.0008=.019529\). This contradicts the choice
of the addition. At any \(x\in J\cap Y\), \eqref{cut:exclude}
allows us to use the prescribed measure, choosing the two arm
axes as forbidden when \(x\) is a triple anchor. The probability
of meeting either closure is less than \(2/3\), proving the
path assertion.
\end{proof}

\subsection{Directed paths past the previous installations}

An arrow is a two-axis step from \(x\in J\cap Y\) to a singleton
in \(Y\). Its axes avoid the two arms of the source when \(x\)
is a triple anchor. Such an entry of \(K^\flat\) in
\eqref{cutrow:leading} is \(-2/\sigma\). For \(F_0\subset J\cap Y\)
let \(\partial_\to F_0\) denote the arrows to \(Y\setminus F_0\)
with both endpoints outside \(B_{5R+40}(H_{\rm exc})\).
An endpoint outside \(J\) is allowed. We first prove a count
using the larger obstacles \(\mathcal W_j\) of
\eqref{lift:enlargement} for the endpoints of the length \(74\)
paths. The intermediate points of those paths can be up to \(148\)
lattice steps from the starting point.

Use the boxes of Section~\ref{lift:sets} and write
\[
 b_j^{\mathrm{del}}=\theta_j^{-1.3},\qquad
 M_j=\ell_j/\ell_{j-1},\qquad
 M_*=\sum_{a=1}^{140}2^a\binom da .
\]
Then
\begin{equation}\label{history:scale}
 \ell_{j-1}^d\le\theta_j^{-.01},\qquad
 M_j>\theta_j^{-1.5},\qquad
                 \nu_j+M_* b_j^{\rm del}< M_j .
\end{equation}
For \(j\ge2\), the choice of the heights implies
\[
 \frac{d\log\ell_{j-1}}{\widehat u_j}
 \le\frac{d\log2}{\widehat u_j}+\frac{2}{d^3}
 \le\frac{\log2}{d^3 A_1\log d}+\frac2{d^3}<.01,
 \qquad
 M_j\ge\tfrac12\theta_j^{-2+2/d^4}.
\]
For \(j=1\) use \(\ell_0=1\). In particular, uniformly in \(j\),
\[
 \frac{\nu_j+M_* b_j^{\rm del}}{M_j}
 \le\theta_j^{.31}+\ct d^{140}\theta_j^{.2}
 \le d^{-.31A_1}+\ct d^{140-.2A_1}=o_d(1).
\]
Require the period \(N\) to be divisible by the largest reached
side \(\ell_{\max}\) and \(N/\ell_{\max}>140T_m^{-4}+2\).
Use the same origin at every level and write
\(V^{+h}=Q_h(V)\).

\begin{proposition}\label{history:cut}
Suppose \eqref{history:count} holds. There are monotone maps
\(\mathcal E_j\) depending only on the partitions and scales such
that, writing
\[
 \mathfrak X_j=\mathcal E_j(\mathcal W_j)\supseteq\mathcal W_j,\qquad
 \mathcal X_{\mathrm{hist}}=\bigcup_j\mathfrak X_j ,
\]
every \(F_0\subset J\cap Y,\ |F_0|\le T^{-4}\), \(T\ge T_m\)
satisfies
\begin{equation}\label{history:boundary}
 |\partial_\to F_0|\ge k|F_0\setminus\mathcal X_{\mathrm{hist}}|^{1-1/k}.
\end{equation}
For every region \(\Omega\), with
\(v=|\mathcal W_j\cap\Omega^{+4\ell_j}|\),
\begin{equation}\label{history:size}
 |\mathfrak X_j\cap\Omega|\le
          k\ell_{j-1}^d\big(v+201v^{200/199}\big).
\end{equation}
This is at most \(\theta_j^{-1.25}\) for \(v\le\nu_j\). An
addition changes only its own level's envelope and only inside
aligned full-dimensional \(\ell_j\)-boxes meeting the addition.
\end{proposition}

\begin{proof}
For a set \(D'\) in a product of \(u\ge2\) coordinate blocks,
denote the map deleting block \(I\) by \(\pi_{-I}\). We will use
\begin{equation}\label{history:projection}
                      |D'|^{u-1}\le\prod_I|\pi_{-I}D'| .
\end{equation}
For nonempty \(D'\), let \((\mathsf Z_1,\ldots,\mathsf Z_u)\)
be uniform on \(D'\), with entropy denoted by \(\mathsf H\).
The entropy chain rule and the monotonicity of conditional
entropy give
\[
 \begin{aligned}
 \sum_I\log|\pi_{-I}D'|
 &\ge \sum_I\sum_{i\ne I}\mathsf H
   (\mathsf Z_i\mid\mathsf Z_h,\ h<i,\ h\ne I)\\
 &\ge (u-1)\sum_{i=1}^u\mathsf H
   (\mathsf Z_i\mid\mathsf Z_h,\ h<i)
 =(u-1)\log|D'|.
 \end{aligned}
\]
Exponentiation gives \eqref{history:projection}, which also
holds for \(D'=\varnothing\).

\paragraph{Paths in nested boxes.}
An arc will mean a full path of Lemma~\ref{cut:closure},
regarded for now as one edge. Its displacement has precisely
\(140\) nonzero coordinates, all in one block, with unit
increments of prescribed signs. Fix a group \(G\) of axes and
work on a fiber of the projection \(\pi_{-G}\), so that all
coordinates off \(G\) are fixed. Only arcs in \(G\) are allowed.
Call each point of \(Y\setminus J\) a terminal. At each level
we retain certain vertices of \(Y\) as roots. In the intersection
of the fiber with an aligned box, every retained root must have
one of the following two certificates.
\begin{enumerate}[label=\textup{(\roman*)}]
\item It can reach a terminal within the box. The path may have
length zero.
\item For every block of this group and assignment of signs there
is a path staying inside the box up to its last arc and then
crossing to a retained root in a neighboring box. The vector
of changes in box coordinates is supported on that block, with
between one and \(140\) nonzero entries, each equal to the
prescribed sign on its axis.
\end{enumerate}
All vertices of these paths of arcs, including the endpoints,
must avoid \(\bigcup_{i\le j}\mathcal W_i\) at level \(j\).
At level zero the boxes are singletons. Every point of \(Y\)
is retained, since a terminal has certificate (i), and
Lemma~\ref{cut:closure} gives (ii) at each remaining point.

Pass from level \(j-1\) to level \(j\). There are \(M_j\) children
on each axis inside a parent box. Delete the children meeting
\(\mathcal W_j\) within this fiber. Keep the other roots provisionally.
For every preceding certificate of type (ii) choose one exit for
each prescription and treat it as an edge between child roots.
Steps into deleted children are blocked. Fix all these edges
internal to each parent. For a provisional root \(x\) let
\(\mathcal R(x)\) consist of the roots reachable by these internal
edges, including \(x\).

Retain \(x\) if \(\mathcal R(x)\) contains a root with the
preceding certificate (i). Otherwise test whether for each block
and prescription some root of \(\mathcal R(x)\) has the prescribed
exit to a currently retained root in another parent. Such a
crossing changes a nonempty subset of the child axes used by that
exit, each by one in the given direction, in parent coordinates.
More precisely, if the source child has coordinates \(c_a\)
and the prescribed signs are \(\varepsilon_a\), then for an exit
using axes \(I_0\) the displacement in parent coordinates is
\[
 \sum_{a\in I_0}\varepsilon_a\delta_a\,
 \ind_{\{c_a+\varepsilon_a\notin\{1,\ldots,M_j\}\}} .
\]
Here \(\delta_a\) denotes the unit vector on axis \(a\).
For each failure discard the start \(x\) and record a failing
block and prescription. Continue one discard at a time until
the two tests hold at every remaining root. A discarded start
is no longer eligible to receive an exit from another parent.
Its internal edges remain in place, so none of the sets
\(\mathcal R(x)\) changes. Finiteness ensures termination.
Concatenating the certified paths proves the two certificates for
the retained roots. Each constituent path in a child stays there
until its last arc, so it hits no deleted child on the way.

\paragraph{Counting the children containing discarded starts.}
Within each parent, write the child coordinates as a product of
copies of \(\{1,\ldots,M_j\}\), with the \(201\) blocks inherited
from the group. Write \(D'\) for the coordinates of deleted
children. For each block \(B\) let \(F_B\) be the child coordinates
occupied by the entire sets \(\mathcal R(x)\) of starts discarded
with witness \(B\) so far. Consider the first possible violation
of \(|\bigcup_B F_B|\le b_j^{\rm del}\), including the current
discard in this parent. All other parents still satisfy this bound.

From a root of such an \(\mathcal R(x)\), repeatedly follow
the preceding exits for the failing prescription. No member
has certificate (i). As long as an exit is internal and avoids
deletions, its target remains in \(\mathcal R(x)\), and the
quantity \(\sum_{a\in B}\varepsilon_a c_a\) increases by at least
one. Its range has length at most \(|B|(M_j-1)\). The path
therefore reaches either a deleted child or a neighboring parent.
In the latter case any undeleted target had already been discarded
when \(x\) failed. All coordinates off \(B\) are unchanged,
including on the crossing.

The cube of radius \(4\ell_j\) about any point of the parent
contains the parent and its neighbors. Since a deletion requires
a distinct point of \(\mathcal W_j\), at most \(\nu_j\)
children there are deleted in this fiber. A crossing changes
at most \(140\) axes in parent coordinates, giving at most
\(\sum_{a=1}^{140}2^a\binom da=M_*\) possible other parents.
By the first-violation assumption their discarded starts occupy
at most \(M_* b_j^{\rm del}\) children. Projection off \(B\)
now gives
\begin{equation}\label{history:transverse}
              |\pi_{-B}F_B|\le \nu_j+M_* b_j^{\rm del}< M_j .
\end{equation}

Fix coordinates \(z\) on \(B\), writing \(F_{B,z}\) and \(D'_z\)
for the corresponding sections on the complementary blocks.
For each other block \(I\),
\begin{equation}\label{history:section}
                      \pi_{-I}F_{B,z}\subseteq\pi_{-I}D'_z .
\end{equation}
To see this, fix a nonempty fiber of \(F_{B,z}\) varying
only \(I\). Projection off \(B\) is injective on it, so its
size is strictly less than \(M_j\) by \eqref{history:transverse}.
For each \(a\in I\) choose a value \(w_a\in\{1,\ldots,M_j\}\)
absent from the projection of the fiber on that axis. Among its
children choose \(c\) minimizing \(\sum_{a\in I}|c_a-w_a|\).
At a witnessing root of \(\mathcal R(x)\) in \(c\), use the
preceding certificate (ii) with
\(\varepsilon_a=\operatorname{sgn}(w_a-c_a)\) on \(I\).
For the child \(c'\) at the end of this exit,
\[
 c'_a\in[\min(c_a,w_a),\max(c_a,w_a)]\quad(a\in I),\qquad
 \sum_{a\in I}|c'_a-w_a|
 \le \sum_{a\in I}|c_a-w_a|-1 .
\]
Thus \(c'\) lies in the parent. If it were undeleted, the
corresponding root would be reachable from \(x\) in the same
fiber, contrary to minimality. This gives the desired deleted
child without changing any of the coordinates off \(I\).

Define
\[
                 C_{B,z}=\bigcap_{I\ne B}
                                  \pi_{-I}^{-1}(\pi_{-I}D'_z).
\]
By \eqref{history:section}, \(F_{B,z}\subseteq C_{B,z}\).
On the \(200\) remaining blocks, \eqref{history:projection} gives
\[
 |C_{B,z}|^{199}
 \le\prod_{I\ne B}|\pi_{-I}C_{B,z}|
 \le\prod_{I\ne B}|\pi_{-I}D'_z|
 \le |D'_z|^{200}.
\]
For each \(B\) the sections partition \(D'\). Consequently,
with \(p'=200/199\),
\[
 \begin{aligned}
 \left|\bigcup_B F_B\right|
 &\le \sum_{B,z}|D'_z|^{p'}
 \le\sum_B\Big(\sum_z|D'_z|\Big)^{p'}\\
 &\le201\nu_j^{p'}=201\theta_j^{-1.19p'}<b_j^{\rm del},
 \end{aligned}
\]
since \(1.19p'<1.20<1.3\). This rules out the first violation.

Fill each deleted child and all children whose coordinates on
some \(B\) equal \(z\) and whose complementary coordinates
lie in \(C_{B,z}\). Taking the union over parents, fibers and
groups defines \(\mathcal E_j\). The sets \(D'\) and
\(C_{B,z}\) use only the obstacles in the given parent, and
both increase with the obstacles. Thus \(\mathcal E_j\) is
monotone and has the claimed locality, independently of the
order of discards.

For fixed \(G\), index the fiber parents meeting \(\Omega\)
by \(a\), and let \(v_a\) be their respective counts of
deleted children. They are disjoint and contained in
\(\Omega^{+4\ell_j}\), so \(\sum_a v_a\le v\).
Every child has at most \(\ell_{j-1}^d\) sites. The resulting
contribution for this group is at most
\[
 \ell_{j-1}^d\sum_a (v_a+201v_a^{p'})
 \le \ell_{j-1}^d(v+201v^{p'}).
\]
Summing over \(G\) gives \eqref{history:size}. When \(v\le\nu_j\),
the right side of \eqref{history:size} is at most
\(202k\,\theta_j^{-.01-1.19p'}\le\theta_j^{-1.25}\)
by \eqref{history:scale}.

\paragraph{Counting actual arrows.}
Let \(E=F_0\setminus\mathcal X_{\rm hist}\).
For each group \(G\) and each fiber meeting \(E\), start
at a point of \(E\) in that fiber. It survived at every level,
since the filled children include all discarded starts.
Use a path to a terminal when one is certified. Otherwise take
successive positive exits in a fixed block. The sum of the top
box coordinates in that block increases by \(1,\ldots,140\)
per crossing, modulo \(N/\ell_{\max}\). Since
\[
 140|F_0|\le140T^{-4}\le140T_m^{-4}<N/\ell_{\max},
\]
the first \(|F_0|+1\) boxes are distinct if no terminal is
reached earlier. In either event the route leaves \(F_0\).
This argument includes the case of level zero alone.

Expand the arcs into their \(74\) constituent steps, stopping
at the first exit from \(F_0\). All sources before this exit
are active and all vertices lie in \(Y\). Each first step
avoids the arms of its source triple when present, and every
subsequent step within an arc starts at a singleton. An arc
starts outside \(\mathcal W\), so every vertex \(v\) on it
satisfies
\[
 \dist(v,H_{\rm exc})>H_{\rm hist}-148
       =5R+52>5R+40 .
\]
The exit is therefore counted by \(\partial_\to F_0\).
The ordered pair of its endpoints determines \(G\) by its
two changed axes, and determines the fiber by the unchanged
coordinates. No pair is counted twice. By the arithmetic and
geometric mean inequality and \eqref{history:projection},
\[
 |\partial_\to F_0|
 \ge\sum_G|\pi_{-G}E|
 \ge k\left(\prod_G|\pi_{-G}E|\right)^{1/k}
 \ge k|E|^{1-1/k}.
\]
\end{proof}

\subsection{Conductances and the cost of a directed cut}

We give the hypotheses on a current state and its initial
comparison. Use the permanent sets, coordinates and bounds of
Section~\ref{sec:historylift}, including the initial norm
bound of Corollary~\ref{lift:finite}. In particular
\(J\subseteq\mathcal D_0=\Lambda\setminus U\), and
\(\mathcal P_{\rm low}\) denotes the residual passive low
sites. Both states have the real equations on
\(\mathcal Y\cup\mathcal D_2\). We require
\begin{equation}\label{cut:physical}
 \begin{gathered}
 U\cap\big((\mathcal P_{\rm low}\setminus\mathcal B_{\ge4})
       \cup\mathcal J\big)
          \ \subseteq\ \mathscr A\cup\mathscr D\cup H_{\rm exc},\\
 B_{40}(x)\cap(\mathcal P_{\rm low}\setminus\mathcal B_{\ge4})
       =\varnothing\qquad
        (x\in (J\cap Y)\setminus B_{5R+40}(H_{\rm exc})).
 \end{gathered}
\end{equation}
The first inclusion covers in particular the installed residual
low sites arising from a split of a short candidate component.
The second condition keeps such residual sites out of the local
rows used in the directed comparison. Away from those rows a
postponed residual site may still carry damping. The leading
real blocks of \eqref{cutrow:leading} are unchanged by deleting
internal edges of postponed large components.

Assume coherence on \(J\) at both times, with \(t_i\asymp T\)
currently, \(t_i^0\asymp T_0\) initially, the same \(b\), and
compact cavity bounds as in \eqref{algebra:compact}.
At \(i\in J\),
\[
 G_{ii}=(\kappa_i+y_i)^{-1}=k_i/R_i,\qquad
 G_{ij}=\frac{k_i k_j W_{ij}}{b\sqrt{R_i}\sqrt{R_j}}
                         \quad(i\ne j,\quad i,j\in J).
\]
Assume the comparison used in \eqref{cutrow:stable},
\begin{equation}\label{cut:stable}
 \begin{aligned}
 |W_{ij}|+|W^0_{ij}|&\le\ct,\\
 |\kappa_i-\kappa_i^0|+|\mu_i-\mu_i^0|+
 |t_i-t_i^0|+|W_{ij}-W^0_{ij}|&\le \ct d^{-12}
                                   \qquad(i,j\in J).
 \end{aligned}
\end{equation}
By the compact bounds and the damping requirement
\eqref{lift:damping},
\begin{align}
 cT(1+|y_i|^2)\le h_i&\le\ct T(1+|y_i|^2)
                                             &&(i\in J),\label{cut:height}\\
 h_i&\ge cT(1+|y_i|^2)/D_{\rm damp}
                                  &&(i\in\mathcal D_0),\label{cut:damping}
\end{align}
with \(1\le D_{\rm damp}\le d^{120}\).
For the initial comparison require at every
\(x\in (J\cap Y)\setminus B_{5R+40}(H_{\rm exc})\)
\begin{equation}\label{cut:gram}
 \text{the static tests \eqref{cutrow:gram} and
 the initial transfer \eqref{cutrow:transfer}.}
\end{equation}
These are conditions on the specified local block even when some
of its anchors have since been frozen. In the conditional
construction the comparison matrix may be chosen separately
as \(F_x^{\rm av}\) from Lemma~\ref{cutrow:mixtransfer}.
Its small-compression hypothesis for \(R^0\) follows from
\eqref{bridge:physicalaverage} when \(A_x\subseteq J'\).
The geometric tests for
the same sources follow from \eqref{cut:exclude} and
\ref{colors:private}. If the initial comparison is obtained
before a final freezing which leaves every diagonal unchanged,
it still applies to these local blocks. The \(40\)-step separation
from initial exceptions can be imposed either by excluding the
source from activity or by including the exceptions in
\(\mathscr A\cup\mathscr D\), whose \(40\)-neighborhoods were
used to start the closure.

For the local equations we use a set
\(\mathcal I'\subseteq\mathcal I\) of singletons satisfying
\begin{equation}\label{cut:rows}
 \begin{gathered}
 |S_2(v)\cap(\mathcal I\setminus\mathcal I')|\le D^\alpha+1
                            \qquad(v\notin\mathfrak B),\\
 z\in\mathcal I'\setminus H_{\rm exc}
  \quad\Longrightarrow\quad
  |y_z|\le\ct_y\quad\text{or}\quad z\in\mathcal D_0\cap J^c .
 \end{gathered}
\end{equation}
Here \(\ct_y\) is fixed. The choice
\[
 \mathcal I'=V_U=\mathcal I\setminus\{x\in U:X_x=+1\}
\]
uses only observed signs. Indeed each removed site is either
in \(C_{\rm site}\) or carries a mark of \(\mathfrak D\).
Two points of \(S_2(v)\) have distance at most four, whereas
distinct sites carrying marks of \(\mathfrak D\) are more than
\(40\) apart by \eqref{marks:geometry}. Hence for a good \(v\),
\[
 |S_2(v)\cap(\mathcal I\setminus V_U)|
 \le |B_2(v)\cap C_{\rm site}|+1\le D^\alpha+1 .
\]
Installed singletons in \(V_U\) and all active singletons have
negative reports. For such a report \eqref{algebra:coords} gives
\[
 |y_z|=\frac{b(1+\mu_z)|\kappa_z|}
             {|\kappa_z+b(1-\mu_z)|}
 \le\ct\frac{1+\mu_z}{1-\mu_z+b^{-1}}\le\ct .
\]
An uninstalled frozen singleton is in \(\mathcal D_0\cap J^c\)
and may use \eqref{cut:damping} instead.

Use \(C_{ij},M_i,P,\mathscr E\) from \eqref{algebra:kernels}
and \eqref{algebra:dirichlet}, with full degrees, including all
edges to inactive sites. Coherence gives
\begin{align}
 M_i&=\frac{t_i}T\frac{b^2(-\Im\kappa_i)^2}{|R_i|^2}\asymp1
       \quad(i\in J),\qquad
       P=M_J^{-1/2} C_{JJ} M_J^{-1/2},\label{cut:degrees}\\
 \mathscr E(f)&=\tfrac12\sum_{i,j\in\Lambda}C_{ij}|f_i-f_j|^2
              =\langle g,(\Id-P)g\rangle,\qquad
                 g=M_J^{1/2}f_J,\quad f|_{J^c}=0 .\label{cut:conjugate}
\end{align}
In particular
\[
 \mathscr E_F=\mathscr E(\ind_F)
 =\sum_{i\in F,\ j\notin F}C_{ij}\qquad(F\subseteq J).
\]
The summation extends to all inactive targets. Keeping those
terms permits us to restrict \(J\) without recalculating the
degrees.

\begin{assumption}[Historical bounds]\label{cut:history}
Impose \eqref{history:count} and use the envelopes of
Proposition~\ref{history:cut}. In addition, assume the
following estimate for the current kernel.
\begin{equation}\label{cut:histnorm}
 B_{5R+40}(H_{\rm exc})\subseteq\mathcal W\subseteq
 \mathcal X_{\rm hist},\qquad
       \|\Pi_{\mathcal X_{\rm hist}\cap J}P\|\le\ct T_0^{.04}.
\end{equation}
The inclusions follow from \eqref{lift:enlargement} and the
construction of \(\mathcal E_j\). The counting hypothesis alone
gives the geometric inequality
\begin{equation}\label{cut:histcut}
 |\partial_\to F_0|\ge k|F_0\setminus\mathcal X_{\rm hist}|^{1-1/k}
        \qquad(F_0\subseteq J\cap Y,\quad |F_0|\le T^{-4}).
\end{equation}
The operator norm in \eqref{cut:histnorm} is a separate
requirement. Before the first protection the historical sets
are empty and this requirement is automatic.
\end{assumption}

\begin{lemma}[Use of the initial tests at a later state]\label{cut:interface}
Start with the initial selection, comparison and exclusion in
\eqref{early:base}, Theorem~\ref{bridge:final} and \eqref{early:exclude}.
Keep the strong components intact on installation. Maintain the
short counts of \eqref{early:counts} through \(T>\theta_2\)
on the initial and ordinary lists, including the extra test of
Corollary~\ref{admit:earlyextra}. Use the admitted real bounds on
the later support and record all later additions as in
Section~\ref{lift:sets}. At an exact state with the physical
diagonals of \eqref{admit:y}, \(a_{\rm soft}\le120\), keep
permanent non-anchor sites real and only delete strong edges
internal to postponed passive blocks. Assume every active site
has a negative report, and every installed anchor uses the low
or high installation corresponding to the observed answer.
Then the support, damping, source and local comparison
requirements above hold, conditional on \eqref{history:count}.
The current coherence with \(t_i\asymp T\), stability \eqref{cut:stable}, and
the mass estimate in \eqref{cut:histnorm}, are separate tests.
\end{lemma}

\begin{proof}
Let \(A'\) and \(D'\) be the retained long and short lists,
respectively. Enlarge \(D'\) by the approved ordinary additions
at \(T>\theta_2\) as far as the present time, keeping the
accumulated list thereafter. With
\(\mathscr A=A'\cup B_*^{\rm sp}\) and \(\mathscr D=D'\),
\eqref{early:counts}, \eqref{cut:sparsecolor} and
\eqref{peel:radii} give
\[
 \begin{aligned}
 |\mathscr A\cap B_{20R}(x)|
 &\le d^{K_A}/10+d^{8393}\le d^{R/100},\\
 |\mathscr D\cap B_{2r}(x)|
 &\le d^{K_D}/10=d^{470}/10\le d^{r/100}.
 \end{aligned}
\]
Here \(20R<R_A\), \(2r<R_D\) and \(R/100\ge10^5\).
For the permanent prefixes use the real estimates preceding
Lemma~\ref{lift:prefix}. The initial diameter condition persists
because ordinary anchor installations add no strong edge.
The first line of \eqref{admit:y} gives \eqref{lift:deviation}.
On \(\mathcal D_0\) the other bounds of \eqref{admit:y} imply
\[
 T(1+|y_i|^2)\le (c_*^{-1}+\ct)d^{a_{\rm soft}} h_i .
\]
Thus \eqref{cut:damping} holds with \(D_{\rm damp}=d^{a_{\rm soft}}\).
For the active rows \eqref{cut:height} uses \(t_i\asymp T\),
and \eqref{cut:rows} holds with \(V_U\) as above, irrespective
of the unobserved true signs.

Equation \eqref{early:exclude} gives \eqref{cut:exclude}.
Initially retained anchors and residual low sites in components
of size two or three are in the lists. All their subsequent
installations are either on the short list or in a recorded group.
Rejected residual low sites at initialization are in
\(\mathcal D\) of the initial selection, separated by more than
\(40\) from \(J\) by \eqref{early:exclude}. The retained ones
are separated by more than \(40\) from any site of \(Y\) by
the closure. This proves \eqref{cut:physical}.

Finally, let \(x\) be a source in \eqref{cut:gram}. Write
\(U_0=V\sqcup B_0\) for the fully read anchors at the end
of screening, reserving \(U^{[0]}\) for the permanent prefix.
The closure and \eqref{early:exclude} give
\[
 \begin{aligned}
 &\dist(x,V)>40,\qquad \dist(x,B_0\cup\mathcal E)>40,\\
 &A_x\subseteq B_{12}(x)\cap\mathcal J
   \subseteq J'=\mathcal J\setminus(U_0\cup\mathcal E).
 \end{aligned}
\]
Since \(|A_x|\le\ct d^{12}<2/T_0\), the screening law
\(\pi\) at that time satisfies, by \eqref{screen:cutprob},
\eqref{screen:average} and \eqref{bridge:physicalaverage},
\[
 \begin{aligned}
 \pi(\mathcal D_x^{\rm cut})&\le d^{-N_0},&
 \pi((\mathcal N_x^-)^c)&\le T_0d^{40},\\
 \|\kappa^0-\pi\Theta\|_{\infty,A_x}&\le d^{-3900},&
 \|(\pi R_*-R^0)_{A_x,A_x}\|&\le d^{-3000}.
 \end{aligned}
\]
Theorem~\ref{mix:initial} gives
\(\|\Theta-\kappa^{\rm s}\|_\infty
 \le\ct\lceil(\log d)^2\rceil d^{-.33}=o(d^{-.32})\).
At these sample cavities every anchor variance equals
\(\rho_*=\rho_{\rm c}\), so the Ward estimate of
Proposition~\ref{screen:inputs} gives \(\rho_*\|R_*\|\le\ct\).
Lemma~\ref{cutrow:mixtransfer} therefore applies.
The norm bound in Corollary~\ref{lift:finite} follows from
\eqref{bridge:finalbounds}. Freezing changes neither the
initial diagonals nor any of the initial inverse entries.
In particular, selecting the sources at a later time does
not involve conditioning \(\pi\) on any later observation.
\end{proof}

\begin{lemma}\label{cut:directed}
Under the preceding conditions, for every \(F\subseteq J\)
with \(|F|\le T^{-4}\),
\begin{equation}\label{cut:directedbound}
 kT^{4/k}|(F\cap Y)\setminus\mathcal X_{\rm hist}|
             \le \ct d^3 D_{\rm damp}\mathscr E(\ind_F).
\end{equation}
\end{lemma}
\begin{proof}
Apply \eqref{cut:histcut} to \(F_0=F\cap Y\).
Since \(Y\setminus F_0=Y\setminus F\), each counted arrow
exits \(F\). Let \(X'\) be the set of sources of those arrows.
By construction,
\[
 \begin{aligned}
 B_{40}(X')\cap(\mathscr A\cup\mathscr D\cup H_{\rm exc})
 &=\varnothing,\\
 B_{12}(X')\cap\mathcal J&\subseteq\mathcal D_0,\qquad
 B_{20}(X')\subseteq X_\diamond .
 \end{aligned}
\]
The anchor inclusion uses \eqref{cut:physical}, and hence
\eqref{cut:damping} gives \eqref{cutrow:height}. By the
second line of \eqref{cut:physical} every passive low column
in the combined rows belongs to \(\mathcal B_{\ge4}\).
The matrix of \eqref{cutrow:project} thus annihilates
\(R^\flat\), has range at most six and has absolute row and
column sums at most \(d^5\) by the proof of
\eqref{cutrow:rowbounds}. Corollary~\ref{lift:finite}
gives \eqref{cutrow:tail} with the source count \(|X'|\).
Writing \(E=F_0\setminus\mathcal X_{\rm hist}\), we obtain
from Proposition~\ref{prop:cutrow-dir}
\[
 kT^{4/k}|E|\le k|E|^{1-1/k}
 \le|\partial_\to F_0|
 \le\ct d^3 D_{\rm damp}\mathscr E(\ind_F).
\]
The first inequality holds also for the empty set and otherwise
uses \(|E|\le |F|\le T^{-4}\).
\end{proof}

\subsection{Solving the equations through the sparse region}

In this subsection \(u\) is an arbitrary vector,
\(w=\mathcal Bu\), \(\xi=(\mathcal U_1u)_{\mathcal L}\)
extended by zero, and
\begin{equation}\label{cut:source}
 f_i=w_i+a_i^\trp A_{\mathcal L\mathcal Y}w_{\mathcal Y}
                      +(\mathsf E_\lambda u_{\mathcal Y})_i
                                         \qquad(i\in\mathcal J).
\end{equation}
For a usable singleton \(z\notin H_{\rm exc}\),
\eqref{lift:row} reads
\begin{equation}\label{cut:single}
      b_z\xi_z-\sum_{t\in S_2(z)\cap\mathcal L}
                 (A_{\adj}^2)_{zt}\xi_t/\sigma=\widetilde f_z .
\end{equation}
Here \(b_z=e+y_z,\ \widetilde f_z=f_z\) if \(|y_z|\le\ct_y\).
Otherwise take \(b_z=e,\ \widetilde f_z=f_z-y_zu_z\),
using \eqref{cut:rows}. In particular \(|b_z|\) is bounded.
Only singleton equations are used for the following substitutions,
even when an unknown belongs to a large passive component.

Use the fixed lengths
\[
 l'_A=R/2,\qquad l'_D=8200,\qquad b'_\nu=4l'_\nu+4,\qquad
 Z_\nu^+=B_8(Z_\nu)\quad(\nu=A,D).
\]
They are independent of the lengths in \eqref{peel:radii}. A
center of class \(\nu\) is eligible if
\begin{equation}\label{cut:eligible}
 x\in\mathcal L\cap Z_\nu^+,\quad x\notin\mathcal C,\quad
 \dist(x,\mathfrak B)>6400,\qquad
                         \dist(x,H_{\rm exc})> b'_\nu .
\end{equation}
The overlap between the classes will be handled at substitution.
For fixed \(x\) and an \(n_{\rm ax}\)-element set of axes \(I\),
let \(r_v\) count the nonzero coordinates of \(v-x\) on \(I\),
using the local lift. Write \(n=n_{\rm ax}\) and
\(l=l'_\nu\) in a single substitution.

\begin{lemma}\label{cut:boolean}
For each eligible \(x\) at least half of all choices of \(I\)
simultaneously have the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each \(v\in\mathcal L\) with \(r_v=j<l\) and
\(|v-x|_1\le4j\) there is a set \(Y(v)\) of
\(m_v\ge c D(n/d)^2\) usable singletons within two steps,
each obtained by a two-axis step on axes in \(I\) on which
\(v-x\) is zero. For \(z\in Y(v)\) the only
\(t\in S_2(z)\cap\mathcal L\) with \(r_t=j\) is \(v\).
\item Every \(v\in B_{b'_\nu}(x)\) with \(|v-x|_1\le4r_v\)
is outside \(\mathfrak B\). If also \(r_v\ge l\), then
\(\dist(v,\mathfrak B)>6400\). For class \(D\) such an endpoint
lies outside \(Z_D^+\). For class \(A\) it has distance greater
than \(b'_D+8\) from \(Z_A\).
\end{enumerate}
\end{lemma}

\begin{proof}
For the proof, probabilities refer to the choice of axes
only. At a good site \(v\), the two-axis singleton neighbors
give at least \(D/2\) edges in a multigraph on the unsigned
axes. Each unordered pair has at most four edges and each
axis has degree at most \(2D^\alpha\), by the signed first-step
test in \ref{colors:local}. Greedy edge coloring uses at most
\(4D^\alpha+1\) matchings, since an edge can meet at most
\(4D^\alpha\) earlier edges. Discarding all matchings of size
below \(D/(40D^\alpha)\) leaves at least
\[
 D/2-(4D^\alpha+1)D/(40D^\alpha)\ge D/4
\]
edges. First retain each axis independently with probability
\(p_{\rm ax}=n/(2d)\). For each remaining matching \(\mathcal M\),
the number \(X_{\mathcal M}\) of retained edges is binomial with
mean
\[
 \mu_{\mathcal M}=|\mathcal M|p_{\rm ax}^2
 \ge cD^{1-\alpha}(n/d)^2\ge c'd^{.7(1-.05)-.5}=c'd^{.165}.
\]
Complete the retained axes uniformly to \(n\) if necessary,
or take a uniform \(n\)-subset in case of excess. By symmetry
the result is uniform. Only the excess event can decrease
\(X_{\mathcal M}\), and it has probability at most \(e^{-cn}\).
Thus, uniformly over the good \(v\in B_{3R}(x)\), the number
of edges on the selected axes is at least
\(\tfrac12p_{\rm ax}^2D/4\), except on a set of probability
at most
\[
 e^{-cn}+\ct_R d^{3R}(4D^\alpha+1)e^{-c'd^{.165}/8}=o_d(1).
\]
Here we used the binomial lower-tail bound separately for each
matching. No independence between matchings or centers is needed.

For a good \(v\) in (i) delete the at most \(2jD^\alpha\)
outputs using an axis already present in \(v-x\) on \(I\),
and the at most \(D^\alpha+1\) unusable singletons. The
remaining outputs \(z\) satisfy \(r_z=j+2\). A second input
\(t\in S_2(z)\cap\mathcal L\) with \(r_t=j\) must erase
exactly two nonzero selected coordinates of \(z-x\).
Erasing both new coordinates gives \(v\). On erasing one old
and one new coordinate, first specify the erased old one.
Its displacement must be a signed unit. Then \(t\) is a
candidate obtained from \(v\) by undoing this displacement
and adding the one retained new increment. There are at most
\(D^\alpha\) choices by \ref{colors:local} at \(v\). With \(t\)
fixed, that increment is known, leaving at most \(D^\alpha\)
choices for \(z\), again by the signed first-step bound at \(v\).
If two old coordinates are erased, then \(t=z+g\) with \(g\)
fixed by their choice. The pair test in \ref{colors:local} at
\(v\) gives at most \(D^\alpha\) such \(z\). The total number
of discarded outputs is bounded by
\[
 (2j+1)D^\alpha+1+jD^{2\alpha}+\binom j2D^\alpha
 \le\ct_R d^{.07}=o\big(D(n/d)^2\big),
\]
since \(D(n/d)^2\asymp d^{.20}\). This proves (i) once the
required centers are known to be good.

For fixed \(v\in B_{3R}(x)\) and integer \(a\ge0\), a
uniform \(n\)-set has
\[
 \PP_{\rm ax}(r_v\ge a)
 \le\binom{|\supp(v-x)|}{a}\frac{\binom{d-a}{n-a}}{\binom dn}
 \le2^{3R}(n/d)^a\le 2^{3R}d^{-a/4}
\]
when \(a\le n\), and probability zero otherwise. Since
\(x\notin\mathcal C\), at most \(d^{390}\) bad centers lie
in this ball. Each is at distance \(>6400\) from \(x\).
Removing all axis sets with \(r_v\ge |v-x|_1/4\) or
\(r_v\ge l-6400\) at any such center costs at most
\[
 \ct_R\big(d^{390-6400/16}+d^{390-(8200-6400)/4}\big)
 =\ct_R(d^{-10}+d^{-60}).
\]
This excludes a bad \(v\) with \(|v-x|_1\le4r_v\). It also
excludes a bad center \(w\) within \(6400\) of an endpoint
\(v\) of level at least \(l\), since then
\(r_w\ge r_v-6400\) and
\(|w-x|_1\le b'_\nu+6400<3R\).
Next, in class \(D\) exclude any axis set with \(r_v\ge l'_D-8\)
at a point of \(Z_D\cap B_{b'_D+8}(x)\). In class \(A\)
exclude any set with \(r_v\ge l'_A-b'_D-8\) at a point of
\(Z_A\cap B_{3R}(x)\). By \eqref{cut:closed} the two costs
are bounded by
\[
     \ct_R\big(d^{r/50-(l'_D-8)/4}
                    +d^{R/50-(l'_A-b'_D-8)/4}\big)
 =\ct_R\big(d^{-48}+d^{-.105R+8203}\big)=o_d(1).
\]
Indeed \(b'_D=32804\), \(b'_D+8<r\) and
\(b'_A+b'_D+8<3R\). Since \(r_v\) is \(1\)-Lipschitz in
lattice distance, the indicated exclusions give the stated
separations from \(Z_D\) or \(Z_A\) at the endpoints. All
exceptional proportions together are less than \(1/2\).
\end{proof}

\begin{lemma}\label{cut:representation}
There are matrices \(L_\nu,N_\nu\) with rows on eligible
centers of class \(\nu\), zero elsewhere, and lattice range
at most \(b'_\nu\), such that on these centers
\begin{equation}\label{cut:rep}
                   \xi_x=(L_\nu\xi)_x+(N_\nu\widetilde f)_x .
\end{equation}
All vector endpoints satisfy the last assertions in (ii) of
Lemma~\ref{cut:boolean}. The source columns of \(N_\nu\) are
usable singleton equations outside \(H_{\rm exc}\).
With entrywise absolute values,
\begin{equation}\label{cut:layernorm}
                   \|\,|L_\nu|\,\|+\|\,|N_\nu|\,\|\le\ct_R d^{.011}.
\end{equation}
\end{lemma}
\begin{proof}
For an admissible axis set apply \eqref{cut:single} to the rows
\(Y(v)\) from Lemma~\ref{cut:boolean}. Their coefficient on \(v\)
is \(-2/\sigma\). We obtain
\[
 \xi_v=\frac{\sigma}{2m_v}\sum_{z\in Y(v)}
   \left(b_z\xi_z-\widetilde f_z-
      \sum_{\substack{t\in S_2(z)\cap\mathcal L\\t\ne v}}
                           \frac{(A_{\adj}^2)_{zt}}{\sigma}\xi_t\right).
\]
A row \(z\in Y(v)\) has level \(j+2\). In its inner sum
\(r_t\ge r_z-2=j\) and equality is excluded by the choice of
\(Y(v)\). Hence every vector term on the right side has level
in \([j+1,j+4]\). The displacement in one substitution has
length at most four, so \(|v-x|_1\le4r_v\) persists.
Stop at any source term, or when the level of a vector term
first reaches or exceeds \(l\). There are at most \(l\)
substitutions, all within \(B_{b'_\nu}(x)\).
Thus all rows used are good by Lemma~\ref{cut:boolean} and
outside \(H_{\rm exc}\) by \eqref{cut:eligible}.
For a fixed admissible \(I\), choose \(Y(v)\) deterministically
and collect the coefficients of the vector and source terms in
rows \(L_{\nu,I}(x,\cdot)\) and \(N_{\nu,I}(x,\cdot)\).
If \(\mathscr I_x\) is the family of admissible sets at \(x\), define
\[
 (L_\nu,N_\nu)(x,\cdot)=\frac{1}{|\mathscr I_x|}
   \sum_{I\in\mathscr I_x}(L_{\nu,I},N_{\nu,I})(x,\cdot).
\]
This averaging preserves \eqref{cut:rep} and the restrictions
on the endpoints.

We prove a pointwise estimate on fixed products of the resulting
matrices. For any product \(H\) of at most \(2R\) of their absolute
values and transposes, allowing arbitrary intervening coordinate
projections,
\begin{equation}\label{cut:products}
                  |H_{xz}|\le\ct_{R,H}D^{-|x-z|_1/4}.
\end{equation}
The constant can be chosen uniformly over all choices of the
factors and coordinate projections.
Pad all matrices by zero. For a single factor, let \(j'\)
be the number of two-step edges in one term of the expansion,
and \(q'\) its number of choices of a row \(z\in Y(v)\).
The coefficient for a single edge is bounded by
\(\ct_R\sigma/m_v\), and that for two successive edges by
\(1/m_v\). Since \(m_v\ge cD(n/d)^2\), the product is bounded
before averaging by
\[
 \ct_R (\sqrt D)^{2q'-j'}\big(D^{-1}(d/n)^2\big)^{q'}
 =\ct_R D^{-j'/2}(d/n)^{2q'}.
\]
Of the \(2q'\) unit increments selected in the steps from
\(v\) to \(z\), let \(a'=2q'-u'\) be the number of distinct
axes. For a fixed geometric path all \(a'\) axes must lie in
\(I\). Its frequency among admissible sets is at most
\[
 \frac{\binom{d-a'}{n-a'}}{|\mathscr I_x|}
 \le 2\frac{\binom{d-a'}{n-a'}}{\binom dn}
 \le 2(n/d)^{a'}.
\]
For a transpose the averaging is still at the original center
of that factor. These bounds apply after taking entrywise
absolute values by the triangle inequality.

Concatenate the factors and let \(j=\sum j'\),
\(u_*=\sum u'\). Fix the equality pattern and the signs of
all unit steps. For a particular realization of this pattern
the product of the averaged weights is bounded by
\[
 \ct_{R,H}D^{-j/2}(d/n)^{u_*}
 \le\ct'_{R,H}D^{-j/2}d^{u_*/4}.
\]
Call the support axes of \(z-x\) prescribed. If \(m'\) further
distinct axes occur on the path, then
\begin{equation}\label{cut:repetitions}
                    m'\le j-|x-z|_1/2-u_* .
\end{equation}
In fact, in one factor a selected axis always starts from zero
relative to the original center of that factor. If it is selected
\(a>1\) times, it must return to zero between successive selections.
This gives \(a-1\) disjoint pairs of opposite unit steps on that
axis and leaves at least the last selected step unpaired. These
pairs stay opposite on reversing a factor. After deleting the
indicated pairs the prescribed axes still require at least
\(|x-z|_1\) steps. Every further axis that occurred has at least
one step left and net displacement zero, hence at least two.
This proves \eqref{cut:repetitions}. The period was taken large
for these fixed products. In the application below at most \(2R\)
factors are needed, each of range at most \(4l'_A+4\).

Along the concatenated path, an edge using two new distinct axes
has at most \(10D\) choices. If there is just one new axis, use
the known signed step first to obtain at most \(D^\alpha\)
choices. When the new axis is used twice on the same edge, use
the single-axis double-step bound in \ref{colors:local}. An edge
with no new axis costs at most a constant depending on the
fixed lengths. These estimates hold in either direction because
all visited vertices satisfy the tests. If \(h_2\) edges
introduce two new axes and \(h_1\) introduce just one, the
number of realizations is at most
\[
 \ct_{R,H} D^{h_2+\alpha h_1}
 \le \ct_{R,H}D^{(2h_2+h_1)/2}
 =\ct_{R,H}D^{m'/2}.
\]
All lengths, equality patterns, signs and allocations of the
prescribed axes incur only a fixed factor. By
\eqref{cut:repetitions}, the total weight is bounded by
\[
 \ct_{R,H}D^{(m'-j)/2}d^{u_*/4}
 \le\ct_{R,H}D^{-|x-z|_1/4}
             (d^{1/4}D^{-1/2})^{u_*}
 \le\ct_{R,H}D^{-|x-z|_1/4},
\]
since \(d^{1/4}D^{-1/2}=d^{-.10}\). This proves
\eqref{cut:products}.

\paragraph{From entries to the operator norm.}
Let \(M=|L_\nu|\) or \(|N_\nu|\), \(Q=MM^\trp\), and take
\((s,n_1)=(R,8R)\) in class \(A\), \((r,r)\) in class \(D\).
By \eqref{cut:closed}, the number of possible nonzero rows
of \(Q\) in any \(B_{n_1}\) is bounded by
\[
 |B_8(0)|^2d^{s/50}\le \ct_R d^{s/50+16},
\]
using one factor to cover \(B_{n_1+8}\) and the other to
enlarge \(Z_\nu\). For \(1\le j\le s\), \eqref{cut:products}
applies to \(2j\le2R\) factors and yields
\((Q^j)_{xz}\le\ct_R d^{-|x-z|_1/12}\).

Define \(H_s=\max_{0\le j\le s}\max_x\sum_z(Q^j)_{xz}\).
For paths starting at \(x\), those staying in \(B_{n_1/3}(x)\)
have total weight at most \(\ct_R d^{s/50+16}\) at any
fixed length \(j\le s\), by summing the entry bound.
A first exit lands inside \(B_{n_1}(x)\), because
\(n_1/3+2b'_\nu\le n_1\). Dropping the first-exit constraint
on the path up to its exit time gives an upper bound, since
the entries of \(Q\) are nonnegative. Summing all continuations
with the aid of \(H_s\) gives
\[
 \begin{aligned}
 H_s
 &\le\ct_R d^{s/50+16}
 +H_s\max_x\sum_{a=1}^s
   \sum_{n_1/3<|z-x|_1\le n_1}(Q^a)_{xz}\\
 &\le \ct_R d^{s/50+16}
       +\ct_R d^{s/50+16-n_1/36}H_s .
 \end{aligned}
\]
The last exponent is at most \(16-(1/36-1/50)10^5<0\).
Absorbing the term in \(H_s\) and using symmetry,
\[
 \|M\|^{2s}=\|Q^s\|\le H_s\le\ct_R d^{s/50+16},
 \qquad \frac{s/50+16}{2s}=.01+\frac8s<.011 .
\]
This is \eqref{cut:layernorm}.
\end{proof}

\subsection{Escape from the sparse part}

Set
\[
 m_i(V)=\sum_{z\in V} C_{zi},\qquad
 H_{\rm exc}^+=B_{5R}(H_{\rm exc}),\qquad
 \mathcal X_{\rm sp}=(J\cap Z)\setminus H_{\rm exc}^+ .
\]
\begin{lemma}\label{cut:sparse}
For every \(i\in\mathcal X_{\rm sp}\),
\begin{equation}\label{cut:escape}
 m_i(J^c)+m_i(Y)+m_i(H_{\rm exc}^+)
                             \ge c_R d^{-30}D_{\rm damp}^{-1}.
\end{equation}
\end{lemma}

\begin{proof}
We first express the physical values near the sparse sources by
values outside both enlargements and by the usable equations.

\paragraph{The region needed for substitution.}
Put \(\Omega_j=B_j(\mathcal X_{\rm sp})\). To estimate
\(\xi\) on \(\Omega_4\),
apply \eqref{cut:rep} on \(Z_A^+\cup Z_D^+\), giving priority
to \(A\) on the overlap. For vector endpoints, denoting the row
support of \(L_\nu\) at \(x\) by \(\mathcal V_\nu(x)\),
Lemma~\ref{cut:boolean} gives
\[
 \begin{aligned}
 \mathcal V_D(x)&\subseteq B_{b'_D}(x)\setminus Z_D^+,\\
 \mathcal V_A(x)&\subseteq B_{b'_A}(x)\setminus B_{b'_D+8}(Z_A).
 \end{aligned}
\]
Thus a \(D\)-substitution cannot be immediately followed by a
second one of class \(D\). After an \(A\)-substitution even one
more \(D\)-substitution cannot return to \(Z_A^+\), by the
triangle inequality. The longest possible sequence is \(D,A,D\),
and the maximal distance from \(\mathcal X_{\rm sp}\) is
\[
 4+2b'_D+b'_A=2R+65616<3R.
\]

At the first substitution the distance to \(\mathfrak B\) is
greater than \(8002-4>6400\) by \eqref{cut:exclude}.
Subsequent centers satisfy this separation by
Lemma~\ref{cut:boolean}. At every center \(x\) used in the
substitutions,
\[
 \dist(x,\mathcal C)>200R-3R>0,\qquad
 \dist(x,H_{\rm exc})>5R-(4+2b'_D+b'_A)>b'_A .
\]
This verifies \eqref{cut:eligible}, including for class \(D\).
Denote by \(V_{\rm end}\) the possible final vector endpoints,
including the sites of \(\Omega_4\)
that needed no substitution, all restricted to \(\mathcal L\).
Then
\[
 V_{\rm end}\subset\Omega_{3R}\setminus B_8(Z),\qquad
                       V_{\rm end}\cap\mathfrak B=\varnothing .
\]
Let \(P_A,P_D\) project onto the eligible centers
in \(Z_A^+\) and \(Z_D^+\setminus Z_A^+\), respectively. Write
\(\widehat L=P_A L_A+P_D L_D\) and \(N'=P_A N_A+P_D N_D\), and let
\(P_0\) project onto \(\mathcal L\setminus(Z_A^+\cup Z_D^+)\).
On paths starting in \(\Omega_4\cap\mathcal L\) the expansion
terminates after at most three substitutions. Consequently
\[
 \Pi_{\Omega_4}\xi
 =\Pi_{\Omega_4}\left(
 \sum_{b=0}^3 \widehat L^b P_0\Pi_{V_{\rm end}}\xi+
 \sum_{b=0}^2 \widehat L^b N'\Pi_{\mathcal I'\cap\Omega_{3R}}\widetilde f\right).
\]
Here and below source vectors are extended by zero off the
rows on which they are defined. Since
\(\|\widehat L\|+\|N'\|\le\ct_R d^{.011}\) by \eqref{cut:layernorm},
the largest loss is \(d^{3\cdot.011}\), giving
\begin{equation}\label{cut:three}
 \|\xi_{\Omega_4}\|\le\ct_R d^{.033}
       \big(\|\xi_{V_{\rm end}}\|+
                      \|\widetilde f_{\mathcal I'\cap\Omega_{3R}}\|\big).
\end{equation}
In this formula \(\xi\) is zero outside \(\mathcal L\).

\paragraph{The current column.}
Fix \(i\in\mathcal X_{\rm sp}\) and use
\[
 u=\sqrt{h_i/T}\,(G\delta_i-G_{ii}\delta_i),\qquad
 w=\mathcal Bu=\sqrt{h_i/T}\,(\delta_i-G_{ii}\mathcal B\delta_i).
\]
By construction \(u_i=0\),
so \(h_z|u_z|^2=C_{zi}\) for every \(z\). Write
\(K_{\rm cur}\) for the background of Section~\ref{sec:historylift}.
By coherence and \eqref{cut:height},
\[
 \begin{aligned}
 w&=\sqrt{h_i/T}\,G_{ii}
            (\kappa_i\delta_i-K_{\rm cur}\delta_i),\\
 \sqrt{h_i/T}\,|G_{ii}|
 &\le \ct\,\frac{1+|y_i|}{|\kappa_i+y_i|}\le \ct',\\
 \|w\|&\le\ct'(|\kappa_i|+\|K_{\rm cur}\delta_i\|)\le\ct d .
 \end{aligned}
\]
For the second line use the compact cavity bound when
\(|y_i|\le2|\kappa_i|\) and the triangle inequality otherwise.
Introduce
\[
 B_i'=1+\left(\frac{D_{\rm damp}}T
                         (m_i(Y)+m_i(J^c))\right)^{1/2}
                                  +\lambda^{-1/2}T^{-1/2}.
\]
For any \(V\subseteq\Lambda\), \eqref{cut:damping} implies
\[
 \sum_{z\in\mathcal D_0\cap V}(1+|y_z|)^2|u_z|^2
 \le \frac{2D_{\rm damp}}{cT}
       \sum_{z\in\mathcal D_0\cap V}h_z|u_z|^2
 \le \frac{2D_{\rm damp}}{cT} m_i(V).
\]
Use first \(V=Y\cup J^c\), then \(V=\Lambda\) with
\(m_i(\Lambda)=M_i\le\ct\), to obtain
\begin{align}
 \|(1+|y|)u\|_{\ell^2(\mathcal D_0\cap(Y\cup J^c))}
       &\le\ct B_i',\label{cut:paid}\\
 \|(1+|y|)u\|_{\ell^2(\mathcal D_0)}
       &\le\ct\sqrt{D_{\rm damp}/T}.\label{cut:allpaid}
\end{align}
The first estimate will handle the leading rows. The second
is used only for the terms carrying an inverse power of the
barrier.

On the permanent columns,
\(u_U=\mathsf R^+(w-\mathcal B_{:,\mathcal D_0}u_{\mathcal D_0})\).
Separating out the diagonal in the latter product and using
\eqref{lift:norm} and \eqref{cut:allpaid} gives
\[
 \begin{aligned}
 \|\Pi_{X_\diamond}u\|
 &\le\|u_{\mathcal D_0}\|+
 e^{d^{50}}\big(\|w\|+d^2\|u_{\mathcal D_0}\|
                     +\|(yu)_{\mathcal D_0}\|\big)\\
 &\le \ct e^{d^{50}}(d+d^2\sqrt{D_{\rm damp}/T})
 \le e^{d^{51}}/\sqrt T .
 \end{aligned}
\]
Since \(\dist(\mathcal X_{\rm sp},H_{\rm exc})>5R\), we have
\(\Omega_{4R+10}\subseteq X_\diamond\). In \eqref{lift:pair}
the inverse acts on pairs, the adjacency has range one and
\(\mathsf C\) has range two. Thus with \(U_{\diamond}=\|\Pi_{X_\diamond}u\|\)
the bounds in \eqref{lift:tailmatrix} imply
\[
 \begin{aligned}
 \|u_{\mathcal D_2\cap\Omega_{4R}}\|
 &\le\frac2\lambda
   \big(\sigma\|w\|+(2d+2|\zeta|)U_{\diamond}\big),\\
 \|(\mathsf E_\lambda u_{\mathcal Y})_{\mathcal J\cap\Omega_{4R}}\|
 &\le d^3 U_{\diamond}/\lambda .
 \end{aligned}
\]
Their sum is at most
\(e^{d^{52}}/(\lambda\sqrt T)\le1/\sqrt{\lambda T}\),
because \(d^{52}\le d^{100}/2\). This term can grow as
\(T\downarrow0\) with \(\lambda\) fixed.
For the other source terms use \eqref{cut:source} and
\eqref{cut:single}. The contribution of \(w\) to \(f\) is
at most \((1+4d)\|w\|\), and the change \(f_z\mapsto
\widetilde f_z\) has norm at most \(\ct B_i'\) by \eqref{cut:paid},
since it is supported on \(\mathcal D_0\cap J^c\). We conclude that
\begin{equation}\label{cut:sourcebound}
 \|f_{\mathcal J\cap\Omega_{4R}}\|
      +\|\widetilde f_{\mathcal I'\cap\Omega_{4R}}\|
                         \le d^3 B_i' .
\end{equation}
This estimate uses no lower bound on the damping of permanent
columns.

\paragraph{Physical endpoints and the private rows.}
First consider the set
\[
       V'=(B_4(V_{\rm end})\cap\mathcal L)\setminus\mathcal B_{\ge4}.
\]
Every site in it and every anchor represented there by its
opposite leaf is outside \(Z\cup H_{\rm exc}\), by the
eight-step margin and the range of the substitutions. Any
such anchor belongs to \(\mathcal D_0\) by
\eqref{cut:physical}, since \(\mathscr A\cup\mathscr D\subseteq Z\).
The same holds for all residual low sites in \(V'\).
The remaining coordinates are in \(\mathcal D_2\).
A singleton or anchor has physical value \(u_z\), an opposite
leaf has value \(u_z-u_{z'}\) with \(z'\) its anchor, and
each other pair coordinate has its own value. Each anchor
occurs at most twice. Since \(B_2(V')\subseteq\Omega_{4R}\),
\[
 \|\xi_{V'}\|^2\le
 4\big(\|u_{\mathcal D_0\cap Y}\|^2+
         \|u_{\mathcal D_2\cap\Omega_{4R}}\|^2\big)
 \le\ct(B_i')^2
\]
by \eqref{cut:paid} and the preceding pair estimate.

For \(v\in V_{\rm end}\cap\mathcal B_{\ge4}\), choose one
private singleton \(z=z(v)\) from \ref{colors:private}. These
rows are distinct for different \(v\), since each meets only
one site of \(\mathcal B_{\ge4}\) at distance two. We may
use \eqref{lift:row} directly here, without a bound on
\(|y_z|\), since \(z\in\mathcal D_0\cap Y\). Its equation is
\[
          \xi_v=\frac{\sigma}2
          \left((e+y_z)u_z-f_z-
               \sum_{t\in S_2(z)\cap V'}\frac{(A_{\adj}^2)_{zt}}{\sigma}
                                                            \xi_t\right).
\]
Indeed every other physical input is within four steps of \(v\)
and outside \(\mathcal B_{\ge4}\). No internal equation of a
postponed component occurs. Let \(V''=V_{\rm end}\cap\mathcal B_{\ge4}\).
Since \(v\mapsto z(v)\) is injective, summing the row equations
in \(\ell^2\) and applying \eqref{cut:paid} and
\eqref{cut:sourcebound} gives
\[
 \begin{aligned}
 \|\xi_{V''}\|
 &\le\tfrac{\sigma}2
   \left(\ct B_i'+d^3B_i'+\sigma^{-1}
              \|A_{\adj}^2-2d\Id\|\,\|\xi_{V'}\|\right)\\
 &\le\ct\big(d^{.35}(1+d^3)+d^2\big) B_i',\\
 \|\xi_{V_{\rm end}}\|&\le\|\xi_{V'}\|+\|\xi_{V''}\|\le d^5 B_i',\\
 \|\xi_{\Omega_4}\|&\le\ct_R d^{.033}(d^5+d^3)B_i'\le d^6 B_i'.
 \end{aligned}
\]
The last line uses \eqref{cut:three}. In \eqref{lift:row}
on \(\mathcal X_{\rm sp}\) the four-step range includes the
opposite leaf of each triple. Since \(\xi_i=u_i\) on anchors,
\[
 \begin{aligned}
 \|u_{\mathcal X_{\rm sp}}\|+\|(yu)_{\mathcal X_{\rm sp}}\|
 &\le\|f_{\mathcal X_{\rm sp}}\|
       +(1+\|\mathsf C\|\|e\Id-L_2\|)\|\xi_{\Omega_4}\|\\
 &\le (d^3+\ct d^2d^6)B_i'\le d^{10}B_i' .
 \end{aligned}
\]
Thus for \(H_i=m_i(J^c)+m_i(Y)+m_i(H_{\rm exc}^+)\),
\[
 \begin{aligned}
 m_i(\mathcal X_{\rm sp})
 &\le\ct T d^{20}(B_i')^2\\
 &\le\ct d^{20}\big(T+\lambda^{-1}
                 +D_{\rm damp}(m_i(Y)+m_i(J^c))\big),\\
 c\le M_i&\le m_i(\mathcal X_{\rm sp})+H_i\\
 &\le \ct d^{20}(d^{-A}+e^{-d^{100}})
                  +(1+\ct d^{20}D_{\rm damp})H_i .
 \end{aligned}
\]
We used \eqref{cut:height} and the inclusion
\(\mathcal X_{\rm sp}^c\subseteq J^c\cup Y\cup H_{\rm exc}^+\).
The first term in the last line is at most \(c/2\) uniformly
for \(T_m\le T\le T_0\). Hence
\(H_i\ge c'd^{-20}D_{\rm damp}^{-1}\), which gives
\eqref{cut:escape}. In particular the finite-barrier loss here
is estimated only after multiplication by \(T\).
\end{proof}

\subsection{The Nash inequality and heat kernel}

\begin{theorem}[Active Nash inequality]\label{cut:nash}
Under \eqref{cut:counts}, \eqref{cut:exclude}, the hypotheses
on the states above and Assumption~\ref{cut:history}, every complex
function supported in \(J\) satisfies
\begin{equation}\label{cut:nashbound}
 \begin{aligned}
 \|f\|_2^2&\le 2T^4\|f\|_1^2+
       \ct_R d^{66}D_{\rm damp}^4 T^{-8/k}\mathscr E(f)\\
 &\le 2T^4\|f\|_1^2+\ct_RT^{-1/2000}\mathscr E(f).
 \end{aligned}
\end{equation}
The constants are uniform in the period, time and finite barrier.
\end{theorem}

\begin{proof}
\emph{The three parts of a small set.}
Fix \(F\subseteq J\), \(|F|\le T^{-4}\), and write
\[
 F_h=F\cap\mathcal X_{\rm hist},\qquad
 F_y=(F\cap Y)\setminus\mathcal X_{\rm hist},\qquad
 F'=(F\cap Z)\setminus\mathcal X_{\rm hist}.
\]
These form a disjoint partition of \(F\).
With \(g=M_J^{1/2}\ind_F\) and
\(\Pi_h=\Pi_{\mathcal X_{\rm hist}\cap J}\) we have
\[
 c|F_h|\le\|\Pi_hg\|_2^2
 =\|\Pi_h(\Id-P)g+\Pi_hPg\|_2^2.
\]
By \eqref{algebra:masses} the real symmetric matrix \(P\) is
a contraction, so \((\Id-P)^2\preceq2(\Id-P)\).
Using \eqref{cut:conjugate} and the operator estimate in
\eqref{cut:histnorm} gives
\begin{equation}\label{cut:histcost}
 \begin{aligned}
 |F\cap\mathcal X_{\rm hist}|
 &\le\ct\big(\|(\Id-P)g\|_2^2+
             \|\Pi_{\mathcal X_{\rm hist}\cap J}Pg\|_2^2\big)\\
 &\le\ct\mathscr E(\ind_F)+\ct T_0^{.08}|F| .
 \end{aligned}
\end{equation}
Since \(H_{\rm exc}^+\subseteq\mathcal X_{\rm hist}\),
we have \(F'\subseteq\mathcal X_{\rm sp}\). For each of the
sets \(V=J^c,Y,H_{\rm exc}^+\), symmetry and the full degree
bound give
\[
 \begin{aligned}
 \sum_{i\in F'}m_i(V)
 &=\sum_{\substack{i\in F'\\z\in V\setminus F}} C_{zi}
  +\sum_{\substack{i\in F'\\z\in V\cap F}} C_{zi}\\
 &\le\mathscr E_F+\sum_{z\in V\cap F}M_z
 \le\mathscr E_F+\ct|V\cap F|.
 \end{aligned}
\]
Combining the three inequalities with \eqref{cut:escape} yields
\[
 c_R d^{-30}D_{\rm damp}^{-1}|F'|
 \le 3\mathscr E_F+\ct(|F_y|+|F_h|).
\]
The directed bound \eqref{cut:directedbound} controls \(F_y\)
and \eqref{cut:histcost} controls \(F_h\). In particular
\[
 \begin{aligned}
 |F|&\le \ct_R d^{30}D_{\rm damp}
       \big(\mathscr E_F+|F_y|+|F_h|\big)\\
 &\le \ct_R d^{30}D_{\rm damp}
      \big((1+d^3D_{\rm damp}T^{-4/k})\mathscr E_F
                +T_0^{.08}|F|\big)\\
 &\le \ct_R d^{33}D_{\rm damp}^2 T^{-4/k}\mathscr E_F
          +\ct_R d^{150-.08A}|F| .
 \end{aligned}
\]
Since \(A=10^{14}\), the last coefficient is at most \(1/2\)
independently of the terminal variance. We conclude that
\begin{equation}\label{cut:small}
      |F|\le\ct_R d^{33}D_{\rm damp}^2 T^{-4/k}\mathscr E(\ind_F).
\end{equation}

\paragraph{Level sets.}
For \(f\ne0\), let \(a=T^4\|f\|_1\), \(v=(|f|-a)_+\)
and \(F_s=\{i:v_i^2>s\}\), \(s\ge0\).
Then \(a|\supp v|\le\|f\|_1\), so \eqref{cut:small}
applies to all \(F_s\). With
\(K_T=\ct_R d^{33}D_{\rm damp}^2T^{-4/k}\), integration yields
\[
 \begin{aligned}
 \|v\|_2^2&=\int_0^\infty |F_s|\,\dd s
 \le K_T\int_0^\infty\mathscr E(\ind_{F_s})\,\dd s\\
 &=\frac{K_T}{2}\sum_{i,j}C_{ij}
      \int_0^\infty|\ind_{F_s}(i)-\ind_{F_s}(j)|^2\,\dd s\\
 &=\frac{K_T}{2}\sum_{i,j}C_{ij}|v_i^2-v_j^2|\\
 &\le K_T\mathscr E(v)^{1/2}
           \left(\frac12\sum_{i,j}C_{ij}(v_i+v_j)^2\right)^{1/2}\\
 &\le K_T\mathscr E(f)^{1/2}\left(2\sum_iM_iv_i^2\right)^{1/2}
 \le\ct K_T\mathscr E(f)^{1/2}\|v\|_2 .
 \end{aligned}
\]
The penultimate line uses Cauchy--Schwarz after factoring the
difference of squares. The last line uses
\(|v_i-v_j|\le \big||f_i|-|f_j|\big|\le|f_i-f_j|\).
Thus \(\|v\|_2^2\le\ct K_T^2\mathscr E(f)\), also if \(v=0\).
Since \(0\le|f|-v\le\min(|f|,a)\),
\[
 \|f\|_2^2\le2\|v\|_2^2+2\||f|-v\|_2^2
 \le\ct K_T^2\mathscr E(f)+2T^4\|f\|_1^2 .
\]
This proves the first bound also for \(f=0\).
Finally, \(D_{\rm damp}\le d^{120}\) and \(T\le d^{-A}\)
give
\[
 d^{66}D_{\rm damp}^4 T^{-8/k}
 \le d^{546}T^{-8/k}
 \le T^{-546/A-8/k}\le T^{-1/2000},
\]
since \(546/A+8/k=546\cdot10^{-14}+8\cdot10^{-5}<.0005\).
\end{proof}

\begin{corollary}[Heat kernel and small eigenvalues]\label{cut:heat}
Let \(P'\) be any principal compression of \(P\), using the
original degrees, and put \(L'=\Id-P'\). For every retained
site \(i\) and \(s\ge0\),
\begin{equation}\label{cut:heatbound}
           (e^{-sL'})_{ii}\le\ct_R\big(T^4+e^{-c_Rs T^{1/2000}}\big).
\end{equation}
For \(z>0\) the diagonal of the spectral projection of \(L'\)
onto \([0,z]\) is at most
\(\ct_R(T^4+e^{-c_RT^{1/2000}/z})\).
\end{corollary}
\begin{proof}
Let \(J'\) denote the retained subset. Given \(g\in\C^{J'}\),
extend \(f_i=g_i/\sqrt{M_i}\) by zero outside \(J'\). Because
the degrees have not changed,
\[
 \mathscr E(f)
 =\sum_{i\in J'}|g_i|^2-
   \sum_{i,j\in J'}\overline{g_i}
      \frac{C_{ij}}{\sqrt{M_iM_j}}g_j
 =\langle g,L'g\rangle .
\]
By \eqref{cut:degrees} and \eqref{cut:nashbound},
\[
 \|g\|_2^2\le\ct_R T^4\|g\|_1^2
      +\ct_R T^{-1/2000}\langle g,L'g\rangle .
\]
For \(v_i=\sqrt{M_i}\) on \(J'\),
\((P'v)_i=M_i^{-1/2}\sum_{j\in J'}C_{ij}\le v_i\).
Nonnegativity of \(P'\) gives \((P')^jv\le v\) for all \(j\ge0\).
From the exponential series in \(P'\),
\(g(s)=e^{-sL'}\delta_i\ge0\), and by symmetry
\[
 \|g(s)\|_1\le\ct\langle v,g(s)\rangle
       =\ct e^{-s}\sum_{j\ge0}\frac{s^j}{j!}((P')^j v)_i
       \le\ct v_i\le\ct'.
\]
Thus \(u(s)=\|g(s)\|_2^2\), with \(u(0)=1\), satisfies
\[
 u'(s)=-2\langle g(s),L'g(s)\rangle
               \le -c_R T^{1/2000}(u(s)-\ct_R T^4).
\]
Taking \(\eta=c_RT^{1/2000}\) and \(a=\ct_RT^4\),
we have \((e^{\eta s}(u(s)-a))'\le0\). Hence
\[
 (e^{-sL'})_{ii}=u(s/2)
 \le a+(1-a)e^{-\eta s/2}\le a+e^{-\eta s/2}.
\]
This proves \eqref{cut:heatbound} after renaming the constants.
For the spectral measure \(\mu_i\) of \(L'\) at \(\delta_i\),
the support lies in \([0,2]\). Thus
\[
 \langle\delta_i,\ind_{[0,z]}(L')\delta_i\rangle
 =\int\ind_{[0,z]}(\tau)\,\dd\mu_i(\tau)
 \le \mathrm e\int e^{-\tau/z}\,\dd\mu_i(\tau)
 =\mathrm e\,(e^{-L'/z})_{ii}.
\]
Applying \eqref{cut:heatbound} at \(s=1/z\) gives the claim.
\end{proof}

\section{Ordinary observations and the restoration of coherence}\label{sec:update}

Fix a layer \(0\le n<m\) and an energy \(e\). The numerical
state just before a batch consists of the active set
\(J\subseteq\mathcal J\), the reports and cavities on \(J\),
and the diagonal on \(J^c\). The history includes the candidate
mask, the passive data, the initial conflict record and all later
observations up to this time. Throughout an ordinary batch the
real matrix \(K\), including the energy, and the congruence
\(\mathcal U\) are fixed. In particular the basis vector at a
trimer anchor is independent of the newly observed sign.

An observation changes two parts of the state. First the
single-site report changes according to the answer, while its
square takes the same value on both branches. The resulting
defect of the diagonal equations is a multiple of the entrywise
square of one column of \(W\). We next correct the cavities on
\emph{all} of \(J\), including a center at which a mark has just
been found. This gives the temporary state. Admission to the
permanent set and removal from \(J\) occur only after this
correction. In particular, every single-center trial below starts
at the same state and uses the same exterior diagonal.

The occupied labels to be tested belong to \(\mathfrak D\) of
Section~\ref{sec:marks}. At every eligible anchor the initial
sign is \(\sigma_i=-1\). We retain \(\sigma_i\) in the formulas
since the estimates hold for either sign.
\subsection{Order of observation and conditional laws}

In this section write \(d_\infty=\dist_\infty\). For a set \(B\)
let \(B^{+u}=\{i:d_\infty(i,B)\le u\}\).
In layer estimates \(t\) denotes the current layer variance and
\(\tau\) may denote a lower cutoff. We write \(T_m\) for the
terminal variance. In scheduling and the subsequent conditional
moment estimates \(p_{\circ}\) denotes a local upper bound on the
probability of selecting a slot, unrelated to the sampling
probability of a candidate in the original mask.
At the ordinary layer \(t=T_n\) use the lengths
\begin{equation}\label{local:lengths}
 \begin{aligned}
 R(t)&=\lceil t^{-10d^2}\rceil, & D(t)&=\lceil t^{-12d^2}\rceil,\\
 L(t)&=\lceil t^{-14d^2}\rceil, & K(t)&=96(d+1)L(t).
 \end{aligned}
\end{equation}
We take \(N\) divisible by all \(K(T_i)\), \(0\le i\le m\), and
larger than \(1000K(T_m)\). These are finitely many conditions for
fixed \(m\). All the estimates are uniform in the allowed periods.

\begin{lemma}\label{local:schedule}
Each site can be given one slot per layer so that the sites selected
in a common batch have mutual distances at least \(96L(t)\).
With \(s\) slots left per cell, each individual site has conditional
selection probability at most \(p_{\circ}=1/s\) given the past. The number
of batches in a layer is at most \(t^{-\ct d^3}\) and their selection
probabilities satisfy
\begin{equation}\label{local:cost}
 \sum_{\text{one layer}}p_{\circ}\le\ct d^4\log(2/t),\qquad
 \sum_{\tau\le t\le S}\ \sum_{\text{batches at }t}p_{\circ}
 \le\ct_q d^4\log^2(2/\tau)\le\tau^{-1/1000}
\end{equation}
for \(0<\tau\le S\le T_0\).
\end{lemma}

\begin{proof}
Let \(l=96L(t)\), so \(K(t)=(d+1)l\). For each
\(j=0,\ldots,d\), partition the torus into cells of side \(K(t)\)
with origin shifted by \(jl\) in every coordinate. In grid \(j\)
the site \(x\) belongs to a core precisely when
\[
   (x_\nu-jl)\bmod K(t)\in\{l,\ldots,K(t)-1\}
          \qquad(1\le\nu\le d).
\]
Each coordinate excludes exactly one value of \(j\), so at least
one of the \(d+1\) choices remains. Assign \(x\) to the first
such grid. In distinct cells of that grid, the two cores are
separated by at least \(l\) on some coordinate circle.

Process the grids consecutively. In each cell of the current grid use
all \(K(t)^d\) slots, with unassigned positions in this grid counted as
empty. At each batch choose one of the remaining slots uniformly in
each cell, independently between cells and using fresh randomness.
The future order is unavailable to the procedure. At the chosen site
perform the instruction due there at the start of the batch. This can
be an active step, an information query at a pending site or an empty
operation. A change of status does not change the slot allocation.
The number of batches is \((d+1)K(t)^d\le t^{-\ct d^3}\), and
\[
 (d+1)\sum_{s=1}^{K(t)^d}\frac1s
 \le (d+1)(1+d\log K(t))\le\ct d^4\log(2/t).
\]
Since \(T_n=q^nT_0\), the number of layer times in
\([\tau,S]\) is at most \(1+\log(S/\tau)/\log(1/q)\).
Writing \(u=\log(1/\tau)\ge A\log d\), we obtain
\[
 \ct_q d^4\log^2(2/\tau)\,\tau^{1/1000}
 \le \ct_q(1+u)^2\exp[-(1/1000-4/A)u]=o_d(1),
\]
uniformly in \(\tau\). This proves \eqref{local:cost}.
\end{proof}

\paragraph{Information available at a local observation.}
For \(0<u\le t\), let \(B\) be a translate of a cube of side
\(L(u)\). Its list consists of the slot choices and the raw
time-\(n\) answers in every cell meeting \(B^{+10L(u)}\).
There is no restriction on the number of these cells. If two
such cubes at distance at least \(100K(u)\) had a common cell,
their distance would be at most \(20L(u)+K(t)<100K(u)\).
Thus the cell sets of a separated family are disjoint.

Fix an order of the lists. Denote the history before the batch
by \(\mathscr F_{\mathrm{past}}\), the choices for list \(r\) by
\(\mathscr S_r\), and the answers by \(\mathscr A_r\). Here the
latter two symbols denote the sigma-fields generated by these
data. With \(\mathscr F_{1-}=\mathscr F_{\mathrm{past}}\) the
successive disclosures give
\[
 \mathscr F_{r-}\subseteq
 \mathscr F_{r,0}:=\mathscr F_{r-}\vee\mathscr S_r
 \subseteq
 \mathscr F_{r+}:=\mathscr F_{r,0}\vee\mathscr A_r
       =\mathscr F_{(r+1)-}.
\]
We write \(\PP'\), \(\E'\) for conditioning on
\(\mathscr F_{r-}\). The forced deletions are functions of the
graph and the answers. No decision on installation is included
in these sigma-fields.

Between lists we update only the information on the labels.
For a site \(\alpha\) in an unprocessed cell of list \(r\),
write \(\mathcal A_\alpha^{\mathrm{sel}}\) for the event that its assigned slot is chosen
in this batch. If the remaining set of \(s\) slots in that cell
is \(D\), let \(j(\alpha)\) denote its assigned slot, with
\(j(\alpha)=\varnothing\) if it belongs to another grid. Then
\[
 \PP'(\mathcal A_\alpha^{\mathrm{sel}})
  =s^{-1}\ind_{\{j(\alpha)\in D\}}.
\]
This holds also conditionally on the unknown marks, since the
previous lists used choices in other cells. A positive answer
at a previously selected center can delete labels only within
distance
\[
 \max(40,T_0^{-3},R_n^{\mathrm{mark}})\le R(t)<96L(t)
\]
by \eqref{marks:geometry}, \eqref{marks:table} and
\eqref{marks:recipients}.
Thus at any new center the unprocessed suffix has lost no labels
to the previous lists. Misses on those lists remove only the
tested labels. The residual graph may nevertheless change the
conditional probabilities of the answers at the new centers.
Lemma~\ref{marks:graph} applies on that graph.
The past includes all earlier observations at frozen sites, whose
remaining suffixes may have missing labels. No remaining label at
any site has time less than \(n\).

For the single-site calculations let \(\alpha\) denote the chosen center.
Write \(\E'_\alpha\) for \(\E'\) conditioned also on its selection,
when this has positive probability. For an active center the hit
indicator \(I_\alpha=\ind_{\{(\alpha,n)\in\mathfrak D\}}\) has conditional
mean \(\pi'_\alpha\). With \(\mu_\alpha=\sigma_\alpha \mathfrak v_n\) and
\(\Delta_\alpha=\sigma_\alpha((1-2I_\alpha)\mathfrak v_{n+1}-\mathfrak v_n)\), we have
\begin{equation}\label{local:raw-law}
 \begin{aligned}
  0\le\pi_\alpha'&\le \mathfrak w_n,\qquad
  \left|\pi_\alpha'-\frac{\mathfrak w_n}{1+z_n}\right|
     \le \ct\mathfrak w_n\big(d^{400}t+t^{1-\beta}\big),\\
  |\E'_\alpha\Delta_\alpha|&\le \ct t^{15/8},\qquad
  \E'_\alpha|\Delta_\alpha|^h\le \ct_h t\quad (h\ge1),\\
  \Delta_\alpha^2+2\mu_\alpha\Delta_\alpha&=(1-q)t .
 \end{aligned}
\end{equation}
To verify this law, condition on \(\mathcal A_\alpha^{\mathrm{sel}}\) and the earlier
lists. By the status rules following \eqref{marks:recipients}
the active suffix at \(\alpha\) contains every \(l\) with
\(n\le l<m\). Delete it temporarily from the residual graph,
denote the partition function of the remaining graph by \(Z_-\),
and let \(a_l\) be the probability there that all remaining
neighbors of \((\alpha,l)\) are vacant. The suffix is a clique.
Accordingly the empty choice contributes \(Z_-\) to the full
partition function and a mark at \(l\) contributes
\(\mathfrak w_l a_l Z_-\). Hence, with \(z_n\) as in
\eqref{marks:weights},
\[
 \pi'_\alpha=\frac{\mathfrak w_n a_n}{1+s_\alpha},\qquad
 s_\alpha=\sum_{l=n}^{m-1}\mathfrak w_l a_l\le z_n .
\]
Monotonicity of \(\mathcal N_r\) and the one-label bound
\eqref{marks:deletion} on the reduced graph imply
\begin{align*}
 1-a_l
 &\le\sum_{r=n}^{m-1}\mathfrak w_r
       (|\mathcal N_{\min(l,r)}(\alpha)|+d^{400})\\
 &\le\ct d^{400}z_n+
       \ct\sum_{j\ge0}(q^jt)^{1-\beta}\\
 &\le\ct\left(d^{400}t+\frac{t^{1-\beta}}{1-q^{1-\beta}}\right)
 \le\ct'(d^{400}t+t^{1-\beta})=:\epsilon_n .
\end{align*}
In particular \(0\le z_n-s_\alpha\le z_n\epsilon_n\), and
\[
 \left|\pi'_\alpha-\frac{\mathfrak w_n}{1+z_n}\right|
 \le\mathfrak w_n\left(
   \frac{1-a_n}{1+s_\alpha}
   +\frac{z_n-s_\alpha}{(1+s_\alpha)(1+z_n)}\right)
 \le\mathfrak w_n(1+z_n)\epsilon_n.
\]

For \(c_n=(\mathfrak v_{n+1}-\mathfrak v_n)/(2\mathfrak v_{n+1})\)
the exact centering calculation in Lemma~\ref{marks:clock}
gives
\begin{align*}
 \E'_\alpha\Delta_\alpha
  &=2\sigma_\alpha\mathfrak v_{n+1}(c_n-\pi'_\alpha),\\
 |c_n-\pi'_\alpha|
  &\le |c_n-\mathfrak w_n/(1+z_n)|
       +\mathfrak w_n(1+z_n)\epsilon_n
   \le \ct(t^2+t\epsilon_n),\\
 \frac{d^{400}t^2+t^{2-\beta}}{t^{15/8}}
  &=d^{400}t^{1/8}+t^{1/8-\beta}
   \le d^{400-A/8}+d^{-A(1/8-\beta)}=o_d(1).
\end{align*}
Here \(A=10^{14}\) and \(\beta=d^{-100}\).
The two possible sizes of the change yield
\(\E'_\alpha|\Delta_\alpha|^h\le(\ct t)^h+2^h\mathfrak w_n\).
The last identity of \eqref{local:raw-law} is the difference
of the squares of the two reports.
For an information query at a frozen site we use only
\(\pi'_\alpha\le\mathfrak w_n\), which includes a forced miss
at a deleted label. To derive the answer laws one may also
reveal all current slot choices first and then expose the
answers one list at a time. In this conditioning the selection
indicators are known. All bounds using the selection probability
\(p_{\circ}\) integrate over the slot choices in the current list
under \(\PP'\).

\subsection{State and trial laws}\label{update:state}

Fix \(T=T_n\) and a coherent state on \(J\subseteq\mathcal J\)
in the coordinates \eqref{algebra:coords}--\eqref{algebra:B},
with \(qT\le t_i\le T\). Assume the installed support and
the exterior data satisfy the hypotheses of
Theorem~\ref{admit:physical}, including the corresponding support
conditions before the first protection. In each trial with this
exterior the inverse exists and the active endpoint bounds
\eqref{admit:tails}--\eqref{admit:active} apply to all allowed
reports and cavities. It suffices to have these bounds on the
active restriction of the normalized inverse \(Z=\sqrt h\,G\sqrt h\).
Fix nested compact neighborhoods in \(\C_-\) of the allowed
cavities, each inside the interior of the next, with fixed
positive margins for the small corrections. The constants may
depend on these neighborhoods and \(q\). We display the
dependence on the phase gap separately. The remaining constants
are uniform in \(N,m,T,d\) and
in \(b\) above the specified lower bound.

With \(P,\mathcal P\) as in \eqref{algebra:kernels}, write
\[
 s_{ij}=|W_{ij}|^2,\qquad S=(s_{ij}),\qquad
 \Pi_{ij}=t_jW_{ij}^2,\qquad
 \sqrt t\,\Pi(\sqrt t)^{-1}=\mathcal P.
\]
We assume
\begin{equation}\label{update:assume}
 \max_{ij}|W_{ij}|\le \epsilon_0,\qquad
 \sup_i T\sum_j s_{ij}^2\le \ct T^{1/2},\qquad
 \Re(I-\mathcal P)\succeq gI,\qquad 0<g\le1/2 .
\end{equation}
Here \(\Re\) denotes the Hermitian part, which equals entrywise
real part for a complex symmetric matrix. In these two sections
the unindexed \(g\) in a gap or in \(L_g\) denotes a positive
real gap parameter. The semicircle reference value does not
enter these estimates. Put \(g_{\mathrm{ph}}=d^{-.05}\) and take
\(g=g_{\mathrm{ph}}\) in \eqref{update:assume}. All phase inverse
estimates below are uniform for gaps at least \(g_{\mathrm{ph}}/4\).
Choose \(\epsilon_0\) sufficiently small for the compact margins.
Smallness relative to the gap in the operator estimates follows
from \(T^{1/4-1/4000}=o(g_{\mathrm{ph}})\) for \(T\le d^{-A}\).
For any fixed \(C_0\), the bound \(C_0d^{-0.30}\) is less than
\(\epsilon_0\) for all sufficiently large \(d\). The row
fourth-power bound in \eqref{update:assume} is a separate
hypothesis. None of these assumptions involves a three-step
return probability.

An eligible active center has \(t_\alpha=T\) and \(\mu_\alpha=\sigma_\alpha \mathfrak v_n\).
Consider abstract two-point laws \(\E_\alpha\) for the change
\(\Delta=\mu'_\alpha-\mu_\alpha\), with \(\mu'_\alpha=\sigma_\alpha \mathfrak v_{n+1}\)
on a miss and \(\mu'_\alpha=-\sigma_\alpha \mathfrak v_{n+1}\) on a hit. Set
\(\vartheta=1-q\). It suffices for now to assume
\begin{equation}\label{update:clock}
 \left|\PP_\alpha(\mathrm{hit})-\frac{1-\sqrt{1-T}/\sqrt{1-qT}}{2}\right|
                                     \le \ct T^{3/2}.
\end{equation}
For the conditional laws in \eqref{local:raw-law} the error is
even \(O(T^{15/8})\), since
\[
 \left|\pi'_\alpha-\frac{\mathfrak v_{n+1}-\mathfrak v_n}{2\mathfrak v_{n+1}}\right|
   =\frac{|\E'_\alpha\Delta_\alpha|}{2\mathfrak v_{n+1}}.
\]
Indeed
\[
 c_n=\frac{\vartheta T}
 {2\mathfrak v_{n+1}(\mathfrak v_n+\mathfrak v_{n+1})}=O(T),
 \qquad
 \E_\alpha\Delta=2\sigma_\alpha\mathfrak v_{n+1}
      \big(c_n-\PP_\alpha(\mathrm{hit})\big).
\]
Subtracting \(\mu_\alpha^2\) from \((\mu_\alpha+\Delta)^2\),
then taking expectations and using \eqref{update:clock}, gives
\begin{equation}\label{update:mom}
 \begin{gathered}
 \Delta^2+2\mu_\alpha\Delta=\vartheta T,\qquad
 |\E_\alpha\Delta|+|\E_\alpha\Delta^2-\vartheta T|\le \ct T^{3/2},\\
 |\Delta|\le2,\qquad |\Delta|\le \ct T\ \text{on a miss},\qquad
 \E_\alpha|\Delta|^j\le \ct_j T\quad(j\ge1).
 \end{gathered}
\end{equation}
For distinct eligible centers we integrate each trial separately,
writing
\[
 \Sigma F_\alpha=\sum_\alpha\E_\alpha F_\alpha
 =\sum_\alpha\big[(1-\pi_\alpha)F_\alpha(\mathrm{miss})
                    +\pi_\alpha F_\alpha(\mathrm{hit})\big],
 \qquad \pi_\alpha=\PP_\alpha(\mathrm{hit}).
\]
These laws may depend on the given history and on the center.
No joint distribution of trial answers is required. In signed
sums \(\ell_\alpha\) is an arbitrary complex coefficient of
modulus at most one, fixed before observing the outcome at
\(\alpha\). We extend matrices by zero where necessary.
For a matrix \(Y\)
and \(\delta\ge0\) define
\[
 |Y|_\delta=\max\left\{\sup_i\sum_j e^{\delta d_\infty(i,j)}|Y_{ij}|,
              \ \sup_j\sum_i e^{\delta d_\infty(i,j)}|Y_{ij}|\right\}.
\]
It is a submultiplicative norm, by the triangle inequality.

\paragraph{Scale hierarchy guide.}
For the ordinary batches use \(R_{\mathrm{phys}}=R(T)\) and
\begin{equation}\label{update:radii}
   \gamma=T^{11d^2},\qquad D_{\mathrm{sep}}=D(T),\qquad L_{\mathrm{batch}}=L(T),\qquad
   R_{\mathrm{phys}}\ll\gamma^{-1}\ll D_{\mathrm{sep}}\ll L_{\mathrm{batch}}.
\end{equation}
Here \(R_{\mathrm{phys}}\) controls the tails and \(D_{\mathrm{sep}}\) is used for
separating corrections. For estimates on an individual state, the
two shorter choices of \eqref{admit:decay} are also available.
Use \(D_{\mathrm{sep}}=\lceil T^{-6}\rceil\) in case (i) and
\(D_{\mathrm{sep}}=\lceil T^{-7}\rceil\), \(T=\theta_1\), in case (ii),
with \(L_{\mathrm{batch}}=D_{\mathrm{sep}}\) in either case. In these two shorter versions take
\((R_{\mathrm{phys}},\gamma)\) from the corresponding line
of \eqref{admit:decay}. In all three versions
\[
 \gamma R_{\mathrm{phys}}\le 2T,\qquad \gamma D_{\mathrm{sep}}\ge T^{-3},\qquad
 L_g=C_*d^4\log(2/T)\le T^{-1/4000}.
\]
In fact \(\gamma R_{\mathrm{phys}}\le2T^{d^2}\) and
\(\gamma D_{\mathrm{sep}}\ge T^{-d^2}\) in \eqref{update:radii}.
The exponents in the two shorter versions are \(3-2=4-3=1\)
and \(3-6=4-7=-3\), respectively. Once the absolute constant
\(C_*\) has been fixed, \(u=\log(1/T)\ge A\log d\) gives
\[
 L_g T^{1/4000}
 \le C_*(1+u)e^{-(1/4000-4/A)u}=o_d(1).
\]
Every spatial weight below may use a fixed multiple of \(\gamma\).
The lower threshold on \(d\) may depend on that multiple.

At trial states with the exterior unchanged the active coordinates
remain within the bounds in \eqref{admit:y} on the enlarged
compact neighborhood. A kernel vector for any such replacement
would vanish on \(J\) by taking imaginary parts, hence would
already be a kernel vector before replacement. In particular
there is no additional invertibility condition on a passive
principal minor. The tails of \(W\) or \(B\) beyond
\(R_{\mathrm{phys}}\), with any indicated weight, are smaller
than \(T^k\) for every fixed \(k\), by
\eqref{admit:tails}--\eqref{admit:active}. This also holds for
normalizations by old endpoint factors when their ratios to
the new factors are bounded. The active restriction
\(G_{JJ}=h_J^{-1/2} Z_{JJ}h_J^{-1/2}\) has the same type of
tails because \(h_J\succeq cT I_J\). The weighted absolute sums
of \(G_{JJ}, Z_{JJ}, B,W\) with weight \(c\gamma\) are bounded by
\(T^{-\ct M}\), \(M=d^{35}\), for fixed \(c\). Indeed the near
weight is bounded and
\[
 (2R_{\mathrm{phys}}+1)^d\le T^{-12d^3},\qquad
 T\|G_{JJ}\|\le\ct,\qquad \|Z_{JJ}\|\le1,\qquad
 T(\|B\|+\|W\|)\le\ct
\]
by Lemma~\ref{algebra:ward}. We require no bound on the
magnitudes of the real hopping entries inside passive blocks
in applying these active estimates.
We use these full sums only in estimates with exponential decay.

\subsection{Changing a single report and inverting the phase operator}

By \eqref{algebra:compact} and \eqref{algebra:optical},
\begin{equation}\label{update:ward}
  \sum_j t_j s_{ij}\varrho_j\le \varrho_i,\qquad
  \|\mathcal P\|\le\|P\|\le1,\qquad
  T\sup_i\sum_j s_{ij}+T\|W\|\le\ct .
\end{equation}
For an initial defect of modulus at most \(\varepsilon\le1\)
the first two upper bounds become \(\varrho_i+\ct\varepsilon\) and
\(1+\ct\varepsilon\), respectively, by the same row inequality
and the Schur test with the positive weight \(\sqrt t\,\varrho\).
For the moment the initial state is coherent.

Denote the variables at the new report, with cavities unchanged,
by primes. The three scalar identities
\[
 p'_\alpha=p_\alpha/(1-\Delta p_\alpha),\qquad
 \sqrt{A'_\alpha}=\sqrt{A_\alpha}/(1-\Delta p_\alpha),\qquad
 (y'_\alpha-y_\alpha)/(bA_\alpha)=\Delta/(1-\Delta p_\alpha)
\]
follow from \eqref{algebra:coords}. The denominator is
\(k'_\alpha/k_\alpha\ne0\). In particular \eqref{algebra:singlecoh} gives
\begin{equation}\label{update:rank}
 \begin{aligned}
  H^\alpha&=B'-\diag(p')=W-\Delta {\mathbf v}_\alpha {\mathbf v}_\alpha^{\trp},&
    {\mathbf v}_\alpha&=W_{\cdot\alpha},\\
  W'&=\off H^\alpha,&
  \mathfrak e_i&=p'_i-B'_{ii}=\Delta W_{i\alpha}^2 .
 \end{aligned}
\end{equation}
The incident off-diagonal entries are
unchanged since \(W_{\alpha \alpha}=0\). Let
\(\Pi'_{ik}=t'_k(W'_{ik})^2\), \(s'_{ik}=|W'_{ik}|^2\).
Since \(s'_{ik}\le |H^\alpha_{ik}|^2\le
2s_{ik}+8s_{i\alpha}s_{k\alpha}\), symmetry,
\eqref{update:assume} and \eqref{update:ward} give
\[
 T\sum_k(s'_{ik})^p\le\ct_p T\Big(\sum_k s_{ik}^p+
           s_{i\alpha}^p\sum_k s_{k\alpha}^p\Big)
 \le\ct T^{(p-1)/2}\qquad(p=1,2).
\]
Moreover
\begin{equation}\label{update:prime}
 \|\mathcal P'-\mathcal P\|_{\HS}+\|P'-P\|_{\HS}\le \ct T^{1/4}.
\end{equation}
For either square function \(\Psi(z)=z^2\) or \(\Psi(z)=|z|^2\),
\[
 |\Psi(z+v)-\Psi(z)|\le2|z||v|+|v|^2 .
\]
Changing just the endpoint weights therefore costs at most
\(2(1-\sqrt q)^2 T^2\sum_k s_{\alpha k}^2\le\ct T^{3/2}\)
in squared Hilbert--Schmidt norm. At the new weights the
remaining difference has vanishing diagonal, and at \(i\ne k\)
its squared modulus is bounded by
\[
  \ct T^2\big(s_{ik}s_{i\alpha}s_{k\alpha}
                      +s_{i\alpha}^2s_{k\alpha}^2\big)
\]
by \eqref{update:rank}. Summing even over the diagonal on the
right gives
\begin{align*}
 T^2\sum_{i,k}(s_{ik}s_{i\alpha}s_{k\alpha}+s_{i\alpha}^2s_{k\alpha}^2)
 &\le T\sum_i s_{i\alpha}
     \sup_i\Big(T\sum_k s_{ik}s_{k\alpha}\Big)
              +\Big(T\sum_i s_{i\alpha}^2\Big)^2\\
 &\le\ct(T^{1/2}+T),
\end{align*}
since
\[
 T\sum_k s_{ik}s_{k\alpha}
 \le\Big(T\sum_k s_{ik}^2\Big)^{1/2}
      \Big(T\sum_k s_{\alpha k}^2\Big)^{1/2}\le\ct T^{1/2}.
\]
The square root yields \eqref{update:prime}.

\begin{lemma}[Spatial phase inverse]\label{update:inverse}
Let \(\Pi_1\) be \(\Pi\) at a coherent state satisfying
\eqref{update:assume}, or \(\Pi'\) after a single change of report
as above. One may also take the kernel of a state with the same
compactness, variance and spatial bounds, maximum defect at most
\(T^{1/4}\) and phase gap at least \(g/2\). For every principal
set \(F\subseteq J\)
and fixed \(c>0\),
\[
        |(I_F-(\Pi_1)_{FF})^{-1}|_{c\gamma}\le\ct L_g .
\]
\end{lemma}

\begin{proof}
Let \(t^{(1)}\) be the diagonal of variances for \(\Pi_1\) and
\(Q_1=(I+\Pi_1)/2\). Write
\(H=\sqrt{t^{(1)}}\,\Pi_1(\sqrt{t^{(1)}})^{-1}\).
By \eqref{update:ward}, \eqref{update:prime} and the respective
gap hypotheses, in all three cases
\[
    \|H\|\le1+\ct T^{1/4},\qquad
    \Re H\preceq(1-g/2)I.
\]
In the single-report case the second inequality uses
\(\|\mathcal P'-\mathcal P\|\le\ct T^{1/4}\le g/2\).
Consequently, with \(c_g=g/16\),
\begin{align*}
 \|(I+H)f/2\|^2
 &=\tfrac14\big(\|f\|^2+2\Re\langle f,Hf\rangle+\|Hf\|^2\big)\\
 &\le\tfrac14\big(1+2(1-g/2)+(1+\ct T^{1/4})^2\big)\|f\|^2\\
 &\le (1-c_g)^2\|f\|^2 ,
\end{align*}
because \(T^{1/4}/g\le4d^{-A/4+.05}\). This is the
Euclidean contraction of the conjugated \(Q_1\).

We claim that \(Q_1\) admits a weight \(\varrho^{(1)}\asymp1\) satisfying
\[
  \sum_k |(Q_1)_{ik}| \varrho^{(1)}_k
       \le (1+\ct T^{1/4})\varrho^{(1)}_i .
\]
For the coherent and small-defect cases take \(\varrho^{(1)}=\varrho\).
For the single change of report, \(t'_\alpha\le t_\alpha\) and
\eqref{update:rank} give
\begin{align*}
  \sum_k t'_k s'_{ik} \varrho_k
     &\le \varrho_i+\ct |W_{i\alpha}|T\sum_k |W_{ik}W_{k\alpha}|
                 +\ct s_{i\alpha}T\sum_k s_{k\alpha}
      \le \varrho_i+\ct |W_{i\alpha}|,\\
  T\sum_k s'_{ik}|W_{k\alpha}|
     &\le \Big(T\sum_k s'_{ik}\Big)^{1/2}
          \Big(T\sum_k s'_{ik}s_{k\alpha}\Big)^{1/2}
      \le\ct T^{1/4}.
\end{align*}
In fact, for \(\varrho^{(1)}_i=\varrho_i(1+\ct_0|W_{i\alpha}|)\)
these estimates give
\[
 \sum_k t'_k s'_{ik}\varrho^{(1)}_k
 \le\varrho_i+\ct|W_{i\alpha}|+\ct\ct_0T^{1/4}
 \le(1+\ct' T^{1/4})\varrho_i^{(1)}
\]
on choosing \(\ct_0\ge\ct/\min_i\varrho_i\). Taking the average
with \(I\) proves the claim for \(Q_1\).
All three kernels have the tails of Section~\ref{update:state}.
The contraction and the weighted row bound persist under
compression, so we work on \(F\) for the rest of the proof.

For a matrix \(Q\) on \(F\), let \(Q_{[v]}\) have entries
\(e^{v d_\infty(i,k)}|Q_{ik}|\). The triangle inequality gives
\((Q^j)_{[v]}\le(Q_{[v]})^j\) entrywise for \(v\ge0\).
At \(v=(c+1)\gamma\) the near part of the row bound grows by
a factor at most \(e^{2(c+1)T}\), and the weighted far part
costs \(O(T^2)\). Thus
\[
 (Q_1^j)_{[v]}\varrho^{(1)}
   \le ((Q_1)_{[v]})^j\varrho^{(1)}
   \le (1+\ct'T^{1/4})^j\varrho^{(1)}.
\]
For \(j\le n_g=\lceil L_g\rceil\) the last multiplier is at
most \(\exp(\ct''T^{1/4-1/4000})\). For \(j>n_g\), split
each row at \(jD_{\mathrm{sep}}\). Since \(\varrho^{(1)}\asymp1\),
\[
 \sum_{k:\,d_\infty(i,k)>jD_{\mathrm{sep}}}|(Q_1^j)_{ik}|
   \le\ct\exp\big[j(\ct'T^{1/4}-\gamma D_{\mathrm{sep}})\big]
   \le\ct e^{-j}.
\]
Inside, by Cauchy--Schwarz and the Euclidean bound, it is at most
\[
 \ct (3jD_{\mathrm{sep}})^{d/2}(1-c_g)^j
 \le\ct\exp\big(\tfrac d2\log(3jD_{\mathrm{sep}})-c_gj\big)
 \le\ct e^{-c_gj/2}.
\]
Indeed \(\log D_{\mathrm{sep}}\le\ct d^2\log(2/T)\), so the last inequality
holds at \(n_g\) by \(c_g n_g\ge c C_*d^{3.95}\log(2/T)\),
and persists by the decrease of \(\log(3jD_{\mathrm{sep}})/j\).
For \(D=(I_F-(\Pi_1)_{FF})^{-1}\), the identity
\(I-Q_1=(I-\Pi_1)/2\) on the compressed space gives
\begin{align*}
 D&=\tfrac12\sum_{j\ge0}Q_1^j,\\
 \|D\|_{\infty\to\infty}
 &\le\ct\left(n_g+1+\sum_{j>n_g}(e^{-j}+e^{-c_gj/2})\right)
 \le\ct'(L_g+c_g^{-1})\le\ct''L_g .
\end{align*}
It remains to put the exponential weight on this \emph{inverse}.
For a real one-Lipschitz function \(\varphi\), define
\(E=\diag(e^{c\gamma\varphi(i)})\) and
\(D_\varphi=E\Pi_1 E^{-1}-\Pi_1\), still on \(F\). Splitting
at \(R_{\mathrm{phys}}\) gives
\begin{align*}
 \|D_\varphi\|_{\infty\to\infty}
 &\le(e^{c\gamma R_{\mathrm{phys}}}-1)\|\Pi_1\|_{\infty\to\infty}
                                  +O(T^2)\le\ct T ,\\
 \|D D_\varphi\|_{\infty\to\infty}
 &\le\ct T L_g\le\ct T^{1-1/4000}<1/2 .
\end{align*}
The factorization
\[
 E(I-\Pi_1)E^{-1}=(I-\Pi_1)(I-D D_\varphi)
\]
now yields
\(\|E D E^{-1}\|_{\infty\to\infty}\le 2\ct L_g\).
Taking \(\varphi(k)=-d_\infty(i,k)\) gives the desired weighted
sum at row \(i\). Finally
\(t^{(1)}\Pi_1=\Pi_1^{\trp}t^{(1)}\) implies
\(t^{(1)}D=D^{\trp}t^{(1)}\), and the column bound follows
since \(qT\le t_i^{(1)}\le T\).
\end{proof}

\subsection{The exact correction after an observation}

We change the cavities, keeping the primed reports. In the
notation of Lemma~\ref{algebra:reset}, seek \(x\) such that
\begin{equation}\label{update:x}
 p_i''=p_i'+A_i' x_i,\qquad
 \kappa_i''-\kappa_i=-\frac{R_i}{b}
                        \frac{x_i}{1+(A_i'/p_i')x_i}.
\end{equation}
By \eqref{algebra:kreset}, the change in \(y'_i\) is
\(-bA'_i t'_i x_i\). Formula \eqref{algebra:compact} guarantees
that the corrected cavities remain in the enlarged compact set for
\(\|x\|_\infty\) sufficiently small. For \(L=\diag(t'_i x_i)\),
the change of potential gives \((I-B'L)^{-1}B'\) in the primed
endpoint factors. We separate the change at \(i\) from that on
\(I_i=J\setminus\{i\}\) by introducing
\begin{align}
 x_i(z_i)&=-z_i/(1+(2\mu_i'-t_i'p_i')z_i),\nonumber\\
 \mathcal F_i(z)&=\mathfrak e_i-
 B'_{iI_i} L_{I_i}(I_{I_i}-B'_{I_iI_i}L_{I_i})^{-1}B'_{I_i i},
                       \qquad L_{kk}=t'_k x_k(z_k).
 \label{update:map}
\end{align}
On a fixed small ball the denominators in \eqref{update:map}
are bounded away from zero by \eqref{algebra:compact}, and
\(\|B'L\|\le\ct\|x\|_\infty<1/2\). First set \(L_{ii}=0\).
Expanding the restricted resolvent in powers of \(L_{I_i}\),
the diagonal in the primed normalization is
\[
 B'_{ii}
   +B'_{iI_i}L_{I_i}(I_{I_i}-B'_{I_iI_i}L_{I_i})^{-1}B'_{I_i i}
  =p'_i-\mathcal F_i(z).
\]
At a fixed point this equals \(p'_i-z_i\). Restoring the entry
\(L_{ii}=t_i'x_i\) divides this expression by
\(1-t_i'x_i(p'_i-z_i)\). Changing the endpoint factors then
multiplies it by \(A_i''/A'_i\). To see the cancellation, omit
the subscript \(i\) in the next display and write
\(D=1-t'x(p'-z)\). By \eqref{algebra:Dx},
\begin{align*}
 D(B''_{ii}-p'')
 &= (p'-z)\big[1+2(\mu'-t'p')x-t'A'x^2\big]
       -(p'+A'x)\big[1-t'x(p'-z)\big]\\
 &= -z+\big[(2\mu'-t'p')(p'-z)-A'\big]x\\
 &= -z-\big[1+(2\mu'-t'p')z\big]x=0 .
\end{align*}
The terms of degree two in \(x\) cancel exactly, and
\(A'=1+(2\mu'-t'p')p'\). Hence a fixed point gives coherence
even for an input with an arbitrary admissible initial defect
\(\mathfrak e\).

\begin{lemma}[Nonlinear remainder]\label{update:rem}
Let \(\mathcal N(z)=\mathcal F(z)-\mathfrak e-\Pi' z\).
On the small ball,
\begin{align}
 |\mathcal N_i(z)|&\le \ct\sum_k T s'_{ik}|z_k|^2,\nonumber\\
 \sum_k|\partial_k\mathcal N_i(z)|
     &\le \ct\left(\sum_k T s'_{ik}|z_k|^2\right)^{1/2}.
 \label{update:der}
\end{align}
With the weight \(e^{c\gamma d_\infty(i,k)}\) on the derivative sum
the second estimate holds with an extra \(O(T^2)\) on the right.
\end{lemma}

\begin{proof}
Expanding the inverse once in \eqref{update:map}, the term
linear in \(L\) differs from \((\Pi'z)_i\) by at most
\(\ct\sum_k T s'_{ik}|z_k|^2\) since \(x_k=-z_k+O(|z_k|^2)\).
For \(B'_0=B'_{I_i I_i}\) and \(L_0=L_{I_i}\), the remaining term is
\[
 -B'_{iI_i}L_0 (I-B'_0L_0)^{-1}B'_0 L_0 B'_{I_i i}.
\]
The central factor \((I-B'_0L_0)^{-1}B'_0\) has norm at most
\(\ct/T\). Since the outer factors are transposes, the modulus
is bounded by
\[
 \frac{\ct}{T}\|B'_{iI_i}L_{I_i}\|^2
       \le\ct\sum_k T s'_{ik}|z_k|^2 .
\]
For the derivative consider the row
\[
       Y=B'_{iI_i}(I_{I_i}-L_{I_i}B'_{I_iI_i})^{-1}.
\]
Let \(U_0=(I-B'_0L_0)^{-1}\). The inverse
rule and the identity \(I+L_0 U_0 B'_0=(I-L_0B'_0)^{-1}\) give
\begin{align*}
 \dd(L_0 U_0)
 &= (\dd L_0) U_0+L_0 U_0 B'_0(\dd L_0) U_0
   = U_0^{\trp}(\dd L_0) U_0,\\
 \partial_k\mathcal F_i(z)
 &=-t'_k x'_k(z_k)Y_k^2\quad(k\ne i),\qquad
      \partial_i\mathcal F_i(z)=0 .
\end{align*}
The square here is bilinear, since \(B'_0\) is symmetric.
Using \(Y-B'_{iI_i}=B'_{iI_i}L_0 U_0 B'_0\), we have
\[
 \sqrt T\,\|Y-B'_{iI_i}\|_2
 \le\ct T^{-1/2}\|B'_{iI_i}L_0\|_2
 \le\ct\Big(\sum_k T s'_{ik}|z_k|^2\Big)^{1/2}.
\]
Subtracting \(\Pi'_{ik}\), we find for \(k\ne i\)
\[
  \partial_k\mathcal N_i
   =-t'_k(1+x'_k(z_k))(B'_{ik})^2
    -t'_k x'_k(z_k)(Y_k-B'_{ik})(Y_k+B'_{ik}).
\]
Since \(x'_k(z_k)=-[1+(2\mu'_k-t'_k p'_k)z_k]^{-2}\), we
have \(|1+x'_k(z_k)|\le\ct |z_k|\). Cauchy--Schwarz and
\(\sqrt T(\|Y\|_2+\|B'_{iI_i}\|_2)\le\ct\) yield
\[
 \sum_k|\partial_k\mathcal N_i|
 \le \ct T\sum_k s'_{ik}|z_k|+
        \ct\sqrt T\,\|Y-B'_{iI_i}\|
 \le\ct\Big(\sum_k T s'_{ik}|z_k|^2\Big)^{1/2}.
\]
Within distance \(R_{\mathrm{phys}}\) the extra weight is bounded.
For the remaining entries, the same inverse formula with
\(L_{ii}=0\) identifies \(Y\) with row \(i\) on \(I_i\) of the physical
update omitting the correction at \(i\), normalized by the primed
factors. The ratios of primed to corrected factors are bounded
by \eqref{algebra:Dx}. Hence the tails of
Section~\ref{update:state} give
\[
 T\sum_{k:\,d_\infty(i,k)>R_{\mathrm{phys}}}
  e^{c\gamma d_\infty(i,k)}(|Y_k|^2+s'_{ik})=O(T^2)
\]
throughout the small ball, as required for the derivative.
\end{proof}

\begin{theorem}[Reset after one observation]\label{update:reset}
Under the hypotheses of Section~\ref{update:state}, each outcome
at a center \(\alpha\) has an exact reset \eqref{update:x} on
all of \(J\). Denote the solution of \eqref{update:map} and the
corresponding correction by \(z^{[\alpha]},x^{[\alpha]}\).
Let \(E_{i\alpha}=\max_\Delta|z_i^{[\alpha]}/\Delta|\)
over the two outcomes. Both changes are nonzero since
\(0<\mathfrak v_n<\mathfrak v_{n+1}\).
For any fixed spatial multiplier \(c>0\),
\begin{align}
 |z_i^{[\alpha]}-\Delta W_{i\alpha}^2|
      &\le \ct|\Delta|L_g T^{1/2}e^{-c\gamma d_\infty(i,\alpha)},
                       \label{update:profile}\\
 \sup_i\sum_\alpha T E_{i\alpha}^2&\le \ct T^{1/2}L_g^2,\qquad
 \sup_\alpha\sum_i T E_{i\alpha}^2\le \ct T^{1/2}L_g^2,\label{update:envelope}\\
 \sup_i\sum_\alpha|\E_\alpha x_i^{[\alpha]}|&\le \ct T^{1/4}L_g^2 .
                  \label{update:xmean}
\end{align}
Here \(|x_i^{[\alpha]}|\le \ct|\Delta| E_{i\alpha}\), and the mean bound also
holds for \(z_i^{[\alpha]}\) and for \(\kappa_i''-\kappa_i\).
\end{theorem}

\begin{proof}
Fix a center and an outcome. Write \(z=\mathfrak e+\delta z\)
and solve
\begin{equation}\label{update:fp}
 \delta z=(I-\Pi')^{-1}\big(\Pi'\mathfrak e+
                   \mathcal N(\mathfrak e+\delta z)\big).
\end{equation}
Use the norm
\(\|u\|_{\infty,\alpha}=\max_i e^{c\gamma d_\infty(i,\alpha)}|u_i|\).
The row fourth-power bounds hold with any fixed multiple of the
spatial weight by Section~\ref{update:state}. In particular
\begin{align*}
 e^{c\gamma d_\infty(i,\alpha)}T\sum_k s'_{ik}s_{k\alpha}
 &\le \Big(T\sum_k e^{2c\gamma d_\infty(i,k)}(s'_{ik})^2\Big)^{1/2}
      \Big(T\sum_k e^{2c\gamma d_\infty(k,\alpha)}s_{k\alpha}^2\Big)^{1/2}
 \le\ct T^{1/2}.
\end{align*}
Since \(|\mathfrak e_k|=|\Delta|s_{k\alpha}\le2\epsilon_0^2\),
\eqref{update:der} gives
\[
 \|\Pi'\mathfrak e\|_{\infty,\alpha}+
 \|\mathcal N(\mathfrak e)\|_{\infty,\alpha}\le\ct|\Delta|T^{1/2}.
\]
For \(\|\delta z\|_{\infty,\alpha}\le\ct_1|\Delta|L_g T^{1/2}\),
the row quantity in \eqref{update:der} satisfies
\begin{align*}
 T\sum_k s'_{ik}|\mathfrak e_k+\delta z_k|^2
 &\le 2|\Delta|^2\sup_k s_{k\alpha}
             \Big(T\sum_k s'_{ik}s_{k\alpha}\Big)
        +2\|\delta z\|_\infty^2 T\sum_k s'_{ik}\\
 &\le \ct|\Delta|^2(T^{1/2}+\ct_1^2 L_g^2 T).
\end{align*}
Conjugating a derivative entry \((i,k)\) by the norm weight
costs at most \(e^{c\gamma d_\infty(i,k)}\). The weighted
derivative estimate and Lemma~\ref{update:inverse} therefore
bound the Lipschitz constant of \eqref{update:fp} by
\[
 \ct L_g\big(T^{1/4}+\ct_1L_g T^{1/2}\big)
 \le\ct\big(T^{1/4-1/4000}+\ct_1 T^{1/2-2/4000}\big)<1/2 .
\]
Choose \(\ct_1\) large enough to include twice the norm of the
image of zero, then take \(d\) large. Iteration from zero yields
a measurable solution and proves \eqref{update:profile}. The
iterates are independent of the weight. Thus the same solution
works for any fixed finite list of spatial multipliers, with
\(d\) sufficiently large after that list has been fixed.

By Lemma~\ref{update:inverse} and the Schur test, the Euclidean
norm of \((I-\Pi')^{-1}\) is at most \(\ct L_g\), and \(T(s'_{ik})\)
has bounded norm by its row and column sums. Entrywise,
\begin{equation}\label{update:smallremainder}
 |z_i|^2\le |z_i||\mathfrak e_i|+\|\delta z\|_\infty|z_i|
 \le\tfrac12(|z_i|^2+|\mathfrak e_i|^2)+\|\delta z\|_\infty |z_i|.
\end{equation}
Apply \((I-\Pi')^{-1}\) to
\((I-\Pi')z=\mathfrak e+\mathcal N(z)\).
By \eqref{update:der} and \eqref{update:smallremainder},
\(\|\mathcal N(z)\|\le\ct\||z|^2\|_2\) and therefore
\begin{align*}
 \sqrt T\|z\|
 &\le\ct L_g\sqrt T\big(\|\mathfrak e\|+
        \|\mathfrak e\|_\infty\|\mathfrak e\|+
        2\|\delta z\|_\infty\|z\|\big)\\
 &\le\ct L_g|\Delta|T^{1/4}+\ct L_g^2 T^{1/2}\sqrt T\|z\| .
\end{align*}
The two factors on the right satisfy
\[
 \begin{aligned}
 \sqrt T\|\mathfrak e\|
   &=|\Delta|(T\sum_i s_{i\alpha}^2)^{1/2}\le\ct|\Delta|T^{1/4},\\
 \ct L_g^2 T^{1/2}&\le \ct d^{-A(1/2-2/4000)}\le1/2.
 \end{aligned}
\]
Absorbing the second term gives
\(\sqrt T\|z\|\le2\ct L_g|\Delta| T^{1/4}\).
The maximum over answers is taken separately at each site, so
\[
 T\sum_i E_{i\alpha}^2
 \le\sum_{\Delta}T\|z^{[\alpha]}/\Delta\|^2\le\ct T^{1/2}L_g^2.
\]

For the row estimate in \eqref{update:envelope} we use a common
inverse for all trials. The equation is
\begin{equation}\label{update:old}
       (I-\Pi)z=\mathfrak e+(\Pi'-\Pi)z+\mathcal N(z)
\end{equation}
and we seek a bound for
\(H_{\mathrm{row}}=\sup_i(\sum_\alpha T E_{i\alpha}^2)^{1/2}\).
For an array \(U=(U_{i\alpha}(\Delta))\), use the row norm
\[
  \mathfrak n_i(U)=
    \left(\sum_\alpha T
       \max_\Delta\left|\frac{U_{i\alpha}(\Delta)}{\Delta}\right|^2\right)^{1/2}.
\]
The elementary estimate
\(\mathfrak n_i(DU)\le\sum_j|D_{ij}|\mathfrak n_j(U)\)
is valid for every common matrix \(D\), by Minkowski.
In particular \(\mathfrak n_i(z)\le H_{\mathrm{row}}\) and
\(\mathfrak n_i(\mathfrak e)=(T\sum_\alpha s_{i\alpha}^2)^{1/2}
\le\ct T^{1/4}\).
For \(k\ne i\) the full kernel difference is
\[
 \Pi'_{ik}-\Pi_{ik}
   =-\vartheta T\ind_{\{k=\alpha\}}W_{i\alpha}^2
      -2t'_k\Delta W_{ik} W_{i\alpha}W_{k\alpha}
      +t'_k\Delta^2 W_{i\alpha}^2W_{k\alpha}^2 .
\]
The diagonal is zero on both sides of the kernel comparison.
Applying this identity to \(z\) gives
\begin{align}
 \frac{|[(\Pi'-\Pi)z]_i|}{|\Delta|}
 &\le \ct T s_{i\alpha} E_{\alpha \alpha}
    +\ct |W_{i\alpha}|\sum_k T |W_{ik} W_{k\alpha} z_k|
    +\ct s_{i\alpha}\sum_k T s_{k\alpha}|z_k| .
 \label{update:pdiff}
\end{align}
In the middle term,
\[
 \sum_k T|W_{ik}W_{k\alpha}z_k|
 \le\Big(T\sum_k s_{ik}s_{k\alpha}\Big)^{1/2}
             \sqrt T\|z\|\le\ct L_g T^{1/2}.
\]
Since \(E_{\alpha\alpha}\le\ct\) and \(T\sum_k s_{k\alpha}\le\ct\),
the endpoint contributions in \eqref{update:pdiff} are bounded
by \(\ct s_{i\alpha}\). Consequently
\begin{align*}
 \mathfrak n_i((\Pi'-\Pi)z)
 &\le \ct\Big(T\sum_\alpha s_{i\alpha}^2\Big)^{1/2}
   +\ct L_g T^{1/2}\Big(T\sum_\alpha s_{i\alpha}\Big)^{1/2}
 \le\ct' T^{1/4}.
\end{align*}
Next split the kernel in \eqref{update:der} using
\(s'_{ik}\le2s_{ik}+\ct s_{i\alpha}s_{k\alpha}\).
After division by \(|\Delta|\) the second part costs at most
\(\ct s_{i\alpha}\), since \(E_{k\alpha}\) is bounded. For the first part
\eqref{update:smallremainder} gives
\[
 T\sum_k s_{ik}\frac{|z_k|^2}{|\Delta|}
 \le\ct T\sum_k s_{ik}\big(s_{k\alpha}^2+L_g T^{1/2} E_{k\alpha}\big).
\]
The row norm of \(s_{k\alpha}^2\) with mass \(T\) is at most
\(\sup_\alpha s_{k\alpha}(T\sum_\alpha s_{k\alpha}^2)^{1/2}
\le\ct T^{1/4}\). Thus
\begin{align*}
 \mathfrak n_i(\mathcal N(z))
 &\le\ct T^{1/4}+\ct T\sum_k s_{ik}
                 (T^{1/4}+L_g T^{1/2}\mathfrak n_k(z))\\
 &\le\ct'(T^{1/4}+L_g T^{1/2}H_{\mathrm{row}}),\\
 H_{\mathrm{row}}
 &\le\ct\|(I-\Pi)^{-1}\|_{\infty\to\infty}
                (T^{1/4}+L_g T^{1/2}H_{\mathrm{row}})\\
 &\le\ct' L_g(T^{1/4}+L_g T^{1/2}H_{\mathrm{row}}),
\end{align*}
where the estimate for \(H_{\mathrm{row}}\) uses \eqref{update:old} after taking
the supremum in \(i\).
As \(L_g^2T^{1/2}\le T^{1/2-2/4000}\), this proves the other
bound in \eqref{update:envelope}.

For the mean in \eqref{update:old} the source costs
\(\sum_\alpha|\E_\alpha \mathfrak e_i|\le \ct T^{3/2}\sum_\alpha s_{i\alpha}\le \ct T^{1/2}\).
Using \eqref{update:der}, \(\E_\alpha|\Delta|^2\le\ct T\)
and \eqref{update:envelope}, we find
\begin{align*}
 \Sigma|\mathcal N_i(z)|
 &\le \ct\sum_{\alpha,k}T^2(s_{ik}+s_{i\alpha}s_{k\alpha})E_{k\alpha}^2\\
 &\le\ct \Big(T\sum_k s_{ik}\Big)\sup_k\sum_\alpha T E_{k\alpha}^2\\
 &\quad+\ct\Big(T\sum_\alpha s_{i\alpha}\Big)
                 \sup_{k,\alpha}s_{k\alpha}\sup_\alpha\sum_k T E_{k\alpha}^2\\
 &\le\ct' T^{1/2}L_g^2 .
\end{align*}
Since \(W_{\alpha\alpha}=0\), \eqref{update:profile} gives
\(E_{\alpha\alpha}\le\ct L_g T^{1/2}\).
Restoring \(|\Delta|\) in \eqref{update:pdiff} and summing
expectations, we bound the first term by
\(\ct T^2\sum_\alpha s_{i\alpha}E_{\alpha\alpha}
\le\ct L_gT^{3/2}\). The other two terms have total cost at most
\begin{equation}\label{update:mix}
  \ct\sum_{\alpha,k} T^2\big(|W_{i\alpha}W_{ik}W_{k\alpha}|+s_{i\alpha}s_{k\alpha}\big)
                    E_{k\alpha}\le \ct T^{1/4}L_g .
\end{equation}
To prove \eqref{update:mix}, use
\(2|W_{i\alpha}W_{ik}|\le s_{i\alpha}+s_{ik}\) and
\(s_{k\alpha}\le\ct|W_{k\alpha}|\). By Cauchy--Schwarz,
\begin{align*}
 T\sum_k |W_{k\alpha}| E_{k\alpha}
 &\le \Big(T\sum_k s_{k\alpha}\Big)^{1/2}
        \Big(T\sum_k E_{k\alpha}^2\Big)^{1/2}
 \le\ct T^{1/4}L_g,\\
 T\sum_\alpha |W_{k\alpha}| E_{k\alpha}
 &\le \Big(T\sum_\alpha s_{k\alpha}\Big)^{1/2}H_{\mathrm{row}}
 \le\ct T^{1/4}L_g.
\end{align*}
The remaining sum uses \(T\sum_j s_{ij}\le\ct\).
The absolute row sums of the common inverse in \eqref{update:old}
are \(O(L_g)\), giving
\[
 \sup_i\sum_\alpha|\E_\alpha z_i^{[\alpha]}|
 \le\ct L_g(T^{1/2}L_g^2+T^{1/4}L_g)\le\ct T^{1/4}L_g^2.
\]
Finally \(x_i=-z_i+O(|z_i|^2)\) and
\(\kappa_i''-\kappa_i=-(R_i/b)x_i+O(|x_i|^2)\)
with a common, bounded linear coefficient by \eqref{update:x}.
The remainders have total expectation at most
\(\ct\sup_i\Sigma |z_i|^2\le\ct T^{1/2}L_g^2\)
by \eqref{update:envelope} and \eqref{update:mom}.
This proves \eqref{update:xmean}.
\end{proof}

\begin{corollary}\label{update:small}
Let an admissible state have phase gap at least \(g/2\), the
compactness, variance and spatial bounds of
Section~\ref{update:state} and maximum defect
\(\varepsilon\le T^{1/4}\). There is a measurable coherent
correction with \(\|x\|_\infty\le \ct L_g\varepsilon\).
This assertion requires no fourth-power bound.
\end{corollary}

\begin{proof}
On the ball of radius \(\ct_1L_g\varepsilon\) the map
\(z\mapsto(I-\Pi)^{-1}(\mathfrak e+\mathcal N(z))\)
has Lipschitz constant at most \(\ct\ct_1L_g^2\varepsilon
\le\ct\ct_1T^{1/4-2/4000}\), by Lemmas~\ref{update:inverse}
and~\ref{update:rem} and the modified Ward estimate.
The image of zero has norm at most \(\ct L_g\varepsilon\),
so the same iteration works for \(\ct_1\ge2\ct\).
\end{proof}

\subsection{Endpoint factors and the change of a row}

For any exact reset with \(x\) as above, set
\begin{align}
 \widehat L&=L(I-\diag(p')L)^{-1},\qquad \mathsf X^\alpha=T^{-1}\widehat L,
                         \nonumber\\
 \upsilon_i&=\frac{\sqrt{1+(2\mu'_i-2t'_i p'_i)x_i-t'_i A'_i x_i^2}}
                  {1-t'_i p'_i x_i},\qquad V^\alpha=\diag(\upsilon_i).
                  \label{update:end}
\end{align}
The square root is the branch near one. Its choice is consistent
with \eqref{algebra:coords} by continuity in \(x\). For a single
observation on the common old state the resulting \(W^\alpha\) satisfies
\begin{align}
  W^\alpha&=\off\big[V^\alpha(H^\alpha+R^\alpha)V^\alpha\big],\nonumber\\
  T R^\alpha&=(T H^\alpha)\mathsf X^\alpha(I-T H^\alpha \mathsf X^\alpha)^{-1}(T H^\alpha),\label{update:R}\\
  W^\alpha_{ij}&=\upsilon_i \upsilon_j(W_{ij}+\xi^\alpha_{ij}),\qquad
  \xi^\alpha_{ij}=-\Delta W_{i\alpha}W_{\alpha j}+R^\alpha_{ij}\quad(i\ne j).
                  \label{update:xi}
\end{align}
Here \(R^\alpha\) includes its diagonal and we put \(\xi^\alpha_{ii}=0\). In fact \(H^\alpha=-\mathcal R_\kappa(\mu')\)
and \(\widehat L\) is the factor \(X_x\) in \eqref{algebra:rreset}.
The term \(xU^{-1}\) there is diagonal, and
\[
 H^\alpha(I-\widehat L H^\alpha)^{-1}
   =H^\alpha+H^\alpha\widehat L(I-H^\alpha\widehat L)^{-1}H^\alpha .
\]
This gives \eqref{update:R} and \eqref{update:xi}, since \(V^\alpha\)
is the endpoint factor \(D_x U^{-1}\). All inverses are uniformly
bounded by \(T\|H^\alpha\|+T\|\diag p'\|\le\ct\) and smallness of
\(\|x\|_\infty\).

For a scalar \(d^\alpha_i\) equal to \((\mathsf X^\alpha)_{ii}\), \(\log \upsilon_i\), \(\upsilon_i-1\),
\(\upsilon_i^2-1\) or \(|\upsilon_i|^2-1\), we have
\begin{align}
 |d_i^\alpha|&\le \ct|\Delta| E_{i\alpha},\qquad
 |d_\alpha^\alpha|\le \ct|\Delta| L_g T^{1/2},\nonumber\\
 \sup_i\Sigma |d_i^\alpha|^2&\le \ct T^{1/2}L_g^2,\qquad
 \sup_i\sum_\alpha|\E_\alpha d_i^\alpha|\le \ct T^{1/4}L_g^2 .
                         \label{update:umom}
\end{align}
For the branch with \(\log 1=0\), the first-order terms are
\begin{align*}
 \log\upsilon_i
  &=\tfrac12\log(1+2(\mu'_i-t'_ip'_i)x_i-t'_iA'_ix_i^2)
      -\log(1-t'_ip'_ix_i)\\
  &=(\mu'_i-t'_ip'_i)x_i+t'_ip'_ix_i+O(|x_i|^2)
   =\mu'_i x_i+O(|x_i|^2),\\
 (\mathsf X^\alpha)_{ii}
  &=(t_i'/T)x_i+O(|x_i|^2),\\
 \upsilon_i^2-1&=2\mu'_i x_i+O(|x_i|^2),\qquad
 |\upsilon_i|^2-1=2\Re(\mu'_i x_i)+O(|x_i|^2).
\end{align*}
The coefficients are uniform by \eqref{algebra:compact}.
For \(\alpha\ne i\) each linear map is common to all trials.
The potentially different coefficient at \(\alpha=i\) costs
only \(\ct L_g T^{1/2}\E_i|\Delta|\) by \eqref{update:profile}.
Thus, using \eqref{update:envelope} and \eqref{update:xmean},
\begin{align*}
 \Sigma|d_i^\alpha|^2
 &\le \ct\Sigma |x_i^{[\alpha]}|^2
  \le\ct'\sum_\alpha T E_{i\alpha}^2\le\ct''T^{1/2}L_g^2,\\
 \sum_\alpha|\E_\alpha d_i^\alpha|
 &\le\ct\left(\sum_\alpha|\E_\alpha x_i^{[\alpha]}|
            +\Sigma |x_i^{[\alpha]}|^2+L_g T^{3/2}\right)
  \le\ct' T^{1/4}L_g^2.
\end{align*}

\begin{lemma}[Common row bounds]\label{update:row}
For all centers and outcomes put
\[
     F_i^\alpha=\sum_k T(s_{ik}+s_{i\alpha}s_{k\alpha})E_{k\alpha}^2 .
\]
Then, uniformly for \(|\ell_\alpha|\le1\),
\begin{align}
 \sup_j|R^\alpha_{ij}|^2+T\|R^\alpha_{i,:}\|^2
      &\le \ct|\Delta|^2 F_i^\alpha,\notag\\
 \sup_{i,\alpha}F_i^\alpha\le \ct T^{1/2},\qquad &
 \sup_i\sum_\alpha T F_i^\alpha\le \ct T^{1/2}L_g^2 ,
                              \label{update:row2}\\
 \sup_{i,j}\sum_\alpha|\E_\alpha R^\alpha_{ij}|
 +\sup_i\left\|\sqrt T\sum_\alpha\ell_\alpha\E_\alpha R^\alpha_{i,:}\right\|
      &\le \ct T^{1/4}L_g^2 .\label{update:row1}
\end{align}
In particular \(\sup_i\Sigma(\sup_j|R^\alpha_{ij}|^2+
T\|R^\alpha_{i,:}\|^2)\le \ct T^{1/2}L_g^2\).
\end{lemma}

\begin{proof}
The \(i\)th row of \(T H^\alpha \mathsf X^\alpha\) has squared norm bounded by
\(\ct T|\Delta|^2 F_i^\alpha\) by \eqref{update:rank} and
\eqref{update:umom}. The rightmost \(T H^\alpha\) in \eqref{update:R}
has norm at most \(\ct\) and column norms at most \(\ct\sqrt T\).
This proves the first estimate. To obtain the uniform bound on
\(F_i^\alpha\), use \eqref{update:profile} before summing. It gives
\(E_{k\alpha}\le s_{k\alpha}+\ct L_g T^{1/2}\), whence
\begin{equation}\label{update:weightedcolumn}
 \begin{aligned}
 T\sum_k s_{ik}E_{k\alpha}^2
 &\le 2\sup_k s_{ik}\cdot T\sum_k s_{k\alpha}^2
        +\ct L_g^2T\cdot T\sum_k s_{ik}\\
 &\le\ct(T^{1/2}+L_g^2T)\le\ct' T^{1/2}.
 \end{aligned}
\end{equation}
Taking \(i=\alpha\) controls the second term in \(F_i^\alpha\)
as well, since the factor \(s_{i\alpha}\) is bounded.
For the sum over centers we have
\begin{align*}
 \sum_\alpha T F_i^\alpha
 &=\sum_k T s_{ik}\sum_\alpha T E_{k\alpha}^2
    +\sum_\alpha T s_{i\alpha}\sum_k T s_{k\alpha}E_{k\alpha}^2\\
 &\le \ct T^{1/2}L_g^2\sum_k T s_{ik}
    +\ct T^{1/2}\sum_\alpha T s_{i\alpha}
 \le\ct' T^{1/2}L_g^2 ,
\end{align*}
by \eqref{update:envelope} and \eqref{update:weightedcolumn}.

To prove \eqref{update:row1} take
\(\mathsf U=TW,\ \mathsf U_\alpha=T H^\alpha,\ r=\sqrt T W_{i,:}\) and
\(r_\alpha=\sqrt T H^\alpha_{i,:}\).
We test against a single coordinate or a unit vector \(f\),
using respectively
\[
 (\mathbf b,\mathbf b_\alpha)=
   (\sqrt T W_{\cdot j},\sqrt T H^\alpha_{\cdot j})
       \quad\text{or}\quad
   (\mathsf U f,\mathsf U_\alpha f).
\]
The quantities \(R^\alpha_{ij}\) and \(\sqrt T R^\alpha_{i,:} f\) both have
the form \(r_\alpha \mathsf X^\alpha(I-\mathsf U_\alpha \mathsf X^\alpha)^{-1}\mathbf b_\alpha\). All four vectors
have bounded norm. We claim
\begin{align}
 \Sigma(\|r_\alpha-r\|^2+\|\mathbf b_\alpha-\mathbf b\|^2)&\le \ct,\nonumber\\
 \Sigma(\|r_\alpha \mathsf X^\alpha\|^2+\|\mathsf X^\alpha \mathbf b_\alpha\|^2)&\le \ct T^{1/2}L_g^2 .
                             \label{update:aux}
\end{align}
By \eqref{update:rank}, the differences are multiples of
\(\sqrt T {\mathbf v}_\alpha\) or its transpose, with coefficients of modulus
\(|\Delta|\) times one of
\[
       |W_{i\alpha}|,\quad |W_{j\alpha}|,\quad
       \sqrt T\,|{\mathbf v}_\alpha^{\trp}f|.
\]
The sum with weight \(T\) of their squares before multiplication
by \(|\Delta|\) is bounded by \eqref{update:ward} and
\(\|TW f\|^2\le\ct\). As \(\E_\alpha|\Delta|^2\le\ct T\), the first
line follows. For the second line the fixed vectors \(r,\mathbf b\)
use \eqref{update:umom}. On the differences, multiplication by
\(\mathsf X^\alpha\) supplies the estimate
\[
 \|\mathsf X^\alpha\sqrt T {\mathbf v}_\alpha\|^2
    \le\ct T\sum_i E_{i\alpha}^2 s_{i\alpha}\le\ct T^{1/2}
\]
from \eqref{update:weightedcolumn}.

To isolate the term with a common coefficient, put
\(\mathsf Z_\alpha=(I-\mathsf U_\alpha\mathsf X^\alpha)^{-1}\).
The order of multiplication in the resolvent identity gives
\begin{align*}
 r_\alpha\mathsf X^\alpha\mathsf Z_\alpha\mathbf b_\alpha
 &= r\mathsf X^\alpha\mathbf b
   +(r_\alpha-r)\mathsf X^\alpha\mathbf b_\alpha
   +r\mathsf X^\alpha(\mathbf b_\alpha-\mathbf b)\\
 &\quad
   +r_\alpha\mathsf X^\alpha\mathsf Z_\alpha
                    \mathsf U_\alpha\mathsf X^\alpha\mathbf b_\alpha.
\end{align*}
By \eqref{update:aux}, \eqref{update:umom} and Cauchy--Schwarz,
\begin{align*}
 \Sigma |(r_\alpha-r)\mathsf X^\alpha\mathbf b_\alpha|
 &\le(\Sigma\|r_\alpha-r\|^2)^{1/2}
             (\Sigma\|\mathsf X^\alpha\mathbf b_\alpha\|^2)^{1/2}
  \le\ct T^{1/4}L_g ,\\
 \Sigma |r\mathsf X^\alpha(\mathbf b_\alpha-\mathbf b)|
 &\le(\Sigma\|r\mathsf X^\alpha\|^2)^{1/2}
             (\Sigma\|\mathbf b_\alpha-\mathbf b\|^2)^{1/2}
  \le\ct T^{1/4}L_g ,\\
 \Sigma |r_\alpha\mathsf X^\alpha\mathsf Z_\alpha
                    \mathsf U_\alpha\mathsf X^\alpha\mathbf b_\alpha|
 &\le\ct(\Sigma\|r_\alpha\mathsf X^\alpha\|^2)^{1/2}
             (\Sigma\|\mathsf X^\alpha\mathbf b_\alpha\|^2)^{1/2}
  \le\ct' T^{1/2}L_g^2.
\end{align*}
For the first term we take the expectation before the absolute
value. Since \(\mathsf X^\alpha\) is diagonal,
\[
 \left|r\left(\sum_\alpha\ell_\alpha\E_\alpha\mathsf X^\alpha\right)
       \mathbf b\right|
 \le\|r\|\,\|\mathbf b\|\sup_k
       \sum_\alpha|\E_\alpha(\mathsf X^\alpha)_{kk}|
 \le\ct T^{1/4}L_g^2 .
\]
For fixed \(i,j\) choose \(\ell_\alpha\) to align the means of
\(R^\alpha_{ij}\). For a fixed row and fixed coefficients take
the supremum over unit \(f\). These yield the two bounds in
\eqref{update:row1}.
\end{proof}

We need two more estimates when a set of active coordinates has
been designated for removal. In what follows \(P_D\) denotes
coordinate projection onto a set \(D\). For a family \((S_\alpha)_\alpha\)
its incoming multiplicity means \(\sup_i\#\{\alpha:i\in S_\alpha\}\).
\begin{proposition}[Bounds for subsequent groups]\label{update:groups}
Select either outcome separately for each center, allowing every
center to use the hit branch. Write \(\delta_\alpha W=W^\alpha-W\) and denote
the sum \(\sum_\alpha T f_\alpha\) by \(\Sigma_T f_\alpha\).
For arbitrary \(S_\alpha\subset J\) of cardinality and incoming multiplicity
at most \(m_1\ge1\), one has
\begin{align}
 \sup_i\Sigma_T T\|(\delta_\alpha W)_{i,:}\|^2&\le \ct,\qquad
             \Sigma_T\|T \delta_\alpha W f\|^2\le \ct\|f\|^2,\nonumber\\
 \sup_i\Sigma_T T\|P_{S_\alpha}W^\alpha e_i\|^2&\le \ct Tm_1,\qquad
      \Sigma_T\|P_{S_\alpha} T W^\alpha f\|^2\le \ct Tm_1\|f\|^2 .
                 \label{update:groupbounds}
\end{align}
Also \(\max |W^\alpha_{ij}|+T\|W^\alpha\|+
\sup_i\sqrt T\|W^\alpha_{i,:}\|\le \ct\).
\end{proposition}

\begin{proof}
The last bound follows directly from \eqref{update:rank},
\eqref{update:R} and \eqref{update:row2}, using compactness and
coherence for the operator bound. For the first row estimate the
rank term costs \(T\|(H^\alpha-W)_{i,:}\|^2\le \ct s_{i\alpha}\).
The contribution of the right endpoint to the squared row
norm with factor \(T\) is bounded by
\[
 T\sum_j|H^\alpha_{ij}|^2|\upsilon_j-1|^2
 \le\ct T\sum_j(s_{ij}+s_{i\alpha}s_{j\alpha})E_{j\alpha}^2
 =\ct F_i^\alpha .
\]
The left endpoint costs \(O(E_{i\alpha}^2)\) since
\(T\|H^\alpha_{i,:}\|^2\le\ct\). By \eqref{update:row2}
the remainder costs \(O(F_i^\alpha)\), while the removed
diagonal of \(H^\alpha\) costs \(O(Ts_{i\alpha}^2)\).
This gives the first row estimate by \eqref{update:envelope}.
For the restricted estimate use symmetry and the individual
bound \(|W^\alpha_{ij}|^2\le\ct(s_{ij}+s_{i\alpha}s_{j\alpha}+F_i^\alpha)\).
Counting the first term by incoming multiplicity and the
others by \(|S_\alpha|\le m_1\) gives
\[
 \Sigma_T T\|P_{S_\alpha}W^\alpha e_i\|^2
 \le\ct Tm_1\left(T\sum_j s_{ij}
             +T\sum_\alpha(s_{i\alpha}+F_i^\alpha)\right)
 \le\ct Tm_1 .
\]

For the vector bounds take a unit vector \(f\).
With \(\mathsf U,\mathsf U_\alpha\) as in the proof of Lemma~\ref{update:row}, the
rank term satisfies
\[
 \Sigma_T\|(\mathsf U_\alpha-\mathsf U)f\|^2
 \le 4T^3\sum_\alpha \|{\mathbf v}_\alpha\|^2 |{\mathbf v}_\alpha^{\trp}f|^2
 \le \ct\|TW f\|^2\le\ct .
\]
For any diagonal \(D^\alpha\) with entries bounded by \(\ct E_{i\alpha}\),
\[
 \Sigma_T\big(\|D^\alpha f\|^2+\|D^\alpha \mathsf U_\alpha f\|^2\big)
                              \le \ct T^{1/2}L_g^2 .
\]
Indeed the fixed vectors \(f,\mathsf U f\) use
\eqref{update:envelope}. On the rank term,
use \eqref{update:weightedcolumn} to get
\[
 \Sigma_T\|D^\alpha(\mathsf U_\alpha-\mathsf U)f\|^2
 \le4\sup_\alpha\|D^\alpha\sqrt T {\mathbf v}_\alpha\|^2
          \|TW f\|^2\le\ct T^{1/2}.
\]
Moreover
\[
    \|TR^\alpha f\|+T^{-1/2}\|TR^\alpha f\|_\infty\le \ct\|\mathsf X^\alpha \mathsf U_\alpha f\|.
\]
Indeed move \(\mathsf X^\alpha\) through the inverse in \eqref{update:R},
leaving \(\mathsf U_\alpha\) on the left with row norms \(O(\sqrt T)\).
Before removing the diagonal, the difference from \(\mathsf U_\alpha\) is
\[
 V^\alpha(\mathsf U_\alpha+TR^\alpha)(V^\alpha-I) +(V^\alpha-I)\mathsf U_\alpha+V^\alpha TR^\alpha .
\]
The sum of the squared norms of these three terms on \(f\)
is bounded after summation with weight \(T\) by
\[
 \ct\Sigma_T\big(\|(V^\alpha-I)f\|^2+
       \|(V^\alpha-I)\mathsf U_\alpha f\|^2+
       \|\mathsf X^\alpha\mathsf U_\alpha f\|^2\big)
 \le \ct T^{1/2}L_g^2.
\]
By \eqref{update:row2} and \eqref{update:assume} the removed
diagonal contributes at most
\[
 \ct T^2\sup_i\sum_\alpha T(s_{i\alpha}^2+F_i^\alpha)
 \le \ct T^{5/2}L_g^2\le \ct T^2 .
\]
This proves the first vector bound.

For the restricted bound use
\(V^\alpha\mathsf U_\alpha=V^\alpha\mathsf U
 +V^\alpha(\mathsf U_\alpha-\mathsf U)\). The two sources
of multiplicity are different. Writing \(\chi_\alpha=P_{S_\alpha}\),
we have
\begin{align*}
 \Sigma_T\|\chi_\alpha V^\alpha\mathsf U f\|^2
 &\le\ct T\sum_i\#\{\alpha:i\in S_\alpha\}
                       |(\mathsf U f)_i|^2\le\ct' Tm_1,\\
 \Sigma_T\|\chi_\alpha V^\alpha(\mathsf U_\alpha-\mathsf U)f\|^2
 &\le\ct T^3\sum_\alpha
      \left(\sum_{i\in S_\alpha}s_{i\alpha}\right)
                   |{\mathbf v}_\alpha^{\trp}f|^2\\
 &\le\ct' Tm_1\|TWf\|^2\le\ct'' Tm_1.
\end{align*}
The \(i\)-th coordinates of
\(V^\alpha(\mathsf U_\alpha+TR^\alpha)(V^\alpha-I) f\)
and \(V^\alpha TR^\alpha f\) are bounded in modulus by
\(\ct\sqrt T\|(V^\alpha-I) f\|\) and
\(\ct\sqrt T\|\mathsf X^\alpha \mathsf U_\alpha f\|\),
respectively. Summing over at most \(m_1\) coordinates and
including the cost of the diagonal yields
\[
 \Sigma_T\|P_{S_\alpha}TW^\alpha f\|^2
 \le\ct\big(Tm_1+Tm_1 T^{1/2}L_g^2+T^2\big)\le\ct' Tm_1,
\]
as in \eqref{update:groupbounds}.
\end{proof}

\subsection{The drift of the two kernels}

For \(F=P\) or \(F=\mathcal P\), denote by \(F'\) its value at
the changed report and by \(F^\alpha\) its value after the coherent
correction. With the transformation in \eqref{algebra:gamma}, let
\[
 Q_\alpha=I-\vartheta e_\alpha e_\alpha^{\trp},\qquad
 \mathcal X_\alpha(F)=F^\alpha-\Gamma_{Q_\alpha}(F).
\]
The inverse in \(\Gamma_{Q_\alpha}\) exists since
\(\|I-Q_\alpha\|=1-q\) and \(\|F\|\le1\). We retain the diagonal of
\(\Gamma_{Q_\alpha}(F)\).

\begin{theorem}[Kernel moments]\label{update:noise}
Under \eqref{update:assume} and \eqref{update:clock},
\begin{align}
 \|\mathcal X_\alpha(F)\|&\le \ct T^{1/4}L_g,\nonumber\\
 \left\|\sum_\alpha\ell_\alpha\E_\alpha \mathcal X_\alpha(F)\right\|
        &\le \ct T^{1/4}L_g^2,\qquad
 \Sigma\|\mathcal X_\alpha(F) f\|^2\le \ct T^{1/4}\|f\|^2 . \label{update:kernel}
\end{align}
The same estimates hold for adjoints and real parts.
The temporary kernels satisfy \(\|F^\alpha-F\|\le \ct T^{1/4} L_g\),
so the phase gap is at least \(g/2\).
\end{theorem}

\begin{proof}
Let \(p^\alpha=Fe_\alpha\), \(B_\alpha^0=\Gamma_{Q_\alpha}(F)-F\),
and \(N_\alpha=F'-F-B_\alpha^0\). For
\(\mathsf E_\alpha=e_\alpha e_\alpha^{\trp}\) we have \(\mathsf E_\alpha F \mathsf E_\alpha=0\)
since \(F_{\alpha\alpha}=0\). Therefore
\[
 (I-\vartheta \mathsf E_\alpha F)^{-1}=I+\vartheta \mathsf E_\alpha F,\qquad
 \sqrt{Q_\alpha}=I+(\sqrt q-1)\mathsf E_\alpha .
\]
In
\((I+(\sqrt q-1)\mathsf E_\alpha)(F+\vartheta F \mathsf E_\alpha F)
 (I+(\sqrt q-1)\mathsf E_\alpha)\)
all terms containing \(\mathsf E_\alpha F \mathsf E_\alpha\) vanish. This gives
\begin{equation}\label{update:B0}
 B_\alpha^0=(\sqrt q-1)(e_\alpha(p^\alpha)^{\trp}+p^\alpha e_\alpha^{\trp})
                            +\vartheta p^\alpha(p^\alpha)^{\trp}.
\end{equation}
The fourth-power hypothesis in \eqref{update:assume} gives
\[
 \|p^\alpha\|^2
   = T\sum_i t_i s_{i\alpha}^2\le\ct T^{3/2},
 \qquad
 \sum_\alpha |(p^\alpha)^{\trp} f|^2\le\|F f\|^2\le\|f\|^2 .
\]
Thus \(\|B_\alpha^0\|\le\ct T^{3/4}\), and for a unit \(f\)
\[
 \sum_\alpha\|B_\alpha^0 f\|^2
  \le\ct\sum_\alpha\big[(1+\|p^\alpha\|^2)|(p^\alpha)^{\trp} f|^2
                        +\|p^\alpha\|^2 |f_\alpha|^2\big]\le\ct'.
\]

For \(F=\mathcal P\) let \(\mathsf W_{ij}=\sqrt{t_it_j}W_{ij}\),
\(\mathbf y^\alpha_i=\sqrt{t_i}W_{i\alpha}^2\), \(\mathsf C_\alpha=\diag({\mathbf v}_\alpha) \mathsf W\diag({\mathbf v}_\alpha)\).
For \(F=P\) use the same \(\mathsf W\) and put
\(\mathbf y^\alpha_i=\sqrt{t_i}s_{i\alpha}\),
\(\mathsf C_\alpha=\Re(\diag({\mathbf v}_\alpha)\overline{\mathsf W}\diag({\mathbf v}_\alpha))\).
In both cases \(p^\alpha=\sqrt T\,\mathbf y^\alpha\).
Entries incident with \(\alpha\) are multiplied by \(\sqrt q\)
under the report change. At all other off-diagonal pairs the
time factors are unchanged, and for \(w=W_{ij}\),
\(v=W_{i\alpha}W_{j\alpha}\) the relevant differences are
\begin{align*}
 (w-\Delta v)^2-w^2&=-2\Delta wv+\Delta^2 v^2,\\
 |w-\Delta v|^2-|w|^2&=-2\Delta\Re(\bar wv)+\Delta^2|v|^2 .
\end{align*}
The column used in the rank-one update has \(W_{\alpha\alpha}=0\), so these two
differences vanish on pairs incident with \(\alpha\).
Subtracting \eqref{update:B0}, we obtain
\[
 N_\alpha=-2\Delta\mathsf C_\alpha+
 (\Delta^2-\vartheta T)\off(\mathbf y^\alpha(\mathbf y^\alpha)^{\trp})
 -\vartheta\diag\big(p^\alpha(p^\alpha)^{\trp}\big).
\]
Since \(\Delta^2-\vartheta T=-2\mu_\alpha\Delta\) for
\emph{each} answer by \eqref{update:mom},
\begin{equation}\label{update:N}
 N_\alpha=-2\Delta \mathsf C_\alpha
      -2\mu_\alpha\Delta\,\off(\mathbf y^\alpha(\mathbf y^\alpha)^{\trp})
      -\vartheta\diag\big(p^\alpha(p^\alpha)^{\trp}\big).
\end{equation}
The last \(\diag\) keeps the diagonal as a matrix. By
\eqref{update:prime} and \eqref{update:B0},
\(\|N_\alpha\|\le \ct T^{1/4}\).

To sum the fluctuations, note that
\(\|\mathsf W\|\le \ct\) and \(\|\mathsf W f\|_\infty\le \ct\sqrt T\) for unit \(f\),
also for \(\overline{\mathsf W}\). Hence
\[
  \|\diag({\mathbf v}_\alpha)\mathsf W f\|^2
  \le\left(\sum_i s_{i\alpha}^2\right)^{1/2}
             \left(\sum_i|(\mathsf W f)_i|^4\right)^{1/2}
  \le \ct T^{1/4}.
\]
This bounds \(\|\diag({\mathbf v}_\alpha)\mathsf W\|^2\),
uniformly in \(\alpha\). The same bound holds for conjugations
of either factor. Since
\(\sum_\alpha T\|\diag({\mathbf v}_\alpha) f\|^2
=\sum_i|f_i|^2 T\sum_\alpha s_{i\alpha}\le\ct\),
\[
 \sum_\alpha T\|\mathsf C_\alpha f\|^2
  \le\ct T^{1/4}\sum_\alpha T\|\diag({\mathbf v}_\alpha)f\|^2
  \le\ct' T^{1/4}.
\]
For \(F=P\) this calculation applies to the matrix and its
entrywise conjugate before taking the real part. Also
\(\|\mathbf y^\alpha\|^2\le\ct T^{1/2}\), so
\[
 \sum_\alpha T\|\mathbf y^\alpha(\mathbf y^\alpha)^{\trp} f\|^2
   \le \ct T^{1/2}\sum_\alpha |(p^\alpha)^{\trp} f|^2
   \le\ct T^{1/2}.
\]
For any family of matrices \(L_\alpha\), its diagonal part satisfies
\[
 \Sigma\|\diag(L_\alpha) f\|^2
 \le \sum_i |f_i|^2\,\Sigma\|L_\alpha e_i\|^2 .
\]
The last term of \eqref{update:N} is deterministic. Its
contribution is bounded by
\[
 \sum_\alpha\|\diag(p^\alpha(p^\alpha)^{\trp}) f\|^2
 \le\sum_i |f_i|^2\Big(\sum_\alpha |F_{i\alpha}|^2\Big)^2
 \le\ct T^3 .
\]
The previous two bounds use mass \(T\) at each center, supplied
by \(\E_\alpha|\Delta|^2\le\ct T\). The three contributions
are therefore bounded by \(\ct(T^{1/4}+T^{1/2}+T^3)\), giving
the first estimate below.
\begin{equation}\label{update:Nmom}
 \Sigma\|N_\alpha f\|^2\le \ct T^{1/4},\qquad
       \left\|\sum_\alpha\ell_\alpha\E_\alpha N_\alpha\right\|\le \ct T^{1/2}.
\end{equation}
Indeed for the mean, pairing \(\mathsf C_\alpha\) against unit vectors
\(f_1,f_2\) costs at most
\[
 \ct\sup_\alpha|\E_\alpha\Delta|
       \prod_{j=1}^2\Big(\sum_\alpha\|\diag({\mathbf v}_\alpha)f_j\|^2\Big)^{1/2}
 \le\ct T^{3/2}T^{-1}.
\]
Complex conjugation of either coefficient makes no difference to
this bound. For \(\mathbf y^\alpha(\mathbf y^\alpha)^{\trp}\) the corresponding factors are
bounded by \(T^{-1/2}\) since \(\|F\|\le1\). Removing a diagonal
costs at most a factor of two in operator norm, which proves
\eqref{update:Nmom}.

Let \(D_\alpha\) be diagonal with entries \(\upsilon_i^2-1\) for
\(\mathcal P\) or \(|\upsilon_i|^2-1\) for \(P\). Before applying the endpoint
multipliers write the reset contribution \(J_\alpha\) with zero diagonal
and, off the diagonal, with entries
\[
 (J_\alpha)_{ij}=\sqrt{t_i't_j'}
 \begin{cases}
        2W'_{ij}R^\alpha_{ij}+(R^\alpha_{ij})^2,&F=\mathcal P,\\
        2\Re(\overline{W'_{ij}}R^\alpha_{ij})+|R^\alpha_{ij}|^2,&F=P .
 \end{cases}
\]
Then
\begin{equation}\label{update:factor}
 F^\alpha=(I+D_\alpha)(F+B_\alpha^0+N_\alpha+J_\alpha)(I+D_\alpha).
\end{equation}
We claim
\begin{equation}\label{update:Jbounds}
 \|J_\alpha\|\le \ct T^{1/4},\quad
 \Sigma\|J_\alpha f\|^2\le \ct T^{1/2}L_g^2,\quad
 \left\|\sum_\alpha\ell_\alpha\E_\alpha J_\alpha\right\|\le \ct T^{1/4}L_g^2 .
\end{equation}
For \(a_{ij}=|W'_{ij}|+|R^\alpha_{ij}|\), the row bounds for
\(W'\) and \eqref{update:row2} imply \(T\sum_j a_{ij}^2\le\ct\).
Applying Cauchy--Schwarz in each row gives
\begin{align*}
 \sum_j|(J_\alpha)_{ij}|
 &\le 2\Big(T\sum_j a_{ij}^2\Big)^{1/2}
               \Big(T\sum_j|R^\alpha_{ij}|^2\Big)^{1/2}
  \le\ct T^{1/4},\\
 |(J_\alpha f)_i|^2
 &\le4\Big(T\sum_j a_{ij}^2\Big)
         \Big(T\sum_j |R^\alpha_{ij}|^2|f_j|^2\Big),\\
 \Sigma\|J_\alpha f\|^2
 &\le\ct\sum_j |f_j|^2\,\Sigma T\sum_i|R^\alpha_{ij}|^2
  \le\ct' T^{1/2}L_g^2 ,
\end{align*}
using symmetry for the column bounds. In the signed mean the
purely quadratic part has absolute row sums at most
\(\ct T^{1/2}L_g^2\). In the cross term the coefficient of
\(R^\alpha_{ij}\) can be replaced by a common coefficient.
Indeed, writing
\(a'_{ij}=\sqrt{t'_it'_j}W'_{ij}-\sqrt{t_it_j}W_{ij}\), we have
\begin{align*}
 |a'_{ij}|
 &\le\ct T(\ind_{\{i=\alpha\}}+\ind_{\{j=\alpha\}})|W_{ij}|
                   +T|\Delta W_{i\alpha}W_{j\alpha}|,\\
 \Sigma\sum_j T^{-1}|a'_{ij}|^2
 &\le\ct T\sum_j s_{ij}
       +\ct\sum_\alpha(\E_\alpha|\Delta|^2)s_{i\alpha}
                            \sum_j T s_{j\alpha}\\
 &\le\ct'\left(1+\sum_\alpha T s_{i\alpha}\right)\le\ct''.
\end{align*}
Cauchy--Schwarz over both centers and columns now bounds
the error in replacing the coefficient by \(\sqrt{t_i t_j}W_{ij}\)
in absolute row norm by
\[
 \ct\left(\Sigma T\sum_j|R^\alpha_{ij}|^2\right)^{1/2}
   \le\ct T^{1/4} L_g.
\]
For this common coefficient the remaining bound is
\[
 \sum_j T|W_{ij}|\,\Big|\sum_\alpha\ell_\alpha\E_\alpha R^\alpha_{ij}\Big|
 \le \Big(T\sum_j s_{ij}\Big)^{1/2}
     \Big\|\sqrt T\sum_\alpha\ell_\alpha\E_\alpha R^\alpha_{i,:}\Big\|
 \le\ct T^{1/4}L_g^2 ,
\]
by \eqref{update:row1}. Column estimates follow by symmetry.
For \(F=P\) expand the real part into two terms and conjugate
the coefficients \(\ell_\alpha\) in one of the estimates.

It remains to verify the effects of the two endpoint factors of
\eqref{update:factor}. We have
\begin{align*}
 \|D_\alpha\|&\le \ct,\qquad
 \Sigma\|D_\alpha f\|^2\le \ct T^{1/2}L_g^2,\qquad
 \left\|\sum_\alpha\ell_\alpha\E_\alpha D_\alpha\right\|\le \ct T^{1/4}L_g^2,\\
 \|D_\alpha F\|_{\HS}^2
 &\le \ct T^{3/2}\sum_i E_{i\alpha}^2\le \ct T L_g^2 .
\end{align*}
These follow from \eqref{update:umom} and the column envelope.
In particular the norm of the change due to the endpoints on
\(F\) alone is at most \((2+\|D_\alpha\|)\|D_\alpha F\|_{\HS}\le\ct L_g T^{1/2}\).
To track the drift and the second moment separately, write
\(L_\alpha=B_\alpha^0+N_\alpha+J_\alpha\).
Subtracting \(F+B_\alpha^0\) from \eqref{update:factor} gives
\begin{align*}
 \mathcal X_\alpha(F)
   &=N_\alpha+J_\alpha+D_\alpha F+F D_\alpha\\
   &\quad+D_\alpha L_\alpha+L_\alpha D_\alpha
          +D_\alpha(F+L_\alpha)D_\alpha .
\end{align*}
In particular \(B_\alpha^0\) never occurs by itself on the
right. By \eqref{update:B0}, \eqref{update:N} and
\eqref{update:Jbounds},
\[
 \|\mathcal X_\alpha(F)\|\le\ct L_g T^{1/2}+\|B_\alpha^0\|
   +(1+\|D_\alpha\|)^2
       \big(\|B_\alpha^0\|+\|N_\alpha\|+\|J_\alpha\|\big)
 \le\ct T^{1/4}.
\]

In the signed mean, \(D_\alpha F\) and \(F D_\alpha\) use
the mean of \(D_\alpha\). For \(L_\alpha\) as above and unit
vectors \(f_1,f_2\),
\[
 \Sigma|\langle f_1,D_\alpha L_\alpha f_2\rangle|
 \le(\Sigma\|D_\alpha^* f_1\|^2)^{1/2}
          (\Sigma\|L_\alpha f_2\|^2)^{1/2}
 \le\ct T^{1/4}L_g .
\]
Transposition covers the reverse order. For the remaining term,
\begin{align*}
 \Sigma|\langle f_1,D_\alpha(F+L_\alpha)D_\alpha f_2\rangle|
 &\le\ct(\Sigma\|D_\alpha^* f_1\|^2)^{1/2}
       (\Sigma\|D_\alpha f_2\|^2)^{1/2}\\
 &\le\ct' T^{1/2}L_g^2,
\end{align*}
since \(\|F+L_\alpha\|\le\ct\). Together with
\eqref{update:Nmom} and \eqref{update:Jbounds} this proves the
mean estimate.

In the second moment a rightmost \(D_\alpha\) contributes at
most \(\ct T^{1/2}L_g^2\) by its summed squares, as does
\(D_\alpha F\) by applying that estimate to \(Ff\).
The terms \(D_\alpha N_\alpha,D_\alpha J_\alpha\) use
\(\sup_\alpha\|D_\alpha\|\le\ct\) and the respective second
moments in \eqref{update:Nmom} and \eqref{update:Jbounds}.
The one term requiring the center estimate is \(D_\alpha B_\alpha^0\).
By \eqref{update:B0} it is controlled on \(f\) by
\[
 \ct L_g T^{1/2}|(p^\alpha)^{\trp}f|
       +\ct T^{3/4}\big(|f_\alpha|+|(p^\alpha)^{\trp}f|\big)
\]
since \(|(D_\alpha)_{\alpha \alpha}|\le \ct L_g T^{1/2}\).
Squaring and summing over \(\alpha\) bounds this contribution by
\[
 \ct\left(T L_g^2\|Ff\|^2+
         T^{3/2}(\|f\|^2+\|Ff\|^2)\right)\le\ct' T L_g^2 .
\]
The full second moment is thus at most
\(\ct(T^{1/4}+T^{1/2}L_g^2+T L_g^2)\le\ct' T^{1/4}\).
Each error matrix is symmetric, so conjugating \(f\) and
the coefficients gives the adjoint bounds, hence the estimates
for Hermitian parts. Finally
\[
 \Re(I-\mathcal P^\alpha)
 \succeq\big[g-\ct(T^{3/4}+T^{1/4}L_g)\big]I
 \succeq(g/2)I
\]
by \(T^{1/4}L_g/g\le4d^{.05-A(1/4-1/4000)}\).
\end{proof}

In this comparison the deterministic part satisfies
\(\Re\Gamma_{Q_\alpha}(F)\preceq h_0I\) if
\(\Re F\preceq h_0I\) and \(0\le h_0\le1\), by
Lemma~\ref{algebra:composition} with the weight from
\eqref{algebra:masses}.

\subsection{Combining the observations of a batch}

\begin{theorem}[Simultaneous temporary update]\label{update:batch}
Under the hypotheses of Section~\ref{update:state}, take
a set \(\mathcal A\) of eligible active centers at pairwise
\(d_\infty\)-distances at least \(96 L_{\mathrm{batch}}\). For every set of
answers there is a simultaneous temporary state coherent on the
whole old \(J\). Its reports agree with the answers at the centers
and are unchanged elsewhere. Its cavities lie in the enlarged compact
set, its phase gap is at least \(g/2\) and
\[
 \|W^{\mathrm{tmp}}\|_{\max}+T\|W^{\mathrm{tmp}}\|
                +\sup_i\sqrt T\|W^{\mathrm{tmp}}_{i,:}\|\le \ct .
\]
Set \(\varepsilon_*=\exp(-T^{-2})\) in \eqref{update:radii}
and \(\varepsilon_*=\exp(-T^{-3/2})\) for the short versions.
The following comparisons hold, with the same conclusions if \(\gamma\)
in the error norms is multiplied by any fixed positive constant.
\begin{enumerate}[label=\textup{(\roman*)}]
\item On \(Q_{D_{\mathrm{sep}}}(\alpha)\) for \(\alpha\in\mathcal A\)
the simultaneous state agrees with the corresponding single-center
state up to \(\varepsilon_*\) in each cavity and in the weighted
absolute row sums of differences of \(W\). Two batches agreeing
on all centers and answers within distance \(2D_{\mathrm{sep}}\) of a region
have this agreement throughout the region.
\item Use the diagonal projection
\(\mathsf P_\alpha=P_{Q_{D_{\mathrm{sep}}}(\alpha)\cap J}\)
and let \(Q=I-\vartheta P_{\mathcal A}\). For \(F=P,\mathcal P\)
the trials
\(\mathcal X_{0,\alpha}=\mathsf P_\alpha\mathcal X_\alpha(F)\mathsf P_\alpha\)
satisfy \eqref{update:kernel} with an additive \(\varepsilon_*\)
in the mean and second-moment coefficients under \eqref{update:clock}.
These moment estimates hold even when summed over the full list of
eligible centers. For the separated set \(\mathcal A\),
\begin{equation}\label{update:fit}
 \left|F^{\mathrm{tmp}}-\Gamma_Q(F)
                   -\sum_{\alpha\in\mathcal A}\mathcal X_{0,\alpha}\right|_{\gamma}
                                \le\varepsilon_* .
\end{equation}
The same holds on taking Hermitian real parts, with real symmetric
trial errors. All statements allow subsets of the candidate list.
\end{enumerate}
\end{theorem}

\begin{proof}
Within this proof abbreviate \(d_\infty(i,j)\) to \(d(i,j)\).
Write \(M=d^{35}\). The exponential separation can absorb
any fixed number of factors \(T^{-\ct M}\). Indeed with
\(u=\log(1/T)\ge A\log d\),
\[
 \ct M u T\le\ct u e^{-(1-35/A)u}=o_d(1),\qquad
 \gamma D_{\mathrm{sep}}\ge
  \begin{cases}
   T^{-d^2}&\text{in \eqref{update:radii}},\\
   T^{-3}&\text{in either shorter version}.
  \end{cases}
\]
It follows for every fixed \(c>0\) and \(\ct>0\) that
\[
 T^{-\ct M}e^{-c\gamma D_{\mathrm{sep}}}
  \le\exp[-(c/2)\gamma D_{\mathrm{sep}}]\le\varepsilon_*^2 .
\]
For spatial summation we use
\begin{equation}\label{update:sumexp}
 \sup_i\sum_z e^{-\gamma d(i,z)}
                 \le(\ct d/\gamma)^{d+1}\le T^{-\ct M}.
\end{equation}
To see this without a factor depending on the period, represent
each torus displacement by its shortest coordinate displacements
\(h\). The inequality \(d(0,h)\ge\|h\|_1/d\) gives
\[
 \sum_z e^{-\gamma d(i,z)}
 \le\sum_{h\in\Z^d}e^{-(\gamma/d)\|h\|_1}
 =\left(1+\frac{2}{e^{\gamma/d}-1}\right)^d
 \le(1+2d/\gamma)^d .
\]
The logarithm of this last bound is
\(O(d^3\log(2/T))\) in all three cases.

Use the superscript \(\alpha\) on all quantities for the exact
single-center solution. The differences from the original
\(\kappa,\mu,t,y\) and endpoint factors \(\sqrt{bA_i}\)
are pointwise bounded by
\(T^{-\ct M}e^{-c_1\gamma d(i,\alpha)}\) with any fixed \(c_1>0\).
Indeed use \eqref{update:profile}, the spatial bounds on \(W_{i\alpha}\),
\eqref{update:x}, and the explicit fractions in
\eqref{algebra:coords}. In particular
\(1-\mu_i\ge t_i/2\ge qT/2\) at both reports. By
\eqref{algebra:compact}, \(|k_i|\gtrsim1+bT\), so on \(J\)
\[
 \begin{aligned}
  |p_i|+|\sqrt{bA_i}|+|y_i|&\le\ct b/|k_i|\le\ct/T,\\
  \partial_{\kappa_i}\sqrt{bA_i}
    &=\sqrt{bA_i}\left(\frac{\kappa_i+b}{R_i}-\frac1{k_i}\right),
   &\partial_{\kappa_i}y_i&=\frac{b^2t_i}{k_i^2}.
 \end{aligned}
\]
Both derivatives are bounded by \(\ct/T\) since \(|R_i|\asymp b\)
and \(t_i\le T\). Outside \(J\) the potential is unchanged.
In inverse comparisons in this proof we use only the restriction
to \(J\times J\), temporarily writing \(G\) for \(G_{JJ}\).
Let \(D_b=\diag(\sqrt{bA_i})\), and similarly for \(D_b^\alpha\).
The difference is supported on \(J\) at the level of the
potential. Restricting the full inverse identity to \(J\times J\)
therefore gives
\begin{align*}
  G^\alpha-G&=-G^\alpha\diag(y^\alpha-y)_J G,\\
  B^\alpha-B
    &=(D_b^\alpha-D_b)G^\alpha D_b^\alpha
      +D_b(G^\alpha-G)D_b^\alpha
      +D_bG(D_b^\alpha-D_b).
\end{align*}
These identities imply
\begin{equation}\label{update:twoends}
 |(B^\alpha-B)_{ij}|+|(F^\alpha-F)_{ij}|
       \le T^{-\ct M}e^{-c_2\gamma(d(i,\alpha)+d(j,\alpha))}
\end{equation}
for every fixed \(c_2>0\). In fact, let
\(w_{ij}=\exp(c_2\gamma d(i,j))\).
Choosing \(c_1\ge2c_2\) in the bound for the change of potential,
the middle term is controlled by
\begin{align*}
 w_{i\alpha}w_{j\alpha}|(G^\alpha-G)_{ij}|
 &\le\sum_k w_{ik}|G^\alpha_{ik}|\,
       w_{k\alpha}^2|y^\alpha_k-y_k|\,w_{kj}|G_{kj}|\\
 &\le T^{-\ct M}|G^\alpha|_{c_2\gamma}|G|_{c_2\gamma}
  \le T^{-\ct' M}.
\end{align*}
For the first and third terms use respectively
\(w_{i\alpha}w_{j\alpha}\le w_{i\alpha}^2 w_{ij}\) and
\(w_{i\alpha}w_{j\alpha}\le w_{j\alpha}^2 w_{ij}\).
The two kernels satisfy the same bound since, for either
\(\Psi(z)=z^2\) or \(\Psi(z)=|z|^2\),
\[
 |\Psi(u)-\Psi(v)|\le |u-v|(|u|+|v|),
\]
and the variance factors change only at \(\alpha\).
In \eqref{update:B0} each factor \((p^\alpha)_i\) is an
entry of the old kernel at \((i,\alpha)\). The same estimate
therefore holds for \(B_\alpha^0\) and
\(\mathcal X_\alpha(F)=F^\alpha-F-B_\alpha^0\).

For a matrix \(L_\alpha\) satisfying \eqref{update:twoends} let
\(L_\alpha^{\mathrm{out}}=L_\alpha-\mathsf P_\alpha L_\alpha \mathsf P_\alpha\). On the discarded pairs
\(d(i,\alpha)+d(j,\alpha)\ge D_{\mathrm{sep}}\), so with \(c_2\) large we get
\begin{align*}
 \sup_i\sum_j e^{\gamma d(i,j)}\sum_\alpha |(L_\alpha^{\mathrm{out}})_{ij}|
 &\le T^{-\ct M} e^{-c\gamma D_{\mathrm{sep}}}
       \sup_i\sum_\alpha e^{-\gamma d(i,\alpha)}\sum_j e^{-\gamma d(j,\alpha)}
 \le T^{-\ct' M}e^{-c\gamma D_{\mathrm{sep}}}.
\end{align*}
This holds also for columns and after maximizing over both answers.
For \(L_\alpha=\mathcal X_\alpha(F)\) it preserves the signed mean estimate
even over \emph{all} centers. For the second moment use
\[
  \Big(\sum_\alpha\E_\alpha|(L_\alpha^{\mathrm{out}}f)_i|^2\Big)^{1/2}
   \le\sum_j\Big(\sum_\alpha\max_\Delta|(L_\alpha^{\mathrm{out}})_{ij}|\Big)|f_j|.
\]
The Schur test bounds the Euclidean norm of the right side by
\(\varepsilon_*^2\|f\|\), uniformly in volume. Adding this to
the square root of the bound in \eqref{update:kernel} and squaring
increases its coefficient by at most \(\varepsilon_*\).

\paragraph{A common coherent state.}
Let \(C_\alpha=Q_{D_{\mathrm{sep}}/4}(\alpha)\cap J\). The sets
\(C_\alpha\) are disjoint, and we can define a trial on \(J\) by
\[
 \widetilde\mu=\mu+\sum_{\alpha\in\mathcal A}\Delta_\alpha e_\alpha,
 \qquad
 \widetilde\kappa=\kappa+\sum_{\alpha\in\mathcal A}
                     P_{C_\alpha}(\kappa^\alpha-\kappa).
\]
This uses only cavities in the enlarged compact set and leaves
the exterior fixed. Theorem~\ref{admit:physical} thus gives the
inverse of the trial matrix. Use tildes for all its variables.
At a site \(k\) the potential differs from the old one by at most
\[
 T^{-\ct M}\sum_{\alpha\in\mathcal A}e^{-c_1\gamma d(k,\alpha)}.
\]
In comparison with the solution at a selected \(\alpha\), the
corresponding bound is
\[
 T^{-\ct M}\left(\ind_{\{d(k,\alpha)>D_{\mathrm{sep}}/4\}}e^{-c_1\gamma d(k,\alpha)}
                   +\sum_{\alpha'\in\mathcal A\setminus\{\alpha\}}
                                  e^{-c_1\gamma d(k,\alpha')}\right).
\]
The same statements hold for endpoint factors and for changes
of the cavities and reports on \(J\). The inverse identity used in
\eqref{update:twoends} transfers either bound to the weighted
absolute row difference at \(i\). For example the inverse term
from a center \(\alpha'\), after summation in \(j\), is bounded by
\[
  T^{-\ct M}\sum_k e^{\gamma d(i,k)}|\widetilde G_{ik}|
          e^{-c_1\gamma d(k,\alpha')}
      \sup_k\sum_j e^{\gamma d(k,j)} |G^{\alpha}_{kj}|
  \le T^{-\ct' M} e^{-c_2\gamma d(i,\alpha')} .
\]
Here \(c_1>c_2\) and the sums for the first inverse are taken with
multiplier \(1+c_2\). In the term with the indicator we can also
extract \(e^{-c_2\gamma D_{\mathrm{sep}}/4}\) by increasing \(c_1\). For a change
of the second endpoint factor use \(d(i,\alpha')\le d(i,j)+d(j,\alpha')\).
For \(d(i,\alpha)\le D_{\mathrm{sep}}\) the other centers are at distance at
least \(95D_{\mathrm{sep}}\) from \(i\). Consequently \eqref{update:sumexp}
gives
\[
 \sum_{\alpha'\in\mathcal A\setminus\{\alpha\}}
       e^{-c_2\gamma d(i,\alpha')}
 \le e^{-95c_2\gamma D_{\mathrm{sep}}/2}
       \sum_z e^{-(c_2/2)\gamma d(i,z)}
 \le T^{-\ct M}e^{-c\gamma D_{\mathrm{sep}}}.
\]
The entire row comparison with the solution for \(\alpha\) has
this order. Outside the cubes \(Q_{D_{\mathrm{sep}}}(\alpha)\), comparison
with the old state uses the same sum over all centers with
\(D_{\mathrm{sep}}\) in place of \(95D_{\mathrm{sep}}\).

For each \(i\), choose the single-center reference if
\(i\in Q_{D_{\mathrm{sep}}}(\alpha)\) and the old state otherwise.
Writing \(B^{\mathrm{ref}},p^{\mathrm{ref}}\) for this choice, we obtain
\[
 |\widetilde p_i-\widetilde B_{ii}|
 \le |\widetilde p_i-p_i^{\mathrm{ref}}|
       +|B_{ii}^{\mathrm{ref}}-\widetilde B_{ii}|
 \le T^{-\ct M}e^{-c\gamma D_{\mathrm{sep}}},
\]
since every reference is coherent. For either kernel,
\[
 \left|\widetilde F-F-
        \sum_{\alpha\in\mathcal A}\mathsf P_\alpha(F^\alpha-F)\mathsf P_\alpha\right|_\gamma
 \le T^{-\ct M}e^{-c\gamma D_{\mathrm{sep}}}.
\]
Even in a row touching a cube boundary, the terms discarded by
the projection are bounded by \eqref{update:twoends} and the
summation following it. Orthogonality of the ranges of the
\(\mathsf P_\alpha\) implies
\[
 \left\|\sum_{\alpha\in\mathcal A}
       \mathsf P_\alpha(F^\alpha-F)\mathsf P_\alpha\right\|
 =\max_{\alpha\in\mathcal A}
       \|\mathsf P_\alpha(F^\alpha-F)\mathsf P_\alpha\|
 \le\ct T^{1/4}L_g
\]
by Theorem~\ref{update:noise}, with the empty maximum taken to
be zero. The Schur test therefore gives
\[
 \Re(I-\widetilde{\mathcal P})
 \succeq(g-\ct T^{1/4}L_g-\varepsilon_*^2) I
 \succeq(3g/4)I .
\]
The defect is at most \(\varepsilon_*^2\le T^{1/4}\).
Corollary~\ref{update:small} restores coherence, changing each
cavity by at most \(T^{-\ct M}e^{-c\gamma D_{\mathrm{sep}}}\), with a possibly
larger \(\ct\). The physical resolvent identity gives
\[
 |G^{\mathrm{tmp}}-\widetilde G|_\gamma
 \le |G^{\mathrm{tmp}}|_\gamma
         \|y^{\mathrm{tmp}}-\widetilde y\|_\infty
          |\widetilde G|_\gamma
 \le T^{-\ct' M}e^{-c\gamma D_{\mathrm{sep}}}.
\]
The endpoint estimates used in \eqref{update:twoends} give
this order also for the normalized matrices. The resulting
phase gap is at least \(g/2\). The entry bound follows from
the row comparisons with the single-center states, and the
other bounds follow from \eqref{update:ward}.
To compare two batches at any site, either there is a selected
center within distance \(D_{\mathrm{sep}}\) and the single-center comparisons agree,
or both use the old state there. This proves (i).

For (ii) it remains to compare \(\Gamma_Q(F)-F\) with the individual
terms \eqref{update:B0}. Let \(P_*=P_{\mathcal A}\) in this
paragraph only. The weighted absolute sums of \(F\) are bounded,
by \eqref{update:ward} and the tail beyond \(R_{\mathrm{phys}}\). The diagonal
vanishes and the weighted absolute sums of \(P_* F P_*\) are
\(O(T^{-\ct M}e^{-c\gamma D_{\mathrm{sep}}})\), since distinct centers are separated
by at least \(96D_{\mathrm{sep}}\) and the weight may be doubled. Expand
\[
 \Gamma_Q(F)=\sqrt Q\big[F+\vartheta F P_* F+
  \vartheta^2 F P_* F P_* F+\cdots\big]\sqrt Q.
\]
For \(h=|P_* F P_*|_\gamma\), the sum of the terms from the second
intermediate visit on is bounded in this norm by
\[
 |F|_\gamma^2\sum_{j\ge2}\vartheta^j h^{j-1}
       = |F|_\gamma^2\frac{\vartheta^2 h}{1-\vartheta h}.
\]
Let \(a_0=\sqrt q-1\). On expanding the exterior factors
\(I+a_0 P_*\), the first two terms of the series give
\begin{align*}
 \sqrt Q(F+\vartheta F P_* F)\sqrt Q
 &=F+a_0(P_* F+F P_*)+\vartheta F P_* F + E_*,\\
 E_*&=a_0^2P_*FP_*+
     a_0\vartheta(P_*FP_*F+FP_*FP_*)\\
   &\quad+a_0^2\vartheta P_*FP_*FP_* .
\end{align*}
Thus
\[
 |E_*|_\gamma
 \le a_0^2 h+2|a_0|\vartheta |F|_\gamma h
            +a_0^2\vartheta h^2=O(h).
\]
Since \(P_*=\sum_{\alpha\in\mathcal A}e_\alpha e_\alpha^{\trp}\),
the remaining terms are
\[
 F+a_0(P_*F+FP_*)+\vartheta F P_* F
    =F+\sum_{\alpha\in\mathcal A}B_\alpha^0 .
\]
Their truncation is controlled by \eqref{update:twoends}.
Subtracting from the comparison for the corrected state proves
\eqref{update:fit}.
\end{proof}

We record the corresponding factorization for a batch. Use a prime
for the joint new reports with old cavities, and compute the net
\(x_i\) from the final cavities by
\[
              x_i=\frac{b(\kappa_i-\kappa_i^{\mathrm{tmp}})}{R_i}
                      \frac{k_i'}{k_i^{\mathrm{tmp}}} .
\]
Indeed subtract \(p_i'=b/k_i'\) from
\(p_i^{\mathrm{tmp}}=b/k_i^{\mathrm{tmp}}\) and divide by
\(A_i'=R_i/(k_i')^2\). The resulting formula is uniformly
Lipschitz in the final cavities near the old values, since
\(|k_i^{\mathrm{tmp}}|\gtrsim1\) and \(|R_i|\asymp b\).
Compute \(\upsilon_i\) by \eqref{update:end} and set
\(\xi_{ij}=W_{ij}^{\mathrm{tmp}}/(\upsilon_i\upsilon_j)-W_{ij}\)
for \(i\ne j\), with \(\xi_{ii}=0\). Each \(x_i\) is in the
fixed small ball and each \(\upsilon_i\) is close to one.
For each of the increments \(\kappa_i^{\mathrm{tmp}}-\kappa_i\),
\(\log \upsilon_i\) and \(\xi_{ij}\), the actual batch values are the sum
of the single-center values restricted to the corresponding cubes,
up to \(\varepsilon_*\) in maximum norm for vectors and weighted
absolute row and column sums for matrices. For the latter
assertion let \(D_\upsilon=\diag(1/\upsilon_i)\). The matrix
increment is
\begin{align*}
 \xi&=D_\upsilon W^{\mathrm{tmp}}D_\upsilon-W\\
    &=D_\upsilon(W^{\mathrm{tmp}}-W)D_\upsilon
      +(D_\upsilon-I)WD_\upsilon+W(D_\upsilon-I).
\end{align*}
The formulas for \(x_i,\upsilon_i\) transfer the cavity
comparison to the diagonal factors. The single-center changes
of those factors are at most
\(T^{-\ct M}e^{-c_1\gamma d_\infty(i,\alpha)}\).
Applying the two endpoint inequalities used in
\eqref{update:twoends} to the last two terms proves the
comparison for \(\xi\). The logarithm uses the branch near one.

\subsection{Scalar increments and the fourth power of a row}

Use \(M=d^{35}\), \(s_0=1/(2000A(M+1))\) and
\(\varpi_{ij}=(1+d_\infty(i,j))^{s_0}\) from
Section~\ref{screen:heat}. Write \(u_*=d^{-48}\).
Suppose every trial center \(\alpha\) has a prescribed set \(S_\alpha\)
of old active sites that are nominated on a hit, with
\begin{equation}\label{update:cold}
 \begin{gathered}
  \sup_i\#\{\alpha:i\in S_\alpha\}\le T^{-.00024},\\
  i\notin S_\alpha\quad\Longrightarrow\quad
   \varpi_{i\alpha}|W_{i\alpha}|\le2u_*,\qquad
          1+d_\infty(i,\alpha)\ge \tfrac12 T^{-\beta/d}.
 \end{gathered}
\end{equation}
For example, the distance condition holds if \(S_\alpha\) contains
\(\mathcal N_n(\alpha)\cap J\), by \eqref{marks:geometry}. The
small bound on \(W_{i\alpha}\) for \(i\notin S_\alpha\) is an
additional hypothesis on the old state. It is needed only
outside the prescribed nominations and does not follow from
the global maximum in \eqref{update:assume}. Let \(g_i,\gamma_i\)
denote products of endpoint factors before the observation, with
\(1/3\le |g_i|,|\gamma_i|\le3\). At the temporary step both are
multiplied by \(\upsilon_i\) of \eqref{update:end}. The two products can
be initialized at different times.

\begin{proposition}[Scalar trial estimates]\label{update:scalars}
For each possible center use the following increments on the
\emph{old} sites.
\begin{align}
 C_i^\alpha&=\kappa_i''-\kappa_i,\qquad
 Y_i^\alpha=\log \upsilon_i,\qquad Z_{ij}^\alpha=\frac{\varpi_{ij}}{g_i g_j}
                       \xi^\alpha_{ij}\quad(i\ne j),\nonumber\\
 U_i^\alpha&=\sqrt T\sum_{j\ne i}
 \left(\left|\frac{W_{ij}+\xi^\alpha_{ij}}{\gamma_i\gamma_j}\right|^4
                -\left|\frac{W_{ij}}{\gamma_i\gamma_j}\right|^4\right).
                         \label{update:records}
\end{align}
For \(U_i^\alpha\) assume also the old-state bound
\begin{equation}\label{update:return}
 \mathcal T_i=T^{3/2}\sum_{k,j\in J}s_{ik}s_{kj}s_{ji}
                                                \le \ct_R T^{1/64}.
\end{equation}
On a hit, set an increment to zero if a recorded endpoint is in
\(S_\alpha\). The endpoints are \(i,j\) for \(Z_{ij}^\alpha\) and just \(i\) in the
other three cases. In particular every nonomitted fourth-power
increment uses all old columns. Denote any one of these records at
fixed endpoints by \(\mathsf x_\alpha\). Then
\begin{align}
 \sum_\alpha |\E_\alpha \mathsf x_\alpha|+\Sigma |\mathsf x_\alpha|^2
   &\le
     \begin{cases}
       \ct T^{1/6} &\text{for } C_i^\alpha,Y_i^\alpha,Z_{ij}^\alpha,\\
       \ct_R T^{1/64}&\text{for } U_i^\alpha ,
     \end{cases}\label{update:scalarbudget}\\
 |\mathsf x_\alpha|&\le
     \begin{cases}
       \ct u_*^2 T^{\beta s_0/d} &\text{for } C_i^\alpha,Y_i^\alpha,Z_{ij}^\alpha,\\
       \ct u_*&\text{for } U_i^\alpha .
     \end{cases}\label{update:scalarjump}
\end{align}
The moment bounds also hold before omission.
\end{proposition}

\begin{proof}
Consider first the records before any omissions. The cavity
change and the logarithm have summed
absolute means at most \(\ct T^{1/4}L_g^2\) and summed second moments
at most \(\ct T^{1/2}L_g^2\) by Theorem~\ref{update:reset},
\eqref{update:x} and \eqref{update:umom}. The same bounds hold
for each \(\xi_{ij}^\alpha\) by Lemma~\ref{update:row},
\eqref{update:mom} and
\[
 \sum_\alpha T s_{i\alpha}s_{j\alpha}\le \ct T^{1/2},\qquad
        T^{3/2}\sum_\alpha|W_{i\alpha}W_{\alpha j}|\le \ct T^{1/2}.
\]
For distances at most \(4D_{\mathrm{sep}}\) one has
\[
 \varpi_{ij}\le(1+4D_{\mathrm{sep}})^{s_0}\le\ct T^{-1/(500A)},
 \qquad \frac{12d^2}{2000A(M+1)}\le\frac{1}{500A}.
\]
For greater distances the two-end bound on \(\xi^\alpha\) following
Theorem~\ref{update:batch} gives an exponentially small absolute
sum over all centers, since \((1+r)^{s_0}\le \ct\gamma^{-s_0}e^{\gamma r}\)
and \eqref{update:sumexp} applies. The weighted errors in the mean
and second moment cost at most
\[
 \ct\big(T^{1/4-1/(500A)-2/4000}
          +T^{1/2-2/(500A)-2/4000}\big)\le\ct T^{1/6}.
\]

For the fourth power it is useful to retain the full row mean.
Put \(m_j=\sum_\alpha\ell_\alpha\E_\alpha\xi^\alpha_{ij}\). Then
\begin{equation}\label{update:mrow}
    \|m\|_\infty+\sqrt T\|m\|_2\le \ct T^{1/4}L_g^2 .
\end{equation}
For the remainder this is \eqref{update:row1}, and for the
rank-one term the Euclidean part is bounded by
\(\sqrt T\|W\|\,\ct T^{3/2}\|W_{i,:}\|\le \ct T^{1/2}\).
Removing the diagonal at \(j=i\) does not increase either norm.
In particular, with \(\|m\|_{4,T}^4=T\sum_j|m_j|^4\),
\[
 \|m\|_{4,T}\le\|m\|_\infty^{1/2}
          \big(\sqrt T\|m\|_2\big)^{1/2}\le\ct T^{1/4}L_g^2 .
\]

Write \(v_j=W_{ij}/(\gamma_i\gamma_j)\),
\(z_j=\xi^\alpha_{ij}/(\gamma_i\gamma_j)\) with zero diagonal, and put
\[
       D_2^\alpha=\sqrt T\sum_j |v_j|^2|z_j|^2,\qquad
       D_4^\alpha=\sqrt T\sum_j |z_j|^4.
\]
Since \(\sqrt T\sum_j |v_j|^4\le \ct\), we have
\(D_2^\alpha\le \ct(D_4^\alpha)^{1/2}\). The individual bound
\begin{equation}\label{update:d4}
           D_4^\alpha\le \ct\big(|\Delta W_{i\alpha}|^4+T^{1/2}\big)
\end{equation}
follows for the rank term by \eqref{update:assume} on row
\(\alpha\). For the remainder, \eqref{update:row2} gives
\[
 \sqrt T\sum_j|R^\alpha_{ij}|^4
 \le T^{-1/2}\sup_j|R^\alpha_{ij}|^2\cdot T\sum_j|R^\alpha_{ij}|^2
 \le\ct T^{1/2}.
\]
The exact scalar identity, with \(a=\Re(\bar v z)\), is
\[
 |v+z|^4-|v|^4
 =4|v|^2 a+2|v|^2|z|^2+4a^2+4a|z|^2+|z|^4 .
\]
Here \(2|a||z|^2\le |v|^2|z|^2+|z|^4\), so
\begin{align*}
 U_i^\alpha&=4\sqrt T\sum_j|v_j|^2\Re(\bar v_j z_j)
                       +O(D_2^\alpha+D_4^\alpha),\\
 \sqrt T\sum_j |v_j|^3|z_j|
   &\le\Big(\sqrt T\sum_j|v_j|^4\Big)^{1/2}
                  (D_2^\alpha)^{1/2}\le\ct(D_2^\alpha)^{1/2}.
\end{align*}
Since \(D_2^\alpha\le\ct(D_4^\alpha)^{1/2}\) and
\(D_4^\alpha\le\ct\),
\[
 |U_i^\alpha|^2\le\ct(D_2^\alpha+D_4^\alpha),\qquad
 |U_i^\alpha|\le\ct(D_4^\alpha)^{1/4}.
\]

Choose the signs \(\ell_\alpha\) to align the means of the real
linear terms. Since \(\|v\|_{4,T}\le\ct T^{1/8}\),
\eqref{update:mrow} and H\"older's inequality bound their total by
\[
 \ct T^{-1/2}\|v\|_{4,T}^3\|m\|_{4,T}
      \le\ct T^{-1/2+3/8+1/4}L_g^2 .
\]
The rank-one parts in \eqref{update:xi}, using
\(\E_\alpha|\Delta|^2+\E_\alpha|\Delta|^4\le\ct T\), contribute to
\(\Sigma D_2^\alpha,\Sigma D_4^\alpha\) at most, respectively,
\[
  \ct T^{3/2}\sum_{\alpha,j}s_{ij}s_{i\alpha}s_{\alpha j}
         \le\ct\mathcal T_i,\qquad
  \ct T^{3/2}\sum_\alpha s_{i\alpha}^2\sum_j s_{\alpha j}^2\le\ct T^{1/2}.
\]
This is the only place here where the return bound
\eqref{update:return} is used. It involves only the old state.
For the reset portions let \(r_j=\Sigma|R^\alpha_{ij}|^2\).
By \eqref{update:row2},
\(\sup_j r_j+T\sum_j r_j\le \ct T^{1/2}L_g^2\), so
\[
 \sqrt T\sum_j s_{ij}r_j
   \le T^{-1/2}\Big(T\sum_j s_{ij}^2\Big)^{1/2}
                      \Big(T\sum_j r_j^2\Big)^{1/2}
   \le \ct T^{1/4}L_g^2 .
\]
The contribution of the remainder to the fourth moment is bounded by
\[
 \sqrt T\sum_j\Sigma|R^\alpha_{ij}|^4
  \le T^{-1/2}
      \sup_{\alpha,j,\Delta}|R^\alpha_{ij}|^2
      \left(T\sum_j r_j\right)
   \le\ct T^{-1/2}T^{1/2}T^{1/2}L_g^2 .
\]
Combining the linear and higher order terms gives
\[
 \sum_\alpha|\E_\alpha U_i^\alpha|+\Sigma|U_i^\alpha|^2
 \le\ct\big(\mathcal T_i+
        (T^{1/8}+T^{1/4}+T^{1/2})L_g^2\big)
 \le\ct_R T^{1/64},
\]
since \(1/8-2/4000=0.1245>1/64\). This proves
\eqref{update:scalarbudget} before omission.

Let \(O_\alpha\) denote the omission event for a fixed record
and \(\mathsf x_\alpha^0\) its value before omission.
By \eqref{update:cold}, \(\sum_\alpha\PP_\alpha(O_\alpha)
\le\ct T^{1-.00024}\). For \(\delta=1/6\) or \(1/64\), as
appropriate, the change in the means is bounded by
\[
 \sum_\alpha\big|\E_\alpha(\mathsf x_\alpha^0\ind_{O_\alpha})\big|
 \le\Big(\sum_\alpha\PP_\alpha(O_\alpha)\Big)^{1/2}
      \big(\Sigma|\mathsf x_\alpha^0|^2\big)^{1/2}
 \le\ct_R T^{(1-.00024+\delta)/2}=o(T^\delta).
\]
The second moments can only decrease. For the individual jump
we have \(|\Delta|\le\ct T\) on a miss. At a hit retained at
endpoint \(i\), \eqref{update:cold} gives
\[
 |W_{i\alpha}|\le2u_*(1+d_\infty(i,\alpha))^{-s_0}
 \le 2^{1+s_0} u_*T^{\beta s_0/d}.
\]
When both endpoints are kept, use
\(\varpi_{ij}\le 2^{s_0}\max(\varpi_{i\alpha},\varpi_{j\alpha})\) to obtain
\(\varpi_{ij}|W_{i\alpha}W_{\alpha j}|\le \ct u_*^2 T^{\beta s_0/d}\).
By \eqref{update:profile}, the individual cavity and logarithm
changes cost at most \(\ct|\Delta|(s_{i\alpha}+L_g T^{1/2})\).
The weighted remainder at a near pair costs at most
\(\ct T^{1/4-1/(500A)}\) by \eqref{update:row2}, and a far pair is
exponentially small by the preceding spatial argument.
These estimates give \eqref{update:scalarjump} since
\[
  1/4-1/(500A)-\beta s_0/d>1/5,\qquad
  T^{1/5}\le d^{-A/5}\ll u_*^2 .
\]
Finally \eqref{update:d4} gives \(|U_i^\alpha|\le
\ct(|\Delta W_{i\alpha}|+T^{1/8})\le\ct u_*\) on a miss or a retained
hit. This argument uses the full row at \(\alpha\), including columns
which have themselves been nominated.
\end{proof}

For a fixed record in a separated batch one may thus use a single
local trial, with zero increments if no center is nearby. To see the
precise error, discard pairs at distance greater than \(4D_{\mathrm{sep}}\) and
restrict the fourth power to columns within that distance. The
weighted absolute tails of the old and temporary matrices give an
error \(O(\exp(-c/\sqrt T))\). If multiple raw selections are made,
include the information-only centers in the separation condition
and use all selected sites within \(10L_{\mathrm{batch}}\) of the root. There is at
most one. When each nomination set is within \(D_{\mathrm{sep}}\) of its center,
all possible nominations of the relevant endpoints are determined
there. The batch comparison of Theorem~\ref{update:batch} with only
that center retained applies to the entire restricted region.
The products and fourth powers in the records have bounded
derivatives on the ranges in question apart from the spatial
weight. Even with the count of columns the resulting error is
bounded by
\[
 \ct(10D_{\mathrm{sep}})^d(1+4D_{\mathrm{sep}})^{s_0}\varepsilon_*
 \le \exp\big(\ct' d^3\log(2/T)-T^{-3/2}\big)
 \le e^{-c/\sqrt T}.
\]
In fact \(d^3\log(2/T)=o_d(T^{-1/2})\), by
\(T\le d^{-A}\).

Write \(\mathcal A_\alpha^{\mathrm{sel}}\) for selection of a local
active center, and \(p_\alpha^{\mathrm{sel}}=\PP'(\mathcal A_\alpha^{\mathrm{sel}})\).
For a single record, the events \(\mathcal A_\alpha^{\mathrm{sel}}\)
in this neighborhood are disjoint. The local approximation
\[
 \mathsf x_{\mathrm{loc}}
   =\sum_\alpha\ind_{\mathcal A_\alpha^{\mathrm{sel}}}\mathsf x_\alpha
\]
uses the prescribed hit-dependent omission. A query at a
pending site contributes zero. Omitting terms of zero selection
probability, we have the two exact conditional identities
\begin{align*}
 \E'\mathsf x_{\mathrm{loc}}
   &=\sum_\alpha p_\alpha^{\mathrm{sel}}\E'_\alpha\mathsf x_\alpha,\\
 \E'|\mathsf x_{\mathrm{loc}}|^2
   &=\sum_\alpha p_\alpha^{\mathrm{sel}}\E'_\alpha|\mathsf x_\alpha|^2 .
\end{align*}
The actual temporary record \(\mathsf x\) differs from this
variable by \(O(e^{-c/\sqrt T})\). Both are bounded. Hence
\[
 |\E'\mathsf x|+\E'|\mathsf x|^2
 \le p_\circ\sum_\alpha\big(
     |\E'_\alpha\mathsf x_\alpha|+\E'_\alpha|\mathsf x_\alpha|^2\big)
      +\ct e^{-c/\sqrt T}.
\]
By \eqref{local:raw-law}, each conditional answer law satisfies
\eqref{update:clock}. Proposition~\ref{update:scalars} bounds the
sum by \(\ct T^{1/6}\) or \(\ct_R T^{1/64}\), as appropriate.
In this argument the selection probabilities are evaluated
before any of the present answers are used for admission.
The changes due to actual installations require their own
estimates.

\section{Permanent installation after an ordinary hit}\label{sec:ordinary}

There are two changes of the inverse at an ordinary hit. The
first restores coherence at the new reports on the entire old
active set. The second installs the groups whose admission tests
succeed and restores coherence on the surviving coordinates. The
distinction matters for conditional expectations. The decision to
install a group may depend on every answer in the batch, so the
centered part of the first change must be retained even if the
group is rejected. We estimate the second change uniformly over
the possible decisions. The passive blocks and the initial basis
remain fixed throughout.

\subsection{Order of the operations}

Fix \(n<m\), \(T=T_n\) and the active set \(J\) just before a
batch, with the hypotheses of Section~\ref{update:state}.
An ordinary candidate \(z\) is an active site with \(t_z=T\)
whose slot has yet to be used. At an undecided frozen site an
outstanding slot gives an information query, with a negative
answer for a deleted label. These types are determined by the
old history. In this section write \(\dist=\dist_\infty\) and use
\begin{equation}\label{ordinary:scales}
  R_T=R(T),\qquad D_T=D(T),\qquad L_T=L(T),\qquad
  \gamma=T^{11d^2}
\end{equation}
from \eqref{local:lengths} and \eqref{update:radii}, also before
the first protection. Lemma~\ref{local:schedule} separates queried
sites by at least \(96L_T\). For either type of query the group
nominated on a hit is
\begin{equation}\label{ordinary:group}
 S_z=J\cap(\mathcal N_n(z)\cup H_0(z)),\qquad
 |S_z|,\ \#\{z:i\in S_z\}\le m_1,\qquad
 m_1=\ct(d^{400}+T^{-\beta})\le T^{-.00024}.
\end{equation}
Indeed, for \(U_z=\mathcal N_n(z)\cup H_0(z)\) the relation
\(i\in U_z\) is symmetric. By \eqref{marks:geometry} and
\eqref{marks:table},
\[
 \begin{aligned}
 \max\big\{|S_i|,\#\{z:i\in S_z\}\big\}
   &\le |U_i|\le \ct d^{40}+T^{-\beta}+d^{400},\\
 m_1 T^{.00024}
   &\le \ct\big(d^{400-.00024A}
              +d^{-A(.00024-\beta)}\big)=o_d(1).
 \end{aligned}
\]
The last estimate uses \(T\le d^{-A}\), with \(A=10^{14}\)
and \(\beta=d^{-100}\). The same two references give
\[
 \sup_{i\in S_z}\dist(i,z)
 \le\max\{40,T_0^{-3},R_n^{\mathrm{mark}}\}\le R_T .
\]
For an ordinary query \(z\in S_z\). Distinct selected centers
have disjoint \(D_T\)-cubes, since \(2D_T<96L_T\), and so have
disjoint groups.

Let \(I_z=\ind_{\{(z,n)\in\mathfrak D\}}\). At each selected
active site the temporary step is
\begin{equation}\label{ordinary:jump}
 \mu_z=\sigma_z \mathfrak v_n\longmapsto
   \mu_z+\Delta_z=\sigma_z(1-2I_z)\mathfrak v_{n+1}.
\end{equation}
For the \(r\)-th list of cells the conditioning field is
\(\mathscr F=\mathscr F_{\rm past}\vee
\sigma(\mathscr L_1,\ldots,\mathscr L_{r-1})\), with the raw
data of earlier separated lists as in Section~\ref{sec:update}.
For the entire batch use just the past.
We write \(\E'\) for conditioning on \(\mathscr F\), and \(\mathsf A_z\)
for the event that the slot of \(z\) is selected. When
\(\pi_z=\PP'(\mathsf A_z)>0\), the conditional law at \(z\) is
\[
 \E'_z U=\frac{\E'[\ind_{\mathsf A_z}U]}{\pi_z},\qquad
 0\le\pi_z\le p_{\circ},\qquad
 \E'_z I_z\le \mathfrak w_n\le\ct T .
\]
Terms with \(\pi_z=0\) will carry zero weight. At an ordinary
site the more precise estimates \eqref{local:raw-law} hold. If
the current slots have already been specified we take
\(p_{\circ}=1\). None of these conditionings includes an approval.
The change \eqref{ordinary:jump} stands whatever the decision.

Apply Theorem~\ref{update:batch} on \(J\). To see which signs
are then known, denote by \(L_i^{\rm rem}\) the residual times at
\(i\) just before the answers. If \(I_z=1\), then for
\(i\in S_z\setminus\{z\}\), \(l\in L_i^{\rm rem}\),
\[
 l\ge n,\qquad
 i\in\mathcal N_{\min(n,l)}(z)\ \text{or}\ i\in H_0(z)
 \quad\Longrightarrow\quad (i,l)\notin\mathfrak D .
\]
In the first case the two labels are adjacent in the geographic
graph. In the second case both labels belonged to the lists in a
negative pair test, since the lists can only shrink. As \(i\) is
active, no earlier hit has occurred there. Hence on the hit branch
\[
 X_i=
 \begin{cases}
 -\sigma_z,&i=z\in J,\\
 \sigma_i,&i\in S_z\setminus\{z\},
 \end{cases}
 \qquad \mu_i^{\mathrm{tmp}}=X_i\sqrt{1-t_i^{\mathrm{tmp}}}
                  \quad(i\in S_z).
\]
The second line applies throughout \(S_z\) for an information
query, when \(z\notin J\).

Process the ordinary hits in a specified order. At each one,
test the proposed union with the permanent set including all
approvals so far. We impose the rule of Section~\ref{sec:early}
before the first protection and that of Section~\ref{sec:admit}
thereafter. Further restrictions on approval are permitted.
Each approved group is installed at
\begin{equation}\label{ordinary:permanent}
             y_i^*=y(\kappa_i^{\mathrm{tmp}},X_i \mathfrak v_m) .
\end{equation}
The cavity in this formula is that of the common temporary reset.
A refused group keeps its temporary physical diagonal and enters
\(B_{\fr}\). At an information hit all active members of the group
likewise keep their temporary diagonals and enter \(B_{\fr}\).
Already frozen sites retain their old physical values throughout.
Every answer and every forced deletion is recorded in the residual
graph, including those in a refused group.

Let \(S\) be the union of approved groups and \(F\) the union
of the other hit groups in \(J\), including those nominated by
information queries. Both are subsets of the old \(J\). In this
section \(S\) does not denote the initial candidate mask. The
second correction acts on \(J_0=J\setminus(S\cup F)\). For
either kernel \(\mathsf H\), the matrix retained for the estimates
on \(J\) is
\[
 \widetilde{\mathsf H}_{ij}
 =\begin{cases}
   \mathsf H^{+}_{ij}, &(i,j)\in J_0^2,\\
   \mathsf H^{\mathrm{tmp}}_{ij}, &(i,j)\in J^2\setminus J_0^2 .
 \end{cases}
\]
A numerical alarm subsequently restricts \(\mathsf H^+\) to a
principal block. This leaves the increment on the old set intact,
including its temporary part at all removed indices.

\subsection{Bounds inherited from the temporary state}

The estimates for the second correction must hold for each
subcollection of the batch and for certain sums over all
potential hits.

\begin{lemma}\label{ordinary:input}
In the old state, in every temporary state for a subcollection of
the queries and in every separate temporary hit trial, coherence
holds on \(J\), the cavities lie in a fixed compact subset of
\(\C_-\) and \(qT\le t_i\le T\). In this section \(g>0\)
denotes half the real gap parameter in \eqref{update:assume},
so \(g=g_{\mathrm{ph}}/2\) suffices for that choice of input gap.
For \(W\) in any of the indicated states,
\begin{equation}\label{ordinary:basic}
 \|W\|_{\max}+T\|W\|+\sup_i\sqrt T\|W_{i,:}\|_2\le \ct,\qquad
             \Re(I-\mathcal P)\succeq g I ,
\end{equation}
\begin{equation}\label{ordinary:physical}
 \sup_i\sum_{\dist(i,j)>R_T} e^{64\gamma\dist(i,j)}|W_{ij}|
                       \le e^{-T^{-2}} .
\end{equation}
For each queried ordinary site \(z\), the joint and separate
observations with the same answer give temporary cavities in
\(Q_{D_T}(z)\) differing by at most \(\exp(-c/\sqrt T)\), and
the same holds for the absolute row sums of the differences of \(W\).
More generally two batches agreeing on all queries within distance
\(2D_T\) of a region have this agreement on the region. The temporary
report changes themselves agree there exactly.

For the sums let \(W\) denote the old matrix, \(W^z\) the separate
temporary matrix on a hit at \(z\) and \(\delta_z W=W^z-W\).
Use \(\Sigma_T f_z=T\sum_z f_z\) over the ordinary candidates
with one hit branch per candidate, as in
Proposition~\ref{update:groups}. For any fixed \(f\) on \(J\),
\begin{equation}\label{ordinary:suminput}
\begin{aligned}
 \delta_i^z&=T\|(\delta_z W)_{i,:}\|_2^2,&
 \sup_i\Sigma_T \delta_i^z&\le \ct,&
 \Sigma_T\|T (\delta_z W) f\|^2&\le \ct\|f\|^2,\\
 r_i^z&=T\sum_{k\in S_z}|W^z_{ik}|^2,&
 \sup_i\Sigma_T r_i^z&\le \ct Tm_1,&
 \Sigma_T\|\ind_{S_z}T W^z f\|^2&\le \ct Tm_1\|f\|^2 .
\end{aligned}
\end{equation}
The changes of \(t\) from the old state to the \(z\)-trial are
confined to \(z\). In particular the factors \(t_i\) on the
complement of \(S_z\) are common to the old and temporary states.
\end{lemma}

\begin{proof}
Theorem~\ref{update:batch} applies to each subcollection, including
the empty collection, and gives \eqref{ordinary:basic} with the
asserted compactness. Its comparison error at the lengths
\eqref{ordinary:scales} is \(e^{-T^{-2}}\le e^{-c/\sqrt T}\).
The permanent set has not changed. Consequently, with
\(Z=\sqrt h\,G\sqrt h\) in the temporary state,
\eqref{admit:tails}--\eqref{admit:active} at the common cutoff give
\[
 \sum_{\dist(i,j)>R_T}e^{64\gamma\dist(i,j)}|W_{ij}|
 \le \frac{\ct}{T}
      \sum_{\dist(i,j)>R_T}e^{64\gamma\dist(i,j)}|Z_{ij}|
 \le \frac{\ct}{T}e^{-T^{-3}}\le e^{-T^{-2}}.
\]
Only the active endpoints are rescaled, so no lower bound of order
\(T\) on the damping of previously installed sites is needed.
In \eqref{update:groupbounds} choose the hit branch for every
candidate and take the groups from \eqref{ordinary:group}.
Transposition gives
\(\|P_{S_z}W^ze_i\|_2^2=r_i^z/T\), proving
\eqref{ordinary:suminput} with weight \(T\) per center. The
single-site trial changes only the report at \(z\).
\end{proof}

\begin{lemma}[Weighted inverses on the active set]\label{ordinary:inv}
For any matrix \(W\) in Lemma~\ref{ordinary:input} put
\(\Pi_{ij}=t_j W_{ij}^2\). For each principal block of \(\Pi\),
denoted by the same symbol, and any real function \(\phi\) of
Lipschitz constant at most one,
\begin{equation}\label{ordinary:invbound}
 \left\|e^{v\phi}(I-\Pi)^{-1}e^{-v\phi}\right\|_{\infty\to\infty}
       \le L_g,\qquad |v|\le 32\gamma,\qquad
 L_g=C_*d^4\log(2/T)\le T^{-1/64}.
\end{equation}
Also \(T W\) has bounded operator norm under these conjugations,
and \(\sqrt T W\) has bounded row and column Euclidean norms
after multiplication entrywise by \(e^{32\gamma\dist(i,j)}\).
\end{lemma}

\begin{proof}
For coherent data the proof of Lemma~\ref{update:inverse} uses
only the Ward inequality, the phase gap and the spatial tails.
All three persist on a principal set \(E\). In fact
\[
 \sum_{j\in E}|\Pi_{ij}|\varrho_j\le\varrho_i,\qquad
 \left\|\frac{I+\mathcal P_{EE}}2 f\right\|^2
 \le \frac{1+2(1-g)+1}{4}\|f\|^2 .
\]
Since \(e^{v(\phi(i)-\phi(j))}\le e^{32\gamma\dist(i,j)}\),
the weighted row bound of that proof yields
\eqref{ordinary:invbound} after increasing \(C_*\). A new
fourth-power estimate at the temporary state is unnecessary.
The corresponding Euclidean row estimate follows from
\[
 T\sum_j e^{64\gamma\dist(i,j)}|W_{ij}|^2
 \le e^{64\gamma R_T}T\|W_{i,:}\|_2^2
       +T\|W\|_{\max} e^{-T^{-2}}\le\ct ,
\]
and transposition gives the column estimate.

For the operator norm, partition the torus into boxes of side
lengths in \([R_T,2R_T]\). Each box has at most \(5^d\) boxes
within distance \(R_T\). For such a pair \(B,C\), center \(\phi\)
at a point of \(B\) and put \(D_U=e^{v\phi}|_U\), \(U=B,C\).
The centering leaves the conjugation unchanged. Since
\(|\phi|\le 5R_T\) on \(B\cup C\),
\[
 \begin{aligned}
 D_B W_{BC}D_C^{-1}-W_{BC}
   &=(D_B-I)W_{BC}D_C^{-1}+W_{BC}(D_C^{-1}-I),\\
 T\|D_B W_{BC}D_C^{-1}-W_{BC}\|
   &\le (e^{10|v|R_T}-1)T\|W\|\le\ct\gamma R_T.
 \end{aligned}
\]
The row and column test on the block norms bounds the total change by
\[
 \ct 5^d\gamma R_T+2e^{-T^{-2}}\le
  2\ct 5^d T^{d^2}+2e^{-T^{-2}}=o_d(1),
\]
where \eqref{ordinary:physical} bounds all remaining blocks.
\end{proof}

\paragraph{Scale hierarchy guide.}
For the rest of this section use
\begin{equation}\label{ordinary:budget}
 \eta=Tm_1,\qquad \rho=L_g\eta,\qquad H_*=L_g^3\eta,\qquad
 1\le L_g\le T^{-1/64}.
\end{equation}
Here \(\eta\) bounds the cost of a single group, \(\rho\)
bounds a correction after applying the phase inverse and \(H_*\)
allows two further factors of \(L_g\) in the sum over trials.
Since \(m_1\le T^{-.00024}\), we have
\[
 \begin{aligned}
 \eta\le\rho &\le T^{1-.00024-1/64}=T^{.984135},\\
 \rho\le H_* &\le T^{1-.00024-3/64}=T^{.952885}.
 \end{aligned}
\]
In particular \(\rho=o_d(T^{.98})\) and \(H_*=o_d(T^{.95})\)
uniformly over all the layers.

\subsection{The second correction}

Throughout this subsection the symbols \(p,A,t,\mu,\kappa,B,W\) refer
to a coherent temporary state. The sets \(S,F,J_0\) may come from the entire
batch or from any trial with a chosen subset of the ordinary
hits approved. Approval of a single isolated hit means
\(S=S_z,\ F=\varnothing\). We construct the inverse for all
these trials directly from the temporary inverse.

\paragraph{Separating the diagonal on the installed sites.}
In this subsection \(d_i\) is a local scalar for a change
of report or a reduced diagonal perturbation. The physical
diagonal \(a(1+X_i)\) remains fixed. At \(i\in S\) the
temporary and terminal signs agree, so
\[
 d_i=X_i\mathfrak v_m-\mu_i,\qquad
 |d_i|=\frac{t_i-T_m}{\sqrt{1-T_m}+\sqrt{1-t_i}}\le\ct T .
\]
At fixed \(\kappa_i\) write \(k_i^*=k_i-bd_i\).
Using \(k_i+b(1+\mu_i)=\kappa_i+2b\), we obtain
\[
 \begin{aligned}
 y_i^*-y_i
   &= b\kappa_i
       \frac{(1+\mu_i+d_i)k_i-(1+\mu_i)(k_i-bd_i)}
            {k_i(k_i-bd_i)}\\
   &=\frac{bR_i d_i}{k_i k_i^*}
     =b A_i\frac{d_i}{1-p_i d_i}.
 \end{aligned}
\]
Thus the normalized perturbation satisfies
\[
 \mathsf V_i=\frac{y_i^*-y_i}{bA_i}=\frac{d_i}{1-p_id_i},
 \qquad
 1+\mathsf V_i p_i=\frac1{1-p_id_i},\qquad
 (1+\mathsf V_i p_i)^{-1}\mathsf V_i=d_i .
\]
Here \(1-p_i d_i=k_i^*/k_i\ne0\) since both cavity
denominators have negative imaginary part. We need no lower
bound for this ratio uniform in \(b\).
Let \(d_S=\diag_{i\in S}d_i\), \(\mathsf V=\diag_{i\in S}\mathsf V_i\)
and denote \(J_0\) by the block subscript \(0\).
Let \(U_S\) be the injection of the \(S\)-coordinates into
the full space, multiplied on the right by
\(\diag_{i\in S}\sqrt{bA_i}\) in the temporary coordinates.
Then \(U_S^{\trp}G U_S=B_{SS}\), where the transpose is
bilinear. Writing \(G^{-1}\) for the temporary physical matrix,
we have
\[
 \begin{aligned}
 \frac{\det(G^{-1}+U_S\mathsf V U_S^{\trp})}{\det G^{-1}}
   &=\det(I+\mathsf V U_S^{\trp}G U_S)\\
   &=\det(I+\mathsf V\diag p_S)\det(I+d_S W_{SS}),\\
 I+\mathsf V B_{SS}
   &=(I+\mathsf V\diag p_S)(I+d_S W_{SS}).
 \end{aligned}
\]
Here \(\det(I+\mathsf V\diag p_S)\ne0\) by the scalar identities.
It remains to control the factor containing \(W_{SS}\).
For a single group \(S_z\), entry and column bounds give
\[
 \begin{aligned}
 \|W_{S_z S_z}\|&\le m_1\|W\|_{\max}\le\ct m_1,\\
 \|W_{J S_z}\|^2&\le \|W_{J S_z}\|_{\HS}^2
     =\sum_{k\in S_z}\|W_{:,k}\|_2^2\le\ct m_1/T .
 \end{aligned}
\]
The same estimates hold under conjugations by \(e^{v\phi}\),
\(|v|\le32\gamma\), by the diameter bound \(2R_T\) and
Lemma~\ref{ordinary:inv}. To pass to several groups write
\(E_z=\{i\in J:\dist(i,S_z)\le R_T\}\subset Q_{2R_T}(z)\).
For the approved centers the \(E_z\) are disjoint. Hence
\[
 \left\|\sum_z P_{E_z}W P_{S_z}f\right\|^2
   =\sum_z\|P_{E_z}W P_{S_z}f\|^2
   \le \ct\frac{m_1}T\sum_z\|P_{S_z}f\|^2
   \le \ct\frac{m_1}T\|f\|^2 .
\]
Here \(P_E\) denotes a coordinate projection. Every omitted
entry of \(W_{JS}\), and every entry of \(W_{SS}\) between
different groups, has distance greater than \(R_T\).
The absolute row and column sums of these remainders are at most
\(e^{-T^{-2}}\) by \eqref{ordinary:physical}, also under
conjugation. Taking transposes and reversing \(v\) yields
\[
 \|W_{0S}\|+\|W_{SJ}\|\le\ct\sqrt{m_1/T},\qquad
 \|d_S W_{SS}\|\le\ct Tm_1=\ct\eta<1/2.
\]
Consequently the physical inverse exists. In the resolvent
identity the factors adjacent to \(W_{0S}\) reduce in the order
\[
 (I+\mathsf V B_{SS})^{-1}\mathsf V
 = (I+d_S W_{SS})^{-1}(I+\mathsf V\diag p_S)^{-1}\mathsf V
 = (I+d_S W_{SS})^{-1}d_S .
\]
The normalized block on \(J_0\), before changing the cavities, is
\begin{equation}\label{ordinary:woodbury}
 \begin{aligned}
 \widehat B&=B_{00}-W_{0S}(I+\mathsf V B_{SS})^{-1}\mathsf V W_{S0}
            =B_{00}-K_S,\\
 K_S&=W_{0S}(I+d_S W_{SS})^{-1}d_S W_{S0}.
 \end{aligned}
\end{equation}

For each \(i\in J\) there is at most one group at distance
at most \(R_T\). Hence, for \(|v|\le32\gamma\),
\[
 \begin{aligned}
 r_i(v)&=T\sum_{k\in S}e^{2|v|\dist(i,k)}|W_{ik}|^2\\
 &\le Tm_1e^{64\gamma R_T}\|W\|_{\max}^2
       +T\|W\|_{\max}e^{-T^{-2}}\le\ct\eta .
 \end{aligned}
\]
Write \(r_i=r_i(0)\). The middle factor of \(K_S\) has norm
at most \(2\|d_S\|\le\ct T\), while
\(\|(W_{0S})_{i,:}\|_2=\sqrt{r_i/T}\).
In particular
\[
 \begin{aligned}
 T\|K_S\|&\le\ct T^2(m_1/T)=\ct\eta,\\
 T\|(K_S)_{i,:}\|_2^2
 &\le \ct T (r_i/T)T^2(m_1/T)=\ct\eta r_i .
 \end{aligned}
\]
Bounding the right column by \(\sqrt{r_j/T}\) gives all three estimates
\begin{equation}\label{ordinary:K}
 |(K_S)_{ij}|\le \ct\sqrt{r_i r_j},\qquad
 T\|K_S\|\le \ct\eta,\qquad
 T\|(K_S)_{i,:}\|_2^2\le \ct\eta r_i .
\end{equation}
In the last two bounds one may conjugate as above and replace
\(r_i\) by \(r_i(v)\).
With \(\widehat W=\off\widehat B\) put
\(\widehat\Pi_{ij}=t_j\widehat W_{ij}^2\).
Let \(\Pi_{00}\) be the principal block of \(\Pi\) on \(J_0\).
Row Cauchy--Schwarz gives
\begin{align*}
 \sum_j e^{16\gamma\dist(i,j)}
              |(\widehat\Pi-\Pi_{00})_{ij}|
 &\le\Big(T\sum_j e^{32\gamma\dist(i,j)}|(K_S)_{ij}|^2\Big)^{1/2}
      \Big(T\sum_{j\ne i}(|W_{ij}|+|\widehat W_{ij}|)^2\Big)^{1/2}\\
 &\le\ct\sqrt{\eta r_i(16\gamma)}\le\ct\eta ,
\end{align*}
where the conjugation for \eqref{ordinary:K} uses the function
\(j\mapsto-\dist(i,j)\). The factorization
\[
 I-\widehat\Pi=(I-\Pi_{00})
     \big[I-(I-\Pi_{00})^{-1}(\widehat\Pi-\Pi_{00})\big]
\]
therefore gives, for \(|v|\le16\gamma\),
\[
 \|e^{v\phi}(I-\widehat\Pi)^{-1}e^{-v\phi}\|_{\infty\to\infty}
 \le \frac{L_g}{1-\ct L_g\eta}\le2L_g .
\]

\paragraph{The surviving cavities.}
Keep the just installed physical values fixed. On \(J_0\) now take
\(p_i^+=p_i+A_i x_i\) and keep the reports fixed. This changes
\(y_i\) by \(-b t_i A_i x_i\). Write \(\mathfrak e_i=(K_S)_{ii}\) and
\(I_i=J_0\setminus\{i\}\). From the same change of variables
as in \eqref{update:map} the coherence equations become
\begin{equation}\label{ordinary:fixed}
\begin{aligned}
 x_i&=-\frac{\zeta_i}{1+(2\mu_i-t_i p_i)\zeta_i},\qquad
             F_x=\diag(t_i x_i),\\
 \zeta_i&=\mathfrak e_i-\widehat W_{i I_i}(F_x)_{I_i}
   (I-\widehat B_{I_i I_i}(F_x)_{I_i})^{-1}\widehat W_{I_i i}
      =\mathfrak e_i+(\widehat\Pi \zeta)_i+\mathcal E_i(\zeta).
\end{aligned}
\end{equation}
The row and operator bounds
\[
 \sup_i\sqrt T\|\widehat W_{i,:}\|_2+T\|\widehat B\|\le\ct
\]
follow from \eqref{ordinary:basic}, \eqref{algebra:compact} and
\eqref{ordinary:K}. Indeed
\(T\|\widehat B\|\le T\|W\|+T\|\diag p\|+T\|K_S\|\), and
\(\widehat W=W_{00}-\off K_S\).
On a sufficiently small fixed ball we have
\(\|\widehat B F_x\|\le\ct\|\zeta\|_\infty<1/2\), also on
every principal set. To identify the coherence equation let
\(u_i=p_i-\zeta_i\) be the normalized diagonal after all changes
on \(I_i\). The last change at \(i\) and its new endpoint
factors give
\[
 \begin{aligned}
 (1-t_i x_i u_i)(B^+_{ii}-p_i^+)
 &= u_i\big[1+(2\mu_i-2t_i p_i)x_i-t_i A_i x_i^2\big]\\
 &\quad -(1-t_i x_i u_i)(p_i+A_ix_i)\\
 &= -\zeta_i-\big[1+(2\mu_i-t_i p_i)\zeta_i\big]x_i=0 .
 \end{aligned}
\]
The quadratic terms cancel, and the linear coefficient uses
\(A_i=1+2\mu_i p_i-t_i p_i^2\).
The unweighted argument of Lemma~\ref{update:rem} applies with
\(\widehat B\) by the row and operator estimates just proved.
In particular it gives
\begin{equation}\label{ordinary:nonlinear}
 |\mathcal E_i(\zeta)|\le \ct\sum_j T|\widehat W_{ij}|^2|\zeta_j|^2,
 \qquad \|\mathcal E'(\zeta)\|_{\infty\to\infty}\le \ct\|\zeta\|_\infty .
\end{equation}
Only the temporary inverse was used. On the ball of radius
\(\ct_0\rho\), the map
\(\mathcal T(\zeta)=(I-\widehat\Pi)^{-1}(\mathfrak e+\mathcal E(\zeta))\)
satisfies
\[
 \|\mathcal T(0)\|_\infty\le\ct L_g\eta=\ct\rho,\qquad
 \|\mathcal T'(\zeta)\|_{\infty\to\infty}
       \le\ct\ct_0 L_g\rho\le\ct\ct_0 H_* .
\]
Choose \(\ct_0\) larger than twice the constant in the first
bound and then \(d\) large enough for the derivative bound to be
at most \(1/2\). Thus
\(\|\mathcal T(\zeta)\|_\infty\le\ct_0\rho/2+
\|\zeta\|_\infty/2\) on the ball. The unique fixed point there
satisfies
\begin{equation}\label{ordinary:small}
  \|\zeta\|_\infty\le \ct\rho,\qquad
  |x_i|+|\kappa_i^+-\kappa_i|\le \ct|\zeta_i|.
\end{equation}
For the cavity bound use
\(\kappa_i^+-\kappa_i=-(R_i/b)x_i/(1+(A_i/p_i)x_i)\).
The new variables stay in a slightly enlarged fixed compact set.

If \(S=\varnothing\) this solution is zero. Otherwise take
\(\phi(i)=\dist(i,S)\). Equations \eqref{ordinary:K} and
\eqref{ordinary:physical} give
\(\|e^{16\gamma\phi}\mathfrak e\|_\infty\le \ct\eta\). For example
\(e^{16\gamma\phi(i)}r_i\le r_i(8\gamma)\).
With \(U=\|e^{16\gamma\phi}\zeta\|_\infty\), the triangle
inequality for \(\phi\) yields
\[
 \begin{aligned}
 e^{16\gamma\phi(i)}|\mathcal E_i(\zeta)|
 &\le \ct\|\zeta\|_\infty U
        \sum_j T e^{16\gamma\dist(i,j)}|\widehat W_{ij}|^2
 \le \ct\rho U,\\
 U&\le 2L_g\big(\|e^{16\gamma\phi}\mathfrak e\|_\infty+
                  \|e^{16\gamma\phi}\mathcal E(\zeta)\|_\infty\big)
 \le\ct L_g(\eta+\rho U).
 \end{aligned}
\]
Since \(\ct L_g\rho<1/2\), this proves
\begin{equation}\label{ordinary:qdecay}
       |x_i|+|\zeta_i|\le \ct\rho e^{-16\gamma\dist(i,S)}.
\end{equation}

\paragraph{A joint formula.}
Extend \(\zeta,x\) by zero on \(J\setminus J_0\). Let \(\mathsf D_0\) denote
the diagonal projection on \(J_0\), and set
\begin{equation}\label{ordinary:joint}
\begin{aligned}
 l_i&=\ind_S(i)+|x_i|,\qquad l=\diag(l_i),\\
 d_i&=\begin{cases}
      X_i \mathfrak v_m-\mu_i & i\in S,\\
      -t_i x_i/(1-t_i p_i x_i)&i\in J_0,\\
      0&i\in F ,
     \end{cases}\\
 \upsilon_i^+&=\ind_{J_0}(i)\,
  \frac{\sqrt{1+(2\mu_i-2t_i p_i)x_i-t_i A_i x_i^2}}
            {1-t_i p_i x_i},\qquad \Upsilon=\diag(\upsilon_i^+),\\
 \mathcal M&=(I+\diag(d_i)W)^{-1}\diag(d_i),\\
 Y&=\off\big[\Upsilon(W-W\mathcal M W)\Upsilon-\mathsf D_0 W \mathsf D_0\big].
\end{aligned}
\end{equation}
The square root in the endpoint factor \(\Upsilon\) is taken
near \(1\), giving the ratio of the prescribed analytic roots by
continuity. To see that \(Y\) is the exact change in \(W\) on the
surviving pairs, extend the normalized diagonal perturbation
\(\mathsf V\) by \(\mathsf V_i=-t_i x_i\) on \(J_0\) and
\(\mathsf V_i=0\) on \(F\). Temporarily denote \(\diag p\) by
\(p\) and \(\diag(d_i)\) by \(d'\). Thus
\(d'=(I+\mathsf V p)^{-1}\mathsf V\), and
\begin{align*}
 I+\mathsf V B&=(I+\mathsf V p)(I+d'W),\\
 B(I+\mathsf V B)^{-1}
 &=\big[p+(I-pd')W(I+d'W)^{-1}\big](I+\mathsf V p)^{-1},\\
 I-pd'&=(I+\mathsf V p)^{-1},\qquad
 W(I+d'W)^{-1}=W-W\mathcal M W .
\end{align*}
For the middle line, one uses
\(p+W=p(I+d'W)+(I-pd')W\), keeping \(p\) on the left.
The term \(p(I+\mathsf V p)^{-1}\) is diagonal.
On \(J_0\) the change in the normalization satisfies
\[
 \frac{A_i^+}{A_i}
 =\frac{1+2\mu_i(p_i+A_ix_i)-t_i(p_i+A_ix_i)^2}{A_i}
 =1+(2\mu_i-2t_ip_i)x_i-t_iA_i x_i^2 .
\]
The two outside factors \((I+\mathsf V p)^{-1}\), each
multiplied by the corresponding \(\sqrt{A_i^+}/\sqrt{A_i}\),
therefore give precisely the multipliers in \eqref{ordinary:joint}.

For \(a_i=T\sum_j|W_{ij}|^2 l_j\), we have
\begin{equation}\label{ordinary:mass}
 a_i\le \ct\rho,\qquad
 \|T l^{1/2} W\|\le \ct\sqrt\rho,\qquad
 \mathcal M=T l^{1/2} \mathsf C_1 l^{1/2},\quad \|\mathsf C_1\|\le \ct .
\end{equation}
Indeed
\begin{align*}
 a_i&\le r_i+\ct\rho T\sum_j |W_{ij}|^2\le\ct\rho,\\
 \|T l^{1/2} W\|&\le T\|\ind_S W\|
        +\ct\sqrt\rho\,T\|W\|
       \le\ct(\sqrt\eta+\sqrt\rho).
\end{align*}
Write \(\diag(d_i)=T l^{1/2}\mathsf C_2 l^{1/2}\)
with \(\mathsf C_2\) diagonal, setting its entries to zero
where \(l_i=0\). By \eqref{ordinary:joint},
\(|d_i|\le\ct T l_i\), so \(\|\mathsf C_2\|\le\ct\). Factoring
through \(l^{1/2}\) gives
\[
 \mathsf C_1=(I+\mathsf C_2 T l^{1/2} W l^{1/2})^{-1}\mathsf C_2,
 \qquad
 \|\mathsf C_2 T l^{1/2} W l^{1/2}\|\le\ct\sqrt\rho<1/2 .
\]
Here \(\|l\|\le1\) for large \(d\). These estimates persist under
spatial conjugations up to \(32\gamma\). By
\(\|(Wl^{1/2})_{i,:}\|_2=\sqrt{a_i/T}\) and \eqref{ordinary:mass},
\begin{equation}\label{ordinary:middle}
 |(W\mathcal M W)_{ij}|\le \ct\sqrt{a_i a_j},\qquad
 T\|(W\mathcal M W)_{i,:}\|_2^2\le \ct\rho a_i .
\end{equation}
Under the conjugations, \(a_i\) in the row estimate can be replaced
by \(T\sum_j e^{2|v|\dist(i,j)}|W_{ij}|^2 l_j\le \ct\rho\).
The remaining change in \eqref{ordinary:joint} is the sum of
\((\Upsilon-\mathsf D_0)W\Upsilon\) and \(\mathsf D_0W(\Upsilon-\mathsf D_0)\), with
\(|(\Upsilon-\mathsf D_0)_{ii}|\le \ct|x_i|\).
For instance the contribution of the right multiplier satisfies
\[
 T\sum_j e^{32\gamma\dist(i,j)}
      |W_{ij}|^2|\upsilon_j^+-\ind_{J_0}(j)|^2
 \le \ct\rho^2 T\sum_j e^{32\gamma\dist(i,j)}|W_{ij}|^2
 \le \ct'\rho^2 .
\]
The left multiplier has the corresponding bound with
\(\ct|x_i|^2\) on the right. Together with
\eqref{ordinary:middle}, this proves
\begin{equation}\label{ordinary:weightedY}
 \|Y\|_{\max}+\sup_i
  \left(T\sum_j e^{32\gamma\dist(i,j)}|Y_{ij}|^2\right)^{1/2}
              \le \ct\rho .
\end{equation}
For the row estimate, choose \(\phi(j)=-\dist(i,j)\) and
\(v=16\gamma\) in the conjugation. These bounds also hold for
\(\widetilde Y=-\off[\mathsf D_0W\mathcal M W \mathsf D_0]\), the change after
factoring out the two new endpoint multipliers.

\paragraph{Compatibility with admission.}
In an actual batch the tests of Section~\ref{sec:early} or
Section~\ref{sec:admit} use the previously approved groups,
including earlier approvals in the current batch. The true
signs on the proposed union are known by rule~(i) following
\eqref{marks:recipients}. Each approval certifies the new
union, and a veto preserves the old certificate. Hence at the end
the certified support is precisely the former permanent set
enlarged by \(S\), even if the last decision was a veto.

For the certified union the exact reset satisfies the active
and installed anchor conditions in \eqref{admit:y}, with the
enlarged compact bounds of \eqref{ordinary:small}. The
conditions on the known passive data have not changed. On
\(S\) the anchor estimates use \(t_i=T_m\) in
\eqref{algebra:coords} and a cavity taken
from the temporary state. On \(F\) the old temporary \(t_i\ge qT\)
and the physical value are retained. On \(J_0\) the report is
unchanged from the temporary state and the new cavity is in the
same enlarged region. Previously frozen sites and earlier permanent
installations have not moved. Pure freezing at the ensuing tests
also preserves these physical conditions. Thus
Theorem~\ref{admit:physical} applies again to the resulting
state. In hypothetical trials, the invertibility and spatial
bounds in this subsection followed from the common temporary
state before admission of the proposed union.

\subsection{Sums over all possible ordinary hits}

All single-site trials in this subsection start at the same state.
Use the superscript \(z\) on the quantities in the preceding subsection
for the trial installing \(S_z\) after the single temporary hit at
\(z\). Thus \(W^z\) is the temporary matrix and \(W\) without a
superscript is again the common old one. Put \(\mathsf D_z=\ind_{J\setminus S_z}\).
Let \(Z^z\) be the real symmetric change of \(P\) on the retained
pairs, or the real symmetric change of \(\Re\mathcal P\) there,
extended by zero elsewhere. In the complex case the same bounds
below for signed sums and Euclidean norms apply also before taking
real parts.

\begin{lemma}[Uniform sums for the additional change]\label{ordinary:sums}
For all \(|b_z|\le1\), every vector \(f\), and either choice of
kernel,
\begin{align}
 \sup_i\Sigma_T |\zeta_i^z|&\le \ct H_*,
                         \label{ordinary:sumq}\\
 \sup_{i,j}\Sigma_T |Y^z_{ij}|
   +\sup_i\sqrt T\left\|\Sigma_T b_z Y^z_{i,:}\right\|_2
     &\le \ct H_*,
 \qquad \sup_i\Sigma_T T\|Y^z_{i,:}\|_2^2\le \ct\rho H_*,
                         \label{ordinary:sumY}\\
 \sup_z\|Z^z\|\le \ct\rho,\quad
 \left\|\Sigma_T b_z Z^z\right\|&\le \ct H_*,
 \qquad\Sigma_T\|Z^z f\|^2\le \ct\rho H_*\|f\|^2 .
                         \label{ordinary:sumZ}
\end{align}
The estimates in \eqref{ordinary:sumY} hold for
\(\widetilde Y^z\) as well. For \(Y_*^z=Y^z\) or \(\widetilde Y^z\),
\begin{equation}\label{ordinary:sum4}
 \sup_i\Sigma_T T^{1/2}\sum_j
    \left|\,|W^z_{ij}+(Y_*^z)_{ij}|^4-|W^z_{ij}|^4\,\right|
                                         \le \ct T^{-1/2} H_*.
\end{equation}
In particular these are sums with the weight \(T\) per candidate,
without any factor for its selection probability.
\end{lemma}

\begin{proof}
The separate solutions have different domains and different
linearizations. Extend them by zero across the removed groups
and use the same inverse \((I-\Pi)^{-1}\) of the old state for
all of them. More precisely,
\[
 ((I-\Pi)\zeta^z)_i=
 \begin{cases}
  \mathfrak e_i^z+
  ((\widehat\Pi^z-\Pi)\zeta^z)_i+\mathcal E_i^z(\zeta^z),
      &i\notin S_z,\\
  -(\Pi\zeta^z)_i,&i\in S_z .
 \end{cases}
\]
Here \(\widehat\Pi^z\) is extended by zero, and the superscript
on \(\mathcal E^z\) refers to the temporary trial. Define
\[
 H_{\mathrm{sum}}=\sup_i\Sigma_T|\zeta_i^z|,\qquad
 N^z=\widehat W^z-\mathsf D_z W\mathsf D_z,\qquad
 b_i^z=T\|N^z_{i,:}\|_2^2 .
\]
Since \(N^z=\mathsf D_z(\delta_zW)\mathsf D_z-\off K_{S_z}\)
with zero extension, \eqref{ordinary:suminput} and
\eqref{ordinary:K} imply
\[
 b_i^z\le 2\delta_i^z+\ct\eta r_i^z,\qquad
 \sup_i\Sigma_T b_i^z\le\ct(1+\eta^2)\le\ct'.
\]
For \(i\notin S_z\) only the indices \(j\notin S_z\) contribute
to the difference applied to \(\zeta^z\), and their variances
have not changed. Hence
\[
 ((\widehat\Pi^z-\Pi)\zeta^z)_i
  =\sum_{j\notin S_z} t_j
     \big(2W_{ij}N^z_{ij}+(N^z_{ij})^2\big)\zeta_j^z.
\]
The contribution of these trials to the sum of the absolute
values in row \(i\) is at most
\begin{align*}
  \ct\Sigma_T\left[
    \sqrt{b_i^z}
      \left(\sum_j T|W_{ij}|^2|\zeta_j^z|^2\right)^{1/2}
      +\rho b_i^z\right]
          &\le \ct(\sqrt{\rho H_{\mathrm{sum}}}+\rho).
\end{align*}
Indeed \(|\zeta_j^z|^2\le \ct\rho |\zeta_j^z|\), so by Fubini for the
finite sums,
\[
 \Sigma_T\sum_j T|W_{ij}|^2 |\zeta_j^z|^2
       \le \ct\rho H_{\mathrm{sum}} T\sum_j|W_{ij}|^2\le\ct\rho H_{\mathrm{sum}} .
\]
Cauchy--Schwarz first in \(j\) and then in \(z\) proves the bound
for the mixed term.
By \eqref{ordinary:nonlinear} the nonlinear terms, extended
by zero, satisfy
\[
 \begin{aligned}
 \Sigma_T|\mathcal E_i^z(\zeta^z)|
 &\le\ct\sum_j T |W_{ij}|^2\Sigma_T|\zeta_j^z|^2
          +\ct\rho^2\Sigma_T b_i^z
 \le \ct'(\rho H_{\mathrm{sum}}+\rho^2).
 \end{aligned}
\]
For the remaining terms use \eqref{ordinary:K} and the incoming
multiplicity of \eqref{ordinary:group} to obtain
\[
 \begin{aligned}
 \Sigma_T|\mathfrak e_i^z|
   &\le\ct\Sigma_T r_i^z\le\ct'\eta,\\
 \Sigma_T\ind_{S_z}(i)|(\Pi\zeta^z)_i|
   &\le\ct\rho\,T\#\{z:i\in S_z\}\sum_j t_j|W_{ij}|^2
      \le\ct'\rho\eta.
 \end{aligned}
\]
Since the common inverse has absolute row sums at most \(L_g\),
we may take the sum of absolute values before applying its
entrywise modulus. This yields
\[
 H_{\mathrm{sum}}\le \ct L_g(\eta+\rho+\sqrt{\rho H_{\mathrm{sum}}}+\rho H_{\mathrm{sum}}).
\]
The last two terms can be estimated without changing the trial
weights. Indeed
\[
 \ct L_g\rho H_{\mathrm{sum}}\le\tfrac14 H_{\mathrm{sum}},
 \qquad
 \ct L_g\sqrt{\rho H_{\mathrm{sum}}}
 \le\tfrac14 H_{\mathrm{sum}}+\ct^2L_g^2\rho .
\]
The first inequality holds for large \(d\) by
\eqref{ordinary:budget}. Since \(L_g^2\rho=H_*\) and
\(\eta\le\rho\), moving the two quarter terms to the left gives
\eqref{ordinary:sumq}.

Use \(l^z,a_i^z\) from \eqref{ordinary:joint}--\eqref{ordinary:mass}.
The consequences required for the middle factor are
\begin{align}
 \sup_i\Sigma_T(l_i^z+a_i^z)&\le \ct H_*,
   &\Sigma_T\|T(l^z)^{1/2}W^z f\|^2&\le \ct H_* \|f\|^2 .
 \label{ordinary:cost}
\end{align}
To prove the first bound, split \(l^z\) into the indicator
and \(|x^z|\), and write \(W^z=W+\delta_z W\) in the latter
part. Equations \eqref{ordinary:sumq}, \eqref{ordinary:small}
and \eqref{ordinary:suminput} give
\[
 \begin{aligned}
 \Sigma_T l_i^z
 &\le Tm_1+\ct\Sigma_T|\zeta_i^z|\le\ct' H_*,\\
 \Sigma_T a_i^z
 &\le \Sigma_T r_i^z+2\sum_j T |W_{ij}|^2\Sigma_T|x_j^z|
                    +\ct\rho\Sigma_T\delta_i^z\\
 &\le \ct(\eta+H_*+\rho)\le\ct' H_* .
 \end{aligned}
\]
For the vector estimate the same splitting yields
\[
 \begin{aligned}
 \Sigma_T\|T(l^z)^{1/2}W^z f\|^2
 &\le \Sigma_T\|\ind_{S_z}TW^z f\|^2+
         2\sum_i |(TWf)_i|^2\Sigma_T|x_i^z|\\
 &\quad +\ct\rho\Sigma_T\|T(\delta_z W)f\|^2\\
 &\le\ct'(\eta+H_*+\rho)\|f\|^2 .
 \end{aligned}
\]
This proves \eqref{ordinary:cost}. The vector estimate also holds
with \(f\) on the left replaced by either \(\Upsilon^z f\) or
\(\mathsf D_z f\). Indeed
\begin{align*}
 \Sigma_T(\|(\Upsilon^z-I)f\|^2+\|(\mathsf D_z-I)f\|^2)
 &\le\ct\sum_i |f_i|^2
     \Sigma_T\big(\ind_{S_z}(i)+|x_i^z|^2\big)
 \le\ct(\eta+\rho H_*)\|f\|^2
\end{align*}
and \(\|T(l^z)^{1/2}W^z\|\le\ct\sqrt\rho\) by \eqref{ordinary:mass}.

Consider the middle term \(\Upsilon^z W^z\mathcal M^z W^z \Upsilon^z\)
in \eqref{ordinary:joint}. By \eqref{ordinary:middle} its entry
at \(i,j\) is bounded by \(\ct\sqrt{a_i^z a_j^z}\), and the
squared norm of row \(i\) multiplied by \(T\) is at most
\(\ct\rho a_i^z\). These bounds and \eqref{ordinary:cost} give the
entrywise sum and the sum of the row squares. For the signed sum
of the rows, take the scalar product against a fixed vector \(f\).
For \(M^z=\Upsilon^z W^z\mathcal M^z W^z\Upsilon^z\), the
factorization in \eqref{ordinary:mass} gives
\[
 \begin{aligned}
 \sqrt T\left|\Sigma_T b_z (M^z f)_i\right|
 &\le\ct\Sigma_T\sqrt{a_i^z}
         \,\|T(l^z)^{1/2}W^z\Upsilon^z f\|\\
 &\le\ct(\Sigma_T a_i^z)^{1/2}
       \big(\Sigma_T\|T(l^z)^{1/2}W^z\Upsilon^z f\|^2\big)^{1/2}
 \le\ct' H_*\|f\|.
 \end{aligned}
\]
Dropping the diagonal costs at most the already proved entrywise
bound. With \(\mathsf D_z\) on both sides the same argument gives all the
assertions about \(\widetilde Y^z\) in \eqref{ordinary:sumY}.

For the endpoint terms put \(B_z'=\Upsilon^z-\mathsf D_z\). The term
\(B_z' W^z \Upsilon^z\) has row norm after multiplication by \(\sqrt T\)
and maximum entry in row \(i\) both at most \(\ct|x_i^z|\).
For \(\mathsf D_z W^z B_z'\) the entrywise bound uses \(|x_j^z|\).
The squared row norm multiplied by \(T\) is at most
\(\ct\rho a_i^z\). For its signed row sum, the common \(W\) part
tested against a unit \(f\) costs at most
\[
 \ct\sqrt T\sum_j |W_{ij}|\,|f_j|\Sigma_T|x_j^z|
                       \le \ct H_* .
\]
For the part with \(\delta_z W\), use \(\|f\|=1\) and
\eqref{ordinary:suminput} to obtain
\[
 \Sigma_T\sqrt{\delta_i^z}\|B_z'f\|
 \le\ct\Big(\sum_j |f_j|^2\Sigma_T |x_j^z|^2\Big)^{1/2}
 \le\ct'\sqrt{\rho H_*}\le\ct' H_* .
\]
The last two inequalities use \eqref{ordinary:sumq} and
\(\rho\le H_*\). This proves \eqref{ordinary:sumY}.

For \(Z^z\) the weights \(\sqrt{t_i t_j}\) on retained pairs
are the old ones, since \(z\in S_z\). Thus, using the zero
extension of \(Y^z\), the changes before taking real parts are
\[
 \sqrt{t_i t_j}
 \begin{cases}
  2\Re(\overline{W^z_{ij}}Y^z_{ij})+|Y^z_{ij}|^2 &\text{for }P,\\
  2W^z_{ij}Y^z_{ij}+(Y^z_{ij})^2 &\text{for }\mathcal P .
 \end{cases}
\]
Expand \(W^z=W+(\delta_z W)\). The terms linear in \(Y^z\) with common coefficient
\(W\) give an absolute row sum for the signed total bounded by
\(\ct\sqrt T\|W_{i,:}\|_2\sqrt T\|\Sigma_T b_z Y^z_{i,:}\|_2\).
For complex conjugates one can conjugate the coefficients
\(b_z\) as well. The mixed terms with \((\delta_z W)\) cost
\[
 \ct\Sigma_T\sqrt{\delta_i^z}\sqrt T\|Y^z_{i,:}\|_2
     \le\ct'\sqrt{\rho H_*}
\]
by \eqref{ordinary:suminput} and \eqref{ordinary:sumY}. The terms
quadratic in \(Y^z\) cost at most \(\ct\rho H_*\).
Symmetry gives the same column bound. For a single trial let
\(D^z_{ij}=2|W^z_{ij}|+|Y^z_{ij}|\). Both kernels satisfy
\(|Z^z_{ij}|\le T D^z_{ij}|Y^z_{ij}|\), so
\[
 \begin{aligned}
 \sum_j |Z^z_{ij}|
   &\le\Big(\sum_j T(D^z_{ij})^2\Big)^{1/2}
           \Big(\sum_j T|Y^z_{ij}|^2\Big)^{1/2}\le\ct\rho,\\
 |(Z^z f)_i|^2
   &\le\Big(\sum_j T(D^z_{ij})^2\Big)
            \sum_j T|Y^z_{ij}|^2|f_j|^2
     \le\ct\sum_j T|Y^z_{ij}|^2|f_j|^2 .
 \end{aligned}
\]
In the first line use \eqref{ordinary:weightedY} and
\eqref{ordinary:basic}. In the second sum over \(i,z\) and
use symmetry of \(Y^z\) to obtain
\[
 \Sigma_T\|Z^z f\|^2
 \le \ct\sum_j |f_j|^2\Sigma_T T\|Y^z_{j,:}\|_2^2
 \le\ct'\rho H_*\|f\|^2 .
\]
This proves \eqref{ordinary:sumZ}.

For the fourth powers, write \(u=(Y_*^z)_{ij}\). The entries
of \(W,W^z\) and \(Y_*^z\) are bounded, so the mean value
inequality, first for the fourth power and then for the cube, gives
\begin{align*}
 \big|\,|W^z_{ij}+u|^4-|W^z_{ij}|^4\,\big|
 &\le \ct\big(|W^z_{ij}|^3|u|+|u|^2\big)\\
 &\le \ct'\big(|W_{ij}|^3|u|+|(\delta_z W)_{ij}u|+|u|^2\big).
\end{align*}
Summing the first term by \eqref{ordinary:sumY} costs at most
\(\ct H_*\sqrt T\sum_j |W_{ij}|^3\le\ct T^{-1/2}H_*\).
By \eqref{ordinary:suminput}, \eqref{ordinary:sumY} and
Cauchy--Schwarz, the last two terms cost at most
\[
  \ct T^{-1/2}\left\{\Sigma_T\sqrt{\delta_i^z}
        \sqrt T\|(Y_*^z)_{i,:}\|_2 +\Sigma_T T\|(Y_*^z)_{i,:}\|_2^2\right\}
 \le\ct' T^{-1/2}(\sqrt{\rho H_*}+\rho H_*)\le\ct'' T^{-1/2}H_* .
\]
This proves \eqref{ordinary:sum4}.
\end{proof}

\subsection{Locality of the second correction}

In the notation of Section~\ref{update:state}, let
\(\mathcal A_v(M')=|M'|_v\) denote the weighted absolute row
and column norm. The cutoff \(D_T\) will suffice even for trials
without an admission certificate.

\begin{lemma}[Separation of decisions]\label{ordinary:patch}
Let \(Z\) be the correction to the temporary kernel in a whole
batch, using the extension on \(J\) described above. This may be
the correction to \(P\), to \(\mathcal P\), or to \(\Re\mathcal P\).
Write \(H_z^+\) for the indicator of selection as an ordinary site
and of a hit there, and \(\chi_z\) for the indicator of its approval.
Let \(P_z^D\) be the coordinate projection onto \(Q_{D_T}(z)\).
Uniformly in the choices,
\begin{align}
 \mathcal A_{\gamma}(Z)&\le \ct\rho, \label{ordinary:zweight}\\
 \mathcal A_{\gamma}\left(
    Z-\sum_z H_z^+\chi_z P_z^D Z^z P_z^D\right)
       &\le \epsilon_T,\qquad \epsilon_T=e^{-c/\sqrt T},
                                               \label{ordinary:zpatch}\\
 \mathcal A_{\gamma}\left(
       \sum_z |Z^z-P_z^D Z^z P_z^D|\right)&\le\epsilon_T.
                                               \label{ordinary:ztail}
\end{align}
The last sum ranges over all potential ordinary sites. Moduli in it
are entrywise. The matching statements
\eqref{ordinary:zpatch}--\eqref{ordinary:ztail} hold also for \(Y\)
and \(\widetilde Y\), and for the diagonal changes of cavity and
the logarithms of the new endpoint factors on surviving sites,
extended by zero. For each of these quantities \(Z^z\) is then
replaced by its corresponding single-hit value. If the temporary
matching errors are at most \(e^{-cT^{-2}}\), the conclusion holds
with \(\epsilon_T=e^{-T^{-3/2}}\).
\end{lemma}

\begin{proof}
Let \(W\) denote the joint temporary matrix. Since \(Y\)
vanishes on every omitted pair and the surviving variances are
unchanged,
\[
 \begin{aligned}
 \sum_j e^{8\gamma\dist(i,j)}|Z_{ij}|
 &\le T\sum_j e^{8\gamma\dist(i,j)}
          (2|W_{ij}|+|Y_{ij}|)|Y_{ij}|\\
 &\le \sqrt T\,(2\|W_{i,:}\|_2+\|Y_{i,:}\|_2)
       \left(T\sum_j e^{16\gamma\dist(i,j)}|Y_{ij}|^2\right)^{1/2}
 \le\ct\rho .
 \end{aligned}
\]
The last inequality uses \eqref{ordinary:weightedY} and
\eqref{ordinary:basic}. Symmetry yields \eqref{ordinary:zweight}
even at weight \(8\gamma\).

To estimate the effect of distant changes we allow a factor
\(T^{-\ct d^3}\), uniformly in the number of observations.
Since \(\dist\ge\dist_1/d\), a product of geometric series gives
\begin{equation}\label{ordinary:volume}
 \sup_i\sum_j e^{-\gamma\dist(i,j)}
 \le\left(1+2\sum_{k\ge1}e^{-\gamma k/d}\right)^d
 \le (\ct d/\gamma)^d\le T^{-\ct d^3}.
\end{equation}
If \(M'\) has operator norm at most \(\ct/T\) under the
conjugations \(e^{v\phi}\), \(|v|\le16\gamma\), then
\[
 \sum_j e^{8\gamma\dist(i,j)}|M'_{ij}|
 \le\Big(\sum_j e^{-16\gamma\dist(i,j)}\Big)^{1/2}
   \Big(\sum_j e^{32\gamma\dist(i,j)}|M'_{ij}|^2\Big)^{1/2}
 \le T^{-\ct' d^3}.
\]
Here the last factor uses \(\phi(j)=-\dist(i,j)\), \(v=16\gamma\).
Transposition gives the column bound, so
\(\mathcal A_{8\gamma}(M')\le T^{-\ct' d^3}\).

This applies to \(W,\widehat B\), the reduced inverse
\((I+d_S W_{SS})^{-1}\) in \eqref{ordinary:woodbury} and the
inverses in \eqref{ordinary:fixed} and \eqref{ordinary:joint}
on \(\|\zeta\|_\infty\le\ct_0\rho\). In fact the conjugated product
subtracted from the identity in \eqref{ordinary:fixed} has norm
\(O(\rho)\). In \eqref{ordinary:joint} the perturbation of the
identity has norm \(O(\sqrt\rho)\) by \eqref{ordinary:mass}
and \(|d_i|\le\ct T l_i\). We insert coordinate projections and use
the identity outside each restricted block. This gives estimates
on a common space, uniform in particular in the omitted coordinate
\(i\) of \eqref{ordinary:fixed}.

We first localize the additional correction near \(S\). Each
product in the expansion of \(Y\) contains a diagonal factor \(D\)
equal to \(\diag(d_i)\) or \(\Upsilon-\mathsf D_0\). For
\(S\ne\varnothing\), \eqref{ordinary:qdecay} gives
\(|D_{kk}|\le\ct e^{-16\gamma\dist(k,S)}\).
For a term \(U D V\), use
\(\dist(i,S)\le\dist(i,k)+\dist(k,S)\) and
\(\dist(i,j)\le\dist(i,k)+\dist(k,j)\). Consequently
\[
 \begin{aligned}
 &e^{4\gamma\dist(i,S)}
      \sum_j e^{4\gamma\dist(i,j)}|(U D V)_{ij}|\\
 &\quad\le\sum_k e^{8\gamma\dist(i,k)}|U_{ik}|\,
       e^{4\gamma\dist(k,S)}|D_{kk}|
       \sum_j e^{4\gamma\dist(k,j)}|V_{kj}|\\
 &\quad\le\ct\mathcal A_{8\gamma}(U)\mathcal A_{4\gamma}(V).
 \end{aligned}
\]
The preceding absolute norm estimates therefore yield
\begin{equation}\label{ordinary:anchor}
 \sum_j e^{4\gamma\dist(i,j)}|Y_{ij}|
   \le T^{-\ct d^3}e^{-4\gamma\dist(i,S)} .
\end{equation}
The same is true for columns, for \(\widetilde Y,Z\), and for the
diagonal changes in the statement. These changes are identically
zero when \(S\) is empty. Entries that leave the retained block
are zero in all these differences. For the kernel bounds one uses
the uniform entry bounds on both old and new \(W\).
For a single trial we may replace \(\dist(i,S)\) by \(\dist(i,z)\)
at cost \(e^{4\gamma R_T}\le2\). Whenever \(i\) or \(j\) lies
outside \(Q_{D_T}(z)\), \(\dist(i,z)+\dist(i,j)>D_T\).
Thus, for example,
\[
 \sup_i\sum_{z,j}e^{\gamma\dist(i,j)}
       |(Z^z-P_z^D Z^z P_z^D)_{ij}|
 \le T^{-\ct d^3}e^{-2\gamma D_T}
       \sup_i\sum_z e^{-\gamma\dist(i,z)} .
\]
The right side is at most
\[
 \exp\{\ct' d^3\log(1/T)-2T^{-d^2}\}\le e^{-2T^{-2}},
\]
by \eqref{ordinary:volume} and \(\gamma D_T\ge T^{-d^2}\).
The transposed estimate proves \eqref{ordinary:ztail} before
any selection is made. In particular, no factor involving the
number of sites in the torus enters the truncation error.

We next compare the actual solution of \eqref{ordinary:fixed} to
the function \(\zeta^\flat\) which equals \(\zeta^z\) in
\(Q_{D_T/4}(z)\) for every approved hit and is zero elsewhere.
Round noninteger ball radii down. These balls are disjoint and
\(\|\zeta^\flat\|_\infty\le \ct_0\rho\).
We give the local comparison used for the residual. For two
products of the same fixed length \(k\), suppose that all their
factors have \(\mathcal A_{8\gamma}\) at most
\(M_0=T^{-\ct d^3}\ge1\). Assume also that on a region \(B\)
the absolute row sums of each corresponding difference are at
most \(\delta\). For the term \(U(A_j-B_j)V\) in
\[
 \prod_{j=1}^k A_j-\prod_{j=1}^k B_j
 =\sum_{j=1}^k (A_1\cdots A_{j-1})(A_j-B_j)
                  (B_{j+1}\cdots B_k)
\]
and a row with \(\dist(i,B^c)\ge h\), we have
\[
 \begin{aligned}
 \sum_l |(U(A_j-B_j)V)_{il}|
 &\le M_0^{k-j}
  \left(\delta\sum_{a\in B}|U_{ia}|+
             2M_0\sum_{a\notin B}|U_{ia}|\right)\\
 &\le M_0^{k-1}(\delta+2M_0 e^{-8\gamma h}).
 \end{aligned}
\]
Here the exponential pays for the entire path to the first
changed row outside \(B\). The total cost is bounded by
\(T^{-\ct' d^3}(\delta+e^{-8\gamma h})\). The identity
\(A^{-1}-B^{-1}=A^{-1}(B-A)B^{-1}\) gives the same estimate for
an inverse when its two inverse factors satisfy the absolute
norm bound. Diagonal projections and restrictions are included
as factors. The local scalar operations in
\eqref{ordinary:fixed} and \eqref{ordinary:joint} are Lipschitz
with cost at most \(\ct T^{-\ct}\) in the indicated inputs. In
fact \(t_i\ge qT\) at the temporary state, so
\[
 |p_i|+|A_i|\le\ct/T,\quad
 |\partial_{\kappa_i}p_i|=|bA_i/R_i|\le\ct/T,\quad
 |\partial_{\kappa_i}A_i|
  =|2\mu_i-2t_i p_i|\,|\partial_{\kappa_i}p_i|\le\ct/T .
\]
In \eqref{ordinary:joint} only \(d_i\), independent of the
cavity on \(S\), enters the middle factor. In particular no
comparison divides by \(1-p_i d_i\) on the installed set.

Fix an approved hit \(z\). In \(Q_{D_T}(z)\) the local groups
and the retained projection agree with the single-hit calculation,
since all other selected sites have distance at least \(96L_T\)
from \(z\).
The temporary inputs agree there up to the errors in
Lemma~\ref{ordinary:input}. Moreover \(\zeta^\flat\) and \(\zeta^z\)
agree there up to \(\ct e^{-c\gamma D_T}\) by
\eqref{ordinary:qdecay}. Applying the local comparison
first to the reduced expression for \(K_S\) in
\eqref{ordinary:woodbury} and then to \eqref{ordinary:fixed}
bounds the residual of \(\zeta^\flat\) in the latter equation
on \(Q_{D_T/2}(z)\) by
\[
       T^{-\ct d^3}(\epsilon_{\mathrm{tmp}}+e^{-c'\gamma D_T}),
\]
where \(\epsilon_{\mathrm{tmp}}\) is the temporary matching error.
Only a fixed number of product and inverse comparisons is needed,
so the available distance \(D_T/2\) can be divided equally among
them. On rows outside all these half-radius balls the source
\(\mathfrak e_i\) is exponentially small by \eqref{ordinary:K}.
The product in \eqref{ordinary:fixed} first visits
\(\supp \zeta^\flat\) at distance at least \(D_T/4\), because the
first \(F_x\) vanishes away from that support. The same residual
bound follows. On omitted rows both sides are extended by zero.

If \(\mathcal R^\flat\) is the preceding residual, then
\(\zeta^\flat-\mathcal T(\zeta^\flat)
=(I-\widehat\Pi)^{-1}\mathcal R^\flat\).
The Lipschitz constant of \(\mathcal T\) is at most \(1/2\),
and hence
\[
 \begin{aligned}
 \|\zeta-\zeta^\flat\|_\infty
 &\le\tfrac12\|\zeta-\zeta^\flat\|_\infty
                   +2L_g\|\mathcal R^\flat\|_\infty,\\
 \|\zeta-\zeta^\flat\|_\infty
 &\le 4 L_g T^{-\ct d^3}
          (\epsilon_{\mathrm{tmp}}+e^{-c'\gamma D_T}).
 \end{aligned}
\]
Applying the local comparison once more in \eqref{ordinary:joint}
on \(Q_{D_T/4}(z)\) bounds the absolute row sums of the output
differences there. Truncating the trial at \(D_T\) costs at most
the tail in \eqref{ordinary:ztail}. Outside the smaller cubes
use \eqref{ordinary:anchor} and sum the single-trial tails by
\eqref{ordinary:volume}. Symmetry gives the column bounds.
Moreover the \(4\gamma\) norm of the sum of the truncated trials
is at most the largest individual \(4\gamma\) norm by disjointness.
Hence for any of the resulting errors \(E'\), H\"older's inequality
and \eqref{ordinary:anchor} give
\[
  \mathcal A_\gamma(E')\le
  \mathcal A_0(E')^{3/4}\mathcal A_{4\gamma}(E')^{1/4}
   \le T^{-\ct' d^3}
       (\epsilon_{\mathrm{tmp}}+e^{-c'\gamma D_T})^{3/4}.
\]
For \(T\le d^{-A}\) the function \(\sqrt T\log(1/T)\)
is increasing, so
\[
 d^3\sqrt T\log(1/T)
  \le A d^{3-A/2}\log d=o_d(1).
\]
This absorbs the prefactor in \eqref{ordinary:zpatch} after
decreasing \(c\). If \(\epsilon_{\mathrm{tmp}}\le e^{-cT^{-2}}\),
the logarithm of the final bound is at most
\(\ct d^3\log(1/T)-c' T^{-2}\le-T^{-3/2}\), proving the stronger
assertion.
\end{proof}

\subsection{Signed matrix estimates with decisions after observation}

For either \(\mathsf H=P\) or \(\mathsf H=\mathcal P\)
write \(\mathsf H_{\mathrm{tmp}}\) for the temporary kernel and
\(\widetilde{\mathsf H}\) for the kernel after the second
correction, extended by the temporary entries on all omitted pairs.
Use \(\Gamma_Q\) of \eqref{algebra:gamma}, with its full diagonal,
where
\[
 Q_{ii}=
 \begin{cases}q& i\text{ selected for an ordinary query},\\
               1&\text{otherwise}.\end{cases}
\]
Information queries leave \(Q\) unchanged. Let \(\mathfrak r\)
denote the identity on the real kernel and the Hermitian real part
on the complex kernel. The two errors are
\begin{equation}\label{ordinary:X}
\begin{aligned}
 \mathcal X_0&=\mathfrak r\{\mathsf H_{\mathrm{tmp}}-\Gamma_Q(\mathsf H)\},\\
 \mathcal X&=\mathfrak r\{\widetilde{\mathsf H}-\Gamma_Q(\mathsf H)\}
        =\mathcal X_0+Z .
\end{aligned}
\end{equation}
Thus the deterministic change
\(\mathfrak r\{\Gamma_Q(\mathsf H)-\mathsf H\}\) is exactly the
one used by the temporary update.

\begin{proposition}\label{ordinary:matrix}
Under the hypotheses of Lemma~\ref{ordinary:input}, for every
ordinary candidate \(z\) there is a real symmetric temporary error
\(\mathcal X_{0,z}(I_z)\) supported on \(Q_{D_T}(z)\times Q_{D_T}(z)\)
such that
\begin{equation}\label{ordinary:temporaryX}
\begin{aligned}
 \sup_{z,I_z}\|\mathcal X_{0,z}\|&\le \ct T^{1/4}L_g,\\
 \left\|\sum_z b_z\E_z \mathcal X_{0,z}\right\|&\le \ct T^{1/4}L_g^2+\epsilon_T,\\
 \sum_z\E_z\|\mathcal X_{0,z} f\|^2&\le(\ct T^{1/4}+\epsilon_T)\|f\|^2 .
\end{aligned}
\end{equation}
Here the coefficients \(|b_z|\le1\) are fixed before the
answers and each \(\E_z\) uses any allowed law of the current
label conditional on selection, as in \eqref{local:raw-law}.
For a separated batch, let \(\mathcal A\) be its set of
selected ordinary centers. Then
\[
 \left\|\mathcal X_0-\sum_{z\in\mathcal A}
              \mathcal X_{0,z}(I_z)\right\|\le\epsilon_T .
\]
Both assertions hold for \(\mathcal X\) with trial matrices
\begin{equation}\label{ordinary:trialX}
         \mathcal X_z(I_z,\chi_z)
         =\mathcal X_{0,z}(I_z)+I_z\chi_z P_z^D Z^z P_z^D
\end{equation}
for every assignment of approval decisions to the individual
answers. These conclusions also apply to any subset of candidates.

Moreover, for the entire batch or any list of local query cells,
even for arbitrary measurable and simultaneous decisions after
seeing the answers of the list, the error satisfies
\begin{equation}\label{ordinary:batch}
 \begin{aligned}
  \|\mathcal X\|&\le \ct T^{1/4}L_g,\\
  \|\E'\mathcal X\|&\le \ct p_{\circ}T^{1/4}L_g^2+\epsilon_T,\qquad
  \|\E'\mathcal X^2\|\le \ct p_{\circ}T^{1/4}+\epsilon_T .
 \end{aligned}
\end{equation}
Both mean bounds in particular hold with \(T^{1/8}\) in place of
\(T^{1/4}L_g^2\), since \(L_g\le T^{-1/64}\). For a list
one can take \(\mathcal X\) to be the sum of its selected
\eqref{ordinary:trialX}, or the exact trial on that list. The mean
bound controls either sign. For a list we condition on the past and possibly on earlier
separated lists, as in Section~\ref{sec:update}, and estimate only
the contribution from the current list. For the whole batch
we condition on the past alone and the decisions can use every
current answer.
\end{proposition}

\begin{proof}
For \(Q_z=I-(1-q)e_z e_z^{\trp}\), use
\[
 \mathcal X_{0,z}(I_z)=P_z^D\,\mathfrak r
        \big(\mathsf H^z(I_z)-\Gamma_{Q_z}(\mathsf H)\big) P_z^D,
\]
where \(\mathsf H^z(I_z)\) is the coherent single-site
temporary kernel for the indicated answer. The clock condition
\eqref{update:clock} follows from
\eqref{local:raw-law} with error \(O(T^{15/8})\).
Theorem~\ref{update:batch} gives \eqref{ordinary:temporaryX}
and \eqref{update:fit} gives the approximation on \(\mathcal A\).
Since \(H_z^+=\ind_{\mathsf A_z} I_z\) for ordinary centers,
\eqref{ordinary:zpatch} gives the additional error on replacing
the temporary trials by \eqref{ordinary:trialX}. An information
hit contributes no separate summand, even though its group is
absent from the second coherence equations.

First assign an individual decision to each answer. A single
installation costs at most \(\ct\rho\) in norm by
\eqref{ordinary:sumZ}. Before truncation the contribution to the
signed mean is
\[
        \ct\Sigma_T b'_z Z^z,\qquad
        b'_z=b_z\PP_z(I_z=1)\chi_z(1)/(\ct T),\qquad |b'_z|\le1 .
\]
This costs \(\ct H_*\), at most \(\ct T^{1/4}L_g^2\) since
\(H_*/L_g^2=\rho\le T^{.98}\). For the second moment we have
\[
 \sum_z \E_z\|I_z\chi_z Z^z f\|^2
 \le\ct\Sigma_T\|Z^z f\|^2
 \le\ct'\rho H_*\|f\|^2 .
\]
For \(Z_z^D=P_z^D Z^z P_z^D\), let \(R_z=Z^z-Z_z^D\) and
\(R_*=\sum_z |R_z|\), with entrywise moduli. Equation
\eqref{ordinary:ztail} gives \(\|R_*\|\le\epsilon_T\) by the
absolute row and column test. In particular for any
\(|c_z|\le1\),
\[
 \begin{aligned}
 \left|\sum_z c_z(R_zf)_i\right|
   &\le (R_*|f|)_i,\\
 \sum_z\|R_z f\|^2
   &\le \sum_i\bigg(\sum_z|(R_z f)_i|\bigg)^2
     \le\|R_*|f|\|^2\le\epsilon_T^2\|f\|^2 .
 \end{aligned}
\]
These estimates apply to all candidates, without any spacing
condition on the potential centers. The inequality
\(\|(A+B)f\|^2\le2\|Af\|^2+2\|Bf\|^2\) and
\(\rho H_*\le T^{1.93}\) now give \eqref{ordinary:temporaryX}
for the new trials.

For a decision depending on the full answers, \(Z^z\) is still
fixed by the past. Indeed the hit branch determines all signs
on \(S_z\) before the decision is considered. Let
\(Z_{\rm loc}=\sum_z H_z^+\chi_z Z_z^D\).
On every realization the nonzero summands are supported on
disjoint coordinate sets. Thus
\[
 \|Z_{\rm loc}\|\le\max_z\|Z_z^D\|\le\ct\rho,\qquad
 \|Z_{\rm loc} f\|^2=\sum_z H_z^+\chi_z\|Z_z^D f\|^2 .
\]
We claim that the installation term satisfies
\begin{equation}\label{ordinary:batchZ}
 \|Z\|\le \ct\rho,\qquad
 \|\E' Z\|\le \ct p_{\circ} H_*+\epsilon_T,\qquad
 \|\E' Z^2\|\le \ct p_{\circ}\rho H_*+\epsilon_T .
\end{equation}
We verify the two conditional estimates. Given \(\mathscr F\),
let \(\pi_z=\PP'(\mathsf A_z)\) and write
\(\nu_z=\PP'(I_z=1\mid\mathsf A_z)\) when \(\pi_z>0\).
When \(\pi_z\nu_z>0\) define
\(\alpha_z=\E'[H_z^+\chi_z]/(\pi_z\nu_z)\).
Set undefined weights to zero. Then
\[
 0\le\alpha_z\le1,\qquad
 \E'[H_z^+\chi_z]=\pi_z\nu_z\alpha_z
 \le\pi_z\nu_z\le\ct p_{\circ}T .
\]
Here \(\alpha_z\) integrates over all other answers given selection
and a hit. We never condition the law of the hit on the decision.
For \(p_{\circ}>0\) the coefficients
\(b_z=\pi_z\nu_z\alpha_z/(\ct p_{\circ}T)\) are
\(\mathscr F\)-measurable, so \eqref{ordinary:sumZ} yields
\[
 \begin{aligned}
 \|\E' Z_{\rm loc}\|
 &\le \ct p_{\circ}\|\Sigma_T b_z Z^z\|
        +\left\|\sum_z \pi_z\nu_z\alpha_z R_z\right\|
 \le\ct' p_{\circ} H_*+\epsilon_T,\\
 \E'\|Z_{\rm loc} f\|^2
 &=\sum_z \pi_z\nu_z\alpha_z\|Z_z^D f\|^2\\
 &\le2\ct p_{\circ}\Sigma_T\|Z^z f\|^2+2\sum_z\|R_z f\|^2\\
 &\le(\ct' p_{\circ}\rho H_*+2\epsilon_T^2)\|f\|^2 .
 \end{aligned}
\]
For \(p_{\circ}=0\) the list has no selected centers.
The replacement of \(Z_{\rm loc}\) by \(Z\) costs at most
\(\epsilon_T\) for the norm and the mean by
\eqref{ordinary:zpatch}. For the second moment use
\[
 \|Z^2-Z_{\rm loc}^2\|
 \le(\|Z\|+\|Z_{\rm loc}\|)\|Z-Z_{\rm loc}\|
 \le(2\ct\rho+\epsilon_T)\epsilon_T .
\]
This proves \eqref{ordinary:batchZ}.

For the temporary sum \(X_{\rm loc}=\sum_{z\in\mathcal A}
\mathcal X_{0,z}(I_z)\), disjointness and conditional expectation
give, when \(p_{\circ}>0\),
\[
 \begin{aligned}
 \|\E' X_{\rm loc}\|
 &=p_{\circ}\left\|\sum_z\frac{\pi_z}{p_{\circ}}
                     \E'_z\mathcal X_{0,z}\right\|
 \le\ct p_{\circ}T^{1/4}L_g^2+\epsilon_T,\\
 \E'\|X_{\rm loc}f\|^2
 &=\sum_z\pi_z\E'_z\|\mathcal X_{0,z} f\|^2
 \le(\ct p_{\circ}T^{1/4}+\epsilon_T)\|f\|^2 .
 \end{aligned}
\]
As before, replacing this sum by the exact \(\mathcal X_0\)
uses only the uniform approximation bound. Since
\(2\mathcal X_0^2+2Z^2-\mathcal X^2=(\mathcal X_0-Z)^2\succeq0\),
the estimates combine to give \eqref{ordinary:batch}, with
\(c\) decreased in \(\epsilon_T\) to include the matching
errors.
\end{proof}

\subsection{Compression and local choices}

In the real case \(\widetilde P\) is symmetric and entrywise
nonnegative by its definition on retained and omitted pairs.
By \eqref{ordinary:zweight} its operator norm is at most
\(1+\ct\rho\). Write \(J'\subseteq J_0\) for the set remaining
after any further pure compressions. For \(rI\le w'\le I\)
with \(r\ge c T^{2/31}\), one has
\begin{equation}\label{ordinary:window}
 I-\sqrt{I-w'}\,\widetilde P\sqrt{I-w'}\succeq(r/2)I .
\end{equation}
Indeed with \(D=I-w'\) the absolute value of the quadratic
form of \(\sqrt D\,\widetilde P\sqrt D\) on a unit vector is
at most \((1-r)(1+\ct\rho)\). This gives
\[
 1-(1-r)(1+\ct\rho)\ge r-\ct T^{.98}\ge r/2,\qquad
 \rho/r\le c^{-1}T^{.98-2/31}=o_d(1).
\]
On compression to \(J'\), the transform of the restricted matrix
is bounded above by the restriction of the transform, both
entrywise and in quadratic form. The entrywise relation follows
by restricting the intermediate indices in the convergent
nonnegative series for \(\Gamma_{w'}\). The quadratic form
relation follows from \eqref{windows:compress} independently
of entrywise positivity.
The signed record \eqref{ordinary:X} stays on the old set \(J\).

For a longer time interval, fix the old diagonal \(w\) before
selection so that \(rI\le w\le Q\) for the allowed choices,
and let \(w'=wQ^{-1}\). Thus
\(rI\le w\le w'\le I\). Fix a region \(C\) and include the cells
meeting its \(10L_T\) enlargement, or any larger enlargement.
Use their slot choices and raw answers, setting \(Q_{ii}=1\)
outside the list. Consider all binary choices on
the ordinary hits of this list, without imposing a geometric test on
the trials. One choice matches the actual decisions on those hits.
For that choice the exact trial and actual extended kernel agree in
absolute row sums on \(C^{+4L_T}\) to error \(\epsilon_T\).
Indeed the temporary states have that agreement by
Lemma~\ref{ordinary:input} and their bounded entries, and the
corrections agree there by \eqref{ordinary:zpatch}. The weights
\(w'\) agree exactly there.

By \eqref{algebra:masses}, with the temporary coordinates
\(v_i=\sqrt{t_i}\varrho_i/\sqrt T\asymp1\) we have
\(P_{\mathrm{tmp}}v\le v\). Splitting at \(R_T\) and using
\eqref{ordinary:physical} gives
\[
 \frac1{v_i}\sum_j e^{\gamma\dist(i,j)}
      (P_{\mathrm{tmp}})_{ij}v_j
 \le e^{\gamma R_T}+\ct e^{-T^{-2}}
 \le 1+\ct' T^{d^2}.
\]
For \(\widetilde P\) the bound increases by at most \(\ct\rho\)
by \eqref{ordinary:zweight}, including in an exact trial. In
either order of multiplication by \(I-w'\) we obtain a relative
row bound of at most
\[
 (1-r)(1+\ct T^{d^2}+\ct\rho)\le1-r/2 .
\]
For \(K=(I-w')\widetilde P\) or \(\widetilde P(I-w')\)
the relative row estimate iterates by the triangle inequality,
\[
 \sum_j e^{\gamma\dist(i,j)} (K^k)_{ij}v_j
 \le (1-r/2)^k v_i,\qquad
 \sup_i\sum_j e^{\gamma\dist(i,j)}[(I-K)^{-1}]_{ij}
 \le\ct\sum_{k\ge0}(1-r/2)^k=\frac{2\ct}r .
\]
Transposition interchanges the two orders. Consequently
\[
 \mathcal A_\gamma\big((I-(I-w')\widetilde P)^{-1}\big)
 +\mathcal A_\gamma\big((I-\widetilde P(I-w'))^{-1}\big)
 \le\ct/r .
\]
The two calculations may use different vectors \(v\) since
both are comparable to one. In the actual and local products
for \(\Gamma_{w'}\) both the diagonal weights and the kernels
may differ outside \(C^{+4L_T}\). Expand the inverse difference
with \(K_1,K_2\) the respective factors,
\[
 (I-K_1)^{-1}-(I-K_2)^{-1}
   =(I-K_1)^{-1}(K_1-K_2)(I-K_2)^{-1}.
\]
On \(C^{+3L_T}\) the absolute row sums of \(K_1-K_2\) are
\(O(\epsilon_T+e^{-\gamma L_T})\) by agreement on
\(C^{+4L_T}\), since all paths to a changed weight have length
at least \(L_T\). Applying the product comparison in
Lemma~\ref{ordinary:patch} with weight \(\gamma\) shows
that the two values of \(\Gamma_{w'}(\widetilde P)\) on \(C\times C\)
agree in norm to error at most
\[
             \ct r^{-\ct}(\epsilon_T+e^{-\gamma L_T}) .
\]
For a fixed \(w'\), the exact identity for two inputs \(A,B\) is
\[
 \Gamma_{w'}(B)-\Gamma_{w'}(A)
 =\sqrt{w'}(I-B(I-w'))^{-1}(B-A)
         (I-(I-w')A)^{-1}\sqrt{w'} .
\]
Taking \(A\) to be the trial \(\widetilde P\) and replacing its
error by the sum of the truncated terms in \eqref{ordinary:trialX}
gives \(\|B-A\|\le\epsilon_T\). Since
\((1-r)\|B\|\le1-r/2+\epsilon_T\le1-r/3\), the change in the
transform costs at most \(6r^{-2}\epsilon_T\).
For the simple transform \(\Gamma_Q\) on the old kernels one
uses \(Q\ge qI\) and \(|\mathcal P|=P\), with the same proof.
All these errors have the form \(\epsilon_T\) after adjusting
constants. For example, the two conditions
\(T\le \ct\tau^{31/32}\) and \(r\ge c\tau^{1/16}\)
imply \(r\ge c'T^{2/31}\).

Let \(H\) be the actual Hermitian block on \(C\)
of the transform difference
\(\Gamma_{w'}(\widetilde P)-\Gamma_w(P)\), or of
\(\Re\widetilde{\mathcal P}\). Use the old set \(J\) for both.
Denote the local trials of this block by \(H^\chi\).
The possible vectors \(\chi\) are obtained by choosing approval
or refusal on each local ordinary hit. All signs needed for either
choice are determined by the local raw answers and the old state.
All these trials use the same temporary reports. A refusal and an
information hit still remove their groups in the equation for
the surviving cavities. The actual decisions on the list provide
one vector \(\chi_*\) for which \(\|H-H^{\chi_*}\|\le\epsilon_T\)
after adjusting \(c\). This vector itself need not be locally
measurable.

For a fixed Hermitian matrix \(A_0\) on the block, either sign and
\(s\ge0\), the min--max principle gives
\begin{equation}\label{ordinary:max}
  \Tr\exp(A_0\pm s H)
       \le e^{s\epsilon_T}\max_\chi\Tr\exp(A_0\pm s H^\chi).
\end{equation}
Indeed each ordered eigenvalue on the left before exponentiating
is at most its counterpart for \(\chi_*\) plus \(s\epsilon_T\).
The left side can also be replaced by the trace exponential of
a principal compression of the same exponent, by eigenvalue
interlacing. When recomputing a positive transform after deletion,
one may first use the quadratic form comparison following
\eqref{ordinary:window} for the upper sign. For the signed
record we keep the entire old block.

Fix an order on the finite choice set to break ties. When
\(A_0\) and the sign are fixed by the past, the maximizing decision
is measurable from the local raw data. Proposition~\ref{ordinary:matrix}
therefore applies to its input error. In particular, for separated
lists let \(Y_j\) denote the nonnegative local maximum,
\(\mathscr F_j=\mathscr F_{\rm past}\vee
\sigma(\mathscr L_1,\ldots,\mathscr L_j)\).
Whenever an estimate yields
\(\E[Y_j\mid\mathscr F_{j-1}]\le a_j\) with
\(\mathscr F_{\rm past}\)-measurable \(a_j\), it gives
\[
 \begin{aligned}
 \E\left[\prod_{j=1}^k Y_j\mid\mathscr F_{\rm past}\right]
 &=\E\left[\prod_{j<k}Y_j
       \E[Y_k\mid\mathscr F_{k-1}]\mid\mathscr F_{\rm past}\right]\\
 &\le a_k\E\left[\prod_{j<k}Y_j\mid\mathscr F_{\rm past}\right]
 \le\prod_{j=1}^k a_j .
 \end{aligned}
\]
With strictly positive predictable bounds one applies the same
calculation to \(\prod_{j\le k}(Y_j/a_j)\), a nonnegative
supermartingale. This argument involves no factor for the
number of approval vectors. Revealing the actual decisions on
earlier lists could convey information about unprocessed answers.

\subsection{Endpoint records and the fourth power of a row}

We use the products \(g_i,\gamma_i\) of Section~\ref{sec:update},
restarting the latter at the beginning of each layer. Denote their
values after the temporary observation by
\(g_i^\circ,\gamma_i^\circ\). Assume these products and their
reciprocals are bounded by fixed constants, including the change
in the current temporary step. Use \(g_i^+=\upsilon_i^+ g_i^\circ\),
\(\gamma_i^+=\upsilon_i^+\gamma_i^\circ\) on \(J_0\). Equation
\eqref{ordinary:joint} gives the exact additional increment
\begin{equation}\label{ordinary:divide}
 \frac{W^+_{ij}}{g_i^+g_j^+}
     -\frac{W^{\mathrm{tmp}}_{ij}}{g_i^\circ g_j^\circ}
       =\frac{\widetilde Y_{ij}}{g_i^\circ g_j^\circ}
                    \qquad(i,j\in J_0).
\end{equation}
For a surviving endpoint the branch at one gives
\[
 \begin{aligned}
 \log\upsilon_i^+
 &=\tfrac12\log\big(1+(2\mu_i-2t_ip_i)x_i-t_iA_ix_i^2\big)
                  -\log(1-t_ip_ix_i)\\
 &=\mu_i x_i+O(|x_i|^2),\\
 |\log\upsilon_i^+|+|\kappa_i^+-\kappa_i|
 &\le\ct|\zeta_i| .
 \end{aligned}
\]
The coefficients of the remainder are uniform by
\eqref{algebra:compact}. Extend these additional increments by
zero at omitted endpoints.

With \(c_*=(500A)^{-1}\), the calculation after
\eqref{update:records} gives
\[
 \varpi_{ij}\le\ct T^{-c_*}\quad(\dist(i,j)\le2D_T),\qquad
 \varpi_{ij}\le\ct T^{-c_*}e^{\gamma\dist(i,j)/2}
\]
since \(12d^2s_0\le c_*\) and \(\gamma=T^{11d^2}\).
For a retained row \(i\), define the additional fourth-power
increment using the layer products \(\gamma^\circ\) by
\begin{equation}\label{ordinary:row4}
 U_{4,i}=T^{1/2}\sum_{j\in J}
  \frac{|W^{\mathrm{tmp}}_{ij}+\widetilde Y_{ij}|^4
                -|W^{\mathrm{tmp}}_{ij}|^4}{|\gamma_i^\circ \gamma_j^\circ|^4}.
\end{equation}
At removed rows take \(U_{4,i}=0\). For any further restriction
to \(J'\subset J_0\) containing \(i\), \eqref{ordinary:divide}
with the layer products gives
\[
 \begin{aligned}
 \sqrt T\sum_{j\in J'}\left|
          \frac{W_{ij}^+}{\gamma_i^+\gamma_j^+}\right|^4
 &= \sqrt T\sum_{j\in J}\left|
          \frac{W_{ij}^{\mathrm{tmp}}}{\gamma_i^\circ\gamma_j^\circ}
                   \right|^4+U_{4,i}\\
 &\quad-\sqrt T\sum_{j\in J\setminus J'}
   \left|\frac{W_{ij}^{\mathrm{tmp}}+\widetilde Y_{ij}}
                   {\gamma_i^\circ\gamma_j^\circ}\right|^4 .
 \end{aligned}
\]
In the last sum \(\widetilde Y_{ij}=0\) if \(j\notin J_0\).
Dropping this nonnegative loss bounds the new row from above
while keeping the temporary contribution of each departing column.

\begin{proposition}[Scalar increments at installation]\label{ordinary:scalar}
Denote by \(V_{ij}\) the right side of \eqref{ordinary:divide}
multiplied by \(\varpi_{ij}\), with the zero extension.
Let \(V\) be \(V_{ij}\) or one of the additional cavity or logarithm
increments. Under the conditional law and trial choices of
Proposition~\ref{ordinary:matrix}, the following bounds hold
up to an additional \(\epsilon_T\) on each right side.
\begin{equation}\label{ordinary:scalar-cost}
\begin{aligned}
 |V|&\le \ct T^{-c_*}\rho,&
 \E'|V|&\le \ct p_{\circ}T^{-c_*}H_*,\\
 \E'|V|^2&\le \ct p_{\circ}T^{-2c_*}\rho H_* ,&
 \sum_j\E'|V_{ij}|^2&\le \ct p_{\circ} T^{-1-2c_*}\rho H_* ,\\
 |U_{4,i}|&\le \ct T^{-1/2}\rho,&
 \E'(|U_{4,i}|+U_{4,i}^2)&\le \ct p_{\circ}T^{-1/2}H_* .
\end{aligned}
\end{equation}
The row sum in the second line concerns the pair record. The bounds
on absolute values also hold with a nonnegative upper bound computed
from the local raw answers in place of the modulus.
\end{proposition}

\begin{proof}
For a fixed \(i\), at most one selected center \(z\) has
\(i\in Q_{D_T}(z)\). Denote this membership by \(i\in Q_z\).
By \eqref{ordinary:divide} and Lemma~\ref{ordinary:patch},
\[
 |V_{ij}|\le
  \ct T^{-c_*}\sum_z H_z^+\ind_{Q_z}(i)\ind_{Q_z}(j)
                   |\widetilde Y^z_{ij}|
  +\ct T^{-c_*}\epsilon_T e^{-\gamma\dist(i,j)/2}.
\]
The first term allows every ordinary hit to be approved. The last
term bounds the matching error using \(\mathcal A_\gamma\).
Its absolute row sum is at most \(\epsilon_T\) after decreasing
\(c\), by \eqref{ordinary:volume} with \(\gamma/2\).
Thus \eqref{ordinary:weightedY} bounds the maximum, and
\(\E'H_z^+\le\ct p_{\circ}T\) gives
\begin{align*}
 \E'|V_{ij}|&\le\ct p_{\circ} T^{-c_*}\Sigma_T|\widetilde Y^z_{ij}|
                           +\epsilon_T
          \le\ct' p_{\circ} T^{-c_*}H_*+\epsilon_T ,\\
 \sum_j\E'|V_{ij}|^2
  &\le\ct p_{\circ} T^{-2c_*}\Sigma_T\|\widetilde Y^z_{i,:}\|_2^2
                           +\epsilon_T
          \le\ct' p_{\circ} T^{-1-2c_*}\rho H_*+\epsilon_T .
\end{align*}
The second line uses uniqueness at \(i\) before taking expectations,
and both lines use \eqref{ordinary:sumY}. The corresponding local
upper bound for a cavity or logarithm increment is
\(\ct\sum_z H_z^+\ind_{Q_z}(i)|\zeta_i^z|+\epsilon_T\), with
maximum \(\ct\rho+\epsilon_T\) and mean at most
\(\ct p_{\circ}H_*+\epsilon_T\) by \eqref{ordinary:small} and
\eqref{ordinary:sumq}. Multiplying each first absolute moment by
the corresponding maximum gives the pointwise second moment.

For bounded complex \(a,b\),
\[
 \big|\,|a+b|^4-|a|^4\,\big|
            \le \ct(|a|\,|b|+|b|^2)
                  \quad (|a|+|b|\le \ct'),
\]
so \eqref{ordinary:weightedY} gives
\[
 |U_{4,i}|\le\ct\sqrt T
   (\|W^{\mathrm{tmp}}_{i,:}\|_2+\|\widetilde Y_{i,:}\|_2)
            \|\widetilde Y_{i,:}\|_2
     \le\ct T^{-1/2}\rho .
\]
For its expectation, use the absolute values of the summands
inside the one relevant ball. By Lemma~\ref{ordinary:input} the
temporary joint row can be replaced there by the single-hit row
at a cost bounded by the matching error times a constant, since
the fourth power is Lipschitz on bounded sets. For the additional
change we use \eqref{ordinary:zpatch}--\eqref{ordinary:ztail}.
Outside the ball its absolute row sum is exponentially small.
Allowing approval and bounding the reciprocal products by a
constant therefore gives
\[
 |U_{4,i}|\le
 \ct\sum_z H_z^+\ind_{Q_z}(i)\sqrt T\sum_j
  \big|\,|W^z_{ij}+\widetilde Y^z_{ij}|^4-|W^z_{ij}|^4\,\big|
       +\epsilon_T .
\]
Denote the last upper bound by \(U_i^\flat\). Using only
\(\E'H_z^+\le\ct p_{\circ}T\), \eqref{ordinary:sum4} and the
one-trial row bound on the absolute summands, we obtain
\[
 \begin{aligned}
 \E'U_i^\flat&\le\ct p_{\circ}T^{-1/2}H_*+\epsilon_T,\\
 U_i^\flat&\le\ct T^{-1/2}\rho+\epsilon_T
       \le\ct T^{.48}+\epsilon_T<1,\\
 \E'(|U_{4,i}|+U_{4,i}^2)
 &\le\E'\big(U_i^\flat+(U_i^\flat)^2\big)
   \le2\E'U_i^\flat .
 \end{aligned}
\]
The upper bound is measurable before the approval decision.
\end{proof}

\paragraph{Stopping and accumulation.}
In the temporary scalar records omit a cavity or logarithm
increment at a site nominated by an actual hit and omit a pair
increment if either endpoint is nominated. For the fourth power
omit the temporary increment only when the row site itself is
nominated. In particular keep the temporary fourth-power change
on columns about to be removed. This convention is justified by
the order of numerical operations and \eqref{ordinary:row4}.
The omitted endpoints have exited regardless of the admission
choice. An alarm using the new numerical data is processed only
after these records, so the first alarm-producing increment is
included.

Denote the omission event for a record by \(O\). In a local trial
we count nominations from its own list. For an endpoint at \(i\)
and a pair at distance at most \(4D_T\) from \(i\), the cells meeting
\(Q_{10L_T}(i)\) include every possible nominating center,
since \(S_z\subset Q_{R_T}(z)\). With at most two endpoints
in a record, \eqref{ordinary:group} gives
\[
 \begin{aligned}
 O&\subseteq\bigcup_{i\ {\rm endpoint}}
       \ \bigcup_{z:\,i\in S_z}\big(\mathsf A_z\cap\{I_z=1\}\big),\\
 \PP'(O)&\le\sum_{i\ {\rm endpoint}}\sum_{z:\,i\in S_z}
              \pi_z\PP'(I_z=1\mid\mathsf A_z)
   \le 2m_1p_{\circ}\mathfrak w_n\le\ct p_{\circ}Tm_1 ,
 \end{aligned}
\]
including information queries. Before omission the temporary
changes of the cavities and logarithms are bounded by a constant
under the temporary estimates. Those of a weighted pair are at most
\(\ct T^{-c_*}\) by \eqref{ordinary:physical}, and those of the
fourth power at most \(\ct T^{-1/2}\) by \eqref{ordinary:basic}.
Hence for the temporary increment \(V_0\),
\[
 \begin{aligned}
 \big|\E'(V_0\ind_{O^c})-\E' V_0\big|
 &\le \E'(|V_0|\ind_O)\le\ct T^{-1/2}\PP'(O)
 \le\ct' p_{\circ}T^{1/2}m_1,\\
 \E'|V_0\ind_{O^c}|^2&\le\E'|V_0|^2 .
 \end{aligned}
\]
Suppose that the estimate before omission is
\[
        |\E'V_0|+\E'|V_0|^2
                  \le \ct p_{\circ} T^{1/64}+\epsilon_T .
\]
Write \(V_1\) for the corresponding installation increment
and \(V_*=V_0\ind_{O^c}+V_1\). By \eqref{ordinary:scalar-cost},
\eqref{ordinary:budget} and \(2c_*<1/2\),
\begin{align*}
 |\E' V_*|+\E'|V_*|^2
 &\le |\E' V_0|+2\E'|V_0|^2
       +\ct p_{\circ}T^{1/2}m_1+\E'(|V_1|+2|V_1|^2)\\
 &\le\ct' p_{\circ}\big(T^{1/64}+T^{1/2-.00024}+T^{.95-1/2}\big)+\epsilon_T
 \le\ct''p_{\circ}T^{1/64}+\epsilon_T .
\end{align*}
For a one-sided test, replace the temporary increment by its
local trial as at the end of Section~\ref{sec:update}, make the
prescribed omissions and add the local absolute upper bound
from Proposition~\ref{ordinary:scalar} and the matching error.
The resulting upper bound is measurable from the old history and
the raw data of its own list.

For the pairs satisfying \eqref{update:cold}, the additional maximum
is \(o_d(d^{-96}T^{\beta s_0/d})\), since
\[
 d^{96}T^{-c_*-\beta s_0/d}\rho
   \le d^{96-A(.98-c_*-\beta s_0/d)}=o_d(1).
\]
The additional maximum in the fourth power is
\(O(T^{.48})=o_d(d^{-48})\), uniformly in the layer. By
Lemma~\ref{local:schedule}, matching errors over a layer sum to at most
\(T^{-\ct d^3}\exp(-c/\sqrt T)\le\exp(-c'/\sqrt T)\).
By \eqref{local:cost}, \(\sum_{\text{one layer}}p_{\circ}\le T^{-1/1000}\).
For a stopped record the indicator of still being present
before the batch is measurable in the past. Multiplication by
this indicator preserves the conditional bounds. For
\(a=1/64-1/1000=.014625\) and the first layer \(T_k\le S\),
\[
 \begin{aligned}
 \sum_{S^2<T\le S} T^a
    &\le T_k^a\sum_{j\ge0}q^{aj}
        \le S^a/(1-q^a),\\
 \sum_{S^2<T\le S} e^{-c'/\sqrt T}
    &\le \left(1+\frac{\log(1/S)}{\log(1/q)}\right)
             e^{-c'/\sqrt S}\le e^{-c''/\sqrt S}.
 \end{aligned}
\]
It follows that the sum of the absolute conditional means and
the conditional second moments per record over this group is
at most
\[
 \ct_q S^a+e^{-c''/\sqrt S}
 \le S^{1/100},
 \qquad a-1/100=.004625>0 .
\]
For the installation terms alone the first absolute moments
sum to at most \(\ct_q S^{.4}\), since
\(.95-1/2-1/1000=.449>.4\).
These estimates include only ordinary operations. A change of the
potential at frozen sites in a protection step has its own cost.

\section{Transport of the earlier exceptional sets}\label{sec:history}

Fix the energy and the period, with the partitions and scales of
Sections~\ref{lift:sets}, \ref{sec:cut} and \ref{sec:update}.
A group of newly installed sites is sparse on the scale of the
incoming kernel. A later kernel may see many such groups in one
row. We therefore estimate the mass of each exceptional set when
it is introduced and bound the increase of this mass as the active
set shrinks. In particular, the count in \eqref{history:count}
and the operator estimate in \eqref{cut:histnorm} will have
different proofs.

\paragraph{Scale hierarchy guide.}
The coordinates on \(\mathcal J\) remain fixed. At the ordinary
scale \(T\) we compare all successive active kernels at variance
\(qT\). The physical radius \(R(T)\), the radius needed for this
comparison and the side of a test cube are, up to rounding,
\[
 T^{-10d^2}\ll T^{-11d^2}\ll L(T)\asymp T^{-14d^2}.
\]
For the conditional estimates \(p_\circ\) bounds a slot selection
probability, independently of the candidate density. It is enough
to assume \(1\le L_g\le T^{-1/64}\). Indeed, for
\(T\le T_0=d^{-A}\), \(A=10^{14}\), the function
\(T^{1/4000}\log(2/T)\) is increasing, so that
\[
 \sup_{0<T\le T_0} C_*d^4 T^{1/4000}\log(2/T)
 = C_*d^{4-A/4000}\log(2d^A)=o_d(1).
\]
The geometric enlargements in \eqref{lift:enlargement} use the
coarser protection scales. Proposition~\ref{history:cut} determines
their envelopes from the positions alone.
\subsection{A trace estimate for the local tests}

\begin{lemma}\label{seed:traceineq}
Let \(H,B\) be finite self-adjoint matrices. Write
\(D=H+uB\), \(h(u)=\Tr\exp D\), \(w(u)=\Tr((\exp D)B^2)\).
Then \(h'(u)=\Tr((\exp D)B)\), \(0\le h''(u)\le w(u)\) and
\(|w'(u)|\le\|B\|w(u)\). In particular
\begin{equation}\label{seed:traceexp}
 \Tr \mathrm{e}^{H+B}\le \Tr \mathrm{e}^H+\Tr(\mathrm{e}^H B)
                       +\tfrac12 \mathrm{e}^{\|B\|}\Tr(\mathrm{e}^H B^2).
\end{equation}
\end{lemma}
\begin{proof}
Termwise differentiation and integration of the exponential
series give
\[
 \frac{\dd}{\dd u}\mathrm{e}^D=\int_0^1 \mathrm{e}^{vD}B \mathrm{e}^{(1-v)D}\,\dd v .
\]
Cyclicity gives the first derivative of \(h\). In a basis
diagonalizing \(D\) at the given \(u\), put
\[
  a_{ij}=\int_0^1\exp(vD_{ii}+(1-v)D_{jj})\,\dd v
                  \le (\mathrm{e}^{D_{ii}}+\mathrm{e}^{D_{jj}})/2 .
\]
For any Hermitian \(Y\), convexity and \(Y_{ji}=\overline{Y_{ij}}\)
give
\[
 \sum_{i,j}a_{ij}|Y_{ij}|^2
 \le \frac12\sum_{i,j}
    (\mathrm e^{D_{ii}}+\mathrm e^{D_{jj}})|Y_{ij}|^2
 =\sum_i\mathrm e^{D_{ii}}(Y^2)_{ii}.
\]
Consequently \(0\le h''(u)=\sum_{ij}a_{ij}|B_{ij}|^2\le w(u)\).
Applying the estimate to \(B\) and \(B^2\) gives
\[
 |w'(u)|=\left|\sum_{ij}a_{ij} B_{ij}\overline{(B^2)_{ij}}\right|
 \le\sqrt{w(u)}\sqrt{\Tr(\mathrm{e}^D B^4)}
 \le\|B\|w(u),
\]
by Cauchy--Schwarz and \(B^4\preceq\|B\|^2B^2\).
As \(u\mapsto \mathrm e^{-u\|B\|}w(u)\) is nonincreasing,
\[
 h(1)-h(0)-h'(0)
 =\int_0^1(1-u)h''(u)\,\dd u
 \le w(0)\int_0^1(1-u)\mathrm e^{u\|B\|}\,\dd u
 \le \tfrac12\mathrm e^{\|B\|}w(0).
\]
This proves \eqref{seed:traceexp}.
\end{proof}

\subsection{Transport through one layer}

The ordinary layer from \(T=T_n\) to \(qT\) begins after any
protection at \(T\). The active set can only decrease. We use
extension by zero for matrices on active sets unless another
extension is specified.

\begin{assumption}[Bounds at the exact states]\label{history:positive}
At the exact states used in the comparison, \(P\) is real
symmetric and entrywise nonnegative. These include the states
just before each batch, at the end of the ordinary layer and on
both sides of a protection operation. There is a vector \(v\) on \(J\) with \(c\le v_i\le \ct\)
and \(Pv\le v\). At scale \(T\) we require
\begin{equation}\label{history:row}
   \sup_i\|P e_i\|_2^2\le \ct T^{3/2},\qquad
   \sup_i\sum_{y\notin Q_{R(T)}(i)}P_{iy}\le T^2.
\end{equation}
Immediately before the first protection, require the same tail bound
at radius \(\lceil\theta_1^{-3}\rceil\).
\end{assumption}

At a coherent state take \(v_i=\sqrt{M_i}\) as in
\eqref{algebra:kernels}--\eqref{algebra:masses}. The compact
sets of cavity parameters give \(v_i\asymp1\) for both singleton
and trimer anchors. Keeping the inactive endpoints in the degree
sum yields
\[
 (Pv)_i=\frac1{\sqrt{M_i}}\sum_{j\in J} C_{ij}
 \le\frac1{\sqrt{M_i}}\sum_{j\in\Lambda} C_{ij}=\sqrt{M_i}.
\]
For a checked fourth-power bound the column estimate is
\[
 \|P e_i\|^2=t_i\sum_{j\in J}t_j|W_{ji}|^4
     \le T^2\sum_{j\in J}|W_{ji}|^4\le\ct T^{3/2}
 \quad\text{if }\sqrt T\sum_{j\in J}|W_{ji}|^4\le\ct .
\]
In particular the initial bound \(d^{-.6}\) on the unweighted
sum is more than sufficient at the initial state. Subsequent
uses require only the scaled bound. To see the spatial estimate,
let \(R'=R(T)\) or, immediately before the first protection,
\(R'=\lceil\theta_1^{-3}\rceil\) with \(T=\theta_1\). The Ward
normalization gives \(|Z_{ij}|\le1\), so
\eqref{admit:tails}--\eqref{admit:active} yield
\[
 \sum_{y\notin Q_{R'}(i)} P_{iy}
 \le\ct T^{-1}\sum_{y\notin Q_{R'}(i)} |Z_{iy}|^2
 \le\ct T^{-1}\mathrm e^{-T^{-.7}}\le T^2.
\]
This uses no estimate on the undamped passive block.

Index the batches within this layer by \(b\), writing \(J_b\)
and \(P_b\) for the active set and its kernel just before batch
\(b\). The state just after the last batch is indexed by
\(\mathrm{end}\). A surviving site starts with variance \(T\)
and changes once to \(qT\). Thus if
\begin{equation}\label{history:virtual}
  w_i=qT/t_i,\qquad \mathsf A_b=\Gamma_w(P_b),\qquad
  \mathsf A_T=\Gamma_{qI}(P_{\mathrm{beg}}),
\end{equation}
then \(\mathsf A_{\mathrm{end}}=P_{\mathrm{end}}\).
The subscript \(T\) on \(\mathsf A_T\) denotes the beginning
of the layer. Here and in comparisons between layers, \(w_i\)
denotes a variance ratio. The optical weight \(\varrho_i\) enters
the vector in Assumption~\ref{history:positive}.

\begin{lemma}\label{history:weights}
Under Assumption~\ref{history:positive} the matrices
\(\mathsf A_b\) are symmetric, entrywise nonnegative
contractions. Uniformly in \(b\),
\begin{align}
  &qP_b\le \mathsf A_b\ \text{entrywise},\qquad
    \sup_i\sum_y(\mathsf A_b)_{iy}\le \ct_q,\qquad
    \sup_i\|\mathsf A_b e_i\|_2\le \ct_q T^{3/4},\label{history:rows}\\
  &\sup_i\sum_{y\notin Q_{R_\Gamma(T)}(i)}(\mathsf A_b)_{iy}\le \ct_q T^2,
                   \qquad R_\Gamma(T)=\lceil T^{-11d^2}\rceil.\label{history:tail}
\end{align}
For every set \(D\) one has
\begin{equation}\label{history:one}
   \|\mathsf A_T\Pi_D\|\le\|P_{\mathrm{beg}}\Pi_D\|.
\end{equation}
\end{lemma}

\begin{proof}
Lemma~\ref{algebra:composition} gives contraction, positivity and
\(\mathsf A_b\sqrt w\,v\le\sqrt w\,v\), which proves the row sum estimate.
The term without intermediate indices in the series for \(\mathsf A_b\)
dominates \(qP_b\) entrywise, and
\[
 \|\mathsf A_b e_i\|
   =\sqrt{w_i}\|\sqrt w\,(I-P_b(I-w))^{-1}P_b e_i\|
   \le q^{-1}\|P_b e_i\|.
\]
For the tail, let \(K_{iy}=P_{iy}v_y/v_i\), where \(P=P_b\).
Then \(K\ind\le\ind\) with \(\ind\) the vector of ones. Write
\(K^{>}_{iy}=K_{iy}\ind_{\{d_\infty(i,y)>R(T)\}}\). By
\eqref{history:row}, \(K^>\ind\le \ct T^2\ind\).
The term with \(h\) factors of \(P\) in the Neumann series for
\(\mathsf A_b\) is bounded entrywise by
\((1-q)^{h-1}(v_i/v_y)(K^h)_{iy}\).
If \(h\le T^{-1}\), a path to \(Q_{R_\Gamma(T)}(i)^c\) uses
a step longer than \(R(T)\), since
\(hR(T)\le 2T^{-1-10d^2}<R_\Gamma(T)\). Thus
\[
 \sum_{y\notin Q_{R_\Gamma(T)}(i)}(K^h)_{iy}
 \le\sum_{a=0}^{h-1}(K^a K^> K^{h-1-a}\ind)_i
 \le \ct h T^2 .
\]
For \(h>T^{-1}\) the entire row sum is at most one. Summing
these bounds gives
\[
 \sum_{y\notin Q_{R_\Gamma(T)}(i)}(\mathsf A_b)_{iy}
 \le \ct\left(T^2\sum_{h\ge1}h(1-q)^{h-1}
         +\frac{(1-q)^{\lfloor1/T\rfloor}}{q}\right)
 \le\ct_q T^2 .
\]
Finally the starting ratio is scalar. Consequently,
\[
 \|\mathsf A_T\Pi_D\|
 \le\sup_{-1\le x\le1}\frac{q}{1-(1-q)x}
                \|P_{\mathrm{beg}}\Pi_D\|
 =\|P_{\mathrm{beg}}\Pi_D\|.
\]
The constant one in \eqref{history:one} is important when the
comparison is iterated.
\end{proof}

\subsection{The increment on the old active set}

Let \(P=P_b\) on \(J_b\). For the temporary variances \(t_i'\)
set \(Q_{ii}=t_i'/t_i\) there. Every selected active center,
including a hit, has \(Q_{ii}=q\). All other sites have
\(Q_{ii}=1\). With \(w'=wQ^{-1}\), write
\begin{equation}\label{history:temporary-input}
  P^\circ=\Gamma_Q(P),\qquad
  \widetilde P=P^\circ+\mathcal X,\qquad
  P_{b+1}=\Pi_{J_{b+1}}\widetilde P\Pi_{J_{b+1}} .
\end{equation}
In the actual batch \(\widetilde P\) is the nonnegative symmetric
extension in \eqref{ordinary:X}. On pairs involving sites removed
by a hit it retains the full temporary change. Pure removals after
the second correction are implemented by the last compression
in \eqref{history:temporary-input}.
The matrix to be recorded is
\begin{equation}\label{history:increment}
   E_b=\Gamma_{w'}(\widetilde P)-\Gamma_w(P)
           \quad\text{on }J_b,\qquad E_b=0\text{ on omitted pairs}.
\end{equation}
The extension by zero is only outside \(J_b\times J_b\).
A pure compression contributes zero to \(E_b\), and none of the
previous \(E_v\) is compressed again. In the actual batch
\(\|I-w'\|\|\widetilde P\|<1\) by the estimate giving
\eqref{ordinary:window}. Let \(F=\Pi_{J_{b+1}}\) on \(J_b\)
and \(D'=I-w'\). As \(F\) commutes with the diagonal weights,
for all \(k\ge0\) we have entrywise
\[
 0\le F\widetilde P F(D'F\widetilde P F)^k
       \le F\widetilde P(D'\widetilde P)^k F .
\]
The left side restricts every intermediate site to \(J_{b+1}\).
Multiplying on both sides by \(\sqrt{w'}\) and summing yields
\begin{equation}\label{history:survive}
   (\mathsf A_{b+1})_{iy}\le (\mathsf A_b)_{iy}+(E_b)_{iy}\qquad(i,y\in J_{b+1}).
\end{equation}

We give the increment estimate with a variable lower bound for
the comparison weight. This permits comparisons extending beyond
the end of the current layer.

\begin{lemma}\label{history:temporary}
Let \(P\) be a fixed real symmetric contraction. Take a fixed
diagonal \(rI\le w\le I\) with \(r>0\) and a random diagonal \(Q\) with entries
in \(\{q,1\}\) and \(w\le Q\). Use
\eqref{history:temporary-input} and \eqref{history:increment},
with no positivity assumption on the trial extension, and put
\(w'=wQ^{-1}\). In the conditional law \(\E'\), assume
\(\PP'(Q_{ii}=q)\le p_{\circ}\le1\). For a real symmetric error \(\mathcal X\)
suppose \(\|\mathcal X\|\le r/2\) and, with \(1\le L_g\le T^{-1/64}\),
\(\epsilon=\exp(-c/\sqrt T)\),
\begin{align}
  \|\mathcal X\|&\le \ct T^{1/4}L_g,\label{history:trial1}\\
  \|\E' \mathcal X\|&\le \ct p_{\circ} T^{1/8}+\epsilon,\qquad
  \|\E' \mathcal X^2\|\le \ct p_{\circ} T^{1/4}+\epsilon .\label{history:trial2}
\end{align}
Then the increment exists and
\begin{equation}\label{history:general}
 \begin{aligned}
  \|E_b\|&\le\ct_q r^{-1}T^{1/4} L_g ,\\
  \|\E'E_b\|&\le\ct_q\big[r^{-1}(p_{\circ}T^{1/8}+\sqrt\epsilon)
                        +r^{-2}(p_{\circ}T^{1/4}+\epsilon)\big],\\
  \|\E'E_b^2\|&\le\ct_q r^{-2}(p_{\circ}T^{1/4}+\epsilon).
 \end{aligned}
\end{equation}
In particular for \(r=q\), with
\(\epsilon'=\exp(-c'/\sqrt T)\) and some \(c'>0\),
\begin{align}
  \|E_b\|&\le \ct_q T^{1/4}L_g,\label{history:jump}\\
  \|\E'E_b\|&\le \ct_q p_{\circ} T^{1/8}+\epsilon',\qquad
  \|\E'E_b^2\|\le \ct_q p_{\circ} T^{1/4}+\epsilon'.\label{history:noise}
\end{align}
The bounds are uniform over any family of choices for which
the assumptions hold with uniform constants.
\end{lemma}

\begin{proof}
With \(D'=I-w'\), put
\[
 L=\sqrt w\,(I-P(I-w))^{-1},\qquad
 U=(I-P(I-Q))Q^{-1/2}.
\]
The first factor is fixed under \(\E'\), whereas \(U\) depends on
the selected centers. Lemma~\ref{windows:order} gives
\(\|P^\circ\|\le1\), and \(w'\ge w\ge rI\). Hence
\[
 \|D'\|\,\|\widetilde P\|\le(1-r)(1+r/2)\le1-r/2,\qquad
 I-\sqrt{D'}\widetilde P\sqrt{D'}\succeq (r/2)I.
\]
It follows that
\[
 \mathsf R=(I-D'\widetilde P)^{-1}D'
   =\sqrt{D'}(I-\sqrt{D'}\widetilde P\sqrt{D'})^{-1}\sqrt{D'},
 \qquad 0\preceq\mathsf R\preceq 2r^{-1}I .
\]
We have the two exact differences
\begin{align*}
 \widetilde P(I-D'\widetilde P)^{-1}-P^\circ(I-D'P^\circ)^{-1}
   &=(I-P^\circ D')^{-1}\mathcal X(I-D'\widetilde P)^{-1},\\
 (I-D'\widetilde P)^{-1}
   &=(I+\mathsf R \mathcal X)(I-D'P^\circ)^{-1},
\end{align*}
where the first follows by multiplying on the left by
\(I-P^\circ D'\) and on the right by \(I-D'\widetilde P\).
For the second, the numerator after multiplication on the
right by \(I-D'P^\circ\) is
\(I+(I-D'\widetilde P)^{-1}D'\mathcal X\).
By \eqref{windows:compose}--\eqref{windows:LU},
\[
 \Gamma_{w'}(P^\circ)=\Gamma_w(P),\qquad
 \sqrt{w'}(I-P^\circ D')^{-1}=LU,\qquad
 (I-D'P^\circ)^{-1}\sqrt{w'}=U^*L^* .
\]
Substitution in the increment, in this order, gives
\begin{equation}\label{history:formula}
       E_b=L U(\mathcal X+\mathcal X \mathsf R \mathcal X)U^*L^* .
\end{equation}
In particular \(\|U\|\le(2-q)q^{-1/2}\). Since
\(\|L\|\le\sqrt{2/r}\) and
\(\|\mathcal X\mathsf R\|\le (r/2)(2/r)=1\),
\[
 \|E_b\|\le \|L\|^2\|U\|^2
 (1+\|\mathcal X\mathsf R\|)\|\mathcal X\|
 \le \ct_q r^{-1}T^{1/4}L_g.
\]
To estimate the mean while allowing dependence of \(Q\) and
\(\mathcal X\), write
\[
 U=I+V,\qquad
        V=(Q^{-1/2}-I)-P(I-Q)Q^{-1/2}.
\]
Let \(\Pi_{\mathrm{sel}}\) denote the projection onto the selected centers,
where \(Q_{ii}=q\). The two diagonal differences in \(V\) are
constant multiples of \(\Pi_{\mathrm{sel}}\), and \(\E'\Pi_{\mathrm{sel}}\preceq p_{\circ}I\).
Consequently
\[
 \E'VV^*\preceq\ct_q\E'(\Pi_{\mathrm{sel}}+P \Pi_{\mathrm{sel}} P)
 \preceq\ct_q p_{\circ}(I+P^2)\preceq2\ct_q p_{\circ} I .
\]
In particular
\begin{align*}
 \|\E' V \mathcal X\|&\le\|\E'VV^*\|^{1/2}\|\E'\mathcal X^2\|^{1/2}
      \le \ct p_{\circ} T^{1/8}+\ct\sqrt{\epsilon},\\
 \|\E' V \mathcal X V^*\|&\le \ct p_{\circ} T^{1/4}L_g .
\end{align*}
Indeed, for deterministic unit vectors \(f,g\),
\[
 \left|\E'\langle V^* f,\mathcal X g\rangle\right|^2
 \le\langle f,(\E'VV^*)f\rangle
           \langle g,(\E'\mathcal X^2)g\rangle,
 \quad
 \pm V\mathcal X V^*\preceq\|\mathcal X\|VV^* .
\]
The mean of the linear part contains the four terms
\[
 \E' U\mathcal X U^*=\E'\mathcal X+\E' V\mathcal X
                  +(\E' V\mathcal X)^*+\E' V\mathcal X V^*.
\]
The corresponding square is estimated by
\(\|\mathcal X U^*f\|^2\le
 2\|\mathcal X f\|^2+2\|\mathcal X V^* f\|^2\).
Consequently \eqref{history:trial2} gives
\begin{align}
 \|\E' U \mathcal X U^*\|&\le \ct(p_{\circ} T^{1/8}+\sqrt{\epsilon}),\nonumber\\
 \E' U \mathcal X^2 U^*&\preceq 2\E' \mathcal X^2+2\E' V \mathcal X^2 V^*
                     \preceq \ct(p_{\circ}T^{1/4}+\epsilon) I .
 \label{windows:ux}
\end{align}
Here the two terms with \(V\) on both sides cost at most
\(\ct_q p_{\circ}T^{1/4}L_g\) and \(\ct_q p_{\circ}T^{1/2}L_g^2\),
respectively. Their powers of \(T\) are at least
\(15/64>1/8\) and \(30/64>1/4\).
Since \(0\preceq\mathcal X\mathsf R\mathcal X
\preceq 2r^{-1}\mathcal X^2\), the mean of \eqref{history:formula}
satisfies
\[
 \|\E'E_b\|
 \le \|L\|^2\left(\|\E' U\mathcal X U^*\|
        +2r^{-1}\|\E' U\mathcal X^2 U^*\|\right).
\]
For the second moment one must keep the random factor \(U^*\)
next to \(\mathcal X\) on the input side. Indeed, for a fixed
unit vector \(f\), \(\|I+\mathcal X\mathsf R\|\le2\) gives
\[
 \begin{aligned}
 \langle f,(\E'E_b^2)f\rangle
   &=\E'\|LU(I+\mathcal X\mathsf R)\mathcal X U^*L^*f\|^2\\
   &\le\ct_q\|L\|^2\langle L^*f,(\E'U\mathcal X^2U^*)L^*f\rangle\\
   &\le\ct_q r^{-2}(p_\circ T^{1/4}+\epsilon).
 \end{aligned}
\]
Inserting \eqref{windows:ux} into the mean estimate now completes
\eqref{history:general}.
For \(r=q\) the factors multiplying the exponential errors can
be absorbed by decreasing \(c'\).
\end{proof}

Proposition~\ref{ordinary:matrix} gives \eqref{history:trial1} and
\eqref{history:trial2} for the ordinary updates, including the local
decisions of \eqref{ordinary:max}. In particular
\(\|\mathcal X\|\le q/2\) for large \(d\). The same conclusion
extends to several possible installations per hit. Suppose that
the probability \(p_\alpha^+\) of a selected hit at \(\alpha\)
is at most \(\ct p_{\circ}T\). Suppose also that the additional
symmetric corrections \(Z_\alpha^\chi\) range over families fixed
by the old history, include zero for refusal and satisfy, for all individual choices \(\chi_\alpha\) and
all \(|c_\alpha|\le1\),
\begin{align}
 \sup_\alpha\|Z_\alpha^{\chi_\alpha}\|&\le \ct\rho,\qquad
 \left\|\sum_\alpha T c_\alpha Z_\alpha^{\chi_\alpha}\right\|\le \ct H_*,\notag\\
 \sum_\alpha T\|Z_\alpha^{\chi_\alpha} f\|^2&\le \ct\rho H_*\|f\|^2,\qquad
 \rho=L_g T m_1,\quad H_*=L_g^3 T m_1,\quad m_1\le \ct T^{-3/16}.
 \label{history:install}
\end{align}
Assume the realized corrections can be restricted to disjoint
blocks with total error \(O(\epsilon)\) in norm, and the sum of
the squared norms of the discarded parts applied to \(f\) is
\(O(\epsilon)\|f\|^2\). Both follow if the sum of the entrywise
absolute discarded kernels has row and column sums \(O(\epsilon)\),
as in the proof of Proposition~\ref{ordinary:matrix}.

For \(p_{\circ}>0\), let \(\mathfrak m_\alpha\) be the conditional law
of the chosen correction index at \(\alpha\) given a selected hit,
arbitrary if \(p_\alpha^+=0\), and write
\(\mathfrak m=\bigotimes_\alpha\mathfrak m_\alpha\). Denote
the sum of the unrestricted realized corrections by \(Z\).
If \(I_\alpha^+\) indicates a selected hit, then
\(Z=\sum_\alpha I_\alpha^+ Z_\alpha^{\chi_\alpha}\).
For any function \(f_\alpha\) of the local choice,
\[
 \E'\big[I_\alpha^+ f_\alpha(\chi_\alpha)\big]
 =p_\alpha^+\int f_\alpha(\chi_\alpha)\,\dd\mathfrak m_\alpha
 =p_\alpha^+\int f_\alpha(\chi_\alpha)\,\dd\mathfrak m .
\]
This identity uses one marginal at a time. It applies even when
decisions for distinct centers depend on the same answers. Thus
\[
 \|\E' Z\|=
 \left\|\int\sum_\alpha p_\alpha^+ Z_\alpha^{\chi_\alpha}
                  \,\dd\mathfrak m(\chi)\right\|
 \le\ct p_{\circ}H_*
\]
by \eqref{history:install} with
\(c_\alpha=p_\alpha^+/(\ct p_{\circ}T)\).
For the second moment write \(Z=\sum_\alpha (B_\alpha+D_\alpha)\),
where \(B_\alpha\) is the disjoint block of the realized correction
and \(D_\alpha\) its discarded part, both zero in the absence of a
selected hit. The assumed error bounds yield
\[
 \begin{aligned}
 \|Zf\|^2
 &\le 2\sum_\alpha\|B_\alpha f\|^2
          +2\Big\|\sum_\alpha D_\alpha f\Big\|^2\\
 &\le 4\sum_\alpha I_\alpha^+\|Z_\alpha^{\chi_\alpha} f\|^2
          +4\sum_\alpha\|D_\alpha f\|^2+O(\epsilon^2)\|f\|^2.
 \end{aligned}
\]
Integrating gives
\[
 \E'\|Zf\|^2\le
 \ct\sum_\alpha p_\alpha^+\int
   \|Z_\alpha^{\chi_\alpha}f\|^2\,\dd\mathfrak m_\alpha(\chi_\alpha)
   +O(\epsilon)\|f\|^2
 \le \ct'(p_{\circ}\rho H_*+\epsilon)\|f\|^2.
\]
The last step integrates the vector bound in \eqref{history:install}
against the same product. On each realization
\(\|Z\|\le\ct\rho+O(\epsilon)\) by disjointness. These bounds
also hold if \(p_{\circ}=0\). Even for \(m_1\le\ct T^{-3/16}\),
\[
  H_*\le\ct T^{1-3/16-3/64}=\ct T^{49/64},\qquad
  \rho\le\ct T^{1-3/16-1/64}=\ct T^{51/64}.
\]
These errors preserve \eqref{history:trial1}--\eqref{history:trial2}
using \((X+Y)^2\preceq2X^2+2Y^2\). At no point is the law of a
hit conditioned on the approval of its installation.

\subsection{A local test of the signed sum}

In the application a trial for a cube uses exactly the cells of
Section~\ref{sec:update} at the current layer. Put \(Q_{ii}=1\)
outside the list, and use the actual temporary ratio within the
list. The old \(w\) is fixed before selecting slots and satisfies
\(w\le Q\) for every list outcome. The local comparison leading
to \eqref{ordinary:max} applies to \eqref{history:increment}
with \(r=q\). Proposition~\ref{ordinary:matrix} gives
\eqref{history:trial1}--\eqref{history:trial2} for every
measurable choice of the approvals on the list, even after the
raw data of earlier separated lists are given. Thus the matching
approval vector need not itself be measurable from the list.

Take all translates \(C\) of a coordinate cube of side
\(L_2=L(T)\) of \eqref{local:lengths}. Start a fresh record in each
layer and form, before batch \(b\),
\begin{equation}\label{history:test}
     S_b=\sum_{v<b}E_v,\qquad
     \text{test }\ \|\Pi_C S_b\Pi_C\|>T^{1/24}/2 .
\end{equation}
Test also just after every batch. At the first alarm in \(C\),
freeze every still active site of \(C\) before the next batch.
Write \(b_*\) for the batch producing this first alarm. By
\eqref{history:jump},
\[
 \|\Pi_C S_{b_*+1}\Pi_C\|
 \le\tfrac12 T^{1/24}+\ct_q T^{15/64}
 \le T^{1/24},
 \qquad 15/64-1/24=37/192.
\]
All subsequent increments vanish on \(C\times C\). This proves
the pathwise bound, including the final prefix,
\begin{equation}\label{history:record}
   \sup_{C,b}\|\Pi_C S_b\Pi_C\|\le T^{1/24}.
\end{equation}
The freeze uses only pure compression after
the temporary update and any accepted installations.

\begin{lemma}\label{history:alarms}
For each cube suppose there are finitely many local trials
using the known old state and its list of raw data as in
Section~\ref{sec:update}. Suppose the principal block of \(E_b\)
is within \(\epsilon'\) in norm of one of the trial blocks
and that Lemma~\ref{history:temporary} with \(r=q\) applies
to every measurable choice among the trials, also conditionally on the
current raw data of earlier separated cubes. Under
Lemma~\ref{local:schedule}, for any \(u\) prescribed cubes at
mutual distances at least \(100K(T)\), the probability that
all have an alarm within this layer is at most
\begin{equation}\label{history:matrix-tail}
                         \exp(-c u T^{-1/120}) .
\end{equation}
The estimates are needed only on the histories on which the
batches are performed. We may intersect the alarm event with
survival up to the alarms, provided every raw answer to a batch
entered from a valid history admits the stated trials. All
one-step expectations use the full law of that batch.
\end{lemma}

\begin{proof}
For either sign let \(A=\pm s(S_b)_{CC}\) and
\(\mathcal F=|C|^{-1}\Tr \mathrm{e}^A\), \(s=T^{-1/20}\).
An upper bound on the new value is
\[
  \mathcal F^{\mathrm{loc}}=\mathrm{e}^{s\epsilon'}|C|^{-1}
           \max_{\chi}\Tr\exp\big(A\pm s(E_b^\chi)_{CC}\big),
\]
by \eqref{ordinary:max}. Select a maximizer with
deterministic tie breaking. We claim that for some \(c''>0\),
\begin{equation}\label{history:trace}
   \E'\mathcal F^{\mathrm{loc}}
   \le (1+\ct_q p_{\circ} T^{3/40}+\exp(-c''/\sqrt T))\,\mathcal F .
\end{equation}
For the maximizing trial let
\(\mathsf Z=\pm s(E_b^\chi)_{CC}\), so that
\[
  \|\mathsf Z\|\le\ct_q T^{1/4-1/64-1/20}\le1,\qquad
  \mathsf Z^2\preceq s^2((E_b^\chi)^2)_{CC}.
\]
Apply Lemma~\ref{seed:traceineq} to \(A,\mathsf Z\). Since \(\mathrm{e}^A\succeq0\)
is fixed by the old history, \eqref{history:noise} bounds the
relative increase of the expected normalized trace, before
the factor \(\mathrm{e}^{s\epsilon'}\), by
\begin{align*}
 \|\E' \mathsf Z\|+\tfrac12 \mathrm{e}\,\|\E'\mathsf Z^2\|
 &\le\ct_q p_{\circ} (sT^{1/8}+s^2T^{1/4})+\ct(s+s^2)\epsilon'\\
 &\le\ct_q p_{\circ}(T^{3/40}+T^{3/20})+\ct(s+s^2)\epsilon'.
\end{align*}
Decreasing \(c''\) absorbs the last term and the factor
\(\mathrm{e}^{s\epsilon'}\), proving \eqref{history:trace}.

Fix a sign for each of the \(u\) cubes. Denote the corresponding
trace before batch \(b\) by \(\mathcal F_{i,b}\), keeping it constant
after the first alarm. Let \(\mathcal H_b\) be the preselection
history and
\[
 \mathcal H_{b,0}=\mathcal H_b,\qquad
 \mathcal H_{b,i}=\mathcal H_b\vee
    \sigma(\mathscr L_1,\ldots,\mathscr L_i),\qquad 1\le i\le u ,
\]
where \(\mathscr L_i\) contains the selected slots and raw answers of
the \(i\)-th list. These sigma-fields omit the actual installation
decisions in this batch. Let \(Y_i\) be the local maximum with
the prefactor in \(\mathcal F^{\mathrm{loc}}\), or the constant
\(\mathcal F_{i,b}\) if the trace is already stopped. Thus
\(Y_i\) is \(\mathcal H_{b,i}\)-measurable. Write \(a_{i,b}\)
for the factor on the right of \eqref{history:trace}, or one for a
stopped trace. The slot budget in that factor is fixed before
the batch, so \(a_{i,b}\) is \(\mathcal H_b\)-measurable.
For \(k=u,u-1,\ldots,1\) we obtain
\[
 \begin{aligned}
 \E\left[\prod_{i=1}^{k}Y_i\,\middle|\,\mathcal H_b\right]
 &=\E\left[\Big(\prod_{i<k}Y_i\Big)
          \E[Y_k\mid\mathcal H_{b,k-1}]\,\middle|\,\mathcal H_b\right]\\
 &\le a_{k,b}\mathcal F_{k,b}
        \E\left[\prod_{i<k}Y_i\,\middle|\,\mathcal H_b\right].
 \end{aligned}
\]
The inequality is \eqref{history:trace} for the maximizing local
choice. In particular, on using the pathwise upper bounds
\(\mathcal F_{i,b+1}\le Y_i\),
\[
 \E\left[\prod_i\mathcal F_{i,b+1}\,\middle|\,\mathcal H_b\right]
 \le\prod_i(a_{i,b}\mathcal F_{i,b}).
\]
It follows that
\[
 M_b=\frac{\prod_i\mathcal F_{i,b}}
            {\prod_{v<b}\prod_i a_{i,v}},\qquad
 \E[M_{b+1}\mid\mathcal H_b]\le M_b .
\]
This normalization allows budgets that vary predictably from one
batch to the next. If validity of the history is required only up
to the last alarm, stop the product once all cubes have alarmed,
and set it to zero on any path discarded before that time. The
upper bound remains valid since all the \(Y_i\) are nonnegative.
In particular no current answer is conditioned on continuation.

Let \(b_{\rm f}\) be the last prefix of the layer. Since
\(\log(1+x)\le x\), \eqref{local:cost} gives for every cube
\[
 \sum_{b<b_{\rm f}}\log a_{i,b}
 \le\ct_q T^{3/40-1/1000}
       +\exp\big(\ct d^3\log(1/T)-c''/\sqrt T\big)=o_d(1)
\]
uniformly for \(T\le T_0\). At an alarm, one of the signs has
an eigenvalue of the signed block exceeding \(T^{1/24}/2\), so its
trace is at least \(|C|^{-1}\exp(T^{-1/120}/2)\) because
\(1/20-1/24=1/120\). For the fixed signs,
\(\E M_{b_{\rm f}}\le M_{\rm beg}=1\). Markov's inequality and
the union bound over the \(2^u\) sign choices therefore give
\[
 2^u |C|^u\exp\{u o_d(1)-u T^{-1/120}/2\}
       \le \exp(-c u T^{-1/120}),
\]
where
\[
 \log|C|=d\log L(T)\le d\log2+14d^3\log(1/T)
                =o_d(T^{-1/120})
\]
uniformly in the layer. Indeed
\(d^3 T^{1/120}\log(1/T)\le A d^{3-A/120}\log d\).
\end{proof}

\subsection{From local records to an operator bound}

\begin{proposition}\label{history:transport}
Under Assumption~\ref{history:positive},
\eqref{history:survive} and \eqref{history:record}, for every prefix
and every set \(D\), simultaneously,
\begin{equation}\label{history:prefix}
   \|\mathsf A_b\Pi_D\|\le \|\mathsf A_T\Pi_D\|+\ct_q T^{1/24}.
\end{equation}
In particular the endpoint satisfies
\(\|P_{\mathrm{end}}\Pi_D\|\le\|P_{\mathrm{beg}}\Pi_D\|+\ct_q T^{1/24}\).
\end{proposition}

\begin{proof}
Fix a prefix \(b\). If \(i,y\in J_b\), both sites were present
at every preceding batch, so \eqref{history:survive} gives
\[
 0\le (\mathsf A_b)_{iy}
 =(\mathsf A_T)_{iy}+\sum_{v<b}(\mathsf A_{v+1}-\mathsf A_v)_{iy}
 \le(\mathsf A_T+S_b)_{iy}.
\]
The last matrix need only be entrywise nonnegative on the
surviving pairs. The inequality \(0\le H\le K\) entrywise
implies \(|\langle f,Hg\rangle|\le\langle |f|,K|g|\rangle\)
for all test vectors, hence \(\|H\|\le\|K\|\). Applying this
to the rectangular restriction to \(C\cap J_b\) and
\(D\cap C\cap J_b\), and using \eqref{history:record}, yields
\[
 \|\Pi_C \mathsf A_b\Pi_D\Pi_C\|
 \le \|\Pi_{C\cap J_b}(\mathsf A_T+S_b)\Pi_{D\cap C\cap J_b}\|
 \le\|\mathsf A_T\Pi_D\|+T^{1/24}.
\]
Only the norm of the signed record on the cube has been used.

Let \(B=\mathsf A_b\Pi_D\) and
\(\bar B=L_2^{-d}\sum_C\Pi_C B\Pi_C\). Since each site lies
in \(L_2^d\) translates, for any two vectors \(f,g\),
\[
 |\langle f,\bar B g\rangle|
 \le \sup_C\|\Pi_C B\Pi_C\|
 \frac{(\sum_C\|\Pi_C f\|^2)^{1/2}(\sum_C\|\Pi_C g\|^2)^{1/2}}{L_2^d}
 =\sup_C\|\Pi_C B\Pi_C\|\|f\|\|g\| .
\]
If \(d_\infty(i,y)\le R_\Gamma(T)\), denote the periodic distance
in coordinate \(a\) by \(h_a\). Since \(N>1000K(T)\), there
are \(L_2-h_a\) possible initial positions of an interval of length
\(L_2\) containing both coordinates. It follows that
\[
 \bar B_{iy}
 =B_{iy}\prod_{a=1}^d(1-h_a/L_2)
 \ge(1-dR_\Gamma(T)/L_2)B_{iy}\ge(1-T/2)B_{iy},
\]
where \(dR_\Gamma(T)/L_2\le 2d T^{3d^2}\le T/2\).
For \(B^>_{iy}=B_{iy}\ind_{\{d_\infty(i,y)>R_\Gamma(T)\}}\)
the symmetry of \(\mathsf A_b\) and \eqref{history:tail} of
Lemma~\ref{history:weights} give
\[
 \|B^>\|^2
 \le \left(\max_i\sum_y B^>_{iy}\right)
      \left(\max_y\sum_i B^>_{iy}\right)\le\ct_q T^4.
\]
Since \(B-B^>\le (1-T/2)^{-1}\bar B\) entrywise and
\((1-T/2)^{-1}\le1+T\),
\[
 \|B\|\le(1+T)\|\bar B\|+\ct_q T^2
  \le(1+T)\big(\|\mathsf A_T\Pi_D\|+T^{1/24}\big)+\ct_q T^2 .
\]
Since \(\|\mathsf A_T\|\le1\), this proves \eqref{history:prefix}.
At the endpoint use \eqref{history:one}.
\end{proof}

\subsection{The initial mass of a set of obstacles}

Use the levels of Section~\ref{lift:sets}. A new historical
position at level \(j\) is recorded in \(\mathcal A_j\), with
the entire enlargement in \eqref{lift:enlargement}. In particular
\[
  H_{\rm exc}=\bigcup_{j\ge1}Q_{\rho_j}(\mathcal A_j),\qquad
  \mathcal W=B_{H_{\rm hist}}(H_{\rm exc}),\quad H_{\rm hist}=5R+200 .
\]
This covers \(B_{5R+40}(H_{\rm exc})\) in \eqref{cut:histnorm}.
The sets \(\mathcal E_j(\mathcal W_j)\) in
Proposition~\ref{history:cut} cost no observations and impose
no changes on the physical matrix.

\begin{assumption}[Protection input]\label{history:protect}
At \(s=\theta_j\), before the ordinary sweep, the newly introduced
positions requiring obstacles are covered by groups of size at most
\(\ct s^{-1.185}\). Different groups are at mutual maximum coordinate
distance at least \(c s^{-20d^2}\), with the weaker \(c s^{-20}\)
allowed at the first protection. The groups include every site
installed in the operation, including the auxiliary installations
and all sites in any restored passive block, as in
\eqref{admit:groups}. A site frozen with its former damping needs
no new obstacle if \eqref{cut:damping} still holds there and it
is treated as uninstalled in the cut.
For the exact kernels before and after the operation assume
\begin{equation}\label{history:reset}
  \|P^+ -\Pi_{J^+}P^-\Pi_{J^+}\|\le \ct s^{.0775},
       \qquad J^+\subseteq J^- .
\end{equation}
At a scheduled scale with no physical operation the groups are empty
and the change can be zero. Only the incoming and outgoing exact states
are used here. If an additional intermediate exact state needs the
cut estimate, the same bound from \(P^-\) to that state and the same
cover for the positions introduced so far suffice.
\end{assumption}

For instance groups supported within distance \(s^{-11d^2}\) of
different cores at mutual distance \(c_0 s^{-20d^2}\) satisfy this
separation, since the two enlargements cost at most \(2s^{-11d^2}\).
At the first time the analogous assertion uses enlargements
\(o(s^{-20})\). There is no restriction on the internal diameter of
a group. Count all the groups at this time together, even if several
substeps are used in preparing them.

\begin{lemma}\label{history:birth}
Under Assumptions~\ref{history:positive} and
\ref{history:protect}, at \(s=\theta_j\) let \(\mathcal W_j^0\)
be the enlargement in \eqref{lift:enlargement} of the union of
the new groups. Take \(L^-=\lceil s^{-3}\rceil\) at \(j=1\)
and \(L^-=R(s)\)
later. Then
\begin{align}
  \sup_x|\mathcal W_j^0\cap Q_{4L^-+4\ell_j}(x)|
                 &\le s^{-1.186},\label{history:newcount}\\
  \|P^-\Pi_{\mathcal E_j(\mathcal W_j^0)}\|
                 &\le \ct s^{.125}.\label{history:newmass}
\end{align}
\end{lemma}

\begin{proof}
We apply \eqref{lift:protection}. The testing cube enlarged by
\(\rho_j+H_{\rm hist}\) has diameter
at most \(8L^-+8\ell_j+2(\rho_j+H_{\rm hist})\), which is
\(O(s^{-3})=o(s^{-20})\) at the first protection and
\(O(s^{-10d^2})=o(s^{-20d^2})\) at later ones. Thus it meets at
most one group. Lemma~\ref{lift:volume} gives
\[
 |\mathcal W_j^0\cap Q_{4L^-+4\ell_j}(x)|
 \le \ct s^{-1.185}s^{-.0005}
 =\ct s^{-1.1855}\le s^{-1.186}.
\]
For \(\Omega=Q_{L^-}(x)\),
\(\Omega^{+4\ell_j}\subseteq Q_{4L^-+4\ell_j}(x)\), so
\(v=|\mathcal W_j^0\cap\Omega^{+4\ell_j}|\le s^{-1.186}
\le \nu_j\). For the envelope \(D=\mathcal E_j(\mathcal W_j^0)\),
\eqref{history:size} gives
\[
 |D\cap Q_{L^-}(x)|
 \le k\ell_{j-1}^d\big(v+201v^{200/199}\big)\le s^{-1.25}.
\]
To pass from the count to an operator norm, put
\((P_0)_{iy}=P^-_{iy}\ind_{\{d_\infty(i,y)\le L^-\}}\).
Symmetry and \eqref{history:row} give \(\|P^--P_0\|\le s^2\).
Cauchy--Schwarz on each truncated row yields
\[
 \begin{aligned}
 \|\Pi_D P_0 f\|^2
 &\le \ct s^{3/2}\sum_{i\in D}\sum_{y\in Q_{L^-}(i)}|f_y|^2\\
 &=\ct s^{3/2}\sum_y |f_y|^2|D\cap Q_{L^-}(y)|
 \le\ct s^{1/4}\|f\|^2 .
 \end{aligned}
\]
Consequently
\(\|P^-\Pi_D\|\le\|\Pi_D P_0\|+s^2\le\ct s^{1/8}\).
Only the incoming range \(L^-\) enters \eqref{history:newmass}.
\end{proof}

\subsection{Ordinary hits and the growing neighborhoods}

At \(T=T_n\) a hit at an active center \(\alpha\) proposes the group
\(S_\alpha\) of \eqref{ordinary:group}, with
\begin{equation}\label{history:star}
  S_\alpha\subseteq \{\alpha\}\cup H_0(\alpha)\cup B_{40}(\alpha)\cup Q_{r_T}(\alpha),
    \qquad r_T=\left\lfloor\frac{T^{-\beta/d}-1}{2}\right\rfloor .
\end{equation}
There is at most one such proposal for each \(\alpha,n\).
It requires the time mark \((\alpha,n)\). A query at a pending site
advances its information only. A hit in such a query can require pure
freezing of additional sites. Those sites are charged to protection
if and when installed by protection. A mark learned early in a
protection trial is covered by the same rule for that trial. No such
known mark is counted as a fresh ordinary hit.

Two inclusion estimates will be used. For a fixed set \(F\) of
distinct labels at candidate sites, \eqref{marks:raw} gives
\[
 \PP(F\subseteq\mathfrak D_{\rm raw}\mid S)=
 \ind_{\{\text{the sites of }F\text{ are distinct}\}}
            \prod_{(i,l)\in F}\frac{\mathfrak w_l}{1+z_0}
 \le \prod_{(i,l)\in F}\mathfrak w_l.
\]
This bound also holds after averaging over \(S\), with zero
probability if a required site is absent. For a set of labels
fixed by the history at the start of a layer, let \(\Gamma\) be
the residual graph, \(Z(\Gamma)\) its partition sum and
\(N_\Gamma[F]\) the union of \(F\) and its neighbors. By
Lemma~\ref{marks:graph}, for \(F\) independent in \(\Gamma\),
\[
 \PP(F\subseteq\mathfrak D_{\rm rem}\mid\mathscr H_{\rm beg})
 =\Big(\prod_{(i,l)\in F}\mathfrak w_l\Big)
      \frac{Z(\Gamma\setminus N_\Gamma[F])}{Z(\Gamma)}
 \le \prod_{(i,l)\in F}\mathfrak w_l ,
\]
where \(\mathfrak D_{\rm rem}\) is the unresolved occupied set.
The probability is zero for any incompatible or unavailable
labels. The first estimate applies to whole intervals of layers,
the second to row weights chosen at a layer's start.

Apply the following decisions together with any other physical
admission tests. For a batch of proposals use a fixed order, checking
the enlarged union including the proposals already approved in the
batch. On refusal of a hit the temporary update still takes place.
The group exits to the pending set without the proposed permanent
installation. Only approved installations consume the budgets below.
This convention allows other tests to refuse proposals as well.

\paragraph{The second sparse class up to time \(\theta_2\).}
For \(T>\theta_2\) one has \(r_T=0\), since
\[
  (\beta/d)\log(1/\theta_2)\le 2 A_1 d^{-97}\log d=o(1).
\]
During this interval extend the retained short list \(D'\) of
\eqref{early:counts} by all ordinary installations. Keep its count
at most \(c_0d^{470}\) in each \(B_{R_D+2}\), with \(c_0=1/10\).
Refuse an addition that violates this cap. This count uses the
anchor once and counts residual passive items by all their sites.
Including opposite leaves for \eqref{peel:counts} costs at most
a factor of two in \(B_{R_D}\). This gives the required bound
\(d^{1000}\) in \(B_{2r_{\rm cut}}\) for the short class
\(\mathscr D\) of \eqref{cut:counts}, by \eqref{peel:radii}.
The separate count in Corollary~\ref{admit:earlyextra} for
ordinary additions since the first protection, including
opposite leaves, is applied and charged separately. Neither
count includes protection installations, which have their own
groups. At \(T\le\theta_2\) make no new ordinary charges to the
short class. Record the entire new group, including its
additional neighbors, in the historical levels instead.

\begin{lemma}[Cumulative early count]\label{history:short}
Suppose the retained initial short list meets the cap and is covered by
\(\widehat{\mathscr D}_{\rm init}\cup\mathscr D_{\rm list}\)
of Section~\ref{marks:counting}. This coverage follows from
\eqref{screen:prelist} and
\(\mathscr R_0\subset P_{\rm small}\subset\widehat{\mathscr D}_{\rm init}\).
Use the screening lists there
and all ordinary hit lists through \(T>\theta_2\), including
rejected proposals. Assume the residual law is preserved and no
additional edges are inserted after screening.
For \(u\) prescribed centers \(x_i\) whose \(B_{R_D+2}(x_i)\)
are disjoint, the probability that every \(B_{R_D+2}(x_i)\)
would exceed its cap on the full lists is at most
\(\exp(-ud^{65})\). The same bound holds for refusals caused
by all these balls at possibly different times in the interval.
\end{lemma}

\begin{proof}
Write \(G_i=B_{R_D+2}(x_i)\) and
\(D_{\rm list}=\widehat{\mathscr D}_{\rm init}\cup\mathscr D_{\rm list}\).
Lemma~\ref{marks:cost}, including the extension there to ordinary
slots interspersed with protection queries, gives
\begin{equation}\label{history:startup-rate}
 \PP\left(\ |G_i\cap D_{\rm list}|>
               c_0d^{470}\ \text{for every }i
               \,\middle|\, S\right)\le \mathrm{e}^{-u d^{65}} .
\end{equation}
Here \(R_D+2<10^{12}\) and the ordinary radius is zero throughout
the interval. In particular no law conditional on acceptance
is used. The preliminary raw conflicts and known passive
reversals are covered by \(\widehat{\mathscr D}_{\rm init}\).
Since \(S_\alpha\subseteq F_n(\alpha)\) by \eqref{marks:recipients}
and \eqref{ordinary:group}, the short list through the first
refused group in each \(G_i\) is contained in \(D_{\rm list}\).
Writing \(\mathcal R_i\) for refusal caused by this ball gives
\[
 \PP\left(\bigcap_i\mathcal R_i\right)
 \le \E\left[\PP\left(
   \bigcap_i\{|G_i\cap D_{\rm list}|>c_0d^{470}\}
                          \,\middle|\,S\right)\right]
 \le \mathrm e^{-u d^{65}} .
\]
The inclusions are pathwise even if the first refusals occur in
different layers.
\end{proof}

\paragraph{The later geometric decision.}
Fix \(j\ge2\) and the entire interval
\(\theta_{j+1}<T\le\theta_j\). Write \(s=\theta_{j-1}\),
\(\ell=\ell_{j-1}\). Throughout this interval charge approved groups
to \(\mathcal W_{j-1}\), initially equal to \(\mathcal W_{j-1}^0\).
This is the only interval of ordinary additions to that level.
Write
\[
  E_\alpha^{\mathrm{geo}}=
       B_{H_{\rm hist}}\big(Q_{\rho_{j-1}}(S_\alpha)\big),
  \qquad D_\alpha=\bigcup\{C:C\text{ is an aligned }\ell\text{-box},\
                   d_\infty(C,C(\alpha))\le1\}.
\]
Here \(C(\alpha)\) is the aligned box containing \(\alpha\), so the union
includes the box itself and all its neighbors, including diagonal ones. Then
\begin{align}
 |E_\alpha^{\mathrm{geo}}|&\le s^{-.001},&
 E_\alpha^{\mathrm{geo}}&\subset Q_{\ell/2}(\alpha),\label{history:volume}\\
 |D_\alpha|,\ \sup_y\#\{\alpha:y\in D_\alpha\}&\le(3\ell)^d,&
 (22\ell)^d&\le\theta_j^{-.01}\le T^{-.01}.\label{history:valency}
\end{align}
Indeed \eqref{ordinary:group}, \eqref{marks:geometry} and
\eqref{marks:table} give a list of at most
\(\ct d^{401}+T^{-\beta}\) sites in
\(Q_{T_0^{-3}+2+r_T}(\alpha)\). Apply Lemma~\ref{lift:volume}
at level \(j-1\). The same volume estimate allows the opposite
leaf to be included with each trimer anchor when needed, since
this doubles the list and increases the radius by at most two.
In detail the enlarged volume is at most
\[
  2s^{-.0005}(\ct d^{401}+s^{-2d^{-92}})\le s^{-.001},
 \qquad
 \log(1/T)\le 2d^8\log(1/s).
\]
The extra two units in radius are \(o(\ell)\). If these leaves
are recorded, use the augmented list in the definition of
\(E_\alpha^{\mathrm{geo}}\) only. No extra clock is queried.
There are \(3^d\) neighboring boxes including the box itself.
The relation on boxes is symmetric, so it gives the same
\((3\ell)^d\) bound for each multiplicity in
\eqref{history:valency}. For the remaining estimates use
\(\ell\le 2s^{-2}\) and the scale recursion to get
\[
 (22\ell)^d\le(44s^{-2})^d\le s^{-3d}
 \le s^{-.01d^4}\le\theta_j^{-.01},\qquad
 \log(1/T)\le\log(1/\theta_{j+1})\le 2d^4\log(1/\theta_j).
\]

On approval add \(E_\alpha^{\mathrm{geo}}\) to \(\mathcal W_{j-1}\).
Proposition~\ref{history:cut} and \eqref{history:volume} show that
the new part of \(\mathcal X_{\mathrm{hist}}\) is contained in \(D_\alpha\).
Indeed all aligned boxes meeting the addition are in \(D_\alpha\).
The locality statement of Proposition~\ref{history:cut} applies
even when certificates on other levels are recomputed. The larger
set \(D_\alpha\) serves only to estimate norms.

\paragraph{Capacity over the interval.}
In every aligned \(\ell\)-box \(C\) keep the count of approved centers
in \(C^{+10\ell}\) at most
\(h=\lfloor s^{-1.18}\rfloor\), rejecting a proposal which would
violate this. For any \(x\), each new obstacle in \(Q_{4\ell}(x)\)
arises from a center counted for the box containing \(x\).
Thus, by \eqref{history:newcount} and \eqref{history:volume},
\begin{equation}\label{history:latecount}
  |\mathcal W_{j-1}\cap Q_{4\ell}(x)|
            \le s^{-1.186}+h s^{-.001}\le s^{-1.19}.
\end{equation}
For \(u\) prescribed boxes with disjoint enlargements \(C^{+10\ell}\),
the probability that each causes a refusal at some time in this
interval is bounded by
\begin{equation}\label{history:capacity-tail}
   (\mathrm{e} \ct_q \theta_j^{.99}/h)^{u h}
             \le\theta_j^{.4 u h}\le T^{100 d^{24}u}
     \qquad (\theta_{j+1}<T\le\theta_j).
\end{equation}
For the \(i\)-th prescribed box \(C_i\), let \(\mathscr M_i\)
consist of all labels in \(C_i^{+10\ell}\) at times with
\(\theta_{j+1}<T_n\le\theta_j\), \(n<m\). A refusal requires at
least \(h\) distinct raw marks there even before counting the
refused hit. The telescoping identity in \eqref{marks:weights}
gives
\[
 V_i:=\sum_{(\alpha,n)\in\mathscr M_i}\mathfrak w_n
 \le \ct_q(22\ell)^d\theta_j\le\ct_q\theta_j^{.99}.
\]
The lists of possible labels are disjoint. Write \(\mathcal R_i\)
for a refusal caused by \(C_i\) during this interval. The joint
inclusion bound on the original clocks gives
\[
 \begin{aligned}
 \PP\Big(\bigcap_{i=1}^u\mathcal R_i\Big)
 &\le\prod_{i=1}^u
       \left(\sum_{\substack{F_i\subseteq\mathscr M_i\\|F_i|=h}}
          \prod_{(\alpha,n)\in F_i}\mathfrak w_n\right)\\
 &\le\prod_{i=1}^u \frac{V_i^h}{h!}
 \le\left(\frac{\mathrm e\ct_q\theta_j^{.99}}h\right)^{uh}
 \le \theta_j^{.4uh}.
 \end{aligned}
\]
Each distinct \(h\)-set appears \(h!\) times in the power
\(V_i^h\). For the last comparison in \eqref{history:capacity-tail}
use
\[
 .4h\log(1/\theta_j)\ge .2 h d^{-4}\log(1/T)
       \ge100d^{24}\log(1/T),
\]
where \(h/d^{28}\to\infty\) uniformly for \(s\le\theta_1\).

\paragraph{Row mass within one ordinary layer.}
Use \(\mathsf A_T\) from \eqref{history:virtual}, fixed after any protection
at \(T\) and before the first ordinary answer at this layer.
Define nonnegative charges
\[
    z_{x\alpha}=\sum_{y\in D_\alpha}(\mathsf A_T)_{xy}.
\]
Equations \eqref{history:rows} and \eqref{history:valency} give
\begin{equation}\label{history:charge}
    z_{x\alpha}\le \ct_q T^{.745},\qquad
    \sup_x\sum_\alpha z_{x\alpha}\le \ct_q T^{-.01}.
\end{equation}
Indeed, by Cauchy--Schwarz and then by reversing the sums,
\begin{align*}
 z_{x\alpha}&\le |D_\alpha|^{1/2}\|\mathsf A_T e_x\|
          \le\ct_q T^{-.005+3/4},\\
 \sum_\alpha z_{x\alpha}&\le\sum_y (\mathsf A_T)_{xy}\#\{\alpha:y\in D_\alpha\}
             \le\ct_q T^{-.01}.
\end{align*}
For every row \(x\) keep the sum of these charges
from approved centers in \(Q_{2R_\Gamma(T)}(x)\) at most \(T^{.1}\).
Reset only these row counters at the start of each layer. Reject any
proposal which would exceed a limit. Let \(\mathfrak D_T^{\mathrm{box}}\) be the union of
\(D_\alpha\) for all approved centers in this layer or any prefix of it.
Since \(D_\alpha\subseteq Q_{2\ell}(\alpha)\) and
\(2\ell<R_\Gamma(T)\), the omitted centers satisfy
\[
 \begin{aligned}
 \sum_{\alpha\notin Q_{2R_\Gamma(T)}(x)} z_{x\alpha}
 &\le\sum_{y\notin Q_{R_\Gamma(T)}(x)}
         (\mathsf A_T)_{xy}\#\{\alpha:y\in D_\alpha\}\\
 &\le\ct_q T^{2-.01}
 \end{aligned}
\]
by \eqref{history:tail} and \eqref{history:valency}. Thus, for
\(B=\mathsf A_T\Pi_{\mathfrak D_T^{\mathrm{box}}}\),
\[
 \sup_x\sum_y B_{xy}\le T^{.1}+\ct_q T^{1.99}\le2T^{.1},
 \qquad
 \sup_y\sum_x B_{xy}\le\ct_q
\]
by symmetry of \(\mathsf A_T\). The Schur test gives
\begin{equation}\label{history:late-mass}
 \|\mathsf A_T\Pi_{\mathfrak D_T^{\mathrm{box}}}\|
 \le (2\ct_q T^{.1})^{1/2}\le\ct'_q T^{.05}.
\end{equation}

For \(u\) prescribed rows at mutual distances \(>4R_\Gamma(T)\), the
conditional probability at the start of the layer that each of
them causes a refusal is at most
\begin{equation}\label{history:row-tail}
                         \exp(-c_q u T^{-.4}) .
\end{equation}
Indeed put \(b_\alpha=\sum_x \ind_{\{\alpha\in Q_{2R_\Gamma(T)}(x)\}}z_{x\alpha}\)
over these rows. At most one summand is nonzero. Let \(I_\alpha\)
indicate presence of the mark \((\alpha,n)\) among the layer's unresolved
marks, with zero for unavailable marks. The \(b_\alpha\) are
measurable before the first slot selection of this layer. For
\(\zeta\ge0\) all \(a_\alpha=\mathrm e^{\zeta b_\alpha}-1\) are
nonnegative, so the residual inclusion bound gives
\[
 \begin{aligned}
 \E_{\mathrm{beg}}\exp\left(\zeta\sum_\alpha b_\alpha I_\alpha\right)
 &=\E_{\mathrm{beg}}\prod_\alpha(1+a_\alpha I_\alpha)\\
 &=\sum_F\left(\prod_{\alpha\in F}a_\alpha\right)
         \PP_{\mathrm{beg}}(I_\alpha=1\;\text{for all }\alpha\in F)\\
 &\le\sum_F\prod_{\alpha\in F}(a_\alpha\mathfrak w_n)
  =\prod_\alpha(1+a_\alpha\mathfrak w_n).
 \end{aligned}
\]
Here \(F\) ranges over all subsets of possible centers.
Choose \(\zeta=T^{-1/2}\).
By \eqref{history:charge}, \(\max_\alpha\zeta b_\alpha\le\ct_q T^{.245}\).
Using \(\mathrm{e}^v-1\le 2v\) on \(0\le v\le1\) and
\(\sum_\alpha b_\alpha\le\ct_q u T^{-.01}\) bounds the log moment by
\[
  \sum_\alpha\mathfrak w_n(\mathrm{e}^{\zeta b_\alpha}-1)
  \le 2\zeta\mathfrak w_n\sum_\alpha b_\alpha\le 2\ct_q\zeta uT^{.99}.
\]
Each refusing row has a sum over all its original hits exceeding
\(T^{.1}\), since these include the rejected hit and all the
previously accepted ones. Thus the logarithm of the joint refusal probability is at most
\[
 -\zeta u T^{.1}+2\ct_q\zeta uT^{.99}
     \le-\tfrac12uT^{-.4}
\]
by Markov's inequality. This gives
\eqref{history:row-tail}. In particular no independence of the
approval decisions, or knowledge of the future approved set at the
start of the layer, is required.

\subsection{Historical bounds and locations of the alarms}

\begin{theorem}[History input for the active cut]\label{history:certificate}
Use Assumptions~\ref{history:positive} and \ref{history:protect}.
Keep the two thin classes within their own limits. Require that all
positions needing historical obstacles be covered by the protection
groups and the approved ordinary proposals from \(\theta_2\) onward.
In particular, sites frozen with unchanged physical diagonal must
either qualify as uninstalled sites in the cut argument or be included
in the stated exceptional sets. Impose the capacity and row decisions
above. From the first protection onward assume the ordinary batches
use \eqref{history:temporary-input} with the entrywise nonnegative
extension in \eqref{ordinary:X}, so \eqref{history:survive} holds.
Require \eqref{history:trial1} and the signed test
\eqref{history:test}, with pure freezing on alarms.

Then at every checked exact state under consideration, the set
\(\mathcal W\supset B_{5R+40}(H_{\mathrm{exc}})\) from
\eqref{lift:enlargement} satisfies \eqref{history:count}, and
\(\mathcal X_{\mathrm{hist}}\supset\mathcal W\) of
Proposition~\ref{history:cut} satisfies
\begin{equation}\label{history:mass}
      \|\Pi_{\mathcal X_{\mathrm{hist}}}P\|\le \ct_q\theta_1^{.04}
                                  \le \ct_q T_0^{.04}.
\end{equation}
Equation \eqref{history:boundary} holds for every current
graph obeying the hypotheses in Section~\ref{sec:cut} and every
\(F_0\subseteq J\cap Y\) with \(|F_0|\le T^{-4}\), using this same
\(\mathcal X_{\mathrm{hist}}\). This gives
Assumption~\ref{cut:history}. Before the first protection the historical
sets are empty and no signed history test is required.
\end{theorem}

\begin{proof}
Start each reached level with \(\mathcal W_j^0\) from
Lemma~\ref{history:birth}. Add the approved \(E_\alpha^{\mathrm{geo}}\) to
that level only in its assigned interval. Equations
\eqref{history:newcount} and \eqref{history:latecount} give
\eqref{history:count} at every prefix. The cut and the locality of
each new geometric contribution follow from
Proposition~\ref{history:cut}. Recomputing the graph certificates
does not require adding any further positions.

For transport, write \(D^-\) and \(D^+\) for the sets
\(\mathcal X_{\mathrm{hist}}\) immediately before and after
a protection at \(s=\theta_j\).
Proposition~\ref{history:cut} gives
\(D^+\setminus D^-\subseteq \mathcal E_j(\mathcal W_j^0)\).
The projections \(F=\Pi_{J^+}\) and \(\Pi_{D^+}\) commute.
With \(R_+=P^+-FP^-F\), \eqref{history:reset} and
\eqref{history:newmass} imply
\[
 \begin{aligned}
 \|P^+\Pi_{D^+}\|
 &=\|FP^-\Pi_{D^+}F+R_+\Pi_{D^+}\|\\
 &\le \|P^-\Pi_{D^-}\|+\|P^-\Pi_{D^+\setminus D^-}\|
                    +\ct s^{.0775}\\
 &\le \|P^-\Pi_{D^-}\|+\ct s^{.125}+\ct s^{.0775}.
 \end{aligned}
\]
The same bound holds for the additional exact states specified in
Assumption~\ref{history:protect}, always comparing with the same
incoming state.

In an ordinary layer let \(D_{\mathrm{old}}\) be the union at the start
and \(D_b\) the union at a prefix. The inclusion
\(D_b\subseteq D_{\mathrm{old}}\cup \mathfrak D_T^{\mathrm{box}}\) uses only the new parent boxes.
Use \(\mathfrak D_T^{\mathrm{box}}=\varnothing\) if
\(T>\theta_2\). By Proposition~\ref{history:transport},
\eqref{history:one} and \eqref{history:late-mass},
\begin{align}
  \|\mathsf A_b\Pi_{D_b}\|
    &\le \|\mathsf A_T\Pi_{D_{\mathrm{old}}}\|+\|\mathsf A_T\Pi_{\mathfrak D_T^{\mathrm{box}}}\|+\ct_q T^{1/24}
          \notag\\
    &\le \|P_{\mathrm{beg}}\Pi_{D_{\mathrm{old}}}\|
                         +\ct_q (T^{.05}+T^{1/24}).\label{history:across}
\end{align}
All these bounds are simultaneous in the projected sets on the given
path. A set chosen after observing the layer can be used in the
deterministic inequality. At the end of the layer \(\mathsf A_b=P_{\mathrm{end}}\).
Writing \(n_1\) for the index with \(T_{n_1}=\theta_1\), the
total increase of the endpoint norms, starting at zero, is at most
\[
 \begin{aligned}
 \ct_q\sum_{n\ge n_1}
        (T_n^{.0775}+T_n^{.05}+T_n^{1/24})
 &=\ct_q\sum_{a\in\{.0775,.05,1/24\}}\frac{\theta_1^a}{1-q^a}\\
 &\le \ct'_q\theta_1^{1/24}.
 \end{aligned}
\]
Here \(s^{.125}\le s^{.0775}\), and all scheduled protections
are included among the \(T_n\). At an intermediate state, use
\eqref{history:rows} only after \eqref{history:across} to obtain
\[
 \|\Pi_{D_b}P_b\|=\|P_b\Pi_{D_b}\|
 \le q^{-1}\|\mathsf A_b\Pi_{D_b}\|
 \le\ct_q\theta_1^{1/24}\le \ct_q\theta_1^{.04}.
\]
This proves \eqref{history:mass}. No factor \(q^{-1}\) enters
the recurrence between layers.
\end{proof}

\begin{corollary}[Joint charge for prescribed locations]
\label{history:joint}
Assume the observation law above, Assumption~\ref{history:positive}
at the start of each layer with a row decision, the hypotheses of
Lemma~\ref{history:short} including \eqref{history:startup-rate},
and those of Lemma~\ref{history:alarms} whenever the signed
history test is in use. In a prescribed sweep with starting
value \(T\) mark
the sites frozen by any of the following decisions in this section.
\begin{enumerate}[label=(\roman*)]
 \item Refusal by the dynamic thin cap for \(T>\theta_2\).
 \item Refusal by a parent capacity or a row charge for \(T\le\theta_2\).
 \item Freezing in a cube at a signed history alarm for \(T\le\theta_1\).
\end{enumerate}
For any \(u\) prescribed sites at pairwise maximum coordinate
distances \(>T^{-100d^2}\), the probability that every site has
a marked site within \(T^{-50d^2}\) is at most
\begin{equation}\label{history:joint-bound}
                            T^{d^{24}u}.
\end{equation}
This is an unconditional estimate at one scale. Histories on which
the sweep is never reached contribute no event. In this stopped
interpretation all one-step inputs are required only up to the stopping
rules enforcing them.
\end{corollary}

\begin{proof}
Use four types of witnesses, separating the two decisions in (ii).
In (i) the center of a refusing \(B_{R_D+2}\) lies within
\(R_D+2T_0^{-3}+100\) of each affected site in maximum
distance by \eqref{history:star}. In (ii) any affected
site is within \(R(T)\) of its center. The refusing parent
box is within \(11\ell\) of that center and the refusing row is
within \(2R_\Gamma(T)\). For (iii) the whole affected cube has side \(L_2\).
Thus one may enumerate a lattice location, using a fixed corner for
each box or cube, within \(2T^{-50d^2}\) of each prescribed site.
Per type and site there are at most
\((1+4T^{-50d^2})^d\le T^{-51d^3}\) choices. Any two selected
locations are at distance at least
\(T^{-100d^2}-4T^{-50d^2}\ge T^{-100d^2}/2\).
This exceeds \(100K(T)+2L(T)\), \(4R_\Gamma(T)\),
\(22\ell\) when applicable, and \(2(R_D+2)\). Thus the
corresponding signed-test cubes are at distance at least
\(100K(T)\), and the prescribed witnesses of every other
type satisfy the separations required for their joint bounds.

If type (i) has \(v\) prescribed witnesses, its probability is at
most \(\mathrm{e}^{-v d^{65}}\) by Lemma~\ref{history:short}. Since
\(d^{24}\log(1/\theta_2)\le2A_1d^{28}\log d\), this is at most
\(T^{100d^{24}v}\) in its range, since
\(200A_1d^{28}\log d=o(d^{65})\).
Equation \eqref{history:capacity-tail} gives the same bound for
the capacity witnesses. For \eqref{history:row-tail} and
\eqref{history:matrix-tail} use
\[
 d^{24}T^{1/120}\log(1/T)
 \le A d^{24-A/120}\log d=o_d(1),\qquad T\le d^{-A}.
\]
Use the most frequent type in each list, with \(v\ge u/4\).
No product across types is required. The union bound is
\[
   (4T^{-51d^3})^u T^{25d^{24}u}
   \le T^{(25d^{24}-51d^3-1)u}\le T^{d^{24}u}. \qedhere
\]
\end{proof}

The same witness calculation for a sweep recorded at arrival \(qT\)
permits the radii \((qT)^{-50d^2}\) and \((qT)^{-100d^2}\), and
the bound \((qT)^{d^{24}u}\). Indeed the enumeration now costs at
most \((4(qT)^{-\ct d^3})^u\), and
\(\log(1/(qT))\le 2\log(1/T)\). Before the first protection,
only (i) can occur among these decisions. Its entire early history
can instead be charged at \(\theta_1\), using the cumulative estimate
of Lemma~\ref{history:short} with no union over observation times.
The same enumeration at scale \(\theta_1\) then proves
\eqref{history:joint-bound} at that scale. This joint bound concerns the geometric decisions and the signed
test described in this section.

\section{Comparison over several layers and three-step returns}
\label{sec:windows}

The fourth-power increment in Proposition~\ref{update:scalars}
requires a return bound \eqref{update:return} on the state
\emph{before} the slots are selected. The current column bound
alone would give at best a constant. We obtain a positive power of
the variance by comparing the current row with the spectral
subspaces of a kernel at an earlier deterministic time.
The two kernels are evaluated at a common variance, that of the
end of the target layer. The reference kernel stays fixed across
intervening layers, while the comparison in \eqref{history:virtual}
starts afresh in each layer.
The comparison changes no physical report.

Throughout this section and the next, the phase gap at checked
states is \(g_{\mathrm{ph}}=d^{-.05}\). The inverse estimate uses
\(L_g=C_*d^4\log(2/t)\), with \(C_*\) chosen for all gaps down
to \(g_{\mathrm{ph}}/4\). Here \(t\) is the variance at the start
of an ordinary layer, \(\tau\) is the variance at the end of the
target layer and \(p_\circ\) bounds a slot selection probability.
All estimates up to the last state satisfying their hypotheses
are uniform in the terminal index, period and finite contrast.

\subsection{The comparison interval and its initial data}

Use the grid in \eqref{marks:grid}. The comparisons also hold
for any fixed \(1/2<q<1\) under the same inputs. Let \(t\)
denote the initial variance of a generic layer, \(T\) that of the target
layer, and \(\tau=qT\). Throughout a layer \(t_i\in\{t,qt\}\)
on \(J\). The active sets decrease, with \(t_i=t\) at the start
and \(t_i=qt\) on all survivors at the end. At exact states the
kernels are those of \eqref{algebra:kernels}. At coherence
\(v_i=\sqrt{M_i}\asymp1\) satisfies \(Pv\le v\).
More generally we use this inequality for any \(v\asymp1\).
Since \(|\mathcal P_{ij}|=P_{ij}\), symmetry and the weighted
Schur test give
\[
 \sum_j P_{ij}\le\frac{(Pv)_i}{\min_j v_j}
       \le\frac{v_i}{\min_j v_j},\qquad
 \|\mathcal P\|\le\|P\|
 \le\max_i \frac{(Pv)_i}{v_i}\le1 .
\]
Let \(W^0\) be
the restriction of \(W\) to \(J_{\mathrm{in}}\) in
Theorem~\ref{bridge:final}, and denote the corresponding kernels
by \(P_{\mathrm{init}}\) and \(\mathcal P_{\mathrm{init}}\).

\paragraph{Scale hierarchy guide.}
The comparison window runs from the start of the layer of
variance \(S\) to the end of the target layer, where
\begin{equation}\label{windows:clock}
 S=
 \begin{cases}
  \min\{T_i:T_i\ge\tau^{49/50}\}, & T_0\ge\tau^{49/50},\\
  T_0, &T_0<\tau^{49/50}.
 \end{cases}
\end{equation}
Call these the late and early cases, respectively.
Since \(\tau^{49/50}/T=q\tau^{-1/50}>1\), in the late case
the minimum is attained strictly before the target layer.
Start the comparison at
the exact state with all \(t_i=S\), after any protection at
that boundary. Write \(P_{\mathrm{beg}}\) for its kernel on
\(J_{\mathrm{beg}}\). The comparison includes every subsequent
protection within the window. For \(S=T_0\) it starts at
\(P_{\mathrm{init}}\) or a principal compression thereof.

Let
\[
               r=\tau/S,\qquad w_i=\tau/t_i .
\]
We have throughout
\begin{equation}\label{windows:range}
 \begin{gathered}
 \tau\le t\le S\le q^{-1}\tau^{49/50}\le q^{-1}\tau^{31/32},\\
 q\tau^{1/16}\le q\tau^{1/50}\le r\le \tau/t\le w_i
                  \le\min\{1,\tau/(qt)\}.
 \end{gathered}
\end{equation}
Indeed \(S=T_0<\tau^{49/50}\) in the early case. In the late
case, the next grid value after \(S\) is smaller than the cutoff.
Hence
\[
 qS<\tau^{49/50}\le S,\qquad
 q\tau^{1/50}<\tau/S\le\tau^{1/50}.
\]
The lower bound \(q\tau^{1/50}\le r\) holds in both cases.
The remaining inequalities in \eqref{windows:range} follow from
\(\max\{qt,\tau\}\le t_i\le t\), with \(t\) the current clock
at a boundary. On the target layer \(w_i\in[q,1]\).
Only sites still at \(t_i=t\ge \tau/q\) can receive an ordinary
update. Thus \(w_i=\tau/t\le q\) at such a site, so that even in
the last batch \(w_i/q\le1\) after selection. We retain the
weaker exponents \(31/32\) and \(1/16\) for estimates that do
not require the exact length of the window.

At the beginning of a window and immediately before a protection
assume the normalized Nash inequality
\begin{equation}\label{windows:nash}
 \|f\|_2^2\le \ct_R t^4\|f\|_1^2+
       \ct_R t^{-1/2000}\langle f,(I-P)f\rangle,\qquad f\in\C^J .
\end{equation}
To derive this from Theorem~\ref{cut:nash}, extend
\(g=M_J^{-1/2}f\) by zero. Equation \eqref{cut:conjugate} and
the degree bounds give
\[
 \mathscr E(g)=\langle f,(I-P)f\rangle,\qquad
 \|f\|_2^2\le(\max_i M_i)\|g\|_2^2,\qquad
 \|g\|_1\le(\min_i M_i)^{-1/2}\|f\|_1.
\]
Substitution in \eqref{cut:nashbound} yields \eqref{windows:nash}.
Every principal compression satisfies the same inequality by
zero extension. At the initial state \eqref{bridge:finalbounds}
gives
\begin{equation}\label{windows:start}
 \sup_j\|P_{\mathrm{init}}e_j\|_2
   = T_0\sup_j\left(\sum_i |W^0_{ij}|^4\right)^{1/2}
   \le\ct T_0 d^{-.60/2}\le\ct T_0^{5/6}.
\end{equation}

\begin{lemma}\label{windows:filter}
Assume \eqref{windows:nash} at the beginning of a window
starting at \(t\). Let \(P_0\) denote the kernel there or
a principal compression. For the spectral projection
\(\Pi_{\mathrm{low}}=\ind_{[0,t^{1/1000}]}(I-P_0)\),
\begin{equation}\label{windows:small}
            \sup_i(\Pi_{\mathrm{low}})_{ii}\le \ct_R t^4 .
\end{equation}
\end{lemma}

\begin{proof}
Let \(L_0=I-P_0\) and \(z=t^{1/1000}\).
The proof of Corollary~\ref{cut:heat} uses only the normalized
Nash bound and the comparison vector \(v\). Both survive
compression. The multiplier inequality
\(\ind_{[0,z]}(x)\le \mathrm e^{1-x/z}\) for \(x\ge0\) gives
\[
 \begin{aligned}
 \|\Pi_{\mathrm{low}}e_i\|_2^2
 &\le \mathrm e\,\langle e_i,\mathrm e^{-L_0/z}e_i\rangle\\
 &\le \ct_R\big(t^4+\exp(-c_Rt^{1/2000}/z)\big)
   =\ct_R\big(t^4+\exp(-c_Rt^{-1/2000})\big).
 \end{aligned}
\]
The ratio of the exponential to \(t^4\) tends uniformly to zero
for \(0<t\le d^{-A}\), since with \(R\) fixed
\[
 \inf_{0<t\le d^{-A}}\frac{c_Rt^{-1/2000}}{\log(1/t)}
 =\frac{c_Rd^{A/2000}}{A\log d}\longrightarrow\infty .
\]
\end{proof}

\subsection{One batch on the old active set}

Take the old set, the selection matrix \(Q\), the error \(\mathcal X\)
and the extension \(\widetilde P=\Gamma_Q(P)+\mathcal X\) in
\eqref{history:temporary-input}. For a whole batch condition on
the past before selection. When raw data of earlier separated
lists have also been given, take the trial for the current
unrevealed list only, setting \(Q_{ii}=1\) outside this list
and taking only its own error \(\mathcal X\), as in the local
test of Section~\ref{sec:history}. In both cases
\(p_{\circ}\) bounds the selection probabilities in the trial before
the installation decisions. The restriction \(w_i\le q\) at
selected sites gives \(w\le Q\),
so \(w'=wQ^{-1}\le I\) on the whole old set, including sites
that exit.

\begin{lemma}\label{windows:increments}
Apply the selection probability bound \(p_{\circ}\) to the list still
unrevealed under the current conditioning. Assume the conditional
bounds \eqref{history:trial1}--\eqref{history:trial2} at \(t\),
as supplied by Proposition~\ref{ordinary:matrix}. The old-set
increment
\begin{equation}\label{windows:increment}
       E_b=\Gamma_{w'}(\widetilde P)-\Gamma_w(P)
\end{equation}
is well defined. With \(\epsilon_\tau'=\exp(-c'\tau^{-2/5})\),
it satisfies
\begin{align}
 \|E_b\|&\le \ct r^{-1}t^{1/4}L_g\le \ct\tau^{.16},
                                               \label{windows:jump}\\
 \|\E' E_b\|&\le \ct p_{\circ}\tau^{15/256}+\epsilon_\tau',
                                               \label{windows:mean}\\
 \|\E' E_b^2\|&\le \ct p_{\circ}\tau^{30/256}+\epsilon_\tau'.
                                               \label{windows:second}
\end{align}
These bounds apply also to measurable choices among local trials
satisfying the same hypotheses. For the retained matrix
\(P^+=(\widetilde P)_{J'J'}\), \(J'\subseteq J\), one has
\begin{equation}\label{windows:after}
   \Gamma_{w'|_{J'}}(P^+)
                 \preceq[\Gamma_w(P)+E_b]_{J'J'} .
\end{equation}
\end{lemma}

\begin{proof}
In the conditional law the preselection \(P,w\) are fixed,
the new \(Q\) is random, and \(w\le Q\) for every outcome.
Lemma~\ref{history:temporary} does not require \(\mathcal X\)
to be independent of \(Q\). To check its smallness condition
use \(r\ge q\tau^{1/16}\), \(t\le q^{-1}\tau^{31/32}\) and
\(L_g\le t^{-1/64}\) to obtain
\begin{equation}\label{windows:powers}
 \begin{aligned}
 r^{-1}t^{1/4}L_g&\le \ct\tau^{(31/32)(15/64)-1/16}
                        =\ct\tau^{337/2048}=o_d(1),\\
 r^{-1}t^{1/8}&\le \ct\tau^{(31/32)/8-1/16}
                          =\ct\tau^{15/256},\\
 r^{-2}t^{1/4}&\le \ct\tau^{(31/32)/4-2/16}
                          =\ct\tau^{30/256}.
 \end{aligned}
\end{equation}
In particular \(r^{-1}\|\mathcal X\|\le\ct\tau^{337/2048}\le
1/2\), and
\(\|I-w'\|\,\|\widetilde P\|\le(1-r)(1+r/2)\le1-r/2\).
Insert \eqref{windows:powers} in \eqref{history:general}. Writing
\(\eta=\exp(-c/(2\sqrt t))\), we get
\[
 \begin{aligned}
 \|E_b\|&\le\ct\tau^{337/2048}\le\ct\tau^{.16},\\
 \|\E'E_b\|&\le\ct p_\circ
         (\tau^{15/256}+\tau^{30/256})
             +\ct (r^{-1}\eta+r^{-2}\eta^2),\\
 \|\E'E_b^2\|&\le\ct p_\circ\tau^{30/256}+\ct r^{-2}\eta^2.
 \end{aligned}
\]
Since \(0<r,\eta\le1\), all remainders are bounded by
\[
 \ct r^{-2}\mathrm e^{-c/(2\sqrt t)}
 \le \ct_q \tau^{-1/8}\exp(-c\sqrt q\,\tau^{-31/64}/2)
 \le \epsilon_\tau' .
\]
Indeed \(31/64-2/5=27/320>0\), and the prefactor costs only
\(O_q(\log(2/\tau))\) in the exponent. This proves
\eqref{windows:jump}--\eqref{windows:second}.
Finally \eqref{windows:compress} applies directly to
\(\widetilde P,w'\). On every realization,
\[
 \Gamma_{w'|_{J'}}(P^+)
 \preceq[\Gamma_{w'}(\widetilde P)]_{J'J'}
 =[\Gamma_w(P)+E_b]_{J'J'} ,
\]
including for a set \(J'\) chosen after the observation.
\end{proof}

\subsection{Changes at layer boundaries}

Assume there is at most one protection at each boundary and that
the exact kernels on the two sides of such an operation satisfy
\begin{equation}\label{windows:boundary}
 \|P^+-(P^-)_{J^+J^+}\|+
 \|\Re\mathcal P^+-(\Re\mathcal P^-)_{J^+J^+}\|
 \le \ct_0 t^{.0775}.
\end{equation}
Here \(t\) is the clock at the boundary, \(J^+\) is the retained
set, and the bound includes all groups installed in the operation.
The clocks of retained sites stay unchanged. For each open window
let \(w^+\) be the restriction to \(J^+\). With a fixed
\(\ct_{\mathrm{pr}}\) depending on \(\ct_0,q\), we have
\begin{align}
 \|\Gamma_{w^+}(P^+)-
       \Gamma_{w^+}((P^-)_{J^+J^+})\|
             &\le \ct_{\mathrm{pr}}\tau^{.055}, \label{windows:protection}\\
 \|\Re\mathcal P^+-(\Re\mathcal P^-)_{J^+J^+}\|
             &\le \ct_{\mathrm{pr}} t^{.0775}. \label{windows:phasecost}
\end{align}
Indeed, with \(D=I-w^+\) and \(P_*=(P^-)_{J^+J^+}\),
the inverse difference formula gives
\[
 \Gamma_{w^+}(P^+)-\Gamma_{w^+}(P_*)
  =\sqrt{w^+}(I-P^+D)^{-1}(P^+-P_*)(I-DP_*)^{-1}\sqrt{w^+}.
\]
The outer operators have norm at most \(\sqrt{2/r}\) by
Lemma~\ref{windows:order}. Thus the norm on the left is at most
\[
  2\ct_0 r^{-1}t^{.0775}
   \le \ct_{0,q}\tau^{-1/50+(49/50).0775}
   =\ct_{0,q}\tau^{.05595},
\]
which proves \eqref{windows:protection}. The phase estimate is
already part of \eqref{windows:boundary}.

Start the deterministic allowance \(\delta_{\mathrm{pr}}\)
at zero and add \(\ct_{\mathrm{pr}}\tau^{.055}\) at each
scheduled protection crossed, even if it makes no change.
As \(S,\tau\) belong to the same geometric grid, at most
\(1+\log(S/\tau)/\log(1/q)\) boundaries are encountered. In
particular
\begin{equation}\label{windows:budget}
 \begin{aligned}
 0\le\delta_{\mathrm{pr}}
 &\le \ct_{\mathrm{pr}}\tau^{.055}
          \left(1+\frac{\log(S/\tau)}{\log(1/q)}\right)\\
 &\le \ct_{q,\mathrm{pr}}\tau^{.047}
          \big[\tau^{.008}\log(2/\tau)\big]=o(\tau^{.047}).
 \end{aligned}
\end{equation}
The estimate counts a whole protection as one operation, regardless
of the number of groups at any
one boundary. On the current set define
\begin{equation}\label{windows:test}
 A_0=\Gamma_r(P_{\mathrm{beg}}),\qquad
               H_b=\Gamma_w(P)-(A_0)_{JJ}-\delta_{\mathrm{pr}} I_J .
\end{equation}
At the start \(w_i=r\) for all \(i\), so \(H_{\mathrm{beg}}=0\).
If the current boundary incurs the charge
\(\Delta=\ct_{\mathrm{pr}}\tau^{.055}\), the two order
comparisons used there are
\[
 \begin{aligned}
 \Gamma_{w^+}(P^+)
 &\preceq\Gamma_{w^+}(P_*)+\Delta I_{J^+}
 \preceq [\Gamma_w(P^-)]_{J^+J^+}+\Delta I_{J^+},\\
 H^+&\preceq [\Gamma_w(P^-)- (A_0)_{J^-J^-}]_{J^+J^+}
         +(\Delta-\delta_{\mathrm{pr}}^+)I_{J^+}
      =(H^-)_{J^+J^+}.
 \end{aligned}
\]
The first line is \eqref{windows:protection} followed by
\eqref{windows:compress}, and the second uses
\(\delta_{\mathrm{pr}}^+=\delta_{\mathrm{pr}}^-+\Delta\).
A pure compression gives the same conclusion with \(\Delta=0\).
For the ordinary increment
\eqref{windows:increment}, \eqref{windows:after} gives
\begin{equation}\label{windows:comparison}
                      H_{b+1}\preceq[H_b+E_b]_{J'J'} .
\end{equation}
A change of layer with no physical update changes neither
\(w_i\) nor \(H_b\). Each window retains its own original
matrix \(A_0\), even if some indices of \(J_{\mathrm{beg}}\) have
since been removed.

\paragraph{Cost of an exponential test.}
Take \(s=\tau^{-.049}\). For a cube \(C\) fixed by the prior
information, let \(E_{b,C}\) denote the principal block of an
admissible trial on \(J\cap C\). With zero extension and
\(F=\Pi_{J\cap C}\),
\[
 F E_b^2 F-(F E_b F)^2=F E_b(I-F)E_b F
                =((I-F)E_bF)^*((I-F)E_bF)\succeq0 .
\]
Using \eqref{windows:jump} for the maximum and
\eqref{windows:mean}, \eqref{windows:second} for the moments
in Lemma~\ref{windows:increments} gives
\begin{align}
 s\|E_{b,C}\|&\le \ct\tau^{.111},\nonumber\\
 s\|\E' E_{b,C}\|+s^2\|\E'(E_{b,C})^2\|
 &\le \ct p_{\circ}\big(\tau^{15/256-.049}
                +\tau^{30/256-.098}\big)+e^{-c''\tau^{-2/5}}.
 \label{windows:tracecost}
\end{align}
The two powers in the second line are \(.00959375\) and
\(.0191875\). Lemma~\ref{local:schedule} gives
\[
 \sum_{\mathrm{window}}p_{\circ}\le \ct_q d^4\log^2(2/\tau),
 \qquad
 \log(2+\#\text{ batches in the window})
                    \le \ct_q d^3\log(2/\tau).
\]
By \eqref{local:cost}, the sum of the second line of
\eqref{windows:tracecost} over the window is at most
\[
 \ct\tau^{.00959375-.001}
   +\exp\big(\ct_q d^3\log(2/\tau)-c''\tau^{-2/5}\big)=o_d(1)
\]
uniformly for \(\tau\le T_0\). In fact
\(d^3\tau^{2/5}\log(2/\tau)\le
d^{3-2A/5}\log(2d^A)=o_d(1)\). If \(a_b\) denotes the
nonnegative upper bound in \eqref{windows:tracecost} for batch
\(b\), then
\(\prod_b(1+\ct a_b)\le\exp(\ct\sum_b a_b)=1+o_d(1)\).
In the normalized trace \(|C|^{-1}\Tr\exp(s(H_b)_{J\cap C,J\cap C})\),
an eigenvalue above \(\tau^{.047}/2\) in
that block contributes at least
\[
             |C|^{-1}\exp(\tfrac12\tau^{-1/500}).
\]
On a cube of side \(L(\tau)\) we have
\[
 \tau^{1/500}\log|C|
 \le \tau^{1/500}\big(d\log 2+14d^3\log(1/\tau)\big)
 =o_d(1).
\]
In this trace the exponential acts on the actual compressed
space, so removed coordinates contribute no terms to the trace.
For an ordered compression \(K\preceq H_{J'J'}\), min--max
gives \(\lambda_a(K)\le\lambda_a(H)\) in decreasing order.
Consequently
\[
 \Tr\mathrm e^{sK}
 \le\sum_{a=1}^{|J'|}\mathrm e^{s\lambda_a(H)}
 \le \Tr\mathrm e^{sH}.
\]
This proves that the increase of the allowance at a protection
prevents any increase of the trace.

We separate the matrix hypothesis for the return estimate
from the local tests. Passing from trial estimates to these tests
requires an approximation on each prescribed cube. At the start of the target layer and
after each of its batches, following any required freezes,
the relevant condition is
\begin{equation}\label{windows:global}
              H_b\preceq \tau^{.047}I_J.
\end{equation}
This is an inequality on the entire remaining active set. If another operation of
pure compression is inserted, \eqref{windows:global} still
holds. The same is true across a protection when its cost is
included in \(\delta_{\mathrm{pr}}\).

\paragraph{The phase at the start of a layer.}
By \eqref{bridge:finalbounds}, \(I-\Re\mathcal P_{\mathrm{init}}
\succeq d^{-.03}I\). Since
\(d^{-.03}/g_{\mathrm{ph}}=d^{.02}\ge2\) in the prescribed
range of dimensions,
\[
 \Re\mathcal P_{\mathrm{init}}\preceq(1-2g_{\mathrm{ph}})I.
\]
This leaves room for the accumulated phase errors. The estimate
passes to every principal compression.
On an ordinary layer
of clock \(t\), assume the following implication from the
local phase tests. If its starting upper bound is
\(\vartheta_{\mathrm{in}} I\), \(1/2\le \vartheta_{\mathrm{in}}\le1-g_{\mathrm{ph}}\), then at every
checked prefix after freezing,
\begin{equation}\label{windows:phasecheck}
         \Re\mathcal P\preceq (\vartheta_{\mathrm{in}}+t^{1/24})I .
\end{equation}
For the first layer set \(\vartheta_0=1-2g_{\mathrm{ph}}\). On going to the next
layer use the deterministic recurrence
\[
 \vartheta_{n+1}=\vartheta_n+T_n^{1/24}
       +\ind_{\{\text{protection at }T_{n+1}\}}
                          \ct_{\mathrm{pr}} T_{n+1}^{.0775}.
\]
A scheduled protection can be counted even when it makes no
change. By \eqref{windows:phasecost} and interlacing the new
initial upper bound holds with \(\vartheta_{\mathrm{in}}=\vartheta_{n+1}\).
Dividing the total increase, including that of the current
layer, by the required gap gives
\[
 \begin{aligned}
 g_{\mathrm{ph}}^{-1}\sum_{n\ge0}
       \big(T_n^{1/24}+\ct_{\mathrm{pr}}T_n^{.0775}\big)
 &=\frac{d^{.05-A/24}}{1-q^{1/24}}
     +\ct_{\mathrm{pr}}\frac{d^{.05-.0775 A}}{1-q^{.0775}}\\
 &\le \tfrac12
 \end{aligned}
\]
for sufficiently large \(d\), uniformly in the horizon. Induction
therefore keeps
\(1/2\le\vartheta_n\le\vartheta_n+T_n^{1/24}
\le1-3g_{\mathrm{ph}}/2\). In particular \eqref{windows:phasecheck}
is used within its stipulated range and
\begin{equation}\label{windows:phase}
                      \Re(I-\mathcal P)\succeq g_{\mathrm{ph}}I
\end{equation}
at every checked state, including both sides of a protection.
This allows the gap \(g=g_{\mathrm{ph}}\) in the next batch. The
temporary solution within a batch uses its own gap estimate.
The bound at a checked state is used only after its prescribed
freezes.

\subsection{Three-step returns}

\begin{theorem}\label{windows:triangle}
Assume \eqref{windows:nash} at the window start,
\eqref{windows:start} in the early case and
\eqref{windows:budget}--\eqref{windows:test}. Consider the
state before a batch of the target layer, or the checked state
at its end. Suppose this state satisfies \eqref{windows:global}
and
\begin{equation}\label{windows:fourth}
             \Phi_i=T^{1/2}\sum_{j\in J}|W_{ij}|^4\le \ct_\Phi
                         \qquad(i\in J)
\end{equation}
for a fixed constant \(\ct_\Phi\). Allowing the bound to depend
on \(q\) and \(\ct_\Phi\), uniformly for all such states
and for every \(i\in J\),
\begin{equation}\label{windows:returns}
  \mathcal T_i(J,J)
     :=T^{3/2}\sum_{\alpha,j\in J}
               |W_{i\alpha}|^2|W_{\alpha j}|^2|W_{ji}|^2
                         \le \ct_R T^{1/64}.
\end{equation}
The same upper bound holds on any smaller sets of summation,
including sets chosen using the state.
\end{theorem}

\begin{proof}
For the current row put \(z_j=T|W_{ij}|^2\) and
\(u=w^{-1/2}z\). Extend \(u\) by zero to \(J_{\mathrm{beg}}\).
By \(t_i,t_j\in[qT,T]\) we have \(0\le qz_j\le P_{ij}\).
Hence \(Pv\le v\) and \(v_j\asymp1\) give
\begin{align}
 \|z\|_1&\le(q\min_j v_j)^{-1}v_i\le\ct,&
 \|z\|_2^2&=T^{3/2}\Phi_i,\nonumber\\
 \|u\|_1&\le \ct,&
 \|u\|_2^2&\le \ct\tau^{3/2} .
 \label{windows:row}
\end{align}
Indeed, \(w_j\ge q\) and \eqref{windows:fourth} imply
\[
 \|u\|_1\le q^{-1/2}\|z\|_1,\qquad
 \|u\|_2^2\le q^{-1} T^{3/2}\Phi_i
           \le q^{-5/2}\ct_\Phi\tau^{3/2}.
\]
By symmetry of \(W\), expanding the quadratic form gives
\begin{align*}
 z^{\trp}Pz
 &=T^2\sum_{\alpha,j\in J}\sqrt{t_\alpha t_j}
              |W_{i\alpha}|^2|W_{\alpha j}|^2|W_{ji}|^2
 \ge q T^{3/2}\mathcal T_i(J,J) .
\end{align*}
For the first inequality below use
\(z=\sqrt w\,u\) and
\(\sqrt w\,P\sqrt w\preceq\Gamma_w(P)\) from
\eqref{windows:compress}. The second follows from
\eqref{windows:test} and \eqref{windows:global},
\begin{equation}\label{windows:rowcomparison}
 z^{\trp}Pz\le u^{\trp}\Gamma_w(P)u
       \le u^{\trp}A_0 u+
                          (\delta_{\mathrm{pr}}+\tau^{.047})\|u\|_2^2 .
\end{equation}
The form involving \(\Gamma_w(P)\) is on \(J\), and that
involving \(A_0\) uses the zero extension. By \eqref{windows:budget}
and \eqref{windows:row} the last term on the right is at most
\(\ct\tau^{3/2+.047}\).

In the early case \(S=T_0<\tau^{49/50}\le\tau^{31/32}\).
The multiplier \(m_r(x)=rx/(1-(1-r)x)\) satisfies
\(\lvert m_r(x)\rvert\le |x|\) for \(-1\le x\le1\) since the
denominator is at least \(r\). Thus
\(A_0^2=m_r(P_{\mathrm{beg}})^2\preceq P_{\mathrm{beg}}^2\).
The initial column estimate \eqref{windows:start} is preserved
by compression, giving
\begin{align*}
  u^{\trp}A_0 u
   &\le\|u\|_2\|P_{\mathrm{beg}}u\|_2
    \le\|u\|_2\|u\|_1\sup_j\|P_{\mathrm{beg}}e_j\|_2\\
   &\le \ct\tau^{3/4} T_0^{5/6}
    \le \ct\tau^{3/4+(31/32)(5/6)}
    \le \ct\tau^{3/2+1/50}
\end{align*}
by \eqref{windows:start}, \eqref{windows:row} and
\(3/4+(31/32)(5/6)-3/2=11/192>1/50\).

In the late case take \(\Pi=\Pi_{\mathrm{low}}\) in
Lemma~\ref{windows:filter} at \(t=S\) with
\(P_0=P_{\mathrm{beg}}\). By \eqref{windows:small},
\[
 |\Pi_{ij}|\le\|\Pi e_i\|\,\|\Pi e_j\|\le \ct_R S^4,\qquad
 \|\Pi u\|_2^2\le \sum_{i,j}|u_i||u_j||\Pi_{ij}|
                  \le\ct_R S^4\|u\|_1^2.
\]
Since \(\Pi\) and \(A_0\) are functions of the same kernel,
the mixed terms vanish and
\[
 u^{\trp}A_0u
 =(\Pi u)^{\trp}A_0\Pi u
    +((I-\Pi)u)^{\trp}A_0(I-\Pi)u .
\]
The first term is at most \(\|\Pi u\|_2^2\). In the second,
\(1-x\ge S^{1/1000}\) for each spectral value \(x\) of the
restricted \(P_{\mathrm{beg}}\), and
\[
 1-(1-r)x=r+(1-r)(1-x)\ge \tfrac12 S^{1/1000},
 \qquad
 \frac{r x}{1-(1-r)x}\le2r S^{-1/1000}
\]
since \(r\le\tau^{1/50}\le1/2\). Consequently
\begin{align*}
    u^{\trp}A_0u
    &\le \ct_R S^4\|u\|_1^2+2r S^{-1/1000}\|u\|_2^2\\
    &\le \ct_R\left(\tau^{4(49/50)}
            +\tau^{3/2+1/50-49/50000}\right)
     \le \ct_R\tau^{3/2+.019}.
\end{align*}
Indeed, the upper bound on \(S\) gives
\(S^4\le q^{-4}\tau^{4(49/50)}\), while its lower bound gives
\[
 rS^{-1/1000}=\tau S^{-1-1/1000}
 \le\tau^{1-(49/50)(1+1/1000)}
 =\tau^{1/50-49/50000}
 =\tau^{.01902}.
\]
Both estimates hold simultaneously for all \(u\) satisfying
\eqref{windows:row}, including the one obtained from the later
random state. Combining the two cases with
\eqref{windows:rowcomparison} yields
\[
 \begin{aligned}
 \mathcal T_i(J,J)
 &\le \ct_R q^{-1}T^{-3/2}
        \left(\tau^{3/2+.019}+\tau^{3/2+.047}\right)\\
 &\le\ct_{R,q}T^{1/64}\big(T^{.003375}+T^{.031375}\big)
 \le \ct'_R T^{1/64},
 \end{aligned}
\]
where \(\tau=qT\) and \(1/64=.015625\).
Every summand of the three-step return is nonnegative, which
also proves the assertion for subsets.
\end{proof}

The Nash estimate used in
Theorem~\ref{windows:triangle} concerns the reference state at
\(S\). The column bound \eqref{windows:fourth} and the comparison
\eqref{windows:global} concern the old state of the next batch.
The return estimate therefore precedes the observations whose
fourth-power increments it controls. A row removed by the ensuing
test need never satisfy \eqref{windows:fourth} in the new state.
Simultaneous windows have deterministic endpoints, share the
same physical updates and decreasing active sets, and require
no knowledge of a future report.

\section{Local tests and stopping rules}\label{sec:stop}

A local eigenvalue test has two uses. On the surviving set it gives
an operator inequality by averaging over translations. For the
discarded sites we need a probability estimate simultaneous in
several separated regions, even when the regions first fail the
test at different times. The matrices at the start of a batch
depend on the entire past. We shall compare each updated trace
with a function of that past and of the new observations in a
prescribed region. This comparison precedes any conditioning on
the decisions made in the batch.

\subsection{The input to a local comparison}\label{sec:local}

\paragraph{Scale hierarchy guide.}
The layer beginning at \(t=T_n\) uses the schedule of
Section~\ref{sec:update}. Its phase and signed tests have spatial
scale \(L(t)\). Each target layer also has a comparison window,
starting at \(S\) as in \eqref{windows:clock} and ending at the
target clock \(\tau\). All trials in this window have test scale
\(L(\tau)\), whereas their observation cells have side \(K(t)\).
By \eqref{local:lengths} and \eqref{windows:range},
\[
 R(t)<D(t)<L(t)\le L(\tau),\qquad
 \tau\le t\le S\le q^{-1}\tau^{31/32},\qquad
 r=\tau/S\ge q\tau^{1/16}.
\]
Throughout the matrix tests \(\varepsilon_t\) denotes a quantity
bounded by \(\ct\exp(-c/\sqrt t)\), with possibly different positive
constants at each occurrence. All constants are uniform in the
admitted periods and the length of the run. We allow any fixed
\(1/2<q<1\) for which the numerical hypotheses hold.

For the old active set \(J\), let \(P,\mathcal P\) be the kernels in
\eqref{algebra:kernels}, \(H=\Re\mathcal P\), and let
\(\widetilde P,\widetilde{\mathcal P}\) be the extensions in
\eqref{ordinary:X}. If \(\mathcal A\) is the set of selected active
centers, the diagonal \(Q=I-(1-q)\Pi_{\mathcal A}\) records their
change of variance for either answer. An information query makes
no change of report and installs no site. On pairs meeting a group
nominated by either type of hit the extensions keep the temporary
entries. Only the complementary principal block undergoes the
second correction, on the set determined by the answers as in
Lemma~\ref{ordinary:patch}. Thus \(\widetilde P\) is entrywise
nonnegative. Each subsequent pure freeze amounts to principal
compression of the corrected block. We use superscripts \(+\)
and \(\phi\) for the errors of \(P\) and \(\Re\mathcal P\).

\begin{assumption}[Ordinary numerical estimates]\label{local:input}
At each exact state, \(P\) is a symmetric contraction with
nonnegative entries and zero diagonal. The complex symmetric
kernel satisfies \(|\mathcal P_{ij}|=P_{ij}\). Before a batch assume
\begin{equation}\label{local:space}
 \sup_i\|P e_i\|_2\le \ct t^{1/2},\qquad
 \sup_i\sum_{\dist_\infty(i,j)>R(t)}P_{ij}\le\varepsilon_t .
\end{equation}
Use \(1\le L_g\le t^{-1/64}\). For each eligible active site \(\alpha\)
there are real symmetric trial errors
\(\mathcal X_\alpha^\nu(I_\alpha,\chi_\alpha)\), \(\nu\in\{+,\phi\}\), computed from the old
state and the indicated data. The finite choice \(\chi_\alpha\) on a hit
includes approval and refusal. On a miss there is just the temporary
step. The matrices are supported on \(Q_{D(t)}(\alpha)\) on both indices.
For each superscript, suppressed here, assume
\begin{align}
  \sup_{\alpha,I_\alpha,\chi_\alpha}\|\mathcal X_\alpha\|&\le \ct t^{1/4} L_g,\notag\\
  \left\|\sum_\alpha c_\alpha\E_\alpha \mathcal X_\alpha\right\|
      &\le \ct t^{1/8}+\varepsilon_t,\qquad 0\le c_\alpha\le1,\notag\\
  \sum_\alpha \E_\alpha\|\mathcal X_\alpha f\|^2
      &\le (\ct t^{1/4}+\varepsilon_t)\|f\|^2.                       \label{local:one}
\end{align}
The estimates are simultaneous for all choices of one law
\(\E_\alpha\) allowed by \eqref{local:raw-law} per center and all
assignments of one decision per center and possible answer. In
each realized batch the actual decisions give
\begin{equation}\label{local:fit}
 \begin{aligned}
 \left\|\widetilde P-\Gamma_Q(P)-\sum_{\alpha\in\mathcal A}\mathcal X_\alpha^+\right\|
     &\le\varepsilon_t,\\
 \left\|\Re\widetilde{\mathcal P}-\Re\Gamma_Q(\mathcal P)
                         -\sum_{\alpha\in\mathcal A}\mathcal X_\alpha^\phi\right\|
     &\le\varepsilon_t .
 \end{aligned}
\end{equation}
The spatial tail bound of \eqref{local:space} is also required
at the new exact state and at a window start. The column norm
bound is used only before a batch.
\end{assumption}

Here is the verification of these inputs for an ordinary batch.
The nonnegative kernel has \(Pv\le v\) with \(v_i>0\) by
\eqref{algebra:masses}. The weighted Schur test gives the
contraction. For the column estimate, at the old state only,
\[
 \|Pe_i\|_2^2
 =\sum_{j\in J} t_i t_j |W_{ji}|^4
 \le t^2\|W\|_{\max}^2\|We_i\|_2^2\le\ct t
\]
by \eqref{ordinary:basic}. On either side of the batch the
spatial estimate \eqref{ordinary:physical} follows at the large
cutoff from \eqref{admit:tails} and \eqref{admit:active} on the
admitted support. In particular
\[
 \sum_{\dist_\infty(i,j)>R(t)}P_{ij}
 \le t\left(\sum_{\dist_\infty(i,j)>R(t)}|W_{ij}|\right)^2
 \le t e^{-2t^{-2}}\le\varepsilon_t .
\]
This last argument also applies when a window opens. In
particular, it does not use a fourth-moment estimate at the
state about to be tested.

For the errors take \eqref{ordinary:trialX}. The conditional
law \eqref{local:raw-law} implies \eqref{update:clock}, since the
difference from the centering probability is
\(|\E'_\alpha\Delta_\alpha|/(2\mathfrak v_{n+1})=O(t^{15/8})\).
Thus Proposition~\ref{ordinary:matrix} applies, and
\(t^{1/4}L_g^2\le t^{7/32}\le t^{1/8}\). Truncating the error
for a realized batch uses \eqref{ordinary:zpatch}, whereas the
sum over all potential centers uses \eqref{ordinary:ztail}.
The latter estimate controls the sum directly, uniformly in the
period. We use Assumption~\ref{local:input} throughout the matrix
tests.

\begin{lemma}[Conditional matrix bounds]\label{local:batch}
Under Assumption~\ref{local:input}, let \(Z^\nu\) be the sum of
\(\mathcal X_\alpha^\nu\) over the selected active candidates in a
list of cells. For arbitrary measurable decisions made after
seeing the data of this list we have
\begin{align}
 \|Z^\nu\|&\le \ct t^{1/4}L_g,\qquad
 \|\E' Z^\nu\|\le \ct p_{\circ} t^{1/8}+\varepsilon_t,\notag\\
 \|\E'[(Z^\nu)^2]\|&\le \ct p_{\circ}t^{1/4}+\varepsilon_t.
                                                \label{local:batch-bounds}
\end{align}
The conclusion also holds for the whole batch with its decisions,
in agreement with \eqref{ordinary:batch}.
\end{lemma}

\begin{proof}
Suppress the superscript \(\nu\). Condition on the old history
and, if present, the raw data of the earlier disjoint lists.
Write \(A_\alpha\) for selection of \(\alpha\),
\(\pi_\alpha=\PP'(A_\alpha)\le p_\circ\), and
\[
 b_\alpha(a)=\PP'(I_\alpha=a\mid A_\alpha),\qquad
 r_{\alpha,a}(c)=\PP'(\chi_\alpha=c\mid A_\alpha,I_\alpha=a).
\]
For zero denominators choose arbitrary admissible distributions.
These choices have zero weight in the following sums. In each
realization the supports of the selected matrices are disjoint
by Lemma~\ref{local:schedule}. Hence their sum has norm at most
the largest summand norm, and
\begin{align*}
 \E' Z
   &=\sum_\alpha \pi_\alpha
       \sum_{a,c} b_\alpha(a) r_{\alpha,a}(c)\mathcal X_\alpha(a,c),\\
 \langle f,(\E' Z^2) f\rangle
   &=\sum_\alpha \pi_\alpha
       \sum_{a,c} b_\alpha(a) r_{\alpha,a}(c)
                     \|\mathcal X_\alpha(a,c)f\|^2 .
\end{align*}
To apply \eqref{local:one}, average deterministic assignments
\(\xi=(\xi_{\alpha,a})\) against the auxiliary product measure
\(\nu(\xi)=\prod_{\alpha,a} r_{\alpha,a}(\xi_{\alpha,a})\).
Its one-coordinate marginals reproduce each inner sum exactly.
This auxiliary measure places no independence requirement on the
actual decisions. For \(p_\circ>0\), the norm of the first sum is
at most
\[
 p_\circ\sum_\xi\nu(\xi)
 \left\|\sum_\alpha\frac{\pi_\alpha}{p_\circ}
     \sum_a b_\alpha(a)\mathcal X_\alpha(a,\xi_{\alpha,a})\right\|
 \le p_\circ(\ct t^{1/8}+\varepsilon_t).
\]
In the second sum we may increase every \(\pi_\alpha\) to
\(p_\circ\) before taking the same average, obtaining the bound
\(p_\circ(\ct t^{1/4}+\varepsilon_t)\|f\|^2\). If \(p_\circ=0\)
both sums vanish. In particular, maximizing a local trace over
the decisions costs no factor for the number of assignments.
\end{proof}

\subsection{Truncation of local trials}

For \(F=P\) or \(\mathcal P\), let \(F^R\) be its truncation
to distance \(R(t)\). It is a contraction by \(|F^R|\le P\)
entrywise, with \(\|F-F^R\|\le\varepsilon_t\) by symmetry and
\eqref{local:space}. The diagonal is zero and the selected
centers are at distances greater than \(R(t)\), so the block
on \(\mathcal A\times\mathcal A\) vanishes. It follows that
\begin{align}
 \Gamma_Q(F^R)&= F^R+\sum_{\alpha\in\mathcal A}B_\alpha(F^R),\notag\\
 B_\alpha(F^R)&=(\sqrt q-1)(e_\alpha \mathbf p_\alpha^{\trp}+\mathbf p_\alpha e_\alpha^{\trp})
                     +(1-q)\mathbf p_\alpha \mathbf p_\alpha^{\trp},\qquad \mathbf p_\alpha=F^R e_\alpha .
                                                                    \label{local:split}
\end{align}
Indeed \(((I-Q)F^R)^2=0\). In the two surviving terms
\[
 \Gamma_Q(F^R)=\sqrt Q F^R\sqrt Q+
       (1-q)\sqrt Q F^R\Pi_{\mathcal A} F^R\sqrt Q
\]
use \(\sqrt Q=I+(\sqrt q-1)\Pi_{\mathcal A}\) and
\(\Pi_{\mathcal A}F^R\Pi_{\mathcal A}=0\).
For later use, if \(D=I-w\) and both inverses exist, then
\begin{equation}\label{local:diff}
 \Gamma_w(U)-\Gamma_w(V)
 =\sqrt w\,(I-UD)^{-1}(U-V)(I-DV)^{-1}\sqrt w .
\end{equation}
Indeed the middle numerator becomes
\(U(I-DV)-(I-UD)V=U-V\). With \(w=Q\) and \(U=F,V=F^R\)
both inverse norms are at most
\(\sum_{j\ge0}(1-q)^j=q^{-1}\), so this substitution costs at
most \(q^{-2}\varepsilon_t\).
For a fixed list of cells let \(\mathsf b\) be the Hermitian
part of the sum of the \(B_\alpha\) in \eqref{local:split}
for \(F=\mathcal P\). Its summands have disjoint supports, and
\begin{equation}\label{local:b-moment}
                \|\mathsf b\|\le \ct t^{1/2},\qquad
                       \|\E' \mathsf b^2\|\le \ct p_{\circ} .
\end{equation}
Indeed \(\|\mathbf p_\alpha\|\le\ct t^{1/2}\) by
\eqref{local:space}, which gives the norm bound by disjointness.
For \(f\in\C^J\),
\[
 \sum_\alpha\|B_\alpha(F^R)f\|^2
 \le\ct\sum_\alpha\big(|f_\alpha|^2+
                   |\mathbf p_\alpha^{\trp}f|^2\big)
 \le\ct\big(\|f\|^2+\|F^R f\|^2\big)\le2\ct\|f\|^2 .
\]
Complex symmetry gives the same estimate with \(B_\alpha\)
conjugated, hence also with its Hermitian part. As the squared
output norms add over selected centers, weighting by their
selection probabilities gives \(\E'\|\mathsf b f\|^2\le\ct p_{\circ}\|f\|^2\).

For a real kernel use a test scale \(u\) and a virtual endpoint
\(\zeta\). Take \((u,\zeta)=(t,qt)\) in the signed test and
\((u,\zeta)=(\tau,\tau)\) in the long window. Put
\[
 w_i=\zeta/t_i,\qquad w'=w Q^{-1},\qquad
      E_b=\Gamma_{w'}(\widetilde P)-\Gamma_w(P).
\]
Here \(t_i\in\{t,qt\}\) is the clock just before the batch.
In each case take the cell list of scale \(u\).

\begin{lemma}[Local trial blocks]\label{local:matching}
For each test cube \(B\), compute \(Q_{\mathrm{loc}}\) using just the
selected active slots in its cell list. With \(Z^+\) from
Lemma~\ref{local:batch} in this list, use the trial
\begin{equation}\label{local:positive-trial}
 E_b^\chi=\Gamma_{w Q_{\mathrm{loc}}^{-1}}
        \big(\Gamma_{Q_{\mathrm{loc}}}(P)+Z^+\big)-\Gamma_w(P).
\end{equation}
For at least one of the local choices the \(B\) block of \(E_b^\chi\)
agrees with that of \(E_b\) within \(\exp(-c u^{-2/5})\) in operator
norm, with the stronger bound \(\varepsilon_t\) in the signed test.
For a phase test of scale \(t\), put \(C=B^{+4L(t)}\). On
the \(C\) block we can approximate \(\Re\widetilde{\mathcal P}\)
within \(\ct_q\varepsilon_t\) by
\[
                   \Re\mathcal P^R+\mathsf b+ Z^\phi
\]
using just the list of \(B\) and one of the local choices.
\end{lemma}

\begin{proof}
Use the actual choices on the list for the comparison. For
the phase test, centers outside the list are at distance greater
than \(6L(t)\) from \(C\). Their blocks in \eqref{local:split}
and \eqref{local:fit} thus miss \(C\), proving the phase claim.

For the positive claim truncate the inner deterministic transform
as in \eqref{local:split}, in both the full and the local computation.
The two matrices \(M\) to which the outer transform is then applied
have propagation at most \(2D(t)\). Each has norm at most
\(1+\ct_q t^{1/4}L_g\).
For the inner transform use contraction from
Lemma~\ref{algebra:composition} and for the selected errors use
Lemma~\ref{local:batch}. The same norm bound holds for the
untruncated matrices, including the actual extension.

For either updated weight \(w''\), let \(r=\tau/S\) in a long
window and \(r=q\) in the signed test. At any selected center we
have \(t_i=t\), so \(w_i\le q\) and \(rI\le w''\le I\).
By \eqref{windows:powers},
\[
 r^{-1}t^{1/4}L_g\le
 \begin{cases}
  \ct_q \tau^{337/2048} &\text{in the window},\\
  q^{-1}t^{15/64} &\text{in the signed test}.
 \end{cases}
\]
Thus \(\|(I-w'')M\|\le(1-r)(1+r/2)\le1-r/2\), also for
the untruncated inputs. With both inverse norms now at most
\(2/r\), \eqref{local:diff} bounds the effect of truncating the
input of the outer transform by \(\ct_q r^{-2}\varepsilon_t\).
Keep at most \(\lceil u^{-1}\rceil\) factors of \(M\) in the
outer series. The remainder has norm at most
\[
 \ct\sum_{j\ge\lceil u^{-1}\rceil}(1-r/2)^j
       \le\ct' r^{-1}e^{-r/(2u)} .
\]
All paths starting in \(B\) in the retained terms stay within
distance
\[
 2D(t)\lceil u^{-1}\rceil\le 8u^{-12d^2-1}
     \le 8u^{2d^2-1}L(u)=o_d(L(u))
\]
of that cube. For every visited index a center contributing
to the input matrix or its diagonal weight must lie in
\(B^{+(2\lceil u^{-1}\rceil+1)D(t)}\subset B^{+10L(u)}\).
Indeed the two-index support of each summand in
\eqref{local:split} or \eqref{local:fit} lies in the \(D(t)\)-ball
of its center. Thus each retained product on \(B\) agrees
exactly in the two computations. In a window the total cost is
\begin{align*}
 \ct_q r^{-2}\varepsilon_t+\ct r^{-1}e^{-r/(2u)}
 &\le \ct_q u^{-1/8}e^{-c\sqrt q\,u^{-31/64}}
         +\ct_q u^{-1/16}e^{-q u^{-15/16}/2}\\
 &\le e^{-c' u^{-2/5}},
\end{align*}
since \(t\le q^{-1}u^{31/32}\), \(r\ge qu^{1/16}\), and
\(31/64,15/16>2/5\). For \(u=t,\ r=q\) the cost is
\(\varepsilon_t\).
The argument is uniform in the number of cells meeting the enlarged
cube since the truncation error is estimated in operator norm for
the entire sum.
\end{proof}

\subsection{Deterministic consequences of the tests}

At a test time we inspect all translates of the designated cube. A
block on the present active set means the intersection with that
set. An empty block cannot signal. The signed test of
\eqref{history:test} instead keeps all the old summands on the fixed
ambient lattice. The tests at a batch use the state with the hit
groups removed, after the common reset and before pure freezing for
alarms. Freeze all still active members of every signaling cube.
Additional pure freezes may be taken at the same time. A pure
freeze leaves all physical values fixed, so it compresses both
current kernels to principal submatrices. In particular the proofs
allow the union of the sets to be frozen to depend on all the tests.

\begin{lemma}[Averaging translates]\label{local:translate}
Let \(L\mid N\) and let \(M\) be Hermitian on a subset of the
torus. Suppose every compression to a cube of side \(L\) satisfies
the upper bound \(hI\). Suppose also that
\(\|M-M_0\|\le\epsilon\) for a Hermitian \(M_0\) of propagation
at most \(l<L/2\), meaning that its entries vanish past distance
\(l\). Then
\[
      M\preceq
       \left(h+2\epsilon+4d(l+1)L^{-1}\|M_0\|\right)I .
\]
\end{lemma}

\begin{proof}
Tile the torus by cubes of side \(L\), and let \(\mathcal D\)
retain just the diagonal blocks. Since this map is contractive,
\(\mathcal D M\preceq hI\) and
\(\|(I-\mathcal D)(M-M_0)\|\le2\epsilon\).
The difference \(M_0-\mathcal D M_0\) has both indices
in the strips of width \(l+1\) along the tile boundaries, and norm
at most \(2\|M_0\|\). Under a uniform translation of the tiling a
site is in these strips with probability at most \(2d(l+1)/L\).
For the projection \(D_{\mathrm{strip}}\) onto those strips this gives
\begin{align*}
 \langle f,Mf\rangle
  &\le (h+2\epsilon)\|f\|^2+
      2\|M_0\|\,\E_{\mathrm{shift}}\|D_{\mathrm{strip}} f\|^2\\
  &\le \big(h+2\epsilon+4d(l+1)L^{-1}\|M_0\|\big)\|f\|^2 . \qedhere
\end{align*}
\end{proof}

\begin{proposition}[Layer phase test]\label{local:phase-global}
Let \(1/2\le \vartheta_{\mathrm{in}}\le1-g_{\mathrm{ph}}\) be known at the beginning of a
layer with \(H\preceq \vartheta_{\mathrm{in}}I\) there. Test at each batch end
for a translate \(B\) of side \(L(t)\) with
\begin{equation}\label{local:phase-trigger}
            \lambda_{\max}(H_B)> \vartheta_{\mathrm{in}}+t^{1/24}/2 .
\end{equation}
After the freezes at each test one has
\[
                     H\preceq (\vartheta_{\mathrm{in}}+t^{1/24})I .
\]
The initial bound is taken after any protection at the start.
\end{proposition}

\begin{proof}
For each translated cube the surviving principal block is
either empty or a compression of a block passing the test.
All diagonal values are unchanged by the freezes. Thus every
such block on the surviving set has upper bound
\((\vartheta_{\mathrm{in}}+t^{1/24}/2)I\). Since
\(L(t)\mid K(t)\mid N\), apply Lemma~\ref{local:translate} to
\(H\) with its truncation to radius \(R(t)\), of norm at most
one by domination by \(P\).
By \eqref{local:space}, the total error is bounded by
\[
  2\varepsilon_t+4d(R(t)+1)/L(t)
   \le2\varepsilon_t+12d t^{4d^2}=o_d(t^{1/24}).
\]
This proves the implication \eqref{windows:phasecheck}.
\end{proof}

Write \(H_{\mathrm{win}}=H_b\) for the comparison matrix in
\eqref{windows:test}, with allowance \(\delta_{\mathrm{pr}}\).
Initially \(H_{\mathrm{win}}=0\). It suffices that each intervening
protection, with \(J'\subseteq J\), have an allowance increase
\(\Delta\delta_{\mathrm{pr}}\ge0\) satisfying
\begin{equation}\label{local:charge}
 \Gamma_{w|_{J'}}(P^+)
     \preceq [\Gamma_w(P)]_{J'J'}+\Delta\delta_{\mathrm{pr}} I .
\end{equation}
Such an increase may depend on the protection outcome. In the
construction \eqref{local:charge} follows with
\(\Delta\delta_{\mathrm{pr}}=\ct_{\mathrm{pr}}\tau^{.055}\)
from \eqref{windows:protection} and \eqref{windows:compress}.
For a pure freeze there is no increase. The comparison starts
after the protection at its first boundary, if any.

\begin{proposition}[Window test]\label{local:window-global}
At the start of the target layer with final clock \(\tau\), and
after each of its ordinary batches, test every translate \(B\) of
side \(L(\tau)\) for
\begin{equation}\label{local:window-trigger}
           \lambda_{\max}((H_{\mathrm{win}})_B)>\tau^{.047}/2 .
\end{equation}
After freezing at these tests,
\begin{equation}\label{local:window-conclusion}
       \Gamma_w(P)\preceq (A_0)_{JJ}+(\delta_{\mathrm{pr}}+\tau^{.047})I .
\end{equation}
\end{proposition}

\begin{proof}
Suppose \(J'\) survives the tests on \(J\). For a nonsignaling
cube, put \(D=B\cap J'\). By \eqref{windows:compress},
\[
 \begin{aligned}
 [\Gamma_{w|_{J'}}(P_{J'J'})]_{DD}-(A_0)_{DD}
 &\preceq [\Gamma_w(P)]_{DD}-(A_0)_{DD}\\
 &\preceq (\delta_{\mathrm{pr}}+\tau^{.047}/2)I_D .
 \end{aligned}
\]
For a signaling cube \(D\) is empty. Relabeling \(J'\) as \(J\)
and restricting \(w,P\) accordingly, we may therefore apply
Lemma~\ref{local:translate} to \(M=\Gamma_w(P)-(A_0)_{JJ}\)
with \(h=\delta_{\mathrm{pr}}+\tau^{.047}/2\)
and \(L=L(\tau)\mid N\).
For the current and initial kernels truncate each input at its
own radius in \eqref{local:space}, at most \(R(\tau)\).
Keep at most \(\lceil\tau^{-1}\rceil\) factors in each series.
Since both comparison weights are at least \(rI\), the calculation
in Lemma~\ref{local:matching} yields an error at most
\(\exp(-c\tau^{-2/5})\) and propagation at most
\(l=R(\tau)\lceil\tau^{-1}\rceil\). The truncated difference has
norm at most three by contraction of the original transforms.
As
\[
 2e^{-c\tau^{-2/5}}+12d(l+1)/L(\tau)
       \le 2e^{-c\tau^{-2/5}}+\ct d\tau^{4d^2-1}
       =o_d(\tau^{.047}),
\]
we obtain \eqref{local:window-conclusion}, equivalently
\eqref{windows:global}.
\end{proof}

In layers using the signed record, the third test is exactly
\eqref{history:test} with threshold \(t^{1/24}/2\) on the norm of
each stored block of side \(L(t)\). Indeed, writing the full
error of \eqref{history:temporary-input} as \(\mathcal X=Z^++U\),
we have \(\|U\|\le\varepsilon_t\) by \eqref{local:fit}. Thus
\[
 \begin{aligned}
 \|\E'\mathcal X\|&\le \|\E'Z^+\|+\varepsilon_t,\\
 \E'\mathcal X^2
 &\preceq 2\E'[(Z^+)^2]+2\varepsilon_t^2 I.
 \end{aligned}
\]
Lemma~\ref{local:batch} supplies \eqref{history:trial1} and
\eqref{history:trial2}. By \eqref{history:jump}, at a cube's
first alarm the norm of its stored block is at most
\[
 t^{1/24}/2+\ct_q t^{1/4}L_g
 \le t^{1/24}\big(1/2+\ct_q t^{15/64-1/24}\big)\le t^{1/24}.
\]
Earlier summands stay on the old coordinates. All later summands
vanish on this block since the cube has been cleared. This gives
\eqref{history:record} at every prefix.

\subsection{The phase test on an enlarged cube}

The scalar upper bound for \(\Re\Gamma_Q\) in
Lemma~\ref{algebra:composition} gives no direct comparison of
the new and old traces on a prescribed cube. To handle paths that
enter from outside, we include a collar in the trace and subtract
a fixed penalty there. For \(B\) of side \(L=L(t)\), define
\begin{equation}\label{local:phase-trace}
 \begin{aligned}
 C&=B^{+4L},\qquad \Psi=\tfrac14 g_{\mathrm{ph}}\Pi_{C\setminus B},\qquad
 s=t^{-1/20},\\
 F_B&=|C|^{-1}\Tr\exp\big(s(H_C-\Psi-\vartheta_{\mathrm{in}}I)\big).
 \end{aligned}
\end{equation}
In \eqref{local:phase-trace} the trace is on the current active
part of \(C\) and \(|C|\) is its full geometric volume. Initially
\(F_B\le1\). A pure compression decreases the trace by interlacing.
At a trigger \eqref{local:phase-trigger}, extend a witnessing
unit vector by zero across \(C\setminus B\). Since the penalty
vanishes on \(B\) and \(s t^{1/24}=t^{-1/120}\), this gives
\begin{equation}\label{local:phase-payoff}
               F_B\ge |C|^{-1}\exp(t^{-1/120}/2).
\end{equation}

\begin{lemma}[Effect of the deterministic transform]\label{local:det}
Before a batch assume \(H\preceq(\vartheta_{\mathrm{in}}+t^{1/24})I\).
Put \(V=(\mathcal P^R)_C\), \(A=\Re V-\Psi\), and let \(\mathsf b\) be
the restriction to \(C\) of the real part of the sum in
\eqref{local:split} for the cell list of \(B\). Then for every
selection of the slots,
\begin{equation}\label{local:det-trace}
 \frac{e^{-s \vartheta_{\mathrm{in}}}}{|C|}
    \big(\Tr e^{s(A+\mathsf b)}-\Tr e^{sA}\big)\le \ct_1 e^{-c s^{.98}}.
\end{equation}
\end{lemma}

\begin{proof}
Split the sum as \(\mathsf b=\mathsf b_{\mathrm{in}}+
\mathsf b_{\mathrm{out}}\), according to whether the selected
center is in \(C\). Let \(Q_0\) be the selection diagonal on
the active part of \(C\). By \eqref{local:split},
\(A+\mathsf b_{\mathrm{in}}=\Re\Gamma_{Q_0}(V)-\Psi\).
Write \(\Theta=I-Q_0\) and
\(y=(I-\Theta V)^{-1}\sqrt{Q_0}u\), an invertible change of
vectors since \(\|\Theta V\|\le1-q\). Using
\(\sqrt{Q_0}u=y-\Theta Vy\) gives
\begin{align*}
 u^*(\Re\Gamma_{Q_0}(V))u
   &=\Re\langle y-\Theta Vy,Vy\rangle
     = y^*(\Re V)y-\|\sqrt\Theta Vy\|^2,\\
 \|y\|^2&\le\|u\|^2+\|\sqrt\Theta Vy\|^2,\\
 \|\sqrt\Psi y\|^2&\le
       \|\sqrt\Psi u\|^2+\|\sqrt{\Theta\Psi}Vy\|^2 .
\end{align*}
Indeed \(y=\sqrt{Q_0}u+\sqrt\Theta(\sqrt\Theta Vy)\), and
Cauchy--Schwarz in the two scalar terms gives
\[
 |y_i|^2\le \big((Q_0)_{ii}+\Theta_{ii}\big)
       (|u_i|^2+\Theta_{ii}|(Vy)_i|^2)
 = |u_i|^2+\Theta_{ii}|(Vy)_i|^2 .
\]
Sum with weights \(1\) and \(\Psi_{ii}\), respectively. On any
subspace on which \(y^*A y\le h\|y\|^2\) for
\(0\le h\le \vartheta_{\mathrm{in}}+t^{1/24}+\varepsilon_t\),
we therefore obtain
\begin{align*}
 u^*(A+\mathsf b_{\mathrm{in}})u
 &\le h\|y\|^2+\|\sqrt\Psi y\|^2-\|\sqrt\Psi u\|^2
                     -\|\sqrt\Theta Vy\|^2\\
 &\le h\|u\|^2+(h+g_{\mathrm{ph}}/4-1)\|\sqrt\Theta Vy\|^2\le h\|u\|^2 ,
\end{align*}
since \(\vartheta_{\mathrm{in}}\le1-g_{\mathrm{ph}}\)
and \(t^{1/24}+\varepsilon_t+\ct\sqrt t\le g_{\mathrm{ph}}/8\)
for all sufficiently large \(d\), with the constant needed below.
The eigenvalues of \(A\) are at most
\(\vartheta_{\mathrm{in}}+t^{1/24}+\varepsilon_t\) by
\eqref{local:space} and \(\Psi\succeq0\). In increasing order let them be
\(\lambda_1,\ldots,\lambda_l\). For each \(j\) take the space
spanned by the first \(j\) eigenvectors and pull it back by the
invertible map \(u\mapsto y\). With \(h=\max(0,\lambda_j)\)
the preceding bound on this \(j\)-dimensional space gives
\(\lambda_j(A+\mathsf b_{\mathrm{in}})\le\max(0,\lambda_j)\) by min--max.
Consequently
\[
 \Tr e^{s(A+\mathsf b_{\mathrm{in}})}-\Tr e^{sA}
 \le \sum_{\lambda_j<0}(1-e^{s\lambda_j})\le |C|.
\]

For a center outside \(C\) only the last term of
\(B_\alpha(\mathcal P^R)\) in \eqref{local:split} can survive
on \(C\times C\). Thus \(\mathsf b_{\mathrm{out}}\) has both
indices in \(D_{\mathrm{edge}}=\{i\in C:\dist_\infty(i,C^c)\le R(t)\}\).
For \(0\le v\le1\) define
\[
        A_v=A+\mathsf b_{\mathrm{in}}+v \mathsf b_{\mathrm{out}},\qquad
        \widehat A_v=A_v-\tfrac14 g_{\mathrm{ph}}\Pi_B .
\]
All these matrices have norm bounded by a constant and propagation
at most \(2R(t)\). In \(\widehat A_v\) the penalty is uniform, so
the old bound and \eqref{local:b-moment} give
\[
 \lambda_{\max}(\widehat A_v)
 \le \vartheta_{\mathrm{in}}+t^{1/24}+\varepsilon_t+\ct\sqrt t-g_{\mathrm{ph}}/4
 \le \vartheta_{\mathrm{in}}-g_{\mathrm{ph}}/8 .
\]
For \(i\in D_{\mathrm{edge}}\), the diagonal entries at \(i\) of the
\(j\)th powers of \(A_v\) and \(\widehat A_v\) coincide for
\(j<j_0=\lceil t^{-1/2}\rceil\). Indeed, a path from that
strip with \(j_0\) steps of range \(2R(t)\) cannot reach \(B\),
since
\[
 \frac{2R(t)j_0+R(t)}{L}\le10t^{4d^2-1/2}<4 .
\]
For either exponential the remaining series has norm at most
\[
 \sum_{j\ge j_0}\frac{(\ct_2s)^j}{j!}
   \le\sum_{j\ge j_0}(e\ct_2 s/j_0)^j
   \le 2(e\ct_2 t^{1/2-1/20})^{j_0}\le\varepsilon_t.
\]
With \(D=D_{\mathrm{edge}}\), each diagonal entry of
\(e^{sA_v}\) in \(D\) is therefore bounded by
\(e^{s(\vartheta_{\mathrm{in}}-g_{\mathrm{ph}}/8)}+2\varepsilon_t\).
As \(\mathsf b_{\mathrm{out}}=\Pi_D\mathsf b_{\mathrm{out}}\Pi_D\),
cyclicity and positivity give
\begin{align*}
 \left|\frac{\dd}{\dd v}\Tr e^{s A_v}\right|
 &= s\left|\Tr(\mathsf b_{\mathrm{out}}\Pi_D e^{s A_v}\Pi_D)\right|\\
 &\le s\|\mathsf b_{\mathrm{out}}\|\Tr(\Pi_D e^{s A_v}\Pi_D)\\
 &\le s\|\mathsf b_{\mathrm{out}}\||C|
     \left(e^{s(\vartheta_{\mathrm{in}}-g_{\mathrm{ph}}/8)}
                         +2\varepsilon_t\right).
\end{align*}
Integrating from \(0\) to \(1\) and using
\(\vartheta_{\mathrm{in}}\ge1/2\), we obtain the upper bound
\[
  e^{-s/2}+s\|\mathsf b_{\mathrm{out}}\|
       \big(e^{-s g_{\mathrm{ph}}/8}+2\varepsilon_t e^{-s/2}\big)\le\ct_1 e^{-c s^{.98}}
\]
for the left side of \eqref{local:det-trace}. Indeed
\(s^{.02}=t^{-.001}\ge d^{.001 A}\), so
\(s g_{\mathrm{ph}}\ge s^{.98}\). The factor \(s\) is absorbed
by decreasing the absolute constant \(c>0\).
\end{proof}

\begin{lemma}[Trace remainder]\label{local:hessian}
For finite Hermitian matrices let \(F(A)=\Tr e^A\) and
\(G_Y(A)=\Tr(Y^2 e^A)\). For \(\|D\|+\|X\|\le1\),
\begin{align}
 F(A+D+X)-F(A+D)
 &\le\Tr(Xe^A)+\ct\sqrt{G_X(A)(G_D(A)+G_X(A))}\notag\\
 &\hspace{11mm}+\ct\|X\|(G_D(A)+G_X(A)).
                                                        \label{local:mixed}
\end{align}
In particular with \(D=0\) the remainder is at most \(\ct G_X(A)\).
\end{lemma}

\begin{proof}
By the derivative calculation in Lemma~\ref{seed:traceineq},
\(F'(A)[X]=\Tr(Xe^A)\) and the Hessian is positive semidefinite
with \(F''(A)[Y,Y]\le G_Y(A)\). Hence
\begin{align*}
 |F''(A)[Y,Z]|&\le\sqrt{G_Y(A)G_Z(A)},\\
 \left|\frac{\dd}{\dd v}G_Y(A+vZ)\right|
  &\le\|Y\|\sqrt{G_Y(A+vZ)G_Z(A+vZ)} .
\end{align*}
Here the second line applies the first to \(Y^2,Z\) and uses
\(Y^4\preceq\|Y\|^2Y^2\).
For \(0\le v\le1\) and \(\|Z\|\le1\), the choice \(Y=Z\)
gives \(G_Z(A+vZ)\le e^v G_Z(A)\). If \(X\ne0\) then
\(G_X(A+vZ)>0\). Dividing the derivative bound for \(Y=X\)
by twice its square root and integrating yields
\[
 \sqrt{G_X(A+vZ)}
 \le\sqrt{G_X(A)}+
       \tfrac12\|X\|\int_0^v e^{w/2}\sqrt{G_Z(A)}\,\dd w
 \le\sqrt{G_X(A)}+\ct\|X\|\sqrt{G_Z(A)} .
\]
This also holds for \(X=0\). Take
\(Z=D+uX,\ 0\le u\le1\), and integrate the Hessian in \(v\).
Since \(G_Z(A)\le2(G_D(A)+G_X(A))\),
\begin{align*}
 |F'(A+Z)[X]-F'(A)[X]|
 &\le\int_0^1\sqrt{G_X(A+vZ)G_Z(A+vZ)}\,\dd v\\
 &\le\ct\sqrt{G_X(A)G_Z(A)}+\ct\|X\|G_Z(A).
\end{align*}
Integration in \(u\) proves \eqref{local:mixed}.
\end{proof}

\begin{proposition}[Phase trace bound]\label{local:phase-step}
Given the past before a batch as in Lemma~\ref{local:det}, there
is an upper bound \(F_B^{\mathrm{loc}}\) for the new phase trace, using
just the cell list of \(B\) in this batch, such that
\begin{equation}\label{local:phase-factor}
       \E'(1+F_B^{\mathrm{loc}})\le
          (1+\ct p_{\circ} t^{1/40}+\ct e^{-c s^{.98}})(1+F_B).
\end{equation}
\end{proposition}

\begin{proof}
An empty active block gives identically zero trace, so suppose
it is nonempty. Use \(A,\mathsf b\) from Lemma~\ref{local:det},
and write \(x^\chi=(Z^\phi)_C\) for the selected trials. By
Lemma~\ref{local:matching} and interlacing we may take
\[
  F_B^{\mathrm{loc}}=
    \frac{e^{\ct_1 s\varepsilon_t-s \vartheta_{\mathrm{in}}}}{|C|}
        \max_{\chi}\Tr\exp(s(A+\mathsf b+x^\chi)).
\]
Break ties between maximizing choices by a fixed ordering of the
finite set of assignments. With \(x\) the maximizing matrix, its
choice is measurable from the old history and this list alone.
For any Hermitian \(Y\),
\[
 (Y^2)_{CC}-(Y_{CC})^2=Y_{C,C^c}Y_{C,C^c}^*\succeq0 .
\]
Hence \eqref{local:batch-bounds} applies to \(x\), and
\eqref{local:b-moment} to the compression of \(\mathsf b\).
We may use Lemma~\ref{local:hessian} with arguments
\(sA,s\mathsf b,sx\), since
\[
 s(\|\mathsf b\|+\|x\|)
 \le\ct t^{-1/20}(t^{1/2}+t^{1/4-1/64})\le1 .
\]
As \(A\) is fixed before the batch, the linear term satisfies
\[
 \E'\Tr(sx e^{sA})\le s\|\E'x\|\Tr e^{sA}
  \le (\ct p_{\circ}s t^{1/8}+s\varepsilon_t)\Tr e^{sA}.
\]
Let \(Z_A=\Tr e^{sA}\), \(U=G_{sx}(sA)\) and
\(V_0=G_{s\mathsf b}(sA)\). Since \(e^{sA}\) is fixed in
the conditional expectation,
\begin{align*}
 \E' U
 &=s^2\Tr((\E' x^2)e^{sA})
       \le s^2(\ct p_{\circ} t^{1/4}+\varepsilon_t)Z_A,\\
 \E' V_0
 &=s^2\Tr((\E'\mathsf b^2)e^{sA})
       \le \ct s^2p_{\circ} Z_A.
\end{align*}
The two remainders in \eqref{local:mixed} involve the same
observations in \(x\) and \(\mathsf b\). Cauchy--Schwarz and
the pointwise bound on \(x\) give
\begin{align*}
 Z_A^{-1}\E'\sqrt{U(U+V_0)}
 &\le Z_A^{-1}\sqrt{(\E'U)\E'(U+V_0)}\\
 &\le\ct s^2\sqrt{(p_\circ t^{1/4}+\varepsilon_t)
                           (p_\circ+\varepsilon_t)}\\
 &\le\ct' s^2\big(p_\circ t^{1/8}+\sqrt{\varepsilon_t}\big),\\
 Z_A^{-1}\E'[\|sx\|(U+V_0)]
 &\le\ct s^3 t^{1/4}L_g(p_\circ+\varepsilon_t).
\end{align*}
Here \(0\le p_\circ\le1\), so the cross terms in the radicand
sum to at most \(3\varepsilon_t\). Polynomial multiples of
\(\sqrt{\varepsilon_t}\) are again bounded by \(\ct e^{-c/\sqrt t}\).
With \(s=t^{-1/20}\) and \(L_g\le t^{-1/64}\), the exponents
in the linear and two remainder terms are bounded below by
\[
    1/8-1/20=3/40,\qquad
    1/8-2/20=1/40,\qquad
    1/4-3/20-1/64=27/320>1/40 .
\]
For \(\Tr e^{s(A+\mathsf b)}\) use \eqref{local:det-trace}.
By \eqref{local:space} and eigenvalue comparison,
\(e^{-s\vartheta_{\mathrm{in}}}\Tr e^{sA}/|C|
 \le e^{s\varepsilon_t}F_B\). Consequently
\[
 \E'F_B^{\mathrm{loc}}\le
 e^{(\ct_1+1)s\varepsilon_t}
   \big[(1+\ct p_{\circ}t^{1/40}+\ct e^{-c/\sqrt t}) F_B+\ct e^{-c s^{.98}}\big],
\]
which proves \eqref{local:phase-factor}.
\end{proof}

\subsection{The window trace and simultaneous alarms}

Use the comparison from the beginning of the window, including
those layers where its cubes are not yet tested. For a prescribed
translate \(B\) of side \(L(\tau)\), take
\[
       s=\tau^{-.049},\qquad
       F_B=|B|^{-1}\Tr\exp\big(s(H_{\mathrm{win}})_B\big).
\]
This notation is local to the window calculation. Initially
\(H_{\mathrm{win}}=0\) and \(F_B\le1\). The trace does not increase
at a pure compression or a charged protection, by
\eqref{local:charge} and interlacing. At \eqref{local:window-trigger},
\begin{equation}\label{local:window-payoff}
           F_B\ge |B|^{-1}\exp(\tau^{-1/500}/2).
\end{equation}

\begin{proposition}[Window trace bound]\label{local:window-step}
At a batch of any layer in the window there is an upper bound for
the updated window trace using just the cell list of \(B\) in that
batch, with
\begin{equation}\label{local:window-factor}
     \E'(1+F_B^{\mathrm{loc}})\le
       (1+\ct p_{\circ}\tau^{.009}+\ct e^{-c\tau^{-2/5}})(1+F_B).
\end{equation}
\end{proposition}

\begin{proof}
If \(B\) has no active sites, its trace is zero thereafter.
Otherwise put \(D=J\cap B\), \(D'=J'\cap B\) and
\(A=s(H_{\mathrm{win}})_{DD}\) with \(J'\) the new active set
before pure freezing. By \eqref{windows:comparison} and
Lemma~\ref{local:matching}, for some choice in
\eqref{local:positive-trial} and \(\epsilon=\exp(-c\tau^{-2/5})\),
\[
 s(H_{\mathrm{win}}^{\mathrm{new}})_{D'D'}
 \preceq [A+s(E_b^\chi)_{DD}]_{D'D'} + s\epsilon I_{D'} .
\]
Comparison of ordered eigenvalues and interlacing under the
compression \(D\to D'\) give the upper bound
\[
 F_B^{\mathrm{loc}}
   = |B|^{-1} e^{s\epsilon}\max_\chi
          \Tr\exp\left(A+s(E_b^\chi)_{DD}\right).
\]
Here the trace on the right is on the fixed old coordinates in
\(D\), even though \(D'\) can depend on the whole batch.
Choose a maximizer as in Proposition~\ref{local:phase-step}.
For it Lemma~\ref{local:batch} gives the hypotheses of
Lemma~\ref{windows:increments}. In particular
\(X=s(E_b^\chi)_{DD}\) satisfies
\(\|X\|\le\ct\tau^{.16-.049}=\ct\tau^{.111}\) and
\begin{align*}
 \|\E'X\|+\|\E' X^2\|
 &\le \ct p_{\circ}(\tau^{15/256-.049}+\tau^{30/256-.098})
                         +\ct e^{-c'\tau^{-2/5}}\\
 &=\ct p_\circ(\tau^{.00959375}+\tau^{.0191875})
                         +\ct e^{-c'\tau^{-2/5}}
\end{align*}
by \eqref{windows:tracecost}. Lemma~\ref{local:hessian} with
zero deterministic perturbation now yields
\begin{align*}
 |B|e^{-s\epsilon}\E' F_B^{\mathrm{loc}}
 &\le \Tr e^A +\Tr((\E'X)e^A)+\ct\Tr((\E'X^2)e^A)\\
 &\le \big(1+\|\E' X\|+\ct\|\E'X^2\|\big)|B|F_B .
\end{align*}
Each power of \(\tau\) exceeds \(.009\), and
\(e^{s\epsilon}\le1+\ct e^{-c''\tau^{-2/5}}\). This proves
\eqref{local:window-factor}.
\end{proof}

For the signed test, take the two traces of
\eqref{history:trace} separately, using the trials
\eqref{local:positive-trial} with \(u=t\). The matching error
in Lemma~\ref{local:matching} is \(\varepsilon_t\).
Lemma~\ref{local:batch} gives the hypotheses of
Lemma~\ref{history:temporary} for the maximizing trial for
either sign, conditional also on the earlier raw lists.
Thus \eqref{history:trace} applies to the actual choice of
observation cells.

\begin{lemma}[Products for successively revealed lists]\label{local:product}
For a batch \(b\), let \(\mathscr H_{b-1}\) contain the entire
history before its first slot choice. Given that history, order
the disjoint lists of cells, and let \(\mathscr L_{i,b}\) be the
slots and raw answers of list \(i\). Use the filtration
\[
 \mathscr G_{b,0}=\mathscr H_{b-1},\qquad
 \mathscr G_{b,j}=\mathscr G_{b,j-1}\vee\sigma(\mathscr L_{j,b})
 \quad(1\le j\le k).
\]
The history \(\mathscr H_b\) includes \(\mathscr G_{b,k}\), the
other data of the batch, all its decisions and any intervening
observations before the next batch. Suppose \(Y_{j,b}\ge0\)
is \(\mathscr G_{b,j}\)-measurable and
\[
 \E[Y_{j,b}\mid\mathscr G_{b,j-1}]\le D_{j,b}
\]
for nonnegative \(\mathscr H_{b-1}\)-measurable \(D_{j,b}\).
Then
\begin{equation}\label{local:product-bound}
 \E\left[\prod_{j=1}^k Y_{j,b}\,\middle|\,\mathscr H_{b-1}\right]
      \le \prod_{j=1}^k D_{j,b}.
\end{equation}
\end{lemma}

\begin{proof}
For \(1\le r\le k\), successive conditioning gives
\begin{align*}
 \E\left[\prod_{j=1}^r Y_{j,b}\,\middle|\,\mathscr H_{b-1}\right]
 &=\E\left[\left(\prod_{j<r}Y_{j,b}\right)
          \E[Y_{r,b}\mid\mathscr G_{b,r-1}]
                         \,\middle|\,\mathscr H_{b-1}\right]\\
 &\le D_{r,b}\,
       \E\left[\prod_{j<r}Y_{j,b}\,\middle|\,\mathscr H_{b-1}\right].
\end{align*}
Apply this from \(r=k\) down to \(r=1\). The last inequality uses
measurability of \(D_{r,b}\) before \emph{any} of the current lists
is exposed. The single-list laws in Section~\ref{sec:update} allow
conditioning on \(\mathscr G_{b,r-1}\), which contains no approval
decision for the present batch.
\end{proof}

\begin{theorem}[Joint alarms]\label{local:alarms}
Fix one of the three tests and take \(k\) prescribed translates
of the corresponding cube, at pairwise distance at least
\(100K(u)\). For the phase and signed tests \(u=t\) is the
layer clock. For the window test \(u=\tau\) is the final clock
of the target layer. Assume the starting bounds of the
respective tests, \eqref{local:charge} at intervening protections
in a window, and Assumption~\ref{local:input} for all steps used.
At the beginning of the layer for the first two tests
and at the beginning of the window for the last, the conditional
probability that all prescribed cubes signal is at most
\begin{equation}\label{local:joint}
 \begin{cases}
        \exp(-ck t^{-1/120}) &\text{for phase or signed tests},\\
        \exp(-ck \tau^{-1/500}) &\text{for the window test}.
 \end{cases}
\end{equation}
This holds up to stopping at loss of the hypotheses. It includes
the final tested batch if that batch has the stated trial and
comparison bounds using its pre-batch inputs. It allows different
alarm times and arbitrary additional pure freezes.
\end{theorem}

\begin{proof}
For the signed test fix a sign for each prescribed cube. Use
\(U_{i,b}=1+F_{i,b}\) for the trace of cube \(i\) after batch
\(b\), with the chosen sign when applicable. At the first alarm
of a cube hold its factor at the value just before the pure
freezes, including that alarm's increment. In the signed case
the stopping time is the first alarm in either direction. We
bound the event on which the prescribed sign attains the level
at that time. For the phase test the bound at the old state
follows from Proposition~\ref{local:phase-global} at the last
check. In a window the trace is followed from the opening of
the window, including layers preceding the first test. Between
batches a pure freeze or a protection satisfying
\eqref{local:charge} can only decrease a running window trace.
Thus the first test at the start of the target layer requires
no positive increment. A window opened at the target layer
starts with zero comparison matrix. In particular
\(U_{i,0}\le2\) in every case.

\paragraph{Conditional product estimate.}
With the filtration of Lemma~\ref{local:product}, let
\(R_{i,b}\) be the indicator that cube \(i\) is still running
just before batch \(b\). It is \(\mathscr H_{b-1}\)-measurable.
The lists are disjoint, since \(K(t)\le K(u)\) and the cubes are
separated by at least \(100K(u)\). Let \(a_b\ge1\) be the
multiplier in \eqref{local:phase-factor},
\eqref{local:window-factor} or \eqref{history:trace}, according
to the test. In particular, Proposition~\ref{local:window-step}
bounds the window factor even when the retained set depends
on answers outside this list. It is fixed by the history before the batch.
For the signed trace the bound \(\E'F^{\mathrm{loc}}\le a_bF\)
also gives \(1+\E'F^{\mathrm{loc}}\le a_b(1+F)\). Define
\[
 \begin{aligned}
 a_{i,b}&=1+R_{i,b}(a_b-1),\\
 Y_{i,b}&=(1-R_{i,b})U_{i,b-1}
               +R_{i,b}(1+F^{\mathrm{loc}}_{i,b}).
 \end{aligned}
\]
The upper bound \(Y_{i,b}\) uses a maximum over choices on the
current list. It is measurable given \(\mathscr G_{b,i}\),
although the actual choice may depend on all the lists.
By the three trace estimates,
\[
 \E[Y_{i,b}\mid\mathscr G_{b,i-1}]
       \le a_{i,b}U_{i,b-1}.
\]
For the signed record the entries on previously removed sites
remain in the trace. For the other tests, interlacing bounds
the trace after any further pure freezes by the trace before
those freezes. In either case \(U_{i,b}\le Y_{i,b}\) on every
path for which the comparison is valid.

Let \(V_b=\prod_i U_{i,b}\) until all alarms have occurred or
the observations are terminated. After all alarms, keep the
product constant. If a hypothesis fails before completion, set
\(V_b=0\) thereafter. Credit a final batch only when the inputs
at its start give trials on the full set of answers and the
comparison through the credited test is valid. In particular, if
a comparison fails within the batch, no alarm requiring it is
credited. On such paths the zero product is bounded by the same
nonnegative local upper bounds. With unit multipliers after
termination, \eqref{local:product-bound} gives
\[
 \E[V_b\mid\mathscr H_{b-1}]
 \le \E\left[\prod_i Y_{i,b}\,\middle|\,\mathscr H_{b-1}\right]
 \le V_{b-1}\prod_i a_{i,b}
\]
on running histories, and the last inequality holds trivially
after termination. In particular, for
\[
 D_b=\prod_{v=1}^b\prod_{i=1}^k a_{i,v},\quad D_0=1,
 \qquad Z_b=V_b/D_b ,
\]
we obtain
\[
 \E[Z_b\mid\mathscr H_{b-1}]
   =\frac{\E[V_b\mid\mathscr H_{b-1}]}
           {D_{b-1}\prod_i a_{i,b}}
   \le Z_{b-1}.
\]
This division uses predictability. No conditional law has been
restricted to the paths on which a test succeeds.

\paragraph{Cost and probability of the alarms.}
Take a deterministic last batch \(b_*\), allowing idle batches
after stopping. By \eqref{local:cost}, and since
\(s^{.98}=t^{-.049}\) in the phase test, for each \(i\)
\begin{align*}
 \sum_{b\le b_*}\log a_{i,b}
 &\le \ct u^{.009}\sum_{b\le b_*}p_{\circ,b}
            +\ct b_* e^{-c u^{-.049}}\\
 &\le \ct u^{.008}
      +\ct \exp\big(\ct_q d^3\log(2/u)-c u^{-.049}\big)
      =:\eta(u,d)=o_d(1).
\end{align*}
Here the powers multiplying the selection probability are
\(1/40,3/40,.009\), respectively, for the phase, signed and
window tests. The exponent \(.049\) is the smallest of the
three powers in the exponential errors. The bound is uniform
for \(u\le T_0\). Indeed, for any fixed \(a>0\) with \(Aa>3\),
\[
 \sup_{0<u\le T_0}d^3 u^a\log(2/u)
 = d^{3-Aa}\log(2d^A)=o_d(1),
\]
by monotonicity in this range. Consequently
\[
 \E[V_{b_*}\mid\mathscr H_0]
 \le e^{k\eta(u,d)}\E[Z_{b_*}\mid\mathscr H_0]
 \le 2^k e^{k\eta(u,d)}.
\]
By \eqref{local:phase-payoff}, \eqref{local:window-payoff}
and the signed threshold, each successful factor on the event
under consideration is at least
\[
 \exp\!\big(\tfrac12u^{-\alpha_*}-\ct d^3\log(2/u)\big),
 \qquad
 \alpha_*=\begin{cases}1/120&\text{phase or signed},\\
                         1/500&\text{window}.
          \end{cases}
\]
The volume loss uses \(|B^{+4L(u)}|\le(9L(u))^d\). Markov's
inequality applied to \(V_{b_*}\), with a union over at most
\(2^k\) choices of signs, gives
\begin{align*}
 \PP(\text{all prescribed alarms}\mid\mathscr H_0)
 &\le 4^k \exp\!\left(k\eta(u,d)-\tfrac12k u^{-\alpha_*}
                             +\ct k d^3\log(2/u)\right)\\
 &\le \exp(-c k u^{-\alpha_*}).
\end{align*}
The last step uses the uniform bound above with \(a=1/500\).
This proves \eqref{local:joint}, including the signed estimate
used by Corollary~\ref{history:joint}.
\end{proof}

\begin{corollary}\label{local:sites}
Consider a layer starting at \(t\), and \(k\) prescribed sites at
mutual distances greater than \(t^{-40d^2}\).
Condition no later than the start of the window ending at \(qt\).
The probability that the union of the three kinds of signaling
cubes in this layer meets every \(Q_{t^{-32d^2}}\) about the
specified sites is at most \(t^{4d^{25}k}\).
\end{corollary}

\begin{proof}
For each site specify a test type, a point of its
\(t^{-32d^2}\)-neighborhood, and the position of that point in a
test cube of the chosen type. The number of choices per site is
at most
\[
 M_t=3(3t^{-32d^2})^d(3K(qt))^d,\qquad
 K(qt)\le t^{-15d^2}.
\]
The last bound follows from
\(192(d+1)q^{-14d^2}t^{d^2}<1\). Hence any two resulting cubes
are separated by at least
\[
 t^{-40d^2}-2t^{-32d^2}-2K(qt)>100K(qt).
\]
In a fixed specification choose a most frequent test, breaking
ties in a fixed order. Its \(k'\ge k/3\) cubes form a deterministic
sublist. Denote their joint alarm event by \(D\), the initial
history in the statement by \(\mathscr H\), and the history at
the start of that test by \(\mathscr H'\). Since
\(\mathscr H\subseteq\mathscr H'\), \eqref{local:joint} gives
\[
 \PP(D\mid\mathscr H)
   =\E[\PP(D\mid\mathscr H')\mid\mathscr H]
   \le e^{-c k' t^{-1/500}}.
\]
The logarithm of the union bound is therefore at most
\[
 k\log M_t-ck t^{-1/500}/3
 \le \ct k d^3\log(2/t)-c' k t^{-1/500}
 \le -4d^{25}k\log(1/t),
\]
since \(d^{25}T_0^{1/500}\log(2/T_0)=o_d(1)\).
\end{proof}

\subsection{Scalar records}

The scalar tests use signed real and imaginary parts of entries.
Each record has its own stopping time. We allow an explicit error
in replacing its increment by a local trial.

\begin{lemma}[Joint Bennett bound]\label{local:bennett}
Fix \(k\) roots and at each root one real record starting at zero
with alarm level \(h_i>0\). These records are sums of the actual
increments. At each batch let the lists of cells for the roots be
disjoint, fixed by the past, with raw data exposed as above.
For each still running record \(i\), suppose its actual increment
is at most
\[
             e_{ib}+\max_{\chi} X_{ib}^\chi
\]
in batch \(b\). The finite list of trial values uses only
the old state and the raw data of its own cells. With the
filtration of Lemma~\ref{local:product}, assume for every
measurable selection \(X\) from this list that, conditionally
on \(\mathscr G_{b,i-1}\),
\begin{equation}\label{local:scalar}
           |X|\le B_i,\qquad
           \E'X\le a_{ib},\qquad \E'X^2\le \mathsf v_{ib}.
\end{equation}
The positive \(B_i\) are fixed initially. The nonnegative
\(e_{ib},a_{ib},\mathsf v_{ib}\) are known before the batch and satisfy
pathwise
\[
      \sum_b e_{ib}\le e_i,\qquad
      \sum_b a_{ib}\le a_i,\qquad
      \sum_b \mathsf v_{ib}\le \mathsf v_i
\]
with limits fixed initially. Use zero increments and charges after
stopping a record, retaining its last value. Define
\(\psi(x)=e^x-1-x\). For any fixed \(\zeta_i>0\), the probability
that all \(k\) records reach their levels, conditional on the
history at the start, is at most
\begin{equation}\label{local:bennett-tail}
 \exp\left(\sum_{i=1}^k
    \left[-\zeta_i(h_i-e_i-a_i)
          +\frac{\psi(\zeta_i B_i)}{B_i^2}\mathsf v_i\right]\right).
\end{equation}

In particular consider layers \(S^2<t\le S\le T_0\), also allowing
a single layer \(t=S\). Suppose the roots have mutual distances
greater than \(S^{-40d^2}\) and their trials require only the
current cells meeting the respective balls of radius \(S^{-32d^2}\).
Allow at most \(M\le S^{-\ct d^3}\) real records per root, counting
different signs separately. If for every such record
\begin{equation}\label{local:bennett-parameters}
      B_i\ge S^{1/800},\qquad h_i/B_i\ge d^{26},\qquad
      a_i,\mathsf v_i\le S^{.01},\qquad e_i\le h_i/2 ,
\end{equation}
then the conditional probability that at least one record per
root reaches its level is at most \(S^{4d^{25}k}\). The sets of
possible records or their containing lists must be specified at
the beginning.
\end{lemma}

\begin{proof}
Stop each record upon first reaching its level if it has not
already stopped. Let \(M_{ib}\) be its accumulated value through
batch \(b\). For \(|x|\le B_i\) the series for the exponential
gives
\[
 e^{\zeta_i x}-1-\zeta_i x
 \le x^2\sum_{\ell\ge2}\frac{\zeta_i^\ell B_i^{\ell-2}}{\ell!}
 =x^2 B_i^{-2}\psi(\zeta_i B_i).
\]
Let \(X_{ib}\) be a maximizing trial, using a fixed rule for ties.
For a stopped record take \(X_{ib}=0\) and zero charges. With
\[
 c_{ib}=\zeta_i(e_{ib}+a_{ib})
                     +B_i^{-2}\psi(\zeta_i B_i)\mathsf v_{ib},
 \qquad
 Y_{i,b}=\exp\{\zeta_i(e_{ib}+X_{ib})-c_{ib}\},
\]
the conditional bound \eqref{local:scalar} implies
\begin{align*}
 \E[Y_{i,b}\mid\mathscr G_{b,i-1}]
 &\le e^{\zeta_i e_{ib}-c_{ib}}
  \big(1+\zeta_i a_{ib}+B_i^{-2}\psi(\zeta_i B_i)\mathsf v_{ib}\big)
 \le 1 .
\end{align*}
In particular, the process
\[
 Z_b=\exp\left(\sum_i\zeta_i M_{ib}-\sum_i\sum_{v\le b}c_{iv}\right),
 \qquad Z_0=1 ,
\]
satisfies
\[
 \E[Z_b\mid\mathscr H_{b-1}]
 \le Z_{b-1}\E\left[\prod_iY_{i,b}\,\middle|\,\mathscr H_{b-1}\right]
 \le Z_{b-1}
\]
by \eqref{local:product-bound}. The first inequality is pointwise
before taking expectations, because the recorded increments are
dominated by the trial maxima. The convention on loss of a
hypothesis is that of Theorem~\ref{local:alarms}. On the event
that all levels have been reached by the last batch \(b_*\),
\[
 Z_{b_*}\ge\exp\left(\sum_i
 \left[\zeta_i(h_i-e_i-a_i)-
                  B_i^{-2}\psi(\zeta_i B_i)\mathsf v_i\right]\right).
\]
Since \(\E[Z_{b_*}\mid\mathscr H_0]\le1\), conditional Markov
gives \eqref{local:bennett-tail}. The same conclusion for an
unbounded number of batches follows by taking the increasing
union over finite horizons.

For \(S^2<t\le S\), \(K(t)\le\ct d S^{-28d^2}\le S^{-29d^2}\).
Hence \(2(S^{-32d^2}+K(t))<S^{-40d^2}\), so the cell lists
are disjoint. Choose \(\zeta_i=\log(1/S)/(400B_i)\). The two
positive costs
\(\zeta_i a_i\) and \(B_i^{-2}\psi(\zeta_i B_i)\mathsf v_i\) are
bounded respectively by
\[
     \frac{\log(1/S)}{400}S^{.01-1/800},
                 \qquad S^{.01-2/800-1/400} .
\]
Both are \(o_d(1)\) since \(.01-2/800-1/400=.005\).
By \eqref{local:bennett-parameters},
\(-\zeta_i(h_i-e_i)\le-d^{26}\log(1/S)/800\).
Taking the union over the \(M^k\) possible choices gives
\[
 M^k\exp\big\{-k d^{26}\log(1/S)/800+k o_d(1)\big\}
 \le S^{k(d^{26}/800-\ct d^3-o_d(1))}\le S^{4d^{25}k}. \qedhere
\]
\end{proof}

In the particular case of at most one selected candidate within
the local ball, as for \(Q_{10L(t)}\) about a fixed root, suppose
the trial is zero if there is no such candidate, and let
\(x_z^\chi\) denote the trial at a selected \(z\), computed from
its answer and the decision \(\chi\).
Assume \(|x_z^\chi|\le B_i\) and, for each family of allowable
single-site answer laws and each choice as a function of the
answer, that
\[
 \sup_{0\le c_z\le1}\sum_z c_z\E_z x_z^\chi\le A_b,\qquad
                \sum_z\E_z |x_z^\chi|^2\le V_b .
\]
For \(p_\circ>0\), let \(c_z=\PP'(z\text{ selected})/p_\circ\).
When at most one center is selected, the disjoint alternatives
and the marginal averaging in Lemma~\ref{local:batch} give
\[
 \E' X=p_\circ\sum_z c_z\E'_z x_z^\chi\le p_\circ A_b,\qquad
 \E' X^2=p_\circ\sum_z c_z\E'_z |x_z^\chi|^2\le p_\circ V_b .
\]
Here each conditional law is the one appropriate to the type
of \(z\). For \(p_\circ=0\) both moments vanish. Thus take
\(a_{ib}=p_\circ A_b\) and \(\mathsf v_{ib}=p_\circ V_b\).
For instance, if \(A_b,V_b\le\ct t^{1/64}\), then
\eqref{local:cost} with lower endpoint \(S^2\) gives
\[
 \sum_b(a_{ib}+\mathsf v_{ib})
 \le\ct_q d^4\log^2(2/S)S^{1/64}\le S^{.01}.
\]
Indeed, \(d^4 S^{1/64-.01}\le S^{1/64-.01-4/A}\) and
\(1/64-.01-4/A>0\). Per-batch errors \(\ct e^{-c/\sqrt t}\)
give a total bounded by
\[
 \ct\exp\big(\ct'd^3\log(2/S)-cS^{-1/2}\big)
 \le e^{-c''/\sqrt S}
 \le \tfrac12d^{26}S^{1/800}\le h_i/2
\]
under \eqref{local:bennett-parameters}.

Whenever a decision based on the present answers can change the
increment credited in the terminating batch, its possible effects
must already be included in the trials. In particular, omitting a
term because of a nomination revealed in that batch requires the
single-site moment estimates for the resulting truncated record.
Keeping the increment and stopping subsequent updates only uses
the predictable running indicator.

\subsection{Stopping the scalar records}

The cavities and off-diagonal entries must remain close to
their initial values through arbitrarily many layers. For the
fourth power of a row the strict decrease of the variance at
a layer boundary will suffice to maintain a uniform bound.

\paragraph{Scale hierarchy guide.}
Keep the constants in \eqref{marks:grid} and \eqref{marks:geometry}
and the weight \(\varpi_{ij}=(1+\dist_\infty(i,j))^{s_0}\)
with \(s_0=1/(2000A(d^{35}+1))\). In the rest of this section \(u\)
denotes the entry threshold. Use
\begin{equation}\label{stop:parameters}
 \begin{gathered}
   u=d^{-48},\qquad m_0=d^{-.29},\qquad S_l=T_0^{2^l},\\
   \delta_l^{\mathrm{grp}}=d^{-49}/(l+1)^2,\qquad \delta_{\mathrm{row}}=(1-\sqrt q)/100 .
 \end{gathered}
\end{equation}
Group \(l\ge0\) consists of the layers with
\(S_{l+1}=S_l^2<T\le S_l\), restricted to the finite run. The
first three records below use the summable thresholds
\(\delta_l^{\mathrm{grp}}\), whereas the row record restarts
with threshold \(\delta_{\mathrm{row}}\) at each layer.
Choose the allowed cavity region once, as a compact neighborhood
of the reference values in the open lower half-plane.

Use the endpoint multiplier \(\upsilon_i\) in \eqref{update:end}
for the temporary correction. For a batch this uses the solution
at the joint reports, with \(p'_i=b/(\kappa_i+b(1-\mu'_i))\)
computed from the old cavity. The change of report at a single
center \(\alpha\) creates no multiplier on its incident off-diagonal
entries, by \eqref{update:rank}. The approximation by separate
observations uses Theorem~\ref{update:batch}. For the second
correction on retained endpoints use \(\upsilon_i^+\) from
\eqref{ordinary:joint}, equal to one in the absence of installation.

Initialize \(g_i=1\) at each active site at the beginning of
a group. Initialize \(\gamma_i=1\) at the beginning of each
layer. In a batch with retained set \(J_0\) the rules are
\[
 \begin{aligned}
 (g_i^\circ,\gamma_i^\circ)&=\upsilon_i(g_i,\gamma_i)
                          &&(i\in J),\\
 (g_i^+,\gamma_i^+)&=\upsilon_i^+(g_i^\circ,\gamma_i^\circ)
                          &&(i\in J_0).
 \end{aligned}
\]
The logarithms of these products are sums of the branches of the
individual logarithms vanishing at one. A scheduled protection
precedes the opening of new records. At an interior protection
of a group, keep \(g_i\) fixed on surviving sites.

In ordinary batches of a group keep the sums of the increments of
\begin{equation}\label{stop:quantities}
       \kappa_i,\qquad \log g_i,\qquad
                  \mathscr V_{ij}=\varpi_{ij}\frac{W_{ij}}{g_i g_j}
                       \quad (i\ne j).
\end{equation}
These sums exclude changes at protection. For a pair use a copy
at each endpoint, with the other endpoint as the column index.
For complex quantities use four real records, obtained by taking
both signs of the real and imaginary parts. Each real record starts
at zero and has alarm level \(\delta_l^{\mathrm{grp}}\). At the start of a layer set
up a further real record, with level \(\delta_{\mathrm{row}}\),
for the signed increments of
\begin{equation}\label{stop:record4}
              F_i=T^{1/2}\sum_{j\in J}
                    \left|\frac{W_{ij}}{\gamma_i\gamma_j}\right|^4 .
\end{equation}
Let \(F_i^\circ\) be the temporary value, using every old column
and the temporary products. For a row retained after nominations
the recorded increment is
\(\Delta_i=F_i^\circ-F_i+U_{4,i}\), with \(U_{4,i}\) as in
\eqref{ordinary:row4}. In fact, extending \(\widetilde Y\)
by zero at omitted pairs, \eqref{ordinary:divide} yields, for
\(i\in J'\subseteq J_0\),
\begin{align*}
 F_i+\Delta_i
 &= \sqrt T\sum_{j\in J}
   \left|\frac{W^{\mathrm{tmp}}_{ij}+\widetilde Y_{ij}}
                    {\gamma_i^\circ\gamma_j^\circ}\right|^4,\\
 F_i+\Delta_i-F_i^{\mathrm{new}}
 &=\sqrt T\sum_{j\in J\setminus J'}
   \left|\frac{W^{\mathrm{tmp}}_{ij}+\widetilde Y_{ij}}
                     {\gamma_i^\circ\gamma_j^\circ}\right|^4\ge0 .
\end{align*}
Thus summing the recorded increments bounds the actual increase,
also when later pure freezes delete additional columns.

An endpoint is nominated if it belongs to the affected active
set of an actual ordinary or information hit. In
\eqref{stop:quantities} put the entire current increment equal
to zero when any of its endpoints is nominated. In
\eqref{stop:record4} do this only if the row site is nominated.
In particular the temporary change on a nominated column is
included at every nonnominated row. A nominated site leaves
the active set regardless of the decision on the installation.
For a record with nonnominated endpoints count the complete
increment even if one of the endpoints leaves in response to
an alarm in this batch. Test all records, and freeze every
remaining active root signaling by these rules. A pair alarm
therefore freezes both endpoints still active. These freezes
do not change a numerical diagonal. From the next batch on
a record with a removed endpoint has zero increments.

\paragraph{The increments at a single batch.}
Before an ordinary batch we impose, for \(i,j\in J\),
\begin{equation}\label{stop:input}
\begin{gathered}
 |\log g_i|\le1/4,\qquad |\log\gamma_i|\le1/2,\qquad
             \Phi_i=T^{1/2}\sum_{j\in J}|W_{ij}|^4\le 1,\\
 \varpi_{ij}|W_{ij}|\le m_0,\qquad
  \varpi_{ij}|W_{ij}|\le 2u\quad(i\ne j,\ j\notin H_0(i)),\\
              \mathcal T_i(J,J)\le \ct_R T^{1/64}.
\end{gathered}
\end{equation}
We assume also coherence, the compact cavity bounds, the phase
gap and the geometric estimates used in Sections~\ref{sec:update}
and~\ref{sec:ordinary}. In particular the last line of
\eqref{stop:input} refers to \eqref{windows:returns} at the checked
old state. To check the endpoint products in the trials, apply
\eqref{update:profile} and \eqref{update:end} at that same state.
For either answer at any center, even at a nominated endpoint,
\[
 |\log \upsilon_i|\le\ct |x_i^{[\alpha]}|
   \le\ct'|\Delta|\big(|W_{i\alpha}|^2+L_g T^{1/2}\big)
   \le\ct''(m_0^2+T^{1/4})=o_d(1).
\]
By Theorem~\ref{update:batch} the estimate persists for the
joint temporary reset, with an exponentially small error.
On surviving endpoints \(\log\upsilon_i^+=O(\rho)\)
by \eqref{ordinary:small} and \eqref{ordinary:joint}.
Thus (even in a batch causing an alarm) every product used
in the increments and its reciprocal is bounded by three.

\begin{lemma}\label{stop:trials}
Under \eqref{stop:input} and the hypotheses just stated,
each real increment at a prescribed root \(i\) is bounded above
by a local trial maximum with error \(\ct\exp(-c/\sqrt T)\) as in
Lemma~\ref{local:bennett}. Use the cells meeting \(Q_{10L(T)}(i)\).
Let \(p_{\circ}\) be the selection bound of Lemma~\ref{local:schedule}.
For every measurable choice \(X\) among the trials we have
\begin{align}
  |\E' X|+\E' X^2
       &\le\ct_R p_{\circ}T^{1/64}+\ct\exp(-c/\sqrt T),\label{stop:mom}\\
  |X|&\le\begin{cases}
   \ct_R u^2 T^{\beta s_0/d}&\text{for \eqref{stop:quantities}},\\
   \ct_R u&\text{for \eqref{stop:record4}} .
  \end{cases}\label{stop:jumps}
\end{align}
Here \(\E'\) is conditional on the old history and may include
the raw data of earlier disjoint cell lists as specified in
Section~\ref{sec:update}. One can take zero trial for a pair with
\(\dist_\infty(i,j)>4D(T)\).
\end{lemma}

\begin{proof}
If \(\dist_\infty(i,j)>4D(T)\), the weight bound preceding
\eqref{ordinary:row4} and \eqref{ordinary:physical} give
\[
 \varpi_{ij}\big(|W_{ij}|+|W^{\mathrm{tmp}}_{ij}|\big)
       \le \ct T^{-1/(500A)}e^{-T^{-2}} .
\]
No \(D(T)\)-ball contains both indices, so by
Lemma~\ref{ordinary:patch} the additional increment on a surviving
pair is at most \(\ct\exp(-c/\sqrt T)\). A nomination makes the
increment zero. This proves the far-pair assertion.

For all remaining records the relevant ball is \(Q_{10L(T)}(i)\).
It contains at most one selected center, including information
queries, since \(20L(T)<96L(T)\). For any column
\(j\in Q_{4D(T)}(i)\), both the nominations at \(j\) and
the temporary comparison there require only centers in
\[
 Q_{R(T)}(j)\cup Q_{2D(T)}(j)
 \subseteq Q_{6D(T)}(i)\subset Q_{10L(T)}(i).
\]
This follows from \eqref{ordinary:group} and
Lemma~\ref{ordinary:input}. The same inclusion handles the
second correction by Lemma~\ref{ordinary:patch}. The common
temporary reset may therefore be replaced on the restricted
row by the separate trial at the unique nearby center. If there
is none, the temporary comparison uses the unchanged state.
For either the old or temporary row, \eqref{ordinary:physical}
and the endpoint product bounds give a fourth-power tail
\[
 \sqrt T\sum_{\dist_\infty(i,j)>4D(T)}
       \left|\frac{W_{ij}}{\gamma_i\gamma_j}\right|^4
 \le \ct\sqrt T\left(\sum_{\dist_\infty(i,j)>R(T)}|W_{ij}|\right)^4
 \le\ct\sqrt T e^{-4T^{-2}} .
\]
On the restricted ball,
\(\big||z|^4-|w|^4\big|\le4\max(|z|,|w|)^3|z-w|\)
and \(|z^{-1}-w^{-1}|=|z-w|/|zw|\) for the nonzero products.
The number of columns is bounded by \((10D(T))^d\), so the
matching error, even with the spatial weight, is bounded by
\begin{align*}
 \ct(10D(T))^d T^{-1/(500A)}e^{-c/\sqrt T}
 &\le \ct\exp\big(\ct'd^3\log(2/T)-cT^{-1/2}\big)\\
 &\le\ct e^{-c'/\sqrt T}.
\end{align*}
Take the temporary trial with the prescribed omissions and
add the local nonnegative bound of
Proposition~\ref{ordinary:scalar}. If no center is relevant,
the trial is zero. The matching error is charged to \(e_{ib}\).

For instance, before omission the temporary pair increment at
\(\alpha\) is, by \eqref{update:xi},
\begin{align*}
 \varpi_{ij}\left(
 \frac{W^\alpha_{ij}}{g_i^\circ g_j^\circ}
          -\frac{W_{ij}}{g_i g_j}\right)
 &=\varpi_{ij}\left(
 \frac{\upsilon_i\upsilon_j(W_{ij}+\xi^\alpha_{ij})}
         {\upsilon_i\upsilon_j g_i g_j}-\frac{W_{ij}}{g_i g_j}\right)\\
 &=\frac{\varpi_{ij}}{g_i g_j}
             (-\Delta W_{i\alpha}W_{\alpha j}+R^\alpha_{ij}).
\end{align*}
The row record uses the same cancellation with \(\gamma_i,\gamma_j\)
and without \(\varpi_{ij}\).
By \eqref{ordinary:group}, the hypotheses \eqref{update:cold}
of Proposition~\ref{update:scalars} follow from
\eqref{stop:input}. Its bound \eqref{update:scalarbudget} is
uniform in the allowed single-site laws. Let \(X_{\mathrm{tmp}}\) be the prescribed
temporary part with its omissions. With \(\mathsf x_\alpha\)
as in \eqref{update:scalarbudget} and the sum over candidates
of positive selection probability,
\[
 |\E'X_{\mathrm{tmp}}|+\E' X_{\mathrm{tmp}}^2
 \le p_{\circ}\sum_\alpha\big(|\E'_\alpha \mathsf x_\alpha|
                   +\E'_\alpha|\mathsf x_\alpha|^2\big)
 \le \ct_R p_{\circ}T^{1/64}.
\]
Only one relevant center can be selected. A pending center
makes no temporary change. This estimate already includes the
hit-dependent omissions of Proposition~\ref{update:scalars}.
The calculation at the end of Section~\ref{sec:ordinary}
gives a separate estimate of their cost.
For the added upper bound \(X_{\mathrm{add}}\) use
\eqref{ordinary:scalar-cost}, with
\[
 \begin{aligned}
 H_*&\le T^{1-.00024-3/64}=T^{.952885}\le T^{.95},\\
 \rho&\le T^{1-.00024-1/64}=T^{.984135}\le T^{.98}
 \end{aligned}
\]
by \eqref{ordinary:budget}. Thus
\[
 \E'(|X_{\mathrm{add}}|+X_{\mathrm{add}}^2)\le\ct p_{\circ}T^{-1/2}H_*+\ct e^{-c/\sqrt T}
             \le\ct p_{\circ}T^{.45}+\ct e^{-c/\sqrt T}.
\]
These inequalities give \eqref{stop:mom} by
\((X_{\mathrm{tmp}}+X_{\mathrm{add}})^2\le2X_{\mathrm{tmp}}^2+2X_{\mathrm{add}}^2\).

To check the jump size, a hit at \(\alpha\) not nominating the
recorded endpoint \(i\) satisfies
\[
    \varpi_{i\alpha}|W_{i\alpha}|\le 2u,\qquad
    1+\dist_\infty(i,\alpha)\ge \tfrac12 T^{-\beta/d}.
\]
If both endpoints remain, the triangle inequality gives
\(\varpi_{ij}\le 2^{s_0}\max(\varpi_{i\alpha},\varpi_{j\alpha})\).
Consequently
\begin{equation}\label{stop:cold}
 \begin{aligned}
 \varpi_{ij}|W_{i\alpha}W_{\alpha j}|
 &\le 2^{s_0}\frac{(\varpi_{i\alpha}|W_{i\alpha}|)
                    (\varpi_{j\alpha}|W_{\alpha j}|)}
                        {\min(\varpi_{i\alpha},\varpi_{j\alpha})}\\
 &\le 2^{2s_0+2}u^2 T^{\beta s_0/d}.
 \end{aligned}
\end{equation}
At a single endpoint the corresponding estimate is
\(|W_{i\alpha}|^2\le \ct u^2 T^{2\beta s_0/d}\). The nonhit branch
has \(|\Delta|\le \ct T\). Together with \eqref{stop:cold}
these are the bounds used in \eqref{update:scalarjump}.
For the fourth power, only \(|W_{i\alpha}|\le 2u\) is needed
on a hit, regardless of nominations among the columns.
The absolute added jumps of \eqref{ordinary:scalar-cost} are
\(O(T^{.98-1/(500A)})\) and \(O(T^{.48})\), respectively,
and are bounded by the right sides of \eqref{stop:jumps}
since \(.98-1/(500A)>96/A+\beta s_0/d\) and \(.48>48/A\).
\end{proof}

\begin{proposition}\label{stop:joint}
For \(k\) prescribed roots at mutual maximum coordinate distances
greater than \(S^{-40d^2}\) the probability that all signal by
\eqref{stop:quantities} in a specified group \(S=S_l\) is at most
\(S^{4d^{25}k}\). The same bound holds for
\eqref{stop:record4} in a specified layer \(S=T\). These estimates
are conditional on the history at the start of the group or
layer, respectively. They hold up to the first loss of an input
to Lemma~\ref{stop:trials}, including the batch ending in that
loss if its initial state has the inputs.
\end{proposition}
\begin{proof}
For \(S^2<T\le S\),
\[
 4D(T)\le8S^{-24d^2}<S^{-26d^2},\qquad
 10L(T)\le20S^{-28d^2}<S^{-32d^2}.
\]
A pair with distance larger than \(S^{-26d^2}\) therefore has
zero trial throughout the group. The sum of its absolute
increments is at most
\[
 \ct(1+\log(1/S)/\log(1/q))S^{-2\ct' d^3}e^{-c/\sqrt S}
 \le\ct e^{-c''/\sqrt S}.
\]
This estimate holds for every such column on each path.
Consequently only
\(8+4(3S^{-26d^2})^d\le S^{-\ct d^3}\) records per root need
be specified, counting the four directions of the two
one-site quantities and of each remaining pair. For a single
layer the row test uses one record per root. In both cases the
required cells meet \(Q_{S^{-32d^2}}(i)\).

Write \(\delta=1/64-1/1000=.014625\). For the conditional
charges of Lemma~\ref{local:bennett}, \eqref{stop:mom} and
\eqref{local:cost} yield
\begin{align*}
 \sum_b(a_{ib}+\mathsf v_{ib})
 &\le\ct_R\sum_{S^2<T\le S} T^{1/64}
          \sum_{\text{batches at }T}p_\circ+\ct e^{-c'/\sqrt S}\\
 &\le \ct_R S^\delta \sum_{h\ge0}q^{h\delta}
                  +\ct e^{-c'/\sqrt S}\\
 &\le S^{.01}\left(\frac{\ct_R S^{.004625}}{1-q^\delta}
                        +\ct S^{-.01} e^{-c'/\sqrt S}\right)
 \le S^{.01}.
\end{align*}
The same count of batches bounds the total matching error by
\(\ct e^{-c'/\sqrt S}\). We take
\[
 B_l=\ct_R u^2 S_l^{\beta s_0/d},\qquad B^{\mathrm{row}}=\ct_R u
\]
for the respective jump bounds, taking \(\ct_R\ge1\) large
enough for \eqref{stop:jumps}. From \eqref{stop:parameters},
since \(S\le T_0=d^{-A}\),
\[
 B_l\ge S_l^{96/A+\beta s_0/d}\ge S_l^{1/800},
 \qquad B^{\mathrm{row}}\ge S^{48/A}\ge S^{1/800}.
\]
Also \(\delta_{\mathrm{row}}/B^{\mathrm{row}}\ge d^{26}\),
and
\begin{equation}\label{stop:ratio}
   \frac{\delta_l^{\mathrm{grp}}}{B_l}
   =\frac{d^{47}}{\ct_R(l+1)^2}
      \exp\left(\frac{2^l\log d}{2000d^{101}(d^{35}+1)}\right)
                        \ge d^{26}.
\end{equation}
For \(l\le200\log_2 d\) the prefactor alone suffices. At the first
integer \(l>200\log_2 d\) the exponent is at least
\(d^{64}\log d/4000>100\log d\). As \(l\) increases the exponential
factor squares at every step, whereas
\((l+2)^2/(l+1)^2\le4\). This proves \eqref{stop:ratio}
uniformly in the group index.
The total comparison error is \(o(\delta_l^{\mathrm{grp}})\) because
\(S_l^{-1/2}=d^{A2^l/2}\) grows faster than
\(\log(1/\delta_l^{\mathrm{grp}})=49\log d+2\log(l+1)\).
All assumptions in \eqref{local:bennett-parameters}
are verified. Apply that lemma with the record of each root
stopped at its own alarm or retirement. Protection steps during
a group contribute zero to its records. Their new information
belongs to the past of the next batch. No independence across
protection times is used.
\end{proof}

\subsection{Induction on surviving sites}

The scalar estimates needed across a protection at variance
\(T\) are the following bounds on retained sites, with constants
independent of the number of groups,
\begin{equation}\label{stop:protection}
 \begin{aligned}
  \sup_i|\kappa_i^+-\kappa_i^-|+
  \sup_{i,j}\varpi_{ij}|W^+_{ij}-W^-_{ij}|&\le\ct_R T^{.15},\\
  \sup_i\Big(\sqrt T\sum_j |W^+_{ij}-W^-_{ij}|^4\Big)^{1/4}
          &\le\ct_R T^{.00125}.
 \end{aligned}
\end{equation}

\begin{proposition}\label{stop:close}
Assume \eqref{bridge:finalbounds} and \eqref{bridge:hot} at
initialization. At protection times assume the total changes
on the surviving sites satisfy \eqref{stop:protection}. For ordinary
batches use the rules of this section. Then at every checked
state, up to the first loss of the other inputs, we have
\begin{align}
 \sup_{i\in J}|\kappa_i-\kappa_i^0|
       +\sup_{i,j\in J}\varpi_{ij}|W_{ij}-W^0_{ij}|
                                 &\le \ct_R d^{-49},\label{stop:closepairs}\\
 \max_{i\in J}\Phi_i &\le 1,\qquad
 \max_{i\in J}\Phi_i\le 1/2\quad
               \text{at the start of a layer}. \label{stop:closerows}
\end{align}
Suprema of these nonnegative quantities on empty sets mean zero.
Here the superscript \(0\) refers to the exact initial state and
\(T\) in \(\Phi_i\) is the layer's initial clock. At arrival use
the clock just reached.
\end{proposition}

\begin{proof}
Consider first the surviving records in a group. At every checked
prefix each of their ordinary sums in \eqref{stop:quantities} has
modulus at most \(2\delta_l^{\mathrm{grp}}\), by the stopping rule. In particular
\(|\log g_i|\le 2\delta_l^{\mathrm{grp}}\), and the difference from the beginning of
any layer in the group gives \(|\log\gamma_i|\le 4\delta_l^{\mathrm{grp}}\).
These estimates supply the product bounds in
\eqref{stop:input} at the next batch. The computation preceding
Lemma~\ref{stop:trials} then controls the intermediate products.

At a protection the surviving products stay fixed. In particular
\[
 |\mathscr V^+_{ij}-\mathscr V^-_{ij}|
 = \frac{\varpi_{ij}|W^+_{ij}-W^-_{ij}|}{|g_i g_j|}
 \le e^{4\delta_l^{\mathrm{grp}}}\ct_R T^{.15}.
\]
The cavity increment and the change of the raw weighted pair
just before a new group are bounded by \(\ct_R T^{.15}\)
by \eqref{stop:protection}. Within group \(l\), the sum of
the protection costs is at most
\(\ct_R S_l^{.15}\sum_{h\ge0}q^{.15h}=\ct_R S_l^{.15}/(1-q^{.15})\).
Since \(|g_i g_j-1|\le e^{4\delta_l^{\mathrm{grp}}}-1\), the
increment for a surviving pair over
any prefix of a group is bounded by
\begin{align*}
 \varpi_{ij}|W_{ij}-W^{\mathrm{beg}}_{ij}|
 &\le |g_i g_j|\,|\mathscr V_{ij}-\mathscr V_{ij}^{\mathrm{beg}}|
            + |g_i g_j-1|\,\varpi_{ij}|W_{ij}^{\mathrm{beg}}|\\
 &\le \ct_R(\delta_l^{\mathrm{grp}}+S_l^{.15})
       +\ct \delta_l^{\mathrm{grp}}\varpi_{ij}|W_{ij}^{\mathrm{beg}}|.
\end{align*}
Here the superscript denotes the beginning of the group.
Since \(S_{l+1}=S_l^2\),
\[
  \sum_l \delta_l^{\mathrm{grp}}\le2d^{-49},\qquad
  \prod_l(1+\ct \delta_l^{\mathrm{grp}})\le e^{2\ct d^{-49}},\qquad
  \sum_l S_l^{.15}\le2 T_0^{.15}.
\]
Let \(\mathsf m_{\mathrm{in}}=\sup_{i,j\in J_{\mathrm{in}}}
\varpi_{ij}|W^0_{ij}|\le d^{-.30}\) by \eqref{bridge:hot}.
For a surviving pair let \(D_l\) be the modulus of its weighted
difference from the initial value just before group \(l\),
including its entrance protection when performed. The same
estimate at a partial last group applies without the next
entrance protection. With \(\delta_l=\delta_l^{\mathrm{grp}}\),
the previous inequalities imply
\[
 D_{l+1}+\mathsf m_{\mathrm{in}}
 \le (1+\ct\delta_l)(D_l+\mathsf m_{\mathrm{in}})
       +\ct_{q,R}(\delta_l+S_l^{.15}).
\]
Here \(D_0=0\), and the cost of the next entrance protection is
covered since \(S_{l+1}^{.15}\le S_l^{.15}\).
Expanding the recurrence gives
\begin{align*}
 D_{k+1}+\mathsf m_{\mathrm{in}}
 &\le\mathsf m_{\mathrm{in}}\prod_{l=0}^k(1+\ct\delta_l)\\
 &\quad+\ct_{q,R}\sum_{l=0}^k(\delta_l+S_l^{.15})
                         \prod_{j=l+1}^k(1+\ct\delta_j).
\end{align*}
Thus, at every checked prefix,
\[
 \varpi_{ij}|W_{ij}-W^0_{ij}|
 \le \mathsf m_{\mathrm{in}}(e^{2\ct d^{-49}}-1)
     +\ct_{q,R}e^{2\ct d^{-49}}\sum_l
                      (\delta_l^{\mathrm{grp}}+S_l^{.15})
 \le \ct_R' d^{-49}.
\]
The same sum without the endpoint factors bounds the cavity
change, giving \eqref{stop:closepairs}. In particular the bound
off \(H_0\) is at most \(u+\ct_R d^{-49}<2u\), and all weighted
entries are smaller than \(m_0\) for large \(d\). By
\eqref{stop:closepairs} and \eqref{bridge:finalbounds}, the unweighted
maximum is at most \(3d^{-.31}+\ct_R'd^{-49}\le d^{-.30}\). The cavities
remain in a compact neighborhood of the reference values with
a fixed positive margin. Also \( |t_i-t_i^0|\le T_0\) and
\[
 |\mu_i-\mu_i^0|=\frac{|t_i-t_i^0|}{\sqrt{1-t_i}+\sqrt{1-t_i^0}}
          \le\ct T_0
\]
on surviving sites, since an occupied answer would have removed
the site. This proves \eqref{cut:stable} on the active set.

For a layer starting with \(\Phi_i\le 1/2\), the record of
\eqref{stop:record4} and the nonnegativity of the deleted terms
give on every surviving row
\[
 \Phi_i\le \big(\max_{j\in J}|\gamma_i\gamma_j|^4\big)F_i
       \le \exp(32\delta_l^{\mathrm{grp}})(1/2+\delta_{\mathrm{row}})<1 .
\]
Only products at surviving columns have been put back in this
estimate. On passing to the next clock, \(\Phi_i\) acquires a
factor \(\sqrt q\). If protection is performed there, Minkowski's
inequality and \eqref{stop:protection} bound its new value by
\[
  \left[
    \big(\sqrt q\exp(32\delta_l^{\mathrm{grp}})(1/2+\delta_{\mathrm{row}})\big)^{1/4}
                                  + \ct_R(qT)^{.00125}
  \right]^4 < 1/2 .
\]
In fact, putting \(a=\sqrt q(1/2+\delta_{\mathrm{row}})\),
we have
\[
  \tfrac12-a=(1-\sqrt q)(1/2-\sqrt q/100)>0 .
\]
For \(d\) large, the increased fourth root is at most
\(a^{1/4}+\ct_R'(d^{-49}+d^{-.00125A})\), since
\(e^{8\delta_l^{\mathrm{grp}}}-1=O(d^{-49})\) uniformly in
\(l\). Its fourth power is bounded by
\(a+\ct_R''(d^{-49}+d^{-.00125A})<1/2\) for fixed \(q\).
The base case follows from
\(\Phi_i^0\le \sqrt{T_0}d^{-.60}\) by \eqref{bridge:finalbounds}.
This proves \eqref{stop:closerows}. The scalar bounds now
supply the input for Theorem~\ref{windows:triangle} at the next
checked state. The return estimate used to bound the increment
just recorded was evaluated before that increment.
\end{proof}

\paragraph{Location and time of alarms.}
The scalar rules freeze only the signaling roots. The three
matrix rules above freeze all still active
members of a signaling cube. The assessed matrices and scalar
increments at a batch are computed before any of these pure
freezes. Apply their union, without changing the remaining
diagonals. Restriction preserves the scalar bounds. The local
matrix bounds pass to further restrictions by the compression
inequalities in Sections~\ref{sec:history} and~\ref{sec:windows}.

At test index \(n\) of initial clock \(T=T_n\) record as a
numerical center each site covered by one of the matrix signals
in that layer, as well as each root signaling in the scalar
tests in the layer. On a finite torus simultaneous outcomes
are recorded as a set, without multiplicities. For prescribed
sites of mutual distance greater than \(\mathscr S_n\) in
\eqref{pending:scales},
\begin{equation}\label{stop:charges}
 \PP(\text{all }k\text{ sites are numerical centers at }n)
                              \le T^{d^{24} k}.
\end{equation}
To see this, let \(E_i^1,E_i^2,E_i^3\) denote coverage of site
\(i\) by a matrix signal, a row signal and a grouped signal,
respectively, in this layer. For every prescribed subcollection
\(D\) of the sites, Corollary~\ref{local:sites} and
Proposition~\ref{stop:joint} give
\[
 \PP\left(\bigcap_{i\in D} E_i^a\right)
 \le
 \begin{cases}
  T^{4d^{25}|D|},&a=1,2,\\
  S^{4d^{25}|D|}\le T^{2d^{25}|D|},&a=3 .
 \end{cases}
\]
For \(a=3\) we used \(S^2<T\le S\), so that a signal in
this layer entails one in the group, and
\(\mathscr S_n=T^{-100d^2}>S^{-40d^2}\). Each bound is averaged
over its own initial history. For an assignment
\(\xi\in\{1,2,3\}^k\) choose a largest class \(D_\xi\) of
indices with the same value \(a_\xi\). Then
\begin{align*}
 \PP\left(\bigcap_{i=1}^k\bigcup_{a=1}^3 E_i^a\right)
 &\le\sum_\xi\PP\left(\bigcap_{i\in D_\xi}E_i^{a_\xi}\right)
 \le 3^k T^{2d^{25}k/3}\le T^{d^{24}k}.
\end{align*}
This proves \eqref{stop:charges} without conditioning on
proximity to a threshold.
Such charges cover in particular the numerical input required by
Proposition~\ref{early:snapshot}. Additional geometric tests and
the trials for protection are accounted for separately.

\section{Replacement of a frozen component}\label{sec:ridge}

At a protection time a principal block on the frozen set \(F\) is
to be replaced by its physical value. A bound on the rank of this
change says little about its effect on a particular active row.
We therefore install some of the active sites before changing the
block. We measure the coupling of each remaining row to \(F\)
relative to that of the \emph{whole} exterior. A newly installed
row contributes to this normalization through its terminal
dissipation, however small. This contribution cancels part of
the drift of the Gram matrix. By decreasing a regularization
parameter we can test even directions of very weak coupling.

The information acquired during the trial is permanent. Only
the numerical changes are provisional, and we make them on a
copy of the matrix. The estimates on the observations will hold
before the decision whether to admit the proposed support.

\subsection{Coordinates and hypotheses}

Fix the information available at variance \(T=T_n\), \(n<m\).
We use \eqref{marks:grid}, \(M=d^{35}\) and the prescribed compact
energy and cavity domains. All probabilities in this section are
conditional on this initial history. The argument works for each
fixed \(q\in(1/2,1)\) in the grid. Constants may depend on \(q\),
the two domains and the bounds in the hypotheses. They are
uniform in the history, the torus, \(m,n\), \(a\ge1\) and all
sufficiently large \(d\).

For this trial \(K\) is the old real symmetric matrix, fixed by
the history. It includes the energy term and any temporary real
passive blocks. The diagonal \(y\) has \(h=-\Im y\ge0\), and
\(G=(K+y)^{-1}\) exists. We identify diagonal arrays with their
diagonal operators. Passive sites outside the core may have zero
height, and \(K\) may have arbitrarily large entries between those
sites. For any set \(U\), write \(\ind_U\) for the coordinate
inclusion in a rectangular product. The frozen core \(F\subset B_{\fr}\) satisfies, with
\(\nu_0=.001\),
\begin{equation}\label{ridge:core}
 1\le |F|\le T^{-\nu_0},\qquad
 h_i\ge cT,\qquad |y_i|^2\le \ct h_i/T\quad(i\in F).
\end{equation}
Write \({\mathscr E}=\Lambda\setminus F\), and let \(J\subset{\mathscr E}\)
be the current set of active candidates.  All other sites of
\({\mathscr E}\) are passive.  Here passivity refers only to the numerical trial.
A candidate queried on the copy becomes passive but stays in
\({\mathscr E}\). The core remains unchanged until the final replacement.
Write \(J_0\) for the candidate set at entry. We require
\begin{equation}\label{ridge:columns}
  \|K\ind_{F\cup J_0}\|\le d^{10}.
\end{equation}
This holds when the strong edges of an entire pending passive
component have been removed from the old matrix and the retained
columns on the core and the anchors have absolute row and column sums
at most \(d^{10}\). In particular, all changes to a passive component,
including the restoration of its internal edges, must be supported
on the principal block of a single core. For example, on such an
old passive block take \(y_i=-\ii T_0\). These values satisfy the
height conditions in \eqref{ridge:core} since \(T\le T_0\le1\).
During the trial each unqueried candidate retains its original numerical
values.  For \(i\) in the original candidate set \(J_0\), these are
\begin{equation}\label{ridge:report}
\begin{gathered}
 \mu_i=\sigma_i \mathfrak v_{j_i},\quad j_i\in\{n,n+1\},\quad
 t_i=1-\mu_i^2,\quad k_i=\kappa_i+b(1-\mu_i),\\
 A_i=\kappa_i(\kappa_i+2b)/k_i^2,\qquad
 y_i=y(\kappa_i,\mu_i)=\frac{b(1+\mu_i)\kappa_i}{k_i} .
\end{gathered}
\end{equation}
Here \(\kappa_i\in\mathcal K\) and \(\sigma_i=-1\) at the
eligible anchors in our application. At a queried candidate the
permanent value is \(y(\kappa_i,X_i\mathfrak v_m)\). Use the same
formula at the anchors in \(F\), with the prescribed terminal
cavities in \(\mathcal K\). In our construction these can be fixed at
\(\kappa_i^{\rm s}=(1+\ind_{\{i\in\mathcal T\}})/g_*\)
before reading any signs in the trial.
On every withheld passive component in \(F\) the final change
restores its true real symmetric matrix, including all its strong
edges, and sets its damping to zero. To make the support of each
numerical change precise, write \(A_{\rm in}=K+\diag y\) and let
\(A_{\rm phys}^F\) be the prescribed principal matrix on \(F\),
with terminal reports on its anchors and the preceding true
values on the withheld components. For a list \(U\) of queried
candidates the trial matrix and the proposed matrix are
\[
 \begin{aligned}
 A(U)&=A_{\rm in}
    +\sum_{z\in U}\big(y(\kappa_z,X_z\mathfrak v_m)-y_z\big)e_ze_z^*,\\
 A_{\rm out}&=A(U)+\ind_F\big(A_{\rm phys}^F
                           -\ind_F^*A_{\rm in}\ind_F\big)\ind_F^* .
 \end{aligned}
\]
Thus the final change leaves every entry outside \(F\times F\)
fixed. No upper bound on the restored real block
is needed. Both matrices are complex symmetric with nonpositive
diagonal imaginary part and real off-diagonal entries.

On sites with remaining labels the trial uses the true signs
from the clock construction and the residual graph law of Lemma~\ref{marks:graph} with the degree
bound in \eqref{marks:table}. No remaining label anywhere, including on
\(F\), has time below \(n\). At each \(i\in J_0\) there is no
known mark and the full list \(j_i,\ldots,m-1\) is available.
For \(j_i=m\) the list is empty and \(X_i=\sigma_i\).
All nominations due to known occupied labels have already been
made. The graph between distinct sites consists of the geographic
exclusions \eqref{marks:geometry} and the previously tested
negative pairs in \(H_0\). Passive sites whose true values
were revealed before introducing the residual graph have no labels
to query. The signs of already known sites on the core enter the
final change without any additional randomness.

We use two real fractional linear transformations to bound the
effect of changing either sign uniformly as \(a\) increases. In
general, with real coefficients of determinant one, write
\[
 r_i=\frac{a_i' y_i+b_i'}{c_i' y_i+d_i'},\qquad
 a_i'd_i'-b_i'c_i'=1,\qquad s_i=c_i'y_i+d_i',\qquad H_i=h_i/|s_i|^2.
\]
Then \(H_i=-\Im r_i\). At a candidate we take
\begin{equation}\label{ridge:charts}
 (r_i,s_i)=
 \begin{cases}
 (y_i/(1-y_i/(2b)),\,1-y_i/(2b)), &\mu_i<0,\\
 (1/(2b)-1/y_i,\,y_i), &\mu_i>0 .
 \end{cases}
\end{equation}
Use the identity chart on the core and initially passive sites.
A candidate keeps its chart during its own update, even on reversal.
A passive chart can subsequently be changed to the identity. Define
\begin{equation}\label{ridge:ports}
  \mathsf R_{ij}=s_i s_j G_{ij}-\ind_{i=j}c_i's_i,\qquad
  S=I+2\ii\sqrt H\,\mathsf R\sqrt H,\qquad
  \mathfrak g_i^0=\frac{s_i^2}{\kappa_i+y_i}-c_i's_i .
\end{equation}
Here \(H\) denotes the diagonal of transformed imaginary parts
and \(\mathfrak g_i^0\) is evaluated only at the original candidates. In this section \(S\) denotes the scattering matrix on
\(\Lambda\), and \(\tau\) below denotes the regularization of a Gram
matrix. By Lemma~\ref{algebra:ward},
\(S_y=I+2\ii\sqrt hG\sqrt h\) is unitary and symmetric.
The determinant condition gives
\[
 r_i-\bar r_i=(y_i-\bar y_i)/|s_i|^2,\qquad
 1-2\ii H_i c_i's_i
 =1-\frac{2\ii c_i'h_i}{\bar s_i}=\frac{s_i}{\bar s_i}.
\]
Consequently
\begin{equation}\label{ridge:unitary}
 S=D_s S_yD_s,\qquad D_s=\diag(s_i/|s_i|),\qquad
 \Im\mathsf R=\mathsf R^*H\mathsf R .
\end{equation}
Indeed, the diagonal correction in \(S\) gives \(D_s^2\), while the
term containing \(G\) gives \(2\ii D_s\sqrt hG\sqrt hD_s\).
Expanding the product with the adjoint yields
\[
 0=S^*S-I=4\sqrt H\big(\mathsf R^*H\mathsf R-\Im\mathsf R\big)\sqrt H.
\]
For \(H>0\) we cancel the outer factors. If a passive height
vanishes, add a positive height there and pass to zero. The
inverse and all chart denominators are continuous and nonsingular
at the specified data.

For the low and high charts, respectively, \eqref{algebra:coords} gives
\begin{align}
 \mathfrak g_i^0&=
 \begin{cases}
 s_i(1+\kappa_i/(2b))/(\kappa_i+y_i),&\mu_i<0,\\
 -y_i\kappa_i/(\kappa_i+y_i),&\mu_i>0 ,
 \end{cases} \label{ridge:g}\\
 H_i&\asymp T,\qquad |r_i|\le \ct T,\qquad
              |s_i|^2\asymp b|A_i|. \label{ridge:scale}
\end{align}
To see this, use \(qT\le t_i\le T\) and
\[
 |k_i|\asymp1+b(1-\mu_i),\quad
 h_i=\frac{b^2t_i(-\Im\kappa_i)}{|k_i|^2},\quad
 \kappa_i+y_i=\frac{\kappa_i(\kappa_i+2b)}{k_i}.
\]
For \(\mu_i<0\) we have \(1+\mu_i=t_i/(1-\mu_i)\le T\),
\(|k_i|\asymp b\), \(y_i=O(T)\) and \(s_i=1+O(T)\). For
\(\mu_i>0\) one has \(|s_i|=|y_i|\asymp b/(1+bT)\) and
\[
 r_i=\frac1{2b}-\frac1{y_i}
    =-\frac{(1-\mu_i)(\kappa_i+2b)}{2b(1+\mu_i)\kappa_i}=O(T).
\]
In either case
\[
 |s_i|^2\asymp\frac{b^2}{|k_i|^2}\asymp b|A_i|,
 \qquad H_i=\frac{b^2t_i(-\Im\kappa_i)}{|s_i k_i|^2}\asymp T.
\]
The low expression in \eqref{ridge:g} equals
\((1+O(T))(1/\kappa_i+1/(2b))\), and the high expression equals
\(-b(1+\mu_i)\kappa_i/(\kappa_i+2b)\).
The imaginary parts of the leading low expression and the exact
high expression are respectively
\[
 \frac{-\Im\kappa_i}{|\kappa_i|^2},\qquad
 \frac{2b^2(1+\mu_i)(-\Im\kappa_i)}{|\kappa_i+2b|^2}.
\]
Both are bounded below by a fixed positive constant on their
respective domains, uniformly in \(b\ge1\). Thus the two values
in \eqref{ridge:g} belong to a fixed compact subset of the open
upper half-plane.
On a pair of candidates whose coordinates have been held fixed,
\[
  \Delta B_{ij}=\frac{b\sqrt{A_i}\sqrt{A_j}}{s_i s_j}\,
                     \Delta\mathsf R_{ij}.
\]
The multiplier and its reciprocal are bounded by \eqref{ridge:scale},
also on the diagonal.

\paragraph{Scale hierarchy guide.}
The exponents and thresholds in the following display are local
to the trial. Set
\begin{equation}\label{ridge:powers}
\begin{gathered}
 \delta=.5,\qquad e_{\ell}=.18,\qquad e_h=.185,\qquad
 b_*=.175,\qquad \theta=.18,\qquad r_*=.155,\\
 \eta=.135,\qquad f=.005,\qquad \varepsilon=.0005,\qquad
 \gamma=.14,\qquad \gamma'=.139,\\
 \ell=T^{1+e_{\ell}},\qquad H_*=T^{1+\delta},\qquad L=T^\theta,\qquad
 \tau_{\min}=T^{100M},\\
 N_*=\lfloor T^{-1-e_h}\rfloor,\qquad
 K_c=\lceil d^{26}\rceil,\qquad K_*=K_c+1\le T^{-.00011}.
\end{gathered}
\end{equation}
Thus \(\tau_{\min}\ll H_*\ll\ell\ll T\ll L\).
The fourth powers of a row, multiplied by \(T^2\), are of order at
most \(H_*\). The threshold \(L\) for individual squared entries
limits the number of additional queries and \(\ell\) bounds the
squared lengths of suitably normalized rows at replacement. The
query allowance satisfies
\[
  N_*\ell\asymp T^{e_\ell-e_h}=T^{-.005},
  \qquad \frac{N_*\ell}{|F|}\ge\tfrac12 T^{-.005+.001}.
\]
The latter ratio will govern the probability of exhausting the
allowance. Even the smallest regularization will be used at a
finite \(T\). In particular,
\[
 \sqrt{\tau_{\min}}T^{-16M}=T^{34M},\qquad
 M T\log(2/T)\le d^{35-A}\log(2d^A)=o_d(1).
\]
The second comparison holds because \(T\log(2/T)\) is increasing
on the range in question. These two estimates control the final
regularization error and the spatial tails throughout the trial.

A superscript \(0\) on the matrices means trial entry. Assume for
each \(i\in J_0\) that
\begin{equation}\label{ridge:entry}
\begin{aligned}
 |\mathsf R^0_{ii}-\mathfrak g_i^0|&\le \ct T^\eta,
 & T^2\sum_{j\in J_0}|\mathsf R^0_{ij}|^4&\le \ct H_*,\\
 \max_{j\in J_0\setminus\{i\}}|\mathsf R^0_{ij}|&\le \ct d^{-.3},
 & \max_{j\in J_0\setminus(\{i\}\cup H_0(i))}|\mathsf R^0_{ij}|
       &\le \ct d^{-48}.
\end{aligned}
\end{equation}
An empty maximum of nonnegative quantities means zero.
In the coherent case the first difference vanishes by
\eqref{algebra:cavity}. The allowance permits an error at entry when earlier groups have
been installed in the current round without a reset.
Here and throughout this section distances between sites are
periodic maximum coordinate distances. Use one of the following
two choices of radii, the second for the shorter initial tail,
\begin{equation}\label{ridge:radii}
 (R_0,R_1)=
 (\lceil T^{-10d^2}\rceil,T^{-11d^2})
 \quad\text{or}\quad
 (\lceil T^{-3}\rceil,T^{-5}).
\end{equation}
We require the edges of \(H_0\) to have length at most \(R_0\),
as follows in particular from \eqref{marks:table}. For distances
exceeding \(R_0\) assume
\begin{equation}\label{ridge:tail}
 |\mathsf R^0_{ij}|\le e^{-1/T}\quad(i,j\in J_0),\qquad
 |S^0_{ic}|\le e^{-1/T}\quad(i\in J_0,\ c\in F).
\end{equation}
For example, the physical tail
\[
 |G_{ij}|\le T^{-3M}
  \exp\{-T^{-2}\lfloor d_\infty(i,j)/R_0\rfloor\}
 \quad(d_\infty(i,j)\ge R_0)
\]
suffices, as does an absolute row tail at \(R_0\) of \(e^{-4/T}\).
By \eqref{ridge:core}, \(h_i^2\le |y_i|^2\le \ct h_i/T\) on \(F\),
and \(|s_i|\le \ct/T\) on candidates, so all the losses passing to
\eqref{ridge:tail} are polynomial. The condition concerns only
the initial inverse.

\begin{theorem}[A trial for one component]\label{ridge:theorem}
Under \eqref{ridge:core}--\eqref{ridge:report} and the graph,
entry and tail hypotheses above, with the choices \eqref{ridge:powers},
there is a trial by full-site observations with conditional probability of numerical failure at
most \(T^{2d^{24}}\). This includes stopping on a newly observed
mark of time \(l\) with \(T_l<T^{d^{40}}\). A successful trial
prepares \(F\) and fewer than \(N_*\) candidates for permanent
installation. Every queried candidate lies within \(R_1\) of \(F\).
The same holds for outstanding nominations on failure, except for
the full neighborhood of the exceptional last mark.

Numerical success does not include approval by the admission test.
If the proposed set is approved, let \(G_0,G_1\) be the inverses
on the copy just before and after changing the core. Suppose
\begin{equation}\label{ridge:finalnorm}
              \|G_0\|+\|G_1\|\le T^{-14M}.
\end{equation}
Write \(J'\) for the surviving candidates.  With their coordinates
unchanged let \(\Delta\mathsf R\) be the change from trial entry to
the installed state, restricted to \(J'\times J'\).  Then
\begin{equation}\label{ridge:output}
 \begin{aligned}
 \|\Delta\mathsf R\|_{\max}&\le \ct T^{b_*},\\
 \sup_i T\sum_j|\Delta\mathsf R_{ij}|^2&\le \ct T^{r_*},\\
 T\sum_{i,j}|\Delta\mathsf R_{ij}|^2&\le \ct T^{-1-e_h-f}.
 \end{aligned}
\end{equation}
These estimates also hold for the change of \(B\), including its diagonal.  They
are estimates before resetting the surviving cavities.
\end{theorem}

\subsection{The observations and stopping rules}

A reversal is the discovery of an occupied label. Let
\(\mathscr F_0\) be the entry history and \(\mathscr F_r\) the
history after \(r\) full observations, including the resulting
deletions, nominations and numerical decisions. A forced answer
also counts as an observation. Choices at the next observation,
including the choice of site, are \(\mathscr F_r\)-measurable.
For a reversal \((z,l)\) and a different site \(i\) put
\(n_i=\min\{s:i\in\mathcal N_s(z)\}\), with minimum \(\infty\)
for the empty set. If \(\mathcal L_i\) is the current list at \(i\),
the sites with shortened lists follow from
\[
 i\in\mathcal N_{\min(s,l)}(z)
 \ \Longleftrightarrow\ n_i\le l,\ s\ge n_i .
\]
More precisely, the list after the observation is
\[
 \mathcal L_i'=
 \begin{cases}
 \varnothing & i\in H_0(z),\\
 \mathcal L_i\cap[0,n_i) & i\notin H_0(z),\ n_i\le l,\\
 \mathcal L_i & \text{otherwise}.
 \end{cases}
\]
An empty answer leaves all other lists unchanged. In both cases
the posterior on the induced graph is given by
Lemma~\ref{marks:graph}. On a reversal we nominate the remaining
candidates in \(F_l(z)=\mathcal N_l(z)\cup H_0(z)\), as in
\eqref{marks:recipients}.

Call a newly discovered occupied answer exceptional if
\(T_l<T^{d^{40}}\), and stop at the first such answer. The
nonexceptional neighborhoods have a common deterministic bound.
Indeed, for \(T_l\ge T^{d^{40}}\),
\[
 2R_l^{\mathrm{mark}}+1\le T_l^{-d^{-101}}
 \le T^{-d^{-61}},\qquad
 (2R_l^{\mathrm{mark}}+1)^d\le T^{-d^{-60}}.
\]
Nesting and symmetry give both a cardinality and a reverse
incidence bound \(\ct(d^{400}+T^{-d^{-60}})\) for the union of
these neighborhoods and \(H_0(z)\). On the exceptional answer
alone we intersect the geographic nominations with this union for
the numerical records. We use the entire neighborhood in the
actual graph and for freezing.

To measure coupling to the core, at any \(\tau>0\) define
\begin{equation}\label{ridge:white}
 \begin{gathered}
 \mathcal C=S_{{\mathscr E} F},\qquad
 \Gamma=\mathcal C^*\mathcal C,\qquad \mathsf L_\tau=\Gamma+\tau I,
 \qquad \mathsf X=\mathcal C \mathsf L_\tau^{-1/2},\\
 x_i=\mathsf X_{i,:},\qquad \pi_i=\|x_i\|^2,\qquad
 \mathfrak A=\Tr\mathsf X^*\mathsf X,\qquad
 \mathfrak P=\sum_{i\in J}\pi_i^2.
 \end{gathered}
\end{equation}
In particular \(0\preceq\Gamma\preceq I\) by \eqref{ridge:unitary}.
The Gram matrix \(\Gamma\) and the trace
\(\mathfrak A=\Tr\Gamma(\Gamma+\tau I)^{-1}\le |F|\) use all
exterior rows. We call \(\pi_i\) the leverage of row \(i\)
at regularization \(\tau\). We control the maximum and the sum
of squares \(\mathfrak P\) on the current candidates. Initially
\(\tau=\ell^{-1}\), so \(\pi_i\le\|\mathcal C_{i,:}\|^2/\tau\le\ell\).

\paragraph{Order of queries.}
Read the undecided part of \(F\), leaving its numerical values
unchanged. Sites known at entry require no new observation.
Each newly observed occupied label immediately nominates its
recipients, even if a subsequent answer will stop the trial. An exceptional answer stops the trial at once.
Otherwise the union of the sets \(F_l(z)\cap J\) from newly
observed core marks contains at most
\(\ct|F|(d^{400}+T^{-1/d^{60}})\) candidates. Process this list
as one initial block with \(\tau=\ell^{-1}\). Reversals in
the core have no quota. All candidates on this initial list
are considered nominated before their first numerical update.

At the end of a block, if the maximum over \(J\) is below \(2\ell\),
decrease \(\tau\) continuously until that maximum reaches \(2\ell\)
or \(\tau_{\min}\) is reached.  Indeed,
\[
 -\partial_\tau\pi_i
 =\mathcal C_{i,:}(\Gamma+\tau I)^{-2}\mathcal C_{i,:}^*
 \ge0.
\]
The functions being continuous, the first hitting level is
measurable by rational approximation. At \(\tau_{\min}\), a
maximum at most \(2\ell\) ends the trial successfully. In every
other case select a maximizer at leverage at least \(2\ell\) as
the main candidate of the next block, using a fixed ordering for
ties. A block keeps \(\tau\) fixed. We take the maximum over an
empty list to be zero.

Let \(J_k\) and \(\mathsf R^{[k]}\) denote the candidates and
the matrix in \eqref{ridge:ports} at the start of block \(k\).
The initial block is indexed by \(0\). In a subsequent block
first read the main candidate. Read each queried site in full,
using the empty answer without a random draw if all its labels
have already been deleted. Remove each queried candidate \(z\)
from \(J\) and set its numerical value on the copy to
\(y(\kappa_z,X_z \mathfrak v_m)\). On a reversal add
\(F_l(z)\cap J\) to the list and also every remaining
candidate \(i\) for which
\begin{equation}\label{ridge:shield}
                  |\mathsf R^{[k]}_{iz}|^2>L .
\end{equation}
Process each site once. After a reversal at \(z\), give
every remaining candidate in \(H_0(z)\) priority over any further
possible reversal, including those already known to be empty.
All of them are in the recipient list and have empty answers.
Otherwise use fixed order. Candidates other
than the main candidate are called extra, including the whole
initial block and any forced empty observations. Since all
candidates whose lists of times have been shortened by a reversal
are processed in that block, the main candidate always has its
full list. Nominations by \eqref{ridge:shield} introduce no new
edges into the graph of labels.

\paragraph{The stopped process.}
Use the original \(J_0\times J_0\) throughout the trial as the
index set of a matrix \(D_{\mathrm{rec}}\), initially zero.
A query at \(z\) can stop the record at \(i\) because it
\emph{nominates} \(i\), even if \(i\) is only queried much later.
Immediately before observing \(z\), let \(P_-\) project onto the
candidates other than \(z\) that have never been nominated. Let
\(Q\le P_-\) project onto the newly nominated members of this set
after the answer, with the exceptional convention above. For a
candidate query the increment of the record is
\[
 \Delta D_{\mathrm{rec}}=(P_--Q)(\mathsf R'-\mathsf R)(P_--Q),
\]
using zero extension outside the indicated coordinates. A core
query changes no numerical entry but stops the records of its
nominees. In particular the record retains every increment
preceding the first nomination or query of either endpoint.
For survivors it agrees with the full numerical change. The
projection \(P_-\) is known before the answer, whereas \(Q\)
can depend on it.

Stop with numerical failure at the first violation of
\begin{equation}\label{ridge:stop}
 \begin{gathered}
 \|D_{\mathrm{rec}}\|_{\max}\le T^{b_*},\qquad
 \max_i T\sum_j |(D_{\mathrm{rec}})_{ij}|^2\le T^{r_*},\\
 T\|D_{\mathrm{rec}}\|_{\HS}^2\le N_*T^{-f},\qquad
                \max_{i\in J}\pi_i\le4\ell .
 \end{gathered}
\end{equation}
We also stop on reaching \(\lfloor N_*/2\rfloor\) main queries,
\(\lceil T^{-e_h-\varepsilon}\rceil\) main reversals or \(K_*\)
candidate reversals in one block. The stopping answer counts in
each applicable test. Even for an exceptional time the calculations
use the actual sign and the capped numerical nominations. The
number of queries is finite since each removes a candidate or
reads an undecided core site.

Only on reaching the target at \(\tau_{\min}\) do we propose the
whole installation for admission. On numerical failure or veto,
restore the numerical state at entry, retaining all information.
The core, all queried candidates and all outstanding nominations
become or remain frozen. Include the full neighborhood of the
exceptional last mark at sites still requiring action. A frozen
site continues its information clock if undecided and is never
queried again if fully read. Freezing alone removes no label.
On success and approval all queried candidates and the core are
installed permanently. All later decisions use the updated history,
including every observation on a discarded copy.

\subsection{One change of sign and the conditional mean}

For a query at \(z\), let \({\mathfrak g_z}=\mathsf R_{zz}\) just before the
change, with \(D=r_z^{\mathrm{new}}-r_z\) evaluated in the original
chart. Define
\begin{equation}\label{ridge:alpha}
 \alpha=\frac{D}{1+{\mathfrak g_z}D},\qquad
 k=\frac{\sqrt{H_z^{\mathrm{new}}/H_z}}{1+{\mathfrak g_z}D}.
\end{equation}
Write \(s'_z=s_z^{\mathrm{new}}\) and
\(d_z=y_z^{\mathrm{new}}-y_z\). By the determinant condition,
\[
 D=\frac{d_z}{s_z s'_z},\qquad
 1+\mathfrak g_zD
 =1-\frac{c'_z d_z}{s'_z}+\frac{s_z G_{zz}d_z}{s'_z}
 =\frac{s_z}{s'_z}(1+G_{zz}d_z).
\]
Whenever this denominator is nonzero, the physical resolvent
satisfies
\[
 G'_{ij}=G_{ij}-\frac{d_zG_{iz}G_{zj}}{1+G_{zz}d_z},
 \qquad G'_{zj}=\frac{G_{zj}}{1+G_{zz}d_z}.
\]
In the first identity, for \(i,j\ne z\), multiplication by
\(s_i s_j\) gives the coefficient
\(d_z/[s_z^2(1+G_{zz}d_z)]=\alpha\) on
\(\mathsf R_{iz}\mathsf R_{zj}\). In the second, for \(j\in F\),
the old chart factor \(s_z\) is replaced by \(s'_z\). Thus
\begin{equation}\label{ridge:step}
 \mathsf R'_{ij}=\mathsf R_{ij}-\alpha\mathsf R_{iz}\mathsf R_{zj}
       \quad(i,j\ne z),\qquad
 S'_{zF}=kS_{zF}.
\end{equation}
A subsequent change to the identity chart multiplies \(S'_{zF}\)
by a phase and leaves its contribution to \(\Gamma'\) unchanged.

The coordinates in \eqref{ridge:charts} are negative reciprocals.
In the chart of the true sign the new value \(r_{\mathrm{tr}}\)
satisfies \(|r_{\mathrm{tr}}|=O(T_m)\), \(-\Im r_{\mathrm{tr}}\asymp T_m\)
by \eqref{ridge:scale} with \(T_m\) in place of \(T\). On agreement
\(D=O(T)\). On reversal
\[
   D=-r_{\mathrm{tr}}^{-1}-r_z,\qquad D^{-1}=O(T_m),\qquad
   H_z^{\mathrm{new}}=\frac{-\Im r_{\mathrm{tr}}}{|r_{\mathrm{tr}}|^2}.
\]
Consequently when \({\mathfrak g_z}\) stays in a fixed compact subset of the
open upper half-plane the denominator in \eqref{ridge:alpha} is
bounded below by \(c\) on agreement and by \(c/|r_{\mathrm{tr}}|\) on
reversal. In particular
\[
  |\alpha|\le \ct,\qquad |\alpha_{\mathrm{agree}}|\le \ct T,\qquad
  |k|\le \ct\sqrt{T_m/T}\le \ct .
\]

Write \(\E_-\) for conditional expectation given
\(\mathscr F_{r-1}\) just before the \(r\)-th observation. At a
candidate query, let \(p_z^-\) denote the conditional probability of
a reversal. By \eqref{marks:deletion} and \eqref{marks:weights},
\[
 p_z^-=\sum_{l\in\mathcal L_z}\PP((z,l)\in\mathfrak D\mid
       \mathscr F_{r-1})\le\sum_{l\in\mathcal L_z}\mathfrak w_l
 \le z_n\le \ct T.
\]
At a main query the full list is available. Averaging the
conditional probability in Lemma~\ref{marks:prob} over the other
sites, with \(a_z=0\), yields
\[
 \begin{aligned}
 T^{-15/8}\left|p_z^--\frac{z_{j_z}}{1+z_{j_z}}\right|
 &\le \ct T^{-15/8}T(d^{400}T+T^{1-\beta})\\
 &=\ct(d^{400}T^{1/8}+T^{1/8-\beta})\\
 &\le\ct(d^{400-A/8}+d^{-A(1/8-\beta)})=o_d(1),
 \end{aligned}
\]
since \(A=10^{14}\) and \(\beta=d^{-100}\). This estimate is
uniform in the remaining number of observations.
At \({\mathfrak g_z}=\mathfrak g_z^0\) we have
\(1+{\mathfrak g_z}D=(s_z/s_z^{\mathrm{new}})
  (\kappa_z+y_z^{\mathrm{new}})/(\kappa_z+y_z)\).
As \(\kappa_z+y_z=k_z A_z\), the coefficient is
\[
 \alpha^0=\frac{b A_z}{s_z^2}
 \frac{k_z(y_z^{\mathrm{new}}-y_z)}{b(\kappa_z+y_z^{\mathrm{new}})}
          =\frac{b A_z}{s_z^2}(X_z \mathfrak v_m-\mu_z).
\]
Indeed, for \(v=X_z\mathfrak v_m\) and
\(k'_z=\kappa_z+b(1-v)\), direct subtraction gives
\[
 \begin{aligned}
 (1+v)k_z-(1+\mu_z)k'_z
     &=(v-\mu_z)(\kappa_z+2b),\\
 y_z^{\mathrm{new}}-y_z&=\frac{bR_z(v-\mu_z)}{k_z k'_z},
 \qquad \kappa_z+y_z^{\mathrm{new}}=\frac{R_z}{k'_z}.
 \end{aligned}
\]
Under the ideal law with reversal probability
\(z_{j_z}/(1+z_{j_z})\), the mean of \(v\) is
\(\sigma_z\mathfrak v_m(1-z_{j_z})/(1+z_{j_z})=\mu_z\).
Hence \(|\E_-\alpha^0|\le\ct T^{15/8}\) at a main query.
To pass to the actual diagonal, use the exact difference
\[
 \alpha-\alpha^0
 =-(\mathfrak g_z-\mathfrak g_z^0)\alpha\alpha^0 .
\]
At that query \(|\mathfrak g_z-\mathfrak g_z^0|\le
\ct(T^\eta+T^{b_*})\) by \eqref{ridge:entry} and \eqref{ridge:stop}.
Separating agreement and reversal yields
\[
 \begin{aligned}
 \E_-\big(|\alpha\alpha^0|+|\alpha|^j\big)
 &\le \ct_j\big(T^2+T^j+p_z^-\big)\le\ct_jT\qquad(j\ge2),\\
 |\E_-\alpha|&\le\ct\big(T^{15/8}+T^{1+\eta}+T^{1+b_*}\big)
        \le\ct T^{1+\eta}.
 \end{aligned}
\]
For an extra query we have only
\(\E_-|\alpha|\le\ct(T+p_z^-)\le\ct T\).
Consequently, as long as the pre-query diagonal at \(z\) lies
in the specified compact set,
\begin{equation}\label{ridge:moment}
 \begin{aligned}
 |\E_-\alpha|&\le \ct T u_z,
 &\E_-|\alpha|^j&\le \ct_j T\quad (j\ge2),\\
 u_z&=T^\eta\quad\text{for a main query},
 &u_z&=1\quad\text{for an extra query}.
 \end{aligned}
\end{equation}
A forced empty installation is allowed in the second case.
These estimates use no conditioning on admission.

\subsection{Uniform estimates within a block}

At the beginning of every block all remaining candidates have
their full numerical records. From \eqref{ridge:stop},
\[
 T^2\sum_{j\in J_k}|\mathsf R^{[k]}_{ij}-\mathsf R^0_{ij}|^4
 \le T\|D_{\mathrm{rec}}\|_{\max}^2
             \left(T\sum_j|(D_{\mathrm{rec}})_{ij}|^2\right)
 \le T^{1+2b_*+r_*}=T^{1.505}.
\]
Since \(1.505>1+\delta\) and \(T^{b_*}\le d^{-A b_*}=o(d^{-48})\),
the starting bounds \eqref{ridge:entry} on fourth powers and
off-diagonal maxima persist with fixed enlarged constants. Write
\(R_4^4=\ct H_*/T^2\) for a bound on the unscaled row fourth sum at
a block start.  Write \(m_0=\ct d^{-.3}\) for the off-diagonal bound
and \(u=\ct d^{-48}\) off the graph \(H_0\).  The estimates are relative
to the original entry matrix at each block, so the constants do not
multiply from block to block.

Since \(2b_*>\theta\), every edge of \eqref{ridge:shield} initially
satisfied \(|\mathsf R^0_{iz}|^2>L/4\).  There is consequently a fixed
envelope of possible numerical nominations, with forward and reverse
degrees bounded by
\begin{equation}\label{ridge:degree}
 D_{\mathrm{sh}}=\ct\left(T^{-2}H_* L^{-2}
                        +d^{400}+T^{-1/d^{60}}\right)
             \le \ct T^{-1+\gamma}.
\end{equation}
To verify the bound, the set
\(\mathcal D_i=\{z\in J_0\setminus\{i\}:|\mathsf R^0_{iz}|^2>L/4\}\)
satisfies
\[
 \frac{L^2}{16}|\mathcal D_i|
 \le \sum_z|\mathsf R^0_{iz}|^4\le \ct H_*/T^2,
 \qquad T^{-2}H_* L^{-2}=T^{-2+1.5-.36}=T^{-.86}.
\]
Enlarge these neighborhoods by \(H_0(i)\) and the capped
geographic sets. Symmetry gives the reverse degree bound, and
\eqref{ridge:tail} bounds all edge lengths by \(R_0\). We choose
the constant in \(D_{\mathrm{sh}}\) large enough for both bounds.

A main block has extra queries only if its main site reverses.
Each reversal accounts for at most \(D_{\mathrm{sh}}\) new
nominations. The initial block has the additional list due to
the core, of size at most
\[
 \ct T^{-.001}(d^{400}+T^{-d^{-60}})
 \le\ct T^{-.001-400/A}+\ct T^{-.001-d^{-60}}
 \le\ct D_{\mathrm{sh}}.
\]
Up to and including any stopping answer, the number of candidate
reversals within a block is at most \(K_*\). Summing over the
initial block and the main blocks with reversals gives the bound
\begin{equation}\label{ridge:extras}
 \ct(1+T^{-e_h-\varepsilon})K_* D_{\mathrm{sh}}
         \le \ct N_* T^{\gamma'} .
\end{equation}
Indeed, after division by \(N_*\), the exponent is at least
\(\gamma-\varepsilon-.00011=.13939>\gamma'=.139\).
With the quota on main queries the total number of candidate
queries is therefore at most \(N_*/2+\ct N_*T^{\gamma'}<N_*\).
This estimate uses no success condition.

For a fixed block consider a prefix \(U\) of its queried
candidates, possibly ending on the stopping answer. Define
\[
 a_z^{\circ}=\frac{D_z}{1+D_z\mathsf R^{[k]}_{zz}},\qquad
 D_{\circ}=\diag(a_z^\circ:z\in U),\qquad
 O=\off\mathsf R^{[k]}_{UU}.
\]
Here \(D_z\) is the chart change prescribed by the actual answer,
and the diagonal in this display is evaluated at block entry.
By \eqref{ridge:entry} and \eqref{ridge:stop} the latter diagonal
is within \(\ct(T^\eta+T^{b_*})\) of the reference values.
Thus the estimates following \eqref{ridge:step} apply to \(a_z^\circ\)
with this fixed diagonal, giving \(\ct T\) on agreement and \(\ct\)
on reversal. We first check the simultaneous Woodbury coefficient
\[
                   A_{\circ}=D_{\circ}(I+O D_{\circ})^{-1}.
\]
With \(D=\diag(D_z:z\in U)\), this coefficient equals
\(D(I+\mathsf R^{[k]}_{UU}D)^{-1}\) whenever the indicated inverse
exists. Denoting the old diagonal of chart factors on \(U\)
by \(s\), the new one by \(s'\) and the physical diagonal change
by \(d_y\), we have
\[
 I+\mathsf R^{[k]}_{UU}D
       =s(I+G^{[k]}_{UU}d_y)(s')^{-1},\qquad
 D=d_y(ss')^{-1}.
\]
This reduces the physical inverse identity to the asserted formula.
Factoring \(I+\mathsf R^{[k]}_{UU}D\) as
\((I+O D_\circ)(I+(\diag\mathsf R^{[k]}_{UU})D)\)
gives the representation of \(A_\circ\) even for zero changes.

Let \(U_{\rm r}\) and \(U_{\rm a}\) denote the reversals and
agreements in \(U\). Give the former weight \(\mathfrak b_z=1\)
and the latter weight \(\mathfrak b_z=K_*\). Two reversals cannot
be adjacent in \(H_0\). For an agreement row the denominator
\(K_*\) compensates for all possible reversal columns in \(H_0(z)\).
Thus
\[
 \begin{aligned}
 \frac1{\mathfrak b_z}
 \sum_{w\in U_{\rm r}}|O_{zw}a_w^\circ|\mathfrak b_w
 &\le
 \begin{cases}
 \ct K_*u&z\in U_{\rm r},\\
 \ct K_*m_0/K_* & z\in U_{\rm a},
 \end{cases}\\
 \frac1{\mathfrak b_z}
 \sum_{w\in U_{\rm a}}|O_{zw}a_w^\circ|\mathfrak b_w
 &\le \ct K_*T |U|^{3/4}
       \left(\sum_{w\in U}|O_{zw}|^4\right)^{1/4}.
 \end{aligned}
\]
Together these inequalities give
\begin{equation}\label{ridge:woodsmall}
 \max_z\mathfrak b_z^{-1}
     \sum_{w\in U}|O_{zw}a_w^\circ|\mathfrak b_w
 \le \ct\left(K_*u+m_0+K_*T|U|^{3/4}R_4\right)=o(1).
\end{equation}
Here \(K_*u\le\ct d^{26-48}\), while
\(|U|\le \ct K_*T^{-.86}\) and \(R_4\le \ct T^{-.125}\) give
\[
 K_*T|U|^{3/4}R_4\le\ct K_*^{7/4}T^{1-(3/4).86-.125}
            =\ct K_*^{7/4}T^{.23}=o_d(1).
\]
By \eqref{ridge:woodsmall} the entrywise absolute matrix
\(|O||D_{\circ}|\) has spectral radius \(o(1)\). The inverse
\( (I+O D_\circ)^{-1}\) therefore exists. The two factorizations
above show that \(I+G^{[k]}_{UU}d_y\) is invertible, proving
existence of the physical inverse for the entire prefix.
For the Euclidean norm estimate write \(E=|D_\circ|^{1/2}\) and
\(D_\circ=E\Phi E\) with \(\Phi\) diagonal unitary. The nonzero
eigenvalues of \(E|O|E\) and \(|O|E^2\) coincide. Since \(O\) is
symmetric, the former is real symmetric, so that
\[
 \|EOE\|\le\|E|O|E\|=\rho(|O|E^2)=o(1).
\]
Here \(\rho\) denotes the spectral radius and \(|O|\) is taken
entrywise. In particular \(\Phi(I+EOE\Phi)^{-1}\) has norm at
most two. For the row estimate,
\eqref{ridge:woodsmall} gives \(|O|E^2\mathfrak b\le\mathfrak b/2\)
componentwise, whence
\[
 \left|(I+OD_\circ)^{-1}\right|\ind
 \le\sum_{j\ge0}(|O|E^2)^j\mathfrak b\le 2\mathfrak b .
\]
The column \(\ind\) here has all entries one. These two bounds yield
\begin{equation}\label{ridge:woodbound}
 \begin{gathered}
 A_{\circ}=E U_{\circ}E,\qquad
 U_\circ=\Phi(I+EOE\Phi)^{-1},\qquad \|U_{\circ}\|\le2,\\
 \|\mathsf R^{[k]}_{iU}A_{\circ}\|_1
           \le 2\sum_{z\in U}|\mathsf R^{[k]}_{iz}a_z^\circ|
                                                      \mathfrak b_z .
 \end{gathered}
\end{equation}
In the last line the norm is the vector \(\ell^1\) norm.

Any still present candidate \(i\) has at most one neighbor in
\(H_0(i)\) among the reversals in \(U\), since all such
neighbors forced empty are processed before another possible
reversal. Thus the second bound in \eqref{ridge:woodbound} is
\(O(m_0+K_*u+K_*^{7/4}T^{.23})=o(1)\) for such \(i\). On the
remaining rows and columns,
\begin{equation}\label{ridge:wood}
 \mathsf R^{\mathrm{cur}}_{ij}-\mathsf R^{[k]}_{ij}
   =-\mathsf R^{[k]}_{iU}A_{\circ}\mathsf R^{[k]}_{Uj}.
\end{equation}
For \(J_{\rm cur}=J_k\setminus U\) the two consequences we need are
\[
 \begin{aligned}
 \max_{j\in J_{\rm cur}}
 |\mathsf R^{\rm cur}_{ij}-\mathsf R^{[k]}_{ij}|
 &\le m_0\|\mathsf R^{[k]}_{iU}A_\circ\|_1=o(1),\\
 \|\mathsf R^{\rm cur}_{i,J_{\rm cur}}
       -\mathsf R^{[k]}_{i,J_{\rm cur}}\|_4
 &\le\sum_{z\in U}|(\mathsf R^{[k]}_{iU}A_\circ)_z|
          \|\mathsf R^{[k]}_{z,J_{\rm cur}}\|_4
 \le o(1)R_4.
 \end{aligned}
\]
This proves the compact upper half-plane bound for the diagonal
before every query, including the first stopping query, and gives
uniform bounds for the fourth sums. In particular the nonzero
denominators give invertibility at each update, and
\eqref{ridge:step} and \eqref{ridge:moment} hold up to and
including the first stopping answer.

For use with stopped records let
\[
 V_i(U)=\sum_{z\in U}|a_z^\circ||\mathsf R^{[k]}_{iz}|^2 .
\]
The Woodbury formula also gives the sharper bounds
\begin{equation}\label{ridge:Vrow}
\begin{aligned}
 |\mathsf R^{\mathrm{cur}}_{ij}-\mathsf R^{[k]}_{ij}|
       &\le2\sqrt{V_i(U)V_j(U)},\\
 \sum_{i\in J_k} V_i(U)^2 &\le \ct K_*^2 R_4^4,\\
 V_i(U)&\le \ct K_* L
    \quad\text{if \(i\) is present and has not been nominated}.
\end{aligned}
\end{equation}
The first bound holds on still present pairs by the factorization in \eqref{ridge:woodbound}.
For the second, \(\sum_z|a_z^\circ|\le \ct(K_*+T|U|)\le \ct K_*\)
and the triangle inequality in \(\ell^2(J_k)\) gives
\[
 \left(\sum_{i\in J_k}V_i(U)^2\right)^{1/2}
 \le\sum_{z\in U}|a_z^\circ|
    \left(\sum_{i\in J_k}|\mathsf R^{[k]}_{iz}|^4\right)^{1/2}
 \le \ct K_*R_4^2 .
\]
For the last inequality, each reversal costs at most \(\ct L\) by
\eqref{ridge:shield}.  Agreements cost at most
\(\ct T\sqrt{|U|}R_4^2\le \ct\sqrt{K_*}T^{.32}\).
For a nominated candidate still present the priority rule for
\(H_0\) allows at most one reversal with the larger bound \(m_0\), so
\[
  V_i(U)\le \ct(m_0^2+K_*u^2+\sqrt{K_*}T^{.32})\le \ct .
\]
In particular, if a reversal at \(z\) leaves the record at \(i\) running, then just before
that answer
\begin{equation}\label{ridge:kept}
                 |\mathsf R_{iz}|\le \ct\sqrt{K_*L}.
\end{equation}
Indeed the block entry edge has squared magnitude at most \(L\)
and the first line of \eqref{ridge:Vrow} applies to the earlier
prefix.

\subsection{The contribution of the passive rows}

We compute the effect of one query on \eqref{ridge:white} at
fixed \(\tau\). Within this calculation write
\[
 \begin{gathered}
 s=\pi_z,\qquad \wp=H_z/T\asymp1,\qquad
 \psi_i^{(z)}=\sqrt{T H_i/H_z}\,\mathsf R_{iz}\quad(i\ne z),
 \qquad \zeta=-\alpha/\sqrt T,\\
 V_z^{\mathrm{core}}=\sum_{c\in F}|\psi_c^{(z)}|^2
       =\frac{\|\mathcal C_{z,:}\|^2}{4T \wp^2},\qquad
 L_z=(\E_-|\zeta|^2)V_z^{\mathrm{core}}.
 \end{gathered}
\]
Abbreviate \(\psi_i=\psi_i^{(z)}\). By \eqref{ridge:unitary}
and the compactness just proved,
\[
 \sum_{i\ne z}|\psi_i|^2=\frac{\Im {\mathfrak g_z}-H_z|{\mathfrak g_z}|^2}{\wp}\le \ct .
\]
Thus \(V_z^{\mathrm{core}},L_z\le \ct\) by \eqref{ridge:moment}.
Let \(o={\mathscr E}\setminus\{z\}\).  The new exterior coupling in the
old normalization, \(\mathsf Y=\mathcal C'\mathsf L_\tau^{-1/2}\), has rows
\[
 w_i=x_i+\zeta \psi_i x_z\quad(i\in o),\qquad w_z=k x_z
\]
by \eqref{ridge:step}.  Define
\[
 \mathsf D=\mathsf Y^*\mathsf Y-\mathsf X^*\mathsf X
      =\mathsf L_\tau^{-1/2}(\Gamma'-\Gamma)\mathsf L_\tau^{-1/2}.
\]
Since \(\Gamma'+\tau I=\mathsf L_\tau^{1/2}(I+\mathsf D)
\mathsf L_\tau^{1/2}\), the updated leverage is
\(w_i(I+\mathsf D)^{-1}w_i^*\). The newly passive row \(z\) remains
in the Gram matrix, with contribution \(|k|^2x_z^*x_z\) in the
old normalization. For the rest of this section \(\|\cdot\|_1\)
on matrices denotes the trace norm.

\begin{lemma}\label{ridge:optical}
For each actual pre-query history,
\begin{align}
 \|\mathsf X_o^* \psi_o\| &\le \ct\sqrt{s/T}, \label{ridge:cross}\\
 \E_- \mathsf D&=-L_z x_z^*x_z+\mathcal E_z,\qquad
                   \|\mathcal E_z\|_1\le \ct s u_z, \label{ridge:Dmean}\\
 \E_-\Tr \mathsf D^2 &\le \ct s^2/T,\qquad \|\mathsf D\|\le \ct s/T.
                                                        \label{ridge:Dtwo}
\end{align}
For agreement the last deterministic bound improves to \(\ct s\).
The first two assertions also hold without normalization, with
\(\mathcal C\) in place of \(\mathsf X\),
\(s=\|\mathcal C_{z,:}\|^2\), and \(\mathsf D=\Gamma'-\Gamma\).
\end{lemma}

\begin{proof}
Put \(B_F=S_{FF}\).  Unitarity and symmetry imply
\[
 \Gamma=I-B_F^* B_F,\quad \bar\Gamma=I-B_F B_F^*,\quad
       \mathsf L_\tau^{-1/2}B_F^*=B_F^*\overline{\mathsf L}_\tau^{-1/2}.
\]
Indeed, \(\Gamma B_F^*=B_F^*\bar\Gamma\), so that
the last identity follows first for polynomials and then by
spectral calculus. Orthogonality of the columns indexed by
\(F\) to the column indexed by \(z\) yields
\[
 \begin{aligned}
 \mathsf X^*S_{{\mathscr E}z}
 &=-\mathsf L_\tau^{-1/2}B_F^* S_{Fz}
   =-B_F^*\overline{\mathsf L}_\tau^{-1/2}\mathcal C_{z,:}^{\trp}
   =-B_F^*x_z^{\trp},\\
 2\ii\sqrt T\,\wp\,\mathsf X_o^*\psi_o
 &=-B_F^*x_z^{\trp}-x_z^*S_{zz}.
 \end{aligned}
\]
The norm on the second line is at most
\((\|B_F\|+|S_{zz}|)\sqrt{s}\le2\sqrt s\). This proves
\eqref{ridge:cross}, uniformly as \(\tau\) decreases.

To compute the coefficient of \(x_z^*x_z\) we use
\[
 \Im\alpha
  =\frac{H_z-H_z^{\mathrm{new}}-(\Im {\mathfrak g_z})|D|^2}{|1+{\mathfrak g_z}D|^2},\qquad
 (1+{\mathfrak g_z}D)^{-1}=1-{\mathfrak g_z}\alpha
\]
to obtain
\[
 |k|^2=|1-{\mathfrak g_z}\alpha|^2-
                \frac{\Im\alpha+(\Im {\mathfrak g_z})|\alpha|^2}{H_z}.
\]
Also \(\|\psi_o\|^2+V_z^{\mathrm{core}}=(\Im {\mathfrak g_z}-H_z|{\mathfrak g_z}|^2)/\wp\).
Combining the terms in \(|\alpha|^2\) gives
\[
 \frac{|\alpha|^2}{T}(\|\psi_o\|^2+V_z^{\mathrm{core}})
          + |{\mathfrak g_z}\alpha|^2-\frac{(\Im {\mathfrak g_z})|\alpha|^2}{H_z}=0.
\]
Thus, writing \(\alpha_{\mathrm{av}}=\E_-\alpha\),
\begin{equation}\label{ridge:balance}
 (\E_-|\zeta|^2)\|\psi_o\|^2+\E_-|k|^2-1
          =-2\Re({\mathfrak g_z}\alpha_{\mathrm{av}})-\frac{\Im\alpha_{\mathrm{av}}}{H_z}-L_z .
\end{equation}
In this identity \(\E_-|k|^2\) is the contribution of the newly
passive row with terminal dissipation. Excluding that row would
leave an additional negative term \(-\E_-|k|^2\) on the right,
which can be of order one when \(T_m\asymp T\). Expanding the
Gram difference gives
\[
 \mathsf D=\zeta\mathsf X_o^*\psi_o x_z+\bar \zeta x_z^*\psi_o^*\mathsf X_o
           +(|\zeta|^2\|\psi_o\|^2+|k|^2-1)x_z^*x_z.
\]
For a rank-one product \(uv^*\), the trace norm equals
\(\|u\|_2\|v\|_2\). By \eqref{ridge:cross} and
\eqref{ridge:balance} we therefore have
\[
 \begin{aligned}
 \|\mathsf D\|_1
 &\le \ct s\big(|\zeta|/\sqrt T+1+|\zeta|^2\big),\\
 \|\E_-\mathsf D+L_z x_z^*x_z\|_1
 &\le 2|\E_-\zeta|\|\mathsf X_o^*\psi_o\|\sqrt s
       +(2|\mathfrak g_z|+H_z^{-1})s|\alpha_{\rm av}|\\
 &\le\ct(\sqrt T u_z\,s/\sqrt T+T^{-1}sT u_z)=O(su_z).
 \end{aligned}
\]
This proves \eqref{ridge:Dmean}. For the square and the deterministic
bound use \eqref{ridge:moment} in the form
\[
  \E_-|\zeta|^2\le \ct,\quad \E_-|\zeta|^4\le \ct/T,\quad
  |\zeta|\le \ct/\sqrt T,\quad |\zeta_{\mathrm{agree}}|\le \ct\sqrt T.
\]
Indeed \(\Tr\mathsf D^2\le\|\mathsf D\|_1^2
 \le \ct s^2(|\zeta|^2/T+1+|\zeta|^4)\). For the unnormalized
coupling the same column calculation uses only \(\|B_F\|\le1\).
\end{proof}

\subsection{The number of main queries}

Applying the unnormalized estimate in Lemma~\ref{ridge:optical}
with \(\|\mathcal C_{z,:}\|^2=4T\wp^2 V_z^{\mathrm{core}}\) and
\(L_z\le \ct V_z^{\mathrm{core}}\), we have
\begin{equation}\label{ridge:raw}
 \E_-\Delta\Tr\Gamma
      \le -4T \wp^2 V_z^{\mathrm{core}} L_z+\ct T u_z
      \le -cT L_z^2+\ct T u_z .
\end{equation}
This needs no lower bound on the reversal probability. The trace
lies in \([0,|F|]\) and is independent of \(\tau\) for fixed data.
Pad the sequence of observations with null increments after
termination, and denote its deterministic horizon by \(b_0\)
(one may take \(2N_*\)). For a core observation or a null
increment put \(L_z=u_z=0\). At any stopping time \(\rho\)
in this sequence the event that an index \(j\) is in the
remaining part of the trial is known at \(j-1\). Consequently,
writing \(L_{(j)},u_{(j)}\) for the quantities at that index,
successive conditioning in \eqref{ridge:raw} gives
\[
 \begin{aligned}
 cT\,\E\left[\sum_{j>\rho}L_{(j)}^2\mid\mathscr F_\rho\right]
 &\le\E\left[\sum_{j>\rho}
   \big(-\Delta_j\Tr\Gamma+\ct T u_{(j)}\big)
                         \mid\mathscr F_\rho\right]\\
 &\le\Tr\Gamma_\rho+\ct T N_*(T^\eta+T^{\gamma'}).
 \end{aligned}
\]
The last step uses \eqref{ridge:extras}, including the possibility
of a stop inside a block. The conditional expected sum of squares
is thus at most
\[
 D_0=\ct\big(|F|/T+N_*T^\eta+N_*T^{\gamma'}\big)
 \le\ct(T^{-1.001}+T^{-1.05}+T^{-1.046})\le\ct T^{-1.05},
\]
with the constant chosen so that \(D_0\ge1\).
Starting from \(\rho_0=0\), let \(\rho_{k+1}\) be the first index
after \(\rho_k\) at which the sum of squares since \(\rho_k\)
reaches \(2D_0\), or \(\infty\) if this never occurs. By
conditional Markov inequality,
\[
 \begin{aligned}
 \PP(\rho_{k+1}\le b_0)
 &=\E\big[\ind_{\{\rho_k\le b_0\}}
    \PP(\rho_{k+1}\le b_0\mid\mathscr F_{\rho_k\wedge b_0})\big]\\
 &\le\tfrac12\PP(\rho_k\le b_0)\le 2^{-k-1}.
 \end{aligned}
\]
Each overshoot is bounded by an absolute constant. With
\(j=\lceil T^{-.01}\rceil\), on \(\{\rho_j>b_0\}\) the sum is
at most \(j(2D_0+\ct)\). Hence
\begin{equation}\label{ridge:escape}
  \ell\sum_z L_z
      \le \ct\ell\sqrt{N_* T^{-.01}D_0}
      \le \ct T^{.0575}
\end{equation}
outside an event of probability at most \(\exp(-cT^{-.01})\).
The exponent is \(1.18-(1.185+.01+1.05)/2\).

\paragraph{A potential with two signs.}
Use the following combination of the active fourth powers and
the full trace,
\begin{equation}\label{ridge:potential}
 \mathfrak M=
 \begin{cases}
  \mathfrak P+10\ell\mathfrak A,&\tau>1,\\
  \mathfrak P-10\ell\mathfrak A,&0<\tau\le1 .
 \end{cases}
\end{equation}
We estimate a query at fixed \(\tau\).  In the sums below \(i\)
ranges over \(J\setminus\{z\}\) just before the query.  Define
\[
 J_z^{\mathrm{wt}}=\sum_i\pi_i|\psi_i|^2
   \le \ct\sqrt{|F|\ell H_*}\le \ct\ell T^{.1595}.
\]
The first inequality follows from
\(\sum_{i\in J}\pi_i^2\le4\ell|F|\) and
\(\sum_i|\psi_i|^4\le \ct H_*\) by the fourth sum on current rows.
Indeed \(|\psi_i|^4\le \ct T^2|\mathsf R_{iz}|^4\) on candidates
and \((1.5-1.18-.001)/2=.1595\). Write
\(J_w=J_z^{\mathrm{wt}}\). In the old normalization
\[
 d_i^0=\|w_i\|^2-\pi_i
       =2\Re(\zeta\psi_i x_z x_i^*)+|\zeta|^2 |\psi_i|^2s .
\]
For the linear term use the contraction \(\|\mathsf X\|\le1\)
and \(\pi_i\le 4\ell\) to obtain
\[
 \left|\sum_i\pi_i\psi_i x_z x_i^*\right|^2
 \le\sum_i\pi_i^2|\psi_i|^2\sum_i|x_z x_i^*|^2
 \le 4\ell J_w\|\mathsf X x_z^*\|^2\le4s\ell J_w .
\]
For the second moment separate the linear and quadratic parts.
Since \(|x_z x_i^*|^2\le s\pi_i\),
\[
 \sum_i|d_i^0|^2\le8|\zeta|^2 s J_w
             +2|\zeta|^4 s^2\sum_i|\psi_i|^4 .
\]
Taking conditional expectations and using
\eqref{ridge:moment} gives
\begin{equation}\label{ridge:bare}
\begin{aligned}
 \left|\sum_i\pi_i\E_- d_i^0\right|
        &\le \ct\sqrt T u_z\sqrt{s\ell J_w}+\ct sJ_w,\\
 \E_-\sum_i|d_i^0|^2 &\le \ct sJ_w+\ct s^2 H_*/T .
\end{aligned}
\end{equation}

For the effect of renormalization let
\[
 B_X=\sum_i\pi_i x_i^*x_i,\qquad
 B_Y=\sum_i\pi_i w_i^*w_i,\qquad
 D'=(I+\mathsf D)^{-1}-I .
\]
Since \(s\le4\ell\), \(\|\mathsf D\|\le \ct\ell/T=o(1)\).
Moreover,
\[
 \mathsf X^*\mathsf X=\Gamma(\Gamma+\tau I)^{-1}\preceq
          (1+\tau)^{-1}I,\qquad
 \mathsf Y^*\mathsf Y=\mathsf X^*\mathsf X+\mathsf D\preceq2I .
\]
It follows that \(\|B_X\|\le 4\ell/(1+\tau)\) and \(\|B_Y\|\le8\ell\).
Expansion into two cross terms and a square gives the trace norm
bound
\[
 \|B_Y-B_X\|_1\le \ct|\zeta|\sqrt{s\ell J_w}+\ct|\zeta|^2sJ_w ,
\]
since \(\|\sum_i\pi_i x_i^*\psi_i\|\le 2\sqrt{\ell J_w}\).
We claim
\begin{equation}\label{ridge:normcorr}
\begin{aligned}
 \E_-\Tr B_YD'
 &\le \frac{4\ell s L_z}{1+\tau}
  +\ct\left(\ell s u_z+\frac{\ell s^2}{T}
       +s\sqrt{\frac{s\ell J_w}{T}}+\frac{s^2 J_w}{T}\right),\\
 \E_-\sum_i|w_i D'w_i^*|^2&\le \ct\ell s^2/T .
\end{aligned}
\end{equation}
Indeed
\[
 D'=-\mathsf D+\mathsf D^2(I+\mathsf D)^{-1},\qquad
 0\preceq \mathsf D^2(I+\mathsf D)^{-1}\preceq2\mathsf D^2.
\]
Pairing \(-\E_-\mathsf D\) with \(B_X\) in
\eqref{ridge:Dmean} gives \(4\ell s L_z/(1+\tau)+O(\ell su_z)\)
as an upper bound. The inverse remainder costs
\(2\|B_Y\|\E_-\Tr\mathsf D^2\le \ct\ell s^2/T\), while
\[
 \E_-|\Tr (B_Y-B_X)\mathsf D|
 \le \big(\E_-\|B_Y-B_X\|_1^2\cdot\E_-\Tr\mathsf D^2\big)^{1/2}
 \le \ct\left(s\sqrt{s\ell J_w/T}+s^2 J_w/T\right).
\]
For the second line, \(\max_i\|w_i\|^2\le \ct\ell\) because
\(|\psi_i|\le \ct\sqrt T\) on candidates. Therefore
\[
 \sum_i|w_i D'w_i^*|^2
   \le \ct\ell\Tr(D'\mathsf Y^*\mathsf Y D')
   \le \ct\ell\Tr\mathsf D^2 ,
\]
which proves \eqref{ridge:normcorr} by \eqref{ridge:Dtwo}.

For a main query, \(2\ell\le s\le4\ell\) and \(u_z=T^\eta\).
Every term on the right of \eqref{ridge:bare} is \(o(\ell^2)\).
After division by \(\ell^2\) they are bounded, in order, by
\(\ct T^{\eta-e_{\ell}/2}, \ct T^{.1595}, \ct T^{.1595}, \ct T^\delta\).
The four error terms in the first line of
\eqref{ridge:normcorr}, after the same division, are bounded by
\(\ct(T^\eta+T^{e_{\ell}}+T^{e_{\ell}/2}+T^{e_{\ell}})\).
Removing row \(z\) from \(\mathfrak P\) subtracts \(s^2\).
Using \(\pi_i'=\pi_i+d_i^0+w_iD'w_i^*\) gives
\begin{align*}
 \E_-\Delta\mathfrak P
 &=-s^2+2\sum_i\pi_i\E_-(d_i^0+w_iD'w_i^*)
       +\sum_i\E_-(d_i^0+w_iD'w_i^*)^2\\
 &\le -s^2+\frac{8\ell s L_z}{1+\tau}+o(\ell^2).
\end{align*}
For the trace in \eqref{ridge:potential}, write
\(V=\mathsf X^*\mathsf X\). Cyclicity of trace, followed by
right multiplication by \((I+\mathsf D)^{-1}\), gives
\[
 \begin{aligned}
 \Delta\mathfrak A
 &=\Tr\big[(V+\mathsf D)(I+\mathsf D)^{-1}-V\big]\\
 &=\Tr\big[(I-V)\mathsf D(I+\mathsf D)^{-1}\big]\\
 &=\Tr[(I-V)\mathsf D]
        -\Tr[(I-V)\mathsf D^2(I+\mathsf D)^{-1}].
 \end{aligned}
\]
Here \(0\preceq I-V\preceq I\), so the last trace is between
zero and \(2\Tr\mathsf D^2\). Consequently \eqref{ridge:Dmean}
and \eqref{ridge:Dtwo} yield
\begin{equation}\label{ridge:Achange}
 \E_-\Delta\mathfrak A
       =-L_z x_z(I-\mathsf X^*\mathsf X)x_z^*
                         +O(su_z+s^2/T).
\end{equation}
For \(\tau>1\) the inequality
\(I-V\succeq\tau I/(1+\tau)\) implies
\[
 \E_-\Delta\mathfrak M
 \le -s^2+\frac{8-10\tau}{1+\tau}\ell s L_z
       +o(\ell^2)\le-s^2+o(\ell^2).
\]
For \(\tau\le1\) the sign of the trace term changes. Here
\[
 L_z\le\ct\|\mathcal C_{z,:}\|^2/T
 \le\ct(1+\tau)s/T\le\ct T^{e_\ell},
\]
so that \(\ell s L_z+\ell(su_z+s^2/T)=o(\ell^2)\) for a main query.
For an extra query use \(s\le4\ell,\ J_w\le \ct\ell,\ u_z=1\) in
\eqref{ridge:bare}--\eqref{ridge:Achange}.  The largest relative
loss is \(T^{-e_{\ell}/2}\) from the linear term of \eqref{ridge:bare}.
We have proved
\begin{equation}\label{ridge:drift}
 \E_-\Delta\mathfrak M\le
 \begin{cases}
  -s^2+o(\ell^2),&\text{main},\\
  \ct\ell^2T^{-e_{\ell}/2},&\text{extra}.
 \end{cases}
\end{equation}
Let \(\mathscr H\) denote the history at the start of a main
block and \(Y\) its number of extra queries. As extras require a
main reversal, \(\E[Y\mid\mathscr H]\le\ct T K_*D_{\mathrm{sh}}\).
Whether the \(j\)-th extra query is performed is known before
its answer. Denoting these successive pre-query histories by
\(\mathscr H_{j-}\) and padding with zeros, we obtain from
\eqref{ridge:drift}
\[
 \begin{aligned}
 \E\left[\sum_{j=1}^Y\Delta_j\mathfrak M\mid\mathscr H\right]
 &=\sum_{j\ge1}\E\left[\ind_{\{Y\ge j\}}
      \E[\Delta_j\mathfrak M\mid\mathscr H_{j-}]
                          \mid\mathscr H\right]\\
 &\le \ct\ell^2T^{-e_\ell/2}\E[Y\mid\mathscr H]\\
 &\le \ct\ell^2 T^{.14-.00011-.09}=o(\ell^2).
 \end{aligned}
\]
The main query costs at most \(-4\ell^2+o(\ell^2)\) in expectation.
The expected decrease over the block is therefore at least
\(2\ell^2\), including a possible stopping answer.

During each decrease of \(\tau\) all leverages are nondecreasing and
\(\max_J\pi_i\le2\ell\).  Along this motion,
\[
 \dd\mathfrak P=2\sum_{i\in J}\pi_i\,\dd\pi_i
      \le4\ell\sum_{i\in{\mathscr E}}\dd\pi_i=4\ell\,\dd\mathfrak A .
\]
By \eqref{ridge:potential} the jump at one is
\(-20\ell\mathfrak A\) and below one
\(\dd\mathfrak M\le-6\ell\,\dd\mathfrak A\le0\).
Above one its positive variation is bounded by \(14\ell\) times
the increase of \(\mathfrak A\), and on any such segment
\[
  -\partial_\tau\mathfrak A
      =\sum_{\xi\in\spec\Gamma}\frac{\xi}{(\xi+\tau)^2}
      \le |F|/\tau^2 .
\]
Here the sum counts multiplicities. All decreasing intervals in
\(\tau\) have disjoint interiors, even though
\(\Gamma\) changes between them.  The total positive variation is therefore at most
\[
 14\ell |F|\sum_{[v,w]\subset[1,\infty)}
             \int_v^w\tau^{-2}\,\dd\tau
 \le 14\ell |F|\int_1^\infty\tau^{-2}\,\dd\tau=14\ell |F|,
\]
where the sum ranges over the traversed intervals above one.
At a block start \(|\mathfrak M|\le14\ell|F|\), and at every
block end, even on failure, \(\mathfrak M\ge-10\ell|F|\).
For a history \(\mathscr H\) at a main block start let
\(N_{\rm rem}\) count all remaining main queries, including
the present one. With \(\Delta_b\mathfrak M\) denoting the change
in block \(b\) at fixed \(\tau\), the existence of that block is
decided by its start. Thus the tower property and telescoping give
\[
 \begin{aligned}
  2\ell^2\E[N_{\rm rem}\mid\mathscr H]
    &\le -\E\left[\sum_{b=1}^{N_{\rm rem}}\Delta_b\mathfrak M
                      \mid\mathscr H\right]\\
    &\le\mathfrak M_{\rm start}
       -\E[\mathfrak M_{\rm end}\mid\mathscr H]+14\ell|F|\\
    &\le(14+10+14)\ell|F|.
 \end{aligned}
\]
Inside a block, finish
that block first and use the bound at the next block boundary, adding
at most one main query.  This also handles the initial extra block.
For \(b_1=\lceil 40|F|/\ell\rceil\), the conditional probability
of making a further \(b_1\) main queries at any such time is at
most \(1/2\). Apply this estimate at each successive multiple
of \(b_1\) main queries. If \(N_{\rm main}\) denotes their
eventual number, the tower property gives
\[
 \PP(N_{\rm main}\ge(k+1)b_1)\le\tfrac12\PP(N_{\rm main}\ge kb_1).
\]
Taking \(k=\lfloor\lfloor N_*/2\rfloor/b_1\rfloor\) and using
\(N_*\ell/|F|\ge T^{-.004}/2\) yields
\begin{equation}\label{ridge:mainquota}
 \PP\{\text{main query quota reached}\}
      \le \ct\exp(-cN_*\ell/|F|)
      \le \ct\exp(-cT^{-.004}).
\end{equation}
All these estimates concern the actually stopped trial.

\subsection{Stopped matrix elements, rows and Hilbert--Schmidt norms}

Fix \(i\in J_0\). In a sum indexed by \(z\) for this row,
include the queries at other sites up to and including the first
nomination of \(i\), stopping before a query at \(i\) itself.
Write \(\mathsf R^{(z-)}\) for the matrix just before query \(z\).
Every site occurs at most once. In one block, with \(U(z)\)
its prefix before \(z\) and \(U_{\mathrm{end}}\) its whole list of queried
candidates, \eqref{ridge:Vrow} gives
\begin{align*}
 T^2\sum_z|\mathsf R^{(z-)}_{iz}-\mathsf R^{[k]}_{iz}|^4
 &\le 16T^2\sum_z V_i(U(z))^2V_z(U(z))^2\\
 &\le \ct T^2 K_*^2L^2\sum_{z\in J_k} V_z(U_{\mathrm{end}})^2
 \le \ct K_*^4 L^2 H_* .
\end{align*}
The bound on \(V_i(U(z))\) uses the absence of an earlier nomination
of \(i\).
We have also used \(V_z(U(z))\le V_z(U_{\mathrm{end}})\), since the
nonnegative summands use only block-entry data and the answers. A main block without a
reversal contributes zero to the difference. At each block start
the pair has its full earlier record, so by \eqref{ridge:stop}
and \eqref{ridge:entry}
\begin{align}
 T^2\sum_z|\mathsf R^{(z-)}_{iz}|^4
   &\le \ct\left[H_*+N_*T^{2+4b_*}
            +(1+T^{-e_h-\varepsilon})K_*^4L^2H_*\right]
     \le \ct H_* . \label{ridge:adaptive}
\end{align}
Relative to \(H_*\) the two losses have exponents at least
\(2+.7-1.185-1.5=.015\) and \(.36-.1855-4(.00011)>.174\).
Since \(H_i/H_z\asymp1\), summing \(|\psi_i^{(z)}|^2\) over any
\(b_0\) of these queries costs at most \(\ct\sqrt{b_0 H_*}\). Hence
\eqref{ridge:extras} gives
\begin{equation}\label{ridge:rowsum}
 \begin{aligned}
  B_i^{\mathrm{all}}
       &=\sum_z |\psi_i^{(z)}|^2\le \ct T^{\zeta_0},
      &\zeta_0&=(\delta-e_h)/2=.1575,\\
  B_i^{\mathrm{ex}}
       &=\sum_{z\ {\mathrm{extra}}} |\psi_i^{(z)}|^2
                \le \ct T^{\zeta_0+\gamma'/2}.
 \end{aligned}
\end{equation}
Here \(\psi_i^{(z)}\) is calculated immediately before the corresponding
query.  These are bounds up to the actual stopping time on every
path, including the last pre-query state.

For a candidate query at \(z\) let
\(v=P_-\mathsf R_{:,z}\), with the predictable projection defined
above. In this paragraph \(\mathsf R=\mathsf R^{(z-)}\). Before
the answer-dependent omissions the increment is
\(U_z=-\alpha vv^{\trp}\). The projection \(Q\) is zero on
agreement. Expanding on the two sides gives
\[
 \begin{aligned}
 \Delta D_{\mathrm{rec}}
 &=U_z-QU_z-(P_--Q)U_z Q,\\
 \E_-\Delta D_{\mathrm{rec}}
 &=-(\E_-\alpha)vv^{\trp}
     +\E_-\big[\alpha\{(Qv)v^{\trp}
                      +((P_--Q)v)(Qv)^{\trp}\}\big].
 \end{aligned}
\]
Thus the drift from nominations must be estimated on the reversal
event itself. In the entrywise, row and Hilbert--Schmidt second
moments we may simply omit the deletion since, for each answer,
the squared norm can only decrease.

\paragraph{A single pair.}
The jump kept on reversal is bounded by \(\ct K_*L\) by
\eqref{ridge:kept}, and the agreement jump is \(O(T)\).
In sums over \(z\) take only the common pre-query
range of the two endpoints, including the nomination step.
With omissions, \eqref{ridge:moment} and
\eqref{ridge:adaptive} give
\[
 \begin{aligned}
 \sum_z\E_-|(\Delta D_{\mathrm{rec}})_{ij}|^2
 &\le\ct T\sum_z|\mathsf R^{(z-)}_{iz}\mathsf R^{(z-)}_{zj}|^2\\
 &\le\ct T
  \left(\sum_z|\mathsf R^{(z-)}_{iz}|^4
        \sum_z|\mathsf R^{(z-)}_{zj}|^4\right)^{1/2}
 \le\ct H_*/T=\ct T^\delta .
 \end{aligned}
\]
By \eqref{ridge:moment} and \eqref{ridge:rowsum}, before the
last omission the sum of the absolute conditional means is at most
\[
 \ct\sum_z u_z|\psi_i^{(z)}\psi_j^{(z)}|
  \le \ct\left(T^\eta\sqrt{B_i^{\mathrm{all}}B_j^{\mathrm{all}}}
                   +\sqrt{B_i^{\mathrm{ex}}B_j^{\mathrm{ex}}}\right)
  \le\ct(T^{\eta+\zeta_0}+T^{\zeta_0+\gamma'/2}).
\]
Let \(\mathcal D_{ij}\) be the union of the two sets of possible
sources of a nomination, using the enlarged entry neighborhoods
in \eqref{ridge:degree}. Then \(|\mathcal D_{ij}|\le2D_{\mathrm{sh}}\).
Since \(p_z^-\le\ct T\) and the same query cannot recur, the sum
of the absolute values of the additional conditional means is at most
\[
 \begin{aligned}
 \ct T\sum_{z\in\mathcal D_{ij}} |\mathsf R_{iz}\mathsf R_{zj}|
 &\le\ct T\sqrt{2D_{\mathrm{sh}}}
       \left(\sum_z|\mathsf R_{iz}\mathsf R_{zj}|^2\right)^{1/2}\\
 &\le\ct\sqrt{D_{\mathrm{sh}}H_*}
 \le\ct T^{(.14+.5)/2}=\ct T^{\delta-\theta}.
 \end{aligned}
\]
All these bounds concern conditional means given the pre-query
history. The event of being retained has never entered the
conditioning.

\paragraph{A single row.}
Use the vector of increments of \(\sqrt T(D_{\mathrm{rec}})_{i,:}\).
For the currently present candidates the identity
\(\Im\mathsf R=\mathsf R^*H\mathsf R\) gives
\(\sqrt T\|\mathsf R_{z,J}\|_2\le \ct\).
The jump on a kept reversal is at most \(\ct\sqrt{K_*L}\),
and the agreement jump is \(O(T)\). Thus for this row increment
\(\Delta_i\), with omissions,
\[
 \sum_z\E_-\|\Delta_i\|^2
   \le\ct\sum_z T|\mathsf R_{iz}^{(z-)}|^2
   \le\ct B_i^{\mathrm{all}} .
\]
By \eqref{ridge:moment} the sum of the norms of the conditional
means before omitting new nominations is bounded by
\begin{align*}
 \ct\sqrt T\sum_z u_z |\psi_i^{(z)}|
   &\le \ct\sqrt T
     \left(T^\eta\sqrt{N_* B_i^{\mathrm{all}}}
              +\sqrt{N_*T^{\gamma'} B_i^{\mathrm{ex}}}\right)\\
   &\le \ct\left(T^{\eta+(\zeta_0-e_h)/2}
                   +T^{(\zeta_0-e_h)/2+3\gamma'/4}\right).
\end{align*}
For the first deletion term \(QU_z\), row \(i\) can be lost at
only \(D_{\mathrm{sh}}\) possible sources. Denote these by
\(\mathcal D(i)\). The sum of the norms of the corresponding
conditional means is bounded by
\[
 \begin{aligned}
 \ct T\sum_{z\in\mathcal D(i)}|\mathsf R_{iz}|
 &\le\ct T\sqrt{D_{\mathrm{sh}}B_i^{\mathrm{all}}/T}
 \le\ct T^{(\gamma+\zeta_0)/2}.
 \end{aligned}
\]
For the second deletion term \((P_--Q)U_z Q\), every possible
support \(D_z^{\mathrm{nom}}\) of \(Q\) has at most
\(D_{\mathrm{sh}}\) members. Uniformly over these supports,
\[
 \sqrt T\|Qv\|_2\le\sqrt T\|\mathsf R_{z,D_z^{\mathrm{nom}}}\|_2
 \le\left(D_{\mathrm{sh}}T^2\sum_{j\in J}|\mathsf R_{zj}|^4\right)^{1/4}
 \le\ct T^{(\delta-\theta)/2}.
\]
Applying \(p_z^-\le\ct T\) only after taking this uniform bound,
the total additional bias from lost columns is at most
\[
 \ct T^{1+(\delta-\theta)/2}\sum_z|\mathsf R_{iz}|
 \le\ct\sqrt{T N_*B_i^{\mathrm{all}}}\,T^{(\delta-\theta)/2}
 \le\ct T^{(\delta-\theta-e_h+\zeta_0)/2}.
\]
The four exponents are \(.12125,.0905,.14875,.14625\).
The smallest is strictly larger than \(r_*/2=.0775\).

\paragraph{The full matrix.}
For the matrix record \(\sqrt T D_{\rm rec}\), use
\(\|u v^{\trp}\|_{\HS}=\|u\|_2\|v\|_2\). The two estimates
\[
 \sqrt T\|U_z\|_{\HS}\le\ct|\alpha|/\sqrt T,\qquad
 T\sum_z \E_-\|U_z\|_{\HS}^2\le\frac{\ct}{T}
                      \sum_z\E_-|\alpha|^2\le\ct N_*
\]
hold also after the omissions. For the drift terms just separated,
\[
 \begin{aligned}
 \sqrt T\sum_z\|\E_- U_z\|_{\HS}
 &\le\frac{\ct}{\sqrt T}\sum_z|\E_-\alpha|
 \le\ct\sqrt T N_*(T^\eta+T^{\gamma'}),\\
 \sqrt T\sum_z\E_-\|\Delta D_{\rm rec}-U_z\|_{\HS}
 &\le 2\sqrt T\sum_z \|v\|_2 \E_-(|\alpha|\|Qv\|_2)\\
 &\le\ct\sqrt T N_*T^{-1/2}T T^{-1/2}T^{(\delta-\theta)/2}\\
 &=\ct N_*T^{1/2+(\delta-\theta)/2}.
 \end{aligned}
\]
After division
by \(\sqrt{N_*}T^{-f/2}\) the three mean exponents are
\(.045,.049,.07\), respectively.
Indeed the common factor after division is
\(\sqrt{TN_*}T^{f/2}\le T^{(f-e_h)/2}=T^{-.09}\).

\paragraph{A maximal estimate.}
If a real Hilbert space martingale starting at zero has differences
of norm at most \(J_{\max}\) and cumulative conditional second moment
at most \(v\), then at any bounded stopping horizon
\begin{equation}\label{ridge:mart}
 \PP\{\max_k\|M_k\|\ge h\}
       \le 2\exp\{-c\min(h^2/v,h/J_{\max})\}.
\end{equation}
For the proof take \(F(x)=\cosh(\xi\|x\|)\) with \(\xi>0\).
The radial and tangential eigenvalues of its Hessian are
\(\xi^2 F(x)\) and \(\xi\sinh(\xi\|x\|)/\|x\|\),
respectively. Both are at most \(\xi^2 F(x)\), including
at zero by continuity. When \(\xi J_{\max}\le1\), Taylor's
formula along a step, with \(F(x+t u)\le\exp(1)F(x)\), gives
\[
  \E_-F(M_k)\le F(M_{k-1})
                 \exp(\ct\xi^2\E_-\|\Delta M_k\|^2).
\]
With \(V_k=\sum_{j\le k}\E_{j-1}\|\Delta M_j\|^2\),
the process \(Z_k=F(M_k)\exp(-\ct\xi^2 V_k)\) is a nonnegative
supermartingale. At the first crossing \(\rho\) of \(h\), stopped
at the deterministic horizon \(b\), we have
\[
 1\ge \E Z_{\rho\wedge b}
 \ge\tfrac12\exp(\xi h-\ct\xi^2 v)\,\PP(\rho\le b).
\]
Taking \(\xi=\min\{J_{\max}^{-1},h/(2\ct v)\}\) proves
\eqref{ridge:mart}, with a zero denominator interpreted as
giving an infinite upper bound for \(\xi\).
One can use the underlying real Hilbert space for complex entries.

For any of the three stopped records let \(U_j'\) be
its \(j\)-th increment, padded by zeros after stopping. The process
\(M_k=\sum_{j\le k}(U_j'-\E_{j-1}U_j')\) has jumps at most twice
the uncentered bound, and
\[
 \E_{j-1}\|\Delta M_j\|^2
 =\E_{j-1}\|U_j'\|^2-\|\E_{j-1}U_j'\|^2\le\E_{j-1}\|U_j'\|^2 .
\]
The preceding
mean estimates absorb less than half of the respective thresholds
for large \(d\). In particular the smallest row drift exponent
has excess \(.0905-.0775=.013\), and the second moment
exponent has excess \(.1575-2(.0775)=.0025\). Omitting fixed
factors, the three scales in
\eqref{ridge:mart} are as follows.
\[
 \begin{array}{c|ccc}
   &h&v&J_{\max}\\ \hline
 \text{entry}&T^{.175}&T^{.5}&K_* T^{.18}\\
 \text{row}&T^{.0775}&T^{.1575}&\sqrt{K_*}\,T^{.09}\\
 \text{matrix}&\sqrt{N_*}\,T^{-.0025}&N_*&T^{-.5}
 \end{array}
\]
For the entry, \(h^2/v=T^{-.15}\) and \(h/J_{\max}\ge T^{-.00489}\).
For the row the corresponding bounds are \(T^{-.0025}\) and
\(T^{-.012445}\). For the matrix they are \(T^{-.005}\) and a
constant times \(T^{-.095}\). Thus each fixed test fails with
probability at most \(\ct\exp(-cT^{-.002})\).

\subsection{The row leverages at the actual regularization}

Fix a candidate \(i\). Record changes in \(\pi_i\) caused by
queries at the respective values of \(\tau\), omitting changes due
to decreases in \(\tau\). Stop before a query of \(i\) or on its
first nomination, omitting that answer's increment as for the
matrix records. At a query \(z\ne i\), denote the leverage change
before this last omission by \(d_i\). In the notation of
Lemma~\ref{ridge:optical},
\begin{equation}\label{ridge:levmart}
\begin{aligned}
 \E_- d_i^2
   &\le \ct\ell^2\left(|\psi_i|^2+\ell^2/T\right),\\
 |\E_- d_i|
   &\le \ct\ell\left(
       |\psi_i|^2+\sqrt T u_z|\psi_i|+\ell(u_z+L_z)
       +\ell |\psi_i|/\sqrt T+\ell |\psi_i|^2/T+\ell^2/T\right).
\end{aligned}
\end{equation}
For \(d_i^0\), the expansion preceding \eqref{ridge:bare} gives
\begin{align*}
 |\E_-d_i^0|
 &\le \ct\ell(\sqrt T u_z|\psi_i|+|\psi_i|^2),\\
 \E_-|d_i^0|^2
 &\le \ct\ell^2(|\psi_i|^2+|\psi_i|^4/T)
   \le \ct\ell^2|\psi_i|^2 .
\end{align*}
Here \(|x_z x_i^*|\le4\ell\) and \(|\psi_i|^2\le \ct T\) on active
rows. For the remaining part \(w_iD'w_i^*\), the second moment is
bounded by \(\ct\ell^2\E_-\Tr\mathsf D^2\). The estimate for its
mean with \(x_i\) in place of \(w_i\) is
\[
 |\E_- x_i D'x_i^*|
 \le 4\ell(\|\E_-\mathsf D\|+2\E_-\Tr\mathsf D^2)
 \le \ct\ell\big(\ell(u_z+L_z)+\ell^2/T\big).
\]
The two errors from replacing the row are bounded by
\[
 \ct\ell\left(
 |\psi_i|\E_-(|\zeta|\|\mathsf D\|)+|\psi_i|^2\E_-(|\zeta|^2\|\mathsf D\|)\right)
 \le \ct\ell\left(\ell |\psi_i|/\sqrt T+\ell |\psi_i|^2/T\right)
\]
by Cauchy--Schwarz and \eqref{ridge:Dtwo}.  This proves
\eqref{ridge:levmart}.

Since \(\|w_i\|^2\le\ct\ell\) and
\(\|D'\|\le2\|\mathsf D\|\), the expansion
\(d_i=d_i^0+w_iD'w_i^*\) gives
\[
 |d_i|\le\ct\ell\big(|\zeta\psi_i|+|\zeta\psi_i|^2+\ell/T\big).
\]
On reversal, \(|\zeta\psi_i|\le\ct|\mathsf R_{iz}|\le\ct\),
and if the jump is kept then \eqref{ridge:kept} improves this
bound to \(\ct\sqrt{K_*L}\). On agreement the corresponding
bound is \(\ct T\). Thus the kept jumps are at most
\(\ct\ell(\sqrt{K_*L}+\ell/T)\). A missing nomination jump
is bounded by \(\ct\ell\), so that
\[
 \begin{aligned}
 \sum_z|\E_-[d_i\ind_{\{i\ {\rm nominated\ at}\ z\}}]|
 &\le\ct\ell\sum_{z\in\mathcal D(i)}p_z^-
 \le\ct\ell TD_{\rm sh}\le\ct\ell T^\gamma,\\
 \sum_z\E_-d_i^2
 &\le\ct\ell^2(B_i^{\rm all}+N_*\ell^2/T)
 \le\ct\ell^2(T^{.1575}+T^{2(1.18)-1-1.185}).
 \end{aligned}
\]
Here \(2(1.18)-1-1.185=.175>.1575\).
For the drift, the row computation bounds
\(\sqrt T\sum_z u_z|\psi_i^{(z)}|\) by
\(\ct(T^{.12125}+T^{.0905})\), and
\[
 \ell\sum_z u_z\le \ct T^{e_{\ell}-e_h}(T^\eta+T^{\gamma'}),\qquad
 \frac{\ell}{\sqrt T}\sum_z |\psi_i^{(z)}|
       \le \ct\ell\sqrt{N_*B_i^{\mathrm{all}}/T}
       \le \ct T^{.16625}.
\]
The remaining terms after division by \(\ell\) are bounded by
multiples of \(T^{\zeta_0}, T^\gamma,\ell\sum_z L_z,
T^{e_{\ell}+\zeta_0}\) and \(T^{.175}\). Thus the absolute conditional
means sum to \(o(\ell)\) on \eqref{ridge:escape}. First apply
\eqref{ridge:mart} with threshold \(\ell/8\) to the centered record
on \emph{all} paths. The jump and second moment estimates give a
failure probability at most \(\ct\exp(-cT^{-.002})\) for each fixed
\(i\). Only then add the probability of failure of
\eqref{ridge:escape}.

Immediately after a decrease of \(\tau\), all active leverages
are at most \(2\ell\). This also holds initially. For an
unnominated row the changes until the next decrease are the
difference of two prefixes of the stopped record. On the
intersection of the preceding good events its leverage is thus
at most \(2\ell+2\ell/8+o(\ell)<3\ell\). This includes each
block start since no nomination from a previous block is then
outstanding. In block zero the entire initial list already has
the stronger bound \(\ell\).

A nominated row awaiting installation may no longer have its
full record. Let \(\mathsf L_{\rm in}\) be the regularized Gram
matrix at the beginning of the block and denote the corresponding
coupling by \(\mathcal C^{[k]}\). Applying \eqref{ridge:wood}
to the columns in \(F\) and using \eqref{ridge:ports} yields,
for a remaining row \(i\),
\[
 \mathcal C^{\rm cur}_{i,:}=
 \mathcal C^{[k]}_{i,:}-
 \sum_{z\in U}\sqrt{H_i/H_z}\,
      (\mathsf R^{[k]}_{iU}A_\circ)_z\mathcal C^{[k]}_{z,:},
\]
where the heights in the sum are taken at block entry.
Hence, by \eqref{ridge:woodbound},
\[
 \|\mathcal C^{\rm cur}_{i,:}\mathsf L_{\rm in}^{-1/2}\|_2
 \le\big(1+\ct\|\mathsf R^{[k]}_{iU}A_\circ\|_1\big)
                    \sqrt{3\ell}
 \le(1+o(1))\sqrt{3\ell}.
\]
For the transition to the actual normalization, at each query
the new regularized Gram matrix satisfies
\[
 (1-\|\mathsf D\|)\mathsf L_\tau
 \preceq \Gamma'+\tau I
 =\mathsf L_\tau^{1/2}(I+\mathsf D)\mathsf L_\tau^{1/2}
 \preceq (1+\|\mathsf D\|)\mathsf L_\tau .
\]
By the agreement estimate in Lemma~\ref{ridge:optical}, within
one block
\[
 \sum_z\|\mathsf D_z\|
   \le \ct K_*(\ell/T+D_{\mathrm{sh}}\ell)
   \le \ct K_*(T^{.18}+T^{.32})=o(1).
\]
Iterating the lower estimate and using
\(\log(1-x)\ge-2x\) for \(0\le x\le1/2\), we obtain
\[
 \mathsf L_{\rm cur}\succeq
 \prod_{z\in U}(1-\|\mathsf D_z\|)\mathsf L_{\rm in}
 \succeq \exp\left(-2\sum_{z\in U}\|\mathsf D_z\|\right)
                    \mathsf L_{\rm in}.
\]
Inversion reverses the order. Thus
\(\pi_i^{\rm cur}\le(1+o(1))3\ell<4\ell\)
also for nominated rows.
The comparison includes the first possible
violating answer because only its pre-query bound entered the
one-step estimate.

\subsection{Locality of the queries and probability of failure}

It remains to count the relevant tests. Over the stopped trial the
bounds for agreement and reversal give
\begin{equation}\label{ridge:alphasum}
 \sum_z|\alpha_z|
 \le \ct\left(N_*T+K_*(1+T^{-e_h-\varepsilon})\right)
 \le \ct T^{-.19}.
\end{equation}
Fix a prefix of the realized list \(z_1,\ldots,z_k\) of candidate
queries and a candidate \(i\) at distance greater than \(R_0\)
from \(F\) and all these sites. For \(r\le k\) let \(a_r\) denote
the maximum of \(|\mathsf R_{iz_j}|\) for \(r\le j\le k\) just
before query \(z_r\). By \eqref{ridge:tail}, \(a_1\le e^{-1/T}\).
Equation \eqref{ridge:step} and the uniform bound on entries
between candidates give
\[
 a_{r+1}\le(1+\ct|\alpha_{z_r}|)a_r,\qquad
 a_r\le \exp(-1/T+\ct T^{-.19}).
\]
The recurrence for \(r<k\) and the product bound from
\eqref{ridge:alphasum} hold on each realized list without a union bound
over lists. The change in the coupling row at \(i\) on query \(z\)
is \(-\alpha_z\sqrt{H_i/H_z}\,\mathsf R_{iz}\mathcal C_{z,:}\).
By \eqref{ridge:unitary} and \eqref{ridge:scale}, the last row has
norm at most one and \(H_i/H_z\le \ct\). Hence
\begin{align*}
 \|\mathcal C_{i,:}\|
 &\le \sqrt{|F|}e^{-1/T}+\ct T^{-.19}\exp(-1/T+\ct T^{-.19})
     \le e^{-1/(2T)},\\
 \pi_i&\le\tau_{\min}^{-1}e^{-1/T}=T^{-100M}e^{-1/T}\ll\ell .
\end{align*}
Thus a main query needs a previous query or the core within \(R_0\).
Extra nominations satisfy the same assertion by \eqref{ridge:degree}.
Following these predecessors gives at most \(N_*+1\) steps
to the core from any queried site or numerical nomination. By
\eqref{ridge:radii},
\[
 \frac{(N_*+1)R_0}{R_1}\le
 \begin{cases}
 4T^{d^2-1.185} &\text{in a general round},\\
 4T^{2-1.185}   &\text{with the shorter initial tail},
 \end{cases}
\]
which is less than one.  Only a genuine exceptional mark can have
additional nominations outside this range on failure.

For \(d_\infty(i,F)>R_1+2R_0\) the recurrence applies on all
prefixes. The sum of absolute changes in a single entry, as well
as the sum of norms of changes in the row multiplied by \(\sqrt T\),
is bounded by \(\ct T^{-.19}\exp(-1/T+\ct T^{-.19})\le e^{-1/(3T)}\),
using \(\sqrt T\|\mathsf R_{z,J}\|_2\le \ct\). Omissions preserve
this bound and symmetry handles a distant column. Thus the pair,
row and leverage tests which can fail are confined to
\(Q_{R_1+2R_0}(F)\), where \(Q_r(F)=\bigcup_{i\in F}Q_r(i)\).
Their total number is at most
\[
 \ct|F|^2(2R_1+4R_0+1)^{2d}\le\exp(\ct d^3\log(2/T)),
\]
by \eqref{ridge:core} and \eqref{ridge:radii}. For the full matrix
there is just one Hilbert space estimate, irrespective of the volume.

It remains to control the discrete stopping rules. Write
\(Y=\sum_{j=1}^{N_*}Y_j\) for the number of main reversals,
padding by zeros after the last main query. Let
\(\mathscr H_{j-}\) contain all data just before that query,
or the final history if it is absent. Then
\[
 \begin{aligned}
 \E[e^{Y_j}\mid\mathscr H_{j-}]
 &=1+(\exp(1)-1)\PP(Y_j=1\mid\mathscr H_{j-})\le1+\ct T,\\
 \E e^Y
 &=\E\left[e^{\sum_{j<N_*}Y_j}
               \E[e^{Y_{N_*}}\mid\mathscr H_{N_*-}]\right]\\
 &\le(1+\ct T)^{N_*}\le\exp(\ct N_*T),\\
 \PP(Y\ge T^{-e_h-\varepsilon})
 &\le\exp(\ct T^{-e_h}-T^{-e_h-\varepsilon})
 \le\exp(-cT^{-e_h-\varepsilon}).
 \end{aligned}
\]
The inequality for the entire exponential moment follows by
iteration, since all earlier indicators are measurable before
each new answer.

For a main block condition on the history just after its main
reversal, and for the initial block on the history after the
core observations. In either case let \(\mathscr H_*\) be
this history and \(Y'_j\) the indicator of reversal at the
\(j\)-th extra query, padded by zeros up to
\(b_2=\lceil\ct K_*D_{\mathrm{sh}}\rceil\).
For \(1\le j_1<\cdots<j_k\le b_2\), writing
\(\mathscr H'_{j-}\) for the successive pre-query histories,
\[
 \begin{aligned}
 \E\left[\prod_{a=1}^k Y'_{j_a}\mid\mathscr H_*\right]
 &=\E\left[\prod_{a<k}Y'_{j_a}
    \E[Y'_{j_k}\mid\mathscr H'_{j_k-}]\mid\mathscr H_*\right]\\
 &\le\ct T\,\E\left[\prod_{a<k}Y'_{j_a}\mid\mathscr H_*\right]
 \le(\ct T)^k.
 \end{aligned}
\]
Reaching \(K_*=K_c+1\) candidate reversals requires at least
\(K_c\) extra reversals. The union over index sets incurs the cost
\[
 \binom{b_2}{K_c}(\ct T)^{K_c}
 \le\left(\frac{\ct b_2 T}{K_c}\right)^{K_c}
 \le(\ct T^\gamma)^{K_c},
\]
using \(K_*/K_c\le2\). There are at most \(N_*+1\) blocks.
Finally, if \(l_*\) is the first time with \(T_{l_*}<T^{d^{40}}\),
the conditional probability of an exceptional answer at any
as yet undecided site, including a core site, is at most
\[
 \sum_{l_*\le l<m}\mathfrak w_l\le\ct T^{d^{40}}.
\]
For \(l_*<m\) the sum is \(z_{l_*}\), and otherwise it is zero.
The number of observations is bounded by \(|F|+N_*<2N_*\).
Together with
\eqref{ridge:escape}, \eqref{ridge:mainquota} and the bounds for
the records, this gives a conditional failure probability at most
\[
 \ct\exp\{\ct d^3\log(2/T)-cT^{-.002}\}
   +(N_*+1)(\ct T^\gamma)^{K_c}+\ct N_* T^{d^{40}}
   \le T^{2d^{24}} .
\]
To see the last inequality, set \(u=\log(1/T)\ge A\log d\).
The first term has logarithm at most
\[
 \log\ct+\ct d^3(u+\log2)-c\exp(.002u)\le-3d^{24}u,
\]
since \(\exp(.002u)/u\) is increasing in this range and its
initial value is \(d^{.002 A}/(A\log d)\). The second and third
terms are bounded respectively by
\[
 2T^{.07d^{26}-1.185},\qquad \ct T^{d^{40}-1.185}.
\]
Both exponents exceed \(3d^{24}\) for large \(d\), so their
sum with the first term is at most \(T^{2d^{24}}\).
All probabilities
are conditional on trial entry, with no restriction to histories
leading to approval.

\subsection{The final change on the core}

\begin{proof}[Completion of the proof of Theorem~\ref{ridge:theorem}]
Suppose the target has been reached and admission permits the
installation. Use the inverses \(G_0,G_1\) of \eqref{ridge:finalnorm}.
By \eqref{ridge:core} and \eqref{ridge:columns},
\begin{equation}\label{ridge:oldcolumn}
 \|G_0^{-1}\ind_F h_F^{-1/2}\|
 \le d^{10}\max_F h_i^{-1/2}+\max_F |y_i|h_i^{-1/2}
 \le \ct d^{10}T^{-1/2}.
\end{equation}
The earlier candidate installations changed only diagonal entries
outside \(F\), so the old columns in this bound are the same as at
trial entry. In fact \(\|G_1\|\le T^{-5M}\) alone implies
\eqref{ridge:finalnorm}. The inverse \(G_0\) exists by the successive
updates. Alternatively, a null vector just before the change would
vanish on \(F\) by strict damping there, hence would remain a null
vector after the change. Write
\(G_1^{-1}-G_0^{-1}=\ind_F D_F\ind_F^*\). The Ward and resolvent
identities give
\begin{align*}
 \|\sqrt{h_F}\ind_F^*G_0\|^2&\le\|G_0\|,\\
 G_1\ind_F D_F h_F^{-1/2}
    &=(I-G_1G_0^{-1})\ind_F h_F^{-1/2},\\
 G_0&=G_1+G_1\ind_F D_F h_F^{-1/2}\sqrt{h_F}\ind_F^*G_0 .
\end{align*}
Thus \(x=\sqrt{\|G_0\|}\) satisfies
\[
 x^2\le T^{-5M}+\ct d^{10}T^{-5M-1/2}x .
\]
Using \(2uv\le u^2+v^2\) on the linear term gives
\(x^2\le2T^{-5M}+\ct d^{20}T^{-10M-1}\le T^{-12M}\).

Keep the same exterior charts and the identity chart on \(F\).
Write \(S_0,S_1\) for the two scattering matrices at the change,
\(\mathcal C=(S_0)_{{\mathscr E} F}\) for the last coupling and
\(\Delta S=(S_1-S_0)_{{\mathscr E}{\mathscr E}}\). Then
\begin{equation}\label{ridge:corefactor}
 \begin{aligned}
 \Delta S&=\mathcal C A_F\mathcal C^{\trp},\qquad
                             \|\Delta S\|\le2,\\
 A_F&=(2\ii)^{-1} h_F^{-1/2}
       [G_0^{-1}(G_1-G_0)G_0^{-1}]_{FF}h_F^{-1/2},
             \qquad \|A_F\|\le T^{-16M}.
 \end{aligned}
\end{equation}
To prove the factorization, let \(D=G_1^{-1}-G_0^{-1}\) and
\(\mathsf Z=G_0^{-1}(G_1-G_0)G_0^{-1}\). We have
\[
 \begin{aligned}
 \mathsf Z
 &=(G_1^{-1}-D)G_1(G_1^{-1}-D)-(G_1^{-1}-D)\\
 &=-D+DG_1D
   =\ind_F\mathsf Z_{FF}\ind_F^*,\\
 G_1-G_0&=G_0\ind_F\mathsf Z_{FF}\ind_F^*G_0 .
 \end{aligned}
\]
Introduce \(D_{\mathscr E}=\diag(\sqrt{H_i}s_i:i\in{\mathscr E})\).
All exterior chart factors are unchanged, and the chart on the
core is the identity. Consequently
\[
 \begin{aligned}
 \mathcal C
 &=2\ii D_{\mathscr E}(G_0)_{{\mathscr E} F}\sqrt{h_F},\\
 \Delta S
 &=2\ii D_{\mathscr E}(G_0)_{{\mathscr E} F}\mathsf Z_{FF}
               (G_0)_{F{\mathscr E}}D_{\mathscr E}\\
 &=\mathcal C\left[(2\ii)^{-1}h_F^{-1/2}
             \mathsf Z_{FF}h_F^{-1/2}\right]\mathcal C^{\trp}.
 \end{aligned}
\]
Here the transpose follows from the complex symmetry of \(G_0\).
Unitarity bounds \(\|\Delta S\|\) by two. To bound the middle
factor use \eqref{ridge:oldcolumn} and \eqref{ridge:finalnorm}
directly. They give
\[
 \begin{aligned}
 \|A_F\|&\le\tfrac12\|G_0^{-1}\ind_Fh_F^{-1/2}\|^2
               (\|G_0\|+\|G_1\|)\\
 &\le\ct d^{20}T^{-14M-1}\le T^{-16M}.
 \end{aligned}
\]
The size of the restored real block does not enter this estimate.
The scattering matrix \(S_1\) is unitary by \eqref{ridge:unitary}
with zero heights on the restored passive components.

At \(\tau=\tau_{\min}\) the positive contraction
\[
             \Pi=\mathcal C(\Gamma+\tau I)^{-1}\mathcal C^*
\]
has diagonal \(\Pi_{ii}=\pi_i\le2\ell\) on the surviving candidates.
Indeed, in a thin singular value decomposition
\(\mathcal C=U\diag(x_j)V^*\) on its nonzero singular directions,
\[
 \Pi=U\diag\left(\frac{x_j^2}{x_j^2+\tau}\right)U^*,
 \qquad
 (I-\Pi)\mathcal C=U\diag\left(\frac{\tau x_j}{x_j^2+\tau}\right)V^* .
\]
As \(2\sqrt\tau\,x_j\le x_j^2+\tau\), we have
\(\|(I-\Pi)\mathcal C\|\le\sqrt\tau/2\).
By \eqref{ridge:corefactor} and \(\|\mathcal C\|\le1\),
\[
 \begin{aligned}
 \|\Delta S-\Pi\Delta S\bar\Pi\|
 &\le \|(I-\Pi)\mathcal C A_F\mathcal C^{\trp}\|
    +\|\Pi\mathcal C A_F\mathcal C^{\trp}(I-\bar\Pi)\|\\
 &\le2\|(I-\Pi)\mathcal C\|\|A_F\|
 \le T^{50M}T^{-16M}=T^{34M}.
 \end{aligned}
\]
The right factor is conjugated because of the transpose in
\eqref{ridge:corefactor}. On surviving candidates
\(\|\Pi e_i\|^2\le\Pi_{ii}\le2\ell\). Using \(\|\bar\Pi e_j\|=\|\Pi e_j\|\) we find
\[
 \begin{aligned}
 |\Delta S_{ij}|&\le\|\Pi e_i\|\|\Delta S\|\|\bar\Pi e_j\|
                      +T^{34M}\le4\ell+T^{34M},\\
 \|(\Delta S)_{i,:}\|_2
   &\le\|\Pi e_i\|\|\Delta S\|+T^{34M}\le2\sqrt{2\ell}+T^{34M}.
 \end{aligned}
\]
For the full matrix we use the original factorization. In fact
\[
 \rank\Delta S\le\rank\mathcal C\le|F|,\qquad
 \|\Delta S\|_{\HS}^2
   =\sum_j s_j(\Delta S)^2
   \le\rank(\Delta S)\|\Delta S\|^2\le4|F|,
\]
where \(s_j(\Delta S)\) are the singular values. This avoids
multiplying the regularization error by the volume.
On \(J'\times J'\), the change due to the core alone satisfies
\[
    (\Delta_F\mathsf R)_{ij}
       =\frac{\Delta S_{ij}}{2\ii\sqrt{H_iH_j}} .
\]
Since \(H_i,H_j\asymp T\) for these indices, the three estimates
become
\[
 \begin{aligned}
 \|\Delta_F\mathsf R\|_{\max}
   &\le\ct T^{-1}(\ell+T^{34M})\le\ct T^{.18},\\
 \sup_{i\in J'}T\sum_{j\in J'}|(\Delta_F\mathsf R)_{ij}|^2
   &\le\ct T^{-1}(\ell+T^{68M})\le\ct T^{.18},\\
 T\|\Delta_F\mathsf R\|_{\HS}^2
   &\le\ct T^{-1}\|\Delta S\|_{\HS}^2\le\ct T^{-1-.001}.
 \end{aligned}
\]
Every nominee has left on success. Hence the total change on
the surviving pairs is
\(\Delta\mathsf R=(D_{\mathrm{rec}})_{J'J'}+\Delta_F\mathsf R\).
Adding \eqref{ridge:stop}, and using
\(|a+b|^2\le2|a|^2+2|b|^2\) for the two squared norms, gives
\[
 \begin{aligned}
 \|\Delta\mathsf R\|_{\max}&\le T^{.175}+\ct T^{.18},\\
 \sup_i T\sum_j|\Delta\mathsf R_{ij}|^2
   &\le2T^{.155}+\ct T^{.18},\\
 T\|\Delta\mathsf R\|_{\HS}^2
   &\le2T^{-1.185-.005}+\ct T^{-1-.001}.
 \end{aligned}
\]
These are \eqref{ridge:output}. The bounded coordinate multiplier
following \eqref{ridge:scale} transfers each inequality to
\(\Delta B\). In particular
\[
 T^2\sum_j|\Delta\mathsf R_{ij}|^4
 \le T\|\Delta\mathsf R\|_{\max}^2
             \left(T\sum_j|\Delta\mathsf R_{ij}|^2\right)
 \le\ct T^{1+2b_*+r_*}=\ct T^{1.505}=o(H_*).
\]
\end{proof}

\section{Simultaneous replacement and the pending set}\label{sec:pending}

Two distinct operations take place at a protection time. We reveal
signs in succession, conditioning each observation on all the answers
already obtained. We compute the effect of each proposed replacement
on a copy of the \emph{same} matrix, the one at the start of the round.
These choices serve different purposes. The first preserves the
conditional law after a rejected proposal. The second allows the
off-diagonal blocks of the old inverse to control all interactions
among approved proposals. We can therefore restore the strong edges
of all approved components at once and solve a single system of
cavity equations on the surviving sites.

\subsection{One protection round}\label{sec:join}

\paragraph{Scale hierarchy guide.}
We describe a round at \(T=T_n\), \(n<m\). In the construction
we use \eqref{pending:times} with \(m\ge2s_1\) and
\(n\le\lfloor m/2\rfloor\). Let
\(J^-\) be the active set on arrival, \(G_\star\) the old inverse
and \(\mathcal B_n^-\) the set then pending. For \(d_\infty\)
use the following connection distance \(D_0\) and radii, with
ceilings understood,
\begin{equation}\label{join:lengths}
\begin{array}{c|ccccc}
 &D_0&R_0&R_1&R_2&R_3\\ \hline
 \text{first protection}&T^{-20}&T^{-3}&T^{-5}&T^{-7}&T^{-9}\\
 \text{later protection}&T^{-20d^2}&T^{-10d^2}&T^{-11d^2}
                                    &T^{-12d^2}&T^{-13d^2}
\end{array}
\end{equation}
We allow a fixed factor \(c_0\ge1\) in \(D_0\). The order
\(R_0\ll R_1\ll R_2\ll R_3\ll D_0\) is uniform for \(T\le T_0\).
The old inverse will be truncated at \(R_0\), whereas a trial can
make queries up to distance \(R_1\). The graph \(H_0\) has maximum
degree at most \(d^{400}\) and edge lengths at most \(R_0\).

Join two sites of \(\mathcal B_n^-\) when their distance is at
most \(D_0\). List the components \(F_k\) with
\(|F_k|\le N_n^{\mathrm{cap}}=\lfloor T^{-.001}\rfloor\)
in order of their least sites, or in any order fixed on arrival.
The list remains fixed throughout the round. Larger components
remain pending. If \(k\ne l\), then
\[
 \dist_\infty\big(Q_{R_2}(F_k),Q_{R_2}(F_l)\big)
   > D_0-2R_2>2R_3,\qquad
 \operatorname{diam}_\infty F_k\le (|F_k|-1)D_0 .
\]
The last bound follows by connecting the endpoints by a simple
path in the component.

\paragraph{Restoration of passive blocks.}
Recall the coordinates \eqref{peel:coordinates}. The initial
selection can postpone all known low sites in a component of \(S\)
and does so whenever its size exceeds \(d^2\). In such a selection
the units for restoration are the nearest-neighbor components of
the postponed true low sites. Known high sites separating them
remain permanent, as do the fixed pairs of retained three-site
anchors. A withheld block \(D\) has no strong edge to its complement.
Its internal strong edges are omitted, its exterior entries are
unchanged, and it has diagonal report \(-\ii T_0\). All these data
are known before the first trial. As \(D\) is connected and all
of \(D\) is pending, \(D\cap F_k\ne\varnothing\) implies
\(D\subseteq F_k\). With \(P_D\) the coordinate projection and
\(K_{\rm s}\) the strong part of the true real matrix, the change
of inverse coefficient on approval is exactly
\[
      P_D K_{\rm s}P_D+\ii T_0 P_D .
\]
It restores every internal edge and cancels the damping on the
whole block. A rejected trial and an ordinary installation each
leave the withheld block unchanged.

The arrival matrix and the approved matrix before and after the common
correction have hopping range at most \(3\). After removing their
unbounded internal hoppings, the absolute row and column sums of the
remaining off-diagonal entries are at most \(d^{10}\).
The unbounded hoppings are internal to disjoint blocks. Every such
block already installed at initialization has diameter at most \(d^2\).
Every block restored at a protection belongs to its core, so at the
current clock every block carrying unbounded hoppings has diameter
at most \(\max(d^2,T^{-.001})\). No diameter bound is imposed on
a withheld block. The old real matrix, excluding the numerical diagonal,
restricted to the columns of all active and pending sites has norm
at most \(d^{10}\). Indeed these columns meet no unbounded hopping.
After the congruence \(\mathcal U\), the remaining entries in these
columns have size at most \(\ct d\), with at most \(\ct d\) entries
per row and per column, including the bounded real diagonal.

Assume coherence on \(J^-\), the conditional law and candidate
data of Section~\ref{sec:ridge}, and \eqref{ridge:core} on each
listed component. At arrival \(t_i=T\) on \(J^-\), though the
following estimates allow either clock in \eqref{ridge:report}.
The height bounds on \(F_k\) hold in particular at a site frozen
with an older variance at least \(cT\) and a compact cavity,
by \eqref{algebra:compact}. For a withheld passive site,
\(-\Im y_i=T_0\ge T\) and \(|y_i|^2\le(-\Im y_i)/T\) directly.
Use the superscript \(-\) for the
matrices in \eqref{algebra:B} and \eqref{algebra:kernels} at
arrival. In this section \(g\) denotes a real gap satisfying
\[
             d^{-.05}/4\le g\le d^{-.05},
\]
and \(\tau\) below denotes the lower variance of a window. Assume
\begin{equation}\label{join:input}
\begin{gathered}
 \|W^-\|_{\max}\le \ct d^{-.3},\qquad
  |W^-_{ij}|\le \ct d^{-48}\quad(j\notin H_0(i)),\\
 \sup_i T^2\sum_j |W^-_{ij}|^4\le \ct T^{3/2},\qquad
                \Re\mathcal P^-\preceq(1-g)I .
\end{gathered}
\end{equation}
The physical input at arrival is
\begin{equation}\label{join:oldtail}
 \|G_\star\|\le T^{-M},\qquad
 \sup_i\sum_{d_\infty(i,j)>R_0}|(G_\star)_{ij}|\le e^{-4/T}.
\end{equation}
For example, Theorem~\ref{admit:physical}(i) and (iii) give
\eqref{join:oldtail} in the first and later cases, respectively,
under the corresponding admission conditions. On shells of width
\(R_0\) the respective exponential rates \(a_T\) are bounded below
by \(cT^{-7/4}\) and \(T^{2d^{3/2}-d^2}\ge T^{-2}\).
To see the uniformity of the estimate even with a factor one plus
the distance, use \(M=d^{35}\), \(\log R_0=O(d^2\log(2/T))\) and
\[
 \begin{aligned}
  3M\log(1/T)+(d+1)\log\big(\ct(j+1)R_0\big)
     &\le \ct d^{35}\log(2/T)+\ct d j\\
     &\le j a_T/2\qquad (j\ge1).
 \end{aligned}
\]
Indeed \(\sup_{T\le d^{-A}}d^{35}T\log(2/T)
=d^{35-A}\log(2d^A)=o_d(1)\). Thus the sum of the corresponding
bounds over the shells is at most
\[
  T^{-3M}\sum_{j\ge1}\big(\ct(j+1)R_0\big)^{d+1}e^{-j a_T}
   \le \frac{e^{-a_T/2}}{1-e^{-a_T/2}}\le e^{-4/T}.
\]
For the union of all approved changes with all other numerical
values held fixed, assume only that the inverse exists and has
norm at most \(T^{-M}\) before the common correction. The constants
below are uniform in \(g\) and may depend on \(c_0\) and the fixed
entry and compactness bounds of the trial.

A superscript \(+\) on the state will mean the exact state after
protection. A subscript \(0\) on an old matrix means principal
compression to the survivors \(J^+\subseteq J^-\). Use the distance
weight \(\varpi_{ij}=(1+d_\infty(i,j))^{s_0}\) with
\(s_0=1/(2000A(M+1))\), where \(A\) in this exponent is the
constant in \eqref{marks:grid}. For differences of matrices \(W\)
we continue each old square root analytically along the small
correction, as in Lemma~\ref{algebra:reset}.

\begin{theorem}[One protection round]\label{join:theorem}
Under these hypotheses the components on the list can be treated
in succession with the conditional failure bound of
Theorem~\ref{ridge:theorem} at each trial. Each approved group
consists of a core and at most \(T^{-1.185}\) additional sites
within \(R_1\) of that core. Different groups are separated by at
least \(D_0/2\). After simultaneous installation there is a small
exact correction on the survivors, and
\begin{equation}\label{join:main}
\begin{aligned}
 \max_i|\kappa_i^+-\kappa_i^-|&\le \ct T^{.175-1/64},\\
 \max_{i,j}\varpi_{ij}|W^+_{ij}-(W^-_0)_{ij}|&\le \ct T^{.15},\\
 \sup_i\left(T^{1/2}\sum_j
         |W^+_{ij}-(W^-_0)_{ij}|^4\right)^{1/4}&\le \ct T^{.00125},\\
 \|P^+-P^-_0\|+\|\mathcal P^+-\mathcal P^-_0\|&\le \ct T^{.0775}.
\end{aligned}
\end{equation}
The constants are independent of the number of groups.
For any window with terminal variance \(\tau\) and weights \(w\)
satisfying
\begin{equation}\label{join:range}
  \tau\le T\le q^{-1}\tau^{49/50},\qquad
  q\tau^{1/50}\le w_i\le1
\end{equation}
we also have, for \(w_0\) restricted to \(J^+\),
\begin{equation}\label{join:gamma}
 \|\Gamma_{w_0}(P^+)-\Gamma_{w_0}(P^-_0)\|\le \ct\tau^{.055},
 \qquad
 \Gamma_{w_0}(P^-_0)\preceq [\Gamma_w(P^-)]_0 .
\end{equation}
The estimates apply to the whole round, including any number of
failed proposals which only shrink the active set.
\end{theorem}

\begin{proof}[Proof of the trial estimates in Theorem~\ref{join:theorem}]
Let \(\mathscr F_0\) denote the information on arrival and let
\(\mathscr F_k\) be generated by this information together with the answers,
nominations, deletions and decisions of the first \(k\) trials. At the start of trial
\(k\) use the copy \(G_\star^{-1}\), with candidate set consisting
of the sites in \(J^-\) still eligible under \(\mathscr F_{k-1}\).
Every previously removed candidate remains passive on this copy
with its old diagonal. Compression to the remaining candidates
preserves the diagonal identities \eqref{algebra:cavity}. In
particular \(\mathsf R^0_{ii}=\mathfrak g_i^0\). For \(i\ne j\)
the relation between the two normalizations gives
\[
  |\mathsf R^0_{ij}|=
  \frac{|s_i s_j|}{b\sqrt{|A_i A_j|}}\,|W^-_{ij}|
     \le\ct |W^-_{ij}|
\]
by \eqref{ridge:scale}. Hence, using \eqref{ridge:g} and
\eqref{join:input}, we obtain
\[
 T^2\sum_{j\ {\rm eligible}}|\mathsf R^0_{ij}|^4
   \le \ct T^2+\ct T^2\sum_{j\in J^-}|W^-_{ij}|^4
   \le\ct T^{3/2}.
\]
This proves \eqref{ridge:entry}, including its two pointwise
bounds. The candidate factors satisfy \(|s_i|\le\ct/T\),
\(H_i\asymp T\), and on the core \(s_c=1,\ H_c=h_c\le\ct/T\).
At distances exceeding \(R_0\), \eqref{join:oldtail} therefore
gives
\[
 |\mathsf R^0_{ij}|\le\ct T^{-2}e^{-4/T},\qquad
 |S^0_{ic}|=2\sqrt{H_i h_c}\,|s_i(G_\star)_{ic}|
              \le\ct T^{-1}e^{-4/T},
\]
which is stronger than \eqref{ridge:tail}. These estimates are
deterministic conditional on \(\mathscr F_{k-1}\).

Every observation uses the latest residual graph, even after a
numerical failure. By Lemma~\ref{marks:graph} a full observation
deletes the revealed labels and the neighbors of the occupied
ones. The rules of Section~\ref{sec:ridge} remove every affected
active site from consideration as a later candidate. Thus a
surviving candidate has its full suffix of labels. A later core
may have fewer choices, including a known sign, as allowed in
Section~\ref{sec:ridge}. In particular an exceptional late mark
stops its own trial and affects all actual recipients, including
distant ones. If one of them lies in a later core, its old
matrix is unchanged and the core retains its place on the list.
Newly frozen sites do not become cores during this round.

A numerically successful trial proposes the group \(O_k\) formed
by the core and all candidates installed on its copy. If \(U\)
is the permanent set on arrival and \(\mathcal A_{k-1}\) is the
set of previous approvals, test the enlarged set
\[
                U\cup\bigcup_{l\in\mathcal A_{k-1}}O_l\cup O_k .
\]
Every physical value required in this test is known. On approval
retain the proposed values for the common installation. A veto
leaves the proposal pending, and a numerical failure also leaves
the outstanding nominations pending. The test on the enlarged
set supplies admissibility of the final union without any closure
assumption on admissible sets. By Theorem~\ref{ridge:theorem}
\[
 \begin{gathered}
  |O_k\setminus F_k|\le T^{-1.185},\qquad
  O_k\subseteq Q_{R_1}(F_k),\\
  \dist_\infty(O_k,O_l)>D_0-2R_1\ge D_0/2 \qquad(k\ne l).
 \end{gathered}
\]

\paragraph{Joint failure probabilities.}
The least site of a component is its representative, even when
that site is a known passive coordinate. For \(k\) distinct
prescribed representatives the probability that all occur on the
list and all their trials fail numerically is at most
\begin{equation}\label{join:joint}
                       T^{2d^{24}k}.
\end{equation}
Indeed, on the \(\mathscr F_0\)-measurable event \(E\) that all
occur, their ordered positions \(\ell_1<\cdots<\ell_k\) are fixed
given \(\mathscr F_0\). With \(D_l\) the indicator of numerical
failure of trial \(l\), Theorem~\ref{ridge:theorem} gives
\(\E[D_l\mid\mathscr F_{l-1}]\le T^{2d^{24}}\).
For any fixed realization of the ordered positions on \(E\),
\[
\begin{aligned}
 \E\left[\ind_E\prod_{a=1}^kD_{\ell_a}\,\middle|\,\mathscr F_0\right]
 &=\E\left[\ind_E\prod_{a<k}D_{\ell_a}\,
       \E[D_{\ell_k}\mid\mathscr F_{\ell_k-1}]
                      \,\middle|\,\mathscr F_0\right]\\
 &\le T^{2d^{24}}\E\left[\ind_E\prod_{a<k}D_{\ell_a}
                       \,\middle|\,\mathscr F_0\right]
 \le \ind_E T^{2k d^{24}} .
\end{aligned}
\]
On \(E^c\) the product with its indicator is defined to be zero.
Averaging proves \eqref{join:joint} without a sum over orders.
Geometric vetoes are counted separately. Apart from the extra
recipients of an exceptional last mark, all newly frozen sites,
including those still on the list of nominations, lie within
\(R_1\) of their core and therefore within
\(D_0 T^{-.001}+R_1\le T^{-22d^2}\) of its representative.
The additional recipients use the index of Lemma~\ref{marks:late}.
\end{proof}

\subsection{Separating the changes on the approved sets}

The numerical effect of a single installation is estimated only
after the accumulated union has been approved. We show how an
inverse estimate for that union gives one for each of its groups.
If no group was approved, all comparisons reduce to compression.
Otherwise, with \(k\) now indexing just the approved groups, put
\(\mathcal O=\bigcup_k O_k\) and let \(J_{\mathcal O}\) be the
coordinate inclusion. Write \(\mathsf D\) for the direct sum over
\(O_k\) of the prescribed complex symmetric changes. Each summand
is a diagonal change on the ordinary candidates together with the
core change of Section~\ref{sec:ridge}, which may restore arbitrary
real symmetric internal entries. Every withheld block meeting a
listed core belongs to that core, since it was connected in the
pending graph. Consequently the entire change is supported on
\(\bigcup_k O_k\times O_k\). Write
\[
 \widehat G=(G_\star^{-1}+J_{\mathcal O}\mathsf D J_{\mathcal O}^*)^{-1}.
\]
Let
\[
 E_{\mathcal O}=J_{\mathcal O}^*G_\star J_{\mathcal O},\quad
 E_{\mathrm{diag}}=\bigoplus_k (G_\star)_{O_k O_k},\qquad
 F_{\mathrm{off}}=E_{\mathcal O}-E_{\mathrm{diag}}.
\]
Each row of \(F_{\mathrm{off}}\) is supported at distances
at least \(D_0/2>R_0\) from its index. By symmetry and
\eqref{join:oldtail},
\[
  \|F_{\mathrm{off}}\|\le
  \max_{i\in\mathcal O}\sum_{j\in\mathcal O}|(F_{\mathrm{off}})_{ij}|
        \le e^{-4/T}.
\]
The key point is to estimate the coefficient of the resolvent
difference without any factor depending on the restored hopping.
The coefficient is
\begin{equation}\label{join:sandwich}
\begin{aligned}
 \mathsf A&=-(I+\mathsf D E_{\mathcal O})^{-1}\mathsf D
    =J_{\mathcal O}^*G_\star^{-1}(\widehat G-G_\star)
                       G_\star^{-1}J_{\mathcal O},\\
 \widehat G-G_\star&=G_\star J_{\mathcal O}\mathsf A J_{\mathcal O}^*G_\star .
\end{aligned}
\end{equation}
To verify the identity, abbreviate the inclusion by \(J_o\).
Sylvester's determinant identity gives
\[
 \det(I+\mathsf D E_{\mathcal O})
 =\det(I+J_o\mathsf D J_o^*G_\star)
 =\det(\widehat G^{-1}G_\star)\ne0.
\]
For \(\mathsf A=-(I+\mathsf D E_{\mathcal O})^{-1}\mathsf D\)
we have, in the indicated order,
\[
\begin{aligned}
 \widehat G^{-1}(G_\star+G_\star J_o\mathsf A J_o^*G_\star)
 &=I+J_o\big[\mathsf D+\mathsf A+
                     \mathsf D E_{\mathcal O}\mathsf A\big]J_o^*G_\star\\
 &=I+J_o\big[\mathsf D+(I+\mathsf D E_{\mathcal O})\mathsf A\big]J_o^*G_\star
 =I .
\end{aligned}
\]
Multiplication of the resulting difference on the left by
\(J_o^*G_\star^{-1}\) and on the right by \(G_\star^{-1}J_o\)
recovers the first line of \eqref{join:sandwich}. In particular
the argument applies to singular changes \(\mathsf D\).

On the old core and candidate sites
\(|y_i|^2\le\ct h_i/T\le\ct |y_i|/T\) by \eqref{ridge:core}
and \eqref{algebra:compact}. Thus \(\max_{\mathcal O}|y_i|\le\ct/T\).
The column hypothesis and transpose symmetry give
\[
\begin{aligned}
 \|J_o^*G_\star^{-1}\|=\|G_\star^{-1}J_o\|
 &\le d^{10}+\ct/T,\\
 \|\mathsf A\|
 &\le (d^{10}+\ct/T)^2(\|\widehat G\|+\|G_\star\|)
 \le \ct T^{-M-2}\le T^{-2M}.
\end{aligned}
\]
Only the two available inverse bounds enter here.

We can now remove the interactions between distinct groups. Since
\((I+\mathsf D E_{\mathcal O})\mathsf A=-\mathsf D\),
\[
\begin{aligned}
 (I+\mathsf D E_{\mathcal O})(I+\mathsf A F_{\mathrm{off}})
 &=I+\mathsf D E_{\mathcal O}-\mathsf D F_{\mathrm{off}}\\
 &=I+\mathsf D E_{\mathrm{diag}} .
\end{aligned}
\]
The small quantity is
\(\|\mathsf A F_{\mathrm{off}}\|\le T^{-2M}e^{-4/T}=o_d(1)\).
Consequently the second factor is invertible with inverse norm
at most two. Using
\(\mathsf A-\mathsf A_0=\mathsf A F_{\mathrm{off}}\mathsf A_0\)
for the direct sum of separate coefficients gives
\begin{equation}\label{join:diagonal}
 \begin{aligned}
 \mathsf A_0&=-(I+\mathsf D E_{\mathrm{diag}})^{-1}\mathsf D
             =(I+\mathsf A F_{\mathrm{off}})^{-1}\mathsf A,\\
 \|\mathsf A_0\|&\le2T^{-2M},\qquad
 \|\mathsf A-\mathsf A_0\|\le 2T^{-4M} e^{-4/T}\le e^{-3/T}.
 \end{aligned}
\end{equation}
Every diagonal block of \(I+\mathsf D E_{\mathrm{diag}}\) is
therefore invertible. Applying the determinant formula to this
block gives existence of the single-group inverse \(G_{1,k}\)
on the corresponding copy. Its norm satisfies
\[
 \|G_{1,k}\|
 \le \|G_\star\|+\|G_\star\|^2\|\mathsf A_0\|
 \le T^{-M}+2T^{-4M}\le T^{-5M}.
\]
The estimate following \eqref{ridge:oldcolumn} then yields
\(\|G_{0,k}\|\le 2T^{-5M}+\ct d^{20}T^{-10M-1}\le T^{-12M}\)
for the inverse just before the core change. In particular
\(\|G_{0,k}\|+\|G_{1,k}\|\le T^{-14M}\), as required by
\eqref{ridge:finalnorm}. We may invoke \eqref{ridge:output} for
these individual changes only at this point.

For \(Q_k=Q_{R_2}(F_k)\) put \(Y=G_\star J_{\mathcal O}\)
and let \(Y_0\) retain the columns in \(O_k\) only on \(Q_k\).
All omitted entries have distance greater than \(R_2-R_1>R_0\).
With \(E_Y=Y-Y_0\), symmetry of \(G_\star\) and
\eqref{join:oldtail} imply
\[
 \max\left\{\sup_i\sum_j|(E_Y)_{ij}|,
             \sup_j\sum_i|(E_Y)_{ij}|\right\}
 \le\sup_i\sum_{d_\infty(i,j)>R_0}|(G_\star)_{ij}|\le e^{-4/T}.
\]
The row bound uses the disjointness of the column sets \(O_k\).
The Schur test gives \(\|E_Y\|\le e^{-4/T}\) with no factor
counting groups. Since the inclusions are real and \(G_\star\)
is complex symmetric, \eqref{join:sandwich} yields
\[
\begin{aligned}
 \widehat G-G_\star-Y_0\mathsf A_0Y_0^{\trp}
   &=Y(\mathsf A-\mathsf A_0)Y^{\trp}\\
   &\quad+E_Y\mathsf A_0Y^{\trp}
                   +Y_0\mathsf A_0 E_Y^{\trp}.
\end{aligned}
\]
By \eqref{join:diagonal} and \(\|Y_0\|\le T^{-M}+e^{-4/T}\),
\begin{equation}\label{join:sum}
 \begin{aligned}
  \|\widehat G-G_\star-Y_0\mathsf A_0Y_0^{\trp}\|
  &\le\|Y\|^2\|\mathsf A-\mathsf A_0\|\\
  &\quad+(\|Y\|+\|Y_0\|)\|\mathsf A_0\|\|Y-Y_0\|
     \le e^{-2/T}.
 \end{aligned}
\end{equation}
Indeed the last expression is bounded by
\(T^{-2M} e^{-3/T}+6T^{-3M}e^{-4/T}\).
For the main term the disjointness of \(Q_k\) gives, with zero
extension off the union,
\[
    Y_0\mathsf A_0Y_0^{\trp}
      =\bigoplus_k (G_{1,k}-G_\star)_{Q_kQ_k}.
\]
The spatial estimate concerns \(G_\star\) alone. This is why
the shorter radii in the first row of \eqref{join:lengths}
suffice even when the new inverse has a longer tail.

Use the old cavity coordinates at the surviving endpoints. Thus
\[
 \widehat B=b\sqrt A\,\widehat G_{J^+J^+}\sqrt A,\quad
 \widehat W=\off\widehat B,\quad
 \Delta W=\widehat W-W^-_0,\quad
 \mathfrak e_i=p_i-\widehat B_{ii}.
\]
Let \(D_b=\diag(\sqrt b\sqrt{A_i})_{i\in J^+}\) and
\(I_k=Q_k\cap J^+\). By \eqref{algebra:compact},
\(\|D_b\|\le\ct/T\). Define
\(B_k=(D_b)_{I_kI_k}(G_{1,k}-G_\star)_{I_kI_k}(D_b)_{I_kI_k}\).
Restriction of \eqref{join:sum} and old coherence give
\[
\begin{aligned}
 \widehat B-B^-_0&=\bigoplus_k B_k+E_B,\qquad
 \|E_B\|\le\ct T^{-2}e^{-2/T}\le e^{-3/(2T)},\\
 \Delta W&=\bigoplus_k\off B_k+\off E_B,\qquad
 \mathfrak e=-\diag\big(\bigoplus_k B_k+E_B\big).
\end{aligned}
\]
Here \(\|\off E_B\|\le2\|E_B\|\). Every \(I_k\) is contained
in the survivors of the corresponding trial. In fact a final
survivor remained eligible on every copy and was never nominated.
With \(m_i^{\mathrm{near}}=2T\|(\off B_k)_{i,:}\|_2^2\)
on \(I_k\), extended by zero elsewhere, \eqref{ridge:output}
implies
\begin{equation}\label{join:rows}
 \begin{gathered}
 \|\Delta W\|_{\max}+\|\mathfrak e\|_\infty\le \ct T^{.175},\qquad
 m_i:=T\sum_j|\Delta W_{ij}|^2\le \ct T^{.155},\\
 m_i\le m_i^{\mathrm{near}}+e^{-1/T},\qquad
 \supp(m^{\mathrm{near}})\subseteq\bigcup_k Q_k,\qquad
                 \sum_{i\in Q_k}m_i^{\mathrm{near}}\le \ct T^{-1.19}.
 \end{gathered}
\end{equation}
For the pointwise row estimate and the sum on one neighborhood,
the two calculations are
\[
 \begin{aligned}
 m_i&\le m_i^{\mathrm{near}}+2T\|\off E_B\|^2
         \le\ct T^{r_*}+8T e^{-3/T},\\
 \sum_{i\in Q_k}m_i^{\mathrm{near}}
   &=2T\|\off B_k\|_{\HS}^2
     \le 2T\|B_k\|_{\HS}^2\le\ct T^{-1-e_h-f}.
 \end{aligned}
\]
The exponents in \eqref{ridge:powers} are \(r_*=.155\) and
\(1+e_h+f=1.19\). In the second line the remainder has already
been removed, so there is no factor \(|Q_k|\) on its norm.

The scaled fourth power of the change satisfies
\[
 T^{1/2}\sum_j|\Delta W_{ij}|^4
    \le T^{-1/2}\|\Delta W\|_{\max}^2 m_i\le \ct T^{.005},
\]
since \(2(.175)+.155-.5=.005\). For \(v_i=\sqrt{M_i}\asymp1\)
computed with the full degrees at arrival,
\eqref{algebra:masses} implies \(P^-v\le v\). Hence
\[
 \begin{aligned}
  T\sum_{j\in J^+}|(W^-_0)_{ij}|^2
     &\le \ct\sum_j P^-_{ij}v_j\le\ct v_i,\\
  \sqrt T\|\widehat W_{i,:}\|_2
    &\le\sqrt T\|(W^-_0)_{i,:}\|_2+\sqrt{m_i}\le\ct.
 \end{aligned}
\]
Form \(\widehat P,\widehat{\mathcal P}\) using \(\widehat W\)
in \eqref{algebra:kernels}. For \(u,v'\in\C\), both
\(\big||u|^2-|v'|^2\big|\) and \(|u^2-(v')^2|\) are at most
\(|u-v'|(|u|+|v'|)\). Each absolute row sum of the kernel
differences is consequently bounded by
\[
 \begin{aligned}
 &\ct T\sum_j|\Delta W_{ij}|
                    (|(W^-_0)_{ij}|+|\widehat W_{ij}|)\\
 &\qquad\le\ct\sqrt{m_i}\sqrt T
       \big(\|(W^-_0)_{i,:}\|_2+\|\widehat W_{i,:}\|_2\big)
       \le\ct T^{.155/2}.
 \end{aligned}
\]
This proves
\begin{equation}\label{join:squares}
 \sup_i\sum_j
 \left(|(\widehat P-P^-_0)_{ij}|
      +|(\widehat{\mathcal P}-\mathcal P^-_0)_{ij}|\right)
       \le \ct T^{.0775}.
\end{equation}
In particular both operator norms have this bound by symmetry.

\subsection{The common correction on surviving sites}

\begin{proof}[Completion of the proof of Theorem~\ref{join:theorem}]
If \(J^+\) is empty, the estimates on the surviving sites are vacuous.
Assume henceforth that \(J^+\ne\varnothing\). Define the two kernels
\[
 (\Pi_0)_{ij}=t_j(W^-_0)_{ij}^2,\qquad
       \widehat\Pi_{ij}=t_j\widehat W_{ij}^2 .
\]
For a large enough constant in \(L_g\), we have
\begin{equation}\label{join:inverse}
 \|(I-\Pi_0)^{-1}\|_{\infty\to\infty}\le L_g,\qquad
 \|(I-\widehat\Pi)^{-1}\|_{\infty\to\infty}\le 2L_g,\qquad
       L_g=C_* d^4\log(2/T)\le T^{-1/64}.
\end{equation}
Indeed \(\sqrt t\,\Pi_0(\sqrt t)^{-1}=\mathcal P^-_0\) and
\(\|\sqrt t\|_{\infty\to\infty}
  \|(\sqrt t)^{-1}\|_{\infty\to\infty}\le q^{-1/2}\).
We adapt Lemma~\ref{update:inverse} to the tail in
\eqref{join:oldtail}. Let \(Q=(I+\mathcal P^-_0)/2\), and let
\(v_0\) be the restriction of \(v\) to \(J^+\). By
\eqref{algebra:masses},
\[
    |Q|v_0\le\tfrac12(I+P^-_0)v_0\le v_0,\qquad
    \|\mathcal P^-_0\|\le1.
\]
The phase gap in \eqref{join:input} gives
\[
 \|Q u\|^2\le
 \tfrac14\left(\|u\|^2+2(1-g)\|u\|^2+\|u\|^2\right)
                 =(1-g/2)\|u\|^2 .
\]
Truncate \(Q\) at distance \(R_0\) to obtain \(Q_{\mathrm{loc}}\).
The omitted part has absolute row sums bounded by
\[
  \ct T\|W^-\|_{\max}
      \sup_i\sum_{d_\infty(i,j)>R_0}|W^-_{ij}|
       \le \ct T^{-1}d^{-.3}e^{-4/T}\le e^{-2/T},
\]
using \(\sqrt{b|A_i|}\le\ct/T\). By symmetry the same estimate
holds for columns. Thus
\[
 \|Q_{\mathrm{loc}}\|\le\sqrt{1-g/2}+e^{-2/T}
       \le1-c_g,\qquad c_g=g/16.
\]
The inequality \(|Q_{\mathrm{loc}}|v_0\le v_0\) gives the first
bound below. For the second, the support of each row of the
\(j\)-th power is contained in a ball of radius \(jR_0\), so
Cauchy--Schwarz gives
\[
 \|Q_{\mathrm{loc}}^j\|_{\infty\to\infty}
 \le\min\left\{\frac{\max v_0}{\min v_0},
             (1+2jR_0)^{d/2}(1-c_g)^j\right\}.
\]
For \(j_0=\lceil d^4\log(2/T)\rceil\) and
\(j\ge j_0\), monotonicity of \(\log(1+j)/j\) gives
\[
 \frac{d\log(1+2jR_0)}{c_g j}
 \le \frac{\ct d^{3.05}\log(2/T)+
                  \ct d^{1.05}\log(1+j_0)}{j_0}
 \le \ct d^{-.95} .
\]
Here \(\log(1+j_0)\le \ct\log(2/T)\) for \(T\le d^{-A}\).
For large \(d\) the second bound for the power is therefore
at most \(e^{-c_g j/2}\). For \(A_{\mathrm{loc}}=(I-Q_{\mathrm{loc}})^{-1}\) it follows that
\[
 \begin{aligned}
 \|A_{\mathrm{loc}}\|_{\infty\to\infty}
 &=\|(I-Q_{\mathrm{loc}})^{-1}\|_{\infty\to\infty}\\
 &\le\ct j_0+\sum_{j\ge j_0}e^{-c_gj/2}
 \le\ct\big(j_0+g^{-1}\big)
 \le\ct d^4\log(2/T).
 \end{aligned}
\]
Restoring the tail in
\[
 (I-\mathcal P^-_0)^{-1}
  =\tfrac12\big[I-A_{\mathrm{loc}}(Q-Q_{\mathrm{loc}})\big]^{-1}
          A_{\mathrm{loc}}
\]
costs a relative \(O(L_g e^{-2/T})\) in this norm.
The similarity above then gives the first bound of
\eqref{join:inverse}, with a sufficiently large fixed \(C_*\).
Moreover,
\[
 \sup_{0<T\le d^{-A}} T^{1/64} L_g
     =C_*d^{4-A/64}\log(2d^A)=o_d(1).
\]
By \eqref{join:squares} and the same similarity,
\[
 \begin{aligned}
  I-\widehat\Pi
   &=(I-\Pi_0)\big[I-(I-\Pi_0)^{-1}(\widehat\Pi-\Pi_0)\big],\\
 \|(I-\Pi_0)^{-1}(\widehat\Pi-\Pi_0)\|_{\infty\to\infty}
   &\le \ct L_g T^{.0775}
    \le\ct T^{.061875}<\tfrac12 .
 \end{aligned}
\]
This proves the second bound of \eqref{join:inverse}.

We change \(p\) to \(p'=p+A x\), keeping every \(\mu_i\) fixed.
In the notation of Lemma~\ref{algebra:reset}, let
\(\widehat{\mathcal R}=\diag p-\widehat B\) and \(F_x=D_x U^{-1}\).
The defect matrix \(\widehat{\mathcal R}\) is bounded in maximum norm by \eqref{join:input}
and \eqref{join:rows}. Thus Lemma~\ref{algebra:analytic} applies.
In particular \eqref{algebra:rreset} reads
\begin{equation}\label{join:defect}
 \mathcal R'(x)=x U^{-1}
   +F_x\big[\widehat{\mathcal R}
     -\widehat{\mathcal R} X_x(I+\widehat{\mathcal R} X_x)^{-1}
        \widehat{\mathcal R}\big]F_x .
\end{equation}
The full inverse exists on a fixed ball and
\(\kappa'_i-\kappa_i=-(R_i/b)x_i/(1+(A_i/p_i)x_i)\).
The derivative of the diagonal in \eqref{join:defect} at zero
is
\[
 I-\widehat\Pi+\diag(2\mu_i\mathfrak e_i-t_i\mathfrak e_i^2)
\]
by \eqref{algebra:jacobian}. The uniform second derivative bound of
Lemma~\ref{algebra:analytic} therefore gives
\begin{equation}\label{join:fixed}
 \begin{aligned}
 \diag\mathcal R'(x)&=\mathfrak e+(I-\widehat\Pi)x+\mathcal E(x),
                       \qquad \mathcal E(0)=0,\\
 \|\mathcal E'(x)\|_{\infty\to\infty}
          &\le \ct(\|\mathfrak e\|_\infty+\|x\|_\infty).
 \end{aligned}
\end{equation}
Define \(\Psi(x)=-(I-\widehat\Pi)^{-1}(\mathfrak e+\mathcal E(x))\).
For \(\rho=\ct_0L_gT^{.175}\), with \(\ct_0\) sufficiently
large and then \(d\) large, \eqref{join:rows},
\eqref{join:inverse} and \eqref{join:fixed} imply
\[
\begin{aligned}
  \|\Psi(0)\|_\infty
     &\le 2L_g\|\mathfrak e\|_\infty\le\rho/2,\\
  \sup_{\|x\|_\infty\le\rho}\|\Psi'(x)\|_{\infty\to\infty}
     &\le \ct L_g(T^{.175}+\rho)
       \le \ct' T^{.175-2/64}
       =\ct' T^{.14375}<\tfrac12 .
\end{aligned}
\]
The closed ball of radius \(\rho\) is invariant. Iteration from
zero yields a measurable fixed point, unique in this ball, with
\(\diag\mathcal R'(x)=0\). Since \(\rho\le\ct_0T^{.159375}\),
\eqref{algebra:kreset} and \eqref{algebra:Dx} give
\[
  \max_i|\kappa_i^+-\kappa_i^-|
    +\max_i|\log (F_x)_{ii}|\le\ct\rho
\]
on the branch through \(F_0=I\).

Writing \(U_1=W^+-\widehat W=-\off(\mathcal R'(x)-
\widehat{\mathcal R})\), we apply \eqref{algebra:pert}.
In passing from \(W\) to the two squares, each absolute row
sum of the change is bounded as in \eqref{join:squares} by
\[
 \ct\sqrt T\|(U_1)_{i,:}\|_2
       \left(2\sqrt T\|\widehat W_{i,:}\|_2+
                       \sqrt T\|(U_1)_{i,:}\|_2\right)
 \le\ct\rho(1+\rho).
\]
Symmetry and the Schur test therefore give
\begin{equation}\label{join:reset}
 \begin{aligned}
 \|W^+-\widehat W\|_{\max}
   +\sqrt T\sup_i\|(W^+-\widehat W)_{i,:}\|_2&\le \ct L_g T^{.175},\\
 \|P^+-\widehat P\|+\|\mathcal P^+-\widehat{\mathcal P}\|
                         &\le \ct L_g T^{.175}.
 \end{aligned}
\end{equation}
For the fourth powers we have
\[
 \left(\sqrt T\sum_j|(U_1)_{ij}|^4\right)^{1/4}
 \le T^{-1/8}\|U_1\|_{\max}^{1/2}
            \big(\sqrt T\|(U_1)_{i,:}\|_2\big)^{1/2}
 \le \ct T^{.175-1/8-1/64}.
\]
The last exponent is \(.034375>.00125\). The triangle inequality
with the estimate for \(\Delta W\) proves the third line of
\eqref{join:main}. The last line follows from \eqref{join:squares}
and \eqref{join:reset}. The admitted set is unchanged. By
\eqref{algebra:pert} the new physical inverse has norm at most
\(2T^{-M}\) even before reapplying the admission estimates.
In the setting of Theorem~\ref{admit:physical}, the compact
cavity bounds with unchanged \(t_i\) preserve \eqref{admit:y}.
Thus the spatial tail in \eqref{join:oldtail} also holds after
correction with \(R_0\) replaced by
\(R_n'=\lceil T^{-10d^2}\rceil\), including at the first
protection by \eqref{admit:tails}.

For \(s=d_\infty(i,j)\le T^{-3(M+2)}\),
\(\varpi_{ij}\le \ct T^{-1/1000}\). Thus \eqref{join:rows} and
\eqref{join:reset} give the second line of \eqref{join:main}
since \(.175-1/64-.001>.15\). For greater distances we must keep the unbounded internal
hoppings fixed under conjugation. In either actual matrix give zero
length to moves within each block currently carrying such hoppings.
Allow steps of maximum coordinate distance at most \(3\) at cost one.
Let \(\delta\) be the resulting shortest-path pseudometric. With
\(L=\max(d^2,T^{-.001})\), a path of cost \(l\) covers distance at
most \((l+1)L+3l\), by shortening consecutive zero-cost moves within
a single block. Hence
\[
 \delta(i,j)\ge (s-L)/(L+3)\ge Ts
             \qquad (s>T^{-3(M+2)}).
\]
For either coefficient matrix \(B_{\rm phys}\), take
\(\alpha=T^{M+2}\) and \(D=\diag(e^{-\alpha\delta(i,k)})_k\)
with the metric of that matrix. A strong entry is unchanged by
conjugation. On each bounded edge \((k,l)\) one has
\(|\delta(i,k)-\delta(i,l)|\le1\). Thus the row and column bounds
on bounded hoppings yield
\[
 \begin{aligned}
 E&=DB_{\rm phys}D^{-1}-B_{\rm phys},
      &\|E\|&\le d^{10}(e^\alpha-1)\le2d^{10}\alpha,\\
 \|B_{\rm phys}^{-1} E\|&\le4d^{10}T^2<1/2,
      &\|DB_{\rm phys}^{-1}D^{-1}\|&\le4T^{-M}.
 \end{aligned}
\]
Taking the \(ij\)-entry gives
\(
 |(B_{\rm phys}^{-1})_{ij}|
 \le4T^{-M}e^{-\alpha\delta(i,j)}
 \le4T^{-M}e^{-T^{M+3}s}.
\)
For
\(s>T^{-3(M+2)}\) one has \(s_0\log(1+s)\le T^{M+3}s/2\), since
\(\log(1+s)/s\) decreases. Including both endpoint factors, the
weighted difference is at most
\[
 \ct T^{-M-2} e^{-T^{M+3}s/2}
 \le \ct T^{-M-2}\exp(-T^{-2M-3}/2)\le e^{-1/T}.
\]
This proves \eqref{join:main}. We may therefore keep bounded cumulative
multipliers with bounded inverses unchanged during protection and
charge the weighted pair change directly. Appending the factors
\(F_x\) instead would cost at most \(\ct L_g T^{.175}\) times the
old weighted maximum, which is of the same admissible order when
that maximum is bounded.

Finally, \eqref{join:main} gives \eqref{windows:boundary}.
For \(D=I-w_0\), the expression in \eqref{windows:protection}
reads
\[
 \Gamma_{w_0}(P^+)-\Gamma_{w_0}(P^-_0)
  =\sqrt{w_0}(I-P^+D)^{-1}
        (P^+-P^-_0)(I-DP^-_0)^{-1}\sqrt{w_0}.
\]
Both kernels are contractions by \eqref{algebra:masses}. With
\(r=q\tau^{1/50}\), Lemma~\ref{windows:order} bounds each
outer factor by \(\sqrt{2/r}\). Using \eqref{join:range}, we get
\[
 \frac2r\|P^+-P^-_0\|\le\ct_q\tau^{-1/50} T^{.0775}
       \le\ct'_q\tau^{.98\cdot.0775-.02}
       =\ct'_q\tau^{.05595}
       \le\ct'_q\tau^{.055}.
\]
The compression inequality \eqref{windows:compress} proves
the second assertion of \eqref{join:gamma}, including weights
equal to one.
\end{proof}

\subsection{Accounting for the pending sites}

A site may remain pending for many layers while its unresolved
labels change. Conversely, a single event may prevent several
installations. To estimate the pending set we shall trace sites
back to events with a common test index. All probabilities in this
argument are taken on the original probability space at a fixed
energy.

\paragraph{Scale hierarchy guide.}
For this counting argument it suffices to take fixed
\(1/2<q<1\) and \(A_1>A\), provided the first arrival estimates
below hold. Use \eqref{pending:times} with \(m\ge2s_1\) and
\eqref{pending:scales}, in particular
\(\mathscr H_t\ll\mathscr W_t\ll\mathscr S_t\) at a given test
index \(t\). Let \(s=\max\{s_h:s_h\le\lfloor m/2\rfloor\}\) be
the last protection. The ordinary layers continue up to arrival
at \(T_m\). For counting new pending sites, attribute the layer
ending at \(T_i\) to index \(i\). At each performed protection
\(j\) write \(D_{0,j}\) for the distance \(D_0\) of
\eqref{join:lengths} at that time. The possible test index for
an event discovered at \(i\) can be greater or less than \(i\).

We call the assignment of a pending site to an exceptional event a
\emph{birth}. Thus an existing pending site may be assigned a
new origin. Use the list on arrival at each protection. An approved
trial removes its whole core. For a failed trial, including a veto,
assign births at that protection to the entire remaining core and
every newly pending site. Any skipped small component must be
covered in full by births. Large components may stay pending.
After the first arrival at \(s_1\) the only additions allowed
without a birth are by inheritance, in the following sense.

\begin{assumption}\label{pending:input}
For \(0\le t\le m\) let \(Y_t\) be the set of centers of all events
charged to index \(t\), including repeated discoveries, with unreached
events counted as empty. We require \eqref{pending:joint} with
\({P_{\rm pend}}=d^{22}\). Each birth at \(i\) from the first protection onward
lies in \(Q_{\mathscr H_t}(z)\) for some \(z\in Y_t\) with
\begin{equation}\label{pending:comparison}
                           u_t\ge u_i/4.
\end{equation}
At the first arrival we require \eqref{pending:firstmean} and
\eqref{pending:light}. The centers used in \eqref{pending:light}
need not satisfy \eqref{pending:comparison}.

Between successive protections \(r<j\), trace each site of
\(\mathcal B_j^-\) back to \(\mathcal B_r^+\), stopping at the
first new birth encountered in reverse order. The displacement to
the birth site or to the old ancestor is at most \(\mathscr W_j/10\).
Each old ancestor has at most \(T_j^{-.0006}\) distinct descendants
whose paths have not stopped at a new birth. Require the same
displacement bound with \(i\) in place of \(j\) for intervening
arrivals \(i>r\) and throughout the final interval.
\end{assumption}

A known pending passive position has no information slot.
It stays at the same position with just itself as descendant until
a protection changes its status. Restoring a block creates no new
pending sites beyond its already counted positions. The cap always
counts sites, including all coordinates of any block, and never
counts blocks as single sites.

These requirements apply to the process including all local stops.
In particular, \eqref{pending:joint} must hold for the union over
all adaptive discoveries at the given index and center. We never
condition on passage of all tests.

To check inheritance for the rules of Section~\ref{sec:marks},
consider the slots between consecutive protections \(r<j\). A
site frozen before its slot retains that slot and a used slot is
never repeated. At a pending hit \((z,i)\), every remaining label
has time at least \(i\), so each unresolved neighbor in \(F_i(z)\)
is forced empty. The new children are fully read and can have no
further children. If \(\mathcal D_{r,j}(z)\) is the family of
an old pending site \(z\), traced without crossing any birth, then
Lemma~\ref{pending:offspring} and \(T_i\ge T_j\) give
\[
\begin{aligned}
 |\mathcal D_{r,j}(z)|
   &\le 1+2d^{400}+T_j^{-\beta}
        \le T_j^{-.00024}\le T_j^{-.0006},\\
 d_\infty(x,z)\quad(x\in\mathcal D_{r,j}(z))
   &\le T_0^{-3}+40+T_j^{-\beta/d}<\mathscr W_j/10 .
\end{aligned}
\]
The same displacement estimate applies from a birth to the
current site, and up to any intermediate arrival, by ending
the list of slots there. No assumption on their order relative
to the active slots is needed.
A later birth interrupts the path. A mark learned in advance at a
full observation has its actual deletions made at discovery, even
when numerical changes are canceled. In fact, if \(l>i\) is
revealed at \(T_i\), earlier marks can survive in
\(F_l(z)\setminus F_i(z)\), as explained in
Section~\ref{sec:marks}. The trial must read or freeze all affected
active sites. At initialization one can defer the physical removal
until the end of the calculation while updating the law at once.
Further appearances of this mark in the pending list do not start
a new family.

\paragraph{Converting a discovery to a test index.}
The following comparisons identify the index and support to
use in the joint bounds.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item An event at \(t\ge i\) in the layer from \(T_i\) to
\(T_{i+1}\) meets \eqref{pending:comparison}, since
\(u_{i+1}=u_i+\log(1/q)\le2u_i\). For a group of layers
\(S^2<T_i\le S\le T_0\), rounding \(S\) up to a grid height \(T_t\)
gives
\[
 u_t\ge \log(1/S)-\log(1/q)
     \ge u_i/2-\log(1/q)\ge u_{i+1}/4 .
\]
This convention requires the probability and support bounds for
the whole group. We keep the original indices in
\eqref{pending:light}. Replacing \(t\) by a later index \(j\)
in a group with \(u_j\le4u_t\) would require a fourfold reserve
in the probability exponent.
\item A veto at index \(j\) witnessed at a test index \(t\ge j\)
within \(T_t^{-15d^2}\) of a proposed site covers the full trial.
Indeed, for any two sites of the proposal the distance between
them is at most \(N_j^{\mathrm{cap}}D_{0,j}+2R_1\), and
\[
 \begin{aligned}
 T_t^{-15d^2}+N_j^{\mathrm{cap}}D_{0,j}+2R_1
   &\le T_t^{-15d^2}+\ct_{c_0}T_t^{-20d^2-.001}
                         +4T_t^{-11d^2}\\
   &\le T_t^{-22d^2}<\mathscr H_t .
 \end{aligned}
\]
In particular a witness in Proposition~\ref{admit:rule}
has \(t=j\) and distance at most \(2R_j'\le T_j^{-15d^2}\).
The event in Theorem~\ref{admit:events} is common to all permitted
proposals. Also include the extra count vetoes of
Corollary~\ref{admit:earlyextra} at the index \(t=n\) of the
ordinary layer, even if their simultaneous estimate was made
at the first protection height. For \(s_1\le n<s_2\) the estimate
\(\exp(-kd^{65})\le T_n^{kd^{24}}\) follows from
\(u_n\le 2d^4 A_1\log d\), and their radius is less than
\(\mathscr H_n\). Here \(n\) supplies the age comparison at
arrival \(n+1\). Numerical failures of trials use \eqref{join:joint}
with their representatives. The conditioning argument there
would still give \(T_j^{d^{23}k}\) at \(k\) prescribed distinct
representatives from a one-trial bound of \(T_j^{d^{23}}\),
assigning zero to absent or skipped trials. Multiple types of
events at one index can be combined by the estimate following
\eqref{pending:joint}.
\item If \((z,l)\) is first read at \(i\) with \(T_l<T_i^{d^{40}}\),
stop the trial on that answer and freeze the affected remaining
candidates, with the actual graph restrictions. At \(t=t(l)\)
of Lemma~\ref{marks:late} the additional recipients and the whole
trial lie within
\begin{equation}\label{pending:distant}
 T_0^{-3}+40+T_t^{-2/d^{61}}+2T_i^{-11d^2}+N_{i}^{\mathrm{cap}}D_{0,i}
                                      <\mathscr H_t
\end{equation}
of \(z\). In fact, \(t\ge i\) and the three terms measuring
the displacement to the extra recipients total at most
\(\ct T_t^{-3}\), while the other two total at most
\(\ct_{c_0}T_t^{-20d^2-.001}\). This also covers a skipped
small core whose trial neighborhood meets \(F_l(z)\), if that
test is made only on the original list without propagation
through skipped cores. At initialization only the first three
terms are needed. The original mark probability bound
\(T_t^{d^{38}k}\) of Lemma~\ref{marks:late} covers all discoveries,
without imposing the later negative pair tests on the original law.
\end{enumerate}

\subsection{Reduction to one test index}

\begin{theorem}\label{pending:root}
Use Assumption~\ref{pending:input} and the preceding rules for the list of components.
During protection all pending sites newly created by a trial are
charged as births.  Between protections the only uncharged additions
are the inherited sites of the assumption.  For all sufficiently
large \(d\) and each fixed site \(x\) one has
\begin{align}
 \PP(x\in\mathcal B_j^+)&\le T_j^{d^{17}}
               &&\text{at every performed protection }j,
                \label{pending:after}\\
 \PP(x\in\mathcal B_j^-)&\le T_j^{d^{12}}
               &&(s_1<j\le m).                    \label{pending:before}
\end{align}
In particular,
\begin{equation}\label{pending:terminal}
 \frac{\E|\mathcal B_m^-|}{T_m V_{\vol}}
          \le T_m^{d^{12}-1}\longrightarrow0
              \qquad (m\longrightarrow\infty)
\end{equation}
for each such \(d\), uniformly in the permitted periodic volumes.
\end{theorem}

\begin{proof}
Let \(j=s_h\) be a performed protection and, for \(h>1\), let
\(r=s_{h-1}\). Since \(u_{j-1}<g_{\mathrm{pr}}u_r\) and
\(u_j-u_{j-1}=\log(1/q)\), the definition
\eqref{pending:times} gives
\begin{equation}\label{pending:ratio}
 \begin{aligned}
  g_{\mathrm{pr}} u_r&\le u_j<g_{\mathrm{pr}} u_r+
                \log(1/q)\le 2g_{\mathrm{pr}} u_r,\\
  \mathscr W_j/\mathscr W_r
    &=\exp\big(60d^2(u_j-u_r)\big)\ge3 .
 \end{aligned}
\end{equation}
Define \(b_j^{\mathrm{tree}}=\lfloor T_j^{-\chi_{\mathrm{cap}}/8}\rfloor\).
For each fixed \((j,x,t)\) we now specify a deterministic family
\(\mathfrak T_j(x,t)\) of finite ordered trees. For such a tree
\(\mathcal T\), write \(L(\mathcal T)\) for its leaf centers.
Its event is the intersection of the events \(z\in Y_t\)
over \(z\in L(\mathcal T)\). In particular the index \(t\) stays fixed at every
generation. There are two cases.
\begin{enumerate}[leftmargin=*]
\item At \(j=s_1\), or when \(u_t\ge u_r/4\), the tree consists
of a single leaf \(z\in Q_{3\mathscr W_j+\mathscr H_t}(x)\).
Its event is \(z\in Y_t\).
\item When \(h>1\) and \(u_t<u_r/4\), the tree has \(b_j^{\mathrm{tree}}\)
ordered children, with centers \(y\in Q_{\mathscr W_j}(x)\)
at mutual distances greater than \(2\mathscr S_r\).
At each child use a tree for \((r,y,t)\).
\end{enumerate}

The construction terminates since the protection index decreases
at every branching. Every leaf lies in
\(Q_{3\mathscr W_j+\mathscr H_t}(x)\). Indeed, if \(z\) is
below a child with center \(y\), induction and \eqref{pending:ratio}
give
\[
  d_\infty(x,z)\le d_\infty(x,y)+d_\infty(y,z)
   \le \mathscr W_j+3\mathscr W_r+\mathscr H_t
   \le 2\mathscr W_j+\mathscr H_t .
\]
At a branching step \(t<r\), and
\[
 \frac{3\mathscr W_r+\mathscr H_t}{\mathscr S_r}
   \le3T_r^{40d^2}+T_r^{50d^2}<1/3.
\]
For leaves \(z,z'\) below distinct children \(y,y'\), it follows
that
\[
 d_\infty(z,z')\ge d_\infty(y,y')-2(3\mathscr W_r+\mathscr H_t)
           >\tfrac43\mathscr S_r>\mathscr S_t .
\]
Applying this at the first split of any two paths proves
separation of all leaf centers.

\paragraph{Existence of a tree.}
We prove the deterministic inclusion
\[
 \{x\in\mathcal B_j^+\}
   \subseteq\bigcup_{t=0}^{m}\ \bigcup_{\mathcal T\in\mathfrak T_j(x,t)}
        \ \bigcap_{z\in L(\mathcal T)}
                 \{z\in Y_t\}.
\]
A birth assigned to \(x\) during this protection supplies a
single leaf by \eqref{pending:comparison}. Every unsuccessful
small core is charged anew and every successful one is removed.
Thus, in the remaining case, \(x\) belongs on arrival to a
component of size greater than \(N_j^{\mathrm{cap}}\). Retain
the first \(N_j^{\mathrm{cap}}+1\) distinct sites of a
breadth-first exploration from \(x\). Each such site \(y\) can
be reached by at most \(N_j^{\mathrm{cap}}\) edges, whence
\[
  d_\infty(x,y)\le N_j^{\mathrm{cap}}D_{0,j}
      \le \ct_{c_0} T_j^{-20d^2-.001}\le\mathscr W_j/10 .
\]
For \(j=s_1\) use the sharper bound
\(\ct_{c_0}\theta_1^{-20-.001}\le\theta_1^{-30}\).
Then \eqref{pending:light} provides a single leaf, without a
restriction on its index \(t\).

For \(h>1\) trace the selected sites back to \(\mathcal B_r^+\).
If a trace from \(y\) stops at a birth \(y'\) at \(r<i\le j\)
with center \(z\in Y_t\), we have
\[
 \begin{aligned}
 u_t&\ge u_i/4\ge u_r/4,\\
 d_\infty(x,z)
   &\le d_\infty(x,y)+d_\infty(y,y')+d_\infty(y',z)
       \le\mathscr W_j/5+\mathscr H_t .
 \end{aligned}
\]
Again one leaf suffices. Otherwise, all selected sites have
ancestors in \(\mathcal B_r^+\cap Q_{\mathscr W_j}(x)\). Denote
the set of distinct ancestors by \(D\). The maximum number of
descendants in Assumption~\ref{pending:input} gives
\[
 |D|T_j^{-.0006}\ge N_j^{\mathrm{cap}}+1
          > T_j^{-.001},\qquad
 |D|\ge T_j^{-(.001-.0006)} .
\]
Choose a maximal subset \(D'\subset D\) with mutual distances
greater than \(2\mathscr S_r\). Maximality gives the cover
\(D\subseteq\bigcup_{y\in D'}Q_{2\mathscr S_r}(y)\).
The number of sites in a covering ball is at most
\[
 \begin{aligned}
 (1+4\mathscr S_r)^d
   &\le5^d T_r^{-100d^3}\le T_r^{-101d^3}\\
   &\le T_j^{-101d^3/g_{\rm pr}}
    =T_j^{-101/d}\le T_j^{-.0001}.
 \end{aligned}
\]
The third inequality uses \(u_r\le u_j/g_{\rm pr}\), and the
last holds once \(101/d\le .0001\). Periodic identifications can
only decrease this cardinality. Consequently
\[
      |D'|\ge |D|T_j^{.0001}
            \ge T_j^{-(.001-.0006-.0001)} .
\]

For each \(y\in D'\) choose one tree whose event holds by the
induction hypothesis at \(r\), and denote its index by \(t(y)\).
This choice serves only to prove the inclusion. If some \(y\)
has \(u_{t(y)}\ge u_r/4\), any leaf beneath it gives a valid
single leaf at \(x\) by the distance estimate above. This
also covers an early discovery assigned to a late test index.

Otherwise all indices lie in \(\{0,\ldots,r-1\}\). Their number
is bounded by
\[
 r+1\le j+1\le1+u_j/\log(1/q)
       \le e^{.00005u_j}=T_j^{-.00005},
\]
uniformly since \(u_j\ge A\log d\) and \(q\) is fixed. Hence
\[
\begin{aligned}
 \max_{t<r}\#\{y\in D':t(y)=t\}
 &\ge |D'|T_j^{.00005}\\
 &\ge T_j^{-(.001-.0006-.0001-.00005)}
       =T_j^{-.00025}\ge b_j^{\mathrm{tree}} .
\end{aligned}
\]
The three losses in the exponent are respectively the bound on
descendants, the volume of a separating ball and the number of
possible test indices. The remaining exponent \(.00025\) exceeds
\(\chi_{\mathrm{cap}}/8=.000125\). Retain exactly
\(b_j^{\mathrm{tree}}\) children of a largest class, in a fixed
order, with their chosen trees. This completes the induction.

\paragraph{Counting at fixed test index.}
For a fixed tree \(\mathcal T\) with leaf set \(L(\mathcal T)\),
\eqref{pending:joint} and the separation just proved give
\[
 \PP\left(\bigcap_{z\in L(\mathcal T)}\{z\in Y_t\}\right)
    \le T_t^{P_{\rm pend}|L(\mathcal T)|}
    =:\omega(\mathcal T),\qquad P_{\rm pend}=d^{22}.
\]
The joint estimate applies to the entire deterministic list of
leaves at once. The product formula for the weights below is
purely combinatorial. Define
\[
 Z_j(x,t)=\sum_{\mathcal T\in\mathfrak T_j(x,t)}
                 \omega(\mathcal T),\qquad
 Z_j(t)=\sup_x Z_j(x,t).
\]
For \(a_*=\max(j,t)\) the number of possible single leaves is at most
\[
  \big(1+6\mathscr W_j+2\mathscr H_t\big)^d
  \le 9^d T_{a_*}^{-60d^3}\le T_{a_*}^{-64d^3}.
\]
In the branching case abbreviate \(b'=b_j^{\mathrm{tree}}\) and
\(Q'=Q_{\mathscr W_j}(x)\). For any permitted tuple of child
centers the leaf sets below distinct children are disjoint.
Dropping the separation constraint only in the sum of nonnegative
weights yields
\[
\begin{aligned}
 Z_j(x,t)
 &=\sum_{\substack{(y_1,\ldots,y_{b'})\in(Q')^{b'}\\
               d_\infty(y_a,y_c)>2\mathscr S_r\ (a\ne c)}}
                  \prod_{l=1}^{b'} Z_r(y_l,t)\\
 &\le \left(\sum_{y\in Q'} Z_r(y,t)\right)^{b'}
   \le \left(T_j^{-64d^3} Z_r(t)\right)^{b'}.
\end{aligned}
\]
This counts all
ordered choices, including all choices of subtrees, without any
hypothesis on probabilities for different times. We obtain
\begin{equation}\label{pending:enumerate}
 Z_j(t)\le
 \begin{cases}
  T_{\max(j,t)}^{-64d^3}T_t^{P_{\rm pend}},
        & h=1\ \text{or}\ u_t\ge u_r/4,\\[2mm]
  \big(T_j^{-64d^3} Z_r(t)\big)^{b_j^{\mathrm{tree}}},
        & h>1,\ u_t<u_r/4 .
 \end{cases}
\end{equation}
We use \eqref{pending:enumerate} to prove inductively that
\begin{equation}\label{pending:weights}
 Z_j(t)\le
 \begin{cases}
   T_j^{2d^{17}}, &t\le j,\\
   T_t^{{P_{\rm pend}}/2}, &t>j .
 \end{cases}
\end{equation}
When \(t>j\) there is a single leaf and
\(P_{\rm pend}-64d^3\ge P_{\rm pend}/2\). For a single leaf
with \(t\le j\), comparison of the logarithms gives
\[
 \frac{u_t}{u_j}\ge
 \begin{cases}
 \displaystyle\frac{A\log d}{A_1\log d+\log(1/q)}
                  \ge\frac{A}{2A_1}, & j=s_1,\\[2mm]
 \displaystyle\frac{u_r/4}{2g_{\rm pr}u_r}
                  =\frac{1}{8g_{\rm pr}},& j>s_1.
 \end{cases}
\]
Since \(A_1\) is fixed before \(d\), we have
\[
  P_{\rm pend}\,\frac{u_t}{u_j}-64d^3
    \ge \min\{d^{22}A/(2A_1),\,d^{18}/8\}-64d^3>2d^{17}.
\]
This proves the first line of \eqref{pending:weights} in this
case by writing \(T_t^{P_{\rm pend}}=T_j^{P_{\rm pend}u_t/u_j}\).
At a branching step \(t<r\). Induction and the other direction
of \eqref{pending:ratio}, namely \(u_r/u_j\ge1/(2g_{\rm pr})\),
give
\[
 \begin{aligned}
 Z_j(t)&\le (T_j^{-64d^3}T_r^{2d^{17}})^{b_j^{\mathrm{tree}}}\\
       &= T_j^{b_j^{\mathrm{tree}}(2d^{17}u_r/u_j-64d^3)}
        \le T_j^{b_j^{\mathrm{tree}}(d^{13}-64d^3)}
        \le T_j^{2d^{17}}.
 \end{aligned}
\]
Indeed \(d^{13}-64d^3\ge d^{13}/2\) and
\(b_j^{\mathrm{tree}}\ge\tfrac12 d^{A\chi_{\rm cap}/8}
   \ge4d^4\) for large \(d\).
It remains to take a union over \(t\). The bound is uniform in
the horizon because the part with \(t>j\) is geometric.
\[
\begin{aligned}
 \PP(x\in\mathcal B_j^+)
 &\le\sum_{t=0}^m Z_j(t)
  \le(j+1)T_j^{2d^{17}}+\sum_{t>j}T_t^{P_{\rm pend}/2}\\
 &\le T_j^{2d^{17}-.00005}
   +T_j^{P_{\rm pend}/2}\frac{q^{P_{\rm pend}/2}}{1-q^{P_{\rm pend}/2}}
   \le T_j^{d^{17}} .
\end{aligned}
\]
This proves \eqref{pending:after}.

\paragraph{Between protections and after the cutoff.}
For \(s_1<j\le m\) take \(r\) to be the most recent performed
protection strictly before \(j\).  Then
\begin{equation}\label{pending:five}
                        u_r\ge u_j/(5g_{\mathrm{pr}}).
\end{equation}
Up to the cutoff this follows from \eqref{pending:ratio} at
the next protection. In the last interval let \(s'\) denote
the first scheduled protection after \(s\). Since
\(s'>\lfloor m/2\rfloor\), the affine formula
\(u_i=u_0+i\log(1/q)\) gives
\[
 \frac{u_j}{2}\le\frac{u_m}{2}
 \le u_{\lfloor m/2\rfloor}
 < u_{s'}<g_{\mathrm{pr}}u_s+\log(1/q)
 \le2g_{\mathrm{pr}}u_s .
\]
The middle weak inequality uses \(u_0\ge\log(1/q)\) when \(m\)
is odd. Thus the weaker factor five in \eqref{pending:five}
is valid throughout.

With \(Q=Q_{\mathscr W_j}(x)\) and
\(Q_t=Q_{\mathscr W_j+\mathscr H_t}(x)\), the stopping rule for
backward traces gives
\[
 \{x\in\mathcal B_j^-\}
 \subseteq\bigcup_{y\in Q}\{y\in\mathcal B_r^+\}
   \ \cup\
   \bigcup_{\substack{0\le t\le m\\ u_t\ge u_r/4}}
           \ \bigcup_{z\in Q_t}\{z\in Y_t\}.
\]
Indeed a birth since \(r\) satisfies \(u_t\ge u_r/4\) by
\eqref{pending:comparison}. For \(t\le j\) its single-center
probability is at most \(T_t^{P_{\rm pend}}\le
T_r^{P_{\rm pend}/4}\). Applying \eqref{pending:after},
\eqref{pending:joint} and \eqref{pending:five} gives
\begin{align*}
 \PP(x\in\mathcal B_j^-)
 &\le T_j^{-64d^3}\big(T_r^{d^{17}}+(j+1)T_r^{{P_{\rm pend}}/4}\big)
                        +\sum_{t>j}T_t^{{P_{\rm pend}}-64d^3}\\
 &\le T_j^{-64d^3}\big(T_j^{d^{17}/(5g_{\mathrm{pr}})}
                   +(j+1)T_j^{{P_{\rm pend}}/(20g_{\mathrm{pr}})}\big)+\ct_q T_j^{{P_{\rm pend}}/2}\\
 &\le T_j^{d^{12}} .
\end{align*}
In the first line the term with \(t>j\) is bounded by a geometric
series since \(T_{t+1}=qT_t\). In the last line we used
\(P_{\rm pend}=d^{22}\), \(j+1\le T_j^{-.00005}\) and
\[
  \min\{d^{17}/(5g_{\mathrm{pr}}),\,{P_{\rm pend}}/(20g_{\mathrm{pr}})-.00005\}
         -64d^3=d^{13}/5-64d^3>2d^{12}.
\]
This proves \eqref{pending:before}. For each fixed \(d\) under
consideration, linearity of expectation gives
\[
 \begin{aligned}
 \frac{\E|\mathcal B_m^-|}{T_m V_{\vol}}
 &=\frac1{T_m V_{\vol}}\sum_{x\in\Lambda}\PP(x\in\mathcal B_m^-)
 \le T_m^{d^{12}-1}\\
 &= d^{-A(d^{12}-1)}q^{m(d^{12}-1)}\longrightarrow0 ,
 \end{aligned}
\]
uniformly in the permitted periods. This gives \eqref{pending:terminal}.
\end{proof}

\subsection{Losses of active sites}

The terminal count controls the number of unresolved positions.
We also need the cumulative cost of replacements and all other
exits from \(J\).
Extend the partition of Section~\ref{sec:marks} to the
whole torus by assigning the known passive sites to \(U\) or
\({B}_{\fr}\) according to their numerical status.
Maintain \(\Lambda=J\sqcup U\sqcup B_{\fr}\), with no returns
to \(J\) and no removals
from \(U\). Let \(\mathcal I\) denote the singleton candidates.
Write \(J^0\) for the active set after initialization and \(J_m\)
for the terminal active set. Put
\[
 L_{\mathrm{in}}=\E|\mathcal I\setminus J^0|/V_{\vol}.
\]
Use the following rules.
\begin{itemize}[leftmargin=*]
\item Between initialization and the first protection all pending sites
stay pending.  Outside initialization and protection each exit from
\(J\) is either a freeze or a permanent installation triggered
by an ordinary hit.  Each exit attributed to an ordinary or
information-only hit at \(a\) in sweep \(i\) lies in \(F_i(a)\).
All other freezes from the first protection onward are covered by
births.
\item For a fixed constant \(\ct_{\mathrm{tr}}\), each attempted
core at \(j\) uses at most \(\ct_{\mathrm{tr}}T_j^{-1.185}\)
local positions, counting old core sites
and all actual queries and installations outside the core.  This applies also
to an aborted attempt.  Extra positions frozen without a query
by a stop, a remaining queue or a distant mark may instead use
the birth coverage.  In particular a core of size at most \(N_{j}^{\mathrm{cap}}\)
and at most \(\lfloor T_j^{-1.185}\rfloor\) outside queries
satisfy the bound with \(\ct_{\mathrm{tr}}=2\) for these positions.
\end{itemize}

\begin{proposition}\label{pending:survival}
Under the hypotheses of Theorem~\ref{pending:root} and the
preceding size and exit rules, let \(N_j^{\mathrm{tr}}\) be the number
of attempted cores at protection \(j\).  The weighted number of
attempts satisfies
\begin{equation}\label{pending:trials}
  \frac{1}{V_{\vol}}\E\sum_{j=s_h\le s}
                T_j^{-1.185}N_j^{\mathrm{tr}}
  \le \theta_1^{-1.185}\epsilon_1+
                        \ct_q\theta_1^{d^{12}-1.185}.
\end{equation}
The loss among singleton candidates satisfies
\begin{equation}\label{pending:cost}
\begin{aligned}
  \frac{\E|\mathcal I\setminus J_m|}{V_{\vol}}
   &\le L_{\mathrm{in}}
       + \ct_q(d^{400}T_0+T_0^{1-\beta})
       +\epsilon_1\\
   &\quad + \ct_{\mathrm{tr}}
           \big(\theta_1^{-1.185}\epsilon_1+
                         \ct_q\theta_1^{d^{12}-1.185}\big)
       + \ct_q T_0^{{P_{\rm pend}}-51d^3}.
\end{aligned}
\end{equation}
If \(L_{\mathrm{in}}=o_d(p)\) and
\(\theta_1^{-1.185}\epsilon_1=o_d(p)\) uniformly, then
\[
 \E|\mathcal I\cap J_m|/V_{\vol}\ge (1-o_d(1))p
\]
uniformly in \(m\) and the permitted volumes.
\end{proposition}

\begin{proof}
The attempted cores at a given protection are nonempty and
disjoint, so \(N_j^{\mathrm{tr}}\le|\mathcal B_j^-|\) pathwise.
With \(\alpha=d^{12}-1.185\), equations
\eqref{pending:firstmean} and \eqref{pending:before} give
\[
 \begin{aligned}
 \frac{\E\sum_{j=s_h\le s}T_j^{-1.185}N_j^{\mathrm{tr}}}{V_{\vol}}
  &\le\theta_1^{-1.185}\epsilon_1+\sum_{j>s_1}T_j^\alpha\\
  &\le\theta_1^{-1.185}\epsilon_1+
     \theta_1^\alpha\frac{q^\alpha}{1-q^\alpha}.
 \end{aligned}
\]
Since \(\alpha\ge1\), this proves \eqref{pending:trials}, including
repeated attempts at different protections on the same site.

For ordinary and information-only hits, let \(H_{a,i}\) indicate
a hit at site \(a\) in layer \(i\), taking value zero if the slot
is absent. There is at most one such slot. A hit implies that
\(\mathfrak t_a=i\), even for a slot retained after freezing.
Using \eqref{marks:raw}, the uniform bound on \(|F_i(a)|\)
in Lemma~\ref{pending:offspring}, and \eqref{marks:weights},
we find
\[
\begin{aligned}
 \frac1{V_{\vol}}\E\sum_{i<m}\sum_{a\in\Lambda}H_{a,i}|F_i(a)|
  &\le\sum_{i<m}\mathfrak w_i(2d^{400}+T_i^{-\beta})\\
  &\le 2d^{400}z_0+
       \ct_q T_0^{1-\beta}\sum_{i\ge0}q^{(1-\beta)i}\\
  &\le \ct_q(d^{400}T_0+T_0^{1-\beta}).
\end{aligned}
\]
In the last step \(1-\beta\ge1/2\). The cardinality bound holds
on every history, including those on which a hit affects a
previously frozen site. It requires no independence between the
recipient graph and the indicators.

The set of all sites covered by births is contained in
\(\mathcal Y=\bigcup_t\bigcup_{z\in Y_t}Q_{\mathscr H_t}(z)\).
By the one-center case of \eqref{pending:joint},
\[
 \begin{aligned}
 \frac{\E|\mathcal Y|}{V_{\vol}}
  &\le \sum_{t=0}^m(1+2\mathscr H_t)^d T_t^{P_{\rm pend}}
    \le \sum_{t=0}^m T_t^{P_{\rm pend}-51d^3}\\
  &\le\frac{T_0^{P_{\rm pend}-51d^3}}
              {1-q^{P_{\rm pend}-51d^3}} .
 \end{aligned}
\]
Here \((1+2\mathscr H_t)^d\le 3^d T_t^{-50d^3}\).
A center contributes only once at its index, regardless of how
many discoveries refer to it.

An early pending site remains pending up to the first arrival.
The exit rules therefore give the deterministic count
\[
\begin{aligned}
 |\mathcal I\setminus J_m|
 &\le |\mathcal I\setminus J^0|+|\mathcal B_{s_1}^-|
       +\sum_{i<m}\sum_{a\in\Lambda}H_{a,i}|F_i(a)|\\
 &\quad+\ct_{\rm tr}\sum_{j=s_h\le s}
          T_j^{-1.185}N_j^{\mathrm{tr}}+|\mathcal Y|.
\end{aligned}
\]
Taking expectations proves \eqref{pending:cost}. Under its two
smallness assumptions the remaining comparison with \(p\) follows
from
\[
\begin{aligned}
 \frac{d^{400}T_0+T_0^{1-\beta}}{p}
   &\le d^{401.3-A}+d^{1.3-A/2},\\
 \frac{\theta_1^{d^{12}-1.185}+T_0^{P_{\rm pend}-51d^3}}{p}
   &\le d^{1.3-A_1(d^{12}-1.185)}
             +d^{1.3-A(d^{22}-51d^3)} .
\end{aligned}
\]
Both right sides tend to zero. In particular
\(\epsilon_1\le\ct e^{-cd^{1+\delta}}\) for fixed \(c,\delta>0\)
suffices for the second assumption, since
\[
 \frac{\theta_1^{-1.185}\epsilon_1}{p}
 \le\ct q^{-1.185}
   \exp\big((1.185A_1+1.3)\log d-cd^{1+\delta}\big)
 \longrightarrow0
\]
with \(A_1\) fixed before \(d\). Finally \(p_*/p=1+z_0\) and
\(0\le1-(1-p_*)^{2d}\le2dp_*=O(d^{-.3})\), so independence of
the candidate indicators gives
\[
 \frac{\E|\mathcal I\cap J_m|}{V_{\vol}}
   =p_*(1-p_*)^{2d}-\frac{\E|\mathcal I\setminus J_m|}{V_{\vol}}
   \ge p(1-o_d(1)).
\]
\end{proof}

\section{Construction through the terminal time}\label{sec:assembly}

The proof of Theorem~\ref{overview:main}\textup{(ii)} divides into
a deterministic assertion about each history and estimates of two
different expected losses. If a test fails, the construction specifies
the next matrix even on that history. We can therefore estimate the
losses on the original probability space, without conditioning on
the success of all previous tests.

At the last time \(m\), the active set \(J_m\) provides a lower
bound for the number of large imaginary diagonal entries. The
pending set \(\mathcal B_m^-\) bounds the rank needed to recover
the true operator. In view of \eqref{terminal:pending} the two
requirements are on different scales,
\[
 \frac{\E|J_m|}{V_{\vol}}\ge\frac p2,\qquad
 \frac{\E|\mathcal B_m^-|}{V_{\vol}}=o_m(T_m)
                   \quad(d,\lambda\text{ fixed}).
\]
The first estimate must retain a fraction of a population of
density \(p\), while the second must improve at every smaller
terminal height.

\subsection{Parameters, energies and periods}

Fix \(q=3/4,\ A=10^{14}\) and the definitions in
\eqref{marks:grid}, \eqref{sds:scales}. Use a compact subset of
\(\C_-\) containing fixed open neighborhoods of all the values
\(r_i/g_*\) and larger compact neighborhoods for the intermediate
perturbations. The choice is uniform over \(e\in I\) since
\(g_*=g+O(d^{-.30})\) and \(\Im g\) is bounded away from zero.

\paragraph{Scale hierarchy guide.}
In selecting the constants we separate the accuracy of the initial
estimates from the number of subsequent observations. The order
of the choices is as follows.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Use the two levels \(T_0d^{-10000}\) and \(T_0d^{-.1}\),
including the double of the latter, with passive regularization
\(T_0^{11}\). Use \(N_0=200(A+10001)\).
By Proposition~\ref{screen:inputs}, the exponent \(C_0\)
for the variation and exponential moment bounds is independent
of the requested accuracy. The spatial dependence radius of
the geometric envelope and the exponents in the variation
bounds are independent of \(R\). The bound on the number of
forbidden axes in Lemma~\ref{goodobs:geometry} is fixed once
\(R\) is chosen. It affects the threshold for \(d\).
\item Choose \(R\ge 10^7\), a multiple of \(200\), as large as
required by \eqref{peel:radii} and \eqref{screen:radii}. Use
\(R_A,R_D,L\) there and \(L_{\rm pas}=L+200\).
Take \(A_1>10^8(L_{\rm pas}+A+1)\) and the precision
\(P>2R_A+2N_0+100\), increasing the precision for the separate
tests before their combination. Every auxiliary fixed moment
order or fixed local radius in a probability estimate is now
chosen independently of \(m,N,\lambda\).
\item Use \(g_{\rm ph}=d^{-.05}\) in \eqref{update:assume},
and allow gaps down to \(g_{\rm ph}/4\) in intermediate
estimates. A sufficiently large fixed \(C_*\) in
\(L_g=C_* d^4\log(2/T)\) suffices uniformly. Indeed
\[
    \sup_{0<T\le T_0} T^{1/4000}L_g
       =C_*d^{4-A/4000}\log(2d^A)=o_d(1).
\]
Use \(\ct_{\rm pr}\) in \eqref{windows:protection} and
\eqref{windows:phasecost} large enough for \eqref{join:main}
and \eqref{join:gamma} with
\(\Phi_i\le1,\ \|W\|_{\max}\le d^{-.30}\) and
\(|W_{ij}|\le2d^{-48}\) off \(H_0\).
\end{enumerate}
Choose \(d\) sufficiently large for all fixed choices, and fix
any finite \(\lambda\ge\exp(d^{100})\). Put \(\beta=d^{-100}\),
\(M=d^{35}\), \(a=\lambda^2/(2\sigma)\). Use
the indices of \eqref{pending:times}. By
Theorem~\ref{admit:events} we can use a common Borel set
\(I'\subset I\) with
\begin{equation}\label{assembly:length}
 |I\setminus I'|\le
  2d^{-8A_1 B_{\rm geo}d}
      +\frac{d^{-2A_1d^{32}}}{1-q^{2d^{32}}}<|I|/2.
\end{equation}
Indeed, \eqref{pending:times} and \eqref{admit:scales} give
\[
 qd^{-A_1}<\theta_1\le d^{-A_1},\qquad
 L_0^{-2 B_{\rm geo}d}\le\theta_1^{8 B_{\rm geo}d},\qquad
 \sum_{n\ge s_1}T_n^{2d^{32}}
   =\frac{\theta_1^{2d^{32}}}{1-q^{2d^{32}}}.
\]
In \eqref{admit:energy} the exceptional sets were formed for the
whole infinite sequence. The law used to compute the exclusions
was the common enlarged law of the original low sites and the
enlarged candidates. Thus \(I'\) is deterministic, may depend on
\(d,\lambda\), and requires no intersections over periodic volumes
or terminal indices. The bound in \eqref{assembly:length} is
uniform in finite \(\lambda\) in the stated range.

Fix \(e\in I'\). For each \(m\ge 2s_1\),
\[
 T_m\le T_0q^{2s_1}=\theta_1^2/T_0
        \le d^{-2A_1+A}\le T_0d^{-10000}.
\]
Use \(b=a/\mathfrak v_m\) throughout this run. The change of
\(b\) between runs leaves the terminal coefficient
\(b\mathfrak v_m=a\) unchanged. With \(\ell_{\max}\) the largest
history side reached by time \(m\), take \(N\) through unbounded
multiples of the integer
\[
 2\ell_{\max}\prod_{i=0}^m K(T_i).
\]
The history partitions are nested, and this choice ensures
the divisibilities in \eqref{local:lengths}. Impose \(N\ge T_m^{-200d^2}\) and
all lower bounds for the finite balls in the preceding proofs.
In particular \(N>1000K(T_m)\), and
\(N/\max_j\ell_j>140T_m^{-4}+2\) since the sides reached are at
most \(2T_m^{-2}\). Use the same partition of the coordinate
axes in Sections~\ref{cut:initial}, \ref{sec:cut}
and~\ref{sec:history}.

\subsection{Starting the iteration}

Use the draws in Section~\ref{sec:marks} and independent
scheduling randomness as in Lemma~\ref{local:schedule}.
Disclose each part of a scheduling permutation only when
its slot is reached. For any \(D\subseteq\Lambda\) the sampling in
\eqref{marks:raw} gives, before any observations,
\[
 \begin{aligned}
 \PP(\{i:X_i=-1\}=D)
 &=\left(\frac{p_*}{1+z_0}\right)^{|D|}
   \left(1-p_*+\frac{p_*z_0}{1+z_0}\right)^{V_{\vol}-|D|}\\
 &=p^{|D|}(1-p)^{V_{\vol}-|D|}.
 \end{aligned}
\]
In particular the sign law does not depend on \(e,m\). Reveal the candidate set,
the specified passive data, conflicts and the preliminary reads.
Use the screening rules of Section~\ref{screen:heat}.
By Lemma~\ref{marks:graph} the remaining law at every attained
history is the stated weighted independent-set law. The same
rule applies later if a proposed numerical change is discarded.
The probabilities of failures of the tests in
Proposition~\ref{screen:inputs} are computed by summing over
the remaining configurations. Only the prescribed answers
are revealed. The degree cap and length bound of
\eqref{marks:table} follow from the query rule and
\eqref{screen:hot}. Retain the graph \(H_0\) throughout.

At termination apply \eqref{screen:risk} and
Proposition~\ref{screen:pre}. Make the selection of
Section~\ref{early:install}. Use \eqref{early:base} and
Theorem~\ref{bridge:final} to obtain the corrected inverse.
Apply the further freezes of \eqref{early:collar} and
Section~\ref{sec:early}. Thus \(J^0\) is coherent at
\(t_i=T_0\) with \(\mu_i=-\mathfrak v_0\) and an intact
list of times. The permanent set is \(U_{\rm in}\).
Its anchors have variance \(T_m\) at the true signs.
Other permanent columns have their exact real coefficients.
Pending anchors have variance \(T_0\), and the postponed passive
blocks have diagonal \(-\ii T_0\) and no internal strong
hopping. The local comparisons at \(G^0\) continue to hold.
On passing from the initial coherent set to \(J^0\), deleting
equations while fixing the diagonal only compresses the two
kernels. Since \(d^{-.03}/g_{\rm ph}=d^{.02}\ge2\),
\eqref{bridge:finalbounds} gives
\[
 \begin{aligned}
 \Re\mathcal P_{\rm init}
    &\preceq (1-d^{-.03})\Id\preceq(1-2g_{\rm ph})\Id,\\
 \Phi_i&=\sqrt{T_0}\sum_{j\in J^0}|W^0_{ij}|^4
          \le \sqrt{T_0}d^{-.60}\le1/2,\\
 \|P_{\rm init}\delta_i\|^2
    &=T_0^2\sum_{j\in J^0}|W^0_{ij}|^4\le T_0^2 d^{-.60}.
 \end{aligned}
\]
Together with \eqref{bridge:hot} these give the initial
scalar and phase estimates and \eqref{windows:start}.

\subsection{Order of operations within a layer}

At each arrival \(n<m\) use the following order. At \(m\) retain
the state on arrival. In the description \(T=T_n\).

\paragraph{Protection.}
If \(n=s_j\le\lfloor m/2\rfloor\), process every small component
of \(\mathcal B_n^-\) once as in Section~\ref{sec:join}, with
\(c_0=1\) in \eqref{join:lengths}. Each copy uses the arrival
diagonal and each query uses the latest residual graph. A pending
site whose list has been shortened can still be queried in its
core. A stopped trial keeps the old diagonal, removes all affected
active sites including outstanding nominees, and leaves its core
pending. It does not alter the list of cores to be tried.

Submit each prepared installation to Proposition~\ref{admit:rule}
with the entire set of earlier approvals included. At the first
round use the coarse test only. A refusal has the same numerical
effect as a stopped trial. On approval
include all proposed sites in the permanent set, to be installed
together. On passive units restore the exact real block, including
all its strong hoppings, and remove the temporary damping. On
anchors use the actual signs at \(T_m\) as specified in
Section~\ref{sec:ridge}. Once all trials have concluded, make
the joint replacement and exact reset of Theorem~\ref{join:theorem}.
The clock of each survivor is still \(T_n\). The first round
ends by setting \(U_*,\mathcal X_\circ\) of Proposition~\ref{admit:rule}.
At every performed round record the newly installed groups for
the history of Section~\ref{sec:history}. At a scheduled time
beyond the last performed round, use the empty list for this
purpose. The schedule, the partition of times and the history
tests continue to the terminal index.

\paragraph{Start of ordinary observations.}
Before the first ordinary query of the layer, use the window
starts fixed by \eqref{windows:clock}. Increase the allowance
\(\delta_{\mathrm{pr}}\) in each earlier open window by
\(\ct_{\mathrm{pr}}\tau^{.055}\) at a scheduled protection, including
one with an empty installation, where \(\tau\) is the terminal
variance of that window. Open the windows
starting now on the exact state after any protection, each with
zero comparison difference. Apply \eqref{local:window-trigger}
to the window whose target layer is the present one and make
the required freezes. For each newly opened window we reset its
starting matrix to the resulting principal compression, using
\eqref{windows:compress}. The older windows keep their original
starting matrices.
Take \(\mathsf A_T\) from \eqref{history:virtual} on the retained set
and \(\vartheta_{\mathrm{in}}=\vartheta_n\) from the recurrence after
\eqref{windows:phasecheck}. Start a fresh signed sum at zero
if \(T\le\theta_1\), and restart the scalar records as prescribed
for layers and groups in Section~\ref{sec:stop}. No surviving
numerical value changes in these operations.

\paragraph{A batch of slots.}
Use Lemma~\ref{local:schedule} with \(T=T_n\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item From the old state determine all selected sites with a
query due. Obtain the raw time-\(n\) answers, including the
information slots of undecided pending sites. A slot at a
fully read site requires no answer. A known deletion is a
negative answer. Record the forced consequences of the
actual hits. The neighborhoods of selected sites are disjoint.
In the notation
\[
 \mathscr F_{\rm old}\subseteq\mathscr F_{\rm sel}
     \subseteq\mathscr F_{\rm raw}
\]
the first enlargement reveals the selected slots, the second
their answers. Both the current physical inverse and the list
of eligible sites are \(\mathscr F_{\rm old}\)-measurable.
The selected centers are \(\mathscr F_{\rm sel}\)-measurable.
All subsequent approvals in this batch are functions of
\(\mathscr F_{\rm raw}\), using a fixed order of tests.
\item On the old active set make \eqref{ordinary:jump} at every
selected active site and solve the joint temporary equations.
A hit at an active site nominates the entire group
\eqref{ordinary:group} in the old active set. A hit at an
information slot nominates its affected active sites for pure
freezing. In each case the active members other than the hit
site have their preliminary signs, since all earlier slots
there gave negative answers and the hit excludes all remaining
marks. The temporary updated sign at an active
hit is also its true sign. In particular every numerical
installation proposal uses only signs known at this time.
\item In a fixed order test each ordinary installation on the
union of the current permanent set, the approvals already
made in this batch and the new group. Require all applicable
tests in the following list.
\begin{itemize}
\item For \(T>\theta_1\) use the enlarged counts of
Section~\ref{sec:early} with the visible mask fixed at
initialization. No new test of that mask is needed by
Corollary~\ref{peel:history}. At \(T\le\theta_1\)
apply Proposition~\ref{admit:rule}, including the path test.
\item For \(T>\theta_2\) require the short list in
\eqref{early:counts}, accumulated since initialization, to
remain within its cap. For \(\theta_2<T\le\theta_1\) also impose
the count in Corollary~\ref{admit:earlyextra}, which starts at
\(s_1\) and counts the opposite leaves as well. Freeze these
lists for use in the estimates at and below \(\theta_2\).
\item For \(\theta_{j+1}<T\le\theta_j,\ j\ge2\), use instead
the capacity and row decisions of Section~\ref{sec:history}.
Use parent level \(j-1\), retaining its capacity counters for
the entire prescribed interval. Start its ordinary additions
at the beginning of that interval. Reset the row counters at
each new layer using \(\mathsf A_T\) from the start of ordinary
observations. Only approved groups use capacity or row mass, and
the charge includes all additional neighbors in the group.
\end{itemize}
If more than one test would fail, take the first failing one
in a fixed order and keep a witness. Refusal retains the
temporary diagonal on the group, with all the information
from the hit and its consequences. The whole group exits.
\item Install the approved groups at \(T_m\) as in
\eqref{ordinary:permanent}. Hold the refused and information
groups at their temporary values. Remove all nominated sites
from activity and solve the common second reset on \(J_0\)
of Section~\ref{sec:ordinary}. Use the temporary kernel on the
old pairs omitted in this second calculation when defining
the extended increments of the matrix tests.
\item Update the signed history sum on the old coordinates,
keeping earlier increments even at removed indices. Count the
scalar increments with the nomination conventions of
Section~\ref{sec:stop}. On the retained physical state test
the phase, the current target window, the signed sum when
in use, and the scalar records. Take the union of all pure
freezes. They keep the numerical diagonals just computed.
A scalar record whose endpoint has left receives no further
increments.
\end{enumerate}
To see the effect on the physical coefficients, let \(J\) be the
incoming active set, \(D\subseteq J\) the union of the approved
groups and \(J_0\) the survivors of the nominations. Denote the
incoming and temporary coefficients by \(y,y^{\rm tmp}\) and
the solution after the second correction by \(y^+\). In the fixed
coordinates of \eqref{peel:coordinates}, the ordinary batch has
the identities
\[
 \begin{aligned}
 (\mathcal B^{\rm tmp}-\mathcal B)_{ij}
       &=\ind_{\{i=j\in J\}}(y_i^{\rm tmp}-y_i),\\
 \mathcal B^+-\mathcal B^{\rm tmp}
       &=\diag\big(\ind_D(y^*-y^{\rm tmp})
               +\ind_{J_0}(y^+-y^{\rm tmp})\big),\\
 J^+&=J_0\setminus F,\qquad U^+=U\cup D ,
 \end{aligned}
\]
where the differences are extended by zero, \(y^*\) is given
by \eqref{ordinary:permanent}, and \(F\subseteq J_0\) is the
union of the final pure freezes. Thus the latter restrictions
leave \(\mathcal B^+\) unchanged. The nominations in
\(J\setminus(D\cup J_0)\) retain their temporary values.

After all batches every surviving active site has answered once,
negatively, and has \(t_i=qT\). A site frozen before its slot
keeps that information slot, and no used slot is repeated. The
argument of Section~\ref{sec:marks} therefore preserves the intact
suffix on active sites and advances every undecided site to the
next clock. A newly pending site keeps a diagonal of variance at
least \(qT\). This verifies the statements about information and
variances inductively through the final arrival.

\subsection{Induction at the checked states}

Call a state checked at an arrival, at the end of a protection
or after the prescribed freezes of an ordinary batch. We require
coherence and the information and variance conditions above, the
admission conditions on \(U\), the scalar bounds
\eqref{stop:closepairs}--\eqref{stop:closerows}, and the phase
gap \eqref{windows:phase}. At the start of the target layer and
after its batches, we also require \eqref{windows:global} after
the corresponding test. The signed record \eqref{history:record}
is imposed only from the first protection. The induction is over
individual operations with the available initial portions of
these records.

\paragraph{The physical inverse.}
On \(U\) the installed anchors use their true sign, variance
\(T_m\) and a compact cavity. The permanent passive sites have
their exact real coefficients. These give the first line of
\eqref{admit:y}. On \(U^c\) the anchors have \(t_i\ge qT\)
and any postponed passive sites retain \(-\ii T_0\).
For an uninstalled anchor,
\(-\Im y_i\ge c\,t_i(1+|y_i|^2)\ge cqT(1+|y_i|^2)\)
by \eqref{algebra:compact}. For a passive block the corresponding
diagonal change has \(T_0/(1+T_0^2)\ge T/2\). Thus
\begin{equation}\label{assembly:damping}
                 h_i\ge cT(1+|y_i|^2)\qquad(i\notin U).
\end{equation}
This holds also on a pending site whose numerical sign is now
known to be incorrect. The estimate \eqref{early:thin} persists
under ordinary admissions before \(s_1\). At and after this time
the sets used in the tests have the cover of Section~\ref{admit:cover}.
Indeed the permanent set \(U^\circ\) on arrival at \(s_1\)
satisfies \eqref{early:thin} and the two enlarged count bounds.
Only the installed part of the preliminary list is included there.

For each ordinary slot the center, its fixed geographic neighbors
and its additional neighbors have forward and reverse multiplicity
at most \(d^{401}\) and are specified before the answer. The hit
probability is at most \(\mathfrak w_n\le \ct T\), even when the
other selected slots are revealed successively before decisions.
The variable geographic part of \eqref{ordinary:group} occurs only
at a marked center. Its radius satisfies
\(R_n^{\mathrm{mark}}\le T^{-1/d^{101}}\le T^{-1/(80d^2)}\).
The cover permits inclusion of rejected proposals. In protection,
the size bound \(2T^{-1.185}\) and separation \(D_0/2\) for
proposed groups are known from the stopping and locality bounds
in Theorem~\ref{ridge:theorem} before the decision. Thus every
augmented list satisfies \eqref{admit:groups}. These bounds need
no inverse estimate for an unapproved union.

Thus the rule in Proposition~\ref{admit:rule} applies at all
tested increases of \(U\), at the transition to the path
condition just after the first protection, and when advancing
a layer with no increase. The physical inverse and its tails
are as in Theorem~\ref{admit:physical}. For an ordinary layer
we take the large radii of \eqref{ordinary:scales} at all times.
By \eqref{admit:tails} and \eqref{admit:active} the weighted
absolute tails outside \(R_T\) in \eqref{ordinary:physical}
then apply. The initial shorter tail at radius
\(\lceil\theta_1^{-3}\rceil\) just before the first protection
uses part (i) of Theorem~\ref{admit:physical}. The shorter
claim is needed only there. An artificial ordinary trial
on an unapproved set uses the inverse construction of
Section~\ref{sec:ordinary} from the temporary inverse, without
invoking admission of that set.

\paragraph{The geometric estimate on a checked prefix.}

Suppose the scalar bounds and the required signed records hold
through the current prefix. The following argument uses only this
prefix. In particular the estimate at the end of a new batch
will be applied after the scalar and signed tests of that batch.
Use the two cumulative lists of
\eqref{early:counts} through the present point or until
\(\theta_2\), whichever comes first. For the short list use the
cap in Lemma~\ref{history:short}. The separate test with opposite
leaves in Corollary~\ref{admit:earlyextra} is additional and
does not restart this list. In the cut argument add
\(B_*^{\rm sp}\) to the first list. Call the resulting classes
\(\mathscr A,\mathscr D\). Use \eqref{lift:enlargement}
with all approved groups of the indicated levels up to the
present state. These choices give \eqref{cut:counts}, since
\[
  d^{K_A}/10+d^{8393}\le d^{R/100},\qquad
  d^{470}/10\le d^{r_{\rm cut}/100},\qquad
  20R<R_A,\quad 2r_{\rm cut}<R_D .
\]
Use \eqref{early:exclude} for \eqref{cut:exclude}. Every installed
anchor or split short residual is on one of these lists or in
\(H_{\rm exc}\), while every postponed residual was in the
original \(\mathcal D\). Thus \eqref{cut:physical} follows by
the \(40\)-step exclusions and the definition of \(Y\).
The known high sites and intact passive pairs have remained
real. The first-stage bound of Section~\ref{sec:historylift}
holds by \eqref{early:thin} and
Corollary~\ref{admit:earlyextra}. The permanent anchor errors
satisfy the terminal estimate in \eqref{admit:y}. On the
remaining coordinates use \eqref{assembly:damping}, thus
\(D_{\rm damp}=1\) in \eqref{cut:damping}.

For a source \(x\in(J\cap Y)\setminus B_{5R+40}(H_{\rm exc})\),
all anchors within distance \(12\) belonged to the unread set
at the end of screening and were outside \(\mathcal E\).
Indeed those read then are either installed from the lists
or were included in \(B_0\). The two alternatives are excluded
by \(Y\) and \eqref{early:exclude}. Use
\eqref{screen:cutprob}, the conditional tests at \(x\),
\eqref{bridge:physicalaverage} and
Lemma~\ref{cutrow:mixtransfer} to get \eqref{cut:gram}.
This argument applies to each source at a fixed screening
history. Its conclusions remain true after later observations
since they concern the original \(G^0\). In \eqref{cut:rows}
take \(\mathcal I'=V_U\) as in Lemma~\ref{cut:interface}. The
current reports on active sites are negative, and the
uninstalled frozen sites are covered by the damping condition.

For the history, coherence gives \eqref{cut:degrees}, whence
\(Pv\le v\) with \(v_i=\sqrt{M_i}\) by
\eqref{algebra:masses}. At a checked state, \(\Phi_i\le1\) gives
\begin{equation}\label{assembly:row}
  \|P e_i\|^2=\sum_j t_i t_j |W_{ij}|^4
            \le T^2\sum_j|W_{ij}|^4\le T^{3/2}.
\end{equation}
In fact \(q\le t_i/T\le1\), so
\[
 c\le v_i=\sqrt{t_i/T}\,\varrho_i\le\ct,\qquad
 (Pv)_i=\frac1{\sqrt{M_i}}\sum_{j\in J}C_{ij}
      \le\sqrt{M_i}=v_i .
\]
Together with the physical tails this verifies
Assumption~\ref{history:positive}. A pure compression before
the ordinary sweep also preserves the incoming historical bound.
Indeed, for coordinate projections \(Q_0,\Pi_D\),
\(\|Q_0 P Q_0\Pi_D\|\le\|P\Pi_D\|\) by commutation of the
projections. At a scheduled boundary
without protection there are no new groups. At each completed
protection use \eqref{admit:groups} and \eqref{join:main} for
Assumption~\ref{history:protect}. The decisions on ordinary
additions at the prescribed parent level and the signed records
on completed batches now permit the use of
Theorem~\ref{history:certificate}. There are two distinct consequences. The
count \eqref{history:count} gives \eqref{cut:histcut} by the
directed path estimate. The separate operator estimate in that
theorem gives
\[
 \|\Pi_{\mathcal X_{\rm hist}\cap J}Pf\|_2^2
       \le \ct T_0^{.08}\|f\|_2^2.
\]
Together with the inclusions in \eqref{cut:histnorm} these
verify Assumption~\ref{cut:history}. Before \(s_1\) the history is empty. Finally
\eqref{stop:closepairs} gives \eqref{cut:stable} since a surviving
active site has kept the initial sign and the changes in report
and variance are \(O(T_0)\). Apply Theorem~\ref{cut:nash} to
\(h=M_J^{-1/2}f\) on \(J\), extended by zero outside. Using
\eqref{cut:conjugate} and the bounds on \(v_i\),
\[
 \|f\|_2^2\le\ct\|h\|_2^2,\qquad
 \|h\|_1\le\ct\|f\|_1,\qquad
 \mathscr E(h)=\langle f,(\Id-P)f\rangle .
\]
Consequently
\begin{equation}\label{assembly:nash}
 \|f\|_2^2\le \ct_R T^4\|f\|_1^2+
           \ct_R T^{-1/2000}\langle f,(I-P)f\rangle .
\end{equation}
This verifies \eqref{windows:nash} in particular immediately
before a protection and at each window opening. The estimate
passes to any principal compression by zero extension.

\paragraph{Crossing a boundary.}
The full verification starts at \(J^0\), with the initial scalar
estimates above, the empty history and \eqref{early:thin}.
Suppose the arrival state has the asserted bounds. For a protection
we have \(t_i=T\) on \(J^-\), gap at least \(g_{\rm ph}\) and
\(T^2\sum_j|W_{ij}|^4\le T^{3/2}\). The proof of \eqref{bridge:hot}, which gives
\(\|W^0\|_{\max}\le 3d^{-.31}\), and
\eqref{stop:closepairs} give
\[
 \|W\|_{\max}\le d^{-.3},\qquad
 |W_{ij}|\le 2d^{-48}\quad(j\notin H_0(i)).
\]
These are the remaining bounds of \eqref{join:input}. For the
core, \eqref{assembly:damping} gives \eqref{ridge:core}. The short
tail of Theorem~\ref{admit:physical}(i) at the first protection
and the long tail of part (iii) thereafter give \eqref{join:oldtail}.
Every edge of \(H_0\) has length at most \(T_0^{-3}\).
The candidates still available for a later trial have intact
lists, since every previous query removed all affected active
sites from eligibility.

Theorem~\ref{ridge:theorem} first supplies proposals and the
conditional bound on numerical failure. After the tests of
Proposition~\ref{admit:rule} on the accumulated union,
Theorem~\ref{admit:physical}(ii) or (iii) supplies the norm
\(T^{-M}\) before correction. Thus the argument
\eqref{join:sandwich}--\eqref{join:diagonal} applies to the
approved groups. As shown there, this gives \eqref{ridge:finalnorm}
for each separate installation without using that bound in
deciding on approval. Theorem~\ref{join:theorem} gives a common
solution with \eqref{join:main}. The corrected cavities lie in the
larger compact domain, with unchanged admitted support. Applying
the physical estimates again gives the spatial bounds at that
solution.

On each open window, \eqref{windows:range} gives
\eqref{join:range}. With \(P^-_0\) the restriction of \(P^-\)
to \(J^+\), the inverse factors in \eqref{join:gamma} give
the following cost for the entire operation,
\[
 \begin{aligned}
 \|\Gamma_{w^+}(P^+)-\Gamma_{w^+}(P^-_0)\|
 &\le \ct_q\tau^{-1/50}T^{.0775}\\
 &\le \ct_q\tau^{(49/50).0775-1/50}
   =\ct_q\tau^{.05595}\le \ct_{\rm pr}\tau^{.055}.
 \end{aligned}
\]
This is \eqref{windows:protection}, independently of the number
of approved groups. Equation \eqref{join:main} gives \eqref{windows:phasecost},
\eqref{history:reset} and \eqref{stop:protection}, using
\(.175-1/64=.159375>.15\). For \(n\ge1\), let \(l\) be the group of the layer just
completed. The layer-end bound in the proof of
Proposition~\ref{stop:close}, the change of clock and
\eqref{stop:protection} give, on every surviving row,
\[
 \Phi_i^{1/4}
 \le\big[\sqrt q\exp(32\delta_l^{\mathrm{grp}})
                      (1/2+\delta_{\mathrm{row}})\big]^{1/4}
                    +\ct_R T^{.00125}<(1/2)^{1/4}.
\]
Here \(\sqrt q(1/2+\delta_{\mathrm{row}})<1/2\) by
\eqref{stop:parameters}. By interlacing, the recurrence after
\eqref{windows:phasecheck} gives \(\Re\mathcal P\preceq\vartheta_n\Id\).
Its margin is uniform in \(n\), since
\[
 \frac{\vartheta_n-\vartheta_0}{g_{\rm ph}}
 \le\frac{d^{.05-A/24}}{1-q^{1/24}}
       +\ct_{\rm pr}\frac{d^{.05-.0775A}}{1-q^{.0775}}
 =o_d(1),\qquad \vartheta_0=1-2g_{\rm ph}.
\] The same assertions hold without
protection. Thus the geometric argument on the checked prefix
applies at this boundary.

\paragraph{Through an ordinary batch.}
At the opening of each window, \eqref{assembly:nash} and
Lemma~\ref{windows:filter} give \eqref{windows:small} for its
initial matrix. This bound is on
that initial matrix for the full comparison, even when a protection
intervenes. In the early case we also have
\(\sup_i\|P_{\mathrm{init}} e_i\|\le \ct T_0\). The allowance of
\eqref{windows:budget} accounts for every intervening protection,
since their number is at most \(\ct_q\log(2/\tau)\).
At the start of the target layer and after each of its batches,
Proposition~\ref{local:window-global} gives \eqref{windows:global}
using coherence and the spatial tails. The initial state of an
ordinary batch thus satisfies \eqref{windows:fourth} with
\(\ct_\Phi=1\) and the hypotheses of Theorem~\ref{windows:triangle}.
In particular
\[
 T^{3/2}\sum_{k,j\in J}|W_{ik}|^2|W_{kj}|^2|W_{ji}|^2
             \le \ct_R T^{1/64}
\]
by \eqref{windows:returns}. The gain in the late case is
\(1/50-49/50000=.01902>1/64\). We have obtained
\eqref{update:return} before observing the new slots.

For this old state \eqref{stop:closepairs}, \eqref{stop:closerows}
and the phase bound give \eqref{update:assume}. On retained sites
of the current group \(l\), Proposition~\ref{stop:close} gives
\(|\log g_i|\le 2\delta_l^{\mathrm{grp}}\) and
\(|\log\gamma_i|\le4\delta_l^{\mathrm{grp}}\). This completes
\eqref{stop:input}. For each selected active site \(\alpha\) the
conditional probability in \eqref{local:raw-law} satisfies
\[
 \left|\pi'_\alpha-
 \frac{1-\mathfrak v_n/\mathfrak v_{n+1}}2\right|
 =\frac{|\E'_\alpha\Delta_\alpha|}{2\mathfrak v_{n+1}}
 \le\ct T^{15/8}\le\ct T^{3/2}.
\]
Here the identity follows from
\(\E'_\alpha\Delta_\alpha
 =\sigma_\alpha((1-2\pi'_\alpha)\mathfrak v_{n+1}-\mathfrak v_n)\),
and \(\mathfrak v_{n+1}\ge\sqrt{7/8}\). The loss in replacing
the conditional law by the nominal clock satisfies, uniformly
down to the last layer,
\[
 \frac{T(d^{400}T+T^{1-\beta})}{T^{15/8}}
 =d^{400}T^{1/8}+T^{1/8-\beta}
 \le d^{400-A/8}+d^{-A/16}=o_d(1),
\]
where \(\beta=d^{-100}\le1/16\).
This verifies \eqref{update:clock} even upon specifying the raw
answers on earlier separated lists in the same batch.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Theorem~\ref{update:batch} yields exact temporary coherence
on the old \(J\), with gap at least \(g_{\rm ph}/2\), for the selected
batch, for any subcollection and for each single possible answer.
The permanent support is unchanged. Hence the spatial and
comparison statements of Lemma~\ref{ordinary:input} hold,
including \eqref{ordinary:basic} and \eqref{ordinary:physical}.
The sums in \eqref{ordinary:suminput} use
\eqref{update:groupbounds} with one hit branch per center and
weight \(T\). The signed averages use both branches with their
actual probabilities.
\item The second solution in
\eqref{ordinary:fixed}--\eqref{ordinary:small} exists for every
choice of approvals. All surviving cavities remain in the
enlarged compact set. For the trial on a list of cells, use
\eqref{ordinary:trialX} for both \(P\) and \(\Re\mathcal P\).
The term involving \(Z^z\) occurs only on an approved hit.
Lemma~\ref{ordinary:patch} and
Proposition~\ref{ordinary:matrix} give \eqref{local:one} and
\eqref{local:fit} with disjoint supports for different selected
centers. The extension \(\widetilde P\) on the old active set
has nonnegative entries. For \eqref{local:space} use
\eqref{assembly:row} at the old state. At the new state only
the spatial tail is needed, and this follows from admission
and compactness alone.
\item These are the hypotheses of Assumption~\ref{local:input}.
Equation \eqref{ordinary:batch} gives
\eqref{history:trial1}--\eqref{history:trial2} for arbitrary
choices based on the raw data in a local list. Use the increment
\eqref{history:increment} on the old set with
\eqref{history:temporary-input}. At \(r=q\), Lemma~\ref{history:temporary}
bounds its norm by \(\ct T^{1/4}L_g\). Indeed,
\[
 T^{-1/24}T^{1/4}L_g
 \le T^{1/4-1/24-1/4000}=T^{2497/12000}
 \le d^{-2497A/12000}.
\] Thus
\eqref{history:record} propagates through the batch that first
gives an alarm. Earlier increments stay on their original
coordinates and later increments vanish on each cleared cube.
For the longer comparisons Lemma~\ref{windows:increments} applies
with the appropriate \(r\) of \eqref{windows:range}.
\item Use Proposition~\ref{update:scalars} at the old state,
together with \eqref{ordinary:scalar-cost}. Lemma~\ref{stop:trials}
then applies with the increments of \eqref{update:records}.
In particular the fourth-power record counts temporary changes
at a departing column whenever its row is retained. After the
prescribed removals Proposition~\ref{stop:close} preserves
the scalar bounds. Proposition~\ref{local:phase-global} gives
\eqref{windows:phasecheck} and hence \eqref{windows:phase}
by the phase recurrence. Proposition~\ref{local:window-global}
gives \eqref{windows:global} for the next use. Further
compressions preserve these three conclusions.
\end{enumerate}
The new state therefore has \eqref{assembly:row} after its
scalar tests. At this point the geometric argument on the checked
prefix gives \eqref{assembly:nash} there, completing the induction. The estimate of three-step
returns needed for those records was at the old state and used
the cut at the beginning of its window. If \(J\) becomes empty,
the tests restricted to its coordinates have empty input. Old
signed records receive zero increments, and the physical bounds
still apply.

\subsection{Coverage of the exits}\label{assembly:births}

We verify Assumption~\ref{pending:input} for each fixed \(e\in I'\).
All probabilities refer to the original law at this energy, including
the auxiliary choices of the procedure. We count a freeze in the
ordinary layer starting at \(T_n\) as a birth at arrival \(n+1\)
whenever a birth is required. This includes a freeze at the initial
window test of that layer. Trials at a performed protection are
counted at that protection, before the ordinary layer. The events
used to bound the costs may include data unavailable at a decision.
The decision itself uses only the current history.

Use the following types of centers in the sets \(Y_t\). Include all
discoveries of a given type at the same index and center just once,
with unreached tests contributing no event.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item At \(t=n\) in every ordinary layer use the numerical centers
of \eqref{stop:charges}. The joint exponent is \(d^{24}\), including
the scalar signals and coverage by the matrix signals. Each numerical
freeze is itself covered at its position. In particular this supplies
the numerical input of Proposition~\ref{early:snapshot} before the
first protection, without moving the alarm indices.

\item At \(t=s_1\) use the excess centers \(\mathcal C_{\rm exc}\)
of \eqref{pending:excessinput} and the events \(Y^{\rm pas}(z)\)
of Lemma~\ref{pending:passiveinitial}. Each type has joint exponent
at least \(d^{23}\) at this index. This accounts for the initial
geometric postponements, including unbounded component sizes,
the rejected thin items and the rank losses as in
\eqref{pending:rankinput}--\eqref{early:small}. Together with
the early numerical centers and the remote sources in (vi) below,
Proposition~\ref{early:snapshot} gives \eqref{pending:firstmean}
and \eqref{pending:light} before any trial of the first protection.

\item At \(t=n\ge s_1\) include the sites frozen by the decisions of
Corollary~\ref{history:joint}. For \(T_n>\theta_2\) this includes
refusal by the cumulative short count on \(B_{R_D+2}\). Its
initial list is covered by \eqref{screen:prelist}, including
\(\mathscr R_0\subset P_{\rm small}\), and the later lists include
all ordinary hits, even on rejected proposals. Intervening protections
preserve the residual graph law and add no pair edges, so
\eqref{history:startup-rate} applies. At \(T_n\le\theta_2\)
the parent capacity uses its entire assigned interval and the
row charge starts at the beginning of the layer. The signed
history test uses the increments up to and including the first
alarm. Thus \eqref{history:joint-bound} gives exponent \(d^{24}\)
for the frozen sites themselves.

For \(\theta_2<T_n\le\theta_1\) include separately the centers
of refusals by the additional short count in
Corollary~\ref{admit:earlyextra}. This count includes opposite
leaves and only ordinary additions since the first protection.
Every site frozen by such a refusal is within
\(R_D+2T_0^{-3}+100<\mathscr H_n\) of a failing center.
Use \(t=n\) even though the estimate covers the entire interval.
Indeed \(\exp(-kd^{65})\le T_n^{kd^{24}}\) since
\(u_n\le 2d^4 A_1\log d\).

\item For every failed physical admission at \(n\ge s_1\), include
the witness \(x\) of Proposition~\ref{admit:rule} at \(t=n\).
The event \(Z_n(x)\) in Theorem~\ref{admit:events} covers all
permitted proposals at this index, with joint exponent \(d^{25}\)
by \eqref{admit:joint}. This also covers tests on a proposed
union with the approvals already made. An ordinary group lies
within \(R_n'\) of its source. A proposed protection group has
diameter at most \(D_0T_n^{-.001}+2R_1\). The witness is within
\(2R_n'\) of a new member, and during the first protection one
may use \(b_n+3\). Thus the entire refused group is within
\(T_n^{-22d^2}<\mathscr H_n\) of the witness.

\item At \(t=n\) of a performed protection, include the representatives
of trials stopped numerically. The joint bound at prescribed distinct
representatives is \(T_n^{2d^{24}k}\) by \eqref{join:joint}.
The order was fixed on arrival, and an absent representative
contributes no event. The core, all local observations and any
local queue left unprocessed lie within \(T_n^{-22d^2}\) of the
representative. This remains true when the representative is a
known passive coordinate.

\item For a mark \((i,l)\) disclosed at index \(n\) with
\(T_l<T_n^{d^{40}}\), use the source \(i\) at \(t=t(l)\)
of \eqref{marks:lateindex}, including remote deletions at
initialization. Lemma~\ref{marks:late} gives \(t\ge n\) and joint
exponent \(d^{38}\) for all discovery times together. The bound
\eqref{pending:distant} covers the distant recipients as well as
the trial. In particular the number of distant sites frozen
without individual queries need not obey a local trial quota.
\end{enumerate}

For a fixed \(t\), retain the individual event types above before
taking their union, including those used for the first-arrival
estimate. Their number is bounded by a constant \(b_0\).
Write \(Y_t^{(a)}\), \(1\le a\le b_0\), for the corresponding
sets of centers. For \(\alpha\in\{1,\ldots,b_0\}^k\) choose a
largest fiber \(D_\alpha\) of \(j\mapsto\alpha_j\), so
\(|D_\alpha|\ge k/b_0\). At \(k\) prescribed sites separated
by more than \(\mathscr S_t\), dropping all requirements off
that fiber gives
\[
 \begin{aligned}
 \PP(z_1,\ldots,z_k\in Y_t)
 &\le\sum_\alpha \PP\Big(\bigcap_{j\in D_\alpha}
                                   \{z_j\in Y_t^{(\alpha_j)}\}\Big)\\
 &\le b_0^k T_t^{d^{23}k/b_0}
    =T_t^{k(d^{23}/b_0-\log(b_0)/u_t)}
    \le T_t^{d^{22}k}.
 \end{aligned}
\]
Here \(u_t=\log(1/T_t)\ge A\log d\). The estimate uses a single
time and a single type in every summand. If a later charge is made at protection
\(n\) or in the ordinary layer from \(n\) to \(n+1\), its center
has \(t\ge n\). Since \(u_{n+1}\le2u_n\), this gives
\eqref{pending:comparison} for every birth from the first protection
onward. The early centers needed only for \eqref{pending:light}
have no such age restriction.

Every small core on the arrival list is tried once. A successful
installation clears the entire core, including every coordinate
of its restored passive blocks. For a stopped trial or a veto,
assign births to the entire core and all newly pending positions,
including outstanding active nominees. A remote deletion does
not change the list of cores. Large components may stay pending
as in Theorem~\ref{pending:root}. Between protections every
uncharged addition is due to an ordinary hit of an undecided
pending anchor. Such a hit produces only fully read children
by Lemma~\ref{pending:offspring}. A known pending passive site
has no information slot and contributes only itself until a
protection. For a pending anchor whose line of descent reaches
arrival \(j\) without a new birth, the single generation allowed
by \eqref{marks:children} has size at most
\[
 1+2d^{400}+T_j^{-\beta}
        \le T_j^{-.00024}\le T_j^{-.0006}.
\]
Its displacement is at most
\(\max(40,T_0^{-3},T_j^{-\beta/d})\le \mathscr W_j/10\).
The same bounds hold with an intermediate arrival in place of
\(j\), and through the last interval even when there is no
further protection. Stopping the trace at the most recent birth
therefore gives both inheritance conditions of
Assumption~\ref{pending:input}.

\subsection{Terminal counts}\label{assembly:counts}

Theorem~\ref{pending:root} now yields
\begin{equation}\label{assembly:pending}
        \frac{\E|\mathcal B_m^-|}{T_m V_{\vol}}\le T_m^{d^{12}-1}.
\end{equation}
An attempted core at \(n\) contains at most \(T_n^{-.001}\)
sites and uses at most \(\lfloor T_n^{-1.185}\rfloor\) further
local queries. This count includes all coordinates of a passive
block in the core and the candidates queried even when the trial
fails. Unqueried nominees left by a stop have already been covered
by births. The exits outside protection are precisely the freezes
and ordinary installations in Proposition~\ref{pending:survival}.
Hence one may take \(\ct_{\rm tr}=2\) in \eqref{pending:cost}.

\paragraph{Loss relative to the singleton density.}
The estimate on a fixed site has to be compared with \(p\), which
itself vanishes as \(d\) increases. No pending site can be cleared
before the first protection. The initial loss therefore satisfies
\[
 \begin{aligned}
 L_{\rm in}
  &:=\frac{\E|\mathcal I\setminus J^0|}{V_{\vol}}
    \le \frac{\E|U_0|}{V_{\vol}}+\epsilon_1,\\
 \frac{L_{\rm in}}p
  &\le d^{-10+13/10}+2d^{N_0-P+13/10}
       +d^{13/10}\exp(-d^{100})+o_d(1)+\epsilon_1/p .
 \end{aligned}
\]
The second line uses the estimate proving \eqref{early:initialmean}
and the conflict and list costs there. The power of \(d\) in
the second term is negative since \(P>2R_A+2N_0+100\).
For the ordinary observations and for the volume of the charged
neighborhoods we have
\[
 \begin{aligned}
 \frac{d^{400}T_0}{p}&=d^{401.3-A},\\
 \frac{T_0^{1-\beta}}p&=d^{1.3-A(1-\beta)}
                                  \le d^{1.3-A/2},\\
 \frac{T_0^{d^{22}-51d^3}}p
        &=d^{1.3-A(d^{22}-51d^3)}
                                  \le d^{1.3-Ad^{22}/2}.
 \end{aligned}
\]
All three expressions tend to zero. The first-arrival cost and
the later protection costs obey, by \eqref{pending:firstmean},
\[
 \begin{aligned}
 \frac{(1+\theta_1^{-1.185})\epsilon_1}p
 &\le \ct_q\exp\big((1.185A_1+1.3)\log d-cd^{1.002}\big)
       \longrightarrow0,\\
 \frac{\theta_1^{d^{12}-1.185}}p
 &\le d^{1.3-A_1(d^{12}-1.185)}\longrightarrow0.
 \end{aligned}
\]
For the first estimate we used \(qd^{-A_1}<\theta_1\), and for
the second \(\theta_1\le d^{-A_1}\). In both, \(A_1\) is fixed
before \(d\). Inserting these inequalities in \eqref{pending:cost}
gives
\[
 \rho_d:=\sup\frac{\E|\mathcal I\setminus J_m|}{pV_{\vol}}
          =o_d(1),
\]
where the supremum is over the permitted \(\lambda,e,m,N\) for
this dimension. Finally \(p_*/p=1+z_0\) and
\(0\le z_0\le\ct T_0\), so that
\[
 \frac{\E|\mathcal I|}{pV_{\vol}}
   =(1+z_0)(1-p_*)^{2d}
   \ge 1-2dp_*\ge 1-4d^{-3/10}.
\]
Taking \(d\) large enough that \(4d^{-3/10}+\rho_d\le1/2\), we find
\begin{equation}\label{assembly:survive}
 \begin{aligned}
 \frac{\E|J_m|}{V_{\vol}}
 &\ge\frac{\E|\mathcal I|-\E|\mathcal I\setminus J_m|}{V_{\vol}}\\
 &\ge p(1-4d^{-3/10}-\rho_d)\ge p/2.
 \end{aligned}
\end{equation}

\subsection{Passage back to the original operator}
\label{assembly:terminal}

\begin{proof}[Conclusion of the proof of Theorem~\ref{overview:main}]
Fix \(d,p,\lambda\) as in the theorem. For each \(e\in I'\) and
each finite system just constructed put
\[
  L_N=\frac{\lambda}{\sigma}(H_{\lambda,\omega,N}-2d\,\Id)
                         +\frac{2d}{\sigma}\Id ,
  \qquad \mathcal H=L_N+e\Id .
\]
Here \(H_{\lambda,\omega,N}\) has the periodic product law by the
original sampling. At arrival \(m\) let \(\mathcal B_m\) be the
coefficient matrix whose inverse is the current \(G\), with
the congruence of \eqref{peel:coordinates} still in force.
Write \(\mathcal B_m^-\) for the pending \emph{set}. Define
\[
   J_*=\mathcal J\setminus\mathcal B_m^-,\qquad
   D_*=\diag\big(y_i-a(1+X_i):i\in J_*\big)
\]
and let \(P\) be the coordinate restriction to \(J_*\).
By exhaustion of the lists, every site of \(J_m\) has the
correct sign and variance \(t=T_m\). All other members of
\(J_*\) were installed at the true sign with this same variance.
Their cavities stay in the common compact domain. Hence by
Lemma~\ref{terminal:values}, for fixed finite \(a\),
\begin{equation}\label{assembly:terminalvalues}
 \|D_*\|\le C_a t,\qquad -\Im D_*\succeq c_a t\Id,\qquad
             \Im G_{ii}\ge c_a\quad(i\in J_m)
\end{equation}
for \(c_a>0\) independent of \(m,N,e\).

\paragraph{Removing the change of coordinates.}
Recall from \eqref{peel:coordinates} that
\(\mathcal B_{\rm true}=\mathcal U^{\trp}\mathcal H\mathcal U\).
The shear is \(\mathcal U_1=\Id-S\), where
\(S=\sum_{u\in\mathcal T}\delta_{v(u)}\delta_u^{\trp}\).
The other leaves \(v(u)\) are distinct from every anchor, hence
\(S^2=0\), \(PS=0\), and
\[
 \mathcal U_1^{-1}=\Id+S,\qquad
 P\mathcal U_0^{\pm1}=P,\qquad
 P\mathcal U=P\mathcal U^{-1}=P .
\]
In these coordinates the discrepancy after subtracting the
terminal anchor diagonals is
\[
 \Delta=\mathcal B_m-\mathcal B_{\rm true}-P^*D_*P .
\]
Let \(Q\) be the orthogonal coordinate projection on
\(\mathcal B_m^-\). On a permanent passive block the coefficients
agree with the true block, including the strong edges. On the
anchors in \(J_*\) the entire discrepancy was subtracted.
Every remaining diagonal change is on a pending site and each
deleted strong edge has both endpoints in a postponed block.
In particular
\[
 (\Id-Q)\Delta(\Id-Q)=0,\qquad
 \Delta=Q\Delta+(\Id-Q)\Delta Q .
\]
The first summand has range in \(\operatorname{ran}Q\), and the
second factors through \(\operatorname{ran}Q\) on the right.
Since \(\mathcal U\) is real and invertible,
\[
 \begin{aligned}
 M&=\mathcal U^{-\trp}\Delta\mathcal U^{-1},
 &\rank M&=\rank\Delta\le2\rank Q=2|\mathcal B_m^-|,\\
 B&=\mathcal U^{-\trp}\mathcal B_m\mathcal U^{-1}
    =L_N+e\Id+P^*D_*P+M,
 &B^{-1}&=\mathcal U G\mathcal U^{\trp}.
 \end{aligned}
\]
The omitted hoppings are real. The imaginary part of \(\Delta\)
comes only from the pending diagonal entries, all of which
have nonpositive imaginary part. Therefore
\[
 \begin{aligned}
 -\Im B&=P^*(-\Im D_*)P+
       \mathcal U^{-\trp}(-\Im\Delta)\mathcal U^{-1}
                           \succeq P^*(-\Im D_*)P,\\
 PB^{-1}P^*&=(P\mathcal U)G(P\mathcal U)^*=PGP^* .
 \end{aligned}
\]
In particular no positive lower bound on the damping at the
remaining passive coordinates is required.

\paragraph{The two limits.}
For \(t_m=T_m\), take \(b_0=c_a\) from
\eqref{assembly:terminalvalues} and \(k=\rank M\).
The inclusion \(J_m\subseteq J_*\) and the last identity give
\(J_m\subseteq J_b\) in Lemma~\ref{terminal:projection}. By
\eqref{assembly:survive} and \eqref{assembly:pending},
\[
 \begin{aligned}
 \frac{\E |J_b|}{V_{\vol}}&\ge\frac{\E |J_m|}{V_{\vol}}\ge p/2,\\
 \frac{\E k}{t_m V_{\vol}}
 &\le\frac{2\E|\mathcal B_m^-|}{T_m V_{\vol}}
 \le 2T_m^{d^{12}-1}
   =2d^{-A(d^{12}-1)}q^{m(d^{12}-1)}\longrightarrow0 .
 \end{aligned}
\]
These are the two estimates in \eqref{terminal:pending}, with
\(\gamma=p/2\) fixed as \(m\to\infty\). For clarity, put
\[
 L=\frac{\lambda}{\sigma}(H_{\lambda,\omega}-2d\,\Id)
                          +\frac{2d}{\sigma}\Id .
\]
Its range is one and its diagonal law has two atoms. For the
fixed finite values of \(d,\lambda\), its norm and all the
periodic norms are bounded by
\(\big(\lambda(2d+\lambda)+2d\big)/\sigma\).
Applying the fixed-height limit of
Proposition~\ref{terminal:criterion} first, \eqref{terminal:pointwise}
takes the form
\[
 \frac p2\le 2C_1 T_m^{d^{12}-1}
  +\frac{C_1}{T_m}\mathcal N([-e-\epsilon T_m,-e+\epsilon T_m])
  +C_2(1+\epsilon^{-2})u_{T_m}(e).
\]
Here \(\mathcal N,u_t\) are those of \(L\), so the right side
involves neither the selected periods nor the observation histories.
The constants can depend on the fixed barrier. Passing to the
boundary as in that proposition gives, for almost every \(e\in I'\),
\[
 \frac p2\le 2C_1\epsilon n(-e)+
   C_2(1+\epsilon^{-2})\E\min\{1,\pi f_0(\omega,e)\}.
\]
Since \(n(-e)<\infty\) almost everywhere, the common-event
conclusion of the proposition applies to \(-I'\).
No exchange of a zero-height limit with a large-disorder
limit has been made.

\paragraph{The energy window.}
For the increasing affine map
\(\ell(E)=\lambda(E-2d)/\sigma+2d/\sigma\), we have
\(L=\ell(H_{\lambda,\omega})\) and \(\ell(E_\lambda(e))=-e\).
For each vector \(\psi\) the two spectral measures satisfy
\[
 \mu_\psi^L(D)=\mu_\psi^H(\ell^{-1}D),\qquad
 \frac{\dd(\mu_\psi^L)^{\ac}}{\dd s}(s)
   =\frac{\sigma}{\lambda}
      \frac{\dd(\mu_\psi^H)^{\ac}}{\dd E}(\ell^{-1}s)
 \quad\text{for almost every }s .
\]
Indeed \(\ell\) and its inverse preserve null sets, so the
pushforward of the singular part is singular as well. In
particular the absolutely continuous subspaces are the same.
With \(\mathcal W'_\lambda=E_\lambda(I')=\ell^{-1}(-I')\),
equation \eqref{assembly:length} gives
\[
 \begin{aligned}
  1-\frac{|\mathcal W'_\lambda|}{|\mathcal W_\lambda|}
   &=\frac{(\sigma/\lambda)|I\setminus I'|}
           {(\sigma/\lambda)|I|}\\
   &\le20\left(2d^{-8A_1 B_{\rm geo}d}
       +\frac{d^{-2A_1d^{32}}}{1-q^{2d^{32}}}\right)
    =:\varepsilon_d\longrightarrow0.
 \end{aligned}
\]
Increasing \(d_0\) once more gives \(\varepsilon_d<1/2\).
On the event supplied by Proposition~\ref{terminal:criterion},
every Borel \(B\subseteq\mathcal W'_\lambda\) of positive
Lebesgue measure satisfies
\[
 \ell(B)\subseteq-I',\qquad |\ell(B)|=(\lambda/\sigma)|B|>0,
 \qquad P_{\ac}(H_{\lambda,\omega};B)=P_{\ac}(L;\ell(B))\ne0 .
\]
This proves Theorem~\ref{overview:main}\textup{(ii)}.
\end{proof}

\end{document}